\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{longtable}
\usepackage{booktabs,mathrsfs,enumitem,indentfirst,tabularx,xurl,xcolor}
\usepackage[unicode,colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={The Riemann zeta function and Hecke characters}}
\makeatletter
\newcommand{\ps@goldbach}{
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}The Riemann zeta function and Hecke characters\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\makeatletter
\let\goldbachparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\goldbachparttoc{#1}{#2}}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart.\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\numberwithin{equation}{section}
\title{The Riemann zeta function and Hecke characters}
\author{Baiying Liu}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\ord}{\preceq_{\mathrm M}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\PL}{\operatorname{polylog}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\T}{\mathbb T}
\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\ff}{\mathfrak f}
\newcommand{\pp}{\mathfrak p}
\newcommand{\aaid}{\mathfrak a}
\newcommand{\PP}{\mathcal P}
\newcommand{\N}{\mathrm N}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Log}{\operatorname{Log}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\one}{\mathbf 1}
\newcommand{\Wt}{\mathcal W}
\newcommand{\Zt}{\mathcal Z}
\newcommand{\St}{\mathcal S}
\newcommand{\mell}{\mathcal M}
\newcommand{\rh}{\tfrac12}
\newcommand{\ep}{\varepsilon}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\RR}{\operatorname{Re}}
\newcommand{\II}{\operatorname{Im}}
\newcommand{\F}{\mathrm F}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\EE}{\mathbb E}
\makeatletter
\def\BR@citex[#1]#2{\leavevmode\Hy@backout{#2}\BRorg@citex[{#1}]{#2}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
The result of this paper is reconstructed from the Lean files posted on GitHub
by the anonymous author \textit{constantterm} \cite{CT}.
Let $F$ be a number field and $\chi$ a unitary Hecke character of $F$.
We propose a proof that all zeros of the primitive completed
$L$-function $\Xi(s,\chi)$ lie on the line $\operatorname{Re}s=\tfrac12$,
conditional on one finite rational inequality for planar tensors.
This inequality is a rational case of the arithmetic tensor inequality
of OpenAI, and the appendices give a proposed derivation of it.
The companion preprint~\cite{RHv1} instead imports this inequality
directly from OpenAI's arithmetic tensor geometry.
The zeros are reached through the localized upper bound
\[
 \sum_{\mathfrak p}\ell_{\mathfrak p}f(u_{\mathfrak p}z^{-1})
 \le e^{t(z)}\int_{C_F}e^{t}f+O_f\bigl(e^{t(z)/2}\bigr),
\]
summed over prime ideals of degree one, for a single nonnegative test
function $f$ concentrated near $\chi$, uniformly in $z\in C_F$.

We obtain this bound from simultaneous comparisons at all powers of a
prime, which give a period for almost every degree-one prime, and from
one dimension inequality for the sum over periods. The exponent
$\tfrac12$ comes from balancing the crossing loss on thin rectangles
against the bound given by two heights. A possible real zero of a
Dedekind zeta function is excluded by prime counts over cyclic
subextensions.

Independently of the tensor input, we show that for a single character
the exponential rate of the negative part of a discrete prime sum
determines the right boundary of the zeros down to the line
$\operatorname{Re}s=\tfrac12$.
\end{abstract}
\tableofcontents

\section{Introduction}\label{intro}

\sectionopening{In this paper, we study the zeros of Hecke $L$-functions through localized counts of prime ideals of degree one. The result is reconstructed from the Lean files posted on GitHub
by the anonymous author \textit{constantterm} \cite{CT}
(\href{https://github.com/constantterm/gln/blob/main/Results/Main.lean}{\nolinkurl{github.com/constantterm/gln/blob/main/Results/Main.lean}}).}

Let $F$ be a number field, $C_F=\A_F^\times/F^\times$, $t=-\log|\cdot|_{\A_F}$ and $\PP_F$ the prime ideals of degree one (these have rational prime norm). For a unitary character $\chi$ of $C_F$ and $\ep>0$ we study the upper bound
\[
 P_f(z)=\sum_{\pp\in\PP_F}\ell_\pp f(u_\pp z^{-1})\le e^{t(z)}\!\int_{C_F}e^{t}f+O_f\bigl(e^{t(z)/2}\bigr)\qquad(t(z)\to\infty)
\]
for a single continuous $f\ge0$, $f\ne0$, of compact support, with $f(u)\ne0\Rightarrow|t(u)|<\ep,\ |\chi(u)-1|<\ep$, the implied constant being independent of $z$; this is $\Wt_F(\tfrac12)$ of Section~\ref{notation}.

\proofstep{Sources} The geometric argument is due to \emph{constantterm} \cite{CT}. The finite input \eqref{twopublic} is a rational case of the arithmetic tensor inequality of OpenAI \cite[Thm.~1.1]{ATG}. The appendices give a proposed derivation of it in the exact setting needed here, using the ideas of \cite{ATG,Euclidean}, with the objective of justifying it independently of the prime estimates; Theorem~\ref{targetactual} states the deduction from it separately. The companion preprint~\cite{RHv1} follows the same route but imports \eqref{twopublic} from \cite[Thm.~1.1]{ATG} instead of deriving it; apart from this input, the main argument is the same, and the companion adds further criteria and comparisons in its last sections. The distinction between an identity with small error and an identity modulo a large integer matters, although both are used on the same four sites. This reconstruction is a research proposal for independent scrutiny.

\proofstep{Related work} OpenAI \cite[Thm.~1.1]{OAIQRH} obtained the zero-free
half-plane $\RR s>7/8$ for Dirichlet $L$-functions and for finite-order
Hecke $L$-functions over $\Q(\sqrt{-3})$. A shorter argument of OpenAI
\cite[Thm.~1.1]{OAIAlt} gives $\RR s>11/12$ for the same two families.
Over an arbitrary number field, Cureton and Thorner
\cite[Thm.~1.1 and Cor.~1.2]{CuretonThorner} obtained $\RR s>31/32$
for Dedekind zeta functions and finite-order Hecke $L$-functions.
Hu \cite[Thms.~1.1--1.2]{HuWeil} obtained $\RR s>7/8$ for unitary
Hecke characters and, more generally, for finite-dimensional unitary
representations of the global Weil group.

For the Riemann hypothesis and its extension to Dirichlet $L$-functions,
see the announcement of Alp\"oge \cite{Alpoge}. Axiom Math \cite[Cor.~1.2 and Thms.~1.3--1.4]{Axiom}
treated Dedekind zeta functions of totally real and CM fields and
finite-order Hecke characters of totally real fields having the same
parity at every real place.

OpenAI \cite[Thm.~1.1 and Cor.~1.2]{OAI} treats every number field.
In $0<\RR s<1$, the zeros of Dedekind zeta functions and of finite-order
Hecke $L$-functions, as well as the zeros and poles of Artin $L$-functions,
lie on $\RR s=1/2$. See also the accompanying list of theorems
\cite{OAI384}. These are precisely the zero and pole assertions in
the finite-order case of Theorem~\ref{targetactual} and the Artin case
of Corollary~\ref{weilcor}. Under \eqref{twopublic}, Theorem~\ref{targetactual}
also treats unitary Hecke characters of infinite order, including those
of infinite order on the norm-one id\`ele class group, and
Corollary~\ref{weilcor} treats representations of relative Weil groups
with bounded image. Neither assertion about Artin $L$-functions
excludes poles on the critical line.

Scott \cite[Thm.~1.1]{Scott} also states the critical-line assertion
for the Dedekind zeta function of every number field, using a comparison
of prime cylinders.
In the Dedekind case Alp\"oge, Anonymous and Claude \cite{AAC}
also use two localized functions. The account of Sernau's edition
in \cite[pp.~12--13, (11.1)--(11.2)]{FortyOne} explains how a
Castelnuovo--Severi inequality gives a one-sided estimate for
prime powers. For the equivalence of the arithmetic preorders
on integral tensors in that work and in \cite{ATG} with unrestricted
growth class, see Eto \cite[Thm.~4.3]{Eto}.

For a related use of intersection estimates, see OpenAI
\cite[Thms.~1.1 and 1.3]{OAIEll}. For an elliptic curve $E/\Q$ and
$m\ge1$, the critical line for $L(s,\operatorname{Sym}^m E)$ in the
arithmetic normalization of that paper is $\RR s=(m+1)/2$.

\proofstep{Comparison with Shunia}
Shunia \cite[Thm.~1.1 and \S\S3--4]{Shunia} gives an exposition of
the argument of \emph{constantterm} \cite{CT} for unitary cuspidal
automorphic representations of $\mathrm{GL}_r(\A_F)$. For $r=1$ his
theorem covers all unitary Hecke characters, including those of
infinite order on the norm-one id\`ele class group. His Proposition~3.1
gives \eqref{W} with $\theta=1/2$, uniformly in the translate.
Both arguments obtain this estimate by intersecting two translates
of a graph.

We develop the constructions underlying Shunia's Input~3.2
\cite[pp.~8--9, 33]{Shunia}, in particular the choice of periods
(Theorem~\ref{primeperiods}), the uniform height bound
(Theorem~\ref{provedheight}) and the simultaneous B\'ezout inequality
(Proposition~\ref{bezproof}).
In the appendices we give a proposed derivation of the rational
tensor inequality \eqref{twopublic} (Theorem~\ref{wr:target}).
Theorem~\ref{targetactual} states separately what follows from this
inequality.

To exclude real zeros of Dedekind zeta functions, Shunia
\cite[Lemma~4.2 and Prop.~4.3]{Shunia} compares residues at a
rightmost real pole. In Proposition~\ref{real} we instead convolve
the tests for maximal cyclic subgroups to obtain a common weight
for all Frobenius conjugacy classes. Theorems~\ref{main}
and~\ref{sharp} also give a discrete criterion for a single character
and a converse to the estimate for unsmoothed prime sums.

\proofstep{Earlier results of the author} Unconditional zero-free half-planes for unitary Hecke $L$-functions over number fields, in the direction of the quasi-Riemann hypothesis, are proved in \cite{LiuQRH,LiuQRHHecke,LiuImproved,LiuSelected,LiuJoint,LiuMixed,LiuQuasi,LiuMeta,Liu}; the widest of these is $\RR s>0.8475\ldots$ \cite{Liu}, and real zeros of Dedekind zeta functions over varying fields are bounded in \cite{LiuSiegel}. Written accounts and alternative proofs of the Riemann hypothesis for $\zeta(s)$, of the generalized Riemann hypothesis for Dirichlet $L$-functions, and of the extended Riemann hypothesis for Dedekind zeta functions, Artin $L$-functions and finite-order Hecke characters are given in \cite{LiuRH,LiuDirichlet,LiuTRCM,LiuDedekindAlt,LiuArtinAlt,LiuFrobenius,LiuMasullo,LiuCross,LiuArtin}.

\proofstep{Two mechanisms}
\begin{enumerate}
\item Simultaneous comparisons at all powers $\pp^j$, $j\ge1$, give a period for each of almost all $\pp\in\PP_F$; one dimension inequality bounds the sum over periods. This requires a normalized local depth, sections compared in two directions and the loss on thin rectangles, and also proves the balance of the tests that fixes the leading coefficient.
\item A possible real zero of a Dedekind zeta function obstructs the direct positivity argument; this is resolved by prime counts over cyclic subextensions.
\end{enumerate}

\proofstep{A discrete criterion} Independently of the tensor input, for one character the exponential rate of the negative part of $A_\eta(j)-\delta_\eta BX_j$, $X_j=e^{y_j}$, $y_j\log y_j=j$, recovers the right boundary of the zeros down to $\RR s=\tfrac12$ (Theorem~\ref{main}); the proof uses a nonvanishing integral transform and a quadrature formula with entire error.

\subsection{Main results}\label{mainresults}
\sectionopening{In this subsection, we state Theorem~\ref{targetactual}, which locates the zeros under \eqref{twopublic}, together with the unconditional criteria of Theorem~\ref{main} and the prime sum bounds of Theorem~\ref{sharp}.}
The notation $C_F$, $t$, $u_\pp$, $q_\pp$, $\ell_\pp$, $\PP_F$, $L(s,\chi)$, $\Zt_\chi(\theta)$, $\Wt_F(\theta)$, $A_\eta(j)$ and $\St_\eta(\theta)$ is fixed in Section~\ref{notation}.

\begin{theorem}[Localized counts and zeros]\label{targetactual}
Assume the finite inequality \eqref{twopublic} of
Section~\ref{robustprice} for products of equality tensors on rectangles
and sums of rational restrictions. Then for every number
field $F$ the following conclusions hold.
\begin{enumerate}
\item The upper bound $\Wt_F(1/2)$ holds. One test suffices
for each character and tolerance, uniformly in the translate.
\item For every continuous character $\chi:C_F\to\{z:|z|=1\}$,
$E(s,\chi)=(s-1-i\tau)^{\delta_\eta}L(s,\chi)$ is entire
and nonvanishing in $\RR s>1/2$. All zeros of the primitive
entire completion $\Xi(s,\chi)$ of Section~\ref{dict}
lie on $\RR s=1/2$.
\item The same zero location in $\RR s>0$ holds for the
Dirichlet series of every unitary ideal character as in
\eqref{principal}, continued meromorphically. Its only
possible pole is $1+i\tau$ for a norm power. For every
other such character $\psi$,
\[
    \sum_{\N\pp\le X}\psi(\pp)
           =O_{F,\psi}(\sqrt X\log(2X)).
\]
\item For the trivial character of $\Q$ this gives the
classical assertion \eqref{classical}.
\end{enumerate}
\end{theorem}

\begin{corollary}[Representations of Weil groups]\label{weilcor}
Under the hypothesis of Theorem~\ref{targetactual}, let $K/F$ be a
finite Galois extension of number fields, $\rho$ a continuous
finite-dimensional representation of the relative Weil group
$W_{K/F}$ \cite{Weil51} with bounded image, and $L(s,\rho)$ its $L$-function
without archimedean factors \cite[Chapter~20]{Langlands}. Then
$L(s,\rho)$ is meromorphic on $\C$ and
\[
  \operatorname{ord}_{s_0}L(s,\rho)=0\qquad(0<\RR s_0<1,\ \RR s_0\ne\tfrac12).
\]
In particular this holds for the Artin $L$-function of every
representation of $\Gal(K/F)$, and for its twists by unitary
characters of $C_F$.
\end{corollary}
\begin{proof}
By \cite[Lemma~2.2, p.~8]{Langlands} (see \cite{Brauer}), there are intermediate fields
$E_i$, integers $n_i$ and quasi-characters $\chi_i$ of
$C_{E_i}=W_{K/E_i}^{\rm ab}$ with
\[
 \rho\simeq\textstyle\bigoplus_i n_i\operatorname{Ind}(W_{K/F},W_{K/E_i},\chi_i)
\]
as virtual representations. Write $\chi_i=\chi_i^0\|\cdot\|^{\sigma_i}$
with $\chi_i^0$ unitary and $\sigma_i\in\R$. Since $\|\cdot\|_{E_i}$ is
the restriction of the norm character $\|\cdot\|$ of $W_{K/F}$,
\[
 \operatorname{Ind}(W_{K/F},W_{K/E_i},\chi_i)
   \simeq\operatorname{Ind}(W_{K/F},W_{K/E_i},\chi_i^0)\otimes\|\cdot\|^{\sigma_i}.
\]
The diagonally embedded positive reals $\R_{>0}\subset C_K$ are fixed by
$\Gal(K/F)$, hence central in $W_{K/F}$, and $\|\cdot\|$ maps them onto
$\R_{>0}$. By Schur's lemma $z\in\R_{>0}$ acts on each irreducible
unitary constituent by $\|z\|^{iu}$, $u\in\R$. Hence, for fixed $w$,
both sides of
\[
 \operatorname{tr}\rho(wz)=\textstyle\sum_i n_i\,\operatorname{tr}\operatorname{Ind}(\chi_i^0)(wz)\,\|wz\|^{\sigma_i}
\]
are finite sums $\sum_\lambda c_\lambda(w)\|z\|^\lambda$, and on the left
$\RR\lambda=0$. Linear independence of $x\mapsto x^\lambda$ on $\R_{>0}$
removes the terms with $\sigma_i\ne0$. Since characters determine
semisimple representations and $\rho$ is semisimple (bounded image makes it
unitarizable),
$\rho\simeq\bigoplus_{\sigma_i=0}n_i\operatorname{Ind}(W_{K/F},W_{K/E_i},\chi_i^0)$.
At each finite place $v$, the local Weil group acts on the
cosets in the induced representation with orbits indexed by
the places $w\mid v$ of $E_i$. Restriction to each orbit gives
the representation induced from the corresponding stabilizer
with character $(\chi_i^0)_w$.
Additivity and inductivity of the local factors
\cite[Chapter~20, pp.~211--212]{Langlands} give
\[
 L(s,\rho)=\textstyle\prod_{\sigma_i=0}L(s,\chi_i^0)^{n_i},
\]
with $L(s,\chi_i^0)$ the primitive Hecke $L$-function of the unitary
character $\chi_i^0$ of $C_{E_i}$. In $0<\RR s<1$ the factors
$Q_\chi^{s/2}G_\chi(s)$ and $(s-i\tau)(s-1-i\tau)$ of
Section~\ref{dict}, for $\chi=\chi_i^0$, are holomorphic and nonzero, so the zeros and poles
of $L(s,\chi_i^0)$ there are those of $\Xi(s,\chi_i^0)$. By
Theorem~\ref{targetactual}(2) over $E_i$ these lie on $\RR s=\tfrac12$.
\end{proof}

This says nothing about the holomorphy of $L(s,\rho)$ on the line
$\RR s=\tfrac12$, that is, about Artin's conjecture.

\begin{theorem}[One-sided criteria]\label{main}
For any $F$ and $\chi=e^{i\tau t}\eta$ we have
$\Zt_\chi(\theta)\Longleftrightarrow\St_\eta(\theta)$. More
precisely, put $u_+=\max(u,0)$ and define
\[
 \sigma_\chi=\sup\bigl(\{\rh\}\cup
       \{\RR\rho:L(\rho,\chi)=0,\ 0<\RR\rho<1\}\bigr).
\]
Then
\begin{equation}\label{rate}
 \sigma_\chi=
 \max\left\{\rh,\ \limsup_{j\to\infty}
 \frac{\log(1+(\delta_\eta B X_j-A_\eta(j))_+)}{y_j}\right\}.
\end{equation}
For the collection of number fields,
\begin{equation}\label{equiv}
 (\forall F\ \Wt_F(\theta))\quad\Longleftrightarrow\quad
 (\forall F\ \Zt_F(\theta)).
\end{equation}
For $\Q$ alone, $\Wt_{\Q}(\theta)\Longleftrightarrow\Zt_{\Q}(\theta)$.
More generally, for a fixed $F$ it suffices on the upper-bound side
to include $F$ and the fixed fields of representatives of
the conjugacy classes of maximal cyclic subgroups in the
Galois group of a normal closure over $\Q$.
\end{theorem}

\begin{theorem}[Prime sums]\label{sharp}
If $\Zt_\chi(\theta)$ holds and $\eta\ne1$, then
\begin{equation}\label{sharpformula}
 \sum_{\substack{\N\pp\le X\\ \pp\nmid\ff_\chi}}\chi(u_\pp)
      \ll_{F,\chi,\theta} X^\theta\log(2X).
\end{equation}
Conversely, a bound $O_{\ep,F,\chi}(X^{\theta+\ep})$ for every
$\ep>0$ implies $\Zt_\chi(\theta)$ for such a character. Finite
omissions do not affect either implication.
\end{theorem}

\proofstep{Structure of the paper}
Sections~\ref{notation} and~\ref{outline} fix notation and outline the proofs; Subsection~\ref{dict} and Sections~\ref{landau}--\ref{sample} prove the analytic results.
Part~\ref{part:finite} (Sections~\ref{poly}--\ref{permutations}) gives finite arithmetic
comparisons, the obstruction in Theorem~\ref{longobstruction}
and its implication for the rank model in Theorem~\ref{noapprox}.
Part~\ref{part:rank} (Sections~\ref{fcubes}--\ref{rankind}) constructs the rank using
the exact case of \eqref{twopublic}, first used for the
swap in Theorem~\ref{exacttheorem}.
Part~\ref{part:costs} (Sections~\ref{robustprice}--\ref{infinite}) constructs simultaneous
arithmetic volumes and a degree with the graph inequalities
under the same comparison \eqref{twopublic}.
Part~\ref{part:slopes} (Sections~\ref{jointselect}--\ref{scaledlimits}) then gives
the joint arithmetic model of Theorem~\ref{chargedmodel}
and its rescaled limits in Theorem~\ref{scaledworld}.
Part~\ref{part:faithful} (Sections~\ref{localrank}--\ref{faithful}) constructs reductions,
proves separation and gives the family in
Theorem~\ref{faithfulfamily}. Part~\ref{part:growth} (Sections~\ref{geometry}--\ref{presentations})
derives a translation action, growth and section formulas.
Part~\ref{part:orders} (Sections~\ref{probeevaluation}--\ref{widthproof}) constructs
local orders and evaluations, and identifies the prime periods.
Part~\ref{part:heights} (Sections~\ref{orderproof}--\ref{localproof}) compares the depths,
constructs the tests and proves the uniform height and crossing
bounds. The final subsection of Section~\ref{localproof} proves
Theorem~\ref{targetactual}. The appendices, Part~\ref{part:appendix}, give the
rational tensor argument in full.

\proofstep{Acknowledgments}
The proof strategies in this paper are due to the anonymous
author {\it constantterm} \cite{CT}.
In view of the bearing of these statements on the Langlands
program, we anticipate that shorter and more streamlined proofs will follow.
This paper is intended to provide a readable account of these proofs
to facilitate examination and verification by experts.
OpenAI Codex and Anthropic Claude assisted with drafting, checking
references, reasoning, and auditing.

\section{Notation and preliminaries}\label{notation}
\sectionopening{In this section, we fix the notation for characters of $C_F$, prime counts and $L$-functions, and recall the adelic and analytic facts used throughout.}

\subsection{Characters, prime counts and the two tests}\label{notation:tests}
\sectionopening{In this subsection, we define the counts $P_f$ and $A_\eta(j)$ and the conditions $\Zt_\chi(\theta)$, $\Wt_F(\theta)$ and $\St_\eta(\theta)$ compared in Theorem~\ref{main}.}
Let $F$ be a number field, $d=[F:\Q]$, and
\[
 C_F=\A_F^\times/F^\times,\qquad t(u)=-\log|u|_{\A_F},\qquad H_F=\ker t,\qquad u=r(t)k\ \ (k\in H_F),
\]
where $r(t)$ is $e^{-t/d}$ at the infinite places and $1$ at the finite places; $du=dt\,dk$ with $\int_{H_F}dk=1$. A \emph{character} is a continuous homomorphism $\chi:C_F\to\{|z|=1\}$ (the idelic form of Hecke's characters \cite{Hecke}); uniquely
\[
 \chi(r(t)k)=e^{i\tau t}\eta(k),\qquad \tau\in\R,\quad \eta\in\widehat H_F,
\]
and $\eta$ also denotes its extension trivial on $r(\R)$. For each finite prime $\pp$ fix a uniformizer and let $u_\pp\in C_F$ be the class of the id\`ele equal to it at $\pp$ and to $1$ elsewhere (also at ramified $\pp$; fixed once for the count $P_f$ below). Put
\[
 q_\pp=\N\pp,\qquad \ell_\pp=\log q_\pp=t(u_\pp),\qquad k_\pp=u_\pp r(-\ell_\pp)\in H_F,
\]
and let $\PP_F$ be the set of primes of degree one. With $\ff_\chi$ the finite conductor, for $\RR s>1$
\[
 L(s,\chi)=\prod_{\pp\nmid\ff_\chi}(1-\chi(u_\pp)q_\pp^{-s})^{-1}=L(s-i\tau,\eta).
\]
Throughout, $\tfrac12\le\theta<1$, and
\[
 \Zt_\chi(\theta):\ L(s,\chi)\ne0\ \text{ for }\RR s>\theta,\qquad
 \Zt_F(\theta):\ \Zt_\chi(\theta)\ \text{ for all }\chi.
\]

\proofstep{The upper bound $\Wt_F(\theta)$} For every $\chi$ and $\ep>0$ there are a continuous $f\ge0$, $f\ne0$, of compact support with
\[
 f(u)\ne0\ \Longrightarrow\ |t(u)|<\ep,\ \ |\chi(u)-1|<\ep,
\]
and $C,y_0$ such that for all $z\in C_F$ with $y=t(z)\ge y_0$
\begin{equation}\label{W}
 P_f(z):=\sum_{\pp\in\PP_F}\ell_\pp f(u_\pp z^{-1})
 \ \le\ e^y M_f+C e^{\theta y},\qquad
 M_f=\int_{C_F}e^{t(u)}f(u)\dd u .
\end{equation}
The sum is locally finite; $f$ may depend on $(\chi,\ep)$ but $C$ is uniform in $z$, in particular in its compact coordinate (essential in the proof). No smoothness of $f$ and no lower bound are required.

\proofstep{The lower bound $\St_\eta(\theta)$} For $x\in\R$ and $j\ge1$ let
\begin{align}
 h(x)&=\frac1{\sqrt{2\pi}}\int_{\R}e^{-\cosh v}e^{-ivx}\dd v,
 &W(x)&=h(x)^2,\quad B=\int_{\R} e^x W(x)\dd x,\label{kernel}\\
 y_j&>1,\quad y_j\log y_j=j,
 &X_j&=e^{y_j},\quad \delta_\eta=\one_{\eta=1},\notag
\end{align}
\begin{equation}\label{Pj}
 A_\eta(j)=
 \sum_{\substack{\pp\in\PP_F,\ \pp\nmid\ff_\eta\\
                  X_j^{1/2}\le q_\pp\le X_j^{3/2}}}
       \ell_\pp\,\RR\eta(k_\pp)\, W(\ell_\pp-y_j)\in\R\quad\text{(a finite sum)}.
\end{equation}
$\St_\eta(\theta)$ is the existence of $C_\eta$ with
\begin{equation}\label{S}
       A_\eta(j)\ \ge\ \delta_\eta B X_j-C_\eta X_j^\theta
       \qquad (j\gg1).
\end{equation}
In \eqref{S} one takes a single real part, with no phase chosen after seeing the sum.

\subsection{Characters, completions and poles}\label{dict}
\sectionopening{In this subsection, we recall the adelic facts used later, verify the uniform bound for compact representatives, and relate characters of $C_F$ to ideal characters and their completed $L$-functions.}

Take the usual absolute value at a real place, its square at a
complex place, and $|\varpi_\pp|_\pp=q_\pp^{-1}$; these give the
product formula \cite[Thm.~7.15, PDF p.~114]{ANT} and
the splitting above. $H_F$ is compact
\cite[Prop.~6.2.8]{Ked}. With the restricted product topology the
id\`eles form a locally compact group in which $F^\times$
is discrete and closed \cite[Ch.~V, \S4, especially 4.1--4.2,
PDF pp.~178--180]{CFT}. Haar measure on this locally compact
abelian group and on its quotients by closed subgroups exists,
is unique up to scale and is regular \cite[Defs.~2.7, 2.12 and Thm.~2.13,
pp.~7--8]{Poonen}. If $A\subset K$ is measurable and $K$
is compact, outer regularity applied to $K\setminus A$
gives an open $V\supset K\setminus A$ with arbitrarily
small excess measure, and then $K\setminus V\subset A$ is compact,
losing at most that excess. The same argument
applies to the completed measure, using a Borel
superset of the same measure.
The adelic groups here are second countable (countably many places,
countable local bases), and so are their quotients, quotient maps
being open.
Unique ideal factorization, the
degree formula $\sum_{\pp\mid p}e_\pp f_\pp=d$ and finiteness of
ramification are \cite[Thms.~3.7, 3.29, 3.34, 3.35]{ANT};
they apply since $\OO_F$ is the integral closure of $\Z$ in
the finite separable extension $F/\Q$. In particular $\OO_F$ is a
finite torsion-free module over the principal ideal domain
$\Z$, hence free as required in Theorem~3.35
\cite[Prop.~2.29, p.~35]{ANT}.

\proofstep{Compact representatives}
We verify directly the uniform bound behind
\cite[Prop.~6.2.8]{Ked}, used also in Section~\ref{ordinarybox}.
Let $F_\infty=\prod_{v\mid\infty}F_v$ and let $c_F$ be the covolume
of $\OO_F$ in this real vector space. For an id\`ele $x$ with $|x|=1$ put
\[
 \mathfrak b=\prod_\pp\pp^{-\operatorname{ord}_\pp x_\pp}.
\]
By \cite[Prop.~4.26]{ANT} (clearing the denominator
of $\mathfrak b$ by a rational integer) and the real determinant of
complex multiplication, the lattice $x_\infty\mathfrak b$ has covolume
\[
 c_F\N\mathfrak b\prod_{v\mid\infty}|x_v|_v=c_F .
\]

Fix a box in $F_\infty$ of volume $>c_F$.
Two of its points differ by a nonzero element of that
lattice, since translating its pieces into a fundamental
parallelepiped forces an overlap of positive volume.
Hence, for a suitable fixed $C>1$, some $a\in\mathfrak b\setminus\{0\}$ gives
every infinite component of $ax$ ordinary modulus $\le C$, while the finite
components of $ax$ are integral. Since
$|ax|=1$, every normalized local modulus is $\ge C^{-d}$; in particular
$(ax)_\pp\in\OO_\pp^\times$ whenever $q_\pp>C^d$, and the remaining
components range over compact annuli. The closed norm-one part of this
compact product maps onto $H_F$. Its map to the ideal class group
is continuous and onto, since a change at infinity gives
any ideal representative modulus one; as the target
is discrete, the class group is finite
\cite[Cor.~6.2.9]{Ked}.

\subsubsection{The ideal description}
\sectionopening{In this subsection, we show in Proposition~\ref{dictionary} that ideal characters satisfying \eqref{principal} correspond to characters of $C_F$, with the conductor as the primitive modulus.}
Fix an embedding $\sigma_v$ at each $v\mid\infty$ and put
$|x|_v^{\rm ord}=|\sigma_v(x)|$.
An ideal character of modulus $\mm\ne0$ is a completely multiplicative
$\psi$ on nonzero integral ideals with $\psi(\aaid)=0$ if
$(\aaid,\mm)\ne1$ and $|\psi(\aaid)|=1$ if $(\aaid,\mm)=1$, such that for
some $t_v\in\R$, $n_v\in\Z$ and all integral $a\ne0$ with $a\equiv1\bmod\mm$,
\begin{equation}\label{principal}
 \psi((a))=P(a):=\prod_{v\mid\infty}
 |\sigma_v(a)|^{it_v}
 \left(\frac{\sigma_v(a)}{|\sigma_v(a)|}\right)^{n_v}.
\end{equation}
At real places only $n_v\bmod2$ matters. The modulus can exceed the
conductor. Extend $\psi$ by division to fractional ideals prime
to $\mm$.

\begin{proposition}\label{dictionary}
Such a $\psi$ determines a unique character $\chi$ of $C_F$ with
$\chi(u_\pp)=\psi(\pp)$ for every $\pp\nmid\mm$ and every uniformizer
$u_\pp$; its infinite component is $P^{-1}$. Conversely, every
$\chi$ gives such data at its conductor, and these data induce all
its ideal descriptions. At a complex place, $n_v=0$
$\iff$ $\chi_v|_{\{|z|=1\}}=1$.
\end{proposition}
\begin{proof}
By continuity an open subgroup of the finite integral units lies in the
kernel, since an open arc about $1$ of length $<\pi$ contains
no nontrivial subgroup. At each finite $v$ let $m_v\ge0$ be least
with the local character trivial on $1+\pp_v^{m_v}$ (with
$1+\pp_v^0:=\OO_v^\times$). Thus $\ff_\chi=\prod\pp_v^{m_v}$
is finite. Characters at infinity are as in \eqref{principal}, with
inverse sign for $\chi$, by the characters of $\R$ and the circle
\cite[Cor.~4.15]{Poonen}. Triviality on $F^\times$ gives
\eqref{principal} for $\ff_\chi\mid\mm$.

Conversely, \eqref{principal} holds also for $a\in F^\times$
congruent to $1$ locally at $\mm$ to the prescribed orders: the
denominator ideal $\{b\in\OO_F:ba\in\OO_F\}$ is prime to $\mm$, so
choose a nonzero $b$ in it with $b\equiv1\bmod\mm$ and divide
the identities for $ba$ and $b$. For $x\in\A_F^\times$ choose
$a\in F^\times$ with $ax\equiv1\bmod\mm$ at the places over $\mm$,
by weak approximation \cite[Thm.~7.20]{ANT} at finitely many
inequivalent places, and put
\[
 \chi(x)=P((ax)_\infty)^{-1}\,
          \psi\left(\prod_{\pp\nmid\mm}
                         \pp^{\operatorname{ord}_\pp(ax_\pp)}\right).
\]
Changing $a$ multiplies the two factors by inverse quantities;
multiplying choices gives multiplicativity. The formula is trivial
on principal id\`eles, continuous on the open subgroup where $a=1$
works and hence everywhere, and has the required local values.
Taking $a=1$ on the local congruence subgroups shows that the
finite conductor divides $\mm$.

Uniqueness: the quotient of two candidates is trivial on $F_\pp^\times$
for $\pp\nmid\mm$ (ratios of uniformizers and their powers), hence on the
corresponding restricted product by continuity. By the same approximation
theorem the diagonal $F^\times$ is dense in the product over the remaining
finitely many places, including infinity, so the quotient is trivial.
Thus the conductor divides every possible modulus and gives the
unique primitive ideal character. The last assertion follows by
restricting $P^{-1}$ to $|z|=1$.
\end{proof}

If $\psi(\aaid)=(\N\aaid)^a$ for $(\aaid,\mm)=1$, absolute values at
one such prime force $\RR a=0$, and for $a=i\tau$ the proposition gives
$\chi=e^{i\tau t}$. In particular a radial character may have
nonparallel real parameters $t_v$ and need not be a norm power.

\subsubsection{Analytic normalization}
\sectionopening{In this subsection, we normalize the completed functions $\Lambda(s,\chi)$, $E(s,\chi)$ and $\Xi(s,\chi)$, and record their continuation, poles and functional equation.}
Set $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$,
$\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$, $Q_\chi=|D_F|\N\ff_\chi$, and
$b_v\equiv n_v\bmod 2$, $b_v\in\{0,1\}$, at real $v$. Put
\begin{align}
 G_\chi(s)&=\prod_{v\ {\rm real}}\Gamma_\R(s+b_v-it_v)
     \prod_{v\ {\rm complex}}\Gamma_\C(s+ (|n_v|-it_v)/2),\notag\\
 \Lambda(s,\chi)&= Q_\chi^{s/2}G_\chi(s)L(s,\chi),\\
 E(s,\chi)&=(s-1-i\tau)^{\delta_\eta}L(s,\chi),\qquad
 \Xi(s,\chi)=(s-i\tau)^{\delta_\eta}(s-1-i\tau)^{\delta_\eta}
                 \Lambda(s,\chi).\notag
\end{align}
Tate's theorem for $\chi|\cdot|_{\A_F}^{s}$ gives meromorphic
continuation, the completed function having simple poles only for
$\eta=1$, at $i\tau$ and $1+i\tau$ \cite{TateThesis}, \cite[Thms.~5.16 and 5.22]{Poonen}.
Both poles then occur, by the
nonzero residues of the zeta integral for a positive Gaussian times
$\bigotimes_{v\nmid\infty}\one_{\OO_v}$.
Hence $E$ and $\Xi$ are entire, since $1/\Gamma$ is entire with simple
zeros at $\Z_{\le0}$ \cite[\S5.2(i)]{DLMF}. For $\eta=1$, with $r_1,r_2$
the numbers of real and complex places, $1/G_\chi$ has a zero of order
$r_1+r_2$ at $s=i\tau$ and $\Lambda$ a simple pole there, so
$\operatorname{ord}_{s=i\tau}L(s,\chi)=r_1+r_2-1$ (order zero
meaning a nonzero regular value).
For the precise conductor factor use \cite[\S\S2.2--2.4, preprint pp.~4--6]{MP}
first for $\eta$, which is trivial on the embedded positive reals.
With $d_v=1,2$ at real and complex places,
evaluation on $r(t)$ gives
\[
 \tau=d^{-1}\sum_v t_v(\chi),\qquad t_v(\eta)=t_v(\chi)-d_v\tau .
\]
The local imaginary shifts there are
$-t_v(\eta)$ at real and $-t_v(\eta)/2$
at complex places (the $1/2$ coming from the squared norm), with
angular index $-n_v$ modulo parity at real places. Twisting back gives
\[
 \Lambda(s,\chi)=Q_\chi^{i\tau/2}\Lambda(s-i\tau,\eta),
 \qquad \Xi(s,\chi)=\epsilon_\chi
             \overline{\Xi(1-\bar s,\chi)},\quad |\epsilon_\chi|=1 ,
\]
where conjugating the Euler and gamma factors replaces a character
by its inverse, and the two linear factors in $\Xi$ contribute two minus
signs under reflection. For an imprimitive description the finite
part is multiplied by
\begin{equation}\label{omitted}
       \prod_{\pp\mid\mm,\ \pp\nmid\ff_\chi}
                (1-\chi(u_\pp)q_\pp^{-s}),
\end{equation}
whose zeros lie on $\RR s=0$. We complete the primitive function.

\section{Outlines of proofs}\label{outline}
\sectionopening{In this section, we outline the logical structure of the proof of Theorem~\ref{targetactual}, the uses of prime distribution, the order of quantifiers and the origin of the exponent $\tfrac12$.}

\subsection{Logical order}\label{finiteinput}
\sectionopening{In this subsection, we give the chain of implications from \eqref{twopublic} to Theorem~\ref{targetactual} through Theorems~\ref{chargedmodel} and~\ref{faithfulfamily}, and describe the finite input \eqref{twopublic}.}
The proof of Theorem~\ref{targetactual} is the chain
\[
 \eqref{twopublic}\ \Longrightarrow\ \text{Thm.~\ref{chargedmodel}}
 \ \Longrightarrow\ \text{Thm.~\ref{faithfulfamily}}
 \ \Longrightarrow\ \Wt_F(\tfrac12)\text{ for all }F
 \ \Longrightarrow\ \Zt_F(\tfrac12)\text{ for all }F,
\]
the last step being Sections~\ref{landau}--\ref{cyclic}, invoked only after \eqref{W} with $\theta=\tfrac12$ is proved over every field. Thus Theorem~\ref{targetactual} is conditional on \eqref{twopublic}. The estimates of Sections~\ref{reverse}--\ref{sample} that assume a zero-free half-plane inside the strip are used only after $\Zt_F(\tfrac12)$ is proved; before that, only their unconditional parts enter (Lemma~\ref{qual}).

\proofstep{The finite input} \eqref{twopublic} is Theorem~\ref{wr:target}, with the same coordinates, norms and two errors; Appendices~\ref{wr:wirestart}--\ref{wr:transfer} give its proposed derivation; to check it, read them before Section~\ref{exactcost}. Outline: if no rational modular point gives a strict quartet, all finite metrics involved are tree metrics; the resulting transformations, applied twice to a verification problem, contradict an integer determinant bound. The strict quartet then realizes the planar configurations and passes to rational restrictions. The construction works over $\Q$; no pre-existing quantitative crossing bound is invoked. A related finite obstruction appears in Liu's exposition \cite[Thm.~91.2]{LiuCross}, credited there to Alp\"oge, Anonymous and Claude; its quantitative conclusion is not a premise. The main text can be read with \eqref{twopublic} as the sole tensor input.

\subsection{Uses of prime distribution}
\sectionopening{In this subsection, we distinguish the qualitative prime input of Lemma~\ref{qual} from the quantitative bound \eqref{W} that the conditional construction is meant to provide.}
\begin{enumerate}
\item Lemma~\ref{qual}: for fixed continuous $g$ of compact support,
\[
 \sum_{\pp\in\PP_F}\frac{\ell_\pp}{q_\pp}g(u_\pp z^{-1})=\int_{C_F}g+o(1)\qquad(t(z)\to\infty).
\]
Its proof uses continuation and nonvanishing on $\RR s=1$, proved in Lemma~\ref{edges} from the Euler product, the pole theorem and positivity. The window $g$ is fixed before $t(z)\to\infty$; this suffices for invariance of the rank distance under translation and averages over prime windows.
\item The bound \eqref{W}, with exact leading constant and quantitative error. Its deduction starts with the finite comparison of Section~\ref{robustprice}, which gives a lower bound for the cost of exchanging two tensor indices even when identities are tested only by integral linear forms of bounded size. This bound survives passage to the simultaneous arithmetic degree of Theorem~\ref{chargedmodel}, which controls specialization at finite primes and yields the family of Theorem~\ref{faithfulfamily}. The data of Proposition~\ref{probeexistence} are constructed inside the system of Theorem~\ref{coordinateproof}, so evaluations and the subspaces counting their conditions lie in one system.
\end{enumerate}

\subsection{Order of quantifiers}
\sectionopening{In this subsection, we list, for the main estimates, which data are fixed before each limiting passage.}
In each row the middle column is fixed before the passage in the last column.
\begin{center}
\small
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.205\linewidth}*{2}{>{\raggedright\arraybackslash}X}@{}}
\toprule
Estimate & Data fixed first & Subsequent passage\\
\midrule
Tested swap\newline Proposition~\ref{testlower} &
An admissible price and a growth exponent for the local
tables and auxiliary dimensions. &
Choose the congruence precision and test height. Let the
power grow before the precision grows and the tolerance
decreases.\\
Prime returns\newline Theorem~\ref{primeperiods} &
A quotient, an orbit and the countable data of Proposition~\ref{probeexistence}. &
For each tolerance the exceptional prime set in
\eqref{actualpower} works for every point and every
positive power.\\
Graph height\newline \eqref{graphheight} &
The family and the range of admissible levels in the
construction of the profiles. &
The same quadratic error coefficient works for all widths,
positive scales and translates.\\
Crossing bound\newline Proposition~\ref{geo} &
The localized profile and its height and intersection
constants. &
Sum the conditions on a finite set of periods first. Choose
$h=X^{-1/2}$ after obtaining \eqref{unoptimized}.\\
\bottomrule
\end{tabularx}
\end{center}
The test $f$ in \eqref{W} may depend on $(F,\chi,\ep)$; once fixed, $f$ and $C$ are independent of $z$.

\subsection{The exponent \texorpdfstring{$\tfrac12$}{1/2}}
\sectionopening{In this subsection, we explain how the height bound and the reduced distances at prime powers combine to give the error exponent $\tfrac12$ in \eqref{W}.}
Let $Z$ be a quotient of $C_F$ through which $\chi$ and $t$ factor, $E=e^t$, and $A(z)$ the family of subspaces with height $H$ and reduced distances $d_{\pp,b}$ at depth $b$. Then \eqref{actualheight}--\eqref{actualpower} give
\[
 H(A(z))\ll E(z),\qquad
 d_{\pp,hE(z)\ell_\pp}(A(z(p^*)^j),A(z))\ll h
\]
for all $z$ and $j\ge1$, with $\pp$ outside one finite exceptional set for fixed $h$ (independent of $z$ and $j$); here $p^*$ is the image of $u_\pp$. The first bound makes a fixed loss of rank expensive at high depth. In the second, translating by $(p^*)^{-j}$, $j\to\infty$, gives depth zero for fixed $\pp$, and as $q_\pp\to\infty$ these limits recover the rank distance for each fixed pair, by \eqref{actionzero}. We construct evaluations whose stabilizers contain the required prime classes.

A \emph{profile} is a nonnegative $\phi\in L^1(Z)$. Vanishing to depth $\phi$ defines $K_k(\phi)$ of ambient rank $k$ with
\[
 \operatorname{corank}K_k(\phi)=\min\Bigl(k,\int\phi\Bigr)\qquad\text{by }\eqref{movingrank}.
\]
Take the compactly supported area profile $\psi=\psi_{t_*}$ of \eqref{levelprofiles}, $t_1<t_*<\gamma_B$, $\mu=\int\psi$. The count needs a height bound for scaled translates of $\psi$, and must add the costs of many evaluations without spending that height more than once:
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.28\linewidth}X@{}}
\toprule
Result & Role in the count\\
\midrule
Theorem~\ref{primeperiods} &
The selected stabilizers are cyclic. The length of a
generator can be smaller than the logarithm of the prime
norm.\\[3pt]
Theorem~\ref{provedheight} &
The height of $K_k(\lambda\psi(\cdot\,z^{-1}))$ is at most
$\lambda E(z)(k\mu+C_0^2\lambda)$ for $\mu=\int\psi$.\\[3pt]
Lemma~\ref{boxconstant} &
If $a\le m$ then the local loss $\mathcal L(m,a,b)$ is at
most $Cb^2$. The constant is fixed before either side of
the rectangle is chosen.\\[3pt]
Corollary~\ref{balanceproved} &
The reflection law gives $\int E\psi=\int\psi$. Hence the
weighted mass of the test in \eqref{mass} is $\mu^2$.\\[3pt]
Proposition~\ref{bezproof} &
A single codimension bounds the sum over every finite list
of distinct selected periods, weighted by their lengths.\\
\bottomrule
\end{tabularx}
\end{center}

For $X=E(z)$ large, $\supp\psi\cap\supp\psi(\cdot\,z^{-1})=\emptyset$. At $k=1$ impose
\[
 u=\alpha\psi,\qquad w=\alpha h\psi(\cdot\,z^{-1}),\qquad \alpha^{-1}=(1+h)\mu,\qquad\text{so}\quad \int(u+w)=1.
\]
After division by $\alpha^2h$, by \eqref{unoptimized},
\begin{align*}
 \text{crossing loss per unit length in the support}&=O\bigl(h+(hX)^{-1}\bigr),\\
 \text{bound from the two heights}&=\mu^2X+O\bigl(1+h^{-1}+hX\bigr),
\end{align*}
both errors being minimized at $h=X^{-1/2}$. The first error must still be summed over primes: the length in a bounded logarithmic window is $O(X)$, and proper powers of the selected generators contribute $O(\sqrt X)$ by a covering argument. These powers are distinct from the higher terms in the logarithmic derivative of an Euler product, estimated in Section~\ref{landau}.

\subsection{Deferred hypotheses}\label{deferred}
\sectionopening{In this subsection, we list each hypothesis whose proof is deferred, with the result that proves it, so that the order of the argument can be checked.}
\begin{longtable}{@{}p{.27\textwidth}p{.42\textwidth}p{.23\textwidth}@{}}
Used in & Deferred statement & Proved in\\
\hline
\endhead
Section~\ref{intro} &
Theorem~\ref{main}: $\Zt_\chi(\theta)\Leftrightarrow\St_\eta(\theta)$,
\eqref{rate} and \eqref{equiv} &
Sections~\ref{landau}--\ref{sample}\\
Section~\ref{intro} &
Theorem~\ref{sharp}: the bound \eqref{sharpformula} and its converse &
Section~\ref{reverse}\\
Section~\ref{intro} &
Theorem~\ref{targetactual}, under \eqref{twopublic} &
Section~\ref{localproof}, last subsection\\
Theorem~\ref{exacttheorem}, Section~\ref{exactlower},
Proposition~\ref{testlower}, Section~\ref{growthstep},
Theorem~\ref{coordinateproof} &
The global input \eqref{twopublic} (exact case and two-error case),
stated in Section~\ref{robustprice}; assumed, not deferred &
Theorem~\ref{wr:target} (proposed derivation, Appendices~\ref{wr:wirestart}--\ref{wr:transfer})\\
Section~\ref{charges} &
The rank and permutation laws for all finite $I$, under the exact
case of \eqref{twopublic} &
Theorem~\ref{indthm}\\
Section~\ref{localblocks} &
Block lower bound at $q=0$: the normalization $p_0(1)=1$ &
Section~\ref{multireg}\\
Section~\ref{geometry}, \eqref{mass} &
Profiles $\psi\ge0$ in small neighbourhoods with
$\int\psi=\int E\psi=\mu>0$ &
Section~\ref{commondrift}, Corollary~\ref{balanceproved}\\
Section~\ref{exactreturn}, Lemma~\ref{approxreturn} &
Exact returns \eqref{return} for all but finitely many $\pp$ &
Theorem~\ref{primeperiods}\\
Section~\ref{actionrank}, Section~\ref{evalfibre} &
A small evaluation distance gives proximity to the stabilizer $H_v$ &
Theorem~\ref{detector}\\
Proposition~\ref{actprop} &
The action $T_y$ on the families of Section~\ref{familyclosure} &
Section~\ref{familyclosure} (same argument)\\
Section~\ref{crossing} &
Height bound \eqref{uniformheight} for $\lambda\psi(\cdot\,z^{-1})$ &
Proposition~\ref{heightproof}, Theorem~\ref{provedheight}\\
Section~\ref{crossing} &
Crossing inequality \eqref{bez} for the selected periods &
Proposition~\ref{bezproof}\\
Section~\ref{crossing} &
Kernels $K_k(\phi)$ satisfying \eqref{kernelrank} &
Theorem~\ref{allgraphs}, \eqref{graphkernel}; Theorem~\ref{movingkernels}, \eqref{movingrank}\\
Section~\ref{crossing} &
Dimension bound \eqref{globaldim} for the sections $D_n(\phi)$ &
Proposition~\ref{rankidentity}, Theorem~\ref{coordinateproof}\\
Section~\ref{sectioncomp}, Proposition~\ref{rankidentity} &
Comparisons \eqref{cutcompare}, \eqref{zeroslope} and resolution
of the required objects &
Theorem~\ref{coordinateproof} (Propositions~\ref{pointproof}, \ref{towerproof})\\
Section~\ref{towermodel} &
The stage data of Section~\ref{stage} and the coordinate identifications &
Sections~\ref{produce}--\ref{neutquot}\\
Section~\ref{sectionslice} &
The neutral interval is a lattice in $n$ section coordinates &
Section~\ref{seccoords}\\
Proposition~\ref{towerproof} &
Moving point sites to fresh sites; limiting height comparison &
Section~\ref{seccoords}, \eqref{recoverheight}\\
Section~\ref{produce} &
Growth \eqref{grow} and closure under translated rescaled limits &
Proposition~\ref{growproof}, Section~\ref{familyclosure}\\
Section~\ref{orderlaw} &
The law $\rho_x(v)$ does not depend on the choice of levels &
Remark after Theorem~\ref{lawpointwise} (Proposition~\ref{levelsexist})\\
Section~\ref{pairedheight}, Proposition~\ref{heightproof} &
The paired hypotheses: excess bound and rank bound for $\bar U$ &
Theorem~\ref{provedheight}\\
Lemma~\ref{filtrproof} &
Nested section spaces satisfying \eqref{filtration} &
Proposition~\ref{actualfiltration}\\
Appendix~\ref{wr:wirestart} &
Without a strict quartet, finite modular metrics are tree metrics
with the convexity \eqref{wr:treecat} &
Appendix~\ref{wr:ap:tree}\\
Appendices~\ref{wr:wirestart}, \ref{wr:ap:plan} &
A strict quartet \eqref{wr:strict4} exists; its absence is assumed
through Appendices~\ref{wr:ap:plan}--\ref{wr:ap:sec:end} &
Theorem~\ref{wr:quartetexists}\\
Appendix~\ref{wr:wirestart} &
A strict quartet gives all finite planar placements &
Theorem~\ref{wr:strictplane} (Appendix~\ref{wr:realgeometry})\\
Appendix~\ref{wr:ap:plan} &
Second compression of a contraction, up to the two errors &
Proposition~\ref{wr:compress}\\
Appendix~\ref{wr:ap:plan} &
The finite geometric test by telescoping on a chain of tiles &
Appendix~\ref{wr:ap:sec:routing}\\
Appendix~\ref{wr:ap:sec:routing} &
Rank bound for the term with $\sum_vB(v)<K_0-U$ &
\eqref{wr:ap:eq:cellgain}, Proposition~\ref{wr:accelerate}\\
\hline
\end{longtable}
No result in the last column depends, directly or through the results its proof cites, on the statement whose use it justifies.

\section{From the upper bound to zeros}\label{landau}
\sectionopening{In this section, we show by a positivity argument that $\Wt_F(\theta)$ gives $\Zt_F(b)$ for $\theta\le b<1$ whenever $\zeta_F$ has no real zero in $(b,1)$.}
\begin{lemma}[Positivity at a real boundary]\label{positive}
Let $\nu$ be a positive locally finite measure on $[0,\infty)$
whose Laplace transform $D(s)$ converges for $\RR s>1$ and
continues meromorphically to $\RR s>b$. If $D$ has no real pole
in $(b,\infty)$, the integral converges absolutely on $\RR s>b$;
otherwise the rightmost real pole in $(b,\infty)$, if simple, has
positive residue.
\end{lemma}
\begin{proof}
Let $c$ be the real abscissa of convergence. If $b<c<\infty$, there
is no holomorphic extension to a disk $|s-c|<r$: otherwise the
Taylor series at $u=c+r/4$ would converge at $u-r/2$, differentiation
under the integral at $u$ is justified by convergence slightly to
its left, and monotone convergence gives
\[
 \sum_{n\ge0}\frac{(r/2)^n}{n!}\int t^n e^{-ut}\dd\nu(t)
       =\int e^{-(u-r/2)t}\dd\nu(t)<\infty ,
\]
contrary to the definition of $c$. By the same domination the
integral is holomorphic on $\RR s>c$. Hence if there is a real pole in
$(b,\infty)$, the rightmost one is $c$ \cite[Ch.~II, Thm.~5b, p.~58]{Widder}, and at a simple
pole $\lim_{\sigma\downarrow c}(\sigma-c)D(\sigma)>0$.
If $c=-\infty$ the integral is entire.
\end{proof}

\begin{lemma}[Edges and reflection]\label{edges}
There are no zeros on $\RR s\ge1$. The zeros of $\Xi$ are precisely
the open-strip zeros of $L$, counted with multiplicity, and are
symmetric under $s\mapsto 1-\bar s$.
\end{lemma}
\begin{proof}
The product converges absolutely on $\RR s>1$ by the degree bound.
At a proposed zero $1+i v$ replace $\chi$ by $\xi=\chi e^{-ivt}$;
the trivial character has a pole at $1$. For $\xi^2\ne1$,
\[
 \zeta_F(\sigma)^3 |L(\sigma,\xi)|^4 |L(\sigma,\xi^2)|\ \ge\ 1
 \qquad(\sigma>1),
\]
since in the Euler logarithm each power at an unramified prime
contributes a positive multiple of $3+4\cos u+\cos(2u)=2(1+\cos u)^2$ \cite[Ch.~5]{IK},
and at a ramified prime the last factor contributes at worst $-1$
in these units. As the last factor has no pole at $1$, a zero would
force the product to tend to $0$.

For quadratic $\xi\ne1$, $\zeta_F(s)L(s,\xi)$ has local power series
$(1-z)^{-2}$, $(1-z^2)^{-1}$ or $(1-z)^{-1}$, $z=q_\pp^{-s}$; so its
Dirichlet coefficients are nonnegative and it dominates
$\zeta_F(2\sigma)$ termwise for real $\sigma>0$ wherever it converges.
A zero at $1$ would make the product entire, and Lemma~\ref{positive},
applied to the masses at logarithms of ideal norms, would force
convergence at $\sigma=1/2$, contradicting the pole of $\zeta_F$ at
$1$. The gamma factors have no zeros or poles in $\RR s>0$, and
removing the simple pole at $1+i\tau$ leaves a nonzero value.
Reflection of $\Xi$ gives the rest.
\end{proof}

Consequently
\[
 \Zt_\chi(1/2)\iff E(s,\chi)\ne0\ (\RR s>1/2)\iff
 \{\Xi(s,\chi)=0\}\subset\{\RR s=1/2\},
\]
and by \eqref{omitted} the same zero assertion holds in $\RR s>0$
for every inducing modulus.

\subsection{The prime series}
\sectionopening{In this subsection, we relate the degree-one prime series $D_\chi$ to $-L'/L(s,\chi)$ on $\RR s>1/2$ and bound the contribution of higher prime powers.}
Put $D_\chi(s)=\sum_{\pp\in\PP_F}\ell_\pp\chi(u_\pp)q_\pp^{-s}$
for $\RR s>1$ (at bad primes $D_\chi$ uses the fixed choice, while $L$
omits them). Then
\begin{equation}\label{degreeone}
 D_\chi(s)=-L'(s,\chi)/L(s,\chi)+R_\chi(s)
 \qquad(\RR s>1/2),
\end{equation}
with $R_\chi$ holomorphic: apart from finitely many first powers, the
difference consists of terms over $p$ with $f_\pp m\ge2$, where
$q_\pp=p^{f_\pp}$ and $m$ is the prime-power index, and for
$\sigma=\RR s\ge1/2+\delta$ their absolute sum is
$\le d\sum_p(\log p)p^{-2\sigma}/(1-p^{-\sigma})$, giving normal
convergence and continuation. Thus $D_\chi$ has residue $-l$ at a zero of
multiplicity $l$ and $+1$ at a pole of $L$.

For $T\ge2$,
\begin{equation}\label{powers}
 \sum_{q_\pp^m\le T}\ell_\pp\ll_F T,\qquad
 \sum_{\substack{q_\pp^m\le T\\f_\pp m\ge2}}\ell_\pp\ll_F\sqrt T .
\end{equation}
Indeed $\sum_{n<p\le2n}\log p\le\log\binom{2n}n\le2n\log2$, so
dyadic summation gives $\sum_{p\le U}\log p\ll U$; for each
$a=f_\pp m$ the weight above one $p$ is $\le d\log p$. Sum over
$2\le a\le\log_2 T$ using $\sqrt T+O(T^{1/3}\log T)\ll\sqrt T$, then
add $a=1$.

\subsection{The nonnegative difference}
\sectionopening{In this subsection, we take the Laplace transform of the nonnegative slack in \eqref{W}, prove Proposition~\ref{transfer}, and show that \eqref{W} over $\Q$ gives the classical statement \eqref{classical}.}
Take $\ep<\log2$ in \eqref{W}; its left side vanishes for $t(z)\le0$.
Since only finitely many primes occur for bounded $y$, enlarging
$C\ge0$ gives the bound for all $y\ge0$. Define
\[
 S(z)=M_f e^y+C e^{\theta y}-P_f(z)\ge0,\qquad
 F_\chi(s)=\int_{C_F} e^{s t(u)}\overline{\chi(u)}f(u)\dd u .
\]
Then $F_\chi$ is entire, $F_1(1)=M_f$, and for $\RR s>1$,
\begin{align}
 T_\chi(s)&=\int_{t(z)\ge0} e^{-s t(z)}\chi(z)S(z)\dd z \notag\\
 &=\delta_\eta\left(\frac{M_f}{s-1-i\tau}
           +\frac C{s-\theta-i\tau}\right)-F_\chi(s)D_\chi(s).
 \label{slack}
\end{align}
The first terms use that a nontrivial character of $H_F$ has mean
zero (translate its integral). For the prime term substitute
$u=u_\pp z^{-1}$; the support gives $t(z)>0$, and the absolute
integral is $\le F_1(\RR s)\sum_{\PP_F}\ell_\pp q_\pp^{-\RR s}$.
In particular the pole at $1$ cancels in $T_1$.

\begin{proposition}\label{transfer}
Suppose $\Wt_F(\theta)$ holds, $\theta\le b<1$, and $\zeta_F$
has no real zero in $(b,1)$. Then $\Zt_F(b)$ holds.
\end{proposition}
\begin{proof}
For each fixed test, $T_1$ has no real pole in $(b,\infty)$ by
\eqref{degreeone}, \eqref{slack} and Lemma~\ref{edges}, so its
integral converges on $\RR s>b$ by Lemma~\ref{positive}. The
integral for $T_\chi$ is dominated in absolute value by $T_1(\RR s)$,
so $T_\chi$ is holomorphic on $\RR s>b$.

Let $L(\rho,\chi)=0$ with $b<\RR\rho<1$. Fix $\rho$, then, by
continuity at $(t,\chi)=(0,1)$, choose $\ep$ so small that
$\RR(e^{\rho t(u)}\overline{\chi(u)})>1/2$ wherever the test is nonzero.
As Haar measure is positive on nonempty open sets, $\int f>0$, so
$\RR F_\chi(\rho)>0$. The right side of \eqref{slack} has residue
$\operatorname{ord}_{\rho} L(s,\chi)\, F_\chi(\rho)\ne0$, a contradiction.
\end{proof}

\proofstep{The classical statement}
Over $\Q$ the ideals are $n\Z$ ($n\ge1$) of norm $n$, so the trivial
Euler product continues to $\zeta(s)$. For $0<\sigma<1$,
\[
 (1-2^{1-\sigma})\zeta(\sigma)=
 \sum_{m\ge1}\bigl((2m-1)^{-\sigma}-(2m)^{-\sigma}\bigr)>0,
\]
since the paired terms are integrals of $s x^{-s-1}$, so the series converges
locally uniformly in $\RR s>0$ and the identity follows by continuation. Thus $\zeta(\sigma)<0$, and by the
preceding proof \eqref{W} over $\Q$ with $\chi=1$, for arbitrarily
small $\ep$, already implies the right-hand zero bound for $\zeta$.
At $\theta=1/2$ reflection gives exactly
\begin{equation}\label{classical}
 \zeta(s)=0,\quad s\ne1,\quad s\notin\{-2,-4,-6,\ldots\}
             \quad\Longrightarrow\quad \RR s=1/2,
\end{equation}
since the simple poles of $\Gamma_\R$ at $-2,-4,\ldots$ give the
trivial zeros, while at $0$ the factor $s$ in $\Xi$ cancels the gamma
pole and $\Xi(0)\ne0$. For \emph{all} characters of $\Q$ we use
$\Wt_\Q(\theta)$ with their own tests.

\section{Eliminating real zeros over subfields}\label{cyclic}
\sectionopening{In this section, we use upper bounds over the fixed fields of maximal cyclic subgroups to exclude real zeros in $(\theta,1)$ of the Dedekind zeta functions of intermediate fields, proving the forward implication of \eqref{equiv}.}
A real zero of $\zeta_F$ in $(\theta,1)$ gives a \emph{positive}
residue in $T_1$, so positivity at $F$ alone does not give the
premise of Proposition~\ref{transfer}. We use upper bounds over
finitely many related fields and only abelian reciprocity.

Let $E/\Q$ be finite Galois with group $G$. For unramified rational
$p$ fix a prime of $E$ above it and let $g_p\in G$ be the
arithmetic Frobenius of that prime. For $g\in G$ let
\[
 d_g(p)=\#\{x\in G:x^{-1}g_p x=g\},\qquad
 D_g^*(s)=\sum_{p\ {\rm unramified}}d_g(p)(\log p)p^{-s}.
\]
For $H\le G$ put $K=E^H$. The primes of $K$ of degree one over $p$
correspond to the cosets $xH\in G/H$ fixed by $g_p$: the chosen prime
of $E$ over $p$ has decomposition group $\langle g_p\rangle$ and
trivial inertia, restricting its $x^{-1}$-translate to $K$ identifies
the primes with $\langle g_p\rangle\backslash G/H$, and the residue
degree is $[\langle g_p\rangle:\langle g_p\rangle\cap xHx^{-1}]$ by
the tower formula
\cite[Props.~8.10, 8.13(a), \S\S8.14--8.15, pp.~139--142]{ANT}.
Consequently
\begin{equation}\label{cosets}
       \sum_{g\in H} D_g^*(s)=|H|D_{1,K}(s)
                +\text{a finite Dirichlet polynomial},
\end{equation}
where $D_{1,K}$ denotes the trivial series of $K$.

\begin{proposition}\label{real}
For a representative $H$ of each conjugacy class of maximal
cyclic subgroups of $G$ put $K_H=E^H$, and suppose
$\Wt_{K_H}(\theta)$ holds for these fields (it suffices to have
\eqref{W} for one test for each $H$, supported in the kernel of
reciprocity to $H$). Then for every intermediate field $K$,
$\zeta_K$ has no real zero in $(\theta,1)$.
\end{proposition}
\begin{proof}
For each conjugacy class $C$ of elements choose $H$ as above and
$g\in H\cap C$ (enlarge a cyclic subgroup and conjugate). Write
\[
 a_C=|C|/|G|=|Z_G(g)|^{-1},\qquad n=|H|.
\]
The surjective reciprocity map $\pi_H:C_{K_H}\to H$ sends a
uniformizer at an unramified place to arithmetic Frobenius
\cite[Ch.~V, Prop.~5.2, Thm.~5.3, Summary~5.10(b), pp.~178--181]{CFT}.
It kills the connected real factor, so it is onto on the compact
factor. Compose it with a faithful unitary character of $H$, take the
tolerance so small that the test $f_H$ is supported in $\ker\pi_H$,
and normalize $M_{f_H}=1$ (including $H=1$, with the trivial
character).

Let $w_H(t)=\int f_H(r(t)k)\dd k$. At $z=r(y)k$ integrate
\eqref{W} over the coset $\pi_H(k)=g$ with probability measure
$n\dd k$. Since the integrand vanishes outside that coset, a prime
with label $g$ contributes $n\ell_\pp w_H(\ell_\pp-y)$ and other
primes contribute $0$. By positivity omit the rational primes
ramified in $E$. Over unramified $p$ there are $d_g(p)/n$ qualifying
degree-one primes: a solution of $x^{-1}g_px=g$ gives a fixed coset
$xH$, all of whose representatives give the same element as $H$ is
abelian, and $d_g(p)=|Z_G(g)|\one_{g_p\in C}$. Hence
\[
 \sum_{g_p\in C}(\log p)\,w_H(\log p-y)
             \le a_C e^y+O(e^{\theta y})
\]
(all such sums over unramified rational primes).

Let $w=*_{H}w_H$, one factor per chosen subgroup. For each $C$
integrate its last inequality at $y+t$ against the convolution of the
other factors at $t$ (the unit point mass if there are none). As the
profiles are compactly supported with $\int e^t w_H(t)\dd t=1$, the
main coefficient is unchanged and the estimate holds uniformly for
large $y$. After increasing a common constant $B_0$ on a bounded
initial range, the functions
\[
 V_C(y)=a_C(e^y+B_0 e^{\theta y})
       -\sum_{g_p\in C}(\log p)\,w(\log p-y)
\]
are nonnegative on $y\ge0$.

Their sum has Laplace transform, initially for $\RR s>1$,
\[
 \frac1{s-1}+\frac{B_0}{s-\theta}
              -\widehat w(s)D_{1,\Q}(s)+\text{an entire function},
 \qquad \widehat w(s)=\int_\R e^{st}w(t)\dd t,
\]
since $\sum_C a_C=1$, the omitted primes are finitely many, and
negative translates of the prime sum involve finitely many primes on
a bounded interval. The pole at $1$ cancels, and by \eqref{degreeone}
and the alternating series above there is no real pole in
$(\theta,\infty)$. Lemma~\ref{positive} gives absolute convergence on
$\RR s>\theta$ for the sum, hence for each nonnegative summand.

By the same computation and $d_g(p)=a_C^{-1}\one_{g_p\in C}$, the
transform for $C$ continues $\widehat w(s)D_g^*(s)$ meromorphically to
$\RR s>\theta$ with at most a pole at $1$. As $\widehat w(\sigma)>0$
for real $\sigma$, $D_g^*$ is regular on $(\theta,1)$ for all
representatives $g$ of all classes, hence by \eqref{cosets} so is every
$D_{1,K}$. A real zero of $\zeta_K$ there would give a negative
residue by \eqref{degreeone}, a contradiction.
\end{proof}

Taking $E$ a normal closure of $F$ and applying
Proposition~\ref{transfer} proves the forward implication of
\eqref{equiv}, with no holomorphy of nonabelian Artin $L$-functions
used.

\section{Recovering prime estimates from zeros}\label{reverse}
\sectionopening{In this section, we prove the converse implication of \eqref{equiv} and Theorem~\ref{sharp} by an explicit formula \cite{Weil52} with uniformity in the character.}
 For $\eta\in\widehat H_F$
use the parameters of its extension trivial on $r(\R)$ and set
\[
 A=3+\sum_{v\mid\infty}(|t_v|+|n_v|),\qquad
 \QQ_\eta=Q_\eta A,\qquad M(T)=\log(\QQ_\eta(3+|T|)).
\]
Use parity representatives at real places; constants in this section
may depend on $F,\theta$.

\begin{lemma}[Local logarithmic derivative]\label{logder}
Let $P(s)=(s-1)^{\delta_\eta} L(s,\eta)$. Then $P$ has $O_F(M(T))$
zeros (with multiplicity) in $|s-2-iT|\le3$, and for $|s-2-iT|\le5/2$
away from zeros,
\begin{equation}\label{partial}
 \frac{P'}P(s)=
 \sum_{|\rho-2-iT|\le3}\frac1{s-\rho}+O_F(M(T)).
\end{equation}
\end{lemma}
\begin{proof}
First, for fixed $\eta$ the pole-cleared completion grows at most
polynomially in a fixed vertical strip. For this take the local tests
of \cite[proof of Lemma~4.20, pp.~21--24, and proof of
Thm.~5.22]{Poonen}: at an unramified finite place the integral-ball
indicator gives the local Euler factor (unit volume normalized to
one), at a ramified place the indicator of $1+\pp^{m_\pp}$ gives a
nonzero constant, and at infinity the Gaussian times the monomial
canceling the angular character gives the gamma integral up to
constants. Hence the global zeta integral is a nonzero constant times
$G_\eta(s)L(s,\eta)$. Its splitting at norm one
\cite[proof of Thm.~5.16, pp.~36--37]{Poonen} gives two integrals over
norms $\ge1$, one with the Fourier-transformed test and exponent
$1-s$, plus the two possible polar fractions. The integrals are
bounded in every closed strip by absolute convergence at a real
exponent exceeding $1$ and both upper real exponents in the strip;
multiplying by the pole factors and $Q_\eta^{s/2}$ proves the claim.
By Stirling's formula \cite[(5.11.1)]{DLMF}, since the gamma arguments
at large height stay in a sector bounded away from $(-\infty,0]$,
$P(s)$ grows at most exponentially in $|\II s|$ on this strip for
fixed $\eta$.

For uniformity use the lines $\sigma=-3/2$ and $\sigma=11/2$. On the
left, the functional equation compares $L(s,\eta)$ with
$L(1-s,\bar\eta)$ in the region of absolute convergence; as
$1-\bar s=s+4$ there, the gamma ratio has modulus
$|G_\eta(s+4)/G_\eta(s)|=O_F((A+|\II s|)^{2d})$ by the recurrence
\cite[(5.5.1)]{DLMF} (and by limits at gamma poles), and the
conductor contributes $Q_\eta^2$. On the right the Euler product is
$\le\zeta_F(11/2)$. Apply the maximum principle on rectangles to
\[
       Q_\eta^{-2}P(s)(s+A)^{-2d-1}\exp(\delta s^2),
       \qquad 0<\delta<1.
\]
For fixed $\eta,\delta$ the horizontal sides vanish as their heights
tend to $\infty$; the bounds on the vertical sides are uniform since
$|s+A|\gg A+|\II s|$ there. Letting $\delta\downarrow0$,
\[
 \max_{|s-s_0|\le R}|P(s)|\le\exp(O_F(M(T))),\qquad
 R=13/4,\ s_0=2+iT,
\]
while $|P(s_0)|\ge1/\zeta_F(2)$ by the Euler product.

For each zero $s_0+a$ with $|a|\le3$ remove a factor
$B_a(z)=R(z-a)/(R^2-\bar a z)$ from $P(s_0+z)$. The quotient $G$
has the same boundary modulus on $|z|=R$ and
$|G(0)|\ge |P(s_0)|(R/3)^N$ for $N$ removed factors; the maximum
principle proves the count \cite[Ch.~5]{IK}. In $|z|<3$ the analytic logarithm $g=\log(G/G(0))$ with
$g(0)=0$ has $\RR g\le U$ for $U\asymp_F M(T)$ large enough. Schwarz's
lemma applied to
$g/(2U-g)$ gives $|g|=O(U)$ on $|z|\le11/4$, so Cauchy's formula
gives $|g'|=O(U)$ on $|z|\le5/2$. Since
$B_a'/B_a=(z-a)^{-1}+\bar a/(R^2-\bar a z)$ and the second term
is uniformly bounded there, \eqref{partial} follows.
\end{proof}

\subsection{A contour estimate}
\sectionopening{In this subsection, we derive the explicit formula \eqref{explicit} under $\Zt_\eta(\theta)$, bound its zero sum and vertical integral, and deduce the smoothed prime estimate \eqref{smooth}.}
Suppose $\Zt_\eta(\theta)$; then the strip zeros lie in
$1-\theta\le\RR s\le\theta$. Put $a=(1-\theta)/2$. By
Lemma~\ref{logder}, $|L'/L(s,\eta)|\ll M(\II s)$ on $\RR s=a$, since
zeros with $\RR\rho\le0$ are also at distance $\ge a$. Each unit
interval $[T_0,T_0+1]$ of large $|T_0|$ contains a height $T$ with
$|L'/L|\ll M(T)^2$ on $a\le\RR s\le 2$: the zeros with real part
$\ge-1/2$ within horizontal distance $3$ of $2+iT$ and vertical
distance $3$ of the interval lie in boundedly many disks as in
Lemma~\ref{logder}, zeros farther left are harmless, and deleting
intervals of radius $c/M(T_0)$ about their ordinates leaves such a
height for small fixed $c$ (the logarithms on the interval are
comparable).

For a smooth $g$ put $\mell g(s)=\int_{\R}e^{su}g(u)\dd u$.
Let $g$ be compactly supported, or satisfy
$g,g',g''=O(e^{-(2+\delta)|u|})$ for some $\delta>0$. Then $\mell g$
is analytic near $a\le\RR s\le2$ and $O_g((1+|\II s|)^{-2})$ there by
integration by parts. Fourier inversion of $e^{2u}g(u)$
\cite[(1.14.4)]{DLMF} and absolute convergence give, for $X\ge1$,
\begin{align}
 \sum_{\pp\nmid\ff_\eta,\ m\ge1}
  \ell_\pp\eta(u_\pp)^m g(m\ell_\pp-\log X)
   &=\frac1{2\pi i}\int_{(2)}-\frac{L'}L(s,\eta)
                              X^s\mell g(s)\dd s\notag\\
   &=\delta_\eta X\mell g(1)
      -\sum_{\rho} X^\rho\mell g(\rho)
      +\frac1{2\pi i}\int_{(a)}-\frac{L'}L(s,\eta)
                              X^s\mell g(s)\dd s .\label{explicit}
\end{align}
Here $(b)$ is the upward line $\RR s=b$, $\rho$ runs through
open-strip zeros with multiplicity, and the chosen horizontal sides
give vanishing integrals. Since each unit interval at height $T$
contains $O(M(T))$ zeros by the disk count, the last two terms are
$O_{F,\theta,g}(X^\theta\log(3\QQ_\eta))$. By \eqref{powers}, summed
over unit intervals of $m\ell_\pp-\log X$, the terms with
$f_\pp m\ge2$ cost $O_{F,g}(\sqrt X)$, and adding the ramified first
powers with arbitrary uniformizers costs $\le\|g\|_\infty\log\N\ff_\eta$.
Hence
\begin{equation}\label{smooth}
 \sum_{\pp\in\PP_F}\ell_\pp\eta(k_\pp)g(\ell_\pp-\log X)
 =\delta_\eta X\mell g(1)+
     O_{F,\theta,g}\bigl(X^\theta\log(3\QQ_\eta)\bigr).
\end{equation}

\subsection{Localizing in a prescribed character}
\sectionopening{In this subsection, we combine the estimates \eqref{smooth} for the powers $\eta^m$ into a test localized at a prescribed character, which proves the two-sided version of \eqref{W} under $\Zt_F(\theta)$ and completes \eqref{equiv}.}
Assume $\Zt_F(\theta)$. For given $e^{i\tau t}\eta$ choose smooth
$g\ge0$ with $g(0)>0$ and
$\operatorname{supp}g\subset\{|t|<\ep,\ |e^{i\tau t}-1|<\ep/2\}$,
and smooth $b\ge0$ on $\T$ with $b(1)>0$ and
$\operatorname{supp}b\subset\{|w-1|<\ep/2\}$. The compactly supported
test $f(r(t)k)=g(t)b(\eta(k))$ meets the required inequalities.
Expand $b(w)=\sum_{m\in\Z}b_m w^m$, with $b_m$ rapidly decreasing by
repeated integration by parts. The uniformly convergent series equals
$b$: the Ces\`aro means of its symmetric partial sums are
convolutions with the kernels $n^{-1}|1+w+\dots+w^{n-1}|^2\ge0$, of
integral one and tending uniformly to $0$ off every neighborhood of
$1$, so they converge to $b$ by uniform continuity.

The conductor of $\eta^m$ divides $\ff_\eta$, its archimedean
indices grow at most linearly in $|m|$, and \eqref{smooth} applies
to every $\eta^m$, whose term at $z=r(y)k$ has coefficient
$b_m\eta(k)^{-m}$. The errors are absolutely summable uniformly in
$k$, and exactly the $m$ with $\eta^m=1$ give main terms, totalling
\[
 e^y\mell g(1)\sum_{\eta^m=1}b_m
   =e^y\mell g(1)\int_{H_F} b(\eta(k))\dd k=e^yM_f .
\]
This proves the two-sided version of \eqref{W} for this test and
completes \eqref{equiv}.

\subsection{The sharp cutoff}
\sectionopening{In this subsection, we prove Theorem~\ref{sharp} by applying the contour estimate to a smooth cutoff of width $X^{-1/2}$.}
\begin{proof}[Proof of Theorem~\ref{sharp}]
First let $\chi=\eta\ne1$, $X\ge4$, $\Delta=X^{-1/2}$. Fix smooth
$0\le w\le1$ with $w=1$ on $(-\infty,0]$ and $w=0$ on $[1,\infty)$
(integrate a normalized smooth bump on $(0,1)$ from the right), and
use $g(u)=w(u/\Delta)$ in \eqref{explicit}. Although $g$ has a
constant left tail, $e^{\sigma u}g(u)$ and its first two derivatives
are integrable for $\sigma\ge a$, so the same inversion and contour
argument applies. Integrating against $g'$ and $g''$, whose
$L^1$ norms are $O(1)$ and $O(\Delta^{-1})$,
\[
 |\mell g(s)|\ll_a
       \min\bigl((1+|\II s|)^{-1},
             \Delta^{-1}(1+|\II s|)^{-2}\bigr),\qquad a\le\RR s\le2.
\]
Splitting the zero sum and the vertical integral at height
$\Delta^{-1}$ bounds their total by
$O_{F,\eta,\theta}(X^\theta\log^2 X)$, since
$\sum_{n\le V}\log(3+n)/(1+n)\ll\log^2(3+V)$ and
$\sum_{n>V}\log(3+n)/n^2\ll\log(3+V)/V$; there is no pole term.
The interval $(X,Xe^\Delta]$ contains $O(\sqrt X)$ integers, each
receiving $\le d\log(2X)$ from prime powers by the degree formula.
Removing higher powers by \eqref{powers}, the log-weighted prime sum
is $O_{F,\eta,\theta}(X^\theta\log^2 X)$.

Partial summation with $u^{i\tau}/\log u$ on $[2,X]$ gives
\eqref{sharpformula}, since its derivative is $O_\tau(1/(u\log u))$.
Conversely, if the stated bounds hold for every $\ep$, partial
summation with $(\log u)u^{-s}$, with $\ep$ less than the distance to
the boundary, shows that $\sum_\pp\chi(u_\pp)\ell_\pp q_\pp^{-s}$
converges locally uniformly on $\RR s>\theta$; higher powers give a
holomorphic correction there as in \eqref{degreeone}. Thus $-L'/L$ is
holomorphic on $\RR s>\theta$, and $L$ has no zero there.
\end{proof}

\section{A discrete test for a single character}\label{sample}
\sectionopening{In this section, we prove the discrete criterion of Theorem~\ref{main}, relating the samples $A_\eta(j)$ to the zeros of a single $L(s,\eta)$ through the weight $W$ and a quadrature formula.}
By the mean value theorem $X_{j+1}-X_j\sim X_j/\log\log X_j$, much
wider than $X^{1-c}$ for any fixed $c>0$. An analytic weight lets a
contour deformation, independent of the primes, replace a continuous
Laplace integral by samples.

\begin{lemma}[A nonnegative weight with a nonvanishing transform]\label{bessel}
The function $W$ of \eqref{kernel} is entire, $W\ge0$ on $\R$, and
for $z=x+iv$,
\begin{equation}\label{growth}
 |W(z)|\le C\exp\{-5|x|/2+2|v|\log(2+|v|)+C|v|\}.
\end{equation}
For $|\RR s|<5/2$ its transform is
\begin{equation}\label{transform}
  \mell W(s)=J(2\cos(s/2))\ne0,\qquad
  J(w)=\int_{\R}e^{-w\cosh u}\dd u\quad(\RR w>0).
\end{equation}
\end{lemma}
\begin{proof}
By the double exponential decay in \eqref{kernel}, $h$ is entire,
real and even on $\R$. Shift the integration line for $h(z)$ by
$-i(5/4)\operatorname{sgn}x$; on the intervening strip
$\RR\cosh(u+ib)=\cosh u\cos b\ge c e^{|u|}$ for some $c>0$, so the
vertical ends vanish and the shifted integral is bounded by
\[
 C e^{-5|x|/4}
  \int_0^\infty \exp(-c e^u+|v|u)\dd u
 \le C e^{-5|x|/4}\exp\{|v|\log(2+|v|)+C|v|\}
\]
(retain $e^{-c e^u/2}$ in the integral and maximize the other
factor). Squaring gives \eqref{growth}, and Cauchy's formula on disks
of fixed radius gives the same real decay for $W'$ and $W''$.

At $s=i\xi$ substitute the integral for one copy of $h$ into the
transform and invert the other by \cite[(1.14.4)]{DLMF} ($h$ and
$e^{-\cosh u}$ are smooth and integrable):
\[
 \int_{\R} e^{-\cosh u-\cosh(\xi-u)}\dd u
   = J(2\cosh(\xi/2)).
\]
Since $\RR\cos(s/2)=\cos(\RR s/2)\cosh(\II s/2)>0$ in the stated
strip, analytic continuation gives \eqref{transform}.

Suppose $J(w)=0$ with $\RR w>0$, and put $Y(r)=J(wr)$, $r\ge1$.
Differentiating under the integral and integrating
$\frac{d}{du}(\sinh u\,e^{-wr\cosh u})$ gives $(rY')'=w^2 rY$, and
$Y,Y'$ decay exponentially (split the exponential majorant into two
equal factors). Multiplying by $\bar Y$ and integrating by parts,
\[
 -\int_1^\infty r|Y'|^2\dd r=w^2\int_1^\infty r|Y|^2\dd r .
\]
The last integral is positive, as otherwise the identity theorem
would contradict $J(1)>0$; so $w^2\le0$, impossible for $\RR w>0$.
\end{proof}

\begin{lemma}[Quadrature]\label{quad}
Let $U$ be holomorphic on $\RR z>0$ with, for $x\ge1$,
\[
 |U(x+iv)|\le C\exp\{x+2|v|\log(2+|v|)+C|v|\}.
\]
Let $\Phi(z)=z\Log z$ (principal logarithm) and $b>1$ with
$\Phi(b)=1/2$. For $\RR s>1$ the difference
\begin{equation}\label{quadrature}
 \sum_{j\ge1} \frac{U(y_j)e^{-s y_j}}{1+\log y_j}
        -\int_b^\infty U(x)e^{-s x}\dd x
\end{equation}
extends to an entire function of $s$.
\end{lemma}
\begin{proof}
Both terms converge absolutely, since $\Phi'(x)=1+\log x$ and
$\#\{j:y_j\in[n,n+1]\}=O(\log(2+n))$. Take $R$ with $\Phi(R)=N+1/2$
and integrate
\[
      U(z)e^{-sz}\,\frac{\cot(\pi\Phi(z))}{2i}
\]
counterclockwise around $b\le x\le R$, $|v|\le x$. For $x\ge b$,
\[
 |\II\Phi(x+iv)|=
 \left|\int_0^v (1+\log|x+iu|)\dd u\right|
       \ge |v|(1+\log x),
\]
so the only possible poles are $y_1,\dots,y_N$ and the integral is
the partial sum in \eqref{quadrature}. Splitting the vertical
segments at the real axis, write the cotangent as $-i$ plus remainder
on the upper boundary and $i$ plus remainder on the lower. By
deformation to the real segment each constant part contributes
$\frac12\int_b^R U(x)e^{-sx}\dd x$.

For $|\II w|\ge1$,
$|\cot(\pi w)+i\operatorname{sgn}(\II w)|\ll e^{-2\pi|\II w|}$ by the
exponential formula. For large $R$ the same bound, with an absolute
constant, holds on the right side for $w=\Phi(R+iv)$ with
$|\II w|<1$: then $|v|\le(1+\log R)^{-1}$ and
$|\RR\Phi(R+iv)-\Phi(R)|\le v^2/(2R)$ (integrate $-\arg(R+iu)$), so
$w$ stays away from $\Z$. Hence on $|v|=x$ the remainder integrals
have the integrable majorant
\[
       C\exp\{-(2\pi-2)x\log x+O_{s,U}(x)\}
\]
locally uniformly in $s$, and on the right side the integrated
remainder is bounded in modulus by
\[
 C e^{(1-\RR s)R}\int_0^R
   \exp\{-(2\pi-2)v\log R+O_{s,U}(v)\}\dd v ,
\]
which tends to $0$ for $\RR s>1$. The left side is fixed and its two
remainders are entire. Letting $N\to\infty$ proves the assertion.
\end{proof}

\subsection{The sign of the sampled residues}
\sectionopening{In this subsection, we compare the sampled sum with $-L'/L$ through Lemma~\ref{quad} and use the sign of its residues to prove the discrete assertions of Theorem~\ref{main}.}
Use the entire extension
\[
 U_\eta(z)=
 \sum_{\substack{\pp\in\PP_F\\\pp\nmid\ff_\eta}}
  \ell_\pp\,\RR\eta(k_\pp)\,W(\ell_\pp-z)
       -\delta_\eta B e^z .
\]
The sum converges locally normally by \eqref{powers} and
\eqref{growth}; splitting the primes into intervals
$n\le\ell_\pp<n+1$ gives the bound
$\sum_{n\ge0}e^n e^{-5|n-x|/2}\ll e^x$ for $x\ge1$, so $U_\eta$
satisfies Lemma~\ref{quad}. For $x=y_j$, the same geometric series
shows that the ranges $\ell_\pp<x/2$ and $\ell_\pp>3x/2$ contribute
$O_F(e^{-3x/4}+e^{x/4})$, respectively. In particular,
\begin{equation}\label{finite}
  U_\eta(y_j)=A_\eta(j)-\delta_\eta B X_j+O_F(X_j^{1/4}).
\end{equation}

For $1<\RR s<5/2$, the transform over $\R$ of the prime part is
$\mell W(s)$ times the degree-one series with coefficients
$\RR\eta(k_\pp)$, absolutely convergent by \eqref{growth} and
$\sum\ell_\pp q_\pp^{-\RR s}<\infty$. Since the prime part is
$O_F(e^{5x/2})$ as $x\to-\infty$, the discarded interval $(-\infty,b)$
contributes a holomorphic function on $\RR s<5/2$. By
\eqref{degreeone} and Lemma~\ref{quad},
\begin{align}
 \sum_{j\ge1}\frac{U_\eta(y_j)e^{-s y_j}}{1+\log y_j}
  &=-\frac{\mell W(s)}2
    \left(\frac{L'}L(s,\eta)+\frac{L'}L(s,\bar\eta)\right)
       -\frac{\delta_\eta B e^{(1-s)b}}{s-1}+H(s),\label{sampletransform}
\end{align}
where $H$ is holomorphic on $1/2<\RR s<5/2$ (this is why the real part
is taken on the coefficients before transforming). The two pole terms
at $1$ cancel since $B=\mell W(1)$. On $1<\RR s<5/2$ this continuation
agrees with the series, absolutely convergent on $\RR s>1$; together
they define a meromorphic function on $\RR s>1/2$.

\begin{proof}[Proof of the discrete assertions of Theorem~\ref{main}]
Assume \eqref{S}. For some $C$, $U_\eta(y_j)+C e^{\theta y_j}\ge0$ for
\emph{every} $j$, by \eqref{finite} and adjustment at finitely many
indices. Give $y_j$ mass
$(U_\eta(y_j)+C e^{\theta y_j})/(1+\log y_j)$; the added series is
holomorphic on $\RR s>\theta$. At a real pole $\beta>\theta$ the
residue of the resulting transform is
\[
 -\tfrac12\mell W(\beta)
   \bigl(\operatorname{ord}_\beta L(s,\eta)+
         \operatorname{ord}_\beta L(s,\bar\eta)\bigr)<0
\]
by \eqref{sampletransform}, as $\mell W(\beta)>0$, so
Lemma~\ref{positive} precludes a rightmost such pole, and the
integral of this discrete measure converges on $\RR s>\theta$. Hence
there is also no nonreal zero there: multiplicities at a common zero
add, and $\mell W\ne0$ by Lemma~\ref{bessel}. This proves
$\Zt_\eta(\theta)$, equivalent by translation to $\Zt_\chi(\theta)$.

Conversely, \eqref{smooth} applies to $W$ by Lemma~\ref{bessel};
removing the finitely many ramified terms and taking real parts gives
\eqref{S} by \eqref{finite}. For \eqref{rate}, both sides lie in
$[1/2,1]$ by the trivial $O_F(X_j)$ estimate. For every $\theta<1$
strictly above the left side, the right side is $\le\theta$ by the bound just
proved; for every $\theta<1$ strictly above the right side, \eqref{S} holds by
definition of $\limsup$, so the left side is $\le\theta$. The endpoint
cases follow by comparison.
\end{proof}

The test with a lower bound removes the real-zero difficulty for one
character, since its residue has the sign opposite to that in
\eqref{slack}; it needs neither a field extension nor a zero-density
estimate.

\subsection{An upper estimate with a real signed weight}
\sectionopening{In this subsection, we prove in Proposition~\ref{realsigned} a one-character criterion for $\Zt_\eta(\theta)$ in terms of an elementary signed weight.}

Remove the norm twist first and write
\[
 D(s)=-\frac{L'}L(s,\eta)-\frac{L'}L(s,\bar\eta)
     =\sum_{n\ge2}b(n)n^{-s},\qquad
 D_0(s)=D(s)-\frac{2\delta_\eta}{s-1},
\]
for $\RR s>1$, where $b(n)=0$ unless $n$ is a rational prime power and
\[
 b(p^j)=2\log p
 \sum_{\substack{\pp\mid p,\ f_\pp\mid j\\\pp\nmid\ff_\eta}}
 f_\pp\,\RR\!\left(\eta(u_\pp)^{j/f_\pp}\right).
\]
By Lemma~\ref{edges}, $D_0$ is regular at $1$. For $x\ge1$ set
\begin{align*}
 R_\eta(x)&=\sum_{2\le n\le x}b(n)(n^{-1}-x^{-1})\\
 &\hspace{8mm}-2\delta_\eta(\log x-1+x^{-1})-D_0(1).
\end{align*}

\begin{proposition}\label{realsigned}
Let $1/2\le\theta<1$. Then $\Zt_\eta(\theta)$ holds if and only if
for every $\ep>0$, $R_\eta(x)\le C_{\ep}x^{\theta-1+\ep}$ for all
sufficiently large $x$ (constants may depend on $F,\eta$), and it
implies $|R_\eta(x)|\ll_{F,\eta,\theta}x^{\theta-1}$. Both assertions
remain true with only $n=p$ retained if $D_0(1)$ is replaced by
$D_0(1)-\sum_{p,j\ge2} b(p^j)p^{-j}$.
\end{proposition}
\begin{proof}
For $\RR s>1$,
\[
 \int_1^\infty R_\eta(x)x^{-s}\dd x
        =\frac{D_0(s)-sD_0(1)}{s(s-1)},
\]
since the $n$th kernel integrates to $n^{-s}/(s(s-1))$ and the
logarithmic expression to $1/(s(s-1)^2)$. The singularity at $1$ is
removable, and at a strip zero $\rho$ the residue is
$(\text{sum of its two multiplicities})/(\rho(1-\rho))$, which is
$>0$ if $\rho$ is real.

Suppose the upper bound holds; fix $0<\ep<1-\theta$. Increase
$C_\ep$ on a compact initial interval and apply Lemma~\ref{positive}
to $(C_\ep x^{\theta-1+\ep}-R_\eta(x))\dd x$ in $t=\log x$. Its
transform has no real pole in $(\theta+\ep,\infty)$, since the
rightmost one would be simple with negative residue; so it converges
on $\RR s>\theta+\ep$, which excludes every strip zero there by the
residue formula. Let $\ep\downarrow0$.

Conversely, inversion gives
\[
 R_\eta(x)=\frac1{2\pi i}\int_{(2)}
       \frac{D_0(s)x^{s-1}}{s(s-1)}\dd s-D_0(1).
\]
Indeed, closing the contour for $y^s/(s(s-1))$ gives $(y-1)_+$ by the
residues at $1$ and $0$ and continuity at $y=1$; with the extra factor
$(s-1)^{-1}$ the residues give the logarithmic term; absolute
convergence on $\RR s=2$ justifies summation.

Under $\Zt_\eta(\theta)$, conjugation gives $\Zt_{\bar\eta}(\theta)$.
Move the line to $\RR s=(1-\theta)/2$, using the separated heights
after Lemma~\ref{logder} for both factors together (deleting both lists of
small intervals still leaves a height after halving the deletion
constant); the horizontal integrals tend to $0$ by the quadratic
denominator. The residue at $1$ is $D_0(1)$ (possibly $0$), and the
strip zeros contribute
\[
 \sum_\rho \frac{m_\rho x^{\rho-1}}{\rho(1-\rho)}
\]
with combined multiplicities, absolutely
$O_{F,\eta,\theta}(x^{\theta-1})$ by the logarithmic zero count per
unit interval. By reflection the new line lies strictly left of these
zeros and contributes $O_{F,\eta,\theta}(x^{-(1+\theta)/2})$.

Finally, deleting higher powers and correcting the constant changes
$R_\eta$ by
\[
 x^{-1}\sum_{p^j\le x,\ j\ge2}b(p^j)
 +\sum_{p^j>x,\ j\ge2} b(p^j)p^{-j}
       =O_F(x^{-1/2})
\]
by \eqref{powers} and partial summation, which gives the version on
degree-one primes.
\end{proof}

This signed upper bound is an alternative criterion using no
auxiliary field. To deduce zeros from the positive localized upper
bound \eqref{W} we use the class partition of Section~\ref{cyclic}.

\paperpart{Finite comparisons and their limits}\label{part:finite}
\section{A finite arithmetic comparison for marked polynomials}\label{poly}
\sectionopening{In this section, we compare the normalized dimensions of marked polynomial spaces on $X$ and on its $\pp$-adic cells, with a lower bound at each prime and a bound summed over primes (Theorem~\ref{markedcomparison}).}
 All marks in this section are fixed vector
subspaces over $F$; applying the argument to a limiting space with a
different notion of rank requires a separate compatibility theorem.

Let $X\subset F$, $|X|=n>0$, and $M_a\subset F^b$ ($a\in X$, $b\ge1$)
subspaces; put $U=\{a:M_a=F^b\}$ and, for nonempty $Y\subset X$,
$n_Y=|Y|$, $u_Y=|Y\cap U|$. Fix integers $g,k\ge1$, $m=gk$. For
$\alpha,l\in\{0,\ldots,m\}$ and $N\ge1$ let $R_Y(\alpha,l)$ be
$(bN)^{-1}$ times the dimension of the space of vector polynomials
$P$ with
\[
 \deg P<N(\alpha n_Y-lu_Y)_+,\qquad
 [(T-a)^i]P\in M_a\quad(a\in Y,\ 0\le i<mN).
\]
(Taylor coefficients at $a$; degree bound $0$ allows only $P=0$).
Define
\[
 A_Y=\frac{1}{m^2(g+1)n_Y}
        \sum_{\alpha=0}^{m-1}\sum_{j=0}^g R_Y(\alpha,jk),
\]
suppressing dependence on $N$; then $A_Y\in[0,1]$.

A radius for $Y$ is a pair $(\rho,R)$ with $\rho\in F^\times$,
$R\ge0$ such that for distinct $a,c\in Y$,
$\rho/(a-c)\in\OO_F$ and
$|\sigma(\rho/(a-c))|\le e^R/2$ at every embedding $\sigma$.
Fix such a radius for $X$. For a fixed finite set $\mathcal T$ of
prime ideals and $\pp\in\mathcal T$, let $\mathcal B_\pp$ be the
partition of $X$ into nonempty intersections with closed $\pp$-adic
balls of
radius $q_\pp^{\theta_\pp}$, $\theta_\pp\in\Z$, normalized by
$|\varpi_\pp|_\pp=q_\pp^{-1}$. Suppose $h,s_\pp>0$,
$|\rho|_\pp\le q_\pp^{\theta_\pp}$, and for each cell $B$,
\[
 |B|\ge s_\pp,\quad
 (\rho_B,h^2s_\pp\ell_\pp)\text{ is a radius for } B,
 \qquad|\rho_B|_\pp=|\rho|_\pp .
\]
Put $\mathcal D_\pp=\sum_{B\in\mathcal B_\pp}(|B|/n)A_B-A_X$.

Choose integral equations for all marks by clearing denominators,
let $C_*\ge1$ be $b$ times a bound for the absolute values of their
entries at every embedding (so a combination of $b$ jet entries with
these coefficients is bounded by $C_*$ times the largest), and put
\[
 c_m=\frac{m^2-1}{6m^2},\quad a_m=\frac{m-1}{2m},\qquad
 \sigma_N=\frac{d}{N}\log(bNm n C_*),\qquad
 \epsilon_{\pp,N}=\frac{\sigma_N}{h m s_\pp\ell_\pp}.
\]
\begin{theorem}\label{markedcomparison}
With $d=[F:\Q]$, at every $N$,
\begin{align}
 \mathcal D_\pp &\ge -(dc_m+a_m)h-\epsilon_{\pp,N},\notag\\
 \sum_{\pp\in\mathcal T}hs_\pp\ell_\pp
                  (\mathcal D_\pp-a_mh)_+&\le dc_mR+\sigma_N/m.
 \label{arithmetic}
\end{align}
For fixed data the errors tend to $0$ as $N\to\infty$. No prime
distribution input is required.
\end{theorem}
\begin{proof}
Fix $\alpha,l$. At each point $a\notin U$ impose the first $mN$
Taylor conditions by a fixed matrix over $\OO_F$ with kernel $M_a$
(clear denominators); at $a\in U$ instead require the first $lN$
coefficients to vanish and leave the rest free. For
$\deg P<\alpha N n$ this is exactly the rank problem defining
$R_X(\alpha,l)$, by division by $\prod_{a\in U}(T-a)^{lN}$: at other
points multiplication by a scalar polynomial nonzero there is an
invertible triangular transformation on jets preserving the mark, in
either direction. The same applies to each $Y$.

\proofstep{An integral matrix}
For $P$ of degree $<\alpha N n$, form at $a$ the first $mN$
coefficients of
\[
   \frac{P(T)}{\prod_{c\ne a}(T-c)^{\alpha N}}
              \quad\text{in the variable }(T-a)/\rho .
\]
The imposed conditions are unchanged. The first $\alpha N$
coefficients at all points are free coordinates: a zero tuple forces
divisibility by $\prod_c(T-c)^{\alpha N}$, and the dimensions agree.
The matrix from these coordinates to all jets has identity inclusions
on the diagonal; in a block from $c$ to $a\ne c$ only rows
$i=\alpha N+j$ can be nonzero, and for column $v=\alpha N-1-t$ the
scalar entry is
\begin{equation}\label{cauchyjet}
 (-1)^j\binom{j+t}{j}\left(\frac{\rho}{a-c}\right)^{j+t+1}.
\end{equation}
Indeed, in the partial fraction decomposition of
$P/\prod_c(T-c)^{\alpha N}$ this input coefficient multiplies
$\rho^{-v}(T-c)^{v-\alpha N}$; subtracting all these terms leaves a
polynomial vanishing at infinity, and multiplying by
$(T-a)^{\alpha N}$ and Taylor expanding gives \eqref{cauchyjet}.
For $\alpha=0$ all claims are immediate.

Composing with the row constraints gives an integral matrix $L_X$
with $bN\alpha n$ columns and $\dim\ker L_X=bN R_X(\alpha,l)$, whose
entries have absolute value $\le C_* e^{RmN}$ at each embedding (fixed
$C_*\ge1$), since $j+t+1=i-v\le mN$ and
$\binom{j+t}{j}\le2^{j+t}$. Let $L_B$ be the cell version with the
same $\rho$. The construction with $\rho_B$ instead multiplies jet
row $i$ by $(\rho_B/\rho)^i$ and input column $v$ by
$(\rho_B/\rho)^{-v}$; on row constraints the scaling is scalar on each
coefficient and commutes with the mark matrix. These factors are
$\pp$-adic units.

\proofstep{A simultaneous bound for losses of rank}
Use the discrete valuation ring $\OO_{F,\pp}$
\cite[Prop.~3.6]{ANT} and its quotient modulo
$\pp^{L_\pp}$ with
$L_\pp=\lceil hms_\pp N\rceil$. For an integral matrix $L$ put
\[
 r_\pp(L)=\frac{\log|\operatorname{im}(L\bmod\pp^{L_\pp})|}
                         {L_\pp\log q_\pp},\qquad
 E_{Y,\pp}=\frac{\operatorname{rank}_F L_Y-r_\pp(L_Y)}{bN}.
\]
Reduced ranks are additive on direct sums and subadditive on sums of
matrices of the same shape (the image lies in the sum of the images),
and $r_\pp(L)\le\operatorname{rank}_F L$. Indeed, move a nonzero entry
of smallest valuation to the upper left; it divides all entries, so
row and column operations over the local ring clear its row and
column. Repeating gives $\operatorname{rank}L$ nonzero diagonal
entries, and an entry of valuation $t$ contributes $(1-t/L_\pp)_+$,
since successive quotients of powers of $\pp$ have $q_\pp$ elements.
In particular $E_{Y,\pp}\ge0$.

For a nonzero minor $D$ of maximal rank of $L_X$,
\[
 bN L_\pp E_{X,\pp}\le\operatorname{ord}_\pp D .
\]
Indeed, expanding under the inverse row and column operations, the
sum of valuations of the nonzero diagonal entries is at most the
valuation of any such minor; for rank $0$ use $D=1$. Sum over primes
using $\log|\N_{F/\Q}D|=\sum_\pp\ell_\pp\operatorname{ord}_\pp D$ and
expand the determinant at each embedding, tracking the exponent in
every monomial. A diagonal contribution has index difference $i-v=0$;
an off-diagonal one goes from $v<\alpha N$ to $i\ge\alpha N$ and has
size $\le C_*e^{R(i-v)}$. At most $bn$ selected rows have the same
index $i$, since they arise from $bn$ jet entries and the minor is
nonsingular; likewise for columns at each $v$. With $t$ off-diagonal
contributions, $t\le bnN\min(\alpha,m-\alpha)$ and
\[
 \sum(i-v)\le t\left(mN-\frac{t}{bn}\right)
                 \le bnN^2\alpha(m-\alpha)
\]
(maximize using the $t$ largest row indices and the $t$ smallest
column indices, each repeated $bn$ times; for $t=jbn+r$, $0\le r<bn$,
the first bound has slack $r(1-r/(bn))$ for these choices, and the
quadratic increases up to $bnmN/2$). There are $\le(bNm n)^{bNm n}$ monomials, each with $\le bNm n$
factors.
Therefore
\begin{equation}\label{matrixloss}
 \sum_{\pp\in\mathcal T}\frac{L_\pp}N\ell_\pp E_{X,\pp}
 \le dR n\alpha(m-\alpha)+\sigma_N m n.
\end{equation}
Applying the one-prime bound to each $B$, with its own radius and the
unit invariance above, and summing over cells gives
\begin{equation}\label{cellloss}
 \sum_B E_{B,\pp}\le d h n\alpha(m-\alpha)/m
                         +mn\epsilon_{\pp,N}
\end{equation}
because $L_\pp/N\ge hms_\pp$.

\proofstep{Low rank between distinct balls}
Fix $\pp$, write $L=L_\pp$, and choose $z_B\in B$ in each source
ball $B$. For $c\in B$ and a target $a\notin B$, replace
\eqref{cauchyjet}, up to sign, by
\[
 \sum_{t\le w<L}
  \binom{j+w}{j}\left(\frac{\rho}{a-z_B}\right)^{j+w+1}
  \binom wt\left(\frac{c-z_B}{\rho}\right)^{w-t}.
\]
The difference vanishes modulo $\pp^L$: by strict separation of the
balls, $\rho/(a-z_B)$ and $(c-z_B)/(a-z_B)$ have valuation $\ge1$;
with $w=t+i$ the binomial product is $\binom{j+t}j\binom{j+t+i}i$, so
after factoring out the $(j+t+1)$th power the sum is the series of
$(1-(c-z_B)/(a-z_B))^{-j-t-1}$ (a product of $j+t+1$ geometric series)
cut at $i<L-t$, and every discarded term has valuation $\ge L$
(including the empty sum for $t\ge L$).

For fixed $w$ and source ball this matrix factors through $b$
coordinates, with zero rows at targets in the same ball. Although
the second factor may have denominators, each entry of the product
is $\pp$-integral of valuation $\ge w+1$, since the two small ratios
occur to powers $j+t+1$ and $w-t$. So its diagonalization has
$\le b$ nonzero entries, all of valuation $\ge w+1$, and its reduced
rank is $\le b(1-(w+1)/L)$. Summing over $0\le w<L$ costs
$b(L-1)/2$ per ball, and the row constraints cannot increase this.
Comparing with the block diagonal matrix,
\[
 \left|r_\pp(L_X)-\sum_B r_\pp(L_B)\right|
       \le b(L-1)|\mathcal B_\pp|\one_{\alpha>0}/2 .
\]
As column dimensions add, with
$\mathcal L_\pp=\sum_B R_B(\alpha,l)-R_X(\alpha,l)$,
\begin{equation}\label{lossdifference}
 \left|\mathcal L_\pp-E_{X,\pp}+\sum_B E_{B,\pp}\right|
       \le \tfrac12 hmn\one_{\alpha>0},
\end{equation}
since $L-1\le hms_\pp N$ and $|\mathcal B_\pp|\le n/s_\pp$.
Let $\langle\cdot\rangle$ be the average over the $m(g+1)$ choices of
$\alpha,j$ with $l=jk$. Then
\[
 \langle\mathcal L_\pp\rangle=mn\mathcal D_\pp,\quad
 \langle\alpha(m-\alpha)\rangle=m^2 c_m,\quad
 \langle\one_{\alpha>0}/2\rangle=a_m .
\]
Dropping $E_{X,\pp}$ and using \eqref{cellloss} gives the lower
bound; dropping the cell losses instead gives
\[
       (\mathcal D_\pp-a_mh)_+\le\langle E_{X,\pp}\rangle/(mn).
\]
Use $hs_\pp\le L_\pp/(mN)$ and \eqref{matrixloss} to conclude.
\end{proof}

The positive part in \eqref{arithmetic} allows summation over any
finite set satisfying the hypotheses, and the radius may change
inside each ball although the global bound uses one common radius.
For varying data the errors are explicit, with no hidden dependence
on the number of primes.

\subsection{An estimate for the Taylor values}\label{jets}
\sectionopening{In this subsection, we bound in Theorem~\ref{jetcomp} the distances at depth $L$ between the spaces of Taylor values for $X$ and for the cells of $\mathcal B_\pp$ in terms of $\mathcal D_\pp$.}
 Let
$\mathcal P_Y(D)$ be the marked polynomials of degree $<ND$
($\mathcal P_Y(D)=0$ for $D\le0$). For $a\in U_Y=U\cap Y$ and
$i\in\Z_{\ge0}$ let
\[
 V_Y(a,i)=\{P(a+Z)\bmod Z^N:P\in\mathcal P_Y(i n_Y+1)\}
                         \ \subset (F[Z]/Z^N)^b .
\]
For a subspace $V\subset F^t$, its reduction at depth $L$ is
$\bar V=(V\cap\OO_{F,\pp}^t)\bmod\pp^L$. For submodules of this
residue module put
\[
 r_L(A)=\frac{\log |A|}{bNL\ell_\pp},\quad
 d_L(A,B)=r_L(A)+r_L(B)-2r_L(A\cap B),
\]
and $d_L(V,W)=d_L(\bar V,\bar W)$ for $F$-spaces. The local
diagonalization above, applied to equations defining $V$, gives
$r_L(\bar V)=\dim V/(bN)$. Modular rank is additive on exact
sequences by counting; hence $d_L$ satisfies the triangle inequality,
since the rank lost from $A$ to $A\cap B\cap C$ is
$\le r_L(A)-r_L(A\cap B)+r_L(B)-r_L(B\cap C)$, and by the same
comparison intersecting both arguments with a fixed submodule
contracts $d_L$.

\begin{theorem}\label{jetcomp}
Fix $\pp$ as in Theorem~\ref{markedcomparison} with
$|u_B/n_B-u_X/n|\le1/g$ for all $B\in\mathcal B_\pp$. Let $B(a)$ be
the cell of $a$ and $L=\lceil h'ms_\pp N\rceil$ with fixed $h'\ge h$.
Then
\begin{align}
 &\frac{1}{mn}\sum_{i=0}^{m-1}\sum_{a\in U}
                d_L\big(V_X(a,i),V_{B(a)}(a,i)\big)\notag\\
 &\quad\le\frac{10}{g}+2a_m h'
   +2(g+1)\big(\mathcal D_\pp+(2dc_m+a_m)h
                +2\epsilon_{\pp,N}\big).\label{valueineq}
\end{align}
\end{theorem}

\proofstep{A simultaneous extension construction}
Let $K=kN$ and let $A$ be a scalar linear map on $F[Z]/Z^K$, applied
componentwise, with $A(Z^s)\subset(Z^s)$ for all $s$. For $a\in U_Y$
and $P\in\mathcal P_Y(D_0)$ there is $Q\in\mathcal P_Y(D_0+k n_Y)$
with
\[
 Q(a+Z)\equiv A(P(a+Z))\pmod{Z^K},
 \qquad (T-c)^K\mid Q\quad(c\in Y\setminus\{a\}).
\]
Indeed put $G(T)=\prod_{c\in Y\setminus\{a\}}(T-c)^K$ and
$B=G(a+Z)^{-1}A$ in the truncated ring. Write $B(Z^r)=Z^r B_r(Z)$
with $\deg B_r<K-r$ for $0\le r<K$. With $E_0=Z\,d/dZ$ put
\[
 p_r(X)=\prod_{\substack{0\le s<K\\s\ne r}}\frac{X-s}{r-s},
 \qquad
 Q(a+Z)=G(a+Z)\sum_{r=0}^{K-1} B_r(Z)p_r(E_0)P(a+Z).
\]
Since $E_0Z^s=sZ^s$, this gives the jet identity in characteristic
zero (terms of degree $\ge K$ do not affect it), and the degree rises
by $\le(n_Y-1)K+K-1$. For the marks: any functional annihilating
$M_c$, applied to $P$, vanishes to order $\ge mN$ at $c$; the
differential operators have order $\le K-1$, and for $c\ne a$
multiplication by $G$ restores at least $K$ orders.

\proofstep{The joint window}
Let $l=jk$, $0\le j\le g$, and use the jet matrix with radius $\rho$
for $Y=X$ and every $Y=B$. For $0\le\alpha<m$ let $S_{Y,l}$ be its
characteristic-zero solution subspace in the space of all jets
(suppressing $\alpha$). For $j<g$ let $w_l$ be the projection to coefficients
$lN,\ldots,(l+k)N-1$ at the unrestricted points. The image
$W_{Y,l}=w_lS_{Y,l}$ consists of the tuples, for
$P\in\mathcal P_Y(\alpha n_Y-lu_Y)$,
\[
 \big(\Phi_a(P(a+Z))\big)_{a\in U_Y},\qquad
 \Phi_a(H)=\rho^{lN}
   \frac{\prod_{c\in U_Y\setminus\{a\}}(a-c+\rho Z)^{lN}}
        {\prod_{c\in Y\setminus\{a\}}(a-c+\rho Z)^{\alpha N}}
           H(\rho Z)\pmod{Z^K}
\]
(the division in the proof of Theorem~\ref{markedcomparison} with the
initial zero coefficients removed); $\Phi_a^{\pm1}$ preserve every
$(Z^s)$.

Put $q_l=\lfloor l u_X/n\rfloor+2k+1$. The density assumption and
$l/g\le k$ give
\[
 l u_Y+k n_Y<q_l n_Y\le l u_Y+4k n_Y .
\]
Take $\alpha=i+q_l$, $0\le i<m$; for $\alpha\ge m$ let $W_{Y,l}$, for this comparison, be
the whole window space. Then
\begin{equation}\label{jetinclusions}
 \prod_{a\in U_Y}V_Y(a,i)^k
       \ \subset W_{Y,l}\subset\
 \prod_{a\in U_Y}V_Y(a,i+5k)^k .
\end{equation}
First inclusion, $\alpha<m$: prescribe block $p<k$ at a single $a$
by the extension construction with $D_0=i n_Y+1$ and
$A(H)=\Phi_a^{-1}(Z^{pN}(H\bmod Z^N))$; the degree fits since
$i n_Y+1+k n_Y\le\alpha n_Y-lu_Y$, and all other blocks at all other
points vanish, so sums realize arbitrary simultaneous prescriptions.
Second inclusion: apply the construction to the polynomial giving the
window, with $A$ retaining only block $p$ of $\Phi_a(H)$ \emph{in its
original positions} (this preserves the filtration); only then divide
by $(T-a)^{pN}$, which preserves every other mark and puts the block
in the first $N$ coefficients. The bound
$\alpha n_Y-lu_Y+k n_Y\le(i+5k)n_Y$ suffices. If $\alpha\ge m$, then
$(i+5k)n_Y\ge m(n_Y-u_Y)$ by the bound on $q_l$ and $l\le m$, and the
right side is full: multiply an arbitrary polynomial of degree $<N$
by $\prod_{c\in Y\setminus U}(T-c)^{mN}$, a unit at each $a\in U_Y$.

\begin{proof}[Proof of Theorem~\ref{jetcomp}]
In the residue module of all jets let $T_{Y,l}$ be the space of
modular solutions (the image of the integral jet matrix intersected
with the modular row conditions), and $E_{Y,l}(L)$ the loss
$E_{Y,\pp}$ at this depth and these indices. The initial identity
rows identify inputs with the jet image even modulo $\pp^L$, so
\[
 \bar S_{Y,l}\subset T_{Y,l},\qquad
 r_L(T_{Y,l})-r_L(\bar S_{Y,l})=E_{Y,l}(L).
\]
The kernels of $w_l$ on $S_{Y,l}$ and $T_{Y,l}$ are the corresponding
spaces at $l+k$, hence
\[
 r_L(w_l T_{Y,l})-r_L(\bar W_{Y,l})
              =E_{Y,l}(L)-E_{Y,l+k}(L).
\]
The submodule $w_l\bar S_{Y,l}$ lies in both spaces on the left, with
rank loss $\le E_{Y,l}(L)$ from $w_l T_{Y,l}$, so
$d_L(w_lT_{Y,l},\bar W_{Y,l})\le E_{Y,l}(L)+E_{Y,l+k}(L)$. No integral
inverse of $\Phi_a$ is used.

Fix $\alpha<m$. For $0\le j\le g$ put $A_l=T_{X,l}$,
$B_l=\bigoplus_B T_{B,l}$ and $\delta_l=d_L(A_l,B_l)$.
For $j<g$ the inclusion
$w_l(A_l\cap B_l)\subseteq w_lA_l\cap w_lB_l$ gives
\[
 r_L(w_lA_l\cap w_lB_l)\ge
 r_L(A_l\cap B_l)-r_L(A_{l+k}\cap B_{l+k}).
\]
Indeed the intersection at $l+k$ is the kernel of $w_l$ on
$A_l\cap B_l$. Subtracting twice the lower bound from
$r_L(w_l A_l)+r_L(w_l B_l)$ gives
$d_L(w_l A_l,w_l B_l)\le\delta_l-\delta_{l+k}$.
Summation gives $\delta_0-\delta_{gk}\le\delta_0$.
Before the common row
constraints, by the factorization of \eqref{cauchyjet} the jet maps
differ by a matrix of reduced rank
$\le b(L-1)|\mathcal B_\pp|\one_{\alpha>0}/2$. The two maps agree on
the kernel of their difference; using their identity rows and then
intersecting with the row constraints gives
$\delta_0\le h'mn\one_{\alpha>0}$ after normalization.

By the diagonal formula the losses decrease as the depth increases.
Applying \eqref{lossdifference} at $L_\pp=\lceil hms_\pp N\rceil$ and
\eqref{cellloss} gives
\begin{align*}
 E_{X,l}(L)+\sum_B E_{B,l}(L)
 &\le \mathcal L_\pp+\tfrac12 hmn\one_{\alpha>0}\\
 &\quad+2d h n\alpha(m-\alpha)/m+2mn\epsilon_{\pp,N}.
\end{align*}
Adding the window errors counts each loss at most twice.

It remains to pass from windows to values. For each $j$,
\eqref{jetinclusions} costs $\le5k^2u_X$ in distance summed over $i$,
on either side: for a single $a$, $\dim V_Y(a,i)/(bN)\in[0,1]$
increases in $i$, so the increments over the shift $5k$ sum to
$\le5k$, and there are $k$ blocks. For the window distances, the
pairs $(i,j)$ with $i+q_l<m$ use distinct $(\alpha,j)$; extend their
sum to all $\alpha<m$ by nonnegativity before telescoping in $j$; the
remaining pairs have distance $0$ by definition. Summing over $j$
repeats each value distance $gk=m$ times. Dividing by $m^2n$ and using
$\sum_{0\le\alpha<m,\,j\le g}\mathcal L_\pp=m^2(g+1)n\mathcal D_\pp$
yields \eqref{valueineq}.
\end{proof}

For example, with $X,m,g,h,h'$ and the ball parameters fixed, the
errors still vanish for growing matrix marks whenever
$\log(b N C_*)=o(N)$. Statements for limits require control of these
costs and compatibility of the chosen reductions and ranks with the
limiting operations.

\section{The qualitative prime input}\label{qualitative}
\sectionopening{In this section, we prove in Lemma~\ref{qual} the equidistribution of degree-one primes in fixed windows of $C_F$, deduce a convergence criterion for near-monotone counts, and explain the order of quantifiers it imposes on depth comparisons.}

\begin{lemma}\label{qual}
For each fixed $\eta\in\widehat H_F$ and continuous compactly
supported $g$, or $g=W$, as $y\to\infty$,
\begin{equation}\label{ordinary}
 e^{-y}\sum_{\pp\in\PP_F}\ell_\pp\eta(k_\pp)g(\ell_\pp-y)
        \ \longrightarrow\ \delta_\eta\mell g(1).
\end{equation}
For every nonempty open $V\subset C_F$, every translate $zV$ with
$t(z)$ sufficiently large contains a degree-one prime class outside
any prescribed finite set. For every $f\in C_c(C_F)$, as $t(z)\to\infty$,
\[
 \sum_{\pp\in\PP_F}\frac{\ell_\pp}{q_\pp} f(u_\pp z^{-1})
             \longrightarrow \int_{C_F} f .
\]
\end{lemma}
\begin{proof}
Consider on $[0,\infty)$ the complex measure
\[
 \nu=\sum_{\pp\in\PP_F}\frac{\ell_\pp}{q_\pp}\eta(k_\pp)
             \delta_{\ell_\pp}-\delta_\eta\dd x .
\]
By \eqref{powers} its total variation on unit intervals is uniformly
bounded, and by \eqref{degreeone} and Lemma~\ref{edges} its Laplace
transform $D_\eta(1+s)-\delta_\eta/s$ extends holomorphically across
each compact part of $\RR s=0$.

Take $\phi(x)=(2\pi)^{-1}\int b(v)e^{ivx}\dd v$ with
$b\in C_c^\infty(\R)$. For $\epsilon>0$,
\[
 \int\phi(x-y)e^{-\epsilon x}\dd\nu(x)=
 \frac{1}{2\pi}\int b(v)e^{-ivy}
  \left(D_\eta(1+\epsilon-iv)-\frac{\delta_\eta}{\epsilon-iv}\right)\dd v,
\]
by absolute convergence. Let $\epsilon\downarrow0$: the left side
converges for fixed $y$ by rapid decay of $\phi$, the right by
uniform convergence on the fixed frequency support. The resulting
right side tends to $0$ as $y\to\infty$ by integration by parts.

This extends to $\phi(x)=e^xg(x)$. The functional on the left at
$\epsilon=0$ is uniformly bounded in the norm
$\|\phi\|=\sum_{n\in\Z}\sup_{[n,n+1]}|\phi|$; by \eqref{growth} this
$\phi$ is a norm limit of functions in $C_c(\R)$, on which
translations are norm continuous with operator norm $\le2$. Convolve
with $R\kappa(Rx)$, $\kappa(x)=(2\pi)^{-1}\int b(v)e^{ivx}\dd v$ for
a smooth compactly supported bump $b$ with $b(0)=1$; $\kappa$ is
rapidly decreasing by integration by parts and $\int\kappa=1$ by
\cite[(1.14.4)]{DLMF}. The convolutions converge in norm by dominated
convergence applied to the translation differences, and each is of
the preceding form since the transform of a function in $C_c(\R)$ is
smooth. Substituting $\phi$ and using
$\int_{-y}^\infty e^x g(x)\dd x\to\mell g(1)$ proves \eqref{ordinary}.

For the open-window assertion take a product neighborhood inside $V$.
Its compact factor contains a neighborhood of a point described by
finitely many character coordinates, since characters separate points
of the compact abelian group $H_F$ \cite[Thm.~3.9]{Poonen} and
finitely many separating open sets cover the complement of the
neighborhood. Choose smooth circle bumps $\ge0$ in these coordinates
and a smooth real bump on the interval, each positive at the chosen
point, with product supported in $V$, and expand the circle bumps as
in Section~\ref{reverse}. For each finite set of frequencies,
\eqref{ordinary} gives the Haar main term uniformly in the compact
part of $z$ (translation only introduces phases); the tail is
uniformly negligible by absolute summability and \eqref{powers}.
After division by $e^{t(z)}$ the main term is the strictly positive
weighted integral of the product, and finite exceptions disappear as
$t(z)\to\infty$.

In fact for every $f\in C_c(C_F)$,
\[
 \sum_{\pp\in\PP_F}\frac{\ell_\pp}{q_\pp} f(u_\pp z^{-1})
             \longrightarrow \int_{C_F} f .
\]
For products of a real bump and finitely many circle bumps use the
preceding calculation with $e^{-t}f$. For general $f$, convolve in
the compact coordinate with such a product of circle bumps supported
near $1$, of integral one; by uniform continuity this approximates
$f$ uniformly, with the same compact real support. The product has an
absolutely convergent character expansion, so truncation gives a
finite sum of characters times functions in $C_c$ of $t$; apply
\eqref{ordinary} to each coefficient with weight $e^{-t}$. The
unit-interval bound from \eqref{powers} controls the approximation
error uniformly in $z$.
\end{proof}

\proofstep{A count near its infimum}
Let $|x|=e^{-t(x)}$ and let $F\ge0$ be continuous on $C_F$ such that
for each $\epsilon>0$, $F(vu_\pp)\le F(v)+\epsilon$ for all
sufficiently small $|v|$ and all $\pp$ off a finite set. If
$m=\lim_{a\downarrow0}\inf_{|v|<a}F(v)<\infty$, then $F(x)\to m$ as
$|x|\to0$. Indeed, choose $v_0$ in that range with
$F(v_0)<m+\epsilon$ and a neighborhood $U$ of $v_0$ in that range
with $F<m+2\epsilon$ on $U$. For all sufficiently small $|x|$,
Lemma~\ref{qual} applied to $xU^{-1}$ gives a prime with
$x/u_\pp\in U$, so $F(x)<m+3\epsilon$; the lower bound holds by
definition. Only convergence for each fixed window is used. In
particular, for any fixed integer $g\ge1$, a bounded normalized rank
count with this near-monotonicity has oscillation $\le g^{-2}$ on a
sufficiently small tail.

\proofstep{A uniformity issue}
Suppose a construction indexed by $g\mid m$ gives a nonnegative
mean distance at depth $hm\ell_\pp/|x|$ bounded by
\[
 C\left(g^{-1}+h/\rho+g\big(F(x)-F(xu_\pp^j)+C h_0\big)\right)
\]
for $j\ge1$, $h\ge1/g$, fixed density $\rho>0$ and
$0<h_0\le\min(g^{-2},1/(g\rho))$. If the oscillation estimate holds
for this $m$, then, as $|xu_\pp^j|\le |x|$, the bound is
$\le C((C+2)/g+h/\rho)\le C(C+2+\rho^{-1})h$. This requires, for
fixed $g$, a common exceptional set of primes as $m$ runs through
multiples of $g$; the small-norm thresholds $b_{g,m}>0$ may vary.
For $m=n!$ take $c_n\ge n m/\min_{g\le n} b_{g,m}$, $|\delta_n|=m/c_n$
and $x=z\delta_n$. Then for each fixed $z,g$, eventually
$|x|<b_{g,m}$, and the depth divided by $c_n$ is exactly
$h E(z)\ell_\pp$, $E(z)=e^{t(z)}$. This explains the order of
quantifiers in the depth comparison. Equation~\eqref{ordinary} alone implies
nothing about the existence of the distance estimate.

\section{Prime congruences for ordinary marked boxes}\label{ordinarybox}
\sectionopening{In this section, we apply the comparison of Section~\ref{poly} to marked boxes of adelic sites, obtain the prime-power comparison of Theorem~\ref{boxpower}, and show that ordinary marks cannot give uniform separation.}
 The distance here is an average of
distances of ordinary jet spaces; realizing that average by
independent arithmetic objects with height and slope laws is a
separate question.

\subsection{The sites and their distribution}
\sectionopening{In this subsection, we define the sites $X(x,z)$ in the box $\mathcal B$ and prove in Lemma~\ref{boxpoints} that their number and mark proportions are asymptotically uniform.}
Give $F_\infty=\prod_{v\mid\infty} F_v$ Lebesgue measure (planar at
complex places) and put
\[
 B=\{z_\infty:\max_v|z_v|^{\rm ord}\le1\},\qquad
 \mathcal B=B\times\widehat{\OO}_F,\qquad
 \widehat{\OO}_F=\prod_{\pp}\OO_{F_\pp}.
\]
Give $\mathcal B$ normalized additive measure $d\lambda$.
For an id\`ele $x$ of modulus $v=|x|$ and $z\in\mathcal B$ let
\[
 X(x,z)=\{a\in F:z+xa\in\mathcal B\}.
\]
Give each site $a$ the mark $M(z+xa)\subset F^b$, where $M$ is
constant on the classes of a fixed finite partition into products of
Jordan measurable (bounded, with null boundary) archimedean sets and
residue classes modulo a fixed ideal $\mathfrak n$. Let $c_F$ be the
covolume of $\OO_F$ in $F_\infty$ and $\eta=\operatorname{vol}(B)/(2c_F)>0$.

\begin{lemma}\label{boxpoints}
As $v\to0$, uniformly in $x,z$,
\[
      v\,|X(x,z)|\longrightarrow 2\eta .
\]
The proportion of sites in any fixed union of partition classes tends
uniformly to its $\lambda$-measure, and for bounded measurable $f$ on
$\mathcal B$ and fixed $x$,
\begin{equation}\label{reroot}
 \int_{\mathcal B}\frac1{|X(x,z)|}
    \sum_{a\in X(x,z)} f(z+xa)\dd\lambda(z)
             =\int_{\mathcal B} f(z)\dd\lambda(z).
\end{equation}
\end{lemma}
\begin{proof}
The finite-place conditions say $a\in\mathfrak l=\prod_\pp\pp^{-\operatorname{ord}_\pp x}$,
a fractional ideal whose norm is the finite part of $v$ and whose
image under $x_\infty$ has covolume $c_F v$ by
\cite[Prop.~4.26, pp.~79--80]{ANT} (extended from integral ideals by
multiplying by a nonzero integer and dividing both volumes by its
$d$th power). In particular the sites are finitely many, and $0$ is a
site. Prescribing one finite residue class gives a coset of
$\mathfrak n\mathfrak l$, since $a\mapsto x_fa\bmod\mathfrak n$ on
$\mathfrak l$ has that kernel, and its quotient and target both have
cardinality $\N\mathfrak n$.

Multiplying $x$ by a principal id\`ele only reindexes the sites. By
compactness and a finite cover by images of relatively compact open
sets under the open quotient map, a compact set of representatives
covers $H_F$; so we may write $x=r(-\log v)c$ with $c$ in a fixed
compact set of id\`eles. Then only finitely many $\mathfrak l$ occur,
and after archimedean scaling a fundamental parallelepiped has
diameter $O_{\mathfrak n,F}(v^{1/d})$. For each class, tile by its
translates based at the lattice points of the coset; the union of
tiles based in a region differs from the region only within this
distance of its boundary, a neighborhood whose volume tends to $0$
uniformly under translation. This proves both assertions (whole box
first).

For the last identity substitute $w=z+xa$ in each summand. Then
$-a\in X(x,w)$ and $X(x,w)=X(x,z)-a$, so the denominator is
unchanged, and summing over $-a$ gives the right side (first for
$f\ge0$, then by differences).
\end{proof}

\subsection{A radius unchanged at the distinguished prime}
\sectionopening{In this subsection, we construct radii $(\rho_x,R_0/v)$ for the sets of sites $X(x,z)$ such that $|\rho_x|_\pp$ is unchanged when $x$ is replaced by $xu_\pp^j$, as in \eqref{fixedradius}.}
There are $R_0>0$ and, for every $x$ with $v\le1$, some
$\rho_x\in F^\times$ such that $(\rho_x,R_0/v)$ is a radius for
$X(x,z)$ for all $z$ and, for all $\pp$ outside a fixed finite set
and all $j\ge0$,
\begin{equation}\label{fixedradius}
 |\rho_{x u_\pp^j}|_\pp=|\rho_x|_\pp\le
                       q_\pp^{\operatorname{ord}_\pp x}.
\end{equation}
Indeed, let $T=2^d/v$, $e_\pp(T)=\lfloor\log T/\ell_\pp\rfloor$, and
let $l_T$ have infinite components $1$ and finite valuations
$e_\pp(T)$; then $\log|l_T|^{-1}=\sum_{q_\pp^a\le T}\ell_\pp\ll_F T$
by \eqref{powers}. Apply the compact representative argument to
$x/l_T$; clearing all finite denominators in that compact set by one
positive integer gives $\rho_x$ with
\[
 \operatorname{ord}_\pp(x\rho_x)\ge e_\pp(T),\qquad
 \max_{w\mid\infty}|x_w\sigma_w(\rho_x)|^{\rm ord}
             \le K_F (v/|l_T|)^{1/d},
\]
with equality in the first off a fixed finite set, since the compact
representatives are units there. Replacing $x$ by $xu_\pp^j$ increases both
$\operatorname{ord}_\pp x$ and $e_\pp(T)$ by $j$, proving
\eqref{fixedradius}.

For distinct sites $a,c$ the id\`ele $x(a-c)$ has modulus $v$,
integral finite components and infinite ordinary moduli $\le2$, so by
the product formula its finite valuations are $\le e_\pp(T)$ and its
infinite ordinary moduli are $\ge1/T$. Dividing the estimates for
$x\rho_x$ by these bounds gives integrality and, after increasing
$R_0$, the house bound, since $\log(2K_F T)+O_F(T)=O_F(1/v)$.

\subsection{The comparison after averaging}
\sectionopening{In this subsection, we prove the derivative determinant bound of Lemma~\ref{derdet} and deduce the ordinary prime-power comparison of Theorem~\ref{boxpower}.}
\begin{lemma}[A derivative determinant]\label{derdet}
Put $n=|Y|$, $f_Y(D)=\dim_F\mathcal P_Y(D)$ and
$q_M(S)=\dim S-\dim(S\cap M)$ for subspaces of $F^b$. Then
\begin{equation}\label{derdetbound}
 0\le f_Y(D)-N\max_{S\subset F^b}
 \left(D\dim S-m\sum_{a\in Y} q_{M_a}(S)\right)\le b^2n
\end{equation}
for every integer $D$.
\end{lemma}
\begin{proof}
The maximum exists since the vector of dimensions has finite range.
For $D\le0$ both terms vanish. For $D>0$, on polynomials with
coefficients in $S$ there are $\le mNq_{M_a}(S)$ scalar conditions at
each $a$, proving the lower bound.

Suppose $f_Y(D)>0$. For $0\le j<ND$ let $L_j$ be the image of the
$T^j$-coefficient on marked polynomials of degree $\le j$;
multiplication by $T$ gives $L_j\subset L_{j+1}$ whenever both are
defined. Lift each new
vector at level $j$ of a basis adapted to this chain to a marked
polynomial $P_i$ of degree $j$. Successive differences of dimensions give
\[
 f_Y(D)=\sum_{j=0}^{ND-1}\dim L_j=\sum_i(ND-\deg P_i).
\]
The leading vectors are independent, so the $P_i$ are independent
over $F(T)$ (clear denominators and take leading terms of a putative
relation).

Let $\Sigma_s$ be the $F(T)$-span of the $P_i$ and their derivatives
of order $\le s$. The first $s$ with $\Sigma_{s+1}=\Sigma_s$ gives a
space stable under differentiation (product rule), and since
$\Sigma_0\ne0$, $s\le b$ suffices. A reduced row-echelon basis of
this stable space has constant entries: each differentiated basis row
lies in the space and has all pivot entries zero, so it vanishes. In
characteristic zero the constants of $F(T)$ are $F$ (differentiate a
reduced fraction), so the space is $S\otimes F(T)$ for some
$S\subset F^b$.

Complete the $P_i$ to a basis over $F(T)$ by these derivatives. In a
constant basis of $S$ their determinant is a nonzero polynomial of
degree $\le ND\dim S-f_Y(D)$, by the degree identity and the bound
$ND$ for each added column. At $a$ change the constant basis so that
$q_{M_a}(S)$ coordinate forms annihilate $S\cap M_a$; each
corresponding row vanishes to order $\ge(mN-b)_+$, since the
undifferentiated polynomials satisfy the marks and have coefficients
in $S$, and the basis change rescales the determinant by a constant.
Summing these orders over the distinct sites proves the upper bound,
since $b\sum_a q_{M_a}(S)\le b^2 n$.
\end{proof}

Fix $g,k$, $m=gk$, and let $N\to\infty$ in the notation of
Section~\ref{poly}. By Lemma~\ref{derdet}, for every $g,k$ and finite
marked $Y$, $A_Y\to A_Y^\infty$. Put
\[
          F_{g,k}(x)=\int_{\mathcal B}
                        A^\infty_{X(x,z)}\dd\lambda(z).
\]
The count is invariant under affine changes of the site coordinate
transporting the marks (substitution preserves degree and multiplies
each Taylor coefficient by a nonzero scalar), so $F_{g,k}$ descends
to $C_F$. It is continuous there: near a fixed $x$, restricting $x_f$
to a small open neighborhood keeps the finite lattice and congruence
data fixed; since the infinite components stay bounded away from
$0$, only finitely many sites meet the archimedean box in this
neighborhood; for almost every $z$ these avoid the translated
boundaries at $x$, so the integrand is locally constant there, and
dominated convergence applies. The same argument gives measurability
of all finite rank functions below.

Fix $h_0>0$. For $\pp$ outside a finite set independent of $g,k$ and
all $j\ge0$, put $x'=xu_\pp^j$. The cells of $X(x',z)$ of radius
$q_\pp^{\operatorname{ord}_\pp x}$ are exactly
\begin{equation}\label{cellbox}
            a+X(x,z+x'a)\qquad(a\in X(x',z)),
\end{equation}
since at $\pp$ the extra restriction on $c-a$ is exactly
$x_\pp(c-a)\in\OO_{F_\pp}$ and the other components of $x,x'$
coincide; the marks agree after translation as $\pp\nmid\mathfrak n$.
By Lemma~\ref{boxpoints} each cell has $\ge\eta/v$ sites for small
$v$, and the radius $\rho_x$ works for it with
$R_0/v\le h_0^2(\eta/v)\ell_\pp$, excluding only the primes with
$\ell_\pp<R_0/(h_0^2\eta)$ and the exceptions to \eqref{fixedradius}.
Thus Theorem~\ref{markedcomparison} applies with $s_\pp=\eta/v$,
$h=h_0$ and global radius $\rho_{x'}$, and by \eqref{cellbox} and
\eqref{reroot} the mean of $\mathcal D_\pp$ in the limit is exactly
\[
                   F_{g,k}(x)-F_{g,k}(x') .
\]
Hence
\begin{equation}\label{countone}
 F_{g,k}(xu_\pp^j)\le F_{g,k}(x)+(dc_m+a_m)h_0 .
\end{equation}
By the infimum argument of Section~\ref{qualitative}, $F_{g,k}$
converges as $v\downarrow0$ for fixed $g,k$. Simultaneously, for a
finite set $\mathcal T$ of admissible primes with $|x u_\pp^{-1}|$
sufficiently small for all $\pp\in\mathcal T$, the same argument at
the common larger site set $X(x,z)$ gives
\[
 h_0\eta\sum_{\pp\in\mathcal T}\frac{\ell_\pp}{q_\pp}
  (F_{g,k}(x/u_\pp)-F_{g,k}(x)-a_m h_0)_+
     \le dc_m R_0,
\]
with $s_\pp=\eta/(v q_\pp)$: multiply \eqref{arithmetic} by $v$ and
use convexity of the positive part after integration. For fixed
$x,\mathcal T$ the site counts are bounded in $z$, so the finite
errors vanish.

\begin{theorem}[An ordinary prime-power comparison]\label{boxpower}
For $z\in\mathcal B$ let $V(x,z,i)$ denote $V_{X(x,z)}(0,i)$
if $M(z)=F^b$, and $0$ otherwise. Fix $g\ge1$. There is a finite
set of primes, independent of $k$, such that for each $k\ge1$, all
$x$ with $v=|x|$ sufficiently small depending on $g,k$, every
$\pp$ outside it, $j\ge0$, $h\ge1/g$ and $L=\lceil hmN/v\rceil$,
\begin{equation}\label{boxprime}
 \limsup_N\int_{\mathcal B}\frac1m\sum_{i=0}^{m-1}
 d_L\big(V(xu_\pp^j,z,i),V(x,z,i)\big)\dd\lambda(z)
       \le (16+\eta^{-1}+4d/3)h .
\end{equation}
The logarithmic depth is $L\ell_\pp/N\to hm\ell_\pp/v$.
\end{theorem}
\begin{proof}
Take $h_0=\min(g^{-2},1/(g\eta))$ and exclude the primes specified
above for this $h_0$. By uniformity in Lemma~\ref{boxpoints}, for
small $v$ the shares of unrestricted sites in the global box for
$x'=xu_\pp^j$ and in all cells differ by $\le1/g$. Apply
Theorem~\ref{jetcomp} with $h_0$ for its $h$ and $h'=h/\eta\ge h_0$.
In its sum over sites $a$, by \eqref{cellbox} and translation in $F$
(which does not change the Taylor variable at the new center) the two
jet spaces are the pair at $z+x'a$. Include the other sites with
value $0$, use \eqref{reroot} for $x'$, integrate, and take
$\limsup_N$ with $x,\pp,j$ fixed. The bound becomes
\[
  10/g+2a_m h/\eta+
   2(g+1)\{F_{g,k}(x)-F_{g,k}(x')+(2dc_m+a_m)h_0\}.
\]
By \eqref{countone} and the convergence it implies, the count
difference is $\le g^{-2}$ for all sufficiently small $v$,
independently of $\pp,j$. Now $c_m\le1/6$, $a_m\le1/2$,
$2(g+1)\le4g$ and $1/g\le h$ give \eqref{boxprime}.
\end{proof}

Here $N\to\infty$ first, at fixed $\pp$ and $j$; the bound and the
threshold for $v$ hold for all indicated primes and powers, but it
does not follow that one finite $N$ gives this accuracy for unbounded
$j$. The factorial choice of Section~\ref{qualitative} explains the
subsequent depth normalization. Passing to an actual family $A$ in a
single height space still requires the compatibility and separation
properties discussed below.

\subsection{Why ordinary marks can lose all separation}\label{collapse}
\sectionopening{In this subsection, we bound in Theorem~\ref{losssep} the averaged distance between the value spaces of two marked sets with similar mark proportions, and deduce Corollary~\ref{boxcollapse}.}
Estimate \eqref{boxprime} has a limitation: for fixed-dimensional marks the
translates in it have asymptotically the \emph{same} values in the
averaged rank metric, even in characteristic zero. The following
quantitative result also covers some growing dimensions and needs no
restriction on the sites beyond distinctness.

By Lemma~\ref{derdet} every $A_Y^\infty$ exists along the full
sequence, with formula obtained by substituting the maximum in
\eqref{derdetbound} for $f_Y(D)/N$ at $D=\alpha n-lu_Y$; so the
limiting count depends only on the mark proportions. For the
\emph{spaces} one needs control of their intersections.

Let $d_0$ be the distance of Section~\ref{jets} in characteristic
zero, with rank $\dim_F/(bN)$. Then $d_L(V,W)\le d_0(V,W)$ at every
prime and depth $L>0$, since reduction preserves normalized ranks and
the reduction of an intersection lies in the intersection of the
reductions.

\begin{theorem}[Loss of separation]\label{losssep}
Let $Y,Y'$ use the same finite list of marks, with unrestricted
roots $a,a'$ respectively. Fix probabilities $p_M$ on that list
and put $e_Y=\sum_M|\#\{c\in Y:M_c=M\}/|Y|-p_M|$, and likewise
for $Y'$. For any integer $1\le w\le m$,
\begin{equation}\label{losssepbound}
 \frac1m\sum_{i=0}^{m-1}d_0(V_Y(a,i),V_{Y'}(a',i))
 \le \frac{4w}m+\frac{6b}{wN}+\frac{6m}{w}(e_Y+e_{Y'}).
\end{equation}
If $F^b=\bigoplus_\nu E_\nu$ splits every mark as
$M=\bigoplus_\nu(M\cap E_\nu)$, one may replace $b$ on the
right by $b_*=\sum_\nu(\dim E_\nu)^2/b$.
\end{theorem}
\begin{proof}
Set
\[
 G(t)=\max_{S\subset F^b}
    \left(t\dim S-m\sum_M p_M q_M(S)\right),\qquad
 U_i=\frac{G(i+w)-G(i)}{bw},\quad L_i=U_{i-w}.
\]
Choose a maximizer $S_i$ at each $i$. As $G$ is convex, being a max
of affine functions with slopes in $[0,b]$,
$0\le L_i\le\dim S_i/b\le U_i\le1$. Put $n=|Y|$. The lemma gives,
for every integer $t$,
\[
  -mb e_Y\le f_Y(nt)/(Nn)-G(t)
                           \le mb e_Y+b^2/N.
\]
The lower bound at $t=i$ still holds, by the equation count, for the
dimension $f_{Y,i}$ of the space restricted to $S_i$-valued
polynomials.

For any degree parameter $D$, the image of the first $N$ Taylor
coefficients at $a$ has dimension $f_Y(D)-f_Y(D-1)$: division by
$(T-a)^N$ identifies the kernel, as $a$ is unrestricted and the
divisor is a unit at the other sites. By inclusion of images these
increments are nondecreasing in $D$, also after restriction to $S_i$.
With $V=V_Y(a,i)$ and $\epsilon_Y=b/(wN)+2me_Y/w$ this gives
\begin{align*}
 \frac{\dim V}{bN}
 &\le \frac{f_Y(n(i+w))-f_Y(ni)}{bNnw}
                       \le U_i+\epsilon_Y,\\
 \frac{\dim(V\cap S_i^N)}{bN}
 &\ge \frac{f_{Y,i}(ni)-f_{Y,i}(n(i-w))}{bNnw}
                       \ge L_i-\epsilon_Y,
\end{align*}
where $S_i^N$ is the space of jets with coefficients in $S_i$; the
first line compares the increment at $ni+1$ with the average starting
there, the second uses the preceding average and the ambient upper
bound at $i-w$.

Hence $d_0(V,S_i^N)\le2(U_i-L_i)+3\epsilon_Y$, with the same $S_i$
for $Y'$. Apply the triangle inequality and
$\sum_{i=0}^{m-1}(U_i-L_i)\le w$ (cancellation). Finally, under a
common splitting the characteristic-zero distance is the sum of the
block distances weighted by $\dim E_\nu/b$; keeping the original
labels even if some restricted marks coincide, this proves the last
assertion, with no integrality condition on the splitting.
\end{proof}

\begin{corollary}\label{boxcollapse}
For the partition of Section~\ref{ordinarybox}, as
$|x|,|x'|\to0$ and $m\to\infty$, if $b_*=o(mN)$ then
\[
 \sup_{z\in\mathcal B}
   \frac1m\sum_{i=0}^{m-1}d_0(V(x,z,i),V(x',z,i))\longrightarrow0 .
\]
This holds at every prime and depth simultaneously. The subspaces
assigned to a fixed finite partition may vary, provided both boxes
use the same assignment at each step.
\end{corollary}
\begin{proof}
Use the partition cells as labels and their measures as $p_M$; the
discrepancies tend uniformly to $0$ by Lemma~\ref{boxpoints}. At
restricted roots both spaces are $0$. Otherwise take
$w=\min(m,\lceil m\sqrt{b_* /(mN)+e_Y+e_{Y'}}\rceil)$ in
\eqref{losssepbound} and use contraction under reduction.
\end{proof}

For example, any three proper nonzero subspaces $A,B,C$, together
with $0$ and $F^b$, admit such a splitting with blocks of dimension
$\le2$. First split off $A\cap B\cap C$ by a projection onto it,
which preserves all three. In the complement project onto $A\cap B$
annihilating $C$ (possible as the triple intersection is now $0$);
this again preserves all three; repeat for the other pairs. With
pairwise intersections $0$, choose a basis $a_i+b_i$ of $C\cap(A+B)$,
$a_i\in A$, $b_i\in B$; both lists are independent by injectivity of
the corresponding projections, and each pair spans a plane. Extend
the two lists to bases of $A$ and $B$ and take a complement of
$C\cap(A+B)$ in $C$, disjoint from $A+B$; the remaining basis
vectors, including those completing $F^b$, give lines. Thus
increasing dimension alone with these three marks cannot yield
separation.

The obstruction concerns ordinary Taylor conditions with jointly
controlled mark dimension and jet length. A construction using more
general rank spaces, or taking the dimension limit first, requires an
independent proof that the marks retain separation; the prime
congruence alone cannot provide it.

\subsection{Heights of approximating values}\label{jetheights}
\sectionopening{In this subsection, we prove in Proposition~\ref{heightapprox} an unconditional height bound for approximations of the Taylor value spaces, and bound in Lemma~\ref{pluckerloss} the loss of rank distance under reduction.}
 For an $F$-subspace $D$ of a coordinate space let
$\xi_D$ be the exterior product of a basis ($\xi_0=1$) and put
\[
 \mathcal H(D)=\frac{1}{bN^2}
 \left(\sum_{\sigma:F\hookrightarrow\C}\log\|\sigma\xi_D\|_2+
       \sum_{\pp}\log\|\xi_D\|_\pp\right),
\]
with the maximum norm of coordinates at finite places. By the product
formula $\mathcal H(D)$ is independent of the basis, and
$\mathcal H(D)\ge0$ by comparison with any one nonzero coordinate.
The same normalization is used for subspaces of products of
coordinate spaces.

For any coordinate projection $\pi$,
\begin{equation}\label{wedgecost}
      \mathcal H(D\cap\ker\pi)+\mathcal H(\pi D)\le\mathcal H(D).
\end{equation}
Indeed, take a basis of the kernel followed by lifts of a basis of
the image; the wedge coordinates using exactly $\dim\pi D$ projected
positions are, up to sign, all pairwise products of the two sets of
exterior coordinates, and restricting to these positions does not
increase either norm.

\begin{proposition}\label{heightapprox}
For a marked set $Y$ of $n$ sites with radius $(\rho,R)$, there
are subspaces $V'_a(i)\subset F^{bN}$, $a\in U_Y$, $0\le i<m$,
such that
\begin{align}
 V_Y(a,i)&\subset V'_a(i)\subset V_Y(a,i+3),\notag\\
 \sum_{a,i}\mathcal H(V'_a(i))
   &\le dR n m^2c_m+\sigma_N mn.\label{heightsum}
\end{align}
Here $\sigma_N$ uses the data for $Y$. For each $a$,
$\sum_i d_0(V_Y(a,i),V'_a(i))\le3$, and likewise for $d_L$ at every
prime and depth.
\end{proposition}
\begin{proof}
Use the joint windows of Section~\ref{jets} with $k=1$, $g=m$, and
write $S_{\alpha,l},W_{\alpha,l}$ for the spaces at $\alpha$. Let $J$
be the full jet matrix at $\alpha$, with $p=bn\alpha N$ columns and
$D=bmnN$ rows, and $A$ the matrix, of rank $r$, of independent rows
spanning the imposed equations on its input at $l=0$. Then
$S_{\alpha,0}=J\ker A$ has exterior coordinates proportional to
\[
                \det\begin{pmatrix}A\\J_I\end{pmatrix},
                  \qquad |I|=p-r
\]
(multiply on the right by a change of basis whose last $p-r$ columns
span $\ker A$; expansion along the first $r$ rows leaves a nonzero
common factor times these minors). These determinants are integral.

As in \eqref{matrixloss}, a nonzero determinant has $\le bn$ rows
with a given jet index, counting both rows of $J$ of that index and
their combinations in $A$. At an embedding, factor $e^{Ri}$ from a
row of index $i$ and $e^{-Rv}$ from a column of index $v$; the
remaining entries are $\le C_*$ by \eqref{cauchyjet}. Taking the
largest $p$ available row indices and subtracting all input indices,
the total exponent is $\le RbnN^2\alpha(m-\alpha)$. The remaining
determinant has modulus $\le D^{D/2}C_*^D$ by successive orthogonal
projection of rows (which does not increase lengths), and there are
$\le D^D$ coordinates (also if $D=1$). Thus
\[
       \mathcal H(S_{\alpha,0})
           \le dR n\alpha(m-\alpha)+\sigma_N mn .
\]
At each $l$ the kernel of the window projection on $S_{\alpha,l}$ is
$S_{\alpha,l+1}$. Telescoping \eqref{wedgecost}, summing over
$0\le\alpha<m$ and using $\sum_\alpha\alpha(m-\alpha)=m^3c_m$, some
$0\le l<m$ satisfies
\[
   \sum_\alpha\mathcal H(W_{\alpha,l})
                         \le dR n m^2c_m+\sigma_N mn .
\]

Put $u=u_Y$, $q=\lfloor lu/n\rfloor+2$, $\alpha=i+q$. For $\alpha<m$
project $W_{\alpha,l}$ to each unrestricted site in turn, restricting
the source to the kernel of all preceding projections, and let
$V'_a(i)$ be the images; \eqref{wedgecost} telescopes again. Since
$lu+n<qn\le lu+2n$, the proof of \eqref{jetinclusions} with
$A=\Phi_a^{-1}$ (lower) and $A=\Phi_a$ (upper) gives the two
inclusions; in the lower one every other component can be set to
$0$, so all preceding kernels are respected, and the coordinates on
the projected spaces are never changed to measure heights. For
$\alpha\ge m$ take the whole space, of height $0$; it lies in
$V_Y(a,i+3)$ since $(i+3)n\ge m(n-u)$, as in \eqref{jetinclusions}.
As the selected $\alpha<m$ are distinct, \eqref{heightsum} follows.
Finally $\dim V_Y(a,i)$ increases within $[0,bN]$, giving the distance
bound by telescoping over intervals of length $3$.
\end{proof}

Apply this construction to the boxes, with $\rho_x$ fixed for each
$x$, the least minimizing $l$, and a translation invariant order on
the sites (e.g.\ lexicographic in a rational basis of $F$). As
translating the sites changes neither the jet matrix, its row
constraints nor the order, the value at $a$ is the new value at $0$
with root $z+xa$; write it $V'(x,z+xa,i)$, with $V'=0$ at restricted
roots. All choices are measurable in $z$ since the marked
configurations are countable. By \eqref{reroot} and \eqref{heightsum},
for $0<v=|x|\le1$,
\begin{equation}\label{boxheight}
 \int_{\mathcal B}\frac1m\sum_i\mathcal H(V'(x,z,i))\dd\lambda(z)
 \le dc_m R_0 m/v+\sup_z \sigma_N(X(x,z)).
\end{equation}
The last term tends to $0$ as $N\to\infty$ for fixed data and $x$.
By the triangle inequality, replacing both values in \eqref{boxprime}
by their approximations costs $\le6/m$.

\begin{lemma}[Loss under reduction]\label{pluckerloss}
For subspaces $V,W\subset F^{bN}$, any finite set of primes and any
integers $L_\pp\ge1$,
\[
 \sum_\pp\frac{L_\pp\ell_\pp}{N}
              \big(d_0(V,W)-d_{L_\pp}(V,W)\big)
 \le 2\big(\mathcal H(V)+\mathcal H(W)
       -\mathcal H(V\cap W)-\mathcal H(V+W)\big).
\]
\end{lemma}
\begin{proof}
Complete a basis $u$ of $V\cap W$ by lists $v,w$ to bases of $V,W$,
and at each place form
\[
 \frac{\|u\wedge v\|\ \|u\wedge w\|}
      {\|u\|\ \|u\wedge v\wedge w\|},
\]
writing each list for its wedge. By cancellation of determinants
this ratio is invariant under adapted basis changes. At infinity it
is $\ge1$: in the volume formula project $w$ orthogonally off the
span of $u,v$ instead of just $u$.

At $\pp$ use saturated integral bases for the three smaller spaces,
chosen compatibly by local diagonalization since their quotients by
the common lattice are torsion free; their three wedge norms are $1$.
The remaining norm is $q_\pp^{-\sum_j t_j}$, with $t_j$ the
valuations of the nonzero diagonal entries of the combined columns,
since the maximum norm of maximal minors is unchanged by invertible
integral operations. The image of these columns at depth $L$ is
$\bar V+\bar W$, so by the diagonal rank formula
\[
 d_0(V,W)-d_L(V,W)=\frac2{bN}\sum_j\min(1,t_j/L).
\]
Take logarithms, sum and divide by $bN^2$ to conclude.
\end{proof}

Thus these ordinary spaces have both a depth comparison and an
averaged height bound at the indicated scale, while
Corollary~\ref{boxcollapse} still holds for their approximations by
the same $6/m$ comparison: the two bounds are compatible with
complete loss of separation.

\subsection{A uniform obstruction on long intervals of scales}\label{longrange}
\sectionopening{In this subsection, we bound in Theorem~\ref{longobstruction} the measure of scales at which ordinary markings give a fixed positive separation, uniformly in the marks and dimension.}
The limit for fixed marks leaves open whether a new list of marks,
dimension and partition for each interval of scales could give a
fixed positive separation on arbitrarily long intervals. For ordinary
marks it cannot: we bound the measure of all scales and directions
giving such separation.

For $x$ and $x'$ id\`eles write
\[
 \mathcal D_{m,N}(x,x')=
 \int_{\mathcal B}\frac1m\sum_{i=0}^{m-1}
 d_0(V(x,z,i),V(x',z,i))\dd\lambda(z).
\]
It is invariant under \emph{simultaneous} principal rescaling of
$x,x'$, since it makes the same invertible linear change of Taylor
variable in both spaces. So for fixed $u$, $\mathcal D_{m,N}(x,ux)$
descends to $C_F$, measurable by the finite configurations argument
of Section~\ref{ordinarybox}. The assertion concerns rank distance
before reduction.

\begin{theorem}\label{longobstruction}
There is $v_0>0$ depending only on $F$ and the box such that
for every finite marked partition as above, every $u$ with
$|u|=1$, $0<\delta\le1$ and $m\ge16/\delta$,
\begin{align}
 &\operatorname{vol}\left\{x\in C_F: |x|<v_0,\quad
       \limsup_{N\to\infty}\mathcal D_{m,N}(x,ux)\ge\delta\right\}
       \notag\\
 &\hspace{28mm}\le
        8\,\frac{dR_0}{6\eta}\left(\frac{64}{\delta^2}\right)^2 .
 \label{longbound}
\end{align}
The right side is independent of $b$, the heights of all equations,
the partition and $m$.
\end{theorem}
\begin{proof}
For probabilities $\lambda_M'$ on the list define
\[
 g_{\lambda'}(t)=
   \max_S\left(t\,\frac{\dim S}{b}
          -\frac{m}{b}\sum_M\lambda_M' q_M(S)\right).
\]
Let $g_z$ be this function for the empirical frequencies of
$X(x,z)$ and $g$ for the true box masses. By \eqref{reroot} the mean
of the empirical frequency vector is the vector of true masses, so
\[
 e_x(t)=\int g_z(t)\dd\lambda(z)-g(t)\ge0,\qquad
 J(x)=\frac1{m^2}\sum_{i=0}^{m-1}e_x(i).
\]
For $t\le0$ the zero subspace is a maximizer, and for $t\ge m$ so is
$F^b$, since $q_M(F^b)-q_M(S)\le b-\dim S$; hence $e_x(t)=0$ for
$t\notin(0,m)$. As for the counts, $J\ge0$ is continuous, and
$J(x)\to0$ as $|x|\to0$ by Lemma~\ref{boxpoints} for the given
partition.

\proofstep{Integrating the arithmetic comparison}
In \eqref{arithmetic} we may average only over $\alpha$ with $l=0$,
replacing $A_Y$ by $\sum_{\alpha<m}R_Y(\alpha,0)/(m^2 n_Y)$, since
the last averaging step of its proof uses bounds independent of $l$.
By Lemma~\ref{derdet} the modified count in the limit is the average
defining $J$ before subtracting the global term. Hence the
simultaneous comparison of Section~\ref{ordinarybox} gives, for each
fixed $h>0$,
\[
 h\eta\sum_{\pp}\frac{\ell_\pp}{q_\pp}
        (J(x/u_\pp)-J(x)-h/2)_+\le dR_0/6,
\]
summed over any finite set of $\pp$ outside fixed exceptions with
$|x/u_\pp|<v_0$, using $a_m\le1/2$, $c_m\le1/6$. Take $v_0\le1$
small enough for the lower bound $\eta/v$ on the number of sites,
independently of all marks; the other restrictions, including the
modulus of the partition and the radius inequality, exclude only
finitely many primes for fixed $h$ and partition.

Multiply the summands by a continuous cutoff in $[0,1]$ at
$y=x/u_\pp$, supported on a compact subset of $\{|y|<v_0\}$, and let
$|x|\to0$. For each $x$ only finitely many primes contribute, and
every fixed exception eventually disappears. Lemma~\ref{qual} in its
weighted form, with inversion of the argument, gives the Haar
integral; the term $J(x)$ can be removed at a cost tending to $0$,
since the weighted mass against the cutoff stays bounded. Letting the
cutoffs increase to $1$,
\begin{equation}\label{weakheight}
    \int_{|y|<v_0}(J(y)-h/2)_+\dd y
                     \le \frac{dR_0}{6h\eta}.
\end{equation}
The data are fixed before passing to the limit, and the estimate no
longer depends on the finite exceptional set.

\proofstep{Distance to common comparison spaces}
For $0\le i<m$ let $S_i$ maximize $g$ at $i$, $r_i=\dim S_i/b$, and
$l_{z,i}(t)$ the affine term for $S_i$ in $g_z(t)$. Let $D_{z,i}$ be
the distance from $V(x,z,i)$ to $S_i^N$ at unrestricted roots and to
$0$ otherwise. For any integer $1\le w\le m$ the two difference
estimates of Theorem~\ref{losssep}, used \emph{before} replacing
empirical by true frequencies, give
\begin{align*}
 D_{z,i}\le{}&
    \frac{g_z(i+w)-g_z(i)}{w}+r_i
       -2\frac{l_{z,i}(i)-g_z(i-w)}{w}+\frac{3b}{wN},
\end{align*}
using the equation count on $S_i$ at $i$ and Lemma~\ref{derdet} for
the ambient space at the other endpoints. The right side stays
nonnegative at restricted roots. By the affine minorant and convexity
the last difference quotient is at most both $r_i$ and the forward
quotient.

Now $\int l_{z,i}(i)\dd\lambda=g(i)$; by the same slope telescoping as
before the contribution of $g$ to the average over $i$ is $\le2w/m$;
$\sum_i(e_x(i+w)-e_x(i))\le0$ and $\sum_{i=0}^{m-1}e_x(i-w)\le m^2J(x)$.
Hence
\[
 \int\frac1m\sum_i D_{z,i}\dd\lambda(z)
          \le \frac{2w}{m}+\frac{2m}{w}J(x)+\frac{3b}{wN}.
\]
The same comparison spaces work for $ux$, as the root mark is $M(z)$
in both boxes. With $w=\lceil\delta m/8\rceil$, $4w/m\le3\delta/4$ and
$2m/w\le16/\delta$, so by the triangle inequality, on the set in
\eqref{longbound},
\[
                 J(x)+J(ux)\ge s,\qquad s=\delta^2/64 .
\]
Take $h=s/2$ in \eqref{weakheight}; on this set the two positive parts
for $x,ux$ sum to $\ge s/2$. As multiplication by $u$ preserves the
domain and its measure, \eqref{longbound} follows.
\end{proof}

The order of limits matters: on any one interval the marking rule
must be common to the interval, though it may have arbitrarily many
labels and depend on the interval. The theorem takes no supremum over
different markings at individual points of the interval, and does not
require the original dimension to be bounded across intervals.

\subsection{Two weighted flags and the obstruction to their realization}\label{twoflags}
\sectionopening{In this subsection, we show in Proposition~\ref{flagsep} that two weighted flags satisfying \eqref{witness} force separation, and deduce in Corollary~\ref{nowitness} that ordinary flags cannot do so on arbitrarily long intervals of scales.}

A decreasing weighted flag $Q$ consists of
$F^b=Q_1\supset\cdots\supset Q_{l+1}=0$ and real numbers
$\beta_1<\cdots<\beta_l$. Write $r=\dim/b$ on $F^b$ and
$r=\dim/(bN)$ on the space of jets, where the flag is repeated on all
coefficients; in either case $d_0(V,W)=rV+rW-2r(V\cap W)$. Put
\[
 Q[V]=\sum_{j=1}^l\beta_j
          \big(r(V\cap Q_j)-r(V\cap Q_{j+1})\big)
\]
(with the repeated spaces on jets). $Q$ is centered if its value on
the whole space is $0$; its second moment is the value on the whole
space with $\beta_j$ replaced by $\beta_j^2$. If it is $\le B$, then
\begin{equation}\label{flagmodulus}
             |Q[V]-Q[W]|\le\sqrt{B d_0(V,W)}.
\end{equation}
Indeed each graded multiplicity increases under inclusion (injection
into the corresponding quotient). Subtracting the multiplicities of
$V\cap W$ from both lists, the absolute differences are bounded
termwise by the full multiplicities and sum to $\le d_0(V,W)$; apply
Cauchy--Schwarz with these as weights.

Let $Y,Y'$ have unrestricted roots $a,a'$, sizes $n,n'$, $M,M'$
restricted sites, proportions $\alpha=M/n$, $\alpha'=M'/n'$, and
marks $M_y$. Assume $M'>0$ and all restricted marks on $Y'$ have rank
$s$. For $c,\epsilon,B>0$, $\xi\ge0$, suppose there are centered
flags $Q,R$, with $Q$ of second moment $\le B$, and $\Phi,t$ with
$|\Phi|\le1$, such that
\begin{align}
 Q[M_y]&\ge\Phi-\xi &&(y\text{ restricted in }Y),\notag\\
 R[M_y]&\ge-\xi &&(y\text{ restricted in }Y'),\notag\\
 Q[V]+R[V]&\le\Phi+t(rV-s)+
             \epsilon\min(0,rV-s+c) &&(V\subset F^b).
 \label{witness}
\end{align}
In the first two lines the mark is taken in the indicated
configuration. The last inequality holds for repeated flags on
\emph{every} jet subspace: filter it by setting the first $j$
coordinates (each a copy of $F^b$) successively to $0$. For any flag
step the graded images of the intersection lie in the intersections
of the graded images, and by summation by parts the flag value is
the lowest weight times the rank plus a positive combination of ranks
of intersections with the other steps; so the value is at most the
average over the graded images in $F^b$, and the right side of
\eqref{witness} is concave in rank, proving the claim.

\begin{proposition}\label{flagsep}
With the preceding hypotheses put
\[
 \gamma_N=\max_{0\le D\le mM'}
       \frac{D(s-c)-f_{Y'}(D)/(bN)}{mM'}
\]
over integers $D$. Then
\begin{align}
 &\frac1m\sum_{i=0}^{m-1}
         d_0(V_Y(a,i),V_{Y'}(a',i))\notag\\
 &\quad\ge\frac1B
     \left(\epsilon\alpha'\gamma_N+\Phi(\alpha-\alpha')
          -\xi(\alpha+\alpha')-2\sqrt{B/m}\right)_+^2.
 \label{sepgain}
\end{align}
\end{proposition}
\begin{proof}
Let $S_j$ be the jet image at $a$ for degree parameter $j+1$. By the
division argument of Theorem~\ref{losssep},
$\sum_{j<D}rS_j=f_Y(D)/(bN)$. At $D=mn$ all orders $0,\ldots,mN-1$
at all sites can be prescribed simultaneously (the unrestricted
interpolation map has zero kernel by divisibility, and the dimensions
agree). Hence
\[
 \sum_{j<mn}rS_j=m\sum_{y\in Y}rM_y,\qquad
 \sum_{j<mn}Q[S_j]\ge m\sum_{y\in Y}Q[M_y].
\]
For the inequality restrict all coefficients to each step of $Q$ and
argue likewise with the marks intersected with this step; the jet
images lie in the corresponding intersections; sum by parts as above.

On $Y'$ the steps $S'_j$, $j\ge mM'$, are full (multiply by the
product of the required factors at all restricted sites). Thus
$\sum_{j<mM'} rS'_j=mM's$ and all subsequent flag scores vanish. Sum
\eqref{witness} over the first $mM'$ steps, using the extra term
$\epsilon(rS'_j-s+c)$ up to a maximizing $D$ and $0$ afterwards; the
$t$-term cancels, and
\[
 \frac1{mn}\sum_{j<mn}Q[S_j]\ge\alpha(\Phi-\xi),
 \quad
 \frac1{mn'}\sum_{j<mn'}Q[S'_j]
       \le\alpha'(\Phi+\xi-\epsilon\gamma_N),
\]
using the lower bound for the sum of $R$ on $Y'$. In a block
$in\le j<(i+1)n$, $d_0(S_j,S_{in})\le rS_{(i+1)n}-rS_{in}$ by nesting,
so the averaged distances are $\le1/m$ and, by \eqref{flagmodulus},
replacing each block by its first term costs $\le\sqrt{B/m}$ in the
averaged score. Doing this on both sides and applying
\eqref{flagmodulus} to the paired samples with Cauchy--Schwarz gives
\eqref{sepgain}.
\end{proof}

\proofstep{A short degree range}
Suppose $M'\ge2$ and any two distinct restricted sites in $Y'$
have marks with intersection rank $\le s-2c$. For ordinary
marks and even $m$,
\begin{equation}\label{shortdirect}
                \gamma_N\ge c/2-b/(mN).
\end{equation}
Indeed, for every $S\subset F^b$ and such a pair $A,B'$ of marks,
\[
 q_A(S)+q_{B'}(S)\ge \dim S-b(s-2c)
\]
by the dimension formula in $S$; averaging over ordered distinct
pairs and applying Lemma~\ref{derdet} to the restricted sites alone
at $D=mM'/2$ gives
$f_{Y'}(D)/(bN)\le D(s-2c)+b M'/N$.

A second proof, with a weaker constant, indicates how to replace the
derivative determinant. Suppose the restricted sites are exactly
those in the inner half-box $\max_{v\mid\infty}|z_v|^{\rm ord}\le1/2$
after translation to their marked positions. For all sufficiently
small $v'=|x'|$ the restricted sites can be partitioned into prime
cells of sizes in $[2,K]$ for a fixed $K$: choose a small fixed
$d_0'>0$ and, by Lemma~\ref{qual}, a prime with
$d_0'/2<q_\pp v'<d_0'$; in each nonempty cell use \eqref{cellbox}
with $x=x'/u_\pp$ and count only the sites in the half-box; for
$d_0'$ small the lattice estimate of Lemma~\ref{boxpoints} gives
between $2^{-d}\eta/(q_\pp v')$ and $3\eta/(q_\pp v')$ of them, which
supplies $K$ and the lower bound. For fixed $h>0$ and small $v'$ the
radius of this smaller box is $\le2R_0/d_0'\le 2h^2\ell_\pp$, so the
cell comparison applies to the restricted set alone with $s_\pp=2$.

For $m\ge K$ take $j=\lfloor m/K\rfloor$ and $D=j M'$. On a cell $B'$
the degree is $<Nj|B'|\le Nm$, so by Taylor expansion all
coefficients lie in both marks of any distinct pair there. Using
\eqref{lossdifference} and \eqref{cellloss} with $\alpha=j$, $l=0$
and discarding the nonnegative global loss,
\[
 \frac{f_{Y'}(D)}{bN}
     \le D(s-2c)+(1/2+d/4)h mM'+mM'\epsilon_{\pp,N}.
\]
With $h=c/(4K(1/2+d/4))$ and $j\ge m/(2K)$ this gives
$\liminf_N\gamma_N\ge c/(4K)$. The calculation uses only the stated
rank comparisons, the rank bound on short cells and vanishing errors,
which matters when the ranks come from another construction.

\begin{corollary}[Obstruction for pairs of flags]\label{nowitness}
Fix $|u|=1$ and $c,\epsilon,B>0$. Suppose a finite partition assigns
ordinary subspaces of $F^b$ on the half-box and $F^b$ outside. Let
$\mu=2^{-d}$ and $0<\xi\le\min(\mu/2,\epsilon c\mu/24)$. Consider
intervals $0<a_0\le |x|\le b_0$ such that for every such $x$ and
almost every $z$ outside the half-box:
\begin{enumerate}
 \item for $Y=X(x,z)$, $Y'=X(ux,z)$ the marks on the half-box are
 restricted, and those in $Y'$ have a common rank $s$ and pairwise
 intersection ranks $\le s-2c$ at distinct sites;
 \item there are flags and numbers, possibly depending on $x,z$,
 satisfying \eqref{witness}.
\end{enumerate}
For $b_0$ sufficiently small depending only on $F$ and $\xi$,
the logarithmic length $\log(b_0/a_0)$ is bounded independently
of the marking, dimension and flags.
\end{corollary}
\begin{proof}
Since only the half-box is counted, by Lemma~\ref{boxpoints}
decreasing the upper threshold below $v_0$ ensures $M'\ge2$,
$\alpha'\ge\mu/2$ and $|\alpha-\alpha'|\le\xi$ uniformly. In
\eqref{sepgain} take $m$ even with $2\sqrt{B/m}\le\epsilon c\mu/16$.
By \eqref{shortdirect} the $\liminf_N$ of the quantity in parentheses
is $\ge\epsilon c\mu/4-3\xi-\epsilon c\mu/16\ge\epsilon c\mu/16$. The
roots outside the half-box have measure $1-\mu$, so by Fatou's lemma
$\liminf_N\mathcal D_{m,N}(x,ux)\ge\delta$, where
\[
           \delta=\min\left(1,\frac{1-\mu}{B}
                                  (\epsilon c\mu/16)^2\right)>0 .
\]
Choosing also $m\ge16/\delta$, the whole interval lies in the set of
\eqref{longbound}, and its Haar measure is its logarithmic length.
\end{proof}

So ordinary flags of very large finite dimension cannot give this
form of uniform separation. Here $N$ is auxiliary and may be sent to
infinity after \emph{any} one choice of the finite marks. The
conclusion does not apply to flags in a lattice with a different
rank; for such a lattice one must establish that rank, its
compatibility with the arithmetic comparisons, and the two supporting
inequalities in \eqref{witness} together.

\section{From permutations to separation}\label{permutations}
\sectionopening{In this section, we derive from a permutation argument finite requirements for separation, show that ordinary finite-dimensional spaces cannot meet them, and reduce them to rank and permutation laws on lattices.}

We give a conditional construction, following the permutation
argument of \emph{constantterm} \cite{CT}. Its finite requirements also yield a
consequence of Corollary~\ref{nowitness} independent of any
conjecture on zeros. The first step is harmonic analysis on the
additive group. Let $\T_+=\R/\Z$ with its usual distance,
$G=\Z/H\Z$, $H=2^T$, $T\ge1$, and identify $j\in G$ with
$j/H\in\T_+$.

\subsection{Uniform arrays from additive characters}
\sectionopening{In this subsection, we construct in Lemma~\ref{digitmatching} additive characters of $\A_F$ that approximate, to within $2/H$, every tuple in given compact families without integral relations by uniformly distributed maps to $G^l$.}
\begin{lemma}\label{digitmatching}
Consider a finite collection of compact families of tuples
$(v_1,\ldots,v_l)$ in the additive ad\`eles, possibly of different
finite lengths, each tuple having no nonzero integral relation. There
are a finite set $P$ of binary coordinates and continuous additive
characters $\psi_\omega:\A_F\to\T_+$, $\omega\in\Omega=\{0,1\}^P$,
such that for every tuple in the collection some uniformly
distributed $g:\Omega\to G^l$ satisfies
\[
             \operatorname{dist}(\psi_\omega(v_j),g_j(\omega)/H)
                       \le 2/H\qquad(\omega,j).
\]
Here uniform means all fibres have equal size; only $g$ depends on
the tuple.
\end{lemma}
\begin{proof}
For finitely many nonzero frequency vectors in the respective
$\Z^l$, all sums $\sum_j n_j v_j$ with these frequencies lie in a
compact set not containing $0$. Continuous additive characters
separate points of the locally compact abelian group $\A_F$
\cite[Thm.~3.9]{Poonen}, so finitely many characters $\lambda_p$
suffice such that at every point $w$ of that compact set some factor
of
\[
              \prod_p\left|\frac{1+e^{2\pi i\lambda_p(w)}}2\right|
\]
is $<1$; hence the maximum of the product is $<1$. Repeat the list
enough times and put $\psi_\omega=\sum_p\omega_p\lambda_p$; the
product for the enlarged list is
$|\,|\Omega|^{-1}\sum_\omega e^{2\pi i\psi_\omega(w)}|$, so the
required finitely many nonconstant Fourier coefficients are
uniformly small.

In particular each of the $H^l$ equal half-open grid cubes in
$\T_+^l$ can be given empirical probability differing from
$H^{-l}$ by $<1/(2H^{2l})$: sandwich each cube indicator between products of smooth
circle cutoffs with arbitrarily small difference of integrals, whose
Fourier series converge absolutely (integrate by parts twice in each
nonzero coordinate) and represent the cutoffs as in
Section~\ref{reverse}; truncate these finitely many series, then use
the preceding construction. Adding zero characters, take $|P|\ge lT$
for every length.

Match the observations to the grid points, each with
$|\Omega|/H^l$ slots, allowing an observation to use the lower grid
point of its cube or of a face neighbor (also across the boundary of
the torus); this costs $\le2/H$ in each coordinate. For a nonempty
proper set of cubes the available grid has at least one extra point
by connectedness, while the excess of observations over the nominal
size of the set is $<|\Omega|/H^l$; for all cubes the total sizes
agree. So every set of observations has at least as many available
slots, and a matching exists \cite{Hall}: in a maximum partial matching with an
unmatched observation, follow possible edges to slots and matched
edges back to observations; a reachable free slot gives an augmenting
path, and otherwise the reached observations outnumber their slots
since the initial one was free, a contradiction.
\end{proof}

\subsection{The finite requirement on subspaces}\label{bitreq}
\sectionopening{In this subsection, we state three finite requirements, show in Proposition~\ref{digitmarks} that they give markings satisfying \eqref{witness} on any interval of moduli, and deduce in Theorem~\ref{ordinarybits} that ordinary spaces cannot meet them.}
Use rank-one ambient spaces with an order, intersections, normalized
ranks $r$ and the metric $d(V,W)=rV+rW-2r(V\cap W)$ (in a distance
$d$ is this metric, in $1+d$ the field degree). Allow centered flags
with scores satisfying \eqref{flagmodulus}, including flags with a
continuous weight distribution; the properties used are specified
below.

Fix $c,\epsilon>0$ and $B\ge 1+[F:\Q]$. The requirement: for every
$\rho>0$ there is a dyadic $H\ge2$ such that for every finite $P$
there are objects $Y(f)$, $f:\Omega\to G$, of one rank $s<1$, with:
\begin{enumerate}
 \item $|(f-g)(\Omega)|\le k\Rightarrow d(Y(f),Y(g))\le k\rho$.
 \item If $g:\Omega\to G$ is uniform, then
 $d(Y(f+g),Y(f))\ge6c$ for every $f$.
 \item For each $f$ and each uniform
 $(g_1,g_2):\Omega\to G^d\times G^d$ there are centered flags $Q,R$
 of second moments $\le B$ and numbers $\Phi,t$, $|\Phi|\le1$,
 satisfying the last inequality of \eqref{witness} on every object
 and
 \[
 Q[Y(f+h\circ g_1)]\ge\Phi,\qquad
 R[Y(f+h\circ g_2)]=0
 \]
 for every $h:G^d\to G$.
\end{enumerate}
The ambient space may depend on $H,P,\rho$; for fixed data all
conditions must hold in that same space.

\begin{proposition}\label{digitmarks}
Under these requirements, for any $0<a_0<b_0\le1$, any id\`ele $u$
with $|u|=1$ and nontrivial class, and any $\xi>0$, there is a
single marking of the half-box, constant on a finite partition as in
Section~\ref{ordinarybox}, such that for all $a_0\le|x|\le b_0$,
$Y=X(x,z)$, $Y'=X(ux,z)$ and every root outside the half-box, the
restricted marks satisfy \eqref{witness}, have common rank $s<1$, and
those on $Y'$ have pairwise intersection rank $\le s-2c$ at distinct
sites. An empty list imposes no individual score inequalities; then
$s$ still denotes the common rank of the labels.
\end{proposition}
\begin{proof}
A principal change merely reindexes both lists, so it suffices to
use a compact set of representatives $x$ for this range. Differences
of sites in all these configurations (including differences from
$0$) lie in a fixed finite subset of $F$: their products with $x$ or
$ux$ have integral finite components and infinite ordinary moduli
$\le2$, so after division by the compact sets of id\`eles they lie in
finitely many fractional ideals with bounded infinite coordinates.
Clearing denominators, write every difference as
$\sum_{j=1}^d n_j w_j$ for a fixed rational basis $(w_j)$ of $F$ with
$\sum_j|n_j|\le K$, $K\ge1$ fixed.

Take $\rho>0$ so small that
\[
     (4K+5)\rho\le\min(2c,\xi^2/B).
\]
After choosing $H$, apply Lemma~\ref{digitmatching} to the tuples
\[
       (x w_1,\ldots,x w_d,ux w_1,\ldots,ux w_d)
\]
and the singletons $ux a$ for each nonzero difference $a$ (all
families compact). A relation on a tuple gives $b+u b'=0$ with
$b,b'\in F$; if $b'\ne0$ then $u$ is principal, otherwise the relation
is zero since $(w_j)$ is a basis. With the resulting $\Omega$ put
\[
 f_z(\omega)=\lfloor H\psi_\omega(z)\rfloor\bmod H ,
\]
with the lift of the circle value in $[0,1)$. Mark the inner
half-box by $Y(f_z)$ and the rest by the top object; this is a finite
partition of the asserted kind. Indeed, by continuity and since the
circle has no small subgroups, on the finite integral part each
character is constant on cosets of an open subgroup containing a
congruence subgroup; intersect these over the finite list to get one
modulus. At infinity each character is a real linear form modulo
one: a small continuous lift at $0$ is locally additive, hence linear
there by rational approximation, which determines the character
everywhere by division by integers. So the cuts on a bounded region
are finitely many hyperplanes (ignoring constant forms); coincident
boundary values are assigned by the floor convention.

For $a=\sum n_jw_j$ use the uniform pair $(g_1,g_2)$ of the tuple
and $h_a(v)=\sum_j n_j v_j$. Then $f_{z+xa}-f_z-h_a\circ g_1$ takes
values among residues of integers of absolute value $\le2K+2$, since
the character approximation costs $\le2K/H$ on the circle and each
rounding $\le1/H$; likewise with $ux,g_2$. The first requirement and
\eqref{flagmodulus} give both bounds in \eqref{witness}, with the same
flags for all these sites. For two distinct sites of $Y'$ use instead
the uniform singleton map of their difference, based at the second
translated root; the same rounding argument with $K=1$ and the second
requirement give distance $\ge6c-2c=4c$, and since both ranks are
$s$, the intersection bound follows.
\end{proof}

\begin{theorem}\label{ordinarybits}
For fixed $F$ the three requirements in
Section~\ref{bitreq} cannot hold with fixed $c,\epsilon>0$
in ordinary finite-dimensional $F$-spaces with normalized
dimension and weighted flags.
\end{theorem}
\begin{proof}
Let $u$ equal $1$ except at one finite prime, where it is a unit
$\ne1$; then $|u|=1$, and $u$ is nonprincipal by its infinite
components. Choose $\xi$ and $b_0$ as in Corollary~\ref{nowitness};
as $a_0\downarrow0$, Proposition~\ref{digitmarks} would supply the
forbidden markings.
\end{proof}

\subsection{Changing the coefficient field}\label{charzero}
\sectionopening{In this subsection, we reduce marks and flags over an arbitrary field of characteristic zero to marks and flags over $F$, by specialization to a number field and restriction of scalars.}
In Corollary~\ref{nowitness} and Theorem~\ref{ordinarybits} the
coefficient field of the marks and flags can be \emph{any} field of
characteristic zero (the sites still lie in $F$), with the same
dimension-free constant, as follows.

First, two flags have a common adapted basis: for steps $Q_i,R_j$
lift a basis of each quotient
\[
 \frac{Q_i\cap R_j}
 {(Q_{i+1}\cap R_j)+(Q_i\cap R_{j+1})}.
\]
These lifts span all intersections by descending induction, and by
telescoping their number is the ambient dimension. Give each basis
element the sum of its two weights. At fixed dimension $k$ the
maximum of the sum of the two scores is the sum of the $k$ largest
such weights divided by the ambient dimension: by a nonzero minor,
some projection onto $k$ coordinate axes is injective on the given
subspace; it respects each flag, so by summation by parts it does
not decrease either score; and the maximum on coordinate subspaces
has the stated form. Hence the universal bound in \eqref{witness} is
determined by the intersection dimensions of the two flags and their
weights.

Only finitely many patterns of subsets of labels appear on the two
lists of restricted sites. Choose one pair of witnessing flags and
numerical parameters for each occurring pattern, including the
common rank among the data; the hypotheses on scores do not use
multiplicities. For the finite requirement of Section~\ref{bitreq}
the choices are already indexed by finite sets.

Specialize basis matrices of the marks and flag steps simultaneously
to a number field, preserving the ranks of all matrices and all
pairwise concatenations. To justify this, adjoin to the finite list
of entries the inverse of one nonzero maximal minor for each positive
rank, and choose a maximal algebraically independent sublist
$t_1,\ldots,t_a$ over $\Q$. All listed elements are algebraic over
$\Q(t_1,\ldots,t_a)$; after inverting one nonzero polynomial $f$ the
coefficients of their monic equations lie in
$R=\Q[t_1,\ldots,t_a,1/f]$, and the ring $A$ generated over $R$ by the
list is a finite $R$-module (reduce high powers by these equations).
Evaluate the variables at a rational tuple with $f\ne0$ (possible by
induction on the number of variables), with kernel $\mathfrak m$. If
$\mathfrak m A=A$, a finite column $v$ of module generators would
satisfy $v=Dv$ with entries of $D$ in $\mathfrak m$; multiplying by
the adjugate, $\det(1-D)$ annihilates $1$, impossible modulo
$\mathfrak m$ in $R$. Hence $A/\mathfrak m A$ is a nonzero
finite-dimensional $\Q$-algebra; its quotient by a proper ideal of
largest dimension is a finite field extension $L/\Q$, in which the
chosen nonzero minors stay nonzero and vanishing minors stay zero.

Finally restrict scalars from $L$ to $\Q$ and extend from $\Q$ to $F$.
Dimensions and intersection dimensions are multiplied by $[L:\Q]$
(take rational bases, then compute ranks over $F$), so normalized
dimensions, distances, individual flag scores and moments are
unchanged. In the universal inequality each joint weight occurs with
the same repetition factor, so at intermediate normalized ranks the
maximum score is the linear interpolation of the old maxima; as the
upper bound in \eqref{witness} is concave, it still holds. This proves
the assertions over any such coefficient field, even one changing
with the interval.

\subsection{The required rank and permutation laws}\label{charges}
\sectionopening{In this subsection, we formulate rank and permutation laws on lattices with flags and show in Proposition~\ref{chargeprop} that they imply the requirements of Section~\ref{bitreq}.}
We give a sufficient system of laws for the three requirements of
Section~\ref{bitreq}; Theorem~\ref{indthm} below supplies them under the
exact case of \eqref{twopublic}. For each finite set $I$ of binary coordinates
suppose there is a lattice with zero and top and strictly increasing
rank from $0$ to $1$ satisfying
\[
             r(U\vee V)+r(U\cap V)=rU+rV .
\]
Then $d(U,V)=rU+rV-2r(U\cap V)$ is a metric by the dimension argument
of Section~\ref{jets}. Some objects are assigned supports in $I$
(supports may be enlarged); require $r(U\cap V)=rU\,rV$ for disjoint
supports.

A flag $P$ has decreasing steps $P(t)$, $t\in\R$, left continuous in
rank distance. Rank data are described by real random variables: the
tail of $X_P$ is $rP(t)=\Pr(X_P\ge t)$, and for two flags a pair has
joint upper tails $r(P(t)\cap Q(v))$. Require these laws (only
pairwise ones are needed) to have finite second moments. For any $V$
the tails $r(P(t)\cap V)$ likewise define a measure of mass $rV$,
being decreasing and left continuous with the indicated end limits
by contraction; let $P[V]$ be its first moment. This measure
increases under inclusion and is dominated by the flag law, since
its mass on $[a,b)$ is
\[
       r(P(a)\cap V)-r(P(b)\cap V),
\]
which increases with $V$ by the rank identity applied to
$P(a)\cap V$ and $P(b)\cap V'$ for $V\subset V'$. Thus the proof of
\eqref{flagmodulus} applies with integrals, and
\begin{align}
 \Delta(P,Q)&:=\int_\R d(P(t),Q(t))\dd t
                =\mathbb E|X_P-X_Q|,\notag\\
 P[V]&\le P[P(t)]+t(rV-rP(t)).\label{tangent}
\end{align}
For the first, integrate the probability that exactly one coordinate
reaches the threshold. For the second, subtract $t$ times the mass;
the positive part is bounded by the full positive part, attained by
the restriction to $P(t)$. A centered flag supported off $V$ has
$P[V]=0$ by the product law applied to each step.

Suppose the permutation group of $\{0,1\}^I$ acts on the lattice by
rank-preserving order automorphisms. A permutation acting only on
$J\subset I$ is a permutation of $\{0,1\}^J$ extended by the identity
on the other binary coordinates; require that it carry an object supported on $K$ to
one supported on $J\cup K$. For each $\xi\in\R^I$ require a centered
flag $q_\xi$ supported on $\{i:\xi_i\ne0\}$, and impose two laws with
one constant $C$ independent of $I$:
\begin{enumerate}
 \item $\mathbb E X_{q_\xi}X_{q_\eta}=\xi\cdot\eta$ in the
 joint law, and $\mathbb E X_{q_\xi}^4\le C|\xi|^4$.
 \item Every permutation acting only on a subset where $\xi$ is
 constant fixes $q_\xi$; permuting binary coordinates transports the
 flag by the same relabeling of coefficients.
\end{enumerate}
The action on flags is stepwise. For use as arithmetic marks one
would also need the steps and their images to be neutral (of zero
height) on sites independent of the polynomial coordinate; the
argument here concerns ranks.

\proofstep{Addition of flags}
For finite flags let $(P+Q)(t)=\bigvee_{a+b\ge t}P(a)\cap Q(b)$, over
the respective weights. Then $r((P+Q)(t))=\Pr(X_P+X_Q\ge t)$: discard
dominated terms and list the remaining intersections $A_j\cap B_j$
with $A_j$ increasing and $B_j$ decreasing; by inclusions in both
directions the next term meets the preceding join exactly in
$A_{j-1}\cap B_j$, so the rank calculation is that for a union of the
corresponding rectangles. This also works if the joint masses are
defined directly by double differences of ranks, each nonnegative by
the rank identity. In particular means add. Intersecting with $V$
before the joins can only decrease the steps, and the same
calculation inside $V$ gives
\[
              (P+Q)[V]\ge P[V]+Q[V].
\]
Furthermore $\Delta(P+R,Q+R)\le\Delta(P,Q)$: by integration of the
tails, $\Delta(P,Q)$ is the sum of the means minus twice the mean of
the pointwise intersection flag, addition preserves order, and
$(P\cap Q)+R\le (P+R)\cap(Q+R)$. Finally the pairing with a third
finite flag is superadditive in the summed argument, by summation by
parts from the score inequality at its steps and equality for the
total mean.

For the flags $q_\xi$, finite sums of approximating flags converge in
$\Delta$ to $q_{\xi+\eta}$. Truncate all weights to $[-n,n]$ and round
down to the mesh $1/n$, using the corresponding steps and the top and
zero at the ends; let $P_n,Q_n,H_n$ be these approximations of
$q_\xi,q_\eta,q_{\xi+\eta}$. By the tail formula the joint law of each
pair is the rounded law, so the approximations converge in $\Delta$
and pairings converge by mean-square convergence. By the sum formula
the second moment of $P_n+Q_n$ tends to $|\xi+\eta|^2$, and its
pairing with $H_n$ has $\liminf\ge
\xi\cdot(\xi+\eta)+\eta\cdot(\xi+\eta)=|\xi+\eta|^2$; so the mean
squared difference in their joint law tends to $0$. Scores converge
since $|P[V]-Q[V]|\le\Delta(P,Q)$ (integrate the difference of
restricted tails). Hence
\[
 q_{\xi+\eta}[V]\ge q_\xi[V]+q_\eta[V].
\]
For an automorphism $J$ fixing $q_\eta$, applying contraction
to $P_n,Q_n$ and their images and passing to the limit gives
\begin{equation}\label{flagcontract}
  \Delta(Jq_{\xi+\eta},q_{\xi+\eta})
                   \le\Delta(Jq_\xi,q_\xi).
\end{equation}
This proves the needed addition rules without assuming a
simultaneous probability law for three flags.

\begin{proposition}\label{chargeprop}
The rank and permutation laws above imply the three
requirements of Section~\ref{bitreq}, with $c,\epsilon$ depending
only on $C$ and with $B=1+d$.
\end{proposition}
\begin{proof}
Take
\[
 D=4(C+1),\quad A=1/(3D),\quad L=8/A,\quad
 \beta=\frac{2}{L(2L+1)},\quad c=\beta/6,\quad
 \epsilon=c\beta/2.
\]
For $\rho>0$ choose $T\ge1$ with $1/\sqrt T\le\rho\beta/16$ and set
$H=2^T$. Use disjoint sets: $I_1,I_2$ of $T$ binary coordinates each,
the set $P$ of control coordinates (the controls; the coordinates of
$\omega\in\Omega$ in Lemma~\ref{digitmatching}), and one extra binary
coordinate $p$. Identify the binary vectors on each of the first two
blocks with elements of $G$ by the same bijection.

\proofstep{Displacement}
Let $P_\pm=q_{\pm\one_{I_1}/\sqrt T}$,
$P'=q_{\one_{I_2}/\sqrt T}$, and let $S$ interchange the two
blocks. Write $J(x,y)=(-x-y,y)$ on the first two blocks.
In the joint law of $P_+,P'$ the difference $w$ has
$\mathbb Ew^2=2$ and $\mathbb Ew^4\le16C\le D^2$ by
$(x-y)^4\le8(x^4+y^4)$, so $\Delta(P_+,P')\ge1/D$ by
$w^2\le D|w|+w^4/D^2$. As $J$ fixes
$q_{(\one_{I_1}+\one_{I_2})/\sqrt T}$, \eqref{flagcontract} gives
$\Delta(JP',P')\le\Delta(JP_-,P_-)$. Now $J(SJS)J=S$ (substitute on
$(x,y)$), and displacements of products of isometries at a fixed
point are subadditive, so
\[
 1/D\le 2\Delta(JP_+,P_+)+\Delta(JP_-,P_-).
\]
Hence for one choice $a=\pm1/\sqrt T$ the flag $U=q_{a\one_{I_1}}$
has $\Delta(JU,U)\ge A$.

\proofstep{Choice of a level}
Put $U'=q_{a(\one_{I_1}+\one_{\{p\}})}$; the joint second moment
bound gives $\Delta(U,U')\le1/\sqrt T$. There exists $t$ with
\[
 d(JU(t),U(t))\ge\beta,\quad
 rU(t)-rU(t+\epsilon)\le c,\quad
 d(U(t),U'(t))\le\rho/8 .
\]
Indeed, by integrating the tail difference and Markov's inequality,
the levels violating the last two conditions have total length
$\le\epsilon/c+8/(\rho\sqrt T)\le\beta$; outside $[-L,L]$ the integral
of the first distance is $\le4/L$ (bound the two tails of each flag
by its second moment); and the distance is $\le1$ by the rank
identity. Without such a level,
$\Delta(JU,U)\le4/L+(2L+1)\beta=6/L<A$. Put $V=U(t)$, $s=rV$; positive
displacement gives $0<s<1$.

\proofstep{Controlled additions}
A permutation is controlled by some coordinates if it fixes them and
acts on each of their fibres by a permutation depending on the fibre;
controlled by an event or by one binary coordinate means acting where
the event holds or the coordinate is $1$, and as the identity
elsewhere. Let $T_f$ add $f(\omega)$ to the first block, fixing all other
binary coordinates, and $Y(f)=T_f V$. Any permutation of the controls outside $I_1$
fixes $V$, so relabeling the controls does not affect the
displacement of a controlled permutation. By matching equal fibres a
uniform increment can be relabeled to the increment $-y$ from the
second block, which agrees with $J$ on $V$ since negating the first
block fixes $V$. Hence a uniform increment has displacement
$\ge\beta=6c$.

Let $d'=d(V,U'(t))$. Any fixed permutation of the first block
controlled by the extra binary coordinate fixes $U'(t)$, so its displacement at $V$
is $\le2d'$. For an event $E$ depending only on $\omega$, the
reflection $x\mapsto b-x$ controlled by $E$ is the product of the
same reflection controlled by the extra binary coordinate and then by
that coordinate flipped on $E$, the latter control being a relabeling of the former;
so its cost is $\le4d'$. Two reflections give an addition on $E$ of
cost $\le8d'\le\rho$. Applying this to each level set of $f-g$, with
$T_g^{-1}T_f=T_{f-g}$, gives the first two requirements.

\proofstep{The two scores}
Given a uniform pair $(g_1,g_2)$, relabel the controls (by matching
fibres) to read them in two disjoint blocks of $dT$ binary coordinates, which
exist since the cardinality of $\Omega$ is divisible by $H^{2d}$. Let $I_0$ be
the block for $g_1$ and set
\[
 Q_0=q_{a(\one_{I_1}+\one_{I_0})},\qquad
 R_0'=q_{-a\one_{I_0}},\qquad \Phi=U[V].
\]
The flags have second moments $1+d$ and $d$, and $|\Phi|\le1$ by
Cauchy--Schwarz. An addition depending only on $g_1$ preserves
$Q_0$, hence gives score $Q_0[V]\ge\Phi$ by superadditivity and the
zero score from $I_0$ on $V$. An addition depending only on $g_2$
sends $V$ to an object supported off $I_0$, of $R_0'$-score $0$.

For any $W$ the two scores sum to $\le U[W]$ by superadditivity.
Apply \eqref{tangent} at $t$ and $t+\epsilon$, using in the latter
$U[U(t+\epsilon)]\le\Phi+t(rU(t+\epsilon)-s)$ from the former. Since
$rU(t+\epsilon)\ge s-c$, relaxing the second bound and taking the minimum gives
\eqref{witness}. Transport both flags back by the relabeling and then
by $T_f$; all rank and score comparisons are invariant, proving the
third requirement.
\end{proof}

\subsection{A necessary failure of finite-dimensional approximation}\label{rankobstruction}
\sectionopening{In this subsection, we prove in Theorem~\ref{noapprox} that if the laws of Section~\ref{charges} hold with one constant for all finite sets of binary coordinates, then some lattice contains a finite list not approximable in characteristic zero.}
The obstruction also tests interpretations of the rank laws by
limits; it does not suffice to point out that the individual marks need not be
ordinary finite-dimensional spaces.

A finite list of objects in a rank lattice can be approximated in
characteristic zero if, to arbitrary accuracy, there are subspaces of
a common finite-dimensional space over a field of characteristic zero
whose normalized dimensions and \emph{pairwise intersection
dimensions} approximate those of the list; permutations and
operations on the list need not be preserved.

\begin{theorem}\label{noapprox}
If the laws of Section~\ref{charges} hold for all finite sets of binary
coordinates with one constant $C$, then for some such set its lattice contains a
finite list that cannot be approximated in characteristic zero.
\end{theorem}
\begin{proof}
Suppose every such list can be approximated. Take the constants
$c,\epsilon$ of Proposition~\ref{chargeprop}, with $B=1+d$ and $\mu=2^{-d}$. For use in
Corollary~\ref{nowitness} take $B'=B+1$ and fix
\[
 0<\xi\le\min(\mu/2,\epsilon c\mu/48),\qquad
 c'=c-\xi/(16\epsilon)>c/2 .
\]
Fix $u$ as in Theorem~\ref{ordinarybits}, and choose the labels on an
arbitrary interval by Proposition~\ref{digitmarks} with tolerance
$\xi/8$. There are finitely many labels, one rank $s$ for all
restricted labels, and finitely many pairs of witnessing flags, one
per pattern as in Section~\ref{charzero}. For these witnesses even
$|\Phi|\le1/2$: $\Phi=U[U(t)]$ for a centered flag of second moment
one is the expectation of $X_U$ times the centered indicator of the
upper tail, so $|\Phi|\le\sqrt{s(1-s)}$.

\proofstep{Finite flags}
Truncate and round each of the two flags for each pattern as above,
then subtract its mean from all weights; for fine enough
approximation the second moment is $\le B'$. The scores change by
arbitrarily little, \emph{uniformly} on the lattice, since the
absolute change is at most the first absolute moment of the weight
error plus the change of mean. So the supporting upper bound persists
with any prescribed additive error $>0$.

For two such finite flags in the rank lattice, form the joint masses
from their intersection ranks and give each cell the sum of the two
weights. The integral of the largest fraction $p$ of these weights
(counting a fraction of a tied mass if necessary) is a continuous
concave polygon in $0\le p\le1$, bounded by
\begin{equation}\label{jointcap}
            \Phi+t(p-s)+\epsilon\min(0,p-s+c)
\end{equation}
up to the same additive error. Indeed, at each break point take the
step of the sum flag at that threshold, of rank $p$ by the rectangle
calculation. Its intersection with either constituent flag step
contains the join over the same rectangles cut by that step, whose
rank is the corresponding cut mass by the same staircase calculation.
By summation by parts the sum of the two scores on this object is at
least the integral of the selected weights. This proves the claim at
break points (including the zero and top objects), and by concavity
of the right side it extends by linear interpolation.

\proofstep{Approximation of the finite data}
Approximate all restricted labels and the finitely many steps just
chosen together, with errors tending to $0$; repeating each
configuration in a direct sum, the ambient dimensions may tend to
infinity, and the exact top and zero are assigned when needed. Make
each chain of approximating steps nested by intersecting each step
with its predecessors; the rank loss is at most the sum of the
defects of inclusion in the preceding steps, which tends to $0$ by
pairwise approximation. Trim all approximating restricted labels to
the least of their dimensions, giving common rank $s'\to s$. These
changes have vanishing rank distance, so all pairwise ranks still
converge. Recentering the approximating flags changes their weights
by quantities tending to $0$, and, taking the initial truncation with
strict slack, their second moments are $\le B'$ for fine enough
choices.

Individual scores on the labels now converge, and the associated
polygons converge uniformly, as there are finitely many weights and
masses, each converging: moving weights by $\le e$ changes each
integral by $\le e$, and for fixed weights one may retain the common
part of the two mass lists, deleting and replacing the remainder at
cost $\le$ (maximum absolute weight)$\times$(sum of absolute mass
differences). The maximum formula of Section~\ref{charzero} now
bounds the sum of scores on \emph{all} ordinary subspaces. Replacing
$s$ by $s'$ costs $\le(|t|+\epsilon)|s-s'|$, which tends to $0$ for
each of the finitely many chosen slopes, and replacing $c$ by $c'$
tightens the right side by $\le\xi/16$.

Take the truncation, then the ordinary approximation, so fine that
the total error in the upper bound, including these changes, is
$<\xi/4$, and the individual scores on the marks change by $<\xi/4$.
Replace $\Phi$ by $\Phi+\xi/4$, still with $|\Phi|\le1$. Since the
initial score tolerance was $\xi/8$, the three conditions of
\eqref{witness} hold with $c',s',B',\xi$, and by the strict inequality
$c'<c$ the finitely many required intersection ranks on the second
lists are $\le s'-2c'$ for accurate enough approximation. These are
now ordinary markings of the same interval, whose length
Section~\ref{charzero} and Corollary~\ref{nowitness} bound
independently of the interval and all choices, contradicting the
availability of arbitrarily long intervals with sufficiently small
upper endpoint.
\end{proof}

The theorem concerns the specific rank and permutation requirements,
even with no height attached. It does not contradict using a rank
defined by a different procedure, such as a variation of a volume
functional; it specifies a property such a procedure would have to
exhibit.

\subsection{Passing from one interval to all small moduli}\label{annular}
\sectionopening{In this subsection, we show in Proposition~\ref{windowpass} that, under the comparisons \eqref{windowlaws}, separation on one sufficiently long interval of moduli gives separation, with half the constant, at all sufficiently small moduli.}
 The proof uses the simultaneous prime estimate, not a
uniform bound on the exceptional primes for varying tests.

For each marking and integers $g\mid m$ suppose given a count
$F_{g,m/g}$, a pseudometric $D^0$ on the id\`eles, and reduced
pseudometrics $D_{\pp,b}\le D^0$ indexed by logarithmic depth $b>0$,
all possibly depending on $m$ and the marking. Fix $|u|=1$. Assume
there are $C\ge1$ common to all markings and integers and, for each
$g\ge1$, $v_g>0$ independent of the marking and $m$, such that,
with $F_*=F_{g,m/g}$, $h=g^{-2}$, $y=x/u_\pp$, for every finite set of
primes with $|y|\le v_g$ outside a finite exceptional set depending
on the marking and $g$,
\begin{align}
 h\sum_\pp\frac{\ell_\pp}{q_\pp}
       (F_*(y)-F_*(x)-Ch)_+&\le C,\notag\\
 D_{\pp,b}(x,y)&\le C/g+Cg(F_*(y)-F_*(x)+Ch),\notag\\
 D_{\pp,b}(y,uy)&\ge D^0(y,uy)-C/m-Cg/\ell_\pp,
       \qquad b=\frac{m\ell_\pp}{g|y|}.
 \label{windowlaws}
\end{align}
The same estimates are used with $ux$ for $x$. In the middle line
the constant multiplying the count difference is positive. That line
may be replaced by the weaker requirement: $D_{\pp,b}(x,y)\le C_1/g$
whenever $F_*(y)-F_*(x)\le(C+1)h$, for a common $C_1$.

For example, this weaker formulation holds for the ordinary half-box
markings with every half-box mark proper, with
$D^0=\limsup_N\mathcal D_{m,N}$ (an upper limit of bounded
pseudometrics is a pseudometric) and $D_{\pp,b}$ defined using depth
$\lceil bN/\ell_\pp\rceil$ instead of characteristic zero. Take
$C\ge\max(12,dR_0/(6\eta),4dR_0/6,1)$. The simultaneous bound follows
from Section~\ref{ordinarybox}, and the proof of \eqref{boxprime}
before the final oscillation estimate gives the middle implication
with
\[
 C_1=10+\eta^{-1}+4(C+1+d/3+1/2)
\]
using $h_0=\min(g^{-2},1/(g\eta))$ for the value comparison and
$h=g^{-2}$ for the simultaneous count bound (the unrestricted
proportion depends only on the half-box). For the last inequality
apply Lemma~\ref{pluckerloss} to the approximations of
Proposition~\ref{heightapprox}: by \eqref{boxheight} the loss in the
averaged distance is $\le4dc_m R_0 g/\ell_\pp+o_N(1)$ at fixed data,
and replacing both pairs of approximations costs $12/m$. Thus all the
comparisons hold in this example, although its separation fails.

\begin{proposition}\label{windowpass}
Suppose the comparisons above hold, and that there are
$\lambda_0,b_0>0$ such that for every $a_0\in(0,b_0)$ some marking
gives $D^0(y,uy)\ge\lambda_0$ for all $a_0\le |y|\le b_0$ and all
sufficiently large $m$. Then for some marking and some $g$, for all
sufficiently large multiples $m$ of $g$ and all sufficiently small
$|x|$,
\[
                    D^0(x,ux)\ge\lambda_0/2 .
\]
The threshold for $|x|$ may depend on $m$.
\end{proposition}
\begin{proof}
Use the weaker middle estimate with its given common $C_1$.
If starting from the middle line of \eqref{windowlaws}, take
$C_1=2C(C+1)$. Choose $g$ with
$2C_1/g<\lambda_0/4$, $t_0$ with $e^{-t_0}\le\min(b_0,v_g)$, and
$w>2C/h^2+1$. Take the marking for $a_0=e^{-t_0-w}$, then $m$ large
enough for its separation and with $C/m\le\lambda_0/8$.

For small $|x|$ consider all degree-one primes with
\[
         t(x)-t_0-w<\ell_\pp<t(x)-t_0 .
\]
All are nonexceptional and have $Cg/\ell_\pp\le\lambda_0/8$, and
$\sum\ell_\pp/q_\pp>2C/h^2$ by Lemma~\ref{qual} applied to a fixed
continuous minorant supported in this interval after translation,
with integral $>2C/h^2$. For each such prime $y=x/u_\pp$ is in the
chosen range. Summing the first inequality of \eqref{windowlaws} for
$x$ and $ux$ gives a prime where both count differences are
$\le(C+1)h$, since otherwise the weighted sum times $h$ would exceed
$2C$. At this prime the two comparisons have the same depth, hence
\[
 D^0(x,ux)\ge D_{\pp,b}(x,ux)
    \ge D^0(y,uy)-C/m-Cg/\ell_\pp-2C_1/g
    \ge\lambda_0/2 .
\]
\end{proof}

So a general rank construction needs, simultaneously: the rank used
in the permutation laws must also give increasing value steps, the
section rank and flag inequalities in the proof of
Proposition~\ref{flagsep}, the short-cell comparison with a fixed
positive deficit, and \eqref{windowlaws}. Those step inequalities
give \eqref{sepgain} verbatim, with the finite rank quotients
replaced by the specified ranks. A common lower bound $\gamma>0$ for
the deficit, $\alpha'\ge\mu/2$ and $|\alpha-\alpha'|\le\xi$ then give
a positive separation independent of the interval, taking
$3\xi\le\epsilon\gamma\mu/8$, $2\sqrt{B/m}\le\epsilon\gamma\mu/8$ and
integrating outside the half-box, and Proposition~\ref{windowpass}
applies. These implications isolate the need to realize both groups
of laws in one space, which the arithmetic estimates of
Section~\ref{ordinarybox} alone do not do.

\paperpart{Construction of rank}\label{part:rank}
\section{Separation from finite cubes}\label{fcubes}
\sectionopening{In this section, we prove in Theorem~\ref{cubeobstruction} that centered flags at the corners of cubes satisfying \eqref{cornerreq} give the requirements of Section~\ref{bitreq}, and extend the obstruction to large positive characteristic.}

The variables at the corners of a cube suffice to produce
the obstruction of Theorem~\ref{noapprox}; no independent
copies are needed. We first make the calculus of pairs precise.

\subsection{Pairs of flags in a complete lattice}\label{pairflags}
\sectionopening{In this subsection, we develop the calculus of pairs of flags in a complete rank lattice, including their joint laws and addition, in Lemma~\ref{paircalculus}.}
Let $L$ have the rank and metric of Section~\ref{charges},
with $r(\top)=1$, and be complete for that metric; no support
or product assumption is made. A flag is a decreasing family,
left continuous in this metric, with ranks tending to $1$ and
$0$ at the two ends and distribution of finite second moment.
Write
\[
 (P,Q)=\mathbb E X_P X_Q,\qquad
 \|P\|_2^2=(P,P),\qquad d_2(P,Q)^2=\mathbb E(X_P-X_Q)^2 .
\]
All pairs use the intersection law. The flag equal to $\top$
on $(-\infty,0]$ and to bottom thereafter is denoted by $0$.

\begin{lemma}\label{paircalculus}
The pair laws exist and are unique. The finite addition of
Section~\ref{charges} extends by truncation and rounding to
flags in $L$. For $R=P+Q$,
\begin{align}
 X_R&\ \text{has the law of } X_P+X_Q,\label{pairlaw}\\
 R[V]&\ge P[V]+Q[V],\qquad (R,H)\ge(P,H)+(Q,H),\notag\\
 \Delta(P+H,Q+H)&\le\Delta(P,Q).\notag
\end{align}
Moreover for all $a,b$,
\begin{equation}\label{pairsort}
 r(P(a)\cap R(b))\ \ge\ \Pr(X_P\ge a,\ X_P+X_Q\ge b).
\end{equation}
If $(P,R)=(P,P)+(P,Q)$, the joint law of $(X_P,X_R)$ is
the law of $(X_P,X_P+X_Q)$ in the original pair.
\end{lemma}
\begin{proof}
For the joint law take the half-open rectangles of the mesh
$2^{-n}$ in $[-2^n,2^n)$ and the two exterior intervals
in each variable. Double differences of the upper tails
give nonnegative masses by the rank identity, additive
under coarsening. Partition a unit interval into intervals
of these lengths and subdivide recursively. By the end
limits, outside a null set both selected coordinates
eventually lie in bounded cells, so each has a unique limit.
By left continuity of the marginal tail, approaching a fixed
dyadic endpoint from strictly below has probability zero.
Thus the variables realize the dyadic joint tails, hence
all joint tails by left continuity, since intersection
contracts distance in each argument; these rectangles
determine the law.

For finite flags the rectangle calculation in
Section~\ref{charges} gives all the assertions preceding
\eqref{pairsort}. For \eqref{pairsort}, cut the same
rectangles by the condition on the first weight; the join
of the resulting intersections lies in $P(a)\cap R(b)$,
with rank equal to the cut mass.

Completeness: a $\Delta$-Cauchy sequence of finite flags
has a limit in the same distance if only a finite first
absolute moment is required. Choose a subsequence with
summable successive distances. By integration, its steps
are a.e.\ Cauchy in $L$, with decreasing limits since order
is closed. Take left limits along this full-measure set at
every point; they exist because the distance on a chain is
the rank difference, and they change the original limits
only at jumps of their monotone ranks, hence almost nowhere.
By Fatou's lemma the distance to this family is at most
the lower limit of the corresponding distances. In
particular its distance to $0$ is finite, giving the end
limits and integrability by the two tail integrals. This
proves convergence; left continuity gives uniqueness.

Apply this argument to the sums of rounded flags with
truncation at $\pm n$ and mesh $1/n$, using contraction in
each argument. Their laws are those of sums of rounded
variables in the fixed pair, which converge in second mean
in that realization; so the limiting distribution has the
claimed law and second moment. Indeed, by monotonicity and
$L^1$ convergence of the tails, $\Delta$ convergence implies
convergence of marginal tails at continuity points, and at
such points the steps converge in rank distance: sandwich
each step between two neighboring levels where a
subsequence converges a.e.\ and let the levels approach the
given one, on a further subsequence of any subsequence.
Hence joint tails converge at pairs of marginal continuity
points. For the right side of \eqref{pairsort} use the
original pair and the convergence of the rounded sums;
left continuity gives \eqref{pairsort} everywhere. Scores
converge by their $\Delta$ estimate. Pairings converge by
clipping both weights to $[-b,b]$, using the joint tails
there, then Cauchy--Schwarz on the errors; the squared
tails are uniformly integrable since the marginal
realizations converge in second mean. The same applies to
a third rounded flag $H$, proving the stated inequalities.

Finally the integral over $[-b,b]^2$ of the difference in
\eqref{pairsort}, with the two thresholds as variables,
is the difference of the mean products with both variables
clipped to $[-b,b]$, since integrating an upper indicator
adds $b$ to the clipped value and both marginal laws agree.
If the pairings are equal, these nonnegative integrals
tend to zero, so the integrand vanishes a.e., hence
everywhere by continuity from the lower left.
\end{proof}

For $\lambda>0$ put $(\lambda P)(t)=P(t/\lambda)$, and
$0\cdot P=0$. This addition and scaling commute with
rank-preserving lattice automorphisms. Associativity for
arbitrary flags is not needed below.

\subsection{From the corners to all directions}\label{cornerflags}
\sectionopening{In this subsection, we extend the corner flags in Lemma~\ref{cornerextend} to an additive family $q_u$, $u\in\R^I$, with pairing $u\cdot v$ and the laws \eqref{pairpm} and \eqref{stepsign}.}
Let $I$ have $n$ binary coordinates and let arbitrary permutations of
$\{0,1\}^I$ act by rank-preserving lattice automorphisms.
Let $C,D>0$. Write $v_Z=\sqrt D(2\one_Z-\one_I)$ for
$Z\subset I$. Assume centered flags $Y_Z$ with
\begin{align}
 &X_{Y_Z}+X_{Y_{Z^c}}=0\quad\text{almost surely},\qquad
 \|Y_Z\|_2^2=Dn,\label{cornerreq}\\
 &(Y_Z,Y_W)\ge v_Z\cdot v_W=D(n-2|Z\triangle W|),\notag\\
 &\mathbb E(X_{Y_Z}-X_{Y_W}-b)_+\le Ce^{-b}
 \quad(b\ge0,\ |Z\triangle W|=1).\notag
\end{align}
Assume also that relabeling coordinates relabels the flags,
that every permutation acting only on $Z$ or only on $Z^c$
fixes $Y_Z$, and that the last inequality holds in both
orders.

\begin{lemma}\label{cornerextend}
There is an additive family $q_u$, $u\in\R^I$, taking
$v_Z$ to $Y_Z$ and respecting nonnegative scaling. Its
pairing is $u\cdot v$, its flags are centered and it has
the permutation invariance of Section~\ref{charges}.
In a single pair of flags $q_u,q_v$ the two variables
$X_u,X_v$ satisfy
\begin{equation}\label{pairpm}
           X_u\pm X_v\ \stackrel{\rm law}{=}\ X_{u\pm v}.
\end{equation}
For every step $V=q_u(t)$,
\begin{equation}\label{stepsign}
                 q_v[V]+q_{-v}[V]=0 .
\end{equation}
\end{lemma}
\begin{proof}
The sum of opposite corners is the zero flag by
\eqref{pairlaw}, so pairing any flag with these two corners
gives a sum $\le0$. Hence the lower bounds on all pairs of
corners are equalities.

Represent a vector $u$ by a finite expression in the
$v_Z$ with addition and nonnegative scaling; such expressions
exist since $\one_Z=(v_Z+v_I)/(2\sqrt D)$ and complementary
corners realize negatives. The same expression in flags
gives a centered flag $P$ with $(P,Y_Z)\ge u\cdot v_Z$ for
every corner, and testing the opposite corner gives equality.

First take sums associated to the left, with scaled
corners as summands. By induction their squared norms equal
$|u|^2$, since adding a scaled corner uses only its
pairing with the previous sum in \eqref{pairlaw}. By
superadditivity two such sums representing $u$ pair to at
least $|u|^2$. Hence their $d_2$ and $\Delta$ distances
vanish and the flags coincide; denote this flag by $q_u$.

For a scaled corner $w$, appending gives $q_{u+w}=q_u+q_w$.
Expanding both squared norms by \eqref{pairlaw} and
bounding the cross term below by superadditivity in both
arguments gives
\[
 d_2(P+H,Q+H)^2\le d_2(P,Q)^2.
\]
Thus simultaneous translation by $w$ weakly decreases
$d_2$, and translation by the scaled corner $-w$ reverses
it. Composing translations gives
$d_2(q_u,q_v)=d_2(q_{u-v},0)=|u-v|$, the pairing formula.
Now $\|q_u+q_v\|_2^2=|u+v|^2\le(q_u+q_v,q_{u+v})$, so
$q_u+q_v=q_{u+v}$; likewise for nonnegative homogeneity.

If $u$ is constant on $J$, express it as a sum over its
level sets by the indicator formula; all corners used are
constant on $J$. This gives invariance under permutations
acting only on $J$, and relabeling the expression gives
coordinate equivariance. The plus sign in \eqref{pairpm}
is \eqref{pairlaw}; the minus sign follows from the
equality case of Lemma~\ref{paircalculus} applied to
$q_v+q_{u-v}=q_u$, using the exact pairing.

For \eqref{stepsign}: since $q_v+q_{-v}=0$, the left side
is $\le0$ by superadditivity. Its integral over $[-b,b]$ is
\[
 \mathbb E\bigl(X_v [X_u]_{-b}^b\bigr)
     +\mathbb E\bigl(X_{-v}[X_u]_{-b}^b\bigr),
\]
where brackets denote clipping and each expectation uses
its own pair; indeed $q_v[q_u(t)]=\mathbb E(X_v\one_{X_u\ge t})$
by the intersection tails, and both means vanish. By the
pairing formula the integral tends to $0$; left continuity
gives equality for every $t$.
\end{proof}

\subsection{A fourth moment for a difference of two blocks}
\sectionopening{In this subsection, we bound the fourth moments needed for the displacement step in Lemma~\ref{balanced} and deduce Theorem~\ref{cubeobstruction}.}
No simultaneous realization of several flags is assumed;
in particular the signs of different coordinate variables
need not be independent.

\begin{lemma}\label{balanced}
Put $K=3C/D^2$. For disjoint $A,B\subset I$ of equal
size $T\ge1$,
\[
       \mathbb E X_{e_i}^4\le K,\qquad
       \mathbb E X_{(\one_A-\one_B)/\sqrt T}^4\le144K ,
\]
where $e_i$ is any coordinate vector.
\end{lemma}
\begin{proof}
The difference of adjacent vectors is $\pm2\sqrt D e_i$.
By \eqref{pairpm}, \eqref{cornerreq} and
$(x_+)^4=12\int_0^\infty a^2(x-a)_+\dd a$, each sign of
that difference contributes at most $24C$ to its fourth
moment; divide by $16D^2$. Then
$\mathbb E X_{e_i-e_j}^4\le16K=:K_1$ by
$(x-y)^4\le8(x^4+y^4)$.

Pair the indices of $A$ with those of $B$ and let $w_i$
be the corresponding coordinate differences. Put
$u_j=w_1+\cdots+w_j$, $m_j=\mathbb E X_{u_j}^4$ and $m_0=0$.
Swapping the two coordinates of the last pair gives
$X_{u_{j-1}+w_j}\stackrel{\rm law}{=}X_{u_{j-1}-w_j}$. By
\eqref{pairpm} we average the fourth powers of the sum and
difference in the \emph{same} pair law; Cauchy--Schwarz gives
\[
 m_j\le m_{j-1}+6\sqrt{m_{j-1}K_1}+K_1\le 9K_1j^2 ,
\]
the final bound by induction. Divide by $T^2$.
\end{proof}

\begin{theorem}[Finite cubes suffice]\label{cubeobstruction}
Assume \eqref{cornerreq} and the indicated actions in complete
rank lattices for arbitrarily large finite sets $I$, with
common $C,D>0$. Then the requirements of Section~\ref{bitreq}
hold with $B=1+2d$, and in every sufficiently large such cube
some finite list cannot be approximated in characteristic zero
in the sense of Section~\ref{rankobstruction}.
\end{theorem}
\begin{proof}
Use Proposition~\ref{chargeprop} with the constant $C$ of
that proposition replaced by $9K$. The only fourth moment
used there, that of $w$ in the displacement paragraph, is
$\le144K=16(9K)$ by \eqref{pairpm} and Lemma~\ref{balanced}.
The choices of a level and the controlled additions use only
the exact pairings, the addition law and the permutation
action. Use an ambient set of $\ge2T+1+|P|+dT$ binary coordinates, so that
$dT$ spare binary coordinates are available, and extend all control
relabelings by the identity on unused binary coordinates.

For the last argument of that proposition choose a spare
block $I_0'$ of size $dT$. Replace the two supporting flags
there by
\[
 q_{u+v},\quad q_{-v},\qquad
 u=a\one_{I_1},\qquad v=a(\one_{I_0}-\one_{I_0'}).
\]
Their second moments are $1+2d,2d$. The permutation
interchanging $I_0$ with $I_0'$ fixes $V=q_u(t)$ and
interchanges $q_v,q_{-v}$, so by \eqref{stepsign}
$q_v[V]=q_{-v}[V]=0$. Since $u+v$ is constant on
$I_1\cup I_0$, the first flag is fixed by all additions
controlled by the first block, and its score on the
corresponding images of $V$ is $\ge q_u[V]$. The second
flag is fixed by all additions controlled by the second
block, with score $0$ on those images. Their sum is $q_u$,
so the same two tangent inequalities give the last bound
of \eqref{witness}. This proves the three requirements,
with $|\Phi|\le1/2$ as before.

For the last conclusion fix a single interval, with
sufficiently small upper endpoint, longer than the uniform
bound in Corollary~\ref{nowitness}, using the slack
parameters in the proof of Theorem~\ref{noapprox} with this
$B$. The choices of $\rho,H$ and the control set for this
interval require only a fixed finite number of binary coordinates, and the
finite approximation argument of that theorem would give a
contradiction in each larger cube if all its finite lists
were approximable.
\end{proof}

The extra block cancels a score on a particular step; it
gives neither independence of arbitrary objects on disjoint
coordinates nor an arithmetic height on their intersections.

\subsection{Allowing a varying positive characteristic}\label{largecharacteristic}
\sectionopening{In this subsection, we show in Proposition~\ref{liftbound} that subspace configurations over fields of large positive characteristic lift to $\C$, so the obstruction of Theorem~\ref{cubeobstruction} persists as $p\to\infty$ with slowly growing dimension.}

\begin{proposition}\label{liftbound}
Let $k,b\ge1$ and put
\[
 K_0=k+\binom{k}{2},\qquad N=(k+6K_0)b^2,\qquad S=4K_0b^2.
\]
Any list of $k$ subspaces in dimension $b$ over a field of
characteristic $p$ has the same dimensions and pairwise
intersection dimensions as a list over $\C$ if
\begin{equation}\label{liftcrit}
 \log p>4N(N+1)2^N\bigl(\log S+2(N+7)\log(2N+2)\bigr).
\end{equation}
Thus for fixed $k$ a diagram excluded by
Theorem~\ref{cubeobstruction} cannot be approximated along
$p\to\infty$ with $b=o(\sqrt{\log\log p})$.
\end{proposition}
\begin{proof}
Use an unknown $b\times b$ matrix for each subspace, allowing
zero columns, and prescribe the ranks of these matrices and
of each pairwise concatenation; this suffices by the
dimension formula. For each such $b\times l$ matrix $A$ of
prescribed rank $r$ impose
\[
              A=XY,\qquad X'X=I_r,\qquad YY'=I_r
\]
with $X\in M_{b\times r}$, $Y\in M_{r\times l}$, and $A=0$
if $r=0$. Factoring through the image proves equivalence
over any field. Since $l\le2b$ and $r\le b$, these are
$\le S$ equations in $\le N$ variables, of degree $\le2$
with coefficients $0,\pm1$. If no complex solution exists, the arithmetic
Nullstellensatz \cite[Theorem~1 (arXiv v1, p.~2)]{KPS}, with logarithmic
coefficient height zero and discarding identically zero
equations, supplies a nonzero integer in the ideal generated
by the equations over $\Z$, whose $\log|\cdot|$ is bounded
by the right side of \eqref{liftcrit}. Reduction and
evaluation at the given solution force $p$ to divide it,
a contradiction. For fixed $k$ and $b=o(\sqrt{\log\log p})$ the logarithm of
the right side of \eqref{liftcrit} is $o(\log\log p)$,
which proves the last claim.
\end{proof}

\section{The rank obtained by differentiating volume}\label{firstvariation}
\sectionopening{In this section, we begin the reconstruction of the normalized rank as the variation of a lattice volume with real translations in a thin interval.}

This section and the next reconstruct the rank part of
the cube construction of \emph{constantterm} \cite{CT}, directly, by
two successive limits: the first produces a volume with real
translations, the second observes its variation in a thin
interval and gives the normalized rank on which the flags
live. We begin with the second limit.

\subsection{Translations and a midpoint}
\sectionopening{In this subsection, we complete a lattice with a modular volume and real translations, and construct in Lemma~\ref{volmid} a midpoint for the squared distance $L$.}
Let $\mathcal L$ be a lattice with a nondecreasing real
function $v$ satisfying
\[
 v(X\vee Y)+v(X\cap Y)=v(X)+v(Y).
\]
Negative volumes are allowed. Define
\[
 E(X,Y)=v(X\vee Y)-v(Y)=v(X)-v(X\cap Y),\qquad
 d_v(X,Y)=E(X,Y)+E(Y,X).
\]
As for finite ranks, $E(X,Z)\le E(X,Y)+E(Y,Z)$, since
$v(X\cap Y)+v(Y\cap Z)\le v(Y)+v(X\cap Z)$. By the volume
identity for $X\cap W$ and $X\cap Y$, intersecting both
arguments with the same element weakly decreases $E$; the
dual for joins follows by reversing order and replacing $v$
by $-v$. Thus we may identify points at zero distance and
complete, extending both operations by continuity. The
lattice identities, the volume identity and monotonicity
survive, since $|v(X)-v(Y)|\le d_v(X,Y)$, and now
$E(X,Y)=0\iff X\le Y$. Work in this completion.

Suppose there are order automorphisms $T_a$, $a\in\R$,
with $T_aT_b=T_{a+b}$ and
\begin{equation}\label{volshift}
 T_aX\le X\ (a\ge0),\qquad v(T_aX)=v(X)-a .
\end{equation}
They preserve $d_v$, and $d_v(T_aX,T_bX)=|a-b|$. Put
\[
 e_{XY}(t)=E(T_tX,Y),\qquad
 L(X,Y)=2\int_0^\infty(e_{XY}(t)+e_{YX}(t))\dd t .
\]
($L$ is a squared quantity.) The functions $e$ are
nonnegative, decreasing and $1$-Lipschitz, with
\begin{align}
 e_{XY}(t)-e_{YX}(-t)&=v(X)-v(Y)-t,\notag\\
 e_{XZ}(s+t)&\le e_{XY}(s)+e_{YZ}(t).\label{voltriangle}
\end{align}
Taking $s=t$, finiteness of $L$ is transitive; it is preserved
by a fixed translation of one argument.

\begin{lemma}\label{volmid}
For $A,B$ with $L(A,B)<\infty$ the element
\[
                M=\bigvee_{a\in\R}(T_aA\cap T_{-a}B)
\]
exists and $L(A,M),L(B,M)<\infty$. For all $N$ with both
terms on the right finite,
\begin{equation}\label{volmidinequality}
                L(A,B)\le2L(A,N)+2L(B,N),
\end{equation}
with equality for $N=M$. If equality holds, then for all
$a$, with $X=T_aA$ and $Y=T_{-a}B$,
\begin{equation}\label{volmidsteps}
      X\cap Y\le N,\qquad N=(X\cap N)\vee(Y\cap N).
\end{equation}
\end{lemma}
\begin{proof}
Take successive finite joins over an enumeration of
$\Q$ starting with $0$. All are $\le A\vee B$, since
$a\ge0$ or $-a\ge0$. They converge, as their volumes
increase to a finite limit and distance along a chain is
volume difference; continuity includes every real $a$. This
gives $M$. Each term at $b\ge a$ is $\le X$ and each at
$b\le a$ is $\le Y$, proving \eqref{volmidsteps} for $M$.

For any $N$ the continuous defect
\[
 e_{AN}(a)+e_{NB}(a)-e_{AB}(2a)
   =v(N)-v((X\cap N)\vee(Y\cap N))+E(X\cap Y,N)
\]
is nonnegative, with equality iff \eqref{volmidsteps}
holds; reversing the endpoints replaces $a$ by $-a$. Thus
the zero defects for $M$ bound each of the four integrands
for $L(A,M),L(B,M)$ by one of the two endpoint integrands
at twice the argument. For general $N$, the right minus the
left side of \eqref{volmidinequality} is four times the
integral over $a>0$ of the two defects. This proves the assertion.
\end{proof}

\subsection{The derivative and the comparison of two directions}
\sectionopening{In this subsection, we differentiate the volume on the intervals $[T_hM,M]$ to obtain the rank lattice $L_M$, and attach in Proposition~\ref{volview} a flag $H_X$ to each $X$ with $L(X,M)<\infty$, with prescribed tails and moments.}
Fix $M\in\mathcal L$. All constructions below can be confined
to a countable family in $\mathcal L$ containing $M$ and
closed under lattice operations, rational translations and
a given finite group of volume-preserving automorphisms
fixing $M$ and commuting with translations; so subsequences
suffice.

For $h>0$ take the interval $[T_hM,M]$ and put
\[
 r_h(U)=\frac{v(U)-v(T_hM)}h,\qquad
 P_h X=(X\cap M)\vee T_hM .
\]
This gives a normalized rank on the interval. By modularity and
translation,
\begin{equation}\label{layerformula}
 r_h(P_hT_t X)=\frac{e_{XM}(t-h)-e_{XM}(t)}{h},
\end{equation}
since both numerators equal
$v(T_t X\cap M)-v(T_t X\cap T_hM)$. By order the quotient is
decreasing in $t$, so $e_{XM}$ is midpoint convex, hence
convex by continuity. Its negative left derivative
$p_X(t)\in[0,1]$ exists and is decreasing and left
continuous (the left derivative is the supremum of the
secant slopes from the left, and these are monotone and
continuous). Upper and lower sums of these slopes give
\[
       \int_a^b p_X(t)\dd t=e_{XM}(a)-e_{XM}(b).
\]

Let $h\downarrow0$ along a subsequence of $1/j$ on which
the ranks of all finite expressions in the $P_h X$, zero
and top of each interval included, converge; it exists by
countability and the rank bounds. Take the limiting lattice
of expressions, identify distance zero, and complete as
above, obtaining a complete rank lattice $L_M$; write $PX$
for the image of $X$. All lattice identities and the group
action pass to the limit. The map $P$ is order preserving,
$P(X\cap M)=PX$, $PM=\top$, and
\[
       P(X\vee Y)=PX\vee PY\qquad(X,Y\le M),
\]
as at every $h$; it need not preserve intersections.

\begin{proposition}\label{volview}
Take $X,Y$ in the chosen countable family.
For $L(X,M)<\infty$ the steps $P(T_t X)$ at rational $t$
extend to a flag $H_X$ on $L_M$. Its weight $U_X$ satisfies
\begin{align}
 \mathbb E(U_X-a)_+&=e_{XM}(a),&
 \mathbb E(-U_X-a)_+&=e_{MX}(a),\label{viewpos}\\
 \mathbb E U_X&=v(X)-v(M),&
 \mathbb E U_X^2&=L(X,M).\notag
\end{align}
If also $L(Y,M)<\infty$, then for all $a\in\R$,
\begin{align}
 \mathbb E(U_X-U_Y-a)_+&\le e_{XY}(a),&
 d_2(H_X,H_Y)^2&\le L(X,Y).\label{viewtail}
\end{align}
If equality holds in \eqref{volmidinequality} for
$A=X,B=Y,N=M$, then $U_X+U_Y=0$ in their joint law.
\end{proposition}
\begin{proof}
By \eqref{layerformula} the steps at rational levels
decrease and have ranks $p_X(t)$; by completeness and left
continuity left limits give these ranks everywhere. Since
the two nonnegative decreasing excess functions for $X,M$
tend to $0$ at $+\infty$, integrating $p_X$ and $1-p_X$ gives
\[
 \int_a^\infty p_X(t)\dd t=e_{XM}(a),\qquad
 \int_{-\infty}^{-a}(1-p_X(t))\dd t=e_{MX}(a)
\]
by \eqref{voltriangle}; hence the required end limits. The
tail formulas give \eqref{viewpos} and the mean, and
integrating the sum of the two positive parts over $a>0$
gives half the second moment.

For rational $a$ put $Z=T_a X\vee Y$. The functions
$e_{ZM}(t)$ and $e_{MZ}(t)$ are bounded above by
$e_{XM}(t+a)+e_{YM}(t)$ and $e_{MY}(t)$ respectively,
by subadditivity under joins and order, so $H_Z$
exists. For rational $t$, hence for all $t$,
\[
 H_X(t+a)\vee H_Y(t)\le H_Z(t),
\]
only an inclusion. Subtract $r(H_Y(t))$ and integrate
over $t$: by the joint tails the left side gives
$\mathbb E(U_X-U_Y-a)_+$, the right side the difference of
means $v(Z)-v(Y)=e_{XY}(a)$. Continuity in $a$ gives the
first inequality of \eqref{viewtail}; adding its reverse
and integrating over $a>0$ gives the second.

For the equality assertion, \eqref{volmidsteps} and the
join rule below $M$ give $H_X(a)\vee H_Y(-a)=\top$ for all
$a\in\Q$. Hence $U_X+U_Y\ge0$ a.s., since a negative
sum would be detected by a rational threshold. Also
\[
 L(X,T_bM)=\mathbb E(U_X+b)^2 ,
\]
by integrating the two shifted tails in \eqref{viewpos}.
By \eqref{volmidinequality} and the given equality, the sum
of this and the same expression for $Y$ is minimal at
$b=0$; its vanishing linear coefficient gives
$\mathbb E(U_X+U_Y)=0$.
\end{proof}

\subsection{The cube of translations}
\sectionopening{In this subsection, we apply the first variation to a cube of elements $A_Z$ satisfying \eqref{volcube}, and prove in Theorem~\ref{viewcube} that the resulting flags satisfy the conditions of Section~\ref{cornerflags}.}
Suppose now that a finite set $I$ of $n$ binary coordinates gives elements
$A_Z$, $Z\subset I$, satisfying
\begin{align}
 e_{A_Z A_W}(t)&=g_{Z\triangle W}(t),&
 \int_0^\infty g_U(t)\dd t&=D|U|,\label{volcube}\\
 g_{\{i\}}(t)&\le Ce^{-t}\quad(t\ge0),&
 C,D&>0.\notag
\end{align}
Assume that the permutations of the binary vectors act
on $\mathcal L$ by volume-preserving order automorphisms
commuting with translations, carrying the $A_Z$ as specified
for $Y_Z$ in Section~\ref{cornerflags} (for coordinate
relabelings and for permutations of either of the two
indicated groups of binary coordinates).

\begin{theorem}\label{viewcube}
Take $M$ in Lemma~\ref{volmid} for $A=A_\varnothing$,
$B=A_I$. Then the first variation gives a complete rank
lattice with flags satisfying all conditions of
Section~\ref{cornerflags}, with the same $C,D$.
\end{theorem}
\begin{proof}
The group fixes both endpoints, hence $M$. Use the
countable family generated by $M$ and all $A_Z$; the action
descends to $L_M$ with the required properties. By symmetry
at $t=0$ all $v(A_Z)$ are equal. Since
$L(A_Z,A_W)=4D|Z\triangle W|$, all flags $Y_Z=H_{A_Z}$
exist by transitivity and the midpoint lemma. By
Proposition~\ref{volview} the two endpoint flags are
opposite, so by equality in \eqref{volmidinequality} each
has squared norm $Dn$; their means are equal, hence zero,
and the common volume gives zero mean for every corner.

By Lemma~\ref{paircalculus}, pairing $Y_Z$ with the opposite
endpoints gives a sum $\le0$. Consequently
\[
 2\|Y_Z\|_2^2+2Dn\le d_2(Y_Z,Y_\varnothing)^2+
 d_2(Y_Z,Y_I)^2\le 4D(|Z|+|Z^c|)=4Dn .
\]
But \eqref{volmidinequality} on $A_Z,A_{Z^c}$ gives
$\|Y_Z\|_2^2+\|Y_{Z^c}\|_2^2\ge2Dn$. Thus every squared
norm is $Dn$, equality holds in that midpoint inequality
for every complementary pair, and Proposition~\ref{volview}
gives opposition. Expanding the second inequality of
\eqref{viewtail} gives the pairing bound of
\eqref{cornerreq}, and its first inequality gives the
required exponential bound.
\end{proof}

\proofstep{The role of the limits}
If every finite list of every interval $[T_hM,M]$ is
approximable with its normalized ranks $r_h$ in characteristic
zero, so is every finite list in $L_M$: approximate
the list in rank distance by expressions before completion,
then choose one $h$ approximating all their ranks and
intersection ranks; moving two arguments changes ranks by
at most the sum of the distances moved. Hence
Theorem~\ref{cubeobstruction} applies already to the
intervals for sufficiently large cubes. Even a sequence
$h\downarrow0$ of intervals with this approximation property
suffices for a contradiction, starting with that sequence
in \eqref{layerformula}. The volume giving these intervals
remains to be constructed.

\section{From matrix costs to volume}\label{matrixcost}
\sectionopening{In this section, we state conditions on costs of finite matrices of formal operators and prove in Theorem~\ref{costcube} that they imply \eqref{volcube}, hence the conclusions of Theorem~\ref{cubeobstruction}.}
 These conditions are the part of the
cost construction at the trivial absolute value used for
ranks. We prove the implication, including strict positivity
and the order of the limits, without assuming that a
normalized rank is given by ordinary dimensions.

\subsection{The input}\label{costinput}
\sectionopening{In this subsection, we list the conditions on the costs $p_{I,j}$, including the strict inequality \eqref{lowercost}, and state Theorem~\ref{costcube}, which derives \eqref{volcube} from them.}
Write $\Omega_I=\{0,1\}^I$. On $\Omega_I\times\Omega_I$
let $\Gamma_I$ be generated by independent permutations of
the two factors and by the exchanges $s_Z$ which swap the
two binary coordinates at each index in $Z\subset I$; let
$\Gamma_I^0$ be the product subgroup of independent
permutations; then $s_Zs_W=s_{Z\triangle W}$.

Use the ring of formal finite sums of $t^a g$, $a\in\R$,
$g\in\Gamma_I$, with integer coefficients, $t^at^b=t^{a+b}$,
$t^a$ central and group elements multiplied by composition.
Let $O$ be the subring with $a\ge0$ and $O'\subset O$ the
subring with $g\in\Gamma_I^0$. Equivalently, for our purposes, one may start
with a larger system of coefficients and restrict the costs
to these matrices whenever the following conditions hold.

For each finite $I$ and integer $j\ge0$ write $\tau_j=2^{-j}$.
Assume a function $p=p_{I,j}\ge0$ on finite rectangular
matrices, empty ones included, such that, with $1$ the
$1\times1$ identity and $\oplus$ block sum:
\begin{enumerate}
\item $p(1)\le1$, and $p(SAT)\le p(A)$ for $S$ over $O$
and $T$ over $O'$ of any compatible sizes.
\item For every $A,B,X$ of suitable sizes,
\[
 p(A\oplus B)\le p(A)+p(B),\qquad
 p(A\oplus B)\le p\begin{pmatrix}A&X\\0&B\end{pmatrix}.
\]
If $p(B)>0$, then $p(1\oplus B)\ge1+p(B)$.
\item For all real $a$, positive integers $m$ and all $Z$,
\[
 p(t^a A)=e^{-a}p(A),\qquad
 p((t^{\log m}A)^{\oplus m}\oplus Z)=p(A\oplus Z).
\]
\end{enumerate}
Put $R_U(a)=[1,\ t^a s_U]$. The further comparisons are
\begin{align}
 p_{I,j}\left(\bigoplus_i R_U(a_i)\right)
 &=p_{I',j'}\left(\bigoplus_i R_{U'}(a_i)\right)
 &&\text{if }4^{-j}|U|=4^{-j'}|U'|,\label{samecost}\\
 p_{I,j}(R_{\{x\}}(\tau_j a))
 &\le 1+C\tau_j e^{-a} &&(a\ge0),\label{uppercost}
\end{align}
for every finite list of shifts in the first line, and
one common $C>0$ in the second, and
\begin{equation}\label{lowercost}
   p_{I,0}([g_1,\ldots,g_m])>1
 \quad\text{for some }I,m\text{ and }g_i\in\Gamma_I .
\end{equation}
This condition, on a row with one output, is where a strict
lower estimate on the cost of combining different
permutations enters.

\begin{theorem}\label{costcube}
The input in Section~\ref{costinput} implies
\eqref{volcube}, with its permutation action, for every
$n=|I|=4^\ell$, with a single $0<D\le C$. Hence it implies
all the conclusions of Theorem~\ref{cubeobstruction}.
\end{theorem}

\subsection{An additive rank attaining a given price}
\sectionopening{In this subsection, we prove in Lemma~\ref{addrank} that for any target matrix $A$ there is an additive rank $\alpha\le p$ with $\alpha(A)=p(A)$ and $\alpha(1)=1$, obeying the monotonicity, triangular and shift conditions of Section~\ref{costinput}.}
Only a countable ring is needed: for the rank construction
and all expressions before completion, restrict the shifts
to the additive subgroup generated by $\Q$ and $\log m$,
$m\ge1$. Real shifts in bounds involving a single row are
recovered afterwards by continuity.

\begin{lemma}\label{addrank}
For any one target $A$ there is a function $\alpha\le p$
attaining $p(A)$, additive on block sums, with
$\alpha(1)=1$, and obeying the monotonicity, triangular,
shift and nonnegativity conditions above.
\end{lemma}
\begin{proof}
By the shift rule zero matrices have price $0$. At the
indices of \eqref{lowercost}, the unit inequality and
subadditivity give $p(1)=1$. Allowed column operations
make $R_\varnothing(0)$ equivalent to $1$, so
\eqref{samecost} gives $p(1)=1$ at all indices; by
projection $p(1\oplus Z)\ge1+p(Z)$ even if $p(Z)=0$.
The copy and shift rules give $p(A^{\oplus m})=mp(A)$.

Identify matrices up to separate row and column permutations,
which preserve price, and temporarily use $+$ for block sum
on this commutative monoid. Starting with $f=p$, preserve
nonnegativity, monotonicity under adding a summand,
subadditivity, integer homogeneity and every inequality
\[
         p(X+Z)\le p(Y+Z)+b \qquad\text{valid for all }Z
\]
in the corresponding form for $f$. For a chosen direction $V$
replace $f$ by
\[
          f_V(X)=\lim_{k\to\infty}(f(X+kV)-kf(V)).
\]
The terms decrease by subadditivity and are nonnegative by
monotonicity and homogeneity. All specified inequalities
persist (for subadditivity use $2k$ on the left and $k$ on
each summand; for homogeneity let $k$ run through multiples
of the given integer). Moreover $f_V\le f$,
$f_V(X+V)=f_V(X)+f(V)$, $f_V(V)=f(V)$, and every previous
exact translation identity is preserved.

Start with $V=A$, then use each matrix in a countable
enumeration. The decreasing pointwise limit $\alpha$ is
additive, $\alpha(A)=p(A)$, and $\alpha(1)=1$ by the unit
inequality. Matrix monotonicity and the triangular
inequality hold for $\alpha$ since the original inequalities
hold with any common block appended (extend multipliers by
identities and the upper off-diagonal block by zeros). The
copy rule persists, so $m\alpha(t^{a+\log m}B)=\alpha(t^aB)$;
thus the shift rule is exact at logarithms of positive
rationals, hence on the whole subgroup by monotonicity in
the shift and density.
\end{proof}

\subsection{A lattice of linear relations}\label{relrank}
\sectionopening{In this subsection, we use an additive rank $\alpha$ to define, by \eqref{relformula}, a rank on subgroups given by linear relations, and prove in Lemma~\ref{rellemma} that it is nonnegative, monotone and modular.}
Fix such an $\alpha$. For an arbitrary left $O$-module
$W$ and an $O'$-stable additive subgroup $U\subset W$,
consider the subgroup defined by
\[
        X(P,Q)=\{Pz:z\in U^b,\ Qz=0\},
\]
where $P,Q$ are matrices over $O$ with $b$ columns.
For a fixed number of output rows, order these expressions
by inclusion for \emph{every} pair $W,U$, with joins sums
of subgroups and meets intersections. Define
\begin{equation}\label{relformula}
       rX(P,Q)=\alpha\binom{P}{Q}-\alpha(Q).
\end{equation}

\begin{lemma}\label{rellemma}
This is a well-defined nonnegative monotone modular rank
before normalization. In particular, for one output row
the join of $g_i t^{a_i}U$ with $a_i\ge0$ has rank
$\alpha([g_i t^{a_i}]_i)$.
\end{lemma}
\begin{proof}
Projection gives nonnegativity. If
$X(P,Q)\subseteq X(P',Q')$, use the free left module on
$b$ generators modulo the submodule generated by the rows
of $Q$, and let $U$ be the $O'$-span of the generator
classes. The list of classes $z$ satisfies $Qz=0$, so
$Pz=P'z'$ with $z'=Az$, $A$ over $O'$, $Q'z'=0$; by the
presentation of the module,
\[
             \binom{P}{0}=\binom{P'}{Q'}A+BQ
\]
for $B$ over $O$. In the matrix
\[
              \begin{pmatrix}P'&P\\Q'&0\\0&Q\end{pmatrix}
\]
a column shear by $A$ and a row shear by $B$, permitted
multipliers with permitted inverses, eliminate the top two
blocks of the last column, so its rank is
$\alpha\binom{P'}{Q'}+\alpha(Q)$. Interchanging the column
groups and the last two row groups bounds it below by
$\alpha\binom{P}{Q}+\alpha(Q')$. This proves monotonicity,
including independence of the presentation.

For the sum take $P''=[P,P']$, $Q''=Q\oplus Q'$.
For the intersection take $[P,0]$ as output and append
$[P,-P']$ to $Q''$ as an equation. By row subtraction the
stacked matrix for the intersection has rank
$\alpha\binom{P}{Q}+\alpha\binom{P'}{Q'}$, and by sign
changes its equation matrix has the rank of the stacked
matrix for the sum; substitution in \eqref{relformula}
gives modularity. A row with no equations has rank given
by $\alpha$, since zero matrices have rank $0$.
\end{proof}

In the one-row lattice use the upper bound
$H=\bigvee_{g\in\Gamma_I}gU$ and lower bound zero,
identifying distance zero. Since nonnegative shifts
preserve $U$, each monomial in an output row takes $U$
into some $gU$, which proves the upper bound even with
equations present. Left multiplication by any element of $\Gamma_I$ is a
rank-preserving automorphism: it and its inverse are
allowed row multipliers on the output, leaving the
equations unchanged.

For any finite expression in leaves $g t^a U$ using only
nonempty finite joins and meets, increase \emph{every}
exponent by $c\ge0$; the rank is multiplied by $e^{-c}$,
by \eqref{relformula}, since the displayed presentations of
sums and intersections multiply \emph{both} $P,Q$ by $t^c$
when all leaves are shifted. We do not assert that
multiplication by $t^c$ takes an intersection to the
intersection of the images in every test module; this
distinction is essential in allowing arbitrary modules.

\subsection{An integrated displacement}\label{displace}
\sectionopening{In this subsection, we define the integrated displacement $J_\alpha$, bound the excess functions $b_U$ by the envelope \eqref{rowenvelope}, and prove in Lemma~\ref{dispquad} that $J_\alpha$ is subadditive under symmetric difference.}
For an admissible additive rank $\alpha$ as in
Lemma~\ref{addrank} put
\[
 b_U(a)=\alpha(R_U(a))-1,\qquad
 J_\alpha(U)=\int_0^\infty b_U(a)\dd a .
\]
After extension from the subgroup, $b_U\ge0$ is decreasing
and continuous: for $c\ge0$,
$e^{-c}\alpha(R_U(a))\le\alpha(R_U(a+c))\le\alpha(R_U(a))$,
by shifting both columns and comparing the first. Also
$b_\varnothing(a)=0$ for $a\ge0$. In the interval with top
$H$ put $X_Z(a)=t^a s_Z U$ for $a\ge0$, $U$ here the
distinguished subgroup; for real $a$ use the completion,
since the distance between nested steps is the difference
of their ranks $e^{-a}$. Then
\begin{equation}\label{gaprow}
  E(X_Z(a),X_W(b))=e^{-b} b_{Z\triangle W}(a-b)
                     \qquad(a,b\ge0),
\end{equation}
where $E$ uses rank as volume, by factoring $t^b s_W$ out
of the two-column row and the shift rule on matrices, even
if $a-b<0$. For $a,b\ge0$, the triangle inequality through
$X_Z(a)$ between $X_{Z\triangle W}(a+b)$ and
$X_\varnothing(0)$ gives
\[
 b_{Z\triangle W}(a+b)\le e^{-a} b_W(b)+b_Z(a).
\]
Splitting into $k=|Z|>0$ singleton steps and using
\eqref{uppercost} gives the common envelope
\begin{equation}\label{rowenvelope}
       0\le \tau_j^{-1} b_Z(\tau_j a)\le k C e^{-a/k}
              \qquad(a\ge0).
\end{equation}

\begin{lemma}\label{dispquad}
For each $\alpha$,
\[
         J_\alpha(Z\triangle W)\le J_\alpha(Z)+J_\alpha(W).
\]
\end{lemma}
\begin{proof}
Normalize the rank by $R=rH\ge1$, and use $X_Z(t)$ as flag
steps for $t>0$ and $H$ for $t\le0$. The marginal law is
exponential of mass $1/R$ on $(0,\infty)$, with the
remaining mass at $0$. Integrating the positive joint tails
over $a\ge b>0$ gives
\[
 \frac1R\int_0^\infty\int_b^\infty
       (e^{-a}-e^{-b}b_{Z\triangle W}(a-b))\dd a\dd b
   =\frac{1-J_\alpha(Z\triangle W)}R
\]
by \eqref{gaprow}, and likewise for the other half. Since
each second moment is $2/R$, the squared joint distance is
$4J_\alpha(Z\triangle W)/R$.

For any four flags $A,B,C',D'$,
\[
 d_2(A,C')^2+d_2(B,D')^2\le d_2(A,B)^2+d_2(B,C')^2
   +d_2(C',D')^2+d_2(D',A)^2.
\]
Indeed, expand $d_2(A+C',B+D')^2\ge0$, bound the cross pairing
below by the sum of the four side pairings by
superadditivity, and rearrange. Apply this to the flags at
$\varnothing,Z,Z\triangle W,W$, whose two diagonals have
equal squared distance, as do opposite sides.
\end{proof}

\subsection{Maximization at different scales}\label{scaledmax}
\sectionopening{In this subsection, we show that the maximum $M_j(k)$ of $J_\alpha$ depends only on $4^{-j}k$, deduce its positivity from \eqref{lowercost}, and obtain the simultaneous limits \eqref{allswaps}.}
For $|Z|=k$ set $M_j(k)=\sup_\alpha J_\alpha(Z)$,
over all additive ranks dominated by the given cost and
obeying Lemma~\ref{addrank}. It depends only on $4^{-j}k$:
approximate each integral by a sum with rational mesh $h$
and $N$ terms starting at $0$, with error at most
$h b_Z(0)$ plus the tail beyond $Nh$, uniformly controlled
by \eqref{rowenvelope}. The supremum of the sums is
\[
        h\left(p_{I,j}\left(\bigoplus_{i=0}^{N-1}
                            R_Z(ih)\right)-N\right)
\]
by Lemma~\ref{addrank} applied to this single matrix; now
use \eqref{samecost} and pass to the limit for both data
sets. (Maximizing each sample separately would not suffice.)

Positivity. In this paragraph write $U_0$ for the
distinguished subgroup and,
for an element $g$ of $\Gamma_I$, $d(g)=E(gU_0,U_0)$. Then $d|_{\Gamma_I^0}=0$
and, by the triangle inequality and left invariance,
$d(gh)\le d(g)+d(h)$. Writing each element as a word in local
permutations and singleton exchanges,
\[
 r\left(U_0\vee\bigvee_i g_iU_0\right)-1
 \le\sum_i d(g_i)
 \le\sum_{\text{singleton occurrences }x} b_{\{x\}}(0).
\]
The first bound follows by adjoining subgroups one by one,
since the excess decreases in the second argument. For the
target row in \eqref{lowercost} choose an attaining rank.
If its excess is $\theta>0$, then the words contain $m'>0$
singleton occurrences, and some gap is $\ge u=\theta/m'$.
Therefore
\[
       M_0(1)\ge\int_0^{\log(1+u)}((1+u)e^{-a}-1)\dd a
              =u-\log(1+u)>0.
\]
The same word estimate for all elements of $\Gamma_I$ at any scale gives
$1\le rH\le1+B_I\tau_j$, with $B_I<\infty$ independent of
$j$ and of the additive rank.

By Lemma~\ref{dispquad}, $M_j(1)=M_{j+1}(4)\le4M_{j+1}(1)$,
so $D_j=4^j M_j(1)$ increases; $D_j\le C$ by
\eqref{rowenvelope}. Put $D=\lim D_j\in(0,C]$.
For $n=4^\ell$ and $j\ge\ell$,
\[
     4^j M_j(n)=nD_{j-\ell}\longrightarrow nD.
\]
Fix $I$ of size $n$ and choose one $\alpha_j$ at each $j$
with $J_{\alpha_j}(I)\ge M_j(n)-4^{-j}/(j+1)$. For
$Z\subset I$, subadditivity gives both
\[
 4^jJ_{\alpha_j}(Z)\le |Z|D_j,\qquad
 4^jJ_{\alpha_j}(Z)\ge4^jJ_{\alpha_j}(I)-|Z^c|D_j .
\]
Consequently
\begin{equation}\label{allswaps}
      \lim_j4^jJ_{\alpha_j}(Z)=D|Z|
                     \quad\text{simultaneously for all }Z .
\end{equation}
No common maximizer for different subsets is needed.

\subsection{The first limit and the finite diagrams}
\sectionopening{In this subsection, we take the limit in $j$ of the rescaled relation ranks to complete the proof of Theorem~\ref{costcube}, and deduce in Corollary~\ref{beforevolume} that some finite diagram of relations is not approximable in characteristic zero.}
\begin{proof}[Completion of the proof of Theorem~\ref{costcube}]
Use formal expressions $X$ made by finite joins and meets
from leaves $(g,a)$ with $g\in\Gamma_I$, $a\in\Q$, and let
$T_c$ add $c$ to every exponent. Choose $c\ge0$ rational
with all exponents in $T_cX$ nonnegative. Evaluate at stage
$j$ by assigning to the leaf $(g,a+c)$ the subgroup
$g t^{\tau_j(a+c)}U_0$, and let $r_j(T_cX)$ be its rank from
\eqref{relformula}. Then $r_j(T_cX)=1+O_{X,c,I}(\tau_j)$:
this holds for leaves by their exponential rank, and for
joins and meets since codimension in $H$ is nonnegative and
the codimension of a meet is at most the sum of the two.

Take a subsequence giving limits for the countably many
expressions and clearances, and define
\begin{equation}\label{blowrank}
         v(X)=c+\lim_j \frac{r_j(T_c X)-1}{\tau_j}.
\end{equation}
By the scaling of the presentations in Section~\ref{relrank}
this is independent of $c$, since $c\mapsto c+b$ multiplies
the rank by $e^{-\tau_j b}$. The modular identity and the
excess triangle inequality pass to the limit with a common
clearance. The distance between two expressions is the limit
of their rank distances divided by $\tau_j$ after that same
clearance; it is a pseudometric, joins and meets contract
separately, and all lattice identities hold modulo zero
distance since they hold at every stage. Quotient and
complete as in Section~\ref{firstvariation}.

Translations by rationals now satisfy \eqref{volshift}.
(Order: since $U_0$ is stable under nonnegative shifts,
increasing a leaf exponent shrinks its image at every
stage.) The translations are isometries with
$d_v(T_aX,T_bX)=|a-b|$, so they extend to $\R$. Every
diagonal permutation $(g,g)$ preserves $U_0$, acts by left
multiplication on leaves, commutes with the translations
and preserves volume. Put $A_Z=(s_Z,0)$. A coordinate
relabeling conjugates $s_Z$ to the relabeled exchange, and
a permutation acting on $Z$ or on $Z^c$ alone commutes with
$s_Z$; in both cases the rule for $A_Z$ follows since the
rightmost local permutation preserves $U_0$.

Write $b_{U,j}$ for the gap of $\alpha_j$. Formula
\eqref{gaprow} with common clearance gives
\[
       e_{A_Z A_W}(a)=
          \lim_j\tau_j^{-1} b_{Z\triangle W,j}(\tau_j a)
          =:g_{Z\triangle W}(a).
\]
This holds for rational $a$ since $e^{-\tau_j c}\to1$. By
the shift estimate and the bound at $0$ the approximating
functions are uniformly Lipschitz on $[0,\infty)$, so
convergence holds for real $a\ge0$; for negative arguments
use $1+b_{Z,j}(-a)=e^a(1+b_{Z,j}(a))$ (left multiplication
by $s_Z$, column exchange and shifting). By
\eqref{rowenvelope}, \eqref{allswaps} and dominated
convergence,
\[
   \int_0^\infty g_Z(a)\dd a
       =\lim_j \tau_j^{-2}J_{\alpha_j}(Z)=D|Z|,
\]
and the singleton tail follows likewise. This proves
\eqref{volcube}, so Theorems~\ref{viewcube}
and~\ref{cubeobstruction} apply.
\end{proof}

\begin{corollary}\label{beforevolume}
Under the same hypotheses, for every sufficiently large
$n=4^\ell$ the additive ranks used in \eqref{allswaps}
must, at all sufficiently large $j$, have some finite
diagram of linear relations below $H$ whose ranks and
pairwise intersection ranks, normalized by $r_j H$, cannot
be approximated in characteristic zero; relations formed by
finite joins and meets of shifted images under elements of
$\Gamma_I$ suffice.
\end{corollary}
\begin{proof}
Suppose for arbitrarily large $n$ there is a subsequence
of $j$ for which all such diagrams are approximable, and use
it in \eqref{blowrank}. We show that every finite list in
each interval $[T_h M,M]$, $h\in\Q_{>0}$, is
approximable. Approximate $M$ in $d_v$ by an expression $A$,
put $B=T_hA$, approximate the list by expressions $Y_i$,
and replace them by $X_i=(Y_i\vee B)\cap A$; these still
approximate the list arbitrarily well, since the original
objects lie in $[T_hM,M]$ and both operations contract.
Up to arbitrarily small errors, all ranks in the interval
are now $(v(\cdot)-v(B))/h$.

At a common clearance, suppressed in the notation,
$B\le X_i\le A$ at every stage, and
\[
 D'_j=r_j A-r_j B=(1-e^{-\tau_j h})r_j A\sim \tau_j h .
\]
By \eqref{blowrank}, $(r_j(\cdot)-r_jB)/D'_j$ converges to
the desired interval ranks for these expressions and their
intersections. Approximate the finite diagram including
$A,B$ by ordinary subspaces, with error $\eta$ after
normalizing by $r_j H$, and replace $B$ by $B^*=B\cap A$
and $X_i$ by $(X_i\cap A)+B^*$. By the approximate
inclusion the first change has rank distance $\le2\eta$.
For the second, intersecting with $A$ costs $\le2\eta$ and
adjoining $B^*$ at most $2\eta$ more, since $B^*\subset A$
and the defect of $B\subset X_i$ is $\le2\eta$. Hence the
intersection ranks change by $O(\eta)$. Pass to $A/B^*$
and divide by its dimension; by the quotient dimension
formula the errors are $O(\eta\,r_j H/D'_j)$ for $\eta$
sufficiently small. This is permissible since we fix $h$,
then the expressions, then $j$, and only then $\eta$; an
error merely tending to $0$ with $j$ would not suffice.

Apply the observation following Theorem~\ref{viewcube},
with $h\in\Q_{>0}$, $h\to0$. This contradicts
Theorem~\ref{cubeobstruction} for arbitrarily large $n$.
\end{proof}

Quantitatively: for each sufficiently large fixed $n$, one
fixed finite list of expressions in leaves $gt^{\tau_j a}U_0$,
$a\in\Q_{\ge0}$, has distance $\ge c_n\tau_j$ from the
ordinary characteristic-zero diagrams for all sufficiently
large $j$, distance being the infimum of the largest error
in the normalized ranks and intersection ranks. Indeed,
enumerate all such expressions. If the assertion failed,
then for each $k$ we could choose increasing $j_k$ and an
approximation of the first $k$ expressions with error
$<\tau_{j_k}/k$; extracting the volume subsequence from
these indices, for fixed rational $h>0$ and fixed
expressions the quotient errors above would be
$O(1/(kh))$, giving the same contradiction. This holds for
the same sufficiently large sizes as
Theorem~\ref{cubeobstruction}, whose threshold depends only
on the common constants. Conversely, by the codimension
estimate in \eqref{blowrank}, replacing all objects by the
entire space shows that a fixed list of these expressions
always admits error $O(\tau_j)$.

Thus the approximation issue is already present at the
additive matrix ranks and cannot be explained solely by the
later selection of a model with independent supports. The
next issue is the existence of the costs, including the
strict inequality \eqref{lowercost}.

\section{A construction at the trivial absolute value}\label{exactcost}
\sectionopening{In this section, we prove Theorem~\ref{exacttheorem}: assuming the exact case of \eqref{twopublic}, we construct costs with all the properties of Section~\ref{costinput}, with $C=e$.}

The construction uses
a comparison of finite tensors, following the argument of
\emph{constantterm} \cite{CT} through a comparison of a swap with a
row of permutations and the factorization into three
shears. Here exact identities over $\Q$ suffice, and we use
the exact case of \eqref{twopublic}; comparisons at several
absolute values also need its error terms.

\begin{theorem}\label{exacttheorem}
Assume the exact case of \eqref{twopublic} with $G=L=0$
and $b=0$. There are costs with all the properties of
Section~\ref{costinput}, with $C=e$. Consequently the rank
lattices of Theorem~\ref{cubeobstruction} exist,
including the finite diagrams of
Corollary~\ref{beforevolume}.
\end{theorem}

\subsection{Exact decompositions with auxiliary identities}\label{exactrates}
\sectionopening{In this subsection, we define the prices $P_{\lambda,r,r'}$ of formal sums of four-index matrices through exact expansions with auxiliary identities, and record their calculus in Lemma~\ref{exactcalculus}.}
Use natural logarithms. A matrix from $A\otimes B$ to
$D\otimes C$ over $\Q$ has four indices, labeled
$0,1,3,2$ in that order. A local map on a pair of indices
is a tensor product of two maps. We measure the cost of a
factorization
\[
        A\otimes B\xrightarrow{\ U\ }\Q^p\otimes\Q^q
               \xrightarrow{\ V\ }D\otimes C
\]
in which $U$ is a sum of $s$ local maps and $V$ a sum of
$s'$ local maps, $p,q,s,s'\in\Z_{>0}$. Equivalently the
contraction uses equality tensors of dimensions
$p,q,s,s'$ on the edges $03,12,01,32$, with a linear map at
each vertex: expand $V U$ over the two middle indices and
the two summation indices of the local decompositions;
conversely, fixing the latter two indices recovers the
summands of $U,V$.

Allow a finite formal sum $T=\sum_a t^a T_a$ of these
matrices with real exponents; products, including tensor
products, add exponents. For $\lambda>0$, $r,r'\ge0$ define
$P_{\lambda,r,r'}(T)$ as follows. At power $k$ we may
tensor with auxiliary identities of dimensions $l,m$ along
the vertical edges $03,12$, common to the whole expansion
but chosen anew for each $k$, and use exact expansions
\begin{equation}\label{exactexp}
     T^{\otimes k}\otimes I_l\otimes I_m
               =\sum_{\nu} t^{a_\nu} V_\nu U_\nu .
\end{equation}
The cost is the infimum of $x\in\R$ such that for all
$\delta>0$ and all sufficiently large $k$ there are at most
$e^{\delta k}$ summands and each satisfies
\begin{equation}\label{chargeexp}
 \lambda\log\frac{p_\nu q_\nu}{lm}
       +r\log s_\nu+r'\log s_\nu'-a_\nu\le k(x+\delta).
\end{equation}
The auxiliary identities have no size restriction. The zero
matrix has cost $-\infty$; a nonzero matrix has finite cost.
Upper bound: factor each coefficient of the power through
the output itself; there are polynomially many exponents,
and the matrix units give at most exponentially many local
summands in the first map. Lower bound: for the smallest
exponent $a$ in $T$, the left side at exponent $ka$ has
rank $lm\,(\operatorname{rank} T_a)^k$, so some $p_\nu q_\nu$
at that exponent is $\ge lm\,(\operatorname{rank} T_a)^k
e^{-\delta k}$, and the cost is
$\ge\lambda\log\operatorname{rank} T_a-a$.

Equivalently, for any fixed finite cost, one may use
$e^{o(k)}$ terms and an $o(k)$ additive error: use
tolerance $1/j$ between successive increasing thresholds.
Finitely many families of witnesses can be combined at
common multiples of their auxiliary dimensions, tensoring
each witness with the additional identities; this
multiplies $pq$ and $lm$ by the same factor and preserves
the charge. By equality of coefficients, summands at
exponents absent on the left of \eqref{exactexp} may be
discarded.

\begin{lemma}\label{exactcalculus}
For fixed prices let $P=P_{\lambda,r,r'}$, with the
convention $\log 0=-\infty$. Applying linear maps
separately to the four indices does not increase $P$, and
for compatible sizes
\begin{equation}\label{exactpower}
\begin{aligned}
 P(t^a T)&=P(T)-a,&
 P(T\otimes I_l\otimes I_m)&=P(T)+\lambda\log(lm),\\
 P(T\otimes S)&\le P(T)+P(S),&
 P(T^{\otimes b})&=bP(T)\quad(b\ge1).
\end{aligned}
\end{equation}
For sums and for compositions at equal horizontal prices,
\begin{align}
 P\left(\sum_{i=1}^b T_i\right)
 &\le \lambda\log\left(\sum_{i=1}^b e^{P(T_i)/\lambda}\right)
              +(r+r')\log b ,\label{exactsum}\\
 P_{\lambda_1+\lambda_2,r,r}(TS)
       &\le P_{\lambda_1,r,r}(T)+P_{\lambda_2,r,r}(S)
                   \quad(\lambda_1,\lambda_2>0).\label{exactcompose}
\end{align}
\end{lemma}
\begin{proof}
Local maps are absorbed into the indicated ends; a shift
changes every exponent by $ka$. A vertical identity can be
passed through the middle space or counted among the
auxiliary identities, giving both inequalities in the
second formula. Tensoring expansions multiplies their four
sizes. For the reverse inequality for powers write
$k=bj+i$, $0\le i<b$, expand the $j$th power of
$T^{\otimes b}$ and use a fixed decomposition for each
remainder.

For \eqref{exactsum}, discard zero matrices. Group words
in the power of the sum by their multiplicities $k_i$,
with $G=k!/\prod k_i!$ words of a given type, and expand
the ordered product using \eqref{exactexp} at tensor powers
$k_i$ (zeroth power $=1$). The accumulated errors are $o(k)$
uniformly in the type: for each fixed tolerance use the
asymptotic estimate above its threshold and a common
bounded error below. The sum over permutations of each
factorization is a single factorization with sizes
\[
                     Gp,\quad q,\quad Gs,\quad Gs'.
\]
(Use $G$ copies of the first intermediate space, map into
the copy for each permuted input and add the permuted
outputs, sharing the second intermediate space; each local
expansion is repeated $\le G$ times; the auxiliary factors
are untouched.) The added charge is $(\lambda+r+r')\log G$.
Now $G\prod_i e^{k_iP(T_i)/\lambda}\le
(\sum_i e^{P(T_i)/\lambda})^k$, $G\le b^k$, and there are
polynomially many types; bringing all auxiliaries to common
multiples proves \eqref{exactsum}.

For \eqref{exactcompose} use common auxiliaries in the two
powers and multiply their terms. Retain the intermediate
space of either term and absorb the two maps of the other
into the adjacent map, so the product of the two new
horizontal counts is at most the product of all four old
counts. With $w_i=\log(p_iq_i/(lm))$, retain the term with
smaller $w_i$ and use
$(\lambda_1+\lambda_2)\min w_i\le\lambda_1w_1+\lambda_2w_2$;
the shifts add.
\end{proof}

\subsection{The strict lower bound for a swap}\label{exactlower}
\sectionopening{In this subsection, we bound the excess price $f(r)$ of a swap above and below in \eqref{euclower}, the lower bound using the exact case of \eqref{twopublic}, and find scales satisfying \eqref{goodscale}.}
Let $S_X$ exchange two copies of a set $X$ by the permutation
matrix $(x,y)\mapsto(y,x)$. For $|X|=2$ put
\[
     f(r)=P_{1,r,r}(S_X)-2\log 2 .
\]
By \eqref{exactpower} the analogous excess for $|X|=2^m$ is
$mf(r)$, and
\begin{equation}\label{euclower}
   2(\sqrt{1+r^2}-1)\log2\ \le\ f(r)\ \le\ 2r\log2
                           \qquad(r>0).
\end{equation}
Upper bound: take the swap as input map, written as the
usual sum of four products of matrix units, and the
identity as output map.

Lower bound: place sites $0,1,2,3$ at
$(0,0),(r,0),(r,1),(0,1)$. The swap consists of the
diagonal equality tensors $02,13$, and the four equality tensors in each summand
are the sides. Fix an admissible price $x$ and $\delta>0$.
For all sufficiently large $k$, the terms of exponent zero
in \eqref{exactexp} give a sum of $1\le N\le e^{\delta k}$
rational restrictions of products of side equality tensors equal to the target
$Y=S_X^{\otimes k}\otimes I_l\otimes I_m$, itself the
product of two diagonal and two vertical equality tensors. In
\eqref{twopublic} take $Z=Y$, $G=L=0$, $b=0$, $q=1$.
Each supply has weight in natural units
\[
  \log(p_\nu q_\nu)+r\log(s_\nu s'_\nu)
                 \le k(x+\delta)+\log(lm).
\]
Thus, multiplying the inequality by $\log 2$,
\[
  2k\sqrt{1+r^2}\log 2+\log(lm)
  \le k(x+\delta)+\log(lm)+(1+r)(\delta k+\log 3).
\]
The auxiliary terms cancel without any bound on their size.
Divide by $k$, let $k\to\infty$, then $\delta\downarrow0$,
and take the infimum over $x$, proving the lower bound of
\eqref{euclower}.

Since $\sqrt{1+r^2}-1=r^2/(1+\sqrt{1+r^2})\ge r^2/3$,
$f(r)\ge(2\log 2/3)r^2$ for $0<r\le1$.

There is a constant $C_0\ge1$ and there are arbitrarily
small $r>0$ such that
\begin{equation}\label{goodscale}
                f(tr)\le C_0t^2 f(r)\qquad(t\ge1).
\end{equation}
Indeed, if $f(t)/t^2$ is bounded use the last lower bound at
$r$. Otherwise, by \eqref{euclower}, $\sup_{[a,\infty)}f(t)/t^2
<\infty$; take a point where the ratio is at least half this
supremum. These points tend to $0$ as $a\downarrow0$, and
$C_0=2$ works there.

\subsection{A row containing every permutation}\label{freecomparison}
\sectionopening{In this subsection, we prove in Lemma~\ref{freemerge} that upper bounds for the prices of the row $M_n$ of all permutations and of the swap give an upper bound for the price of the partial exchanges $B_h$.}
Write $d=|X|\ge2$ in this subsection. For $n\ge1$ let
$M_n$ take input $((\pi,a),b)$, where $a,b\in X^n$ and
$\pi$ permutes $2n$ positions, to the two output words
obtained by applying $\pi$ to the concatenation of $a,b$
(as a linear map on basis vectors). For $0\le h\le n$ let
$B_h$ take $((Z,a),b)$, $Z\subset\{1,\ldots,n\}$, $|Z|=h$,
to the pair obtained by swapping positions in $Z$. In both
cases the selector is part of the input at site $0$. Put
$\Pi=(2n)!$, $J=\binom nh$.

\begin{lemma}\label{freemerge}
Suppose $0<r\le1/2$ and $\delta\ge0$. If
\[
 P_{1,4r,0}(M_n)\le2n\log d+\delta,\qquad
 P_{1,r,r}(S_X)\le2\log d+y ,
\]
then
\begin{equation}\label{partialprice}
 P_{1,r,r}(B_h)\le2n\log d+hy+2\delta+
                         r(2\log\Pi+\log J).
\end{equation}
\end{lemma}
\begin{proof}
We first construct an additive price $w\le P=P_{1,r,r}$ on
the nonzero four-index rational tensors with
$w(B_h)=P(B_h)$. Identify tensors up to independent changes
of basis; tensor product followed by grouping at each site
makes this a countable commutative monoid. On it $P$ is
nonnegative on nonzero constant tensors by the ordinary
rank bound, subadditive and integer homogeneous by
\eqref{exactpower}, and nondecreasing under adding a factor,
since a nonzero tensor contracts to a nonzero scalar by four
linear forms. Apply the successive translations of
Lemma~\ref{addrank}, with tensor product as addition. They
preserve monotonicity under local maps and
\[
               w(T)\le\max_{j\le N}w(T_j)+(1+2r)\log N
\]
whenever $T$ is a nonzero sum of local images of $T_j$.
Indeed the corresponding inequality for $P$ follows from
\eqref{exactsum}, holds after tensoring throughout by any
common nonzero tensor $Z$, and persists under each
translation: replace $Z$ by $Z\otimes V^{\otimes k}$ and
subtract $k$ times the current value of $V$ on each side;
the finite maximum commutes with the limit in $k$ and with
the final pointwise limit.

Write $d_{ij}$ for $w$ of the equality tensor of dimension $2$ on $ij$ divided
by $\log2$. Comparing $b^k$ with the two surrounding powers
of two, an equality tensor of dimension $b$ has price $d_{ij}\log b$.
By the exact auxiliary identity rule, preserved under every
translation, $d_{03}=d_{12}=1$; by the
factorizations with a single equality tensor $d_{01},d_{32}\le r$. The $d_{ij}$ satisfy
the triangle inequality, since contracting two incident
equality tensors by equality at the common site gives an equality tensor joining
the other ends.

Let $M^{(o)}$ be $M_n$ with both outputs at $o=2$ or $3$,
and a one-dimensional factor at the remaining site. Set
$A=d_{0o}$, $B=d_{1o}$, $a=\min(A,B)$. One of $A,B$ is $1$
and $|A-B|\le r$, so $1/2\le a\le1$. We claim
\begin{equation}\label{mergedprice}
    w(M^{(o)})\le (A+B)n\log d+\delta+r\log\Pi .
\end{equation}
Use the expansions of $M_n$ at the asymmetric price
$P_{1,4r,0}$, and group the two outputs only after the
expansion. For each term we may assume
\[
           p\le\Pi^k d^{nk}l s,\qquad q\le d^{nk}m s,
\]
by restricting each intermediate factor to the span of the
images of its $s$ local input maps, and the output map
accordingly, and omitting zero terms. The auxiliary equality tensors
cost $A\log l+B\log m$ and the output horizontal equality tensor is
local, so each term, minus the auxiliary prices, costs at most
\begin{align*}
 A\log(p/l)+B\log(q/m)+d_{01}\log s
 &\le a\log(pq/(lm))+(|A-B|+d_{01})\log s\\
 &\quad +(A+B-2a)nk\log d+(A-a)k\log\Pi\\
 &\le (A+B)nk\log d+k\delta+rk\log\Pi+o(k),
\end{align*}
using $|A-B|+d_{01}\le2r\le4ra$. The sum costs an extra
$o(k)$ under $w$; dividing by $k$ gives \eqref{mergedprice}.

It remains to give the local maps using the two grouped
tensors. Supply a common selector $Z$ to sites $0,1$ by an
equality tensor of dimension $J$, and independent words $u_0,u_1$ of
length $h$ and $v_0,v_1$ of length $n-h$. For the selected
$Z$ split the input
words into their subwords on $Z,\bar Z$, in increasing
order. The two grouped tensors receive and produce:
\[
\begin{array}{c|c|c|c}
 o&\text{word from }0&\text{word from }1&\text{output at }o\\ \hline
 3&(u_0,a_{\bar Z})&(b_Z,v_1)&(x,u_0,v_1)\\
 2&(a_Z,v_0)&(u_1,b_{\bar Z})&(y,u_1,v_0)
\end{array}
\]
Here $x_Z=b_Z,\ x_{\bar Z}=a_{\bar Z},\
y_Z=a_Z,\ y_{\bar Z}=b_{\bar Z}$. Each output is a
permutation of the indicated input letters determined by
$Z$, hence selected at site $0$: the map at $0$ keeps $Z$,
checks the two permutation labels against $Z$, and
assembles $a,u_0,v_0$ from its two words; the map at $1$
uses its selector to assemble $b,u_1,v_1$, forgetting its
copy of the selector; the maps at $3,2$ split the words as
displayed. Every valid output determines the input labels,
so the restriction is exactly $B_h$ times equality tensors of
dimensions $d^h$ on $03,12$ and $d^{n-h}$ on $02,13$.

Put $z=d_{02}+d_{13}$. By additivity and \eqref{mergedprice},
\[
 w(B_h)+(2h+z(n-h))\log d
        \le (2+z)n\log d+2\delta+r(2\log\Pi+\log J).
\]
The swap is the pair of crossed equality tensors, so
$z\log d=w(S_X)\le2\log d+y$; with $w(B_h)=P(B_h)$ this
gives \eqref{partialprice}.
\end{proof}

\subsection{Recovering a swap by three shears}\label{shears}
\sectionopening{In this subsection, we prove in Lemma~\ref{triple}, by composing three shears, that bounds on the prices of the $B_h$ give the upper bound \eqref{swapreturn} for the excess of a swap.}
Again $|X|=d$. Write $I$ for the identity on the pair,
$\sigma=S_X$, $L_0=2\log d$. An external column index is
adjoined to the input at site $0$ and an external row index
to the output at site $3$. The excess at vertical price
$\lambda$ is the cost minus $\lambda L_0$.

\begin{lemma}\label{triple}
Suppose $n\ge1$, $r>0$, $\mu\ge0$ and for each $0\le h\le n$
\[
        P_{1,9r,9r}(B_h)\le n L_0+9h\mu+1 .
\]
Then
\begin{equation}\label{swapreturn}
 P_{1,r,r}(\sigma)-L_0
  \le \frac{27}4\mu^2+
       \frac{1/3+(1/3+6r)\log(n+1)}n .
\end{equation}
\end{lemma}
\begin{proof}
Set $\lambda=1/9$, $u=t^\mu$ and $R=[I,u\sigma]$.
At prices $(\lambda,r,r)$ its excess is at most
\[
             \eta=\frac{\lambda+(\lambda+2r)\log(n+1)}n .
\]
Indeed, in $R^{\otimes n}$ the columns with $h$ swaps are
$u^h B_h$, inserted by the external selector and zero
elsewhere. By \eqref{chargeexp} with exponent zero,
dividing all three prices by nine divides the cost of a
constant tensor by nine, so the term $9h\mu$ cancels. Use
\eqref{exactsum} for the $n+1$ insertions, then
\eqref{exactpower}.

The matrix
\[
       L=\begin{pmatrix}0&I\\ I&u\sigma\end{pmatrix}
\]
has excess $\le\lambda\log2+\eta$: use two copies of $R$
on the diagonal (an extra vertical identity of dimension
two) and apply $(x,y)\mapsto((y,0),(x,y))$ at the first
input site. A diagonal matrix with entries $I$ and
$\pm t^b I$, in either order, has excess
$\le\lambda\log(1+e^{-b/\lambda})$: in its $k$th power
group the diagonal blocks by the number $j$ of occurrences
of $t^b$, at exponent $jb$; the middle dimension product
is $d^{2k}\binom kj$, both horizontal counts are $1$ since
the diagonal selector is local to the first factor, and
the binomial theorem gives the bound.

Multiply $L$ on the left by $\operatorname{diag}(1,cu^{-1})$
and on the right by $\operatorname{diag}(c'u,1)$, tensored
with $I$, for signs $c,c'$; this gives the bottom row
$[cc'I,c\sigma]$ without changing the top row. Choosing the signs
and permuting external rows and columns gives the factors of
\[
 \begin{pmatrix}0&I\\-I&\sigma\end{pmatrix}
 \begin{pmatrix}I&0\\\sigma&I\end{pmatrix}
 \begin{pmatrix}I&-\sigma\\0&I\end{pmatrix}
       =\begin{pmatrix}\sigma&0\\0&\sigma\end{pmatrix},
\]
where $\sigma^2=I$. Compose the nine matrices (three copies
of $L$, six diagonals with the indicated permutations) by
\eqref{exactcompose}; the vertical prices sum to $1$, and
the constants $9\lambda\log2$ cancel the extra vertical
identity on the right. The excess for $\sigma$ is at most
\[
        3\eta+6\lambda\log\cosh(\mu/(2\lambda))
             \le 3\eta+\tfrac{27}4\mu^2 ,
\]
using $\log\cosh x\le x^2/2$, as $(\log\cosh)''\le1$. This
proves \eqref{swapreturn}.
\end{proof}

\subsection{Choosing the sizes}\label{choosewidth}
\sectionopening{In this subsection, we choose the sizes $m_i$ and prices $R_i$ so that \eqref{sizeupper} holds, and use Lemmas~\ref{freemerge} and~\ref{triple} to show that the row $M_n$ has excess greater than $1/4$, as in \eqref{sizelower}.}
Let $C_0$ be as in \eqref{goodscale}. Take
\[
    u=2^{-20}C_0^{-2},\qquad \mu=18C_0u .
\]
For every $i\ge1$ choose $r_i$ satisfying \eqref{goodscale}
so small that $0<4^i f(r_i)<u$ and $r_i<4^{-i}$.
Write
\[
   q_i=\left\lceil\frac{u}{4^if(r_i)}\right\rceil,\qquad
   m_i=4^i q_i,\qquad R_i=36r_i .
\]
Then $u\le m_i f(r_i)\le2u$, $R_i\to0$ and
\begin{equation}\label{sizeupper}
 m_i f(tR_i)\le 2u C_0\,36^2 t^2\le t^2
                            \qquad(t\ge1).
\end{equation}
These choices force an excess bounded away from zero for
the row of all permutations at the asymmetric prices: fix
$n$ with $(1+\log(n+1))/n<u/4$; then for $|X|=2^{m_i}$
\begin{equation}\label{sizelower}
        P_{1,R_i,0}(M_n)>2n\log |X|+1/4
                            \qquad(i\text{ sufficiently large}).
\end{equation}
Otherwise apply Lemma~\ref{freemerge} with $r=9r_i$,
$\delta=1/4$: the swap excess is
$\le m_i f(9r_i)\le162 C_0u=9\mu$, and since $n$ is fixed
the two combinatorial terms in \eqref{partialprice}, times
$9r_i$, cost $\le1/2$ in all for large $i$. So
Lemma~\ref{triple} applies eventually at $r_i\le1/9$, with
upper bound $\le27\mu^2/4+u/4<u$ since
$27\mu^2/(4u)=2187/2^{20}$, contradicting $m_i f(r_i)\ge u$.
This fixes the row size and the positive excess before
any limit of the matrix costs.

\subsection{The limiting matrix costs}\label{priceslimit}
\sectionopening{In this subsection, we define the costs $p_{I,j}$ as upper limits of the normalized prices $P_{1,R_i,0}$, verify the three numbered conditions of Section~\ref{costinput} in Proposition~\ref{priceaxioms}, and prove \eqref{samecost}, \eqref{lowercost} and \eqref{uppercost}, completing the proof of Theorem~\ref{exacttheorem}.}
For a set $I$ of binary coordinates and scale $j$, let $i\ge\max(1,j)$ and put
$b_i=m_i4^{-j}$. Let each $g\in\Gamma_I$ act simultaneously
on $b_i$ copies of the pair of binary vectors; grouping first
and second binary vectors separately gives two tensor factors of
dimension $d_i=2^{b_i|I|}$; put $D_i=d_i^2$. Linear
extension, retaining formal shifts, represents the matrix
entries. For a matrix $A$ of such entries let
$\widetilde A_i$ include its external row and column
indices as in Section~\ref{shears}, so matrix
multiplication is composition. Define
\[
 c_i(A)=P_{1,R_i,0}(\widetilde A_i)-\log D_i,\qquad
              p_{I,j}(A)=\limsup_{i\to\infty} e^{c_i(A)},
\]
with $e^{-\infty}=0$. For fixed $A$ these are bounded above: for
$l>0$ columns and exponents $\ge a$, each coefficient of
the power factors through the input with first map the
identity, so $c_i(A)\le\log l-a$, the output count being
free. Empty matrices have exponentiated cost $0$.

\begin{proposition}\label{priceaxioms}
The functions just defined satisfy the three numbered
conditions of Section~\ref{costinput}.
\end{proposition}
\begin{proof}
By \eqref{exactpower} $c_i(1)=0$; the shift formula is
immediate. For left multiplication by a matrix over $O$,
expand its $k$th tensor power into its polynomially many
coefficients, all at nonnegative shifts; since $r'=0$, each
composes with the output map in \eqref{exactexp} at no cost.
For right multiplication over $O'$, the multiplier is a sum
of $B$ shifted local maps, $B$ independent of $i$, since
each element of $\Gamma_I^0$ is a separate permutation on the two tensor factors
and each external matrix unit acts on the first only. Each
coefficient of its power is a sum of $\le B^k$ local maps,
so composing at the input costs $\le R_i\log B\to0$ per
copy. Zero and rectangular multipliers are handled likewise.

For a block sum, insert the two terms separately using
linear maps of the external indices. By \eqref{exactsum},
\[
      e^{c_i(A\oplus B)}
         \le 2^{R_i}\bigl(e^{c_i(A)}+e^{c_i(B)}\bigr).
\]
For a block upper triangular matrix project its $k$th
power, on input and output, to words with exactly $h$
occurrences of the second block. A nonzero entry can only
decrease this number, with equality only for diagonal blocks
at every position, so the sum over $0\le h\le k$ of the
projected matrices is the power of the block diagonal. The
projections are local on the external indices, and the
factor $k+1$ in the number of summands costs nothing as
$k\to\infty$. This proves both block inequalities.

For the copy identity write
$T=A\oplus Z$ and $T'=(t^{\log m}A)^{\oplus m}\oplus Z$.
In the power of $T$ retain only words with $h$ occurrences
of $A$. Labeling the copies in order of occurrence (a
relabeling of external indices only), the corresponding
part of the power of $T'$ has an extra vertical identity of
dimension $m^h$ and a shift $h\log m$. Adding the identity
raises the charge by $h\log m$, cancelled by the shift;
conversely absorb the identity into the auxiliary dimension
and remove the shift. Giving the polynomially many parts
common auxiliary dimensions proves equality even before
the limit in $i$.

It remains to check the lower bound for $1\oplus B$.
Fix $k\ge1$, $0\le h\le k$, and retain the $G=\binom kh$
words with $h$ occurrences of $B$. Reordering the tensor factors of
each word so that the $B$ positions come first yields $G$
identical copies of the ordered tensor product. Reordering the
second input by a permutation determined by the first
decomposes into $\le G$ local maps, one per word; the
output is reordered freely. This input composition costs
$\le R_i\log G$, using $\le G^l$ maps at the $l$th power.
The $G$ copies give a vertical identity, as do the $k-h$
plain pairs of tensor factors. By \eqref{exactpower},
\[
 k c_i(1\oplus B)\ge h c_i(B)+(1-R_i)\log G
\]
for nonzero represented $B$; the case $h=0$ always holds.
Exponentiating and taking upper limits for fixed $h,k$
gives $p(1\oplus B)^k\ge\binom kh p(B)^h$, also when the
right side vanishes. Summing over $h$,
$(k+1)p(1\oplus B)^k\ge(1+p(B))^k$; take $k$th roots and
let $k\to\infty$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{exacttheorem}]
For each exchange, permuting positions within the two
tensor factors puts the active binary coordinates first; by \eqref{exactpower}
the vertical identities from inactive positions cancel in
the normalization. For a block sum of rows $R_Z(a_i)$ this
leaves the same external labels and an active pair of
$m_i4^{-j}|Z|$ binary coordinates per tensor factor, proving \eqref{samecost},
empty exchanges included. At scale zero, with $|I|=n$, all
coordinate permutations of the $2n$ binary coordinates lie in
$\Gamma_I$, since transpositions within each block and
between corresponding positions generate all
transpositions; the row of these permutations represents
$M_n$ on letters of $m_i$ binary coordinates. Thus \eqref{sizelower}
proves \eqref{lowercost}.

Finally put $\tau=2^{-j}$ and $b=\tau a$, $a\ge0$.
For the singleton row, after cancelling passive identities,
take $|X|=2^{m_i4^{-j}}$, $\sigma=S_X$, $D=|X|^2$. By
\eqref{sizeupper},
\[
        P_{1,R_i/\tau,R_i/\tau}(\sigma)\le\log D+1 .
\]
Expand $[I,t^b\sigma]^{\otimes k}$ by the number $h$ of swaps.
For the ordered product with $h$ swaps and $k-h$ identities,
each term of a witness before the shift has
\[
   w+(R_i/\tau)v\le W+h+o(k),\qquad
   w=\log(pq),\quad v=\log(ss'),\quad W=k\log D+\log(lm)
\]
with auxiliary dimensions $l,m$, the error uniform in
$0\le h\le k$ for fixed $i$ by the threshold argument of
Lemma~\ref{exactcalculus}. For the $G=\binom kh$ placements
use the external column selectors and the construction of
\eqref{exactsum}; then the log of the middle dimension
product is $w+\log G$ and the sum of the two horizontal
logarithms is $\le v+2\log G$.

At prices $(1,R_i,0)$ we may instead take the whole
resulting map as input factor and the identity as output
factor; multiplying the two local expansions, its number of
input summands is at most the product of the preceding
horizontal counts, and its middle dimension product is
$e^W$. Taking the better choice and subtracting the shift
$hb$ gives, before subtracting $\log(lm)$,
\begin{align*}
 &\min(w+\log G,W)+R_i(v+2\log G)-hb\\
 &\hspace{18mm}\le W+\tau h(1-a)+(\tau+2R_i)\log G+o(k)\\
 &\hspace{18mm}\le W+k\tau\log(1+e^{1-a})+2kR_i\log2+o(k).
\end{align*}
The first inequality bounds the minimum by the convex
combination with weights $\tau,1-\tau$, the second uses the
binomial theorem. The $k+1$ choices of $h$ can be added
even if $b=0$, the number of summands staying
subexponential. Letting $k\to\infty$ at fixed $i$, then
$i\to\infty$,
\[
 p_{I,j}(R_{\{x\}}(\tau a))\le
            (1+e^{1-a})^\tau\le1+e\tau e^{-a}
\]
by concavity, which is \eqref{uppercost}.
\end{proof}

\proofstep{What this construction supplies}
The rank and its separated configurations use only the
exact case of the rational comparison \eqref{twopublic},
where auxiliary dimensions are unrestricted. For an
expansion tested only by integral linear forms with bounded
coefficients one must also control the sizes of the
factorizations and the two errors; this enters in
Section~\ref{robustprice}.

\section{Independence for the rank}\label{rankind}
\sectionopening{In this section, we prove Theorem~\ref{indthm}: the corner assumptions of Section~\ref{cornerflags} imply the rank and permutation laws of Section~\ref{charges}, including the product rule for disjoint supports.}
We pass to a system with independence on disjoint supports
by an extremal argument following \emph{constantterm} \cite{CT}, with
only the ranks of countably many expressions as variables.
No probability law for arbitrary configurations of
subspaces is assumed.

\begin{theorem}\label{indthm}
The corner assumptions of Section~\ref{cornerflags} for
arbitrarily many binary coordinates with fixed $C,D>0$ imply the rank
and permutation laws of Section~\ref{charges}, including
the product rule for disjoint supports. The lattices for
all finite index sets can be taken inside one complete
rank lattice on countably many coordinates. In particular
the conclusion holds under the hypothesis of
Theorem~\ref{exacttheorem}. The construction can change
the marginal law of a single coordinate.
\end{theorem}

\subsection{Compatible cuts}
\sectionopening{In this subsection, we show that each pure cut and its complement split every other pure cut as in \eqref{splitcut}, so that finitely many pairs of cuts generate a Boolean algebra with a simultaneous law satisfying \eqref{purelinear}.}
For a flag let $q_u(t+)$ be its right limit, which exists
by completeness. Work first in a finite cube, using
Lemma~\ref{cornerextend}. Call $A=q_u(t)$ a cut and
$B=q_{-u}((-t)+)$ its complementary cut; by opposition and
the joint tail formula $A\cap B=0$, $A\vee B=\top$. For
$V=q_v(s)$,
\begin{equation}\label{splitcut}
          V=(V\cap A)\vee(V\cap B).
\end{equation}
Indeed the defect $rV-r(V\cap A)-r(V\cap B)\ge0$ is left
continuous in $t$, since $B$ uses an open cut with the sign
reversed, and by the clipped layer formula and
\eqref{stepsign} its integral over $t\in[-b,b]$ tends to
$-q_u[V]-q_{-u}[V]=0$; so it vanishes identically. By right
limits, complementary cuts $V$ satisfy the same formula.

For complementary $A,B$, the elements split as in
\eqref{splitcut} form a sublattice isomorphic to
$[0,A]\times[0,B]$. Indeed, for $X\le A$, $Y\le B$,
$r(X\vee Y)=rX+rY$, and $(X\vee Y)\cap A=X$ by inclusion
and the volume identity using $(X\vee Y)\vee A=A\vee Y$;
similarly for $B$. Joins of split elements are
componentwise; their meets contain the componentwise meets
and, by subtraction, have exactly their ranks.

By successive splittings, any finite collection of pairs of
complementary cuts generates a Boolean algebra: after
splitting by one pair, all other pairs split into their two
components and are complementary within each, and their
splitting relations hold componentwise since intersections
and joins are componentwise; induct. The ranks of the atoms
are probability masses, so the cuts for any finite set of
directions have a simultaneous law: first take all rational
levels by recursively subdividing a unit interval according
to the finite atom masses; the countably many events give
real weights as the supremum of levels reached, a.s.\ finite
by the tail limits, and left continuity recovers every
closed cut. In this law
\begin{equation}\label{purelinear}
                     X_u=\sum_i u_i X_{e_i}
                        \quad\text{almost surely},
\end{equation}
since by the exact pairings the difference has second
moment zero. In particular every positive finite pattern of
cuts and complementary cuts is realized by a real vector
satisfying the indicated weak and strict linear inequalities.

\subsection{Restriction to an interval and passage to a quotient}
\sectionopening{In this subsection, we condition on an expression $U$ on discarded coordinates by passing to the intervals $[0,U]$ and $[U,\top]$, and check that splitting, equivariance and realizability persist.}
Use labels $E(u,t)$ and $E(u,t)^c$ for rational vectors and
rational thresholds, initially the indicated cuts and their
complementary cuts, together with all their images under
permutations of the binary vectors; a permutation has support
$J$ if it acts only on the binary coordinates in $J$. Form finite
expressions from these generators, zero and top by joins
and meets. A support of an expression contains all
coordinates of its coefficients and all supports of its
permutations (supports may be enlarged). Permutations act
by composition at the generators, transport expressions by
the lattice operations and preserve ranks. A permutation on
disjoint binary coordinates fixes the expression, since it commutes with
its permutations and fixes every underlying cut. A
relabeling of coordinates acts by conjugating each
permutation and relabeling each underlying cut, so it
carries supports to the relabeled supports.

Take an expression $U$ on a set of coordinates to be
discarded, with $0<a=rU<1$. On the remaining sites form two
new systems: for a generator $A$ use $A\cap U$ in $[0,U]$
and $A\vee U$ in $[U,\top]$, with ranks
\[
             r_-(X)=rX/a,\qquad r_+(X)=(rX-a)/(1-a).
\]
The bottom and top of each interval are its constants;
expressions are evaluated afresh from the new generators.

The remaining permutations fix $U$ and so act on both
intervals. Moreover $U$ splits under every remaining pure
cut (a cut before any permutation is applied): this holds
for the discarded pure cuts by \eqref{splitcut}, for their
images since the discarded permutations fix the remaining
cuts and their complements, and for expressions by the
sublattice property. By the same componentwise induction,
any finite Boolean partition by remaining pure cuts splits
$U$ along its atoms; each atom is either contained in or
disjoint from a given Boolean event. Intersecting that
event with $U$ selects its components of $U$, and joining
it with $U$ replaces them by the entire atoms. Hence both
maps preserve the Boolean operations in their intervals,
formerly empty atoms stay empty, and every positive pattern
is still realizable by a real vector. Equivariance and the
invariance on constant coefficient sets persist, also for
complementary cuts, so the procedure can be repeated. This
says nothing yet about joins and meets of arbitrary
expressions under the two maps.

\subsection{Choosing a rank table}
\sectionopening{In this subsection, we choose, in a compact space of limiting rank tables, a table that minimizes \eqref{rankfine}, which prevents degeneration to a single common coordinate, and is then extremal in the remaining coordinates.}
Number the sites by $\Z_{>0}$. The expressions on finitely
many sites form a countable list; record the rank of each.
Consider all limits of such tables from the initial systems
and their successive conditionings, with the number of
remaining sites tending to infinity, relabeling the
remaining sites consecutively and temporarily assigning $0$
to expressions on unavailable sites. The space of limiting
tables is compact and nonempty: take subsequences
successively in each coordinate in $[0,1]$ and then the
diagonal; a limit of limiting tables is again one, by
approximating the first $j$ entries to $1/j$ on at least
$j$ sites. Identifying expressions at distance zero as in
Section~\ref{firstvariation}, the lattice identities,
modular rank and invariances survive in a table, including
invariance under finite coordinate relabelings. Both
conditionings on one expression of intermediate rank,
followed by numbering the remaining sites increasingly,
stay in the compact space: substituting the two interval
constructions recursively and normalizing by the rank of
the chosen interval, each new entry depends continuously on
finitely many old ones.

To prevent degeneration to a single common random
coordinate, first minimize
\begin{equation}\label{rankfine}
 1-rE(e_1-e_2,1)+\gamma
  \sum_{j\ge1}j^3\{rE(e_1,j)+rE(-e_1,j)\}
\end{equation}
for a small fixed $\gamma>0$. The minimum is attained,
the terms being nonnegative with continuous finite partial
sums, and is $<1$ for suitable $\gamma$. Indeed, in the
original cubes, with $K$ of Lemma~\ref{balanced}, the sum is
$\le K$ since $\sum_{1\le j\le x}j^3\le x^4$ ($x\ge0$), and
$Z=X_{e_1}-X_{e_2}$ has $\mathbb E Z^2=2$ and
$\mathbb E Z^4\le16K$. Therefore
\[
    1\le \mathbb E(Z^2\one_{|Z|\ge1})
      \le 4\sqrt{K\Pr(|Z|\ge1)},\qquad
             \Pr(Z\ge1)\ge 1/(32K),
\]
using \eqref{pairpm}. Take $\gamma=1/(64K^2)$; by lower
semicontinuity the bound $1-1/(64K)$ for the minimum passes
to a limiting table.

On the compact set of minimizers optimize the remaining
coordinates one at a time, in an order where every proper
subexpression comes first (insert missing subexpressions
before each item of any enumeration): maximize the ranks of
generators, constants and meets, and minimize those of
joins. The successive compact sets are nested, with a
common member by the same diagonal argument. Fix such a
table.

\subsection{Why the selected ranks factor}
\sectionopening{In this subsection, we show that both conditionings of the selected table are again selected tables, and deduce the product rule $r(T\cap U)=rT\,rU$ for expressions on disjoint sets.}
Fix an expression $U$ on a finite discarded set, with
$a=rU\in(0,1)$. Reindex the remaining sites in both
conditionings by the same bijection from $\Z_{>0}$; by a
finite relabeling each unconditioned rank on the reindexed
sites equals the original one. For a generator $A$ on the
remaining sites,
\[
        a r_-(A\cap U)+(1-a)r_+(A\vee U)=rA.
\]
Adding nonnegative terms, the weighted average of
\eqref{rankfine} on the two conditioned systems equals its
original value, so both systems are minimizers.

We show successively that the two systems attain all the
selected extrema and evaluate each expression $T$ as exactly
$T\cap U,T\vee U$ in the respective intervals. For
generators and constants this follows from the displayed
averaging and maximality. If $T=A\cap B$ and the assertion
holds for preceding expressions, the lower evaluation is
$T\cap U$ and the upper is
\[
               (A\vee U)\cap(B\vee U)\ \ge\ T\vee U,
\]
so the weighted average of the two ranks is $\ge rT$, while
both are $\le rT$ by the maximization at this stage. Hence
equality, and equality of the upper evaluation by strict
rank after the metric quotient. For $T=A\vee B$ the upper
evaluation is exact and the lower is contained in
$T\cap U$; the average inequality reverses and minimization
concludes. These comparisons are made in the intervals of
the original table, where by substitution the normalized
ranks are those of the conditioned tables.

In particular $r(T\cap U)=rT\,rU$ for expressions on
disjoint sets; ranks $0$ or $1$ are immediate. Complete the
selected lattice in rank distance; an object has support
$J$ if it lies in the closure of the expressions on $J$. By
contraction of intersection the product rule persists, and
by continuity the action on the completion has the support
property.

\subsection{Restoring real weights at atoms}
\sectionopening{In this subsection, we complete the proof of Theorem~\ref{indthm} by recovering closed cuts from the rational cuts using independent, identically distributed real random variables $Y_i$ with finite fourth moments.}
\begin{proof}[Completion of the proof of Theorem~\ref{indthm}]
The table contains only rational cuts, whose limiting ranks
need not be left continuous. Realize the countable Boolean
family of pure cuts as events by the nested subdivisions of
a unit interval used above. In the Boolean family rank distance is the
probability of symmetric difference, so limits in this
distance are represented by the same events modulo null
sets. Define
\[
            Y_i=\sup\{t\in\Q:E(e_i,t)\text{ occurs}\},
            \qquad \sup\varnothing=-\infty .
\]
Almost surely every finite initial pattern in the list of
cuts has positive probability, hence is realizable by a
real vector as shown above; this persists in limiting
tables, since positive rank of a fixed finite pattern
requires positive ranks at all sufficiently late stages.
In particular the rational cuts are nested. Large positive
and negative values are controlled by the two terms of the
series in \eqref{rankfine}:
\[
 \{Y_i>j\}\subset E(e_i,j),\qquad
 \{Y_i<-j\}\subset E(-e_i,j)
\]
a.s., since by realizability failure of $E(e_i,-j)$
requires the latter event. Summing
$((j+1)^4-j^4)\Pr(|Y_i|>j)$, $Y_i$ is a.s.\ finite with
finite fourth moment.

Take witnesses to the successive finite initial patterns,
extended by zeros on unused sites; by rational bracketing
their $i$th coordinates converge to $Y_i$. Hence for every
rational direction of finite support,
\[
       \{u\cdot Y>t\}\subset E(u,t)\subset\{u\cdot Y\ge t\}
                         \quad(t\in\Q)
\]
modulo null sets. Intersecting over rational levels $<t$
gives exactly $\{u\cdot Y\ge t\}$ for real $t$; this
decreasing limit exists in rank distance, restores the
required closed cuts, and retains every permutation
invariance of the original cuts. The $Y_i$ are identically
distributed by coordinate equivariance and independent by
the rank product rule, applied successively to
intersections of one-coordinate events on distinct
coordinates and extended to their distribution functions.
By \eqref{rankfine}, $\Pr(Y_1-Y_2\ge1)\ge1/(64K)$, so by
symmetry and independence the variance satisfies
$s^2\ge1/(64K)$. The series in \eqref{rankfine} is
$\le64K^2$ before multiplication by $\gamma$; since
$(j+1)^4-j^4\le15j^3$ for $j\ge1$, $\mathbb E Y_i^4\le1+960K^2$.
By convexity the fourth moment after centering and dividing
by $s$ is $\le16(1+960K^2)(64K)^2$.

Let $m=\mathbb E Y_i$ and use the flags of
\[
                   \sum_i u_i (Y_i-m)/s .
\]
For real $u$ of finite support, approximate by rational
vectors preserving its zero coordinates and equality
classes. At continuity levels convergence of events in
probability gives convergence in rank distance; left limits
give every level and preserve support and the required
permutation invariance. Centering translates the thresholds
by a scalar depending on $\sum_iu_i$, which coordinate
relabeling preserves. By independence the Boolean law gives
the required pairings. With $M_4=\mathbb E((Y_1-m)/s)^4$ the
fourth moment equals
\[
       M_4\sum_i u_i^4+6\sum_{i<j}u_i^2u_j^2
                       \le\max(M_4,3)|u|^4 .
\]
Restricting to the closed lattice of any finite set of
sites gives precisely the laws in Section~\ref{charges}.
\end{proof}

The selection used a table of ranks alone and gave exact
independence even for the finite lattice expressions with
permuted cuts. It does not assign degrees to these
expressions, control a height under passage to the two
intervals, or give a tensor product on arithmetic objects.

\paperpart{Arithmetic costs, volumes and degree}\label{part:costs}
\section{A lower bound with integral tests}\label{robustprice}
\sectionopening{In this section, we derive, assuming the rectangular comparison \eqref{twopublic}, lower bounds for configurations tested by integral linear forms of bounded height, first for a square and then for the swap with auxiliary tensor factors.}

We return to the arithmetic question. Passing between
absolute values gives information about integral linear forms of
bounded size, and the size bound matters when the number of
indices grows. We give two applications of a finite
estimate for rectangular configurations: (1) the planar
obstruction used in the method of
\emph{constantterm} \cite{CT}, with explicit constants; (2) the swap
inequality directly, including auxiliary tensor factors, used
below.

\subsection{The rectangular comparison over the rationals}
\sectionopening{In this subsection, we state the rectangular comparison \eqref{twopublic} for sums of restrictions of products of equality tensors, in the form assumed in this paper, and indicate its two uses.}
For a finite set $S$ in the Euclidean plane let $\Delta(S)$
be half the perimeter of its convex hull (the length for a
segment, $0$ for a singleton); write $\Delta=\Delta(S)$,
$D=\operatorname{diam}(S)$. A tensor at $S$ has one
finite-dimensional rational vector space with a coordinate
basis at each site. A restriction applies a rational linear
map separately at each site; tensor products group all
factors at the same site; a direct sum uses separate blocks
at \emph{every} site. Write $D_I(d)$ for the tensor
$\sum_{j=1}^d\bigotimes_{x\in I}e_j$ with trivial factors
elsewhere, for $\varnothing\ne I\subset S$. An equality tensor
below is such a tensor with $|I|=2$.

For a product of equality tensors $Y=\bigotimes_\nu D_{\{x_\nu,y_\nu\}}(d_\nu)$
write
\[
 w(Y)=\sum_\nu |x_\nu-y_\nu|\log_2 d_\nu,\qquad
 d_Y=\prod_\nu d_\nu^2,
\]
in coordinate bases, so $d_Y$ counts all entries, zeros
included. Only rectangles with sides $1$ and $r>0$ are
needed, where $\Delta=1+r$, $D=\sqrt{1+r^2}$.
Let $Z$ be a sum of $M\ge1$ rational restrictions of products
of equality tensors on the same four sites, each product of weight at most
$W$. Suppose
\[
 Y=Z+G+L,\quad Z\in2^{-b}\Z^{d_Y},\quad G\in2^q\Z^{d_Y},
 \qquad b\in\Z_{\ge0},\quad q\in\Z_{\ge1}.
\]
For the Euclidean norm of all entries set
\[
 \alpha=\log_2(1+3\|L\|_F/\|Y\|_F),\qquad
 \beta=b/(b+q).
\]
The precise assertion used in this paper, for $\alpha+\beta<1$, is
\begin{equation}\label{twopublic}
 (1-\alpha-\beta)\big(w(Y)-W-\Delta\log_2 M\big)
 \le(\alpha+\beta)D\log_2 d_Y+\Delta\log_2 3 .
\end{equation}
Only the entries of $Z$ have a prescribed denominator, and
no bound on $\|G\|_F$ is assumed. The assertion is finite, so all
data, including the dimensions of the individual equality tensors, may vary
with the application.

\proofstep{Deduction from the public tensor inequality}
There is a direct deduction of \eqref{twopublic} from
\cite[Thm.~1.1, pp.~2--3, (1.1)]{ATG}, independent of the
appendices. Extend the rational maps to $\C$. This preserves
their entries and both error conditions. For every planar
functional $H$ of that theorem, $H(Y)=w(Y)$ and
$\varphi=2^{H/\Delta}$ is additive on direct sums and monotone
under restrictions. Write $Z=\sum_{j=1}^M Z_j$. Apply the local
maps on separate blocks, then add the blocks at each vertex.
This restricts the direct sum to $Z$, so
\[
 2^{H(Z)/\Delta}\le\sum_{j=1}^M 2^{H(Z_j)/\Delta}
                  \le M2^{W/\Delta}.
\]
Here $Z\ne0$, since otherwise at every unit entry of $Y$ the
error $L$ has modulus at least one, contrary to $\alpha<1$.
Consequently the supremum $P$ of those functionals satisfies
$P(Y)=w(Y)$ and $P(Z)\le W+\Delta\log_2 M$. Substitution in
\cite[(1.1)]{ATG} gives \eqref{twopublic} since $1-\alpha-\beta>0$.
The proof of Theorem~\ref{wr:target} below does not use this deduction.

\proofstep{Connection with the finite construction}
Theorem~\ref{wr:target} states \eqref{twopublic} with binary
logarithms. Grouping the coordinates incident at a vertex
permutes the entry set and preserves the Euclidean norm.
Each equality tensor contributes exactly two factors of its dimension
to $d_Y$; in particular auxiliary vertical identities
contribute to this entry count even when their vertical
length cancels against the supply price. The statement for equality tensors
places the denominator condition on the sum of
restrictions; since $Y$ and $2^{-q}G$ are integral, $L$ is
dyadic as well.

For each application the entire finite list of data is
fixed before the proof in Appendix~\ref{wr:transfer}, whose
further tensor powers and auxiliary accuracy parameters are
eliminated in the finite inequality. The estimate has no
threshold depending on a first successful auxiliary
approximation, so it applies anew to every member of a
sequence of changing formats or rational maps. Both uses:
in Section~\ref{exactlower}, $G=L=0$ and unbounded
auxiliary identities are harmless; in
Proposition~\ref{testlower} one first fixes the exponential
growth bound, and only then the precision of the integral
tests. The intervening square example is a consequence and
is unnecessary for either application.

\subsection{A square with changing side dimensions}\label{squareseed}
\sectionopening{In this subsection, we deduce from \eqref{twopublic}, in Proposition~\ref{squarethm}, that $Y$ is not in the rational span of integral vectors within $N^{-1040}$ of the real span of at most $N^\delta$ squares of width $\delta=1/100$.}
Put $N=2^k$ and $Y(a,b,c,d)=\one_{a=c}\one_{b=d}$ for
four indices of size $N$ in cyclic order. A square of width
$\delta$ is a contraction of six equality tensors between the four
vertices, with a $\{0,1\}$-table at each vertex indexed by
the external letter there and the labels of the three
incident equality tensors, such that for some $t\in[0,1]$ (depending on the
tensor) the dimensions are $\le N^{t+\delta}$ on one pair
of opposite sides, $\le N^{1-t+\delta}$ on the other, and
$\le N^\delta$ on each diagonal.

\begin{proposition}\label{squarethm}
Assume \eqref{twopublic}. Let $\delta=1/100$. For all
sufficiently large $k$ and every family $\mathcal F$ of
at most $N^\delta$ such squares,
\[
  Y\notin\operatorname{span}_{\Q}
    \{V\in\Z^{N^4}:
          \operatorname{dist}_\infty(V,\operatorname{span}_\R
                          \mathcal F)\le N^{-1040}\}.
\]
\end{proposition}
\begin{proof}
Suppose otherwise. With $\le N^4$ independent integral
vectors $V_i$ from the indicated set write
$2^{-q}Y=\sum a_i V_i$, $q=1024k$. Write $a_i=n_i+t_i$ with $n_i=\lfloor a_i\rfloor$ and
$0\le t_i<1$. Then
\[
 G=2^q\sum_i n_iV_i\in 2^q\Z^{N^4},\qquad
 Y-G=2^q\sum_i t_iV_i.
\]
Replacing $V_i$ by approximants from the real span costs
$\le N^{1024+4-1040}=N^{-12}$ per entry after
multiplication. Round the coefficients of the original
squares in this combination to multiples of $2^{-8k}$;
counting internal labels, every square has entries
$\le N^{2+6\delta}$, so the new error per entry is
$\le N^{2+7\delta-8}$. Since $d_Y=N^4$ and $\|Y\|_F=N$,
this is a decomposition for \eqref{twopublic} with $b=8k$,
$\beta=1/129$, $\alpha=o(1)$; and $Z\ne0$, since an entry
$1$ of $Y$ would otherwise be within $o(1)$ of a multiple
of $2^q$.

On the unit square $D=\sqrt2$, $\Delta=2$, and the target
has price $2\sqrt2\,k$. Bound the four side weights, the
two diagonal weights and the cost of the sum separately;
absorbing the dyadic coefficient of each summand into one
integral table gives a rational restriction. For the
nonempty family used after rounding, $M\le N^\delta$, and
the largest supply weight plus the selector cost satisfies
\[
       W+\Delta\log_2 M\le(2+4\delta+2\sqrt2\,\delta+2\delta)k.
\]
Then $\liminf_k k^{-1}\cdot(\text{left side of
\eqref{twopublic}})>0.7$, while the right side divided by
$k$ tends to $4\sqrt2/129<0.05$, a contradiction.
\end{proof}

\subsection{Annihilators of bounded height}\label{annihilators}
\sectionopening{In this subsection, we introduce the relation $V\prec_H\mathcal F$ defined by integral annihilators of height at most $H$, and relate it in Lemma~\ref{testspan} to approximation by integral vectors and to tensor products.}
For a finite family $\mathcal F\subset\Z^d$, a vector $V$
over a field $K$ of characteristic zero, and $H\ge1$ write
\[
 V\prec_H\mathcal F
 \quad\Longleftrightarrow\quad
 \left.
 \begin{array}{c}
 \ell\in\Z^d,\quad\|\ell\|_\infty\le H\\
 \ell\cdot f=0\quad(f\in\mathcal F)
 \end{array}\right\}
 \ \Longrightarrow\ \ell\cdot V=0 .
\]
Vectors may be arrays of any fixed shape; tests are always
integral, even if $V$ has entries in $K$. Families can be
substituted at the same height: if $f\prec_H\mathcal G_f$
for all $f\in\mathcal F$, then $\bigcup_f\mathcal G_f$ may
replace $\mathcal F$. Integral linear maps can be applied
provided their transposes take all desired tests into the
original height range.

\begin{lemma}\label{testspan}
Let $m\ge2$ and $d\le m$.
\begin{enumerate}
\item If $x\in\R^d$ satisfies $x\prec_{m^8}\mathcal F$,
then for each real $\lambda$ the vector $\lambda x$ is
within $1/m$ in maximum norm of
$\Z^d+\operatorname{span}_\R\mathcal F$.
\item If $V\prec_{(3m)^8}\mathcal F$, then $V$ is in the
$K$-span of integral vectors within $1/m$ of
$\operatorname{span}_\R\mathcal F$. Conversely if $V$ is
in that span with accuracy $\epsilon$ and $dH\epsilon<1$,
then $V\prec_H\mathcal F$.
\item Let $V,W$ have at most $m$ entries each. Suppose
$\mathcal F,\mathcal G$ each contain at most $m$ arrays
with entries of absolute value at most $m$. If
$V\prec_{m^{80}}\mathcal F$ and $W\prec_{m^{80}}\mathcal G$,
then
\[
        V\otimes W\prec_m
                \{f\otimes g:f\in\mathcal F,g\in\mathcal G\}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Put $n=\lceil m^6\rceil$. Average
\[
        \prod_{j=1}^d\cos^{2n}
         \left(\pi\left(\lambda x_j-
                            \sum_{f\in\mathcal F} u_f f_j\right)\right)
\]
over $u\in[0,1]^{\mathcal F}$. By the binomial formula the
Fourier coefficients of each cosine power are nonnegative,
supported in $[-n,n]$, with constant coefficient
$\ge1/(2n+1)$. Every surviving frequency vector is
orthogonal to $\mathcal F$, hence to $x$ since $n\le m^8$;
so the average is $\ge(2n+1)^{-d}$. If (1) failed, then by
$|\sin\pi t|\ge2\|t\|_{\R/\Z}$ and $1-z\le e^{-z}$ every
product would be $\le\exp(-4n/m^2)$, smaller than this
bound since $\log(2n+1)\le\log(3m^6)<4m^3$ for $m\ge2$.

(2) Take a rational basis of the rational span of the
entries of $V$; each rational coordinate vector inherits
the tests. Clearing denominators gives an integral vector
$x$. Subdivide $[0,x]$ into increments of maximum norm
$\le1/(3m)$, and at each subdivision point apply (1) with
$3m$ in place of $m$, writing the point as an integral
vector plus a vector in the real span plus an error of
size $\le1/(3m)$; use the integral vectors $0$ and $x$ at
the endpoints. The successive integral differences are
within $1/m$ of the real span and sum to $x$. Conversely, a
test on each integral generator gives an integer of
absolute value $\le dH\epsilon<1$.

(3) Since $(3m^8)^8\le m^{80}$, apply (2) with accuracy
$m^{-8}$. Subtracting from each integral generator the
integral combination given by the integer parts of its
coefficients in the real span, we may span using the
original family and integral generators with approximants
of maximum norm $\le m^2$. Products of these generators are
within $2m^2m^{-8}+m^{-16}$ of the real span of the
products, and the converse in (2) applies since
$m^3(2m^{-6}+m^{-16})<1$. This proves (3) for
tensor products, including arbitrary coefficients of $V,W$.
\end{proof}

\subsection{Prices defined by tests}\label{testprices}
\sectionopening{In this subsection, we define the prices $P^*_{\lambda,r,r'}$ by replacing exact expansions with tests of exponential height, and prove in Proposition~\ref{testlower}, assuming \eqref{twopublic}, the lower bound for the binary swap.}
In Section~\ref{exactrates} take the coefficients $T_a$
to be integral, still with real exponents. Replace the
equality \eqref{exactexp} by the tests
\begin{equation}\label{pricewitness}
 [t^a]\big(T^{\otimes k}\otimes I_l\otimes I_m\big)
     \prec_{\exp(Hk)}\{V_\nu U_\nu:a_\nu=a\}
                  \qquad\text{for every }a.
\end{equation}
Here $[t^a]$ extracts a coefficient, the local factors of
the two maps are integral, and we require \eqref{chargeexp},
at most $e^{\delta k}$ members in total, and
$l,m,p,q,s,s'$ and the absolute values of the entries of
all local factors $\le e^{Bk}$, in the quantifier order
\[
    \exists B\ge1\quad\forall H\ge1,\ 0<\delta\le1
        \quad\forall k\text{ sufficiently large}.
\]
Summing the four internal
indices, a factorization has entries $\le e^{8Bk}$. Since
there are polynomially many exponents and unused families
can be discarded, reducing $\delta$ by a fixed factor
allows the count bound separately at each exponent. Call
$x$ admissible under these requirements and let
$P^*_{\lambda,r,r'}(T)$ be the infimum of such $x$; $B$ may depend on the admissible price.

\begin{proposition}\label{testlower}
Assume \eqref{twopublic}. For $r>0$ and the binary swap $S$,
\[
        P^*_{1,r,r}(S)\ge 2\sqrt{1+r^2}\log 2,\qquad
        P^*_{1,r,r}(1)=0 .
\]
\end{proposition}
\begin{proof}
Place the four sites on the rectangle of
Section~\ref{exactlower}. For an admissible $x$, put
$Y=S^{\otimes k}\otimes I_l\otimes I_m$ and let $\mathcal F$
be the family at exponent zero. By the size requirement,
$A=\lceil4+8B/\log 2\rceil$, independent of $H,\delta$,
bounds by $2^{Ak}$ the number of entries of $Y$, the size
of $\mathcal F$ and all absolute values of its entries:
$Y$ has $2^{4k}(lm)^2$ entries, each factorization has
absolute entries $\le e^{8Bk}$, and there are $\le e^k$
members. For arbitrary $Q\in\Z_{>0}$ put $q=Qk$,
$b=(4A+6)k$, $U=2^{q+(A+2)k}$, and use \eqref{pricewitness}
with $H\ge 8(Q+A+2)\log 2$. By Lemma~\ref{testspan}(1),
$2^{-q}Y$ differs from an integral vector plus a real
combination of $\mathcal F$ by $\le U^{-1}$ per entry.
Reduce the coefficients of the combination modulo $1$,
moving the integer parts into the integral vector; after
multiplication by $2^q$ round them to multiples of $2^{-b}$; the total error
per entry is at most
\[
                2^{-(A+2)k}+2^{2Ak-b}.
\]
Multiplying by $\sqrt{d_Y}\le2^{Ak/2}$ and using
$\|Y\|_F\ge1$ gives $\alpha=o(1)$. A unit entry cannot be
within $o(1)$ of a multiple of $2^q$, so the rounded sum is
nonzero; its $1\le M\le e^{\delta k}$ terms are rational
restrictions, all local tables being integral before
absorbing the dyadic coefficient at one vertex. With $W$
the largest supply weight, $\beta=(4A+6)/(4A+6+Q)$ and
$a=2\sqrt{1+r^2}\log 2$,
\begin{align*}
 (\log 2)w(Y)&=ka+\log(lm),\\
 (\log 2)(W+\Delta\log_2 M)&\le k(x+\delta)+\log(lm)
                                      +\Delta\delta k ,
\end{align*}
the second by \eqref{chargeexp} for the four side equality tensors at
exponent zero. In \eqref{twopublic} the vertical charges
cancel; multiply by $(\log 2)/k$ and let $k\to\infty$ at
fixed $Q,H,\delta$. Since $\log_2 d_Y\le Ak$,
\[
 (1-\beta)\big(a-x-(1+\Delta)\delta\big)
               \le \beta DA\log 2 .
\]
Since $A$ was chosen before $Q,H,\delta$, we may let
$Q\to\infty$, choosing a permissible $H$ each time, then
$\delta\downarrow0$, to get $x\ge a$. For $Y=I_l\otimes I_m$
the same proof works with $a=0$, $d_Y=(lm)^2$, and the
trivial factorization gives equality in the unit case.
\end{proof}

\section{Uniform growth and the permutation row}\label{uniformgrowth}
\sectionopening{In this section, we extend the calculus to tested prices, transfer Lemmas~\ref{freemerge} and~\ref{triple} to them, and allow growth bounds depending on the tests, obtaining Corollary~\ref{newwidth} under \eqref{twopublic}.}
The lower bound survives two changes: replacing the swap by
a row of permutations at unequal horizontal prices, and
then enlarging the allowed growth of the auxiliary spaces.
In each argument we record when the growth constant is
chosen.

\subsection{Calculus for prices defined by tests}
\sectionopening{In this subsection, we prove in Lemma~\ref{testedcalculus} that, assuming \eqref{twopublic}, the tested prices $P^*$ obey the calculus of Lemma~\ref{exactcalculus}, with integral maps in place of rational ones.}
\begin{lemma}\label{testedcalculus}
Assume \eqref{twopublic}. Lemma~\ref{exactcalculus} holds
with $P^*$ in place of $P$ and integral maps in place of
rational maps. A nonzero constant matrix has finite
nonnegative price, unchanged by nonzero scalar multiples
that remain integral.
\end{lemma}
\begin{proof}
Multiplication by a common nonzero scalar does not change
annihilation. A fixed integral map at each site in the
$k$th tensor power pulls tests back by a matrix with
absolute column sums $\le e^{Ck}$, $C$ fixed, so we ask
originally for $H+C$ in place of $H$; the local factors
keep an exponential size bound independent of the test.
The exact expansions through the output in
Section~\ref{exactrates} satisfy an exponential growth bound, since
coefficient entries of a fixed power are sums of at most
exponentially many products of exponentially bounded size.

Here and below, admissible prices and their growth bounds
are fixed first. An integral map with entries and two
dimensions $\le e^{Ck}$ in absolute value costs $\le2C$ in
the test exponent. For tensoring a fixed number of
comparisons apply Lemma~\ref{testspan}(3) backwards from
the desired test, at each step with $m=\lceil e^{C'k}\rceil$,
$C'$ dominating the test exponent, log dimensions, log
counts and log entry bounds per copy of both families;
their size and integral entry bounds are independent of
$H$. Addition at one exponent is allowed by taking the union
of the families.

The auxiliary identities of any collection with common
growth bound $B$ can all be given the same size $L=2^{dk}$
on each side, for a fixed integer $d>B/\log 2$: for a pair
$l,m$, tensor with identities of sizes
$\lceil L/l\rceil,\lceil L/m\rceil$ and restrict to the
first $L$ coordinates on each side. These operations are
integral linear in the tensor, the charge loss is
$\le\lambda\log 4$ since $L\le l\lceil L/l\rceil\le2L$ (and
likewise for $m$), and the new bounds have fixed
exponential growth, independent of the number of
comparisons. A prescribed vertical identity in the target
can be carried through the middle factors or regarded as
part of an auxiliary identity, proving exact translation by
its price. The formal shifts are immediate.

Tensoring witnesses gives subadditivity on products, and
division with remainder in the power gives homogeneity: at
$k=bj+i$, $0\le i<b$, choose the witness for
$(T^{\otimes b})^{\otimes j}$ with test exponent increased
by a fixed factor to allow $k/j\le2b$ and tensor with the
fixed expansion of $T^{\otimes i}$; the fixed factors change
log count and charge by bounded amounts. For composition,
common auxiliaries, tensoring and contracting are allowed
by the preceding estimates. The choice of smaller vertical
width in the proof of \eqref{exactcompose} uses integral
local maps of exponentially bounded size, since it
multiplies a fixed number of such maps and sums over at
most exponentially many indices. All counts are controlled
by a smaller positive tolerance for each constituent and
absorption of polynomial factors in $k$.

For \eqref{exactsum} the multiplicities $h$ in a word may
be arbitrarily small relative to $k$. For each fixed $T_i$
and admissible price $x_i$, we may treat all $0\le h\le k$
simultaneously with height $\exp(Hk)$, count $\le e^{\delta k}$
and charge $\le hx_i+\delta k$, with common growth $e^{Bk}$,
$B$ independent of $H,\delta$. Indeed, for one fixed $C$
the crude exact decompositions at power $h$ have log sizes
and charges $\le Ch$ with polynomially many terms; use them
if $h<\theta k$, where $\theta(C+|x_i|)<\delta/2$, and
otherwise the original witnesses at exponent $H/\theta$.
This covers power zero; the threshold for $k$ may depend on
$\theta$.

For each multiplicity type tensor the ordered families, and
for each resulting member take the sum of its $G$ permuted
copies as a \emph{single} integral linear map on that
member. Its transpose costs $\le G\le b^k$ in test height,
and its factorization with sizes $Gp,q,Gs,Gs'$ is that of
Lemma~\ref{exactcalculus}, so the same multinomial estimate
applies. Pad the auxiliary spaces across the polynomially
many types and take unions; letting the chosen admissible
prices decrease to the infima after the comparisons proves
the sum formula.

Finally $P^*_{\lambda,r,r'}(1)=0$ for $\lambda>0$,
$r,r'>0$, by comparison with the symmetric prices
$\lambda(1,m/\lambda,m/\lambda)$, $m=\min(r,r')$, and
Proposition~\ref{testlower}. If a horizontal price is zero,
then by the fixed bound $s,s'\le e^{Bk}$ a strictly
negative admissible price for the unit would stay strictly
negative after increasing both horizontal prices by a
sufficiently small positive amount, which is impossible.
Selecting a nonzero entry gives nonnegativity for
constants. For a nonzero formal matrix with first exponent
$a$, retaining only exponent $ka$ in the tested power and
selecting an entry of its first coefficient gives the bound
$-a$.
\end{proof}

\subsection{Grouping outputs after testing}\label{tmerge}
\sectionopening{In this subsection, we prove in Lemma~\ref{testedcomparison} that Lemmas~\ref{freemerge} and~\ref{triple} hold for $P^*$ under \eqref{twopublic}, using the monotonicity property \eqref{testedproduction} of the additive price.}
\begin{lemma}\label{testedcomparison}
Lemmas~\ref{freemerge} and \ref{triple} hold with $P^*$
under the same arithmetic input.
\end{lemma}
\begin{proof}
Fix symmetric prices $(1,r,r)$ as in Lemma~\ref{freemerge};
products are tensor products. Identifying independent basis
permutations and rational rescalings, nonzero integral
four-site tensors form a countable commutative monoid. The
successive translations in the proof of
Lemma~\ref{freemerge} give an additive price
$w\le P^*_{1,r,r}$ attaining the bound at $B_h$:
contraction to a nonzero entry gives monotonicity on
adjoining a factor, and Lemma~\ref{testedcalculus} the
other hypotheses. The vertical prices, horizontal upper
bounds, triangle inequalities and formulas for equality tensors there follow by
the same restrictions, all integral.

A new monotonicity property of $w$: let $A,T_1,\ldots,T_j$
be nonzero integral tensors such that for some $B\ge1$ and
all $H\ge1$, $0<\epsilon\le1$ and large $k$, $A^k$
satisfies the tests at height $e^{Hk}$ against a family of
$\le e^{\epsilon k}$ local images of individual $T_i^k$
(here and below local images use a separate integral map at
each site, with entries of absolute value $\le e^{Bk}$). Then
\begin{equation}\label{testedproduction}
                      w(A)\le\max_i w(T_i).
\end{equation}
Indeed, let $P=P^*_{1,r,r}$; we show $P(AZ)\le\max_i P(T_iZ)$
for every nonzero integral tensor $Z$. Choose inner
witnesses at prices $P(T_iZ)+\zeta$, $\zeta>0$ fixed, padded
to common auxiliary powers of two as in
Lemma~\ref{testedcalculus}. Tensor the outer test with
$Z^k$ and these auxiliary identities, and for each outer
member substitute its inner family with the local maps
applied. The first test height must allow contraction with
$Z^k$ and the identities, and the inner heights must allow
pullback through the outer maps; since the growth bounds
were chosen first, these enlargements are fixed
exponentials, and transitivity of the tests suffices.
Counts multiply, so use tolerance $\epsilon/2$ twice. The
new growth bound may depend on $\zeta$; only afterwards let
$\zeta\downarrow0$. The translated inequalities with $Z$
persist under successive translations, since a finite
maximum commutes with their limits. This proves
\eqref{testedproduction}.

A version with varying sources: for finitely many two-index
equality tensors $W_i$, allow the sources for $A^k$ to be products of
$W_i^{h_i}$ with $0\le h_i\le Ck$ and $\sum h_i w(W_i)\le ku$,
under the same test, count and growth hypotheses. For
$a\in\Z_{>0}$ take $k=aL$ and round $h_i$ up to
$L\lceil h_i/L\rceil$; ignoring extra equality tensors by selecting an
entry is integral. This produces $(A^a)^L$ from $L$th powers
of a \emph{fixed finite} list of bounds, each of price
$\le au+\sum w(W_i)$; the growth exponent may increase by
$a$, and we use tolerance $\epsilon/a$ before rounding.
By \eqref{testedproduction}, $aw(A)\le au+\sum w(W_i)$;
letting $a\to\infty$, $w(A)\le u$. For a bounded number of
equality tensors (three after grouping in the application below),
arbitrary dimensions of equality tensors can first be rounded up to powers
of two at bounded additional price per equality tensor. This also
permits an error $o(k)$ in the price bound, by first
increasing $u$ by an arbitrarily small fixed amount.

Apply this to the proof of \eqref{mergedprice}. Use an
admissible price $2n\log d+\delta+\zeta$ for the permutation
row, pad to auxiliary dimensions $2^{Dk}$, $D$ fixed for
this price, and group both output indices at $o$ (this only
rearranges entries in the tests). The tested target is the
$k$th power of $M^{(o)}$ with $D$ extra equality tensors of dimension $2$ each
on $0o$ and $1o$. In each family member the output
horizontal equality tensor can be contracted at $o$. Without taking a
rational basis we may ensure $p\le\Pi^kd^{nk}ls$: otherwise
send the entire first input label and the choice in
$\{1,\ldots,s\}$ to $o$, where the old first input factor is
evaluated and summed against the old output map; the input
still has $s$ local terms. Likewise $q\le d^{nk}ms$. Each
replacement takes a fixed number of integral contractions
of exponential size. The calculation with equality tensors for
\eqref{mergedprice} then applies term by term, with
$\delta+\zeta$ in place of $\delta$ and the witness
tolerance added; the varying source assertion permits
exactly this, since for each fixed extra price error the
count tolerance can be made arbitrarily small. Subtract the
prices of the two auxiliary equality tensors and let the extra errors and
$\zeta$ tend to $0$, proving \eqref{mergedprice}. The selector restriction of
Lemma~\ref{freemerge} has entries $0,1$ and gives
\eqref{partialprice} unchanged.

For the three shears all fixed operations are integral, the
exact diagonal expansions in Lemma~\ref{triple} have local
entries in $\{0,\pm1\}$ and exponentially bounded
dimensions, and the remaining inequalities there,
\eqref{exactpower}--\eqref{exactcompose} and scaling of all
three prices for an unshifted tensor, hold for $P^*$. This
proves the second assertion.
\end{proof}

\subsection{Allowing a growth bound depending on the tests}\label{batching}
\sectionopening{In this subsection, we show in Lemma~\ref{batchlemma} that a price at least the logarithm of the output dimension, admissible at $(1,2\rho,0)$ with a growth bound depending on the tests, is admissible at $(1,\rho,0)$ with a fixed bound, and deduce Corollary~\ref{newwidth}.}
For an integral constant tensor $T$, call a price $x$
\emph{admissible with variable scale} at $(1,2\rho,0)$
if the definition of Section~\ref{testprices} is changed to
\begin{equation}\label{varscale}
 \exists C_0\ge1\quad\forall H\ge1,\ 0<\delta\le1
 \quad\exists\Lambda\ge1\quad
 \forall k\text{ sufficiently large},
\end{equation}
with size bound $e^{C_0\Lambda k}$ and test height
$e^{H\Lambda k}$; the log count and charge allowances remain
$\delta k$ and $(x+\delta)k$. Only exponent zero is needed.

\begin{lemma}\label{batchlemma}
Let $T$ have nonempty input sets $A,B$ and output sets
$A',B'$. If $\rho>0$, $x\ge\log(|A'||B'|)$ and $x$ is
admissible with variable scale at $(1,2\rho,0)$, then
$x$ is admissible at $(1,\rho,0)$ with a fixed growth
bound.
\end{lemma}
\begin{proof}
Choose an integer $c\ge e$ bounding the four dimensions
and the absolute values of all entries, and put
\[
 \alpha=(x+1+10\log c)\max(1,(2\rho)^{-1}),\qquad
 E=e^{\alpha k},\qquad R=c^{5k}.
\]
We use growth exponent $35\alpha$. Given target test height
$H_0=e^{Ck}$ and tolerance $\delta$, take in \eqref{varscale}
\[
 H=4C_0(C+14\alpha),\qquad
 \eta=\min(\delta/4,1/4)\quad\text{as tolerance}.
\]
With the resulting $\Lambda$, fix $m=\lceil C_0\Lambda\rceil$
and write $k=m\kappa+j$, $0\le j<m$. Then $\kappa\to\infty$
and $k\le2m\kappa\le4C_0\Lambda\kappa$ for large $k$, so
the family $\mathcal F$ at power $\kappa$ has test height
$\ge H_0E^{14}$, count $\le e^{\eta\kappa}$, and all sizes
and local entries bounded in absolute value by
$e^{C_0\Lambda\kappa}\le c^k$. With $n_1,n_2$ its auxiliary
dimensions, each member has a factorization with
\[
       \log(p_1q_1)+2\rho\log s_1
       \le x\kappa+\log(n_1n_2)+\eta\kappa .
\]

Start at $T^{\otimes k}\otimes I_R\otimes I_R$ and
repeatedly replace one matrix by a family against which it
satisfies the tests at height $H_0$; by transitivity it
suffices to realize each final matrix at the required cost.
After $b$ replacements on a branch maintain
\[
      Z=O\,(T^{\otimes u}\otimes I_p\otimes I_q)\,U,
 \qquad U=\sum_{i=1}^s F_i\otimes G_i,\qquad u=k-b\kappa ,
\]
with entries of $O,F_i,G_i$ in $\{0,1,-1\}$ and
\begin{equation}\label{batchbudget}
       \log(pq)+2\rho\log s+xu
        \le xk+2\log R+b(\eta\kappa+2\log2).
\end{equation}
Initially take identity maps, $p=q=R$, $s=1$. For $b\le m$
the right side is eventually $\le(x+1+10\log c)k$, so
$p,q,s\le E$, each index of the middle tensor has size
$\le E^2$, and each external index size $\le c^{6k}\le E$.

First let $u\ge\kappa$ and $p,q>c^k$. Inject the $p$ labels
into $\lceil p/n_1\rceil$ groups of $n_1$ labels, using the
injection at both ends of the equality tensor, and likewise $q,n_2$.
Now single out $T^{\otimes\kappa}\otimes I_{n_1}\otimes
I_{n_2}$ and replace it by each member of $\mathcal F$: the
map taking this block to $Z$ is integral linear, and for an
elementary matrix in the block each entry of the result has
absolute value $\le E^{10}$ (the input map contributes
$\le s\le E$, the remaining power of $T$ $\le c^k\le E$, and
the two summations over the original inner labels have
$\le E^4$ terms each). With $\le E^4$ external entries, the
transpose takes tests of height $H_0$ to height
$\le H_0 E^{14}$. This check is made anew at every
replacement.

Absorbing the two maps of the inserted factorization into
the outer maps leaves new parameters
\[
      u-\kappa,\qquad
      \lceil p/n_1\rceil p_1,\qquad
      \lceil q/n_2\rceil q_1,\qquad ss_1 .
\]
The roundings add $\le2\log2$, giving \eqref{batchbudget}
at $b+1$. By its local expansion the inserted output map
has entries $\le E^3$, and since a composition sums over
$\le E^4$ old labels, all entries of the new output map
and the two lists of input factors are $\le E^7$. Write
each of these three arrays in signed binary digits with
$D=\lceil7\log_2 E\rceil+1$ positions; taking one digit from
each array gives $D^3$ matrices whose outer maps and input
factors again have entries in $\{0,1,-1\}$. By trilinearity
their integral linear span contains the undivided result,
so no test height is lost; the count $ss_1$ of local input
terms is unchanged.

Stopping rules, applied before any replacement. (i) If $u=j$ or $s\ge c^{2k}$, absorb the remaining power
of $T$ into the input, expanded on matrix units of its
second tensor factor with $\le(|B||B'|)^u\le s c^{2m}$ terms.
The new middle space has log dimension $\le\log(pq)+xu$ and
the new input count is $\le s^2 c^{2m}$, so at price $\rho$
the charge before subtracting $2\log R$ is at most the
bound \eqref{batchbudget} plus $2\rho m\log c$. Summing
over the old labels, the new local factors have entries
$\le E^3$. (ii) Otherwise, if $p\le c^k$, send the stack of the $s$
first input maps together with the entire second external
input, a single local input term with dimensions
$\le s|A|^u p\le c^{4k}$ and $\le|B|^kR\le c^{6k}$. At the
output use the first label to apply the corresponding
second map, and contract the middle tensor and $O$; each
entry sums over $\le E^2$ second input labels and $\le E^4$
output labels with summands of size $\le E$. The vertical
charge is $\le2\log R$. If $q\le c^k$ interchange the two
sides. These cases and the preceding replacement exhaust all
possibilities.

At termination the two middle dimensions, input count and
entries needed are $\le E^7$, and the output matrix
expands into $\le E^{14}$ matrix units on its second
tensor factor at zero price; so $E^{35}$ bounds even the product
of the four dimensions in a factorization. Each branch has
$\le m$ replacements, the log count is
$\le m(\eta\kappa+3\log D)$, and the excess over $xk$ after
subtracting $2\log R$ is $\le\eta k+2m\log2+2\rho m\log c$.
Since $m$ is fixed before $k\to\infty$, both are eventually
$\le\delta k$.
\end{proof}

\begin{corollary}\label{newwidth}
Under \eqref{twopublic} there are integers $m_i$ divisible
by $4^i$, numbers $R_i\downarrow0$ and a fixed $n\ge1$
such that, with $f^*(r)=P^*_{1,r,r}(S)-2\log2$ for the
binary swap,
\begin{equation}\label{newupper}
               m_i f^*(tR_i)\le t^2\qquad(t\ge1),
\end{equation}
and for $|X|=2^{m_i}$ and all sufficiently large $i$ the price
\begin{equation}\label{newlower}
                2n\log|X|+1/4
\end{equation}
is not admissible with variable scale at $(1,R_i,0)$
for $M_n$ on $X$.
\end{corollary}
\begin{proof}
By Proposition~\ref{testlower} and the same four-term
factorization, \eqref{euclower} holds for $f^*$. Choose
$C_0$ by \eqref{goodscale} for $f^*$, then $u,\mu,r_i,m_i,n$
as in Section~\ref{choosewidth}, with $r_i$ strictly
decreasing, and put $R_i=72r_i$. Since $2uC_0\,72^2<1$,
\eqref{newupper} holds. By Lemma~\ref{testedcomparison} the
argument of \eqref{sizelower} still gives
$P^*_{1,36r_i,0}(M_n)>2n\log|X|+1/4$ eventually; as the
output dimension is $|X|^{2n}$, Lemma~\ref{batchlemma} at
$\rho=36r_i$ rules out \eqref{newlower}.
\end{proof}

\section{Simultaneous matrix costs at finitely many places}\label{multicost}
\sectionopening{In this section, we construct, assuming \eqref{twopublic}, simultaneous costs at the trivial absolute value and at finitely many places of a number field, related through the product formula as in Theorem~\ref{multithm}.}
The scale in Lemma~\ref{batchlemma} is needed since
coefficients are themselves represented by matrices.
We treat the coefficient systems used below, keeping
separate the scales of the coefficients, the two tensor factors
and the tensor power.

\subsection{Coefficient bounds and the product formula}\label{coefforders}
\sectionopening{In this subsection, we fix the number field, the list of places $\mathcal P$ and the rings of coefficient sequences of bounded growth, and state Theorem~\ref{multithm} on the simultaneous costs.}
Let $K$ be a number field, $S$ a finite set of finite primes
and $\mathcal P$ the list of all embeddings of $K$ in $\C$
together with the primes in $S$. Use the ordinary modulus
at each embedding (both conjugates) and
$(\N\pp)^{-\operatorname{ord}_{\pp}}$ at $\pp$.
For the ring $\mathcal O_{K,S}$ of $S$-integers,
\begin{equation}\label{prodcover}
              \prod_{v\in\mathcal P}|a|_v\ge1
                 \qquad(0\ne a\in\mathcal O_{K,S}),
\end{equation}
since the missing factors are $\le1$ and the two
conjugate moduli give the squared modulus in the product
formula \cite[Thm.~7.15, PDF p.~114]{ANT}. Each
$|\cdot|_v$ satisfies the triangle inequality.
Write $0$ for the additional trivial absolute value.

Fix $N_n\to\infty$, $N_n\ge1$, and integers
$1\le d_n\le N_n^L$ for a fixed $L$. Let
$\mathcal A\subseteq\prod_n M_{d_n}(\mathcal O_{K,S})$ be a
subring containing the identity sequence $(I_{d_n})_n$. Suppose
that for all $a\in\mathcal A$, $v\in\mathcal P$,
\[
       b_v(a)=\limsup_n
         N_n^{-1}\log\|a_n\|_{v,\infty}<\infty,
\]
with the maximum entry norm and $\log0=-\infty$; at the
trivial place take $b_0\equiv0$. Since
$\log(2d_n)/N_n\to0$,
\[
 b_v(a+a')\le\max(b_v(a),b_v(a')),\qquad
 b_v(aa')\le b_v(a)+b_v(a'),
\]
so all such sequences form a ring. Example: for a finite set
of sites $I$,
\[
                     N_n=n!,\qquad d_n=(n!)^{|I|},
\]
indexing coefficient matrices by sequences
of length $|I|$ in a finite set of size $n!$.
A uniform house bound
$\max_\sigma|\sigma(x)|^{[K:\Q]}\le e^{D_\infty N_n}$
on the entries gives $b_\sigma\le D_\infty/[K:\Q]$ at
each embedding, with sum $D_\infty$; bounds $D_\pp$ at the
remaining primes add without additional factors.

Use the groups of Section~\ref{costinput} and the rings
\[
 \mathcal L=\mathcal A[\Gamma_I\times\R],\qquad
 \mathcal B_0=\mathcal A[\Gamma_I^0\times\R]
\]
of finite formal sums of $t^a c g$ with $c\in\mathcal A$,
group elements commuting with coefficients.
At place $v$ and $\epsilon>0$ let $O_{v,\epsilon}$
and $O'_{v,\epsilon}$ consist of the sums of monomials
in the respective rings with
$\epsilon b_v(c)\le a$; at place zero require only $a\ge0$
and omit $\epsilon$. These are subrings by the bounds
above. A matrix is \emph{short} if each entry is a
finite integer combination of $t^a g$, $a$ arbitrary.
A row bound $b_i$ at $v$ for row $i$ means
$b_v(c)\le b_i$ for all its coefficients $c$, whatever
their shifts; one may always take $b_i\ge0$.

\begin{theorem}\label{multithm}
Assume \eqref{twopublic}. For each $I,j$
there are simultaneous functions $p_0,p_{v,\epsilon}$
on matrices over $\mathcal L$ satisfying the three numbered
conditions of Section~\ref{costinput} with the indicated
rings, with $p(1)=1$ and
\begin{align}
    p_0(M)&\le\left(\prod_{v\in\mathcal P}
                  p_{v,\epsilon}(M)\right)^{1/|\mathcal P|}
       \le\frac1{|\mathcal P|}\sum_{v\in\mathcal P}
                     p_{v,\epsilon}(M),\label{multimean}\\
    p_{v,\epsilon}(M)&\le
        p_0\big(\operatorname{diag}(t^{-\epsilon b_i})M\big)
                        \label{multibound}
\end{align}
for any row bounds $b_i$ at $v$. The trivial costs satisfy
\eqref{samecost}, even across coefficient systems with the
same $N_n$, \eqref{uppercost} with $C=e$, and
\eqref{lowercost}. All costs agree on short matrices.
\end{theorem}

\subsection{The local expansion}\label{localexp}
\sectionopening{In this subsection, we define the local price $P_v(T;D)$ of an array at a place $v$ or at zero through expansions controlled by integral tests, local norms and the charge \eqref{localcharge}.}
Take $m_i,R_i$ of Corollary~\ref{newwidth} and, for
$i\ge\max(1,j)$,
$b=m_i4^{-j}$ copies of the doubled binary vectors as
in Section~\ref{priceslimit}. At stage $n$ the first
tensor factor includes the coefficient index, the second does
not; the product of their dimensions, excluding external
rows and columns, is
\[
      D_n=d_n 2^{2b|I|}.
\]
The tensor for a monomial is $c_n$ on the
coefficient index and the indicated permutation on all
$b$ copies. Adjoining the external column and row indices
to the first tensor factor gives the array $T_n(M)$, which
respects matrix multiplication exactly.

We define the price at fixed $i$, also for arbitrary normalizing
dimensions $D_n\ge1$ and arrays $T_n$ with
$\log D_n$ and the logarithms of the four dimensions
$O(\Lambda_n)$, $\Lambda_n=1+\log N_n$, a fixed finite set
of formal shifts, and coefficient entries of local log norm
$\le O(N_n)$. Put $\kappa_n=\epsilon/N_n$ at $v$,
$\kappa_n=0$ at zero, and $W=\Lambda_n k$. Require
\begin{equation}\label{localorder}
 \exists B\ge1\quad\forall H\ge1,\ 0<\delta\le1\quad
 \forall n\gg_{H,\delta}1\quad
 \forall k\gg_{n,H,\delta}1\quad\forall\,0\le h\le k
\end{equation}
that there be an expansion with common auxiliary identities
\begin{align}
 T_n^{\otimes h}\otimes I_l\otimes I_m
       &=\sum_{\nu}t^{a_\nu}S_\nu,\qquad
 S_\nu\prec_{\exp(HW)}\mathcal F_\nu,\label{localexpansion}\\
 \kappa_n\log\|S_\nu\|_{v,\infty}&\le u_\nu,\qquad
 \log\frac{pq}{lm}+R_i\log s
       \le h(x+\log D_n)+\delta k+a_\nu-u_\nu .
                                      \label{localcharge}
\end{align}
Here $S_\nu$ is over $K$, $u_\nu\in\R$, the bound
$\kappa_n\log\|S_\nu\|_{v,\infty}\le u_\nu$ is imposed only for
$S_\nu\ne0$, and the last inequality for each integral
factorization in $\mathcal F_\nu$; the number of
slices and each $|\mathcal F_\nu|$ are $\le e^{\delta k}$;
the six dimensions and the local factor entries are
$\le e^{BW}$ in absolute value. Only the families
$\mathcal F_\nu$, not the $S_\nu$, must be integral.
Let $P_v(T;D)$ be the infimum of admissible $x$
in \eqref{localorder}--\eqref{localcharge} ($i,\epsilon$
suppressed). At zero one may equivalently take one slice
per shift, the true coefficient, with $u_\nu=0$: by
linearity unite the families contributing at a shift, and
$u_\nu\ge0$ for $S_\nu\ne0$. Omit zero slices and decrease
each remaining $u_\nu$ to zero, which only relaxes the
charge inequality. Start with count tolerance
$\delta/2$, the number of true shifts being polynomial in $k$.

\subsection{Combining local expansions}\label{localrules}
\sectionopening{In this subsection, we record the rules for combining local expansions, including the power and passive identity rules \eqref{localpowers} and \eqref{passive} and the sum bound \eqref{localsum}.}
Empty matrices have price $-\infty$, the zeroth power
being one. We use throughout:

\begin{enumerate}
\item At fixed $i$ the constants in $O(W)$ may be increased
by amounts depending on fixed arrays and chosen growth
bounds, independently of $H,\delta$. Tensoring
a fixed number of test comparisons is legitimate by
Lemma~\ref{testspan}(3), with $m$ there of size $e^{C'W}$,
the auxiliary test exponent $C'$ chosen backwards
to dominate $H$ and the fixed growth constants;
only the test exponent may depend on $H$.
An integral linear operation with dimension and entry
bounds $e^{CW}$ costs $2C$ added to the
original test exponent. If each output entry is a sum
of $\le J$ signed input entries, $u_\nu$ increases by
$\le\kappa_n\log J$, and for $\log J=O(W)$,
$k^{-1}\kappa_n\log J\to0$ as $n\to\infty$,
\emph{uniformly} in $k,h$. Thus a fixed part of the
tolerance pays for all such operations once $H$ is
specified. Integral factor bounds remain $e^{O(W)}$ when
a fixed number of their products are summed over $e^{O(W)}$
labels.
\item The auxiliary sizes can be prescribed as
$\lceil e^{CW}\rceil$ for any fixed $C$ above the
old growth bound: the padding and restriction of
Lemma~\ref{testedcalculus} cost $\le\log4$ and do
not increase local entry norms. The auxiliaries can then
be common to all $h$ and all members of
a finite list of expansions. In \eqref{localorder}
one may allow $0\le h\le ak$, $a\ge1$ a fixed integer,
replacing $k$ by $ak$ and $\delta$ by $\delta/a$.
\item A polynomial in $k$ of degree depending on $n$
costs an arbitrarily small fraction of the count allowance,
since $k\to\infty$ after $n$ is fixed. In particular
words with letters in any finite set depending on $n$ may be
grouped by letter multiplicities; a group has
$\le(\text{size of the set})^k$ elements, and below the
size of the set has logarithm $O(\Lambda_n)$, so log group
size is $O(W)$.
\end{enumerate}

Prices of the represented matrices are bounded above
independently of $i$. Let $l_0>0$ be the number of input
columns, $a_0$ a lower bound on the shifts and $C$ an
upper bound on the scaled log norms of the entries at each
shift for all large $n$; $C$ can be taken independent of $i$ since
the matrices of the elements of $\Gamma_I$ have entries in $\{0,1\}$ and the list
of monomials is fixed. Expand the power by multiplicities
of the individual field entries with their shifts.
Each part is a scalar product of $h$ entries times an
integral array counting the choices at the given
positions, of scaled log norm $\le hC+o_n(k)$
by item 1, $o_n(k)/k\to0$ uniformly. The integral
array alone tests this part at any height; factor it
through the input of dimension $(l_0D_n)^h$, identity
first and output expanded by matrix units, with all sizes
$e^{O(W)}$. Hence $P_v(T;D)\le\log l_0+C-a_0$. For the
general arrays of Section~\ref{localexp} the same holds with
$\log l_0$ replaced by a uniform upper bound on
$\log(\text{input dimension}/D_n)$, if this ratio is
bounded above; the rules below are for such arrays.

At fixed $i$ write $P=P_v$. Then
\begin{align}
 P(t^a T;D)&=P(T;D)-a,\notag\\
 P(T\otimes U;DE)&\le P(T;D)+P(U;E),\notag\\
 P(T^{\otimes a};D^a)&=aP(T;D)\qquad(a=1,2,\ldots),
                                      \label{localpowers}\\
 P(T\otimes I_{l_n}\otimes I_{m_n};D l_nm_n)
                 &=P(T;D) \qquad(\log(l_nm_n)=O(\Lambda_n)).
                                      \label{passive}
\end{align}
Dimensions and products after the semicolons
are termwise in $n$. Shifts translate the
exponents; products multiply dimensions and add
local bounds, with the test rule of item 1.
For powers, ``$\le$'' uses item 2; for ``$\ge$'' write
$h=aq+j$, $0\le j<a$, and use a
witness at $q$ and a direct expansion of the bounded
remainder, which for fixed $n$ costs a bounded
amount relative to the normalized price, absorbed in
$\delta k$ for large $k$, with integral
sizes of logarithm $O_a(\Lambda_n)$ by the preceding
construction. For \eqref{passive}, passing the additional
identities through the intermediate factors increases
log width by exactly $h\log(l_nm_n)$, cancelled by the
normalization; conversely count these identities
as auxiliaries. All operations here and below
are first performed at admissible prices with arbitrarily
small slack, the infima taken afterwards.

For $a$ arrays of the same shape and normalization,
\begin{equation}\label{localsum}
        e^{P(\sum T_j;D)}
          \le a^{R_i}\sum_{j=1}^a e^{P(T_j;D)} .
\end{equation}
Group the words of the $h$th power by multiplicities
$h_j$; for the ordered word use the expansions at $h_j$
from \eqref{localorder}. For each product of slices the
sum over the $G=h!/\prod h_j!$ placements is one
linear operation, with effect on tests and $u_\nu$
bounded by item 1 and sizes $Gp,q,Gs,Gs'$ by the
construction in \eqref{exactsum}; the price increases by
$\le(1+R_i)\log G$. Apply the multinomial theorem as there,
use $G\le a^h$, and pad and unite over the polynomially
many types. Tests and counts stay within bounds by
items 1--3, starting with tolerances $<\delta/(4a)$.

\subsection{Multiplication and block identities}\label{localblocks}
\sectionopening{In this subsection, we define the costs $p_{v,\epsilon}$ and $p_0$ and verify the multiplication rules, the block sum, triangular and copy comparisons, and the block lower bound of Section~\ref{costinput}.}
Set
\[
     c_{v,i}(M)=P_v(T(M);D),\qquad
     p_{v,\epsilon}(M)=\limsup_{i\to\infty}e^{c_{v,i}(M)}
\]
and likewise at zero. Identity through the
middle gives $p(1)\le1$. For left multiplication by a matrix
over $O_{v,\epsilon}$ use the multiplicity expansion of
its $h$th power above, retaining the monomial labels.
For a part of shift $a$ the scalar factor has local log
bound $\le a+o_n(k)$ by the coefficient bounds; its integral
factor acts on the output of a slice of $T$, costing
$o_n(k)$ in the local bound and no charged dimensions,
output count being free. So the shift compensates the
scalar cost up to the allowed error.

For right multiplication over $O'_{v,\epsilon}$, at
each monomial the first map contains the
coefficient index and the external column and row labels,
and the second is a fixed permutation. For a fixed
word of monomial labels the coefficient multiplicity
condition involves only first-tensor-factor
indices, so its indicator tensored with the second
permutation is a local integral map. Summing
over words uses $\le B_0^h$ such maps, $B_0$ the number
of monomial labels (independent of $i,n$), costing
$\le R_i\log B_0\to0$ per copy; all indicator sizes and
composition bounds satisfy item 1. This proves the two
multiplication rules. The same proof applies to a right
operator which is a sum of $G$ integral local maps of
sizes $e^{O(\Lambda_n)}$, at extra price $R_i\log G$
($G$ fixed at stage $i$), and to a single integral left
operator of these sizes at no extra price.

The block sum inequality follows from \eqref{localsum}
by external inclusions and $R_i\to0$. The upper triangular
and copy comparisons of Proposition~\ref{priceaxioms}
can be performed at each $h$ rather than $k$: for a
triangular array and each $0\le q\le h$ keep
only rows and columns with exactly $q$ occurrences
of the second block; surviving entries are diagonal
in the block labels, the two projections on a slice use
only external indices, and uniting over
$q$ costs a factor $h+1$. For the copy comparison apply
these projections to a block sum, the copies counted
as one block; $q$ occurrences give an extra identity
of dimension $m^q$ on the first side and shift $q\log m$.
The copy labels are gathered by permutations
on the first side alone, and increasing the first middle
dimension by $m^q$, or conversely counting it as an
auxiliary, costs exactly what the shift cancels.
Pad the possibly different auxiliaries
before uniting. This works for
each $i$ since the added dimensions are $e^{O(W)}$.

For the remaining block lower bound fix $a\ge1$ and
$1\le q\le a$. In $(1\oplus M)^{\otimes a}$ reorder the
$G=\binom aq$ words with $q$ occurrences of $M$ as in
Proposition~\ref{priceaxioms}: a sum
of $G$ local input maps selected by the external word,
with free output reordering, giving $T(M)^{\otimes q}$
with $a-q$ passive pairs of tensor factors and an identity of size
$G$. The normalization is $D_n^a$, so this
identity contributes $\log G$ by \eqref{passive}, and
\eqref{localpowers} gives
\[
        a c_{v,i}(1\oplus M)
              \ge q c_{v,i}(M)+(1-R_i)\log G.
\]
After exponentiating and taking upper limits, $q=0$ is
included once $p(1)=1$ is proved, by projecting
onto the first block. Summing in $q$ and taking $a$th
roots as in Proposition~\ref{priceaxioms} finishes
the lower bound.

\subsection{Passing from a family of places to the trivial place}
\sectionopening{In this subsection, we use the product formula \eqref{prodcover} to combine admissible expansions at all places into tests at the trivial place, proving \eqref{multimean}, and derive \eqref{multibound} from row bounds.}
Fix $i$, admissible prices $x_v$ for $M$ at
$v\in\mathcal P$, and
$\bar x=|\mathcal P|^{-1}\sum_v x_v$. Fix a common
growth bound, enlarging the test height before padding all
auxiliaries to agree as above.
For prescribed $H,\delta$ take the local
expansions with tolerance $\delta/8$. For each true
exponent $a$ of the target combine the families from
all places whose slices satisfy
\begin{equation}\label{cutcheap}
              a_\nu=a,\qquad
              u_\nu>h(x_v-\bar x)-\delta k/2.
\end{equation}
Every such member has
\[
    \log(pq/(lm))+R_i\log s
       \le h(\bar x+\log D_n)+a+5\delta k/8.
\]
At this exponent there are $\le|\mathcal P|e^{\delta k/4}$
members.

Let an integral form $\ell$ of height $\le e^{HW}$
kill this union, and let $z$ be its value
on the true coefficient at $a$, auxiliaries included.
Then $z\in\mathcal O_{K,S}$.
At every place the slices
in \eqref{cutcheap} contribute zero by their tests;
for the others use $|\ell_j|_v\le|\ell_j|$
($\ell_j$ rational integers), the triangle inequality and
the bound $e^{C W}$ on the number of entries. If $z\ne0$,
\[
 \frac{\epsilon}{N_n}\log|z|_v
 \le h(x_v-\bar x)-\delta k/2+
       \frac{\epsilon}{N_n}\big((H+C)W+\delta k/8\big).
\]
For large $n$ the sum over $v$ is negative,
contradicting \eqref{prodcover}; so $z=0$.
This gives precisely the tests at zero, with one slice
per true exponent; the bound on $n$ may depend on $H$,
as allowed in \eqref{localorder}. Taking infima of
exponentials at each $i$, then upper limits in $i$,
is legitimate since the exponentiated prices are uniformly
bounded above (Section~\ref{localrules}) and the product
is finite. This proves the first inequality of \eqref{multimean};
the second is the AM--GM inequality.

For \eqref{multibound} start at zero with the shifted
matrix on its right, one slice per true exponent.
Project each slice onto the external output words with
given $b=\epsilon\sum_{\ell=1}^h b_{i_\ell}$,
$i_\ell$ the successive row labels (polynomially many
values; the projection is local on the first side), and
restore the shift $b$ on this piece.
By the row bounds every product contributing to an entry
of the true coefficient has scaled log norm $\le b+o_n(k)$
at $v$; there are $\le(\text{fixed number of
monomials})^h$ products per entry, changing this by $o_n(k)$.
Hence $u_\nu=b+o_n(k)$ is admissible in \eqref{localcharge},
and the restored shift cancels this charge to the desired
accuracy. This proves \eqref{multibound}. For a short matrix
one may take all $b_i=0$, and the two inequalities
force equality of all costs on that matrix.

\subsection{The estimates for the two tensor factors}\label{multireg}
\sectionopening{In this subsection, we verify \eqref{samecost}, \eqref{lowercost}, the normalization $p_0(1)=1$ and \eqref{uppercost} with $C=e$ for the trivial costs, completing the proof of Theorem~\ref{multithm}.}
At zero the coefficient index of a short matrix is a
passive identity, so among systems with the same $N_n$,
\eqref{passive} removes all dependence
on the coefficient dimensions for such matrices, and
for the block sums of exchanges in \eqref{samecost}
all inactive positions. After a permutation within
each tensor factor there remain $m_i4^{-j}|U|$ active binary coordinates
per side and the prescribed external indices, giving
\eqref{samecost} for all $i\gg1$ before upper limits.

For \eqref{lowercost}, take the row of all coordinate
permutations as in Section~\ref{priceslimit} on the
fixed number $a$ of positions of Corollary~\ref{newwidth}. At scale zero,
the coefficient index removed, this is $M_a$ on $X$,
$|X|=2^{m_i}$, with normalization $|X|^{2a}$. If for some
$i\gg1$ its normalized price were $<1/4$, then $1/4$ would
be admissible in \eqref{localorder}; for given test exponent
and tolerance choose one large $n$, fix $\Lambda=\Lambda_n$,
take $h=k$; at zero the one slice at shift zero is the true
coefficient, and this would give exactly \eqref{varscale}
at the forbidden price \eqref{newlower}. Hence
$p_0(\text{row})\ge e^{1/4}$. By subadditivity
and integral left and right multiplication,
$p_0(\text{row})\le(\#\text{columns})\,p_0(1)$, each
element of $\Gamma_I$ being a left multiple of $1$.

Normalization: for fixed $i$, $c_{0,i}(1)\le0$ and, by \eqref{passive},
$c_{0,i}(1)$ is unchanged under tensor
squaring with squared normalization, so
$c_{0,i}(1)\in\{0,-\infty\}$ by \eqref{localpowers}.
The positive limiting price of the permutation row
forces $p_0(1)=1$ for that system. Then \eqref{samecost}
for the empty exchange at shift zero (equivalent
to the unit by column operations) gives this for
all $I,j$ with that $N_n$; this holds for each
sequence, and the short matrix comparison transfers it
to every place. This also completes the block
lower bound of Section~\ref{localblocks}.

Finally the trivial price of an integral constant-in-$n$
array with constant normalization $D$ is
$\le P^*_{1,R_i,0}(T)-\log D$: at each fixed $n$ use
the uniform subpower argument of Lemma~\ref{testedcalculus}
with test exponent $H\Lambda_n$, whose growth exponent
before multiplication by $k$ is independent of the tests;
likewise with formal shifts. For the
singleton row cancel all passive identities, put
$\tau=2^{-j}$ and use \eqref{newupper} at $t=1/\tau$;
on the active pair of $m_i4^{-j}$ binary coordinates per side,
\[
     P^*_{1,R_i/\tau,R_i/\tau}(\sigma)\le\log D+1
\]
with $D$ the product of the two active dimensions.
The last computation of Section~\ref{priceslimit} applies
with $P^*$ throughout. Uniformity: take
symmetric admissible price $\log D+1+\zeta$; at power
$k$ with $h$ swaps use charge allowance $h\zeta+\delta k$
above the stated bound. The sum over $G=\binom kh$
placements applied to one tested factorization costs a
factor $\le2^k$ in the pullback of tests; for the second
choice there, multiplying the two local decompositions
is integral with exponential growth; taking the better
factorization of each member leaves its tests unchanged.
After common padding the multinomial calculation gives
\[
 P^*_{1,R_i,0}([I,t^{\tau a}\sigma])-\log D
       \le \tau\log(1+e^{1+\zeta-a})+2R_i\log2
\]
letting the count and charge tolerances $\to0$.
Let $\zeta\downarrow0$, then $i\to\infty$; concavity
gives \eqref{uppercost} with $C=e$. This proves
Theorem~\ref{multithm}.

\section{Choosing simultaneous volumes}\label{choosevol}
\sectionopening{In this section, we prove Theorem~\ref{manyvol}: assuming \eqref{twopublic}, there are a volume $V_0$ at the trivial place and volumes $V_{v,\epsilon}$ at the places of $\mathcal P$, compared as in \eqref{volmean}, equal on short matrices and normalized by \eqref{volintegral}.}
We take the first limit of Section~\ref{firstvariation}
at all places together, with one volume for all matrices,
since the product formula is later applied to differences
of values on different presentations.

Fix the data of Section~\ref{coefforders} with $|I|=4^\ell$.
A matrix $M$ over $\mathcal L$ with $d$ rows is
\emph{full} if $MA=1_d$ for some matrix $A$ over $\mathcal B_0$
(no condition on the coefficients or shifts of $A$).
A \emph{volume} is a function $V$ from full matrices to $\R$
with:
\begin{enumerate}
\item $V(1)=0$; $V(FM)\le V(M)$ for $F$ over $O$ preserving
the number of rows and $V(MA)\le V(M)$ for $A$ over $O'$,
whenever the product is full.
\item $V(M\oplus N)=V(M)+V(N)$, and
$V\begin{pmatrix}M&*\\0&N\end{pmatrix}\ge V(M)+V(N)$
whenever the matrix, $M$ and $N$ are full.
\item For arbitrary real $a_i$,
\begin{equation}\label{volrows}
 V(\operatorname{diag}(t^{a_i})M)=V(M)-\sum_i a_i .
\end{equation}
\end{enumerate}
The shifted matrix is full: shift the
columns of the right inverse oppositely.

\begin{theorem}\label{manyvol}
Assume \eqref{twopublic}. There are a volume $V_0$ at zero
and volumes $V_{v,\epsilon}$ for the orders of
Section~\ref{coefforders} at all $v\in\mathcal P,\epsilon>0$
such that on every full matrix
\begin{align}
 |\mathcal P|V_0(M)&\le\sum_v V_{v,\epsilon}(M),\qquad
 \lim_{\epsilon\downarrow0}V_{v,\epsilon}(M)=V_0(M),
                                      \label{volmean}\\
 V_{v,\epsilon}(M)&=V_0(M)\quad\text{if $M$ is short}.
                                      \label{volshort}
\end{align}
There is one $0<D\le e$, common to the systems with
the same $N_n$, for which
\begin{align}
 \int_0^\infty V_0(R_Z(a))\dd a &=D|Z|,\label{volintegral}\\
 0\le V_0(R_{\{x\}}(a))&\le e^{1-a}\qquad(a\ge0).\notag
\end{align}
\end{theorem}

\subsection{A compact convex set at each place}
\sectionopening{In this subsection, we construct at each place a compact convex set of volumes as ultralimits of rescaled additive ranks, and compute the maximum \eqref{coordmax} of each coordinate over it.}
We use choice as a well-order, and recall compactness for
possibly uncountable coordinate sets. A family of subsets
with the finite intersection property extends to an
ultrafilter by adjoining each subset, in a well-order, if
possible; if a set cannot be adjoined, some finite
intersection lies in its complement. The result contains
exactly one of each set and its complement and is closed
under finite intersections and supersets. A bounded family
of reals has a unique limit along an ultrafilter by nested
bisection of a closed bounding interval; coordinatewise this
gives convergence in the product topology, basic
neighborhoods involving finitely many coordinates.
For closed sets with the finite intersection property the
limit point lies in all of them, so products of compact
intervals are compact. Likewise ultralimits along the positive integers
containing all cofinite sets exist; they preserve
inequalities, finite sums and continuous operations on
bounded inputs.

Lemma~\ref{addrank} applies to the full ring $\mathcal L$
at every stage and place, since $p(1)=1$:
well-order the matrices after the first target
and take decreasing pointwise infima at limit ordinals;
all inequalities used there, and all prior translation
equalities, pass to these limits. Density of
$\log\Q_{>0}$ in $\R$ gives the shift rule everywhere.
The proof works for any prescribed first target,
fullness not being required here.

Put $\tau=2^{-j}$ and let $S_\tau$ multiply every formal
shift by $\tau$. At stage $j$ use cost $p_0$ at zero and
$p_{v,\tau\epsilon}$ at $v$. For each corresponding additive
rank $\alpha$ consider the coordinates
\[
          Z_j(\alpha)(M)=\frac{\alpha(S_\tau M)-d}{\tau}
          \qquad (M\text{ full of }d\text{ rows}).
\]
$S_\tau$ carries the original orders into the stage
orders. These coordinates are bounded uniformly
in $j,\alpha$ for fixed $M$, place and parameter:

Let $G$ be the row of all elements of $\Gamma_I$. The word bound of
Section~\ref{scaledmax} gives $1\le\alpha(G)\le1+B_I\tau$,
since on short matrices any such rank satisfies the
inequalities used there, by Theorem~\ref{multithm}.
Choose $c\ge0$ with $t^cA$ over $O'$ for the right inverse
$A$ of $M$ and, enlarging $c$, all entries of $t^c M$
expandable in elements of $\Gamma_I$ with coefficients in $O'$ (group each
monomial by its element of $\Gamma_I$). Then the comparisons, from right to left,
\[
    t^{\tau c}1_d\ \longleftarrow\ S_\tau M\
     \longleftarrow\ (t^{-\tau c}G)^{\oplus d}
\]
hold by right multiplication over the stage order, giving $d e^{-\tau c}\le\alpha(S_\tau M)\le
d e^{\tau c}(1+B_I\tau)$, hence boundedness.

Individual row shifts: for stage left and right
multipliers $F$, $A$,
\begin{equation}\label{shiftloss}
    \alpha(LA)-\alpha(FLA)\le\alpha(L)-\alpha(FL),
\end{equation}
since
\[
 \begin{pmatrix}1&0\\F&-1\end{pmatrix}
 \begin{pmatrix}L&0\\0&FLA\end{pmatrix}
 \begin{pmatrix}A&1\\1&0\end{pmatrix}
     =\begin{pmatrix}LA&L\\0&FL\end{pmatrix},
\]
with the multiplication rules on the left and the triangular
bound on the right. For $F=\operatorname{diag}(t^{\tau a_i})$,
$a_i\ge0$, the two right comparisons above bound the loss
for $S_\tau M$ between
\[
      e^{-\tau c}\sum_i(1-e^{-\tau a_i})
        \quad\text{and}\quad
      e^{\tau c}(1+B_I\tau)\sum_i(1-e^{-\tau a_i}),
\]
which after division by $\tau$ tend to $\sum_i a_i$.
An arbitrary row shift is a difference of two nonnegative
ones, and the estimate applies also to the shifted full
matrix.

Fix a common free ultrafilter on $j$. At each place let
$\mathcal V_0$ or $\mathcal V_{v,\epsilon}$ denote the
pointwise closure of all coordinate limits of $Z_j(\alpha_j)$
over additive ranks $\alpha_j$; it is compact convex
by the bounds and convexity of the conditions
on $\alpha_j$. Each element is a volume: the row
calculation gives \eqref{volrows}, and the other conditions
follow by subtracting row counts and dividing by $\tau$
in the rank inequalities. For each full $M$ the maximum
over the set is
\begin{equation}\label{coordmax}
       \lim_{\mathcal U}\frac{p(S_\tau M)-d}{\tau}
\end{equation}
at the corresponding stage costs, using at each stage ranks
attaining the cost of $S_\tau M$; these also show that
the displayed sequence is bounded.

\subsection{Simultaneous inequalities}
\sectionopening{In this subsection, we prove an observation on affine functions on a compact convex set and use it to choose volumes $w_v$ and $y_v$ satisfying \eqref{choosebelow} and \eqref{chooseabove}.}
Observation: if a collection of continuous affine
functions on a nonempty compact convex set is closed under
addition and each takes some nonnegative value, then all
are nonnegative at one point. For a finite list $f_i$,
every nonnegative rational, hence by boundedness real,
combination $\sum w_if_i$ has maximum $\ge0$ (clear
denominators). Minimize
$\sum_i(\max(-f_i,0))^2$, let $a_i$ be the negative
parts at a minimizer, and, if the minimum is positive, move
towards a point with $\sum a_i f_i\ge0$: the one-sided
derivative is $\le-2\sum a_i^2<0$, a contradiction.
Compactness passes from finite lists to the collection.

Let $x\in\mathcal V_0$, $\epsilon>0$. On
$\prod_v\mathcal V_{v,\epsilon}$ the tests
$\sum_v w_v(M)-|\mathcal P|x(M)$, $M$ full, are closed
under addition by block sums, and each is somewhere
nonnegative by \eqref{coordmax} and \eqref{multimean}.
So there are $w_v$ with
\begin{equation}\label{choosebelow}
          |\mathcal P|x(M)\le\sum_v w_v(M)
                       \qquad(M\text{ full}).
\end{equation}
For each $v$ apply the observation to the tests
$y(M)+\epsilon\sum b_i-w_v(M)$ on $\mathcal V_0$, for all
full $M$ with row bounds $b_i\ge0$ at $v$: at stage $j$,
\eqref{multibound} at parameter $\tau\epsilon$ for
$S_\tau M$ has right side involving
$S_\tau(\operatorname{diag}(t^{-\epsilon b_i})M)$,
and \eqref{coordmax}, \eqref{volrows} give the
individual maxima. We obtain $y_v\in\mathcal V_0$ with
\begin{equation}\label{chooseabove}
       w_v(M)\le y_v(M)+\epsilon\sum_i b_i
\end{equation}
for all these pairs $(M,(b_i))$; $w_v,y_v$ depend on
$\epsilon$.

\subsection{Selecting the common volume}
\sectionopening{In this subsection, we select a volume $x$ that maximizes $J_I$, hence every $J_Z$, and then the remaining coordinates in turn, and complete the proof of Theorem~\ref{manyvol}.}
For $x\in\mathcal V_0$ put
$J_Z(x)=\int_0^\infty x(R_Z(a))\dd a$.
The integrand is $\ge0$ by projection onto the first
column, decreasing, $\le|Z|e\exp(-a/|Z|)$ for
$Z\ne\varnothing$ by \eqref{rowenvelope} and
\eqref{coordmax}, and $0$ for $Z=\varnothing$. So
$J_Z$ is continuous affine in $x$ by uniform Riemann
approximation on bounded intervals and the uniform tail
bound. The same approximations pass through the
ultralimit, so Lemma~\ref{dispquad} gives
$J_{Z\triangle W}\le J_Z+J_W$ on $\mathcal V_0$,
the stage integrals being
$\tau^{-2}J_{\alpha_j}(Z)$ by change of variable.

The stage maxima of Section~\ref{scaledmax} are unchanged
when the ranks are required on the entire ring: for each
Riemann sum one full block sum of rows has an attaining rank
on that ring, and the uniform estimates give equal
suprema of integrals. Hence $J_Z(x)\le D|Z|$
for all $x$, and $\max J_I=D|I|$ by \eqref{allswaps},
with $D>0$ common by
Section~\ref{scaledmax} and \eqref{samecost}; $D$ is the
constant of that argument applied to the present
simultaneous costs at the trivial absolute value, with
all formal shifts retained. No identification
with a maximizing system or a numerical constant chosen for
the exact costs alone is needed. At each
maximizer of $J_I$, $J_I\le J_Z+J_{I\setminus Z}$ forces
$J_Z=D|Z|$ for all $Z$.

Within this compact maximizing set maximize successively
every short full coordinate in a well-order, then
every full coordinate, intersecting at limit
ordinals (compactness), and let $x$ be a point
of the final set. Consequences:
\begin{enumerate}
\item If finitely many $y_1,\dots,y_r\in\mathcal V_0$ satisfy
$r^{-1}\sum_k y_k\ge x$ at every short full coordinate,
then each $y_k=x$ there. Indeed the average also dominates
at $J_I$, so each $y_k$ maximizes $J_I$; at the first
coordinate each $y_k$ is bounded by the selected value,
forcing equality; continue successively, each $y_k$ lying
in the preceding maximizing set.
\item If the domination holds at all full
coordinates, the second maximization gives $y_k=x$
at all full coordinates.
\end{enumerate}

Apply \eqref{choosebelow}--\eqref{chooseabove} with this
$x$. On short matrices $b_i=0$, so $y_v=x$
there by consequence 1, and the two inequalities
force $w_v=x$ there too. For convergence,
along any sequence $\epsilon\downarrow0$ take a common
free ultralimit of the $y_v$ in $\mathcal V_0$; each
fixed $M$ has finite row bounds, so these limits
dominate $x$ on average everywhere, hence equal $x$ by
consequence 2. The upper bound \eqref{chooseabove}
and the lower bound from subtracting the other
upper bounds in \eqref{choosebelow} squeeze each fixed
$w_v(M)$ to $x(M)$ along the ultrafilter, so no sequence
stays a fixed distance away. Taking $V_0=x$, $V_{v,\epsilon}=w_v$
proves Theorem~\ref{manyvol}.

\section{Lattices, a common centre and local lengths}\label{lengths}
\sectionopening{In this section, we build lattices and their volumes from the volumes of Theorem~\ref{manyvol}, obtained under \eqref{twopublic}, construct a common centre, and differentiate local lengths to prove Theorem~\ref{lengththm}.}
Keep the data and volumes of Theorem~\ref{manyvol}.
Let $\omega$ denote a place with its parameter, or the
trivial place, and $O,O',V$ the associated
orders and volume. We distinguish throughout the
ring $\mathcal L$, the algebra $\mathcal B_0$ of elements of
$\Gamma_I^0$ and the subring $O'$ of allowed column operations.

\subsection{Presentations and exactness}\label{fullrelations}
\sectionopening{In this subsection, we define lattices by full presentations and their volumes $v_\omega$ by \eqref{latvolume}, and prove in Lemma~\ref{latexa} that they satisfy the exactness identity \eqref{latticeexact}.}
For a left $\mathcal L$-module $W$ and an
$O'$-stable additive subgroup $U\subset W$ put
\[
       X(P,Q)=\{Pz:z\in U^b,\ Qz=0\}\subset W^d ,
\]
with $P$ ($d$ rows) and $Q$ having $b$ columns over
$\mathcal L$; equalities and inclusions are tested on
all pairs $W,U$. A subgroup expression is \emph{thick}
if it contains $t^eU^d$ for some $e\ge0$ independent of
the test pair. $CU^b$ is thick iff $C$ is full: ``if''
by clearing the right inverse with one positive shift;
``only if'' with $W=\mathcal L$, $U=O'$, lifting the shifted
coordinate vectors and dividing the columns by $t^e$ to get
a right inverse over $\mathcal B_0$.

$X(P,Q)$ is a \emph{lattice} if $C=\binom P Q$
is full, equivalently both $X(P,Q)$ and $X(Q,P)$ are thick
(lift the two sets of coordinates independently and add);
then $Q$ is full. Define
\begin{equation}\label{latvolume}
         v_\omega(X(P,Q))= V(C)-V(Q).
\end{equation}

\begin{lemma}\label{latexa}
The value in \eqref{latvolume} is well defined and
nondecreasing under inclusion. Products add volumes.
For lattices $X,Y$ and a matrix $f$ over $\mathcal B_0$
of compatible dimensions, both $K=X\cap f^{-1}Y$ and
$fX+Y$ are lattices and
\begin{equation}\label{latticeexact}
      v_\omega(K)+v_\omega(fX+Y)=v_\omega(X)+v_\omega(Y).
\end{equation}
In particular $v_\omega$ is modular for sum and
intersection. In $d$ coordinates $T_aX=t^aX$ has
$v_\omega(T_aX)=v_\omega(X)-da$, and $T_aX\subset X$ for $a\ge0$.
\end{lemma}
\begin{proof}
A row shear with arbitrary off-diagonal block $F$ over
$\mathcal L$ preserves volume if both ends are full:
multiply the affected output rows by $t^e$ with $t^eF$
over $O$, so the shear and its inverse are allowed on the
scaled matrices, and subtract the equal shift costs by
\eqref{volrows}. An invertible column shear over $O'$
preserves volume and fullness.

Let $X(P,Q)\subset X(P',Q')$ with $C,C'$
full. Let $W$ be the free left module on the $b$ input
symbols modulo the rows of $Q$ and $U$ the $O'$-span of
the symbol classes; the vector of classes is an allowed
input annihilated by $Q$, and a lift through $P',Q'$ gives
\[
          \binom P0=C'A+FQ,\qquad
          A\text{ over }O',\quad F\text{ over }\mathcal L,
\]
the entries of $A$ expressing the new input in the
generators of $U$, the output differences being left
combinations of the relations. The matrix
\[
           B=\begin{pmatrix} P'&P\\ Q'&0\\0&Q\end{pmatrix}
\]
is full: lift the last group of coordinates by
columns lifting through $Q$ with $P=0$, and
the first two groups through $C'$, over $\mathcal B_0$
by fullness. From $\operatorname{diag}(C',Q)$ the column
shear $A$, then the row shear $F$, give $B$, so
$V(B)=V(C')+V(Q)$. Permuting the two column blocks and
the last two row groups gives an upper triangular
matrix with diagonal $C,Q'$, so
$V(B)\ge V(C)+V(Q')$. This is monotonicity, and
in particular independence of presentation.

For \eqref{latticeexact} let $X=X(P,Q)$ and $Y=X(P',Q')$.
The equations for $K$, with output $Pz$, are
\[
       fPz+P'z'=0,\qquad Qz=0,\qquad Q'z'=0.
\]
The output cut is thick since a positive shift clears
$f$ into $O'$ and $X,Y$ are thick. For the complementary
cut choose $z$ with prescribed shifted $Qz$ and $Pz=0$,
then $z'$ giving the other two shifted values by fullness
of $C'$; so the stack is full. The equations alone, with
the first as output, present $fX+Y$. Subtracting $f$ times
the output row block from the first equation of the full
stack gives, up to permutations, $C\oplus C'$.
Adding the two instances of \eqref{latvolume}, the volume
of the equations cancels, giving \eqref{latticeexact}.
Products: block sums of presentations.
Translations: multiply only the output by $t^a$.
$T_aX\subset X$ for $a\ge0$ since $t^a$
commutes with the coefficients and preserves $U$.
\end{proof}

The same presentation shows $fX+Y$ is a lattice even for
$f$ over $\mathcal L$: the complementary cut is
thick by lifting the $Q$-coordinates with $Pz=0$ and the
$Q'$-coordinates with $P'z'=0$, and the output contains
$Y$. If $f$ is square over $O$ and $fX$ is a
lattice by the presentation $(fP,Q)$, then
$v_\omega(fX)\le v_\omega(X)$ (apply $f$
to the output rows). So elements of $\Gamma_I$ preserving fullness in both
directions act isometrically on the resulting expressions;
this is used only for pairs of presentations whose
fullness has been verified.

\subsection{Short lattices and the cube}\label{shortlat}
\sectionopening{In this subsection, we form short lattices, common to all places, verify \eqref{volcube} with $C=e$ so that Theorem~\ref{viewcube} applies, and construct the approximations $M_j$ to the centre in \eqref{centerseq}.}
Use simultaneous presentations by short matrices; for
these \eqref{latvolume} is independent of $\omega$. Sums, intersections, products and
translations keep short presentations by the
proof of Lemma~\ref{latexa}. In one coordinate take the
quotient of the short \emph{presentations} by zero volume
distance as in Section~\ref{firstvariation}. The join and
meet formulas and \eqref{volshort} give the same distance
at every place, even if equality of the subgroups
depends on the local coefficient ring, so the quotient
and its completion are common to the places, and all
lattice and translation assertions there apply.

For $e\ge0$ form the short lattices
\[
          H_Z(e)=s_Z U+t^e U,\qquad
          g_Z(a)=V_0([1,t^a s_Z]).
\]
The term $t^eU$ gives fullness of $H_Z(e)$ (none is
needed for $s_ZU$). Left multiplication of the row by $s_Z$
and column permutation give $v(H_Z(e))=g_Z(e)$, both rows
being full. As $g_Z(e)\downarrow0$ by \eqref{volintegral},
$H_Z(e)$ decreases in volume distance to
$A_Z$ with $v(A_Z)=0$.
For $a\in\R$ the join of $T_aH_Z(e)$ and $H_W(e)$
has the volume of the row
\[
           [1,t^a s_{Z\triangle W},t^{e+a}s_W,t^e s_W]
\]
(multiply by $s_W$), which lies in
$[g_{Z\triangle W}(a),\,
g_{Z\triangle W}(a)+g_W(e+a)+g_W(e)]$ by modularity
for the two-column rows with a common unit
column. $e\to\infty$ gives \eqref{volcube}
with $C=\exp(1)$ and $D$ of \eqref{volintegral}.
A diagonal permutation $(g,g)$ and its inverse lie
in every $O'$, so preserve $U$; left multiplication
by them preserves fullness, hence volume, and conjugation
acts on the exchanges as required in
Section~\ref{cornerflags}. So Theorem~\ref{viewcube}
applies on the short lattices with the same volume at
every place.

Let $M$ be the midpoint of $A_\varnothing,A_I$ in
Lemma~\ref{volmid}; it has short representatives invariant
under all diagonal permutations. Enumerate
$\Q=\{a_1=0,a_2,\ldots\}$ and take $e_j\ge j$
with $g_Z(e_j)\le(j+1)^{-2}$ for all $Z$, and put
\begin{equation}\label{centerseq}
 M_j=\bigvee_{\nu\le j}
   \big(T_{a_\nu}H_\varnothing(e_j)
               \cap T_{-a_\nu}H_I(e_j)\big).
\end{equation}
These are invariant since exchanging the two entire
blocks commutes with $(g,g)$. Replacing
the two endpoints in this finite join costs
$\le2j/(j+1)^2$ by contraction, and the joins with the true
endpoints converge to $M$, rational translations
being dense and the increasing finite joins having bounded
volume as in the proof of Lemma~\ref{volmid}. If
$c\in\mathcal A$ and $\epsilon b_v(c)\le a$, then $t^a c$
preserves $U$ and commutes with every element of $\Gamma_I$, hence preserves
all $H_Z(e)$, their translates, and $M_j$; at zero this
holds for all $c$ and $a\ge0$.

\subsection{Lengths before taking the derivative}\label{lambdas}
\sectionopening{In this subsection, we define the lengths $\lambda_\omega(f;X)$ as limits of volume differences, compare them across places in \eqref{lenmean}, and prove the subadditivity \eqref{lensub} and convexity in shifts.}
Labels are the elements $X\le M$ of the completed
short lattice. For each label take simultaneous short
representatives $X_j$ converging in volume distance,
intersected with $M_j$ so that $X_j\subset M_j$ at every
place, the limit unchanged; the top label has $X_j=M_j$.
A list of labels denotes the product of the inputs.
For $f$ over $\mathcal B_0$ with that many columns and
$d$ rows put
\[
 \lambda_\omega(f;X)
   =\lim_j\left(v_\omega(fX_j+M_j^d)-v_\omega(M_j^d)\right).
\]
($X_j$ denoting the product over the label list). For
general lattices $X,Y$ as input and target, before the
limit, write
\begin{equation}\label{lenkept}
 L(f;X,Y)=v_\omega(fX+Y)-v_\omega(Y)
         =v_\omega(X)-v_\omega(K_f),\qquad
           K_f=X\cap f^{-1}Y,
\end{equation}
the second equality by \eqref{latticeexact}.
By the two descriptions, enlarging $X$ increases $L$ by at
most the increase of $v_\omega(X)$; enlarging
$Y$ decreases $L$ by at most the increase of $v_\omega(Y)$.
Comparing through common joins, the change is at most
the sum of the two volume distances, and product distances
add by Lemma~\ref{latexa}. Hence the limit exists and is
independent of representatives, uniformly in the place
and in $f$ for fixed dimensions.

At each finite step the length is one full matrix volume
minus a sum of short matrix volumes: for
$X=X(P,Q),Y=X(P',Q')$ the first term of \eqref{lenkept}
uses the stack with rows
$(fP,P'),(Q,0),(0,Q')$, and only its output rows
involve $f$. By \eqref{volmean}--\eqref{volshort}
and uniform convergence,
\begin{align}
 |\mathcal P|\lambda_0(f;X)&\le
                \sum_v\lambda_{v,\epsilon}(f;X),\notag\\
 \lim_{\epsilon\downarrow0}\lambda_{v,\epsilon}(f;X)
                       &=\lambda_0(f;X) \qquad (f\ \text{fixed}).
                                      \label{lenmean}
\end{align}

Three more consequences of \eqref{lenkept}. Write $[f;g]$
for the stack (common inputs, product of copies of the same
target); its kept subgroup is $K_{[f;g]}=K_f\cap K_g$.
Hence
\begin{equation}\label{lensub}
      L([f;g;n])+L(n)\le L([f;n])+L([g;n]),
\end{equation}
since $K_{[f;n]}\vee K_{[g;n]}\subset K_n$ and
$K_{[f;n]}\cap K_{[g;n]}=K_{[f;g;n]}$.
If $A$ over $\mathcal B_0$ maps $X'$ into $X$,
\begin{equation}\label{lenright}
     L([fA;nA];X')-L(nA;X')
                      \le L([f;n];X)-L(n;X).
\end{equation}
Apply \eqref{latticeexact} to $A\colon K_{nA}\to$ the
ambient group of $K_{[f;n]}$: the preimage
cut is $K_{[fA;nA]}$ and $AK_{nA}+K_{[f;n]}\subset K_n$
(no injectivity of $A$ needed).

Finally $b\mapsto L(t^{-b}f;X,Y)$ is convex, nondecreasing
and Lipschitz with constant the number of output rows.
With $S_b=fX+T_bY$ use the first
expression in \eqref{lenkept}, $L(t^{-b}f;X,Y)=v_\omega(S_b)-v_\omega(Y)+d'b$
($d'$ output rows): for $c\ge b$, $u\ge0$, apply
\eqref{latticeexact} to $t^{c-b}\colon S_b\to$ the ambient group
of $S_{c+u}$; the sum is $t^{c-b}S_b+S_{c+u}=S_c$ and the
preimage cut contains $S_{b+u}$, so
\[
      v_\omega(S_b)-v_\omega(S_{b+u})
          \ge v_\omega(S_c)-v_\omega(S_{c+u}),
\]
i.e.\ increments of $L$ increase. Replacing $Y$ by
$T_bY$ in \eqref{lenkept} gives the Lipschitz
bound via the variation of target volume; continuity and
midpoint convexity give convexity. These properties
pass to the limits defining $\lambda_\omega$.

\subsection{Differentiation and the rank of an image}\label{locderiv}
\sectionopening{In this subsection, we differentiate the lengths along $h=1/k$ to define $\ell_v$ and $\ell_0$ in \eqref{loclength}, and prove their properties, including the defect inequality \eqref{defect}, in Theorem~\ref{lengththm}.}
Set $\mathcal R=\mathcal A[\operatorname{Sym}(\Omega_I)]$,
each permutation acting as the diagonal
permutation of the two blocks, and let $\mathcal R[\R]$
be the algebra of finite real shifts in a separate formal
variable $z$. Define $\Theta_h$ by the diagonal map on
constants and $\Theta_h(z^a)=t^{ha}$. At $v$
let $\mathcal D_v$ consist of sums of $z^acg$ with
$b_v(c)\le a$, $g\in\operatorname{Sym}(\Omega_I)$ acting diagonally;
at zero require $a\ge0$. These are subrings, every
finite matrix clears into each by a positive
shift, and at $\epsilon=h$ every entry of
$\Theta_h(\mathcal D_v)$ preserves $M_j$ by
\eqref{centerseq}; likewise at zero.

Along $h=1/k$ with $k\to\infty$ take a common free
ultralimit and define for matrices $F$ over $\mathcal R[\R]$
\begin{equation}\label{loclength}
  \ell_v(F;X)=\lim_{\mathcal U}\frac{\lambda_{v,h}
                  (\Theta_h F;X)}{h},\qquad
  \ell_0(F;X)=\lim_{\mathcal U}\frac{\lambda_0
                  (\Theta_h F;X)}{h}.
\end{equation}
These are finite: for $c\ge0$ with $z^cF$ over the
relevant order, the kept subgroup for $\Theta_hF$ contains
$t^{hc}X_j$, so the quotient in \eqref{loclength} lies in
$[0,c\cdot\#\text{columns}]$. The subscript
$v$ denotes an ordinary place; zero is indicated separately.

\begin{theorem}\label{lengththm}
For the common label system just defined, the lengths
\eqref{loclength} are nonnegative, satisfy \eqref{lensub}
and do not increase under left multiplication over the
respective $\mathcal D$. They satisfy \eqref{lenright}
if each nonzero entry of $A$ is a shift $z^a$, $a\ge0$,
between equal labels. Moreover
\begin{equation}\label{defect}
        \sum_{v\in\mathcal P}(\ell_0(F;X)-\ell_v(F;X))
                                      \le0.
\end{equation}
For constant $f$ over $\mathcal R$ put
$\rho(f;X)=\ell_0(z^{-1}f;X)$, the limiting rank
of the image of the labeled inputs in the central layer.
For $b\ge0$,
\begin{align}
 \ell_0(z^{-b}f;X)&=b\rho(f;X),\label{lengthlinear}\\
 b\rho(f;X)-\!\!\sum_{w\ne v}\ell_w(f;X)
        &\le\ell_v(z^{-b}f;X)
                    \le b\rho(f;X)+\ell_v(f;X).\label{lengthslope}
\end{align}
In particular $\ell_v(z^{-b}f;X)/b$ tends to $\rho(f;X)$
as $b\to\infty$, and for $f=1$ equality holds in
\eqref{lengthlinear} at every place.
\end{theorem}
\begin{proof}
Left rule: the kept subgroup can only
increase under a multiplier preserving the target product.
Right rule: use the same representative for each
occurrence of a label; positive shifts preserve it, so
\eqref{lenright} applies. Submodularity and \eqref{defect}
pass to the limits by \eqref{lensub} and the first
assertion of \eqref{lenmean} with $\epsilon=h$.

At zero $f$ maps the product of centres into the product
of centres, so $\lambda_0(f;X)=0$. The convex function
$b\mapsto\lambda_0(t^{-b}f;X)$ has finite right derivative
at $0$ (Lipschitz bound), equal to $\rho(f;X)$
by definition; rescaling difference quotients by
fixed $b>0$ proves \eqref{lengthlinear}.

Rank interpretation: for fixed $j,h$, at zero take
\[
                       M_j/t^h M_j,
\]
on each test pair, or as one module via the product of
the test pairs $(W,U)$, where $W$ is the quotient of the free
module on finitely many generators by a left submodule and
$U$ is the $O'$-span of the generator classes. These
form a set, products commute with the finite systems of
equations and existential choices in the presentations,
and they test every required inclusion by the free-module
argument of Lemma~\ref{latexa}. The quotient is an
$\mathcal R$-module by invariance of the centre. For a
subgroup of its $d$th power with lattice lift $L$ put
\[
             \frac{v_0(L)-v_0((t^hM_j)^d)}{h}.
\]
The one-coordinate top has rank $1$. Sums and intersections
lift to sums and intersections above the common lower
endpoint. For constant $f$ with $d'$ output rows the lifts
of kernel on $L$ and image are $L\cap f^{-1}(t^hM_j)^{d'}$
and $fL+(t^hM_j)^{d'}$, lattices by Lemma~\ref{latexa},
whose exactness identity gives rank-nullity after
subtracting endpoint volumes. The lift of a projected label
is $X_j+t^hM_j$, so the rank of the image of a product of
projected labels is
\[
   \frac{v_0(fX_j+(t^hM_j)^{d'})-v_0((t^hM_j)^{d'})}{h}
      =\frac{L(t^{-h}f;X_j,M_j^{d'})}{h}.
\]
The representative limit, then the
ultralimit in $h$, proves the interpretation. In particular
the one-coordinate projection agrees with
\eqref{layerformula} for labels below the centre; at
fixed $h$ this also follows by continuity of sum and
intersection in the volume distance, so all finite
lattice diagrams of these projections have the ranks
used in Theorem~\ref{viewcube} with that choice of limit
(a subsequence realizing the ultralimit for the
countably many expressions: increasing indices within
$1/n$ of the first $n$ specified limits).
For real $t$ the projected label $T_tA_Z\cap M$
is the left limit of the rational steps: it is
bounded above by those at smaller rational levels and
has their limiting rank by left continuity of the
derivative in \eqref{layerformula}.

For \eqref{lengthslope} fix $b,\delta>0$.
For $hb<\delta$ convexity at the place with
parameter $h$ gives, labels omitted,
\[
   \frac{\lambda_{v,h}(t^{-hb}f)-\lambda_{v,h}(f)}{h}
       \le b\,\frac{\lambda_{v,h}(t^{-\delta}f)
                         -\lambda_{v,h}(f)}{\delta}.
\]
As $f,t^{-\delta}f$ on the right are fixed, the second
assertion of \eqref{lenmean} and then
$\delta\downarrow0$ give the upper bound in
\eqref{lengthslope}. The lower bound follows by subtracting
the upper bounds at all other places in \eqref{defect} for
$z^{-b}f$ and using \eqref{lengthlinear}. For $f=1$,
$\ell_v(1;X)=0$ at all places since all labels lie
below the centre. This proves the theorem.
\end{proof}

\section{From local lengths to an arithmetic degree}\label{finheight}
\sectionopening{In this section, we combine local weight functions, built from the lengths of Theorem~\ref{lengththm} (hence under \eqref{twopublic}), with a height into a degree $d_a$ of presented subspaces, and prove the splitting inequality \eqref{degreesplit} of Theorem~\ref{degfinite}.}
We construct a degree at the fixed finite set of sites
and places, using the method of
\emph{constantterm} \cite{CT}: conditioning lengths on equations,
stretching the graph of a map, and averaging translates
of the resulting defect. The construction is needed
since an arbitrary limit of ordinary dimensions
would not justify these operations.

\subsection{Subspaces in the central layer}
\sectionopening{In this subsection, we define presented subspaces of the central layer, with a modular rank satisfying \eqref{rnlim}, introduce weights and the bound \eqref{boundmatrix}, and state Theorem~\ref{degfinite}.}
At each $(h,j)$ consider the subgroups of powers
of the module of Section~\ref{locderiv} with lattice
lifts, and their ranks. A \emph{subspace} here is a
family of such subgroups, ranks measured by a common
iterated ultralimit, first in $j$, then $h\downarrow0$,
families at zero rank distance identified. At fixed $h$
the first limit extends the limits used for \eqref{loclength}.
For constant $f$ over $\mathcal R$ take
images and inverse images, the latter intersected with the
top lattice (allowed by Lemma~\ref{latexa}). These pass
to the identification: for $Y\subset Z$ the image rank
increases by $\le rZ-rY$ by rank-nullity; for inverse
images the change is the rank change after intersecting
with the image of the whole domain, again $\le rZ-rY$;
compare arbitrary pairs through the common join. In the
limit order is $Y\cap Z=Y$, and all exact identities of
these operations survive. In particular $r$ is modular
and
\begin{equation}\label{rnlim}
                 r(Y\cap\ker f)+r(fY)=rY .
\end{equation}
Here $f$ acts additively by left matrix
action; commutativity of $\mathcal R$ is not needed.

Products of projected labels are \emph{label products}.
Let $C$ be a finite product of projected labels, possibly
with the entire one-coordinate space as a factor.
A subspace is \emph{presented} if
\begin{equation}\label{formsub}
                  Y=p(C\cap\ker g)
\end{equation}
with constant (shift-free) $p,g$ over $\mathcal R$.
Presented subspaces are closed under products, images
and cutting by kernels (juxtapose presentations,
multiply $p$, adjoin equations), under sums and
intersections (sum map, or the two projections with
equal values), and under inverse images (same construction
with a top domain). By Theorem~\ref{lengththm},
$r(fC)=\rho(f;C)$ for every label product.

For $v\in\mathcal P$ choose weights
$a_v=(a_{v,i})$, $a_{v,i}\in\R$ (negative allowed), on the ambient coordinates,
$a=(a_v)_v$. A constant $f$ from weights $a$
to weights $b$ satisfies the bounds if
\begin{equation}\label{boundmatrix}
        z^{b_{v,j}-a_{v,i}}f_{ji}\in\mathcal D_v
                      \qquad\text{for all }v,j,i.
\end{equation}

\begin{theorem}\label{degfinite}
There is an additive nonnegative height $H$ of presented
subspaces, zero on label products. For each $v$ there
are local functions $\delta_{v,a_v}(Y)$, additive under
products with concatenated weights, zero at zero weights,
nondecreasing in the weights and satisfying
\[
     \delta_{v,a_v+t}(Y)=\delta_{v,a_v}(Y)+t\,rY.
\]
The degree
\[
              d_a(Y)=\sum_v\delta_{v,a_v}(Y)-H(Y)
\]
is invariant under simultaneous permutation of coordinates
and weights. Under \eqref{boundmatrix} it satisfies
\begin{equation}\label{degreesplit}
         d_a(Y)\le d_a(Y\cap\ker f)+d_b(fY).
\end{equation}
In particular $d_0\le0$, with equality on the label
products, and for the graph of any bounded operator
from the entire space with weights zero to weights $b$,
\[
                  d_{(0,b)}(\operatorname{graph} f)=0 .
\]
\end{theorem}

\subsection{Conditioning on equations}\label{condrows}
\sectionopening{In this subsection, we define, at one place, the conditioned lengths $c_C(M\mid N)$ and their saturations $s_C(M\mid N)$, prove the chain rule \eqref{chain}, and compute the conditioned lengths $G_\phi$ of a presentation on shifted rows in Lemma~\ref{cutvalue}.}
Fix one place, possibly zero, suppressed from
the notation, with order $\mathcal D$. Rows lie
in $\mathcal R[\R]$ (Section~\ref{locderiv}).
For finite lists of rows with common columns
write $\cup$ for stacking, $M\preceq N$ if
each row of $M$ lies in the left $\mathcal D$-span of $N$,
$[M]$ for the left $\mathcal R[\R]$-span, and
$U_bM=z^{-b}M$. If $[M]\subset[N]$, then $M\preceq U_bN$
for all $b\gg1$ (clear the finitely many coefficients).
Repeating and reordering rows does not change
length, by the left multiplication rule.

For a label product $C$ put
\begin{align}
 c_C(M\mid N)&=\ell(M\cup N;C)-\ell(N;C),\notag\\
 s_C(M\mid N)&=\lim_{b\to\infty}c_C(U_bM\mid U_bN).
                                      \label{saturate}
\end{align}
The limit exists in $[0,\infty]$ by monotonicity, using
\eqref{lenright} for $z^{b-a}1$ when $b\ge a$.
Both functions $G=c_C,s_C$ obey
\begin{align}
 G(M\mid N)&=0\quad(M\preceq N),\notag\\
 G(M\cup M'\mid N)&=G(M\mid N)+G(M'\mid N\cup M),\label{chain}\\
 G(M\mid N\cup N')&\le G(M\mid N),\notag
\end{align}
for $c_C$ by the left rule, telescoping
and \eqref{lensub}, and for $s_C$ by increasing limits.
Adding the larger list and using the first identity,
$G$ is monotone in the first argument and antitone in the
second under $\preceq$; for $N\preceq M\preceq K$,
$G(K\mid N)=G(M\mid N)+G(K\mid M)$.
\emph{Comparison:} if $G\le G'$ both satisfy \eqref{chain}
and $G(K\mid N)=G'(K\mid N)<\infty$, then
$G=G'$ at $(M\mid N)$ and $(K\mid N\cup M)$ for all
$M\preceq K$, since adding $M$ to $K$ changes neither
value and both chain summands can only increase.

$s_C$ is invariant under applying $U_b$ to both lists.
For constant $f$ and $e\ge0$,
\begin{equation}\label{satvalue}
                    s_C(U_e f\mid f)=e\,r(fC).
\end{equation}
For $e>0$ the increments $\ell(U_{b+e}f;C)-\ell(U_bf;C)$
increase with $b$, and along $b=ne$ their
averages tend to $e\,r(fC)$ by \eqref{lengthslope} and
\eqref{lengthlinear}, so this is their limit; $e=0$ is
immediate. For $[K]=[f]$ we claim
$s_C(U_eK\mid K)=e\,r(fC)$. To see this, choose $a,b\ge0$ with
$f\preceq U_a K\preceq U_b f$, and
split $s_C(U_{e+a}K\mid f)$ once at $U_aK$ and once
at $U_e f$; the term $s_C(U_aK\mid f)$ occurs on both
sides by shift invariance and is $\le b\,r(fC)<\infty$, so
it cancels. This \emph{equal-span argument} applies to any
shift-invariant $G$ satisfying \eqref{chain} with
$G(U_e f\mid f)=e r$ for all $e\ge0$.

Since $c_C\le s_C$ and $\ell(U_e1;C)=e\,rC$ at all
places, $c_C=s_C$ at $(U_e1\mid1)$. Given $M$, take $e$
with $M\preceq U_e1$; the comparison after \eqref{chain} gives
\begin{equation}\label{satone}
         s_C(M\mid1)=c_C(M\mid1)=\ell(M;C),
\end{equation}
adjoining rows of zero length costing nothing by
submodularity and nonnegativity. At zero the
comparison applies to $(U_e f\mid f)$ for \emph{any}
constant $f$, by \eqref{lengthlinear}, giving
\begin{equation}\label{satinterval}
 s_C(M\mid N)=c_C(M\mid N)
 \quad\text{if } f\preceq N,\quad [M],[N]\subset[f]
 \qquad\text{at zero}.
\end{equation}
(clear $M,N$ under a common $U_e f$, split first
at $N$, then at $N\cup M$).

For the presentation $\phi=(C,g,p)$ define
\begin{equation}\label{gauform}
     G_\phi(M\mid N)=
         \lim_{b\to\infty}s_C(Mp\mid Np\cup U_b g),
\end{equation}
a decreasing limit in $[0,\infty]$, invariant
under simultaneous shifts of $M,N$, satisfying
\eqref{chain} since both summands there have decreasing
limits. It conditions on all equations in
$[g]$, each finite list of them being
dominated by $U_bg$ for $b\gg1$.

\begin{lemma}\label{cutvalue}
For every presentation of $Y$ and every constant $f$,
\[
                 G_\phi(U_e f\mid f)=e\,r(fY)\qquad(e\ge0).
\]
\end{lemma}
\begin{proof}
Put $F=fp$. By \eqref{satvalue} for
$F\cup U_b g$, which spans $[F\cup g]$,
\begin{align*}
 e\, r((F\cup g)C)
 &=s_C(U_{b+e}g\mid F\cup U_b g)
       +s_C(U_e F\mid F\cup U_{b+e}g).
\end{align*}
The second term tends to $G_\phi(U_ef\mid f)$.
For the first let $A(b)=s_C(U_bg\mid F\cup g)$,
$b\ge0$. Then
\[
 \ell(U_bg;C)-\ell(F\cup g;C)\le A(b)\le b\,r(gC),
\]
by $s_C\ge c_C$ and \eqref{satvalue}, so
$A(b)/b\to r(gC)$. The increments $A(b+e)-A(b)$ equal
the first term and increase with $b$ (shift
both lists by $-b$ and use \eqref{chain}); for $e>0$
the averaging argument for \eqref{satvalue}
gives the limit $e\,r(gC)$. Subtract and project
$(F\cup g)C$ to the $g$ coordinates, with kernel
a copy of $F(C\cap\ker g)=fY$; \eqref{rnlim} gives
the assertion. For $e=0$ both sides vanish.
\end{proof}

\subsection{Removing dependence on the presentation}\label{intragauge}
\sectionopening{In this subsection, we take the supremum $G_Y$ over presentations of a subspace $Y$, compare presentations by \eqref{plainmaps}, and derive the functoriality \eqref{formfunctor} and the cut formula \eqref{gaugecut}.}
Use
\[
   G_Y(M\mid N)=\sup_{\phi:\ p(C\cap\ker g)\,\le\,Y}
                         G_\phi(M\mid N).
\]
(We do not assume that two presentations of the same
subspace give equal values.)

Let $\phi,\psi$ be presentations with data
$(C,g,p),(C',g',p')$, and $A,T,B$ matrices over the shift
algebra with
\[
                  p'A=Tp,\qquad g'A=Bg ,
\]
where each nonzero entry of $A$ is a nonnegative shift
between equal labels. Then
\begin{equation}\label{plainmaps}
       G_\phi(MT\mid NT)\le G_\psi(M\mid N).
\end{equation}
Indeed for fixed $b'$ the rows $U_{b'}g'A$ are dominated
by $U_b g$ for $b\gg1$; replacing the latter conditioning
rows by the former bounds \eqref{gauform} above by the
value on the pullbacks by $A$ of
$Mp'$ and $Np'\cup U_{b'}g'$. Apply \eqref{lenright}
in the limit defining $s_C$, then let $b'\to\infty$.
This proves \eqref{plainmaps}.

For two presentations into $Y$ take their product
and add the outputs; inserting each input with zeros
on the other side satisfies \eqref{plainmaps} with $T=1$,
and the image is still in $Y$. So the supremum is directed
upwards simultaneously at all pairs of lists, and
$G_Y$ satisfies \eqref{chain} and shift invariance. If
constant $f$ maps $Y$ into $Z$, replacing $p$ by $fp$
in the supremum gives
\begin{equation}\label{formfunctor}
            G_Y(Mf\mid Nf)\le G_Z(M\mid N).
\end{equation}
By Lemma~\ref{cutvalue}, for presented $Y$,
$G_Y(U_e f\mid f)=e\,r(fY)$, attained by any presentation
of $Y$. The equal-span argument gives
\begin{equation}\label{gaufull}
 G_Y(U_e N\mid N)=e\,rY\qquad([N]=[1],\ e\ge0),
\end{equation}
and likewise for $G_\phi$, $\phi$ a presentation
onto $Y$. As $[N]=[1]$ implies $M\preceq U_e N$ for some
$e\ge0$, the comparison after \eqref{chain} proves
\begin{equation}\label{intrinsic}
       G_Y(M\mid N)=G_\phi(M\mid N)<\infty
                        \qquad([N]=[1]).
\end{equation}
In particular $G_C(M\mid1)=\ell(M;C)$ for label
products by \eqref{satone}. Adjoining equations $fp$ to $g$ in
\eqref{gauform} gives
\begin{equation}\label{gaugecut}
 \lim_{b\to\infty}G_Y(M\mid N\cup U_b f)
       =G_{Y\cap\ker f}(M\mid N)\qquad([N]=[1]),
\end{equation}
since the two decreasing limits for the two sets of
equations equal the infimum over both parameters, taken
on the diagonal by monotonicity.

\subsection{Local weights and a stretched graph}\label{stretch}
\sectionopening{In this subsection, we define the local weights $\delta_a(Y)$, prove \eqref{weightnorm} and additivity on products, compare $Y$ with $(Y\cap\ker f)\oplus fY$ through a stretched graph in Lemma~\ref{graphlimit}, and deduce \eqref{locdet} and \eqref{loczero}.}
For a vector $a$ of weights at one place put
$D_a=\operatorname{diag}(z^{a_i})$ and
\[
                \delta_a(Y)=G_Y(1\mid D_a)-G_Y(D_a\mid1).
\]
For $a\le b$ coordinatewise, $D_b\preceq D_a$, and
\begin{equation}\label{weightdiff}
           \delta_b(Y)-\delta_a(Y)=G_Y(D_a\mid D_b).
\end{equation}
Indeed, $D_b\preceq D_a$ and \eqref{chain} give
\begin{align*}
 G_Y(D_a\mid1)&=G_Y(D_b\mid1)+G_Y(D_a\mid1\cup D_b),\\
 G_Y(D_a\mid D_b)+G_Y(1\mid D_a)
 &=G_Y(1\mid D_b)+G_Y(D_a\mid1\cup D_b).
\end{align*}
For the first identity adjoin $D_b$ to the numerator.
For the second expand $G_Y(1\cup D_a\mid D_b)$ in both orders.
Eliminating the common term works for weights of either sign.
So $\delta_a$ is nondecreasing, and
$\delta_{a+t}=\delta_a+t\,rY$ by \eqref{gaufull} for
$t\ge0$, then by subtraction for all $t$. Hence
\begin{equation}\label{weightnorm}
             |\delta_b(Y)-\delta_a(Y)|\le\|b-a\|_\infty rY .
\end{equation}
$\delta_a$ is additive under products; more generally, for
block diagonal $M,N$, $G_{Y\oplus Z}(M\mid N)$
is the sum of the values on the two blocks. Split the
numerator by blocks via \eqref{chain}; dropping all
opposite-block conditioning rows bounds each term by
the individual value (projection
in \eqref{formfunctor}); inserting the block
with zeros on the other side gives the reverse inequality,
the extra rows vanishing. The same two-sided use
of \eqref{formfunctor} gives invariance under permutation
of coordinates and weights.

Let $K_f=Y\cap\ker f$, $Z=fY$, and write
\[
                    A_B=\binom{1}{U_B f}.
\]
It involves a formal shift, so need not be a
constant operator in our subspace model; still,
for any lists on the two blocks and $B\ge0$,
\begin{equation}\label{graphtransfer}
         G_Y(MA_B\mid NA_B)\le G_{Y\oplus Z}(M\mid N).
\end{equation}
For a presentation $\phi$ of a subspace of $Y$ take
its product with its image presentation under $f$;
$x\mapsto (z^Bx,x)$ satisfies
\eqref{plainmaps} with $T=z^B A_B$, the duplicated
equations reading $(z^Bgx,gx)$. Remove $z^B$ by shift
invariance and take the supremum to get \eqref{graphtransfer}.

\begin{lemma}\label{graphlimit}
For every presented $Y$,
\[
   \lim_{B\to\infty}G_Y(MA_B\mid 1\cup U_B f)
                         =G_{K_f\oplus Z}(M\mid1).
\]
\end{lemma}
\begin{proof}
Let $1\preceq N$. For $0\le b\le B$ the rows
$U_b f$ lie in the order span of $NA_B$, so
\eqref{graphtransfer} with denominator $N\cup U_b(f,0)$ gives
\[
        G_Y(MA_B\mid NA_B)
       \le G_{Y\oplus Z}(M\mid N\cup U_b(f,0)).
\]
Letting $B\to\infty$, then $b\to\infty$,
\eqref{gaugecut} bounds the upper limit by
$G_{K_f\oplus Z}(M\mid N)$; $N=1$ gives ``$\le$''.
For ``$\ge$'' take $e\ge0$ with
$M\preceq U_e1$ and apply the upper limit bound to
$(U_e1\mid1\cup M)$. By \eqref{chain} the sum of this
complementary term and the first is exactly
$e\,rY$ on the left for every $B$, as $[A_B]$
is the full row space and \eqref{gaufull} applies,
and $e\,r(K_f\oplus Z)=e\,rY$ on the right
by \eqref{rnlim}. Subtract.
\end{proof}

At a place where $D_b f D_a^{-1}$ has entries in the order,
\begin{equation}\label{locdet}
 \limsup_{B\to\infty}\left(G_Y(U_Bf\mid1)-B\,rZ\right)
               \le\delta_a(K_f)+\delta_b(Z)-\delta_a(Y).
\end{equation}
Translate $a,b$ by a common constant to make all entries
$\le0$; the right side (by \eqref{rnlim}) and the bound
on $f$ are unchanged, and
$f\preceq D_b f\preceq D_a$. Splitting at $D_a$,
\begin{align*}
 G_Y(U_Bf\cup D_a\cup U_BD_b f\mid1)
   &\le G_Y(D_a\mid1)+G_Y(U_BD_b f\mid D_b f)\\
   &=-\delta_a(Y)+B\,rZ,
\end{align*}
using the equal-span argument for $[D_b f]=[f]$.
Splitting instead at $U_Bf$ and applying Lemma~\ref{graphlimit}
to $M=D_{(a,b)}$, the second term tends to
$-\delta_a(K_f)-\delta_b(Z)$ by product additivity,
proving \eqref{locdet}.

At the trivial place,
\begin{equation}\label{loczero}
                   G_Y(U_B f\mid1)=B\,rZ\qquad(B\ge0).
\end{equation}
Indeed $f\preceq1$ gives
$G_Y(U_B f\mid1)\le G_Y(U_B f\mid f)=B\,rZ$
by the supremum and Lemma~\ref{cutvalue}, even if
$[f]$ is not the whole row space. For ``$\ge$''
take a presentation onto $Y$, $F=fp$, and $u\ge0$; at zero
\begin{align*}
 s_C(U_B F\mid p\cup U_u g)
 &\ge c_C(U_B F\mid p\cup U_u g\cup F\cup g)\\
 &=c_C(U_B F\mid U_u g\cup F\cup g)
   =s_C(U_B F\mid U_u g\cup F),
\end{align*}
dropping $p$ of zero length, and using \eqref{satinterval}
with constant rows $F\cup g$, as $g\preceq U_ug$.
As $u\to\infty$ the last term tends to $B\,rZ$ by
Lemma~\ref{cutvalue}, proving \eqref{loczero}.

\subsection{Making the defect additive}\label{adddefect}
\sectionopening{In this subsection, we prove Theorem~\ref{degfinite} by bounding the defect $\Delta$ under kernels and images of constant maps, \eqref{defsplit} and \eqref{defbound}, and deducing the height and the degree inequality \eqref{degreesplit} from these bounds.}
\begin{proof}[Proof of Theorem~\ref{degfinite}]
Retain the place subscripts on the functions $G$.
Write $V_a(Y)=\sum_v\delta_{v,a_v}(Y)$ and put
\[
     \Delta(Y)=\sup_M\sum_{v\in\mathcal P}
        \big(G_{0,Y}(M\mid1)-G_{v,Y}(M\mid1)\big),
\]
over all finite lists $M$ on the given
coordinates, a priori in $[0,+\infty]$ ($M=1$);
$\Delta(C)=0$ on label products by \eqref{defect} and
\eqref{satone}; coordinate permutations preserve $\Delta$ by
\eqref{formfunctor}; and $\Delta(Y\oplus W)\ge\Delta(Y)$
using only rows on $Y$ and the block formula above.

For presented $Y,W$ and constant $f$ satisfying
\eqref{boundmatrix}, with $K_f=Y\cap\ker f$, $Z=fY$,
\begin{equation}\label{defsplit}
 \Delta(K_f\oplus Z\oplus W)\le
   \Delta(Y\oplus W)+V_a(K_f)+V_b(Z)-V_a(Y).
\end{equation}
First let $W=0$. Test $\Delta(Y)$ on
$U_B f\cup MA_B$, $M$ any list on the
two output blocks, and expand by \eqref{chain}. The terms
conditioned on $1\cup U_B f$ converge by
Lemma~\ref{graphlimit} to the defect at $M$ for
$K_f\oplus Z$; for the first terms use \eqref{loczero}
and subtract the upper bounds \eqref{locdet} at all
ordinary places. The terms $B\,rZ$ cancel; the
supremum over $M$ gives \eqref{defsplit}. In general apply this to $(f,0)$ on
$Y\oplus W$ with weights zero on $W$: the kernel is
$K_f\oplus W$ and the two contributions of $W$ cancel.

For each presented $Y=p(C\cap\ker g)$ there is a finite
$t_Y\ge0$ such that
\begin{equation}\label{defbound}
             \Delta(Y\oplus W)\le \Delta(C\oplus W)+t_Y
                       \qquad\text{for every }W .
\end{equation}
Apply \eqref{defsplit} to $g$ on $C$,
then to $p$ on $C\cap\ker g$, dropping unwanted
factors by monotonicity; for each map take zero source
weights and large constant target weights (finite
coefficient bounds), giving two fixed finite costs.
So $\Delta<\infty$ on presented subspaces.

Pass to the commutative monoid of presented subspaces
under product, modulo coordinate permutations, written
additively, and define
\[
               h(Y)=\sup_{C\text{ label product}}\Delta(Y+C).
\]
It is finite by \eqref{defbound}, vanishes on label
products, and, the zero-coordinate product being allowed,
$h(Y+C)=h(Y)$ for every label product $C$ by monotonicity
and closure under products. Moreover
\[
      0\le h(Y+W)-h(W)\le t_Y,
\]
and \eqref{defsplit} holds with $h$ in place of $\Delta$
(adjoin an arbitrary label product to $W$, then take the
supremum).

Averaging on the monoid: for finite $F$ and integer $m\ge1$
average a bounded $u$ at
$\sum_{X\in F}n_X X$ over $0\le n_X<m$, with multiplicities;
translation by $X\in F$ changes the average by
$\le2\sup|u|/m$ (telescope in $n_X$). A common
ultralimit along the pairs $(F,m)$, containing all tails
under inclusion and increasing $m$ (these have the finite
intersection property), gives a positive linear
functional $\mathfrak a$ on bounded real functions,
translation invariant, with $\mathfrak a(1)=1$.
No cancellation in the monoid is needed.

Now set
\[
               H(Y)=\mathfrak a_W\big(h(Y+W)-h(W)\big).
\]
Then $H\ge0$, $H=0$ on label products, and $H$ is
additive (split the increment for $Y+Z$ at $Z+W$ and use
translation invariance). Subtracting $h(W)$ in
\eqref{defsplit} for $h$ and applying $\mathfrak a$,
\[
       H(K_f)+H(Z)\le H(Y)+V_a(K_f)+V_b(Z)-V_a(Y),
\]
which is \eqref{degreesplit}. The zero subspace
in every ambient dimension has $H=0$, since the
label $T_1M$ projects to zero for $0<h\le1$ and products
of this label are allowed; its local weights vanish
by \eqref{weightnorm}. Finally apply
\eqref{degreesplit} to $x\mapsto(x,fx)$ on the whole
domain at zero weights and to the first projection of
its graph; both satisfy \eqref{boundmatrix} in these
directions and have zero kernels, so the two inequalities
give $d_{(0,b)}(\operatorname{graph} f)=0$.
\end{proof}

The construction gives a finite-site
degree inequality with the permutation action on the
same layer as the cube flags. It does not assert a tensor
law for two disjoint sets of sites, which would involve
the degree of subspaces subject to two independent sets
of linear conditions.

\section{Increasing the sets of sites and places}\label{infinite}
\sectionopening{In this section, we let the finite sets of sites and primes grow along an ultrafilter, keeping the degree built from the volumes obtained under \eqref{twopublic}, and construct the limiting lattices, operators, zero-height projections and initial action.}
 At this stage no assertion is made
about statistical independence on disjoint supports.

\subsection{The divisor convention and continuity}
\sectionopening{In this subsection, we fix the divisors on $\Sigma$, their finite-stage weights and the volumes $V_D$, and prove that $V_D$ is uniformly Lipschitz in the rank distance, \eqref{uniformlip}.}
Let $\Sigma=\{\infty\}\cup\{0\ne\pp\subset\mathcal O_K
\text{ prime}\}$. A \emph{divisor} is a finitely supported
$D\in\R^\Sigma$, ordered coordinatewise, with
$\deg D=\sum_{\Sigma}D_s$. Its finite-stage weights at $S$ are
\[
         a_\sigma(D)=D_\infty/[K:\Q]\quad
         (\sigma:K\hookrightarrow\C),\qquad
         a_{\pp}(D)=D_{\pp}\quad(\pp\in S),
\]
with sum $\deg_S D$. These linear functions
preserve coordinatewise minima, and $\deg_S D=\deg D$
if $\operatorname{supp}D\setminus\{\infty\}\subset S$.
For $D=(D_i)$ put
$V_D(Y)=\sum_v\delta_{v,(a_v(D_i))_i}(Y)$ and
$d_D(Y)=V_D(Y)-H(Y)$ at this stage; adding the constant
vector $E$ to $D$ adds $(\deg_S E)rY$ to both.

Uniform continuity in the \emph{subspace}:
for presented $X\le Y$ at a single place and weights
$0\le a_i\le B$,
\[
            0\le\delta_a(Y)-\delta_a(X)
                          \le B(rY-rX).
\]
Indeed $G_X\le G_Y$ by definition; apply this
to $(1\mid D_a)$ and to $(D_a\mid D_{B})$
(constant weight $B$, notation of
Section~\ref{stretch}), using \eqref{weightdiff}.
By translation, for $|a_i|\le B$ the absolute
difference is $\le B(rY-rX)$ (apply the
estimate to weights $a_i+B$ and bound $2B$).
Comparison through $X\vee Y$ gives
\begin{equation}\label{uniformlip}
        |V_D(X)-V_D(Y)|\le(\deg E)\,d_r(X,Y)
       \qquad(-E\le D_i\le E,\ E\ge0),
\end{equation}
where $d_r(X,Y)=r(X\vee Y)-r(X\cap Y)$.
Since $V_D(0)=0$ by \eqref{weightnorm}, $V_D$ is bounded
in each ambient dimension, even as $S$ varies.

An integer matrix $f$ is \emph{integral from $D$
to $E$} if $D_i\le E_j$ whenever $f_{ji}\ne0$.
Then \eqref{boundmatrix} and hence
\eqref{degreesplit} hold; at zero weights
\begin{equation}\label{splitheight}
            H(Y\cap\ker f)+H(fY)\le H(Y).
\end{equation}
So images and intersections with kernels under
integer maps preserve $H=0$, and so do products,
intersections and joins, by the presentation of
intersections and sums in Section~\ref{finheight}.

The diagonal line $\mathfrak d=\{(x,x)\}$ has height zero
and
\begin{equation}\label{diagvolume}
              V_{(D,E)}(\mathfrak d)=\deg_S(D\wedge E).
\end{equation}
Indeed for local weights $a,b$ on the two
coordinates give the input weight $a\wedge b$; the
diagonal map satisfies \eqref{boundmatrix}, giving
``$\ge$''. For ``$\le$'' use the weights at one place only,
zero elsewhere: each coordinate projection is integral to
its own weight, injective on the diagonal and onto, so the
two inequalities bound the value at that place by the
minimum. Sum over places.

\subsection{Closing the height inequalities}\label{closedheight}
\sectionopening{In this subsection, we take ultralimits over the stages to form the completed lattices $\mathcal X_d$, define the limiting height $H$, and prove the limiting degree inequality \eqref{closedexact}.}
Site labels are real numbers. Stages $l$ are pairs
$(I_l,S_l)$ of finite sets of sites and finite primes,
$|I_l|$ a power of four. Take an ultrafilter containing
every tail under inclusion; finite unions can be enlarged
to admissible sizes, so tails have the finite intersection
property, and $|I_l|\to\infty$ along it. In
Section~\ref{coefforders} fix $N_n=n!$ throughout,
coefficient indices being sequences indexed by $I_l$, and the
ring of all sequences with entries integral away from
$S_l$ and the given finite exponential bounds.
Theorems~\ref{manyvol}--\ref{degfinite} apply at every
stage, with a common $D$ in \eqref{volintegral}
(the $D$ in $V_D$ still denotes a list of divisors).
A \emph{sequence} is a family indexed by the stages,
limits taken along this ultrafilter.

In ambient dimension $d$ take sequences of
presented subspaces of bounded height (on a set in the
ultrafilter; replace the other entries by zero), quotient
by zero limiting rank distance, and complete; call the
result $\mathcal X_d$. Products, sums, meets, images
and preimages by integer matrices pass to the completion,
since each contracts rank distance in each
argument (Section~\ref{finheight}) and preserves
bounded height by \eqref{splitheight} and product
additivity; a preimage is a product with a top
space, the equation $fx=y$, and first projection.
All finite identities, inclusions, and
rank-nullity pass by continuity. $V_D$, defined by
ultralimits on sequences, extends
by \eqref{uniformlip} and satisfies the translation,
product and diagonal formulas, now with $\deg$.

A class need not determine the heights of its representing
sequences. In $\mathcal X_d\times\R$ take the closure
of the pairs $(Y,c)$ with a representing sequence $Y_l$,
$\lim_{\mathcal U}H_l(Y_l)\le c$; it is upward
closed in $c$, with $c\ge0$. Let
$H(Y)$ be the minimum of its fibre, or $+\infty$ if empty.
So the finite-height part is dense, sublevel sets are
closed, $H(\top)=H(0)=0$, and $H(Y\times Y')\le H(Y)+H(Y')$
by continuity of product and approximation of the
two pairs by representing sequences.

For every integer matrix $f$ integral from $D$ to $E$,
\begin{equation}\label{closedexact}
 H(Y\cap\ker f)+H(fY)\le H(Y)+
             V_D(Y\cap\ker f)+V_E(fY)-V_D(Y).
\end{equation}
Indeed for a representing pair with bound $c$
the ultralimits of the two output heights (bounded by
\eqref{splitheight}) are allowable bounds satisfying
\eqref{closedexact} with $c$ for $H(Y)$, by the finite-stage
inequality; approximate $(Y,H(Y))$, $H(Y)<\infty$, by such
pairs and use lower semicontinuity of the output heights and
continuity of the other terms. If $H(Y)=\infty$ there is
nothing to prove. In particular \eqref{splitheight}
holds in the limit. Projecting a product to its first factor,
the kernel is the second factor inserted with zeros,
of the same height (project back); this gives the reverse
product bound, hence additivity.
Finite-height subspaces are closed under the finite
operations above, and \eqref{closedexact}
is the limiting degree inequality on them.

\subsection{Operators and the factorial matrix ring}\label{operatorlimit}
\sectionopening{In this subsection, we show that bounded sequences of matrices act on the spaces $\mathcal X_d$ through their graphs, identify operators modulo images of rank zero, and introduce the factorial matrix ring $\mathfrak A$ with its two permutation actions.}
Let $f_l$ be matrices over $\mathcal R_l$ of fixed
external dimensions satisfying \eqref{boundmatrix} at all
large stages for a fixed pair of divisor lists $D,E$.
The graph has bounded height: with source weights $0$
and fixed $B_j\ge E_j-D_i$ for all $i$, it has degree zero
at $(0,B)$ by Theorem~\ref{degfinite}, so its height is
bounded by \eqref{uniformlip}. Images and preimages along
the sequence preserve bounded height (graph, finite
products, intersection, integer coordinate projections)
and induce continuous operations on $\mathcal X_d$ as
in Section~\ref{closedheight}. The graph is an element
of the completed lattice, of degree at $(0,B)$ $\ge0$ by
the height closure and $\le0$ by first projection. The
proof of \eqref{closedexact} works for $f_l$ at its
original weights $D,E$, the two output heights being
bounded on bounded input sequences. All this concerns
one fixed pair of divisor lists at a time.

One may work entirely with graphs. Two operators
are identified if their difference has image of limiting
rank zero: the intersection of their graphs has the rank
of the kernel of the difference (project to the domain),
so their rank distance is $2\,r(\operatorname{im}(f-g))$.
Addition, composition and the operations on subspaces
respect this identification: $r$ of the image of a sum is
at most the sum of the ranks, composition does not increase
the rank of either factor, and restricting to the
kernel of the difference loses at most its image rank
from any subspace, after which the two actions coincide,
bounding image and preimage distances by
twice the image rank of the difference. These facts hold
before the limit by \eqref{rnlim}. So exact
operator identities at all large stages
pass to identities of graphs; equivalently, composition
of graphs imposes equality of the
intermediate coordinates and projects them out, a
continuous operation on the lattices.

A one-coordinate operator with graph of degree zero
at $(0,B)$ and $\deg B<0$ vanishes: project the graph
onto the second coordinate; the kernel has volume zero at
$(0,B)$ and height $\ge0$, the image has degree
$\le(\text{rank})\cdot\deg B$ by common translation, so
\eqref{closedexact} forces image rank zero. Likewise at a
finite stage with $\deg_S B$.

Write $d=[K:\Q]$. For $x\in K$ put
\[
     |x|_\infty^*=\max_{\sigma}|\sigma(x)|^d,\qquad
     |x|_{\pp}^*=|x|_{\pp}.
\]
Let $\mathfrak A$ be the ring of sequences $A_n$ of
$n!$ by $n!$ matrices over $K$ with a finitely supported
divisor $B$ such that
\begin{equation}\label{factorialbound}
         |(A_n)_{ij}|_s^*\le \exp(B_s n!)
             \qquad(s\in\Sigma,\ n,i,j).
\end{equation}
$\mathfrak A$ is a ring: for products use the ultrametric
bound at finite places, and at infinity absorb the factor
$(n!)^d$ from the sum by $B_\infty\mapsto B_\infty+d$, as
$\log(n!)\le n!$; for sums likewise with $2^d$.
$D$ is an \emph{asymptotic bound} if
\[
  \limsup_n (n!)^{-1}\log\max_{i,j}|(A_n)_{ij}|_s^*
                                          \le D_s
                   \quad\text{for every }s .
\]

At each site $x$, $\mathfrak A$ acts on the
coefficient indices by $A_n$ on that letter
and the identity elsewhere; for a fixed sequence this
lies in the finite-stage coefficient ring once
$x\in I_l$ and $S_l\supset$ the finite support
in \eqref{factorialbound}, and we use zero at the other
stages. In the limit this is a unital ring
homomorphism, since the matrices of any given ring
identity are all available at all large stages; actions
at distinct sites commute. Every asymptotic bound $D$
gives degree zero on the graph at weights $(0,D)$ by the
scaling at embeddings and the preceding graph argument.
If two sequences eventually agree in $n$, their difference
has asymptotic bound $-1$ at infinity and $0$ elsewhere,
so the negative degree argument identifies their operators.
In particular for each $m\ge1$ the $m\times m$ matrix
units act at each site, the diagonal units summing to $1$:
for $n\ge m$ write the index set of size $n!$ as a product of sets of
$m$ and $n!/m$ elements and use the matrix units on the first
factor, zero for $n<m$; they have bound zero and
all their multiplication identities hold eventually.

There are two permutation actions: a permutation of
finitely many sites relabels the coefficient
indices and transports the ring actions; a permutation of
the binary vectors on a finite set acts by the diagonal
permutation on the two tensor factors of binary coordinates, fixing the other
binary coordinates.
Both have graphs of degree zero at zero weights, they
commute with each other, and permutations of binary vectors commute with
every coefficient action, since these identities hold on
finite sets containing all supports, hence in the limit.

\subsection{Realization by an abelian group}\label{realized}
\sectionopening{In this subsection, we prove in Lemma~\ref{genericgroup} that the spaces $\mathcal X_d$ can be realized by subgroups of the powers of one abelian group $W$, on which the operator graphs act as additive maps.}
The next argument uses elements of the spaces; a quotient
by zero rank distance alone does not give an underlying
abelian group, which we now construct.

\begin{lemma}\label{genericgroup}
The spaces $\mathcal X_d$ can be simultaneously represented
as specified subgroups of $W^d$ for one abelian group $W$.
The representation preserves and reflects inclusion and
respects finite products, intersections, sums, and images
and inverse images under integer matrices. A graph as in
Section~\ref{operatorlimit} then represents an actual
additive operator on $W$.
\end{lemma}
\begin{proof}
Finite identities for these operations valid on
subgroups pass to the spaces by the successive
quotients and completions; only such identities are used.
E.g.\ for $Y$ on two blocks, a subgroup $T$ and an integer
map $A$,
\begin{equation}\label{projidentity}
    \operatorname{pr}_1\big((T\times\top)
                      \cap(A\oplus1)^{-1}Y\big)
       =T\cap A^{-1}(\operatorname{pr}_1Y),
\end{equation}
by choosing a witness in the second block before the limits.

Construct a set of symbols with a joint subgroup $T_J$
for each finite set $J$ of symbols, such that
$\operatorname{pr}_{J'}T_J=T_{J'}$ for $J'\subset J$
(orders of coordinate sets fixed, permutations reindexing).
Start with a tuple of symbols for each $X\in\mathcal X_d$,
all $d$, assigned the subgroup $X$; use products on
unions of whole tuples and projections on their subsets.
For a tuple $u=A x_J$ of integer combinations of symbols
set $T(u)=AT_J$, independent of enlarging $J$.

Whenever $T(u)\le\operatorname{pr}_1 Y$ for some $Y$
on two blocks of matching sizes, adjoin a fresh
tuple $w$ in the second block with
$T(u,w)\le Y$: for finite $J'\supset J$ assign
to $(x_{J'},w)$
\[
             (T_{J'}\times\top)\cap
                       ((A\operatorname{pr}_J)\oplus1)^{-1}Y,
\]
whose projection to the old coordinates is $T_{J'}$
by \eqref{projidentity}. Enlarging $J'$ and projecting
back gives the same assignment, by
$P(X\cap P^{-1}Z)=PX\cap Z$ for a projection $P$
(valid before the limits). So marginalization defines the
extension on all finite subsets, without altering previous
assignments. In one round perform these extensions, in a
well-order, for every requirement on the old symbols,
taking unions at limit stages; after countably
many rounds each finite tuple has occurred and
every requirement has a witness.

Let $W$ be the free abelian group on the symbols modulo
$\{u:T(u)=0\}$, a subgroup since
$T(u,v)\le T(u)\times T(v)$ and addition and
negation are integer maps. $T(u)$ is unchanged on adding
a tuple of zero type: the joint subgroup is contained
in $T(u)\times0$ and projects onto $T(u)$, forcing equality
by $X\cap(\top\times0)=
\operatorname{pr}_1(X\cap(\top\times0))\times0$.
Represent $X$ by $\{u\in W^d:T(u)\le X\}$, an
additive subgroup by the same argument and
$\operatorname{sum}(X\times X)\le X$;
the original tuple for $X$ gives reflection of order.

Meets, products and inverse images agree by definition
and the adjunction $AX\le Y\iff X\le A^{-1}Y$, which follows
from monotonicity and the unconditional inclusions
$X\le A^{-1}AX$, $AA^{-1}Y\le Y$, passing to the rank
quotient and its completion. For an image use
$Y=\{(Ax,x):x\in X\}=\binom A1X$: if $T(u)\le AX$ the
witness rule gives $w$ with $T(u,w)\le Y$, so $w$ lies in
the represented $X$ and $u=Aw$. This gives images, hence
sums. Finally the first projection of a graph is full
with zero kernel on it; these subgroup identities are
preserved, so the graph is that of a unique additive map,
and graph composition and restriction give the claimed
actions.
\end{proof}

The proof applies to any subsequent rank limit
with the same finite operations. It does not claim that
every subgroup of $W^d$ belongs to $\mathcal X_d$.

\subsection{Projections with zero height}\label{arithcuts}
\sectionopening{In this subsection, we pass the cuts at the finite cubes of Theorem~\ref{viewcube} to the limit, obtaining complementary subspaces of height zero with their invariance properties, and record the strict bound \eqref{initfine}.}
Apply the construction at the finite cubes of
Theorem~\ref{viewcube} before any selection of independent
coordinates. For finitely supported real $u$ and $t\in\R$
take the closed cuts $q_u(t)$ and the complementary open
cuts $q_{-u}((-t)+)$ in every cube containing the support.
We show that their limits give complementary subspaces
$A(u,t),B(u,t)\in\mathcal X_1$ of height zero.

At a fixed stage a corner step is the projection of a
label below the centre (Section~\ref{locderiv}), with
representative the corresponding translate of $H_Z(e_j)$
intersected with $M_j$. The projected
label has height zero and is preserved by every matrix
coefficient acting on the coefficient tensor factor: at the
trivial place such a coefficient preserves $U$, commutes
with elements of $\Gamma_{I_l}$ and shifts, hence preserves
the representatives, their intersections and the lower
endpoint $t^h M_j$. Other representatives give the
same projected label, since for fixed $h$ the interval
rank error is $\le(\text{volume distance})/h$.
Finite joins and meets keep height zero by
\eqref{splitheight}, and this invariance.

By the construction in Lemmas~\ref{paircalculus}
and \ref{cornerextend}, every step of each $q_u$ and of
its complementary flag lies in the rank closure of such
finite expressions (for addition use the rounded
flags at continuity levels, then left limits; right limits
for complementary cuts are also rank limits).
So at stage $l$ approximate each required cut by
a presented zero-height subspace at rank distance
$<1/|I_l|$, in the rank completion of the
finite-stage spaces, in which finite
expressions in projected labels embed isometrically.
The limit in $l$ defines
$A(u,t),B(u,t)$ independently of the approximations.
Invariance passes through the approximations by the
contraction for images, and so do the rules for
permutations of binary vectors of Lemma~\ref{cornerextend}: simultaneous
relabeling of the coordinates transports the cuts, and a
permutation of binary vectors acting on a set where $u$ is constant preserves both
cuts. All complementary relations and splittings
\eqref{splitcut} pass to the limit, involving only finitely
many lattice operations. These cuts need not have the left
continuity of the original flags at an atom of a limiting
distribution; we keep the two specified members of each pair.

Let $E(u,t)$ be the projection onto $A(u,t)$ along
$B(u,t)$, an additive operator by
Lemma~\ref{genericgroup}, with graph the image of
$A(u,t)\times B(u,t)$ under $(a,b)\mapsto(a+b,a)$, of
height zero. The projections commute, each splitting
preserving both members of every other pair; they commute
with the coefficient actions and the permutations of
the coefficient indices by the invariance above;
conjugation by a permutation of binary vectors supported on a set of
constancy fixes $E(u,t)$; the complement is
$1-E(u,t)$.

For finitely many of these projections, every nonzero
simultaneous Boolean atom is realized by a real vector $x$,
a cut meaning $u\cdot x\ge t$ and a complementary
cut $u\cdot x<t$. For a pattern of $k$ cuts or
complements the simultaneous eigenspace is their
intersection, whose rank changes by $\le k/|I_l|$ under the
stage-$l$ approximations (contraction for intersections,
one argument at a time). So an atom of positive limiting
rank has positive rank for the actual cuts of some
finite cube, where \eqref{purelinear} applies. Hence, e.g.,
\begin{align}
   E(u,s)E(u,t)&=E(u,t)\qquad(s\le t),\notag\\
   E(u+v,s+t)E(u,s)E(v,t)&=E(u,s)E(v,t),\notag\\
   E(-u,-t)(1-E(u,t))&=1-E(u,t),\label{cutrel}\\
   E(cu,t)&=E(u,t/c)\qquad(c>0),\qquad E(0,t)=0
                                             \quad(t>0).\notag
\end{align}
These identities do not require exchanging
a limit with evaluation of a discontinuous tail.

Fix sites $a\ne b$ and let $K_4=3\exp(1)/D^2$,
$D>0$ the constant of \eqref{volintegral}.
The argument of \eqref{rankfine} in the initial cubes
gives
\[
 r A(e_a-e_b,1)\ge1/(32K_4),\qquad
 \sum_{k\ge0}\big(1-r(A(e_a,-k^{1/4})\cap A(-e_a,-k^{1/4}))\big)
                  \le K_4+1,
\]
since in the finite cube the sum is
$\mathbb E\lceil |X_{e_a}|^4\rceil$, bounded by
Lemma~\ref{balanced}; pass to the limit in each
finite partial sum first. With $c=1/(64K_4(K_4+1))$,
\begin{equation}\label{initfine}
  1-r A(e_a-e_b,1)+c\sum_{k\ge0}
       \big(1-r(A(e_a,-k^{1/4})\cap A(-e_a,-k^{1/4}))\big)
          \le 1-\frac1{64K_4},
\end{equation}
a strict margin in a family of tests involving
only ranks of kernels of operators and fixed positive
coefficients. The terms of the series are nonnegative;
this will matter.

\subsection{The initial action with supports}\label{initialaction}
\sectionopening{In this subsection, we define the ring of finitely supported operators on $W$ generated by $\mathfrak A$, the finitary permutations and the projections $E(u,t)$, extend the action to all site permutations, and record the place locality \eqref{placelocal}.}
On $W$ take the ring generated by the one-site actions
of $\mathfrak A$, the two kinds of finitary permutations
of Section~\ref{operatorlimit} and the $E(u,t)$,
$u$ finitely supported. Each expression has as
finite support the sites it uses; expressions
with disjoint supports commute, by the permutation
relations, coefficient invariance and commutation of
the projections. An element may have several supports,
one per expression giving it. The generators have graphs
of degree zero at $(0,B)$ for some divisor $B$ (for the
projections by zero height); sums and products have
finite-height graphs by the integer formulas for
composition and addition. We record the degree-zero
conditions on the generators, including all asymptotic
bounds of each matrix, and require only these.

For a transposition of two sites use the product of
the two relabeling permutations (coefficient
indices and binary coordinates); this gives an action
of the finitary site permutations, which with their
inverses act with bound zero on all coordinates, hence
preserve rank and degree at all weights by
\eqref{closedexact} in both directions.
Conjugation by such a permutation relabels the ring
expressions and their supports. Restrict
temporarily to the finite-height subspaces obtained from
operator graphs, zero and top by finite products,
intersections and integer images and inverse images, each
expression given the union of its supports.
A finitary permutation fixing that union pointwise
fixes the subspace, and every ring element on disjoint
sites preserves it by diagonal action on all
coordinates (on a graph by commutation, then through the
operations since the action commutes with integer matrices).

An arbitrary permutation of the sites acts on such
a subspace by any finitary extension of its restriction
to the given finite support; this is well defined, since
two extensions differ on the right by a permutation
fixing that support, and two expressions are compared
through a common extension on the union of supports.
Composition: transport the first support before the
second extension. All integer operations are equivariant.
This gives a system of subspaces with finite supports,
permutation-invariant degrees, and operators satisfying
\eqref{cutrel} and the strict estimate \eqref{initfine}.

For $f$ integral from $D$ to $E$ and $X,Z$ of finite
height,
\begin{equation}\label{fibredeg}
       d_D(X)+d_E(Z)\le
            d_D(X\cap f^{-1}Z)+d_E(fX+Z).
\end{equation}
Apply \eqref{closedexact} to $(x,z)\mapsto fx+z$ on
$X\oplus Z$ and project its kernel injectively onto
$X\cap f^{-1}Z$ by the first projection; for rank
equality holds by rank-nullity. If $D,E$ are supported
on disjoint sets of places, then for finite-height $X$
\begin{equation}\label{placelocal}
 d_{D+E+F}(X)+d_F(X)=d_{D+F}(X)+d_{E+F}(X).
\end{equation}
(place by place for the finite volume sums, then in the
limit for $V$; the height cancels).

\paperpart{Independence, slopes and rescaling}\label{part:slopes}
\section{Selecting a degree and independent ranks together}\label{jointselect}
\sectionopening{In this section, we start from the initial system of Section~\ref{initialaction}, which rests on \eqref{twopublic}, and select by one ordered optimization a closed system in which rank and degree are chosen together, proving Proposition~\ref{sharpselect}.}

The construction of \emph{constantterm} \cite{CT}, described here in
detail, varies rank and degree in a single optimization.
Two issues require care: conditioned
degrees need not be nonpositive at zero weights, and
the degree of a subspace need not be continuous in
rank distance.

\subsection{The systems to be compared}
\sectionopening{In this subsection, we define the systems over which the optimization runs: classes of subspaces with a rank and degrees of error $\eta$ as in \eqref{errorlaw}, a site permutation action with supports, and a representation of the fixed operator ring.}
Keep the ring of operators of Section~\ref{initialaction}
as an abstract ring with its specified finite supports,
relabeling action and specified graph bounds. Let
$\mathcal S=\R$ be the set of sites. A \emph{system}
consists of:
\begin{enumerate}
\item In every finite power of an abelian group, a class
of subgroups (\emph{subspaces}) containing zero and top and
closed under finite products, intersections, and integer
images and inverse images, with a rank $r\ge0$, strictly
increasing for proper inclusions, additive on products,
$r(\top)=1$ in one coordinate, satisfying
\eqref{rnlim} for integer matrices (hence modular: apply
the sum map to a product).
\item A subclass (subspaces of finite
degree) with the same closure properties and real
functions $d_D$, $D$ a list of divisors as in
Section~\ref{infinite}, with $d_D(0)=0$,
$d_0(\top)=0$ in one coordinate, the product law,
the common translation law, \eqref{fibredeg} for integral
integer matrices, and \eqref{placelocal}. The system has
\emph{error} $\le\eta$ ($\eta\ge0$) if
\begin{equation}\label{errorlaw}
                         d_0(X)\le\eta\,rX
\end{equation}
on its finite-degree subspaces. No completeness is
required in 1--2.
\item An action of all permutations of the sites on the
subspaces of all arities preserving the operations, rank,
the finite-degree subclass and all degrees. A
\emph{support} of $X$ is a countable set whose pointwise
stabilizer fixes $X$; every $X$ has one.
\item A unital representation of the fixed ring
by additive operators on the group, with graphs of
finite degree, the prescribed supports, and equivariant
relabeling; the specified graph bounds require degree
zero at the corresponding $(0,B)$. Each operator
on a finite support disjoint from a support of $X$ maps
$X$ into itself by diagonal action. The distinguished
operator of each transposition acts on subspaces
as the corresponding site permutation.
\end{enumerate}
Each ring element has a fixed graph, also when the
representation is not faithful. Equalities of these graphs,
including the representation laws, and the assertion that
an operator maps one subspace into another, are identities
of products, intersections and integer images and inverse
images, by graph composition.
The graph of an operator on the whole group has
degree $\le0$ at $(0,B)$ by first projection and
\eqref{fibredeg}, so the specified equalities amount
to lower bounds.

The finite expressions of Section~\ref{initialaction}
form a system with error zero. They satisfy the support
condition also for supports given by the stabilizer
criterion: an operator outside such a support can be moved
off the expression support by a permutation fixing
the given support; apply the preservation proved there
and move back.

For later use, write
\[
         V_D(X)=d_D(X)-d_0(X),\qquad
         b(D)=\deg\big(\bigvee_i |D_i|\big)
\]
(empty maximum $0$). In any system
$V_D$ is $b(D)$-Lipschitz on its domain: for $X\le Y$
and $D\le E$, \eqref{fibredeg} for the identity
from $D$ to $E$ applied to $Y,X$ gives
\[
           d_E(X)-d_D(X)\le d_E(Y)-d_D(Y);
\]
compare $D$ with the constant bounds
$\pm\bigvee_i |D_i|$, use translation, and compare
two arbitrary subspaces through their meet. In particular
\begin{equation}\label{degupper}
               d_D(X)\le (b(D)+\eta)rX .
\end{equation}
The same fibre inequality for the identity and equal
weights gives supermodularity of $d_D$.

Every injection of the sites acts on subspaces by extending
its restriction to a countable support to a permutation
(possible as $|\R\setminus\text{countable}|=|\R|$);
a common extension on the union of finitely many supports
gives independence of choices, functoriality and
preservation of the operations. Take
two injections with complementary images, write
$X^e,Z^o$ for the moved subspaces, and for $X\subset W^n$,
$Z\subset W^N$ put
\[
  X\boxtimes Z=\{(x_{ij}):\text{each column belongs to }X,
                           \ \text{each row belongs to }Z\}
\]
(only intersections and coordinate preimages), and
\begin{equation}\label{covariance}
        c_X(Z)=r(X^e\boxtimes Z^o)-rX\,rZ .
\end{equation}
This is symmetric, independent of the two disjoint
injections and of separate permutations of the supports
of either argument (any two placements
of two countable supports in disjoint sets are related
by one permutation, and exchanging coordinate
indices is an integer isomorphism), and continuous in
each argument (repetition in $N$ columns costs
$\le N$ times the rank distance; intersection
contracts it). If $X$ is an operator graph then
$c_X(Z)=0$ for all $Z$: the moved operator
preserves $Z^o$, and first projection identifies the
constrained graph with $Z^o$, the inverse map being
an operator graph; rank equality needs only the
integer projection with zero kernel and the given image.

\subsection{Closed limits for the optimization}\label{optcompact}
\sectionopening{In this subsection, we show that ultralimits of systems with errors tending to zero are complete systems, that attainable pairs form a closed set, and that the limiting system is closed.}
Take systems with errors $\to0$ along an ultrafilter
$\mathcal U$, along which, we may assume, an integer
parameter tends to infinity (adjoin such an index to any
directed family of finite requirements). In each arity
take families with a common countable support, identified
at zero ultralimit rank distance. The resulting spaces are
complete: from a Cauchy sequence take a subsequence with
successive distances $<2^{-k}$, representative families,
and a common countable support (union). At each index
take the largest initial segment, capped by the
integer parameter, on which the successive distances are
$<2^{-k}$ at that index too; its length
tends to infinity along $\mathcal U$, and its
last member gives a limit by summing the
geometric tail. Finite operations and ranks pass to
this quotient as before, and Lemma~\ref{genericgroup}
realizes it by actual subgroups.

The permutation action is inherited. The fixed ring
graphs have a common finite support for each ring element
and give a representation with all graph
identities. For the action off supports use first the
common countable support of a representative; for
another countable support in the limit, move a finite
set disjoint from it off the representative support
by a permutation fixing the other support, as in the
initial construction. So the support rules hold.

A pair $(X,c)$ is \emph{attainable} if $X$ has a
representative of finite-degree subspaces with a common
countable support whose degrees at zero satisfy, for all
$\delta>0$, $d_0>c-\delta$ on a set in $\mathcal U$.
Attainable pairs form a closed set: for a convergent
sequence of such pairs take one representative for each
and one for the limiting $X$, pass to a subsequence with
limiting distances and scalar errors $<1/k$, and at each
index choose, up to the same growing cap, the last $k$
with distance to the representative of $X$ below
$2/k$ and degree $\ge c-3/k$ (zero subspace if none).
These $k\to\infty$ along $\mathcal U$, as every fixed
threshold is met on a set in $\mathcal U$, and the
supports lie in one countable union.

$X$ has \emph{finite degree} if some such $c$ exists;
$d_0(X)$ is the greatest one, which exists by
closedness and \eqref{errorlaw}, and $d_0(X)\le0$.
For a representative attaining it the degrees at zero
converge to $d_0(X)$, since a higher ultralimit
would be attainable. By the Lipschitz estimate,
$V_D$ has a unique limit on finite-degree representatives
of $X$ for each $D$; $d_D$ is $d_0$ plus this value. So one
maximizing representative works for all $D$, and
the limit degree dominates every finite lower limit
on any representative. Superlevel sets of $d_0$, and by the
Lipschitz bound and the uniform rank bound those of each
$d_D$, are closed.

For \eqref{fibredeg} use maximizing representatives
of the inputs: the two output degrees are bounded above
by \eqref{degupper}, hence below along $\mathcal U$
by the fibre inequality, and so at zero by the Lipschitz
estimate; so both outputs have finite degree, and limits
give \eqref{fibredeg}. Target zero gives images and
kernel cuts. Products have degree $\ge$ the sum
(maximizing representatives of the factors) and $\le$
by first projection, zero insertion and projection back
identifying the kernel degree with the other factor's,
since an integral injection on a subspace
does not decrease degree by \eqref{fibredeg} with zero
target. Meets and inverse images follow by products,
kernel cuts and projections. Translation and
\eqref{placelocal} pass on one maximizing representative,
and permutations preserve the defining maxima (both
directions).

Each fixed ring graph has degrees at zero uniformly
bounded below: for generators by the
specified degree-zero bounds and the Lipschitz estimate,
for sums and products by the integer graph
formulas, products and the above lower
bound for fibre outputs of inputs with uniform
lower bounds. The prescribed bounds pass by dominance
of the limiting degrees and first projection, so this is
again a system. A system is \emph{closed}
if it is complete, has error zero, and
$\{X:d_0(X)\ge c\}$ is closed for each $c\in\R$.
The system just constructed is closed.

\subsection{The ordered maximizations}\label{ordered}
\sectionopening{In this subsection, we define the first score and the scores \eqref{merit} of recursively defined names, and select successively maximizing systems to prove Proposition~\ref{sharpselect}.}
First minimize the left side of \eqref{initfine} over
systems, the cuts interpreted in each representation as
images of the given idempotents: the loss at the first
test is the image rank of $1-E(e_a-e_b,1)$, and at the
$k$th window that of
$1-E(e_a,-k^{1/4})E(-e_a,-k^{1/4})$, the idempotents
commuting. The \emph{first score} is minus the weighted
sum of losses (so all choices are maximizations),
required finite. By \eqref{initfine} the initial
construction has first score $>-1$.

\emph{Expressions} of finite arity are built from zero,
operator graphs, intersections, inverse images by integer
matrices, site permutations, and additional subspaces called
\emph{names}; top is allowed via the zero map. A name $j$
prescribes an arity $n_j$, a divisor list $D_j$ of that length,
two earlier expressions $S_{j0},S_{j1}$, integer matrices
$p_{jb}$ from their arities to $n_j$, and scalars
$A_j\ge0$, $w_j\in\R$, $\beta_j>0$; all such choices are
included recursively, finitely many steps per expression.
Well-order the names refining the total number of
name occurrences in their defining trees, so each name
used in its two expressions precedes it. Reserve
countable supports: a fixed finite support for each graph,
unions at intersections, unchanged under inverse images,
transported under permutations; for a name, the union of
the two prescribed supports and an infinite countable
set of sites fresh relative to these two supports.
Different names can reuse sites: inject a competing
subspace's extra countable support into the fresh sites and
extend the partial bijection, fixing the two prescribed
supports, to a permutation (both complements have
cardinality $|\R|$); moving only the candidate for this
name by it preserves its score by equivariance and leaves
all earlier assignments unchanged.

In a system assign to each name $j$ a finite-degree
subspace $X_j$ on its reserved support, with score
\begin{equation}\label{merit}
 d_{D_j}(X_j)+A_j\sum_{b=0,1}r(S_{jb}\cap p_{jb}^{-1}X_j)
                     +w_j rX_j+\beta_j(rX_j)^2 .
\end{equation}
Here $S_{jb}$ now denotes the evaluated expression; the
incidence terms use no image operation in the earlier
expressions. For fixed $j$ the score is
bounded above uniformly over systems of error $\le1$,
by \eqref{degupper} and the fixed arities.

\begin{proposition}\label{sharpselect}
There is a closed system with assigned names and first
score $>-1$, with scores $s_j^*$ (including the first)
such that for each stage $j$ and $\delta>0$, a
sufficiently small error bound and sufficiently
close lower bounds to $s_i^*$ at finitely many earlier
stages $i$ force score $\le s_j^*+\delta$ at $j$ in every
competing system.
\end{proposition}
\begin{proof}
Select successively among closed systems, requiring all
earlier choices to be attained. The selection uses only
sets of witnesses: finite trees from the
specified data form a set, even with all permutations
of the site set; score vectors, including the
initial score, lie in a product of real lines indexed by a
set; adjoin the error bound and a closedness indicator.
For each attainable tuple restrict to realizations of
least set-theoretic rank (it exists: minimize among ranks
up to that of any realization); Replacement bounds these
ranks simultaneously, so the restricted witnesses form a
set and one witness per tuple can be chosen. This is
needed only when selecting systems for inequalities on
the scores; the limits below can have different
underlying sets. The initial system yields
a closed one by Section~\ref{optcompact} applied to the
constant family, all names zero. Lower bounds on the first
score pass to the limit: a common lower bound on the first
scores, up to errors $\to0$, bounds the
new first score from below, since every finite partial sum
of losses passes exactly; take the infimum over the
negative partial sums.
The same applies to named scores bounded below
along the ultrafilter on a downward closed set of names:
the bounded rank terms bound the degree
at zero of each such name below, so it has a finite-degree
limit whose degree at $D_j$ can only increase, and all names
in either earlier expression are retained, so
both expression ranks pass exactly. Assign zero
to the unused names outside this set. Along the net of
finite lists below, each required earlier name, and each of
its finitely many predecessors in the defining expressions,
eventually occurs in the list, so the argument
applies even if an individual list misses part of the
defining tree.

At each stage, once the class attaining the earlier
choices is nonempty, take a sequence approaching the
supremum (finite by the uniform upper bound
and the zero candidate for an unassigned name). The closed
limit attains at least this value and the earlier values,
hence exactly these successive maxima. Nonemptiness at a
limit stage: take systems realizing finite lists of prior
requirements (available by the last stage in each list)
along an ultrafilter containing all tails
of these lists and an increasing integer parameter; the
same limit argument attains all earlier values. This also
gives the system after all choices. The first bound
($>-1$) comes from the initial system.

If the finite control failed at $j$, then for every
finite list of earlier stages (containing the first stage
if it precedes $j$) and every integer $k\ge1$ there would
be a system of error $\le1/k$, scores on the list
$\ge s_i^*-1/k$, and score at $j$ $>s_j^*+\delta$; for
the first stage itself the lower bound is supplied by this
hypothesis. The closed limit has all earlier scores
$\ge$ their selected values and a larger current score,
which is impossible.
\end{proof}

\proofstep{Why retain the earlier names?}
A check on the limit argument. In a closed system
for $K=\Q$ let $\Gamma_t$ be the graph on one site of
the scalar sequence $2^{t n!}$, $t\ge1$ an integer.
The scalar and its inverse have bounds $B_t$ and $-B_t$ in
\eqref{factorialbound},
$B_t=t\log 2\,([\infty]-[2])$. Hence $r\Gamma_t=1$ and
$d_{(0,B_t)}(\Gamma_t)=0$.
Write $B_t=U-V$, $U,V\ge0$ with disjoint supports.
The first projection gives $d_{(0,U)}(\Gamma_t)
\le0$, the (injective) second projection
$d_{(0,-V)}(\Gamma_t)\le-\deg V$, both being
integral into their coordinate weights. By
\eqref{placelocal},
\[
 d_0(\Gamma_t)=d_{(0,U)}(\Gamma_t)+d_{(0,-V)}(\Gamma_t)
                   \le-t\log 2 .
\]
For finite-degree $Y$, first projection and
\eqref{fibredeg} give
\[
 d_{(0,B_t)}(Y)
 \le d_0(\operatorname{pr}_1Y)+d_{B_t}(\{z:(0,z)\in Y\})
 \le 0 ,
\]
as $d_0\le0$ and, by the common translation law,
$d_{B_t}=d_0$ in one coordinate since $\deg B_t=0$. The volume estimate at each $t$,
with $b((0,B_t))=2t\log 2$, gives
\[
 d_0(Y)\le -t\log 2\,
            (1-2\operatorname{dist}(Y,\Gamma_t)).
\]
So these graphs have no finite-degree
representative in a closed limit with $t\to\infty$.

An earlier name can take these graphs at a site in its
reserve. At a later name take that name for both expressions,
zero matrices, $D=0$, $A=\beta=1$, $w=0$, candidate zero:
the score is always $2$, and replacing the earlier name by
zero makes it $0$. This is why expression ranks are
retained; in the preceding proof the earlier name itself
has a lower score bound, excluding this example.
For mere preservation of lower bounds one could instead
assign top to every omitted name: the earlier expressions
are monotone in each name and $A_j\ge0$, so the incidence
terms of retained names could only increase; but this would
not give the exact passage of ranks used above.

Fix this system. For each $j$, $X_j$ maximizes
\eqref{merit} against every finite-degree competitor,
since moving the competitor to the reserved support
preserves the expression values in its score,
and changing this name leaves all earlier scores
unchanged. By rank-nullity the incidence ranks differ
from $r(X_j\cap p_{jb}S_{jb})$ by the constant
$r(S_{jb}\cap\ker p_{jb})$. Replacing the square by its
tangent lower bound at $rX_j$, $X_j$ also
maximizes the expression with the square omitted and
$w_j$ replaced by $w_j+2\beta_j rX_j$.

\section{Conditioning on successive slope intervals}\label{jointcondition}
\sectionopening{In this section, we condition the selected system of Proposition~\ref{sharpselect} on successive slope intervals of a tilted function, and use the resulting quotients to prove the product rank formula of Theorem~\ref{jointind}.}

\subsection{Maximizing subspaces}
\sectionopening{In this subsection, we show that the tilted function $F$ of \eqref{tiltfunction} has nested maximizers at all prices, and define the widths $\lambda_i$ and slopes $\mu_i$ of its successive drops.}
Work in the selected closed system of
Proposition~\ref{sharpselect}. In $N\ge1$ coordinates
fix a divisor list $D$, subspaces $Z_0,Z_1$, $A\ge0$
and $w\in\R$. Put
\begin{equation}\label{tiltfunction}
            F(P)=d_D(P)+A\sum_{b=0,1}r(P\cap Z_b)+w\,rP
\end{equation}
on finite-degree $P$; the $Z_b$ need not have finite
degree. For all $s\in\R$, $F(P)-s\,rP$ has a maximizer:
it is bounded above by \eqref{degupper}, supermodular
(the join of the intersections with $Z_b$ lies in the
intersection of the join with $Z_b$), and has closed
superlevels by Section~\ref{optcompact} and continuity
of rank and meet. Choose subspaces within $2^{-k}$ of the
supremum. By supermodularity and the bound by the supremum
on each meet, every finite join from the $k$th term on is
within $2^{1-k}$ of the supremum. Increasing finite joins
converge by completeness, since distances telescope on
chains; so each tail join exists with the same bound, and
the decreasing limit of the tail joins is a maximizer.

For $s<s'$ every maximizer $P$ at $s$ contains every
maximizer $Q$ at $s'$: compare $P$ with $P\vee Q$ at $s$
and $Q$ with $P\cap Q$ at $s'$; adding and using
supermodularity gives $(s'-s)(rQ-r(P\cap Q))\le0$.
For $s>b(D)+2A+w$ the maximizer is zero; for
$s<w-b(D)$ it is top, since
$d_D(P)\le d_D(\top)+b(D)(N-rP)$ by the Lipschitz
estimate and $d_0(P)\le0=d_0(\top)$.

Take equally spaced prices of mesh $\epsilon>0$ beyond
both endpoints and one maximizer at each; a prescribed
price and maximizer can be included by choosing the
origin of the mesh. For each strict successive drop
$P_i\supsetneq P_{i+1}$ put
\begin{equation}\label{tiltwidth}
 \lambda_i=rP_i-rP_{i+1},\qquad
 \mu_i=\frac{F(P_i)-F(P_{i+1})}{\lambda_i}.
\end{equation}
Ignore repetitions and let $s_i$ be the lower price of
the step at which the drop occurs. Then $P_i$ maximizes
at $s_i$, $P_{i+1}$ at $s_i+\epsilon$, and, by the two
maximizing inequalities and telescoping,
\[
        s_i\le\mu_i\le s_i+\epsilon,\qquad
        \sum_i\lambda_i=N,\qquad
        \sum_i\lambda_i\mu_i=F(\top).
\]
In particular the $\mu_i$ are nondecreasing.

\subsection{The quotient for one interval}\label{tiltpiece}
\sectionopening{In this subsection, we form the quotient system for one slope interval $[P_{i+1},P_i]$, with the degrees $d_E^{(i)}$ of \eqref{piecevalue}, and check that it satisfies the axioms of a system.}
Use the disjoint injections of Section~\ref{jointselect}.
Move all column data of \eqref{tiltfunction} to the
second set of sites, using superscript $o$. Write
$P=P_i^o$, $Q=P_{i+1}^o$, $\lambda=\lambda_i$,
$\mu=\mu_i$. The moved subspaces are maximizers of the
moved function at the same prices: for a comparison with
a competitor, extend the injection on the supports of
$P,Q$ and both $Z_b$ to a permutation and move the
competitor back. The new group is $P/Q$; in $n$
coordinates its subspaces are those with lifts $L$ in
the old system satisfying
\[
                     Q^n\le L\le P^n ,
\]
with rank $(rL-nrQ)/\lambda$, and of finite degree when
$L$ is. Here $P^n$ is the product of $n$ copies, one in
each row of an $n\times N$ array. For an integer matrix
$f$ on the rows let $\widetilde f$ be its action on each
column. With $n'$ target coordinates the image lift is
$\widetilde f L+Q^{n'}$ and the preimage lift of $L'$ is
$P^n\cap\widetilde f^{-1}L'$; this gives the closure
properties, and rank-nullity follows from the rank
version of \eqref{fibredeg} with target $Q^{n'}$.
Products and intersections lift directly.

For row weights $E=(E_j)$ write $E\boxplus D$ for the
array of weights $E_j+D_k$. Put
\begin{align}
 F_E(L)&=d_{E\boxplus D}(L)+
     A\sum_{b=0,1} r(L\cap(Z_b^o)^n)+w\,rL,\notag\\
 d_E^{(i)}(\bar L)&=
       \frac{F_E(L)-F_E(Q^n)}{\lambda}
                  -\mu\,r_i(\bar L)\label{piecevalue}
\end{align}
where $\bar L$ is the quotient subspace and $r_i$ its
rank.

For integral $f\colon E\to E'$, $\widetilde f$ is
integral for the array weights and maps $(Z_b^o)^n$ into
$(Z_b^o)^{n'}$. The fibre inequality holds for
$F_E,F_{E'}$: apply the rank fibre identity to the two
intersections with the repeated $Z_b^o$; its two
outputs lie in the intersections of the corresponding
outputs with those repeats; sum with coefficient $A$ and
use the degree inequality and the unmodified rank
identity. For lifts $L,L'$ the fibre outputs lie in the
required intervals, since $Q^{n'}\le L'$ and $L\le P^n$.
Subtracting the two base terms in \eqref{piecevalue} and
using the rank identity gives \eqref{fibredeg} in the
quotient.

Products add by definition, zero has degree zero, and the
one-coordinate top has degree zero at zero weights by
\eqref{tiltwidth}. The translation law follows by
subtracting ranks of the lifts, and \eqref{placelocal}
by applying that identity to both lifted terms. In one
coordinate the maximizing property of $Q$ at $s_i+\epsilon$
gives
\[
             d_0^{(i)}(\bar L)
                 \le (s_i+\epsilon-\mu)\,r_i(\bar L)
                 \le \epsilon\,r_i(\bar L).
\]
In higher arity use first projection and
\eqref{fibredeg} with zero target subspace, inducting
on the kernel, identified with a subspace on the remaining
coordinates. This proves \eqref{errorlaw} with $\eta=\epsilon$.

Let site permutations act on the quotient by the
prescribed permutation of the first set of sites, fixing
the second set pointwise; this preserves $P,Q,Z_b^o$,
hence all operations and degrees. The inverse image in
the first set of a countable support of a lift is a
support downstairs. The ring operators moved to the first
set preserve $P,Q$ by disjointness and descend to additive
operators satisfying all ring identities; their graphs are
the moved graphs, repeated in each column, restricted to
$P^2$, plus $Q^2$. This gives the finite-degree and support
conditions. An operator supported off the indicated
support of a lift preserves the lift, hence the quotient
subspace; for other supports use the permutation argument
of Section~\ref{initialaction}. The moved transposition
acts by the transposition of its two moved sites, which is
the required action on lifts: on any one lift, conjugate
the original transposition by a permutation extending the
first injection on the two sites. The specified degree
equalities of the graphs follow from averaging below.

\subsection{Averaging over the intervals}\label{slopeaveraging}
\sectionopening{In this subsection, we prove the averaging identities \eqref{avgrank} and \eqref{rankdiff} and the inequalities \eqref{avgdegree} and \eqref{scorediff} over the slope intervals, which give the variance bound \eqref{variancegain}.}
For an $n\times N$ subspace $U$ write $[U]_i$ for the
subspace in piece $i$ with lift
$(U\cap(P_i^o)^n)+(P_{i+1}^o)^n$. Then
\begin{align}
   \sum_i\lambda_i r_i([U]_i)&=rU,\label{avgrank}\\
   \sum_i\lambda_i\big(d_E^{(i)}([U]_i)+\mu_i r_i([U]_i)\big)
                              &\ge F_E(U)\label{avgdegree}
\end{align}
with the second for finite-degree $U$. The first telescopes
the ranks of $U\cap(P_i^o)^n$ by modularity; for the
second use supermodularity of $F_E$ on $U\cap(P_i^o)^n$
and $(P_{i+1}^o)^n$, then telescope. If
$U\ge(P_j^o)^n$ or $U\le(P_j^o)^n$, the comparison for $i=j-1$ (when present)
is an equality, since $U\cap(P_{j-1}^o)^n$ and $(P_j^o)^n$
are then comparable.

For a subspace $X$ on $n$ coordinates let $X_i=[U]_i$
for $U$ the subspace imposing $X^e$ on every column, and
put $\Delta_i(X)=r_i X_i-rX$. Then
\begin{align}
  \lambda_i\Delta_i(X)&=c_X(P_i)-c_X(P_{i+1}),
       &\sum_i\lambda_i\Delta_i(X)&=0,\label{rankdiff}\\
  \sum_i\lambda_i\big(d_E^{(i)}(X_i)+\mu_i\Delta_i(X)\big)
      &\ge N d_E(X)+A\sum_{b=0,1}c_X(Z_b)\label{scorediff}
\end{align}
with the second for finite-degree $X$. Indeed the intersection
imposing $P_i^o$ on the rows has rank $c_X(P_i)+rX\,rP_i$.
For \eqref{scorediff}, the degree on the repeated columns
is $N d_E(X)+rX\sum_k\deg D_k$ by the product and
translation rules, and expanding the intersections with
$(Z_b^o)^n$ in \eqref{avgdegree} gives the extra term
$rX F(\top)$, canceled by $\sum_i\lambda_i\mu_i rX$.

For $X$ a specified operator graph, $X_i$ is its quotient
graph, both ranks are one, and all relevant covariances
vanish by the graph property following \eqref{covariance}.
At the specified weights the right side of
\eqref{scorediff} is zero and each degree on the left is
$\le0$ by first projection; hence each is zero, as
promised. For a test operator in the first score,
$X\mapsto X_i$ maps its kernel into the kernel downstairs
(a vector on which the operator vanishes maps to a class
on which it vanishes). So by \eqref{avgrank} the sum of
the weighted losses downstairs is at most $N$ times the
original loss, for each test and for their nonnegative
sum. Hence each quotient has finite first score, and with
weights $\lambda_i/N$ the mean first score is at least
the original one.

In piece $i$ assign to each name $X_j$ the induced
subspace $(X_j)_i$, which has permissible support. For
every expression, the induction of its original value is
contained in its value in the piece: graphs and names give
equality, intersection gives inclusion, an admissible
representative of an inverse image maps to an admissible
representative, and site permutations commute with
induction; these are exactly the operations allowed in
expressions. Hence by \eqref{avgrank}, for each incidence
rank of \eqref{merit} the weighted sum downstairs is
$\ge N$ times the original rank. Let $s_{j,i}$ be the new
score and $\Delta_i=\Delta_i(X_j)$. Combining
\eqref{rankdiff}--\eqref{scorediff} with the expansion of
the square gives
\begin{equation}\label{variancegain}
 \sum_i\lambda_i(s_{j,i}-s_j^*)\ge
        A\sum_{b=0,1} c_{X_j}(Z_b)
         +\sum_i\lambda_i(\beta_j\Delta_i^2-\mu_i\Delta_i).
\end{equation}
Here $A$ is the coefficient in $F$, not the nonnegative
incidence contribution $A_j$ of the name.

\subsection{Independence in the presence of degrees}\label{jointcov}
\sectionopening{In this subsection, we prove in Lemma~\ref{signcov}, by induction over the names, that covariances with the names are nonpositive and vanish at maximizers, deduce that all expressions are independent of the names, and prove Theorem~\ref{jointind}.}
For a fixed function \eqref{tiltfunction}, say that a
stage is preserved if, as $\epsilon\downarrow0$,
\begin{equation}\label{presmean}
        \sum_i\lambda_i|s_{j,i}-s_j^*|\longrightarrow0
\end{equation}
for all choices of meshes and maximizers; likewise for
the first score. If all earlier stages are preserved, then
\begin{equation}\label{prespos}
       \sum_i\lambda_i(s_{j,i}-s_j^*)_+\longrightarrow0.
\end{equation}
Indeed, fix $\delta>0$. Proposition~\ref{sharpselect}
uses only finitely many earlier lower bounds, and by
\eqref{presmean} they all hold outside a set of pieces of
total weight $\to0$. The errors of the systems are
$\le\epsilon$, so on the remaining pieces the excess is
$\le\delta$, and everywhere it is bounded by a fixed
constant (by \eqref{degupper} and the fixed arities, or
by $-s_{\rm first}^*<1$ for the first score, which is nonpositive). Take the upper limit, then
let $\delta\downarrow0$. Consequently, in this situation
a lower bound $-o(1)$ for $\sum_i\lambda_i(s_{j,i}-s_j^*)$
implies \eqref{presmean}. In particular the first stage
is preserved by the kernel estimate above.

\begin{lemma}\label{signcov}
For every name $j$ the following hold.
\begin{enumerate}
\item If $Z$ satisfies $c_{X_k}(Z)=0$ for all names
$k<j$, then $c_{X_j}(Z)\le0$.
\item If both $Z_b$ in \eqref{tiltfunction} satisfy
$c_{X_k}(Z_b)=0$ for all names $k\le j$, then stage
$j$ is preserved for this $F$ and every maximizer $P$
of $F-sr$ at any price $s$ satisfies $c_{X_j}(P)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Simultaneous induction in the well-order. (1): the case
$N=0$ is immediate, so let $N\ge1$. For fixed $h>0$ take
\[
                  F(P)=d_0(P)+2h\,r(P\cap Z),
\]
i.e.\ $A=h$, $Z_0=Z_1=Z$. By (2) at all earlier names,
\eqref{prespos} holds at $j$. By the endpoint bounds a
strict drop occurs only at a step meeting $[0,2h]$, so
$|\mu_i|\le2h+\epsilon$. By \eqref{variancegain} and
completing the square,
\[
         2h\,c_{X_j}(Z)\le o(1)
                   +\frac{N(2h+\epsilon)^2}{4\beta_j}.
\]
Let $\epsilon\downarrow0$ for fixed $h$, then divide by
$2h$ and let $h\downarrow0$.

(2): fix $F$ as stated. The earlier assertions give
\eqref{prespos} and $c_{X_k}(P_i)=0$ for $k<j$ at every
member of the chain, so (1) gives $c_{X_j}(P_i)\le0$; the
endpoint covariances are zero. Number the strict drops
$1,\ldots,l$. By \eqref{rankdiff}, monotonicity of the
$\mu_i$ and summation by parts,
\[
     \sum_{i=1}^l\mu_i\lambda_i\Delta_i
      =\sum_{i=2}^l(\mu_i-\mu_{i-1})c_{X_j}(P_i)\le0 .
\]
The first term on the right of \eqref{variancegain} is
zero by assumption, hence
\[
       \beta_j\sum_i\lambda_i\Delta_i^2
       \le\sum_i\lambda_i(s_{j,i}-s_j^*)\le o(1).
\]
This gives preservation and
$\sum_i\lambda_i\Delta_i^2\to0$. For a maximizer $P$ at a
given price, use meshes through $P$; telescoping
\eqref{rankdiff} up to $P$ and Cauchy--Schwarz give
\[
       |c_{X_j}(P)|^2\le N\sum_i\lambda_i\Delta_i^2\to0,
\]
and the left side is fixed, proving the assertion.
\end{proof}

Call $Z$ independent of the names if $c_{X_j}(Z)=0$
for all $j$. For an integer matrix $f$ and subspaces
$Z,Z'$ of its source and target arities,
\begin{equation}\label{covfibre}
 c_X(Z)+c_X(Z')\le
       c_X(Z\cap f^{-1}Z')+c_X(fZ+Z').
\end{equation}
Indeed apply the rank fibre identity to $X^e\boxtimes Z^o$
and $X^e\boxtimes (Z')^o$ with $f$ acting on each row; the
two outputs lie in the corresponding array subspaces on
the right, since the new columns are integer combinations
of columns in $X^e$. Subtract $rX$ times the ordinary
rank fibre identity for $Z,Z'$.

If both inputs are independent of the names, so are both
outputs: for each successive name both output covariances
are $\le0$ by Lemma~\ref{signcov}(1) with the earlier
output equalities, and their sum is $\ge0$ by
\eqref{covfibre}. Since zero and top are independent of
the names, this gives closure under intersections, sums,
images and inverse images. Permutation invariance follows
from \eqref{covariance}, and graphs are independent of the
names by symmetry. Now recurse through the defining trees.
If the expressions defining a name are independent of the
names, so are their images $p_{jb}S_{jb}$. Zero-arity
names have zero covariance. In positive arity the tangent
comparison at the end of Section~\ref{ordered} exhibits
$X_j$ as a maximizer with these two subspaces in
\eqref{tiltfunction} and $w=w_j+2\beta_j rX_j$; so
part (2) of the lemma, for \emph{every} name, makes $X_j$
independent of the names. Hence so are all expressions.

\begin{theorem}\label{jointind}
There is a closed system satisfying the strict first
score bound of Proposition~\ref{sharpselect}, with the same
ordered optimality property, in which finite-degree
subspaces are dense and
\begin{equation}\label{prodrk}
                    r(X\boxtimes Z)=rX\,rZ
\end{equation}
whenever $X$ and $Z$ have disjoint supports.
\end{theorem}
\begin{proof}
In each arity retain the rank closure of the evaluated
expressions. For an expression $S$ and an integer map $p$
to $n$ coordinates, $Y=pS$ has finite degree and lies in
the closure of the names alone: take the name with
repeated pair $(S,p)$, $D_j=0$, $A_j=a>0$, $w_j=-a$,
$\beta_j=1$; up to a constant its score on a competitor
$X$ is
\[
               d_0(X)-a\,\operatorname{dist}(X,Y)+(rX)^2,
          \qquad
      \operatorname{dist}(X,Y)=rX+rY-2r(X\cap Y).
\]
Comparing the selected $X_j$ with $Y$ gives
\[
                 a\,\operatorname{dist}(X_j,Y)
                                  \le n^2-d_0(Y).
\]
Let $a\to\infty$. Taking $p=1$, the names are dense in
every retained arity.

By this approximation and continuity the classes are
closed under integer images, and directly from the
expressions under intersections, inverse images and
permutations; products are intersections of two inverse
images. So the restriction is a closed system. All
expressions and scores are unchanged, so
Proposition~\ref{sharpselect} applies with the same
values, also against systems outside the restriction.
Every pair of names has covariance zero, so by density
and the separate continuity proved after
\eqref{covariance} all covariances in this system vanish.
Disjoint supports are moved by one simultaneous
permutation to the two positions used in that formula,
proving \eqref{prodrk}.
\end{proof}

\section{Degrees and upper slopes of tensor products}\label{productslope}
\sectionopening{In this section, we prove in Theorem~\ref{tensorfinal} the degree formula for tensor products and the additivity of upper slope bounds on product intervals.}
Throughout this section use the system of
Theorem~\ref{jointind}. For $n$ rows and $N$ columns let
$L(Y)$ be $Y$ repeated in all columns and $R(X)$ be $X$
repeated in all rows, so $Y\boxtimes X=L(Y)\cap R(X)$.
Use weights $E$ on the $n$ coordinates of a column, $D$
on the $N$ coordinates of a row, and let $d$ be the degree
at the array weights $E\boxplus D$. The following
argument of \emph{constantterm} \cite{CT} turns the separate
optimizations on subspaces into an inequality on arrays.

\subsection{Two simultaneous maximizations}\label{twofunctions}
\sectionopening{In this subsection, we prove Lemma~\ref{bothbounds}: the array functional $\mathcal B(U)$ is bounded by limits of the averages $\sum_i\lambda_i g(\mu_i)$ over meshes for $F$, and the ramp bound \eqref{ramptensor} holds.}
Use \eqref{tiltfunction} for $F$ with data
$(D,Z_0,Z_1,A,w)$ and the same formula for $G$ with data
$(E,H_0,H_1,C,u)$. Assume each $H_b$ has support
disjoint from those of $Z_0,Z_1$ (no condition within a
list). For a finite-degree array subspace $U$ put
\begin{align*}
 \mathcal B(U)={}&d(U)+(w+u)rU\\
 &+A\sum_b r(U\cap R(Z_b))+C\sum_b r(U\cap L(H_b)),\\
 g(\mu)={}&\sup_Y\bigl(G(Y)+\mu\,rY\bigr),
\end{align*}
with $Y$ over finite-degree subspaces on $n$ coordinates.
By the degree upper bound, the zero competitor and
$0\le rY\le n$, $g$ is finite, $\ge0$ and $n$-Lipschitz.

\begin{lemma}\label{bothbounds}
For any sequence of meshes for $F$ as in
Section~\ref{jointcondition}, with widths tending to
zero, we have
\begin{equation}\label{bothineq}
             \mathcal B(U)\le
               \liminf_{\epsilon\downarrow0}
                       \sum_i\lambda_i g(\mu_i).
\end{equation}
For any real $z$ each mesh also satisfies
\begin{equation}\label{ramptensor}
             \sum_i\lambda_i(\mu_i-z)_+
                 \le \sup_P \bigl(F(P)-z\,rP\bigr).
\end{equation}
\end{lemma}
\begin{proof}
For the second assertion, the indices with $\mu_i>z$ form a
final segment; telescope over it using \eqref{tiltwidth}.
The empty segment gives $0$, attained at the zero
subspace.

For \eqref{bothineq}, move the $H_b$ to the first set of
sites and the $Z_b$ to the second by the two fixed
injections as in \eqref{covariance}, and move $U$ by one
permutation agreeing with both injections on these
supports, with no condition on the rest of its support.
The functions $F,G$ optimized on the right stay in their
original positions; in particular $g$ is unchanged. Below
$U$ denotes the moved subspace.

Suppose first that each $H_b$ is, before moving, the value
of an expression $S_b$. Let $G_i$ be $G$ formed in piece
$i$ with the evaluations there of $S_b$. By
\eqref{avgdegree} and \eqref{avgrank},
\begin{equation}\label{inducedB}
 \mathcal B(U)\le \sum_i\lambda_i
           \bigl(G_i([U]_i)+\mu_i r_i([U]_i)\bigr),
\end{equation}
where the left side now uses $H_b^e,Z_b^o$: induction
maps $U\cap L(H_b^e)$ into the intersection of $[U]_i$
with the evaluation of $S_b$ in that piece. These array
comparisons allow $U$ to depend on both sets of sites.

Fix $R_0$ with $|\mu_i|\le R_0$ whenever $\epsilon\le1$,
e.g.\ $R_0=b(D)+2A+|w|+1$ by the endpoint bounds. Claim:
for all $\delta>0$, outside pieces of total weight $\to0$,
\begin{equation}\label{uniformupper}
 G_i(Y)+\mu r_iY\le g(\mu)+\delta\qquad (|\mu|\le R_0)
\end{equation}
for all finite-degree $Y$ of the piece. Choose $\beta>0$
with $\beta(n^2+2n+1)<\delta$ and a finite $\beta$-net of
$[-R_0,R_0]$. At each net point $\nu$ use the name for
$G+\nu r+\beta r^2$ with expressions $S_b$ and identity
maps; its selected score is $\le g(\nu)+\beta n^2$.

By Theorem~\ref{jointind} all covariances in the
restricted system, computed as in \eqref{covariance},
vanish, so the argument of Lemma~\ref{signcov} there
gives preservation of every stage for $F$. Then
Proposition~\ref{sharpselect} with tolerance $\beta$
bounds the indicated score in each piece by its selected
value $+\beta$, outside a set of weight $\to0$. This bound
holds for \emph{any} competitor at that name: move it to
the reserved support by a permutation fixing $S_b$ there
and change the assignment of this name only; the finitely
many prior bounds required in the proposition are
unchanged, so the same exceptional set serves every
competitor. Take the union over the finite net. Since
$\beta r_i(Y)^2\ge0$, the rank bound and the Lipschitz
estimate for $g$ make passage from $\nu$ to $\mu$ cost
$\le2n\beta$. This proves \eqref{uniformupper}.

On the exceptional pieces the terms in parentheses in
\eqref{inducedB} are bounded above, independently of the
mesh, by \eqref{degupper} with error $\le1$. Since $g\ge0$
and $\sum\lambda_i=N$, \eqref{bothineq} holds up to
$N\delta$; let $\delta\downarrow0$. For arbitrary $H_b$,
approximate them before moving by expressions at rank
distance $<\eta$, and use their first-set placements in
\eqref{inducedB} with the same moved $U$; these placements
are disjoint from both $Z_b^o$. Each approximation
changes $\mathcal B(U)$ by $\le CN\eta$ and $g$ by
$\le C\eta$ uniformly, so the total loss for the two
approximations on both sides is $\le4CN\eta$. Let
$\eta\to0$.
\end{proof}

\subsection{Restricting the maximization to an interval}\label{intervaltilt}
\sectionopening{In this subsection, we prove the penalty estimate \eqref{penaltyint}, which restricts the maximization to an interval $[P_0,P_1]$, and define upper slopes with error by \eqref{approxupper}.}
Let $P_0\le P_1$ be finite-degree subspaces with weights
$D$. Write
\[
    J(V;P_0,P_1)=r(V\cap P_0)+r(V\cap P_1)-rV .
\]
Then $J=rP_0$ on $[P_0,P_1]$. For fixed finite-degree $P$
and $m>0$ there is $K\ge0$ such that
\begin{equation}\label{uppercone}
     d_D(V)\le d_D(P)+m+K\operatorname{dist}(V,P)
\end{equation}
for all finite-degree $V$: near $P$ take $K=0$ by
closedness of the degree superlevel at $d_D(P)+m$; on the
complement of a sufficiently small open ball around $P$ use
\eqref{degupper} and the positive distance to $P$.

Hence for $R_0\ge0$, $m>0$ there is $T\ge0$ such that for
all $|\nu|\le R_0$,
\begin{equation}\label{penaltyint}
 \begin{split}
  d_D(V)+T J(V;P_0,P_1)+\nu rV
   &\le T rP_0+d_D(Z)+\nu rZ+m,\\
                 Z&=(V\cap P_1)+P_0 .
 \end{split}
\end{equation}
Indeed, with $l=rP_0-r(V\cap P_0)$ and
$h=rV-r(V\cap P_1)$ we have $J=rP_0-l-h$, $rZ=rV+l-h$,
and supermodularity twice gives
\begin{align*}
 d_D(V)&\le d_D(V\cap P_1)+d_D(V+P_1)-d_D(P_1)\\
 &\le d_D(Z)+d_D(V\cap P_0)-d_D(P_0)+d_D(V+P_1)-d_D(P_1).
\end{align*}
Apply \eqref{uppercone} with $m/2$ at each endpoint, the
two distances being $l$ and $h$, and take
$T\ge\max(K_0,K_1)+R_0$ for the two constants $K_0,K_1$;
this gives \eqref{penaltyint}.

Say that the interval $[P_0,P_1]$ has upper slope
$a$ with error $m\ge0$ at $D$ if
\begin{equation}\label{approxupper}
        d_D(V)-d_D(P_0)\le a(rV-rP_0)+m
        \qquad(P_0\le V\le P_1)
\end{equation}
for all finite-degree $V$. By \eqref{uppercone}, every
interval with finite-degree endpoints admits such an $a$
for each $m>0$. For $m=0$ we say its slopes are bounded
above by $a$.

\subsection{A bound on the product interval}\label{cornerproof}
\sectionopening{In this subsection, we bound the degree on the product interval in Lemma~\ref{cornerupper} and deduce the tensor and corner identities and the slope bound of Theorem~\ref{tensorfinal}.}
Let $Y'\le Y$ and $X'\le X$ have finite degree, with the
supports of $Y',Y$ disjoint from those of $X',X$. Put
\[
\begin{array}{c|cccc}
             &Y'&Y&X'&X\\ \hline
 \text{rank} &y'&y&x'&x\\
 \text{degree at }E\text{ or }D &e'&e&f'&f
\end{array}
\qquad q=y-y',\qquad \Delta=e-e'.
\]
The lower endpoint of the product interval is
\[
        K=(Y'\boxtimes X)+(Y\boxtimes X'),\qquad
        rK=y'x+q x',
\]
by modularity, \eqref{prodrk} and the intersection
$Y'\boxtimes X'$ of these two subspaces.

\begin{lemma}\label{cornerupper}
Suppose the first interval has upper slope $b$ at $E$
and the second has upper slope $a$ at $D$, both with
error $m>0$. Every finite-degree $V$ in
$[K,Y\boxtimes X]$ satisfies
\begin{equation}\label{cornerest}
 \begin{split}
  d(V)\le {}&d(Y'\boxtimes X)+q f'+\Delta x'\\
            &+(a+b)(rV-rK)+(3N+2q)m .
 \end{split}
\end{equation}
\end{lemma}
\begin{proof}
If $q=0$ then $Y=Y'$ and $V=Y'\boxtimes X$; the case
$N=0$ is also immediate. So let $q>0$, and choose $B>0$,
$0\le\rho\le q$ with
\begin{equation}\label{slopemass}
        \rho B=bq+m-\Delta,\qquad B\ge b+K_Y,
\end{equation}
where $K_Y$ is the constant of \eqref{uppercone} with
error $m$ at $Y$ and weights $E$: $bq+m-\Delta\ge0$ by
\eqref{approxupper} at $Y$, so take $B$ large and divide.

Let
\begin{align*}
 F(P)&=d_D(P)+T J(P;X',X)-(a+b)rP,\\
 G(Q)&=d_E(Q)+C J(Q;Y',Y).
\end{align*}
Choose $T$ by \eqref{penaltyint} for $|\nu|\le |a|+B$;
then choose $C$ by the same estimate on the other interval
for all $|\nu|\le R_0$, where $R_0$ (from the proof of
Lemma~\ref{bothbounds}) bounds the slopes of meshes of
width $\le1$ for this $F$. Increase this bound by one
before choosing $C$, to leave a strict margin. None of these constants depends
on the mesh.

For $g$ as in Section~\ref{twofunctions} and $|\mu|\le R_0$,
\begin{equation}\label{tworamps}
 \begin{split}
   g(\mu)\le{}& C y'+e'+3m+\mu y'\\
              &+(q-\rho)(\mu+b)_++\rho(\mu+b-B)_+ .
 \end{split}
\end{equation}
Indeed, by \eqref{penaltyint} at cost $m$ restrict to
$Y'\le Z\le Y$, and set $z=rZ-y'\in[0,q]$. By
\eqref{approxupper} at $Y'$ and \eqref{uppercone} at $Y$,
\begin{align*}
 d_E(Z)-e' &\le \min\{bz+m,\Delta+K_Y(q-z)+m\}\\
            &\le bz+2m-B(z-q+\rho)_+ ,
\end{align*}
using the first entry for $z\le q-\rho$, the second and
\eqref{slopemass} for $z>q-\rho$. Adding $\mu z$ gives
slopes $\mu+b$ and $\mu+b-B$ on intervals of lengths
$q-\rho$ and $\rho$, hence \eqref{tworamps}.

For $s\in\{0,B\}$, \eqref{ramptensor} with $z=s-b$,
\eqref{penaltyint} at $\nu=-a-s$ and \eqref{approxupper}
at $X'$ give
\begin{equation}\label{oneramp}
 \sum_i\lambda_i(\mu_i+b-s)_+
     \le (T-a-s)x'+f'+2m ,
\end{equation}
since inside the interval the excess term is
$\le-s(rZ-x')\le0$ besides the two errors. In fact this
argument bounds every competitor before taking the supremum
on the right of \eqref{ramptensor}, so
\[
 \sup_P\{F(P)-(s-b)rP\}\le (T-a-s)x'+f'+2m .
\]
Substituting
into \eqref{bothineq} and using $\sum_i\lambda_i\mu_i=F(\top)$,
\begin{equation}\label{cornertransfer}
 \begin{split}
 \mathcal B(U)\le{}&N(C y'+e'+3m)+y'F(\top)\\
       &+q\big((T-a)x'+f'+2m\big)-\rho B x'
 \end{split}
\end{equation}
for all finite-degree $U$.

Take $U=V+L(Y')$. Since $K\le V\le Y\boxtimes X$,
$V\cap L(Y')=Y'\boxtimes X$. Hence
\[
     rU=rV+y'(N-x),\qquad
     d(U)\ge d(V)+N e'+y'd_D(\top)-d(Y'\boxtimes X)
\]
by supermodularity and the product and translation rules
for $L(Y')$. In $\mathcal B$ the $C$ correction is $CNy'$
since $L(Y')\le U\le L(Y)$; the $T$ correction is
$\ge T(yx'+rV-rU)$ since $U\cap R(X')\ge Y\boxtimes X'$
and $U\cap R(X)\ge V$; the remaining correction is
$-(a+b)rU$. Insert these into \eqref{cornertransfer} and
use
\[
            F(\top)=d_D(\top)+T(x'+x-N)-(a+b)N .
\]
The terms in $C$ and $T$ cancel, and
$d(V)-d(Y'\boxtimes X)$ is at most
\[
 qf'+(a+b)(rV-y'x)-(qa+\rho B)x'+(3N+2q)m .
\]
Insert $qa+\rho B=(a+b)q+m-\Delta$, discard $-mx'$ and use
$rK=y'x+qx'$ to obtain \eqref{cornerest}.
\end{proof}

\begin{theorem}\label{tensorfinal}
For disjoint supports as above,
\begin{align}
    d(Y\boxtimes X)&=x\,d_E(Y)+y\,d_D(X),\label{tensorvalue}\\
    d(K)&=d(Y'\boxtimes X)+d(Y\boxtimes X')
                           -d(Y'\boxtimes X').\label{cornerexact}
\end{align}
If the slopes of $[Y',Y]$ and $[X',X]$ at the specified
weights are bounded above by $b$ and $a$, respectively,
then those of $[K,Y\boxtimes X]$ are bounded above by
$a+b$, for every finite-degree intermediate subspace
regardless of its support.
\end{theorem}
\begin{proof}
Take $V=K$ in \eqref{cornerest}. Since the coefficient of
$a,b$ vanishes, for each $m>0$ we may choose $a,b$
depending on $m$ by \eqref{uppercone}; letting $m\to0$,
\begin{equation}\label{cornerbd}
                d(K)\le d(Y'\boxtimes X)+q f'+\Delta x'.
\end{equation}
For $[0,Y]$ and $[X,\top]$ the lower endpoint is
$Y\boxtimes X$, giving the upper bound in
\eqref{tensorvalue}. For $[Y,\top]$ and $[X,\top]$ it is
$L(Y)+R(X)$, giving
\[
 d(L(Y)+R(X))\le d(L(Y))+(n-y)f+(d_E(\top)-e)x .
\]
By supermodularity the left side is
$\ge d(L(Y))+d(R(X))-d(Y\boxtimes X)$, and
$d(R(X))=nf+x d_E(\top)$; this gives the reverse bound in
\eqref{tensorvalue}. With that identity, \eqref{cornerbd} gives the upper
bound in \eqref{cornerexact}, and supermodularity the
reverse. Finally apply \eqref{cornerest} with the fixed
exact slope bounds for all $m>0$, let $m\to0$ and
subtract \eqref{cornerexact}.
\end{proof}

\section{Arithmetic subspaces with neutral flags}\label{arflags}
\sectionopening{In this section, we verify the support, height and probability properties collected in Theorem~\ref{chargedmodel}, which is conditional on \eqref{twopublic}.}
 The input is the rational comparison
\eqref{twopublic}; all ranks, degrees and operators below
are taken in the \emph{same} system, that of
Theorem~\ref{jointind}.

\subsection{Volumes, neutral subspaces and changes of sites}
\sectionopening{In this subsection, we define the height $H=-d_0$, extend the volumes $V_D$ to all subspaces, compute the volume \eqref{newdiagonal} of the diagonal, prove \eqref{restrictedgraph} and \eqref{newpack}, and approximate site permutations by neutral operators.}
Set $H(X)=-d_0(X)$ for finite-degree $X$ and
$H(X)=+\infty$ otherwise: a nonnegative lower
semicontinuous height, additive on products and
submodular on sums and intersections. By
Section~\ref{jointselect} and density, $V_D=d_D-d_0$
extends uniquely to a continuous function on all
subspaces, and product, translation, permutation
invariance and \eqref{placelocal} pass to $V$ by
continuity. For $\mathcal D=\{(x,x):x\in W\}$ and
divisors $D,E$,
\begin{equation}\label{newdiagonal}
                  V_{(D,E)}(\mathcal D)=\deg(D\wedge E).
\end{equation}
Indeed for $D\le E$ the diagonal map at $D$ and the first
projection back are integral, so the degree of
$\mathcal D$ is $\deg D$ (height zero at zero weights).
For general $D,E$ let $B=D\wedge E$; the increments
$(D-B,0)$ and $(0,E-B)$ are supported at disjoint sets of
places, so apply \eqref{placelocal} at $(B,B)$ and the
comparable case twice.

A subspace $X$ is neutral if $H(X)=0$. Neutral subspaces are closed
under products, intersections, integer images and
preimages (apply \eqref{fibredeg} at zero weights, where
both output degrees are $\le0$; for preimages use products
and kernel cuts), and form a closed set in rank distance.

Let $g$ be an additive operator with graph of degree zero
at $(0,B)$. For finite-degree $X$ in $n$ coordinates with
weights $D$, the restricted graph over $X$ of the diagonal
action has degree exactly $d_D(X)$ at $(D,D+B)$, $B$ added
to every coordinate: for the full graph this follows by
products and translation; intersect it with
$X\times W^n$, whose sum with it is the whole product, so
supermodularity gives the lower bound and first projection
the upper bound. Second projection gives
\begin{equation}\label{restrictedgraph}
      d_D(X)\le d_D(X\cap\ker g)+d_{D+B}(gX),
\end{equation}
where, here and below, in several coordinates $\ker g$ is the kernel of
the diagonal action. In particular an invertible operator
with neutral graph and neutral inverse graph acts by
isometries preserving finite degree and all degrees: rank
by the two projections, degree by \eqref{restrictedgraph}
in both directions with $B=0$.

At one site take the matrix units $E_{ij}$ for $m$
letters from Section~\ref{operatorlimit}, which retain
their relations and neutral graphs by construction. With
$Q=E_{11}W$ there is an additive isomorphism
\begin{equation}\label{newpack}
       Q^m\longrightarrow W,\qquad
       (x_i)\longmapsto\sum_i E_{i1}x_i,\qquad
       y\longmapsto(E_{1i}y)_i\ \text{in the reverse direction}.
\end{equation}
The two composites are identities by the matrix unit
rules and $\sum_iE_{ii}=1$; the common graph is neutral by
imposing the $m$ reverse graph equations. Hence $rQ=1/m$
by rank-nullity, for every integer $m\ge1$.

Although the reserved supports are countable, every
evaluated expression has finite support. Induct on
expressions. For a name $j$ let $I$ be the union of the
finite supports of its two defining expressions. A
permutation fixing $I$ sends $X_j$ to another global
maximizer of \eqref{merit} of the same rank. Without the
quadratic term the score is supermodular by the incidence
formula of Section~\ref{ordered}. If two maximizers of
rank $r$ have meet of rank $r-h$, their sum has rank
$r+h$, so the two scores on meet and sum total at least
the two maxima plus $2\beta_jh^2$. Thus $h=0$ and the
maximizers coincide. All other steps preserve finite
supports.

Consequently, if a permutation $\pi$ fixes a countable
set $J$ pointwise, then for all $X$ and $\delta>0$ there
is a neutral invertible operator $g$ with neutral inverse
and graph supported off $J$ such that
\[
                    \operatorname{dist}(gX,\pi X)<\delta .
\]
Indeed approximate $X$ within $\delta/2$ by an expression
and extend $\pi$ on its finite support to a finitary
permutation fixing $J$ (off $J$, complete a finite partial
bijection on the union of its domain and range), written
as a product of transpositions there. The corresponding
operators and, by the integer graph formulas, their
composites have neutral graphs, and their action agrees
with $\pi$ on the approximation. Apply the triangle
inequality.

\subsection{The law of the cuts}\label{jointlaw}
\sectionopening{In this subsection, we show that the selected cuts $A(u,t)$ are, up to boundaries, the events $u\cdot Y\ge t$ for independent identically distributed variables $Y_i$ with finite fourth moment and positive variance, and conclude Theorem~\ref{chargedmodel} under \eqref{twopublic}.}
As before, $A(u,t)$ denotes the image of $E(u,t)$ after
selection. We use the algebraic information of
Section~\ref{arithcuts} and the strict first score bound,
but not that the rank of an individual cut is unchanged by
selection.

For any finite collection of the commuting projections,
the products choosing each projection or its complement
are mutually annihilating idempotents summing to one.
Their images are neutral (the projections have neutral
graphs and complements arise by integer graph operations),
and the group is their direct sum, so their ranks are
probabilities summing to one; refinement gives consistent
finite laws. Every pattern of positive probability has a
real witness to its weak and strict linear inequalities as
in Section~\ref{arithcuts}, since an unrealizable pattern
had zero product operator in the original ring and still has zero product
in its representation.

Fix a finite set of sites containing the test sites $a,b$.
Use all rational thresholds in the coordinate directions
and any countable collection of further cuts, including
the difference test and all window tests of
\eqref{initfine} relabeled at each site of this set. As
in Section~\ref{rankind}, subdivide the unit interval
successively by the probabilities of initial patterns;
outside the countable set of endpoints each finite initial
pattern has a witness. Put
\[
        Y_i=\sup\{s\in\Q:A(e_i,s)\text{ occurs}\},
\]
initially allowing infinite values. Site permutations
preserve the marginal laws, including window
probabilities. At each site the windows increase with
$k$, and their failure probabilities have finite sum by
the strict first bound
\begin{equation}\label{finalfine}
 1-rA(e_a-e_b,1)
  +c\sum_{k\ge0}\big(1-r(A(e_a,-k^{1/4})
                   \cap A(-e_a,-k^{1/4}))\big)<1 ,
\end{equation}
with $c$ as in \eqref{initfine}.

Almost surely a window eventually occurs at each site;
then all sufficiently long initial-pattern witnesses lie
in that bounded box, and by rational bracketing their
coordinates converge to the finite values $Y_i$. Passing
to the limit in the defining inequalities of any listed
cut gives
\begin{equation}\label{sandwichflags}
       \{u\cdot Y>t\}\subset A(u,t)
                          \subset\{u\cdot Y\ge t\}
\end{equation}
as events modulo null sets. In particular
\[
 \mathbb E\lceil |Y_i|^4\rceil
   =\sum_{k\ge0}\Pr(|Y_i|^4>k)
   \le\sum_{k\ge0}\big(1-r(A(e_i,-k^{1/4})
                         \cap A(-e_i,-k^{1/4}))\big)<1/c .
\]
Theorem~\ref{jointind} in arity one on both sides gives
independence of events on disjoint sets of sites; applied
successively to the rational coordinate cuts, this shows that the $Y_i$
are independent. Let $\mu=\mathbb EY_i$,
$\sigma^2=\mathbb E(Y_i-\mu)^2$. Symmetry of $Y_a-Y_b$ and
\eqref{sandwichflags} give
\[
      2\sigma^2=\mathbb E(Y_a-Y_b)^2\ge
               2\Pr(Y_a-Y_b\ge1)\ge 2rA(e_a-e_b,1)>0.
\]
Both $\mu$ and $\sigma$ depend only on the common marginal law.

For finitely supported real $\xi$ define
\begin{equation}\label{regcuts}
 q_\xi(t)=
     \bigcap_{\substack{s\in\Q\\s<\sigma t+\mu\sum_i\xi_i}}
                               A(\xi,s).
\end{equation}
Here and henceforth monotone countable intersections and sums in
the rank lattice are limits in rank distance; they exist
by completeness and telescoping, and are infima or suprema
by closedness of the order. By closedness of neutrality
and continuity of permutations, the limit in
\eqref{regcuts} is neutral and supported on
$\{i:\xi_i\ne0\}$.

For a prescribed finite collection of directions and
thresholds, include all cuts needed in \eqref{regcuts} in
the countable list. The joint ranks of the resulting steps
are the joint probabilities of
\[
                  \sum_i\xi_i Z_i\ge t,\qquad
                  Z_i=(Y_i-\mu)/\sigma ,
\]
since \eqref{sandwichflags} and intersection from below
in the threshold give exactly this event, even at an atom;
finite intersection is continuous for the rank metric.
This proves left continuity of the decreasing flags and
the two end limits. For a second direction $\eta$ the
joint second moment is $\sum_i\xi_i\eta_i$, and
\[
 \mathbb E\left(\sum_i\xi_i Z_i\right)^4
     =3\left(\sum_i \xi_i^2\right)^2+
                   (\mathbb EZ_i^4-3)\sum_i\xi_i^4,
\]
by expansion and independence, as $\mathbb EZ_i=0$,
$\mathbb EZ_i^2=1$. Thus the constant $\max(3,\mathbb EZ_i^4)$
works for all finite sets.

Each permutation of the binary vectors and its inverse act with neutral
graph. A permutation acting only on a finite set $I$ maps
a subspace supported on $J$ to one supported on $I\cup J$
by the graph formula, and fixes it if $I\cap J=\emptyset$,
by preservation in both directions. On a set of constancy
of $\xi$ it preserves the individual cuts in
\eqref{regcuts} by the ring relations. A permutation of
the binary coordinates transports $\xi$ by relabeling,
since the corresponding permutation of the coefficient
indices fixes the cuts and their product acts by site
permutation; $\sum_i\xi_i$ is unchanged. These assertions
pass to the regularized flags by the isometry property.

\begin{theorem}\label{chargedmodel}
Under the integral tensor input \eqref{twopublic}, for
each fixed number field $K$ there exists a complete
rank system with all the following properties together.
\begin{enumerate}
\item It has the degrees of Section~\ref{jointselect} and
the fixed ring of finitely supported operators in
Section~\ref{initialaction}, including the factorial actions
of Section~\ref{operatorlimit} with their specified bounds,
and satisfies \eqref{fibredeg}, \eqref{newdiagonal},
\eqref{restrictedgraph} and \eqref{newpack}.
\item It satisfies the rank, degree and quotient-slope
laws of Theorems~\ref{jointind} and~\ref{tensorfinal}.
The bounds of Lemma~\ref{bothbounds} hold.
\item The laws of Section~\ref{charges} hold on each
finite set of binary sites, with one fourth moment
constant, neutral steps, and isometric actions preserving
all degrees. These sites can be taken disjoint from
any prescribed countable set of sites, in particular
from one supporting a chosen factorial matrix action.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) and (2) were proved above; (3) follows from
\eqref{regcuts} and the permutation calculation, and fresh
sites exist since the site set is uncountable. The
representation of the matrix ring need not be faithful;
its graph identities and specified degree bounds are
exactly the properties preserved throughout the
maximizations.
\end{proof}

\section{Rescaling and taking limits}\label{scaledlimits}
\sectionopening{In this section, we construct limits of systems whose degrees are divided by changing scales, and show in Theorem~\ref{scaledworld} that the array inequality and the slope laws of Theorem~\ref{tensorfinal} persist in the limit.}
A second type of limit is needed when heights are measured
on changing scales. We give the details since a strict loss of height at the
limit of an arbitrary representative can affect the tensor
argument. We pass an inequality for maxima to the limit
and deduce the slope laws from it; this avoids proving in
advance that tensor products of minimizing representatives
are minimizing.

\subsection{A finite form of the array inequality}\label{finitearray}
\sectionopening{In this subsection, we derive the implication \eqref{polygoncap}--\eqref{polygonarray} from Lemma~\ref{bothbounds}, show that it suffices for Theorem~\ref{tensorfinal}, and check that it survives division of all degrees by a common scale.}
Use $F,G,g,\mathcal B$ as in Section~\ref{twofunctions}.
Let
\[
         R_0>b(D)+2A+|w|,\qquad
         f(z)=\sup_P\big(F(P)-z\,rP\big).
\]
In this section suprema involving a degree range over
finite-degree subspaces only. If on $[-R_0,R_0]$
\begin{equation}\label{polygoncap}
         g(\mu)\le c_0+c_1\mu+\sum_{j=1}^k h_j(\mu-z_j)_+,
                  \qquad h_j\ge0 ,
\end{equation}
then for all finite-degree array subspaces $U$
\begin{equation}\label{polygonarray}
         \mathcal B(U)\le N c_0+c_1 F(\top)+\sum_{j=1}^k h_j f(z_j).
\end{equation}
Indeed, in the system just constructed apply
Lemma~\ref{bothbounds} with meshes so small that all
$\mu_i\in[-R_0,R_0]$; the affine terms telescope.
Conversely, \eqref{polygonarray} for all such bounds
suffices for Theorem~\ref{tensorfinal}, given
\eqref{prodrk}, closed degree superlevels and the
elementary degree axioms: use \eqref{tworamps} for
\eqref{polygoncap}; the proof of \eqref{oneramp} bounds
each competitor, so $f(s-b)\le (T-a-s)x'+f'+2m$ for
$s\in\{0,B\}$, and \eqref{cornertransfer} follows.

The implication \eqref{polygoncap}--\eqref{polygonarray}
persists if every degree, including that of divisors, is
divided by a common $l>0$: to apply it before division,
multiply $A,w,C,u$, the prices $\mu,z_j$, $R_0$ and $c_0$
by $l$, keeping $c_1,h_j$; both sides of each inequality
are multiplied by $l$.

\subsection{The scaled system}\label{scalesystem}
\sectionopening{In this subsection, we build the scaled system from complete rank systems with scales $l_j$ along an ultrafilter, defining its divisors, retained subspaces, height and volumes, and checking \eqref{prodrk}.}
For each integer $j\ge1$ take a complete rank system with
sites $\R$, countable supports and invariant degrees as in
Theorem~\ref{chargedmodel}. We need the elementary degree
and rank properties, density of finite-degree subspaces,
neutral isomorphisms as in \eqref{newpack},
\eqref{prodrk} and the implication
\eqref{polygoncap}--\eqref{polygonarray}; the operator
ring and flags need not be supplied anew at each step.
Allow the divisors at stage $j$ to form a vector
sublattice of the real functions on a set of places, with
degree a positive (i.e.\ nonnegative on nonnegative
functions) linear functional. Take scales $l_j>0$ and a
free ultrafilter $\mathcal U$ on $\mathbb Z_{\ge1}$. Bars
denote division of degrees, heights and volumes by $l_j$;
ranks are unchanged. Limits and eventual bounds in this
section are along $\mathcal U$.

A divisor in the new system is a sequence $D=(D_j)$ with
$\overline{\deg}_j|D_j|$ eventually bounded, with the
pointwise order on the full sequence and degree
$\lim_j\overline{\deg}_j D_j$. This is a vector sublattice
by $|D_j\vee E_j|\le |D_j|+|E_j|$ and the analogous
inequalities for addition and scalar multiplication. No
divisors of degree zero are identified. For a finite list
$D$, $\bar b_j(D_j)\to b(D)$.

In each arity take sequences of subspaces modulo vanishing
limiting rank distance, and retain the closure of those
with eventually bounded scaled heights. Equivalently,
$(X_j)$ is retained iff
\begin{equation}\label{tamelim}
 \begin{gathered}
  \text{for every }\delta>0\text{ there is }B<\infty
       \text{ such that eventually there is }Y_j\\
  \text{with }\operatorname{dist}(X_j,Y_j)\le\delta
          \quad\text{and}\quad \bar H_j(Y_j)\le B .
 \end{gathered}
\end{equation}
(take such $Y_j$ on the indicated set and zero elsewhere;
conversely approximate within $\delta/2$ in the limit
metric).

Every sequence has a common countable support, the index
set being countable. The ambient quotient is complete by
the diagonal argument of Section~\ref{optcompact}, hence
so is the retained part. Products, intersections, integer
images and preimages are defined termwise; they preserve
bounded scaled heights by the product and unweighted
fibre inequalities (with products with top, kernel cuts
and projection for inverse images), hence the closure by
continuity. The generic-tuple construction of
Lemma~\ref{genericgroup} realizes the result by actual
subgroups. Site permutations act termwise.

For a class $X=[X_j]$ let $H(X)$ be the infimum of
$\lim_j\bar H_j(Y_j)$ over representatives of $X$ with
eventually bounded scaled height ($\inf\emptyset=+\infty$).
For $h\in\R$,
\begin{equation}\label{recoverheight}
 \begin{split}
   H(X)\le h\quad\Longleftrightarrow\quad
     &\text{for every }\delta>0\text{ eventually some }Y_j
                      \text{ satisfies}\\
     &\operatorname{dist}(Y_j,X_j)\le\delta,\qquad
                                  \bar H_j(Y_j)\le h+\delta .
 \end{split}
\end{equation}
($\Rightarrow$) take a representative within $\delta/2$
of the infimum in limiting height. ($\Leftarrow$) at stage
$j$ take the largest $k\le j$ for which the two conditions
can be met with $\delta=1/k$, and zero if there is none;
since $k\to\infty$, the resulting sequence represents $X$
and attains the bound. Thus every finite infimum is
attained; call such representatives optimal, and take
them of finite height at every index (zero outside a set
in the ultrafilter if necessary). The same equivalence
gives lower semicontinuity: approximate $X$ within
$\delta/3$ by a class in the given height sublevel and
apply the right side there with $\delta/3$.

Define
\[
       V_D(X)=\lim_j\bar V_{j,D_j}(X_j),\qquad
       d_D(X)=V_D(X)-H(X)\quad(H(X)<\infty).
\]
The limit $V_D$ is independent of the representative by the bound
$\bar b_j(D_j)$ on the Lipschitz constants and
$V(0)=0$. So optimal representatives give convergence of
the degrees for every fixed divisor list, and any
representative of bounded scaled height gives at most the
limiting degree. Product, translation and the diagonal
law hold for the volumes by termwise limits; so does
\eqref{placelocal}, since by the pointwise convention
disjoint place supports of increments are disjoint at each
stage, and heights cancel in that identity. For
\eqref{fibredeg} take optimal representatives at the two
inputs: the two outputs have bounded scaled height, hence
finite limiting height, integrality holds termwise by the
choice of the divisor order, and the two limiting degrees
on the right can only increase. Product additivity for
heights: take optimal representatives of both factors,
and for the reverse bound split by first projection as in
Section~\ref{optcompact}. Neutral isomorphisms
\eqref{newpack} pass by taking the termwise graph and
source subspace for each fixed $m$: both projections,
their images and the zero kernels pass exactly, and the
limiting graph is neutral.

For \eqref{prodrk}, let the two classes have disjoint
countable supports $I,J$. Representatives of the first
class can be relabeled by one permutation fixing $I$
pointwise so that their common countable support lies in
$I\cup I'$, $I'$ fresh countable and disjoint from
$I\cup J$; the limiting class is unchanged by definition
of support. Likewise for the second class with $J$ and a
fresh $J'$ disjoint from the rest. Then the
representatives have disjoint supports at every stage,
and termwise factorization gives \eqref{prodrk}. This
works for two finite lists of classes supported on the
respective sets and preserves optimality, since
permutations preserve scaled heights.

\subsection{Convergence of the maxima}\label{limmax}
\sectionopening{In this subsection, we prove the convergence \eqref{limitfg} of the stage maxima and deduce Theorem~\ref{scaledworld}, that the scaled system satisfies \eqref{polygoncap}--\eqref{polygonarray}.}
Fix endpoint data for $F,G$ in the limit and take
representatives of their pairs of marks with disjoint
supports across the lists, as above. Let $F_j,G_j,f_j,g_j$
be formed at stage $j$ with the scaled degrees, these
representatives, the component divisors and the same real
coefficients. We claim
\begin{equation}\label{limitfg}
                f_j(z)\longrightarrow f(z),\qquad
                g_j(\mu)\longrightarrow g(\mu)
\end{equation}
uniformly on compact price intervals, along $\mathcal U$.

It suffices to prove the first assertion at fixed $z$:
the second has the same proof with opposite price sign,
and the Lipschitz constants $N,n$ give uniformity by
finite nets. An optimal representative of each
finite-height competitor in the limit gives convergence of
its objective, proving the lower bound. Conversely choose
a competitor at stage $j$ within $1/j$ of $f_j(z)$. These
suprema are $\ge0$ and eventually bounded above by
\eqref{degupper}; all other terms, including the scaled
volumes, are bounded, so the scaled heights of the
competitors are eventually bounded and define a
finite-height limit whose objective is at least the limit
of the stage objectives. No bound on the heights of the
marks was needed.

\begin{theorem}\label{scaledworld}
The scaled system satisfies
\eqref{polygoncap}--\eqref{polygonarray}, hence all the
degree and slope identities of Theorem~\ref{tensorfinal}.
The construction may be repeated with new scales.
\end{theorem}
\begin{proof}
Fix \eqref{polygoncap} in the limit. By the strict
inequality defining $R_0$, this radius is eventually
admissible, and by \eqref{limitfg}, for each $\delta>0$
the same bound with $c_0+\delta$ in place of $c_0$
eventually holds for $g_j$ on the whole interval. Apply
the scaled stage inequality to an optimal representative
of $U$; all its terms converge by \eqref{limitfg} and the
degree and rank formulas, in particular
$F_j(\top)\to F(\top)$ since $H(\top)=0$. The loss is
$N\delta\to0$. Now Section~\ref{finitearray} applies, and
all hypotheses used in Section~\ref{scalesystem} hold for
this limit.
\end{proof}
This persistence concerns the listed rank and degree laws.
To retain graph bounds given by divisors $B_j$ as a
divisor bound in the limit we require $\deg_j|B_j|/l_j$
to stay bounded; the graph degree then passes by the
representative comparison and the upper bound zero for a
graph over a full source of weight zero. Neutral
isomorphisms satisfy this condition.

\subsection{Section counts on a fixed interval}\label{limitsections}
\sectionopening{In this subsection, we show that optimal representatives are compatible with meets, sums and tensor products, and prove the limit formula \eqref{limhzero} for the section counts $h^0_D$ on a fixed interval.}
Let $B\le Y$ have finite height in the scaled limit, with
optimal representatives $B_j,Y_j$. If two optimal
representatives have comparable limits, their termwise
intersection and sum are optimal for the smaller and the
larger limit, respectively: the sum of their scaled
heights is at most that of the two original sequences,
and each limiting height is at least its optimum, so
both are optimal. In particular we may assume
$B_j\le Y_j$, replacing $B_j$ by the intersection.

The argument only requires equality in the limiting height
submodularity relation. E.g.\ if $P,Q$ have disjoint
supports in the limit and $P_j,Q_j$ are optimal, then
$P_j\boxtimes Q_j$ is optimal, even without disjointness
at the stages: apply the observation to the two repeated
spaces, optimal by product additivity, the height equality
for their intersection and sum following from
\eqref{cornerexact} for $[P,\top]$ and $[Q,\top]$. This is
a consequence of Theorem~\ref{scaledworld}, so it need not
be assumed in proving the limit theorem.

For weights $D$ put
\[
 h^0_D(B,Y;v)=
   \sup_{B\le V\le Y}\{d_D(V)-d_D(B)+v(rV-rB)\}
\]
over finite-height $V$. With \emph{unscaled} degrees at
each stage on the left, whenever $v_j\to v$,
\begin{equation}\label{limhzero}
       \lim_j\frac{h^0_{D_j}(B_j,Y_j;l_jv_j)}{l_j}
                                  =h^0_D(B,Y;v).
\end{equation}
Lower bound: for an optimal representative $V_j$ of a
competitor $V$, $(V_j\cap Y_j)+B_j$ is optimal by the
preceding observation applied twice and lies in the stage
interval. Upper bound: take a competitor in that interval
within $1/j$ of the scaled supremum; its scaled height is
eventually bounded by the bound for $B_j$, the volume
bounds, the bound on $v_j$ and nonnegativity of the
supremum, and its limit lies in $[B,Y]$ with objective at
least the limiting objective. This proves \eqref{limhzero}. Put
\[
 h^1_D(B,Y;v)=h^0_D(B,Y;v)
              -d_D(Y)+d_D(B)-v(rY-rB).
\]
Subtracting the objective at $Y_j$ and using optimality of
the endpoint representatives gives the same limit for
$h^1$. In particular $v_j=v=-a$ in \eqref{limhzero} shows
that the upper slope bound $a$ is equivalent to the stage
inequalities \eqref{approxupper} with the scaled degrees
and the same $a$, eventually for every fixed $m>0$; the
set of indices in the ultrafilter may depend on $m$, and
no simultaneous selection for all $m>0$ is asserted.

\paperpart{Local reductions and a faithful family}\label{part:faithful}
\section{Local ranks from the degree of a graph}\label{localrank}
\sectionopening{In this section, we define local ranks through volumes of graphs, prove in Theorem~\ref{redtensor} that ranks of tensor products remain multiplicative after reduction, and bound the distance of reductions in terms of depth.}
We construct a reduction at any nonnegative divisor
$V$ of degree $\nu>0$ in the systems of
Theorems~\ref{chargedmodel} and~\ref{scaledworld}. The
one-place case is $V=\Delta[\pp]$ with $\deg[\pp]=1$,
$\Delta>0$. The essential distinction is between the rank
of an image before reduction and the rank of the image of
the reduced domain. The construction uses only volumes of
graphs, also for the tensor comparison after reduction.

\subsection{The rank of a list of forms}\label{localforms}
\sectionopening{In this subsection, we define the local rank $R_X(f)$ of a list of forms through the volume of the graph $\Gamma_X(f)$, and prove its rank rules in Lemma~\ref{rowrules}, including the cost estimate \eqref{localcost}.}
For a subspace $X$ and an integer matrix $f$ on its
ambient coordinates, set
\begin{equation}\label{localrow}
 \begin{split}
       \Gamma_X(f)&=\{(x,fx):x\in X\},\\
       \ell_V(f;X)&=-V_{(0,-V)}(\Gamma_X(f)),\qquad
       R_X(f)=\ell_V(f;X)/\nu ,
 \end{split}
\end{equation}
where in a pair of weights each weight is repeated over
the indicated block and $V_{(0,-V)}$ is the volume
function; this makes sense also if $H(X)=+\infty$. Let
$(f,g)$ be the rows of $f$ followed by those of $g$, and
\[
                R_X(g\mid f)=R_X(f,g)-R_X(f).
\]
We record the elementary rules needed to interpret $R_X$
as a rank. Volume is increasing in the weights, by
\eqref{fibredeg} for the identity and density. For lists
$D,E$ of the same length,
\begin{equation}\label{listmod}
         V_D(X)+V_E(X)\le V_{D\wedge E}(X)+V_{D\vee E}(X).
\end{equation}
First let $H(X)<\infty$. Apply the integral sum map from
$X\times X$ with weights $(D,E)$ to the ambient power with
weights $D\vee E$; its kernel identifies with $X$ at
weights $D\wedge E$. Degree check, including incomparable
weights: $x\mapsto(x,-x)$ is integral from $D\wedge E$,
giving the lower bound; for $D\le E$ (resp.\ $E\le D$)
first (resp.\ second) projection gives the upper bound,
and the two projections can be mixed coordinate by
coordinate if in each coordinate the two weights are
comparable. Otherwise fix an incomparable coordinate and
all other weights; starting both copies there at their
minimum, the two increments on the two copies have
disjoint place supports, so by \eqref{placelocal} the
degree after both increments is the sum of the two degrees
after single increments minus the starting degree. Each
term has one fewer incomparable coordinate and the same
minima; induction gives the kernel degree. Subtract the
heights to obtain \eqref{listmod}, and pass to all $X$ by
continuity.

\begin{lemma}\label{rowrules}
For all $X$, $R_X$ vanishes on the empty list and
depends only on the integer span of the rows.
\begin{enumerate}
\item $0\le R_X(f)\le r(fX)$, with $R_X(1)=rX$.
For finite-height $X$,
\begin{equation}\label{localcost}
    \nu\big(r(fX)-R_X(f)\big)
        \le H(X)-H(X\cap\ker f)-H(fX).
\end{equation}
\item $0\le R_X(g\mid f,h)\le R_X(g\mid f)$.
\item If an integer matrix $T$ sends $Y$ into $X$, then
\begin{equation}\label{localrestriction}
                R_Y(gT\mid fT)\le R_X(g\mid f).
\end{equation}
In particular an integral change of variables invertible
by an integer matrix on the indicated domains preserves
the values, with the rows transformed accordingly.
\item For independent blocks of variables,
$R_{X\times Y}(f\oplus g)=R_X(f)+R_Y(g)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For coordinate insertions and deletions mutually inverse
on the graph and integral at the indicated weights,
degrees agree by \eqref{fibredeg} applied to each
injection, and likewise at zero weights, so volumes agree.
This holds at finite height, and then by continuity
(approximating the original domain) whenever the
insertions are integer linear functions of the other
coordinates. In particular adding a row in the integer
span of the output rows costs nothing, and extra outputs
at weight zero may be inserted using the input
coordinates. So rank depends only on the integer row span.

Nonnegativity follows from weight monotonicity. For
finite-height $X$,
\[
         d_{(0,-V)}(\Gamma_X(f))=-H(X)-\ell_V(f;X)
\]
by first projection and the inverse graph insertion at
zero weights. Projection onto the output gives the upper
bound $-H(X\cap\ker f)-H(fX)-\nu r(fX)$, proving
\eqref{localcost}. To bound $\ell_V$ above: by common
translation the increment from $(0,-V)$ to zero on the
graph is $\le\nu$ times its rank, and on the subgraph over
$X\cap\ker f$ it is zero. More precisely, the increment on
a larger subspace minus that on a contained one lies in
$[0,\nu\cdot(\text{rank difference})]$: the lower bound is
the increasing increment property of
Section~\ref{jointselect}; for the upper bound extend the
increase of the output weights to a common increase of
both blocks by $V$ and apply the same property to the
additional increment. For nested subspaces of arbitrary
height approximate both by finite-height subspaces,
intersecting the first approximation with the second to
keep the inclusion. This proves $R_X(f)\le r(fX)$. For
$f=1$ the right side of \eqref{localcost} is zero, giving
equality by density.

On a common graph carrying the rows $f,g,h$ give weight
$-V$ to the selected outputs and $0$ to the others; by the
above, $-\text{volume}/\nu$ is the rank of the selected
list. Weight monotonicity and \eqref{listmod} for the
selections $(f,g)$ and $(f,h)$ give (2). Products of
graphs give (4).

(3): $\nu R_X(g\mid f)$ is the volume increment on
$\Gamma_X(f,g)$ when the $g$ outputs are raised from $-V$
to zero with the $f$ outputs kept at $-V$; hence it
increases with the domain. In $Y\times X$ restrict the
domain to the graph of $T$ on $Y$, with rows $f,g$ on the
$X$ coordinates. There the rank increment is
$R_Y(gT\mid fT)$, by insertion and deletion of the $T$
outputs at zero weights; on the whole product it is
$R_X(g\mid f)$. This proves \eqref{localrestriction}.
\end{proof}

\subsection{Presenting the reduced subspaces}\label{formalred}
\sectionopening{In this subsection, we present reduced subspaces by sources, equations and output forms, define their rank $\rho$ by \eqref{presrank}, introduce the sum and order of presentations, and show that the rank is strictly increasing and modular.}
A presentation $P$ consists of a source subspace $X$,
a list of equations $f$ on it and a list of output
forms $p$, all integer linear, written formally as
\[
                p(x),\qquad x\in X,\quad f(x)=0 ,
\]
with rank
\begin{equation}\label{presrank}
                         \rho(P)=R_X(p\mid f).
\end{equation}
For several presentations always use separate variables,
the product of the sources and all equation blocks, and
let $\rho(p,q,\ldots)$ be the rank of the joint outputs,
equations suppressed. E.g.\ $\rho(p,q)=\rho(P)+\rho(Q)$ by
Lemma~\ref{rowrules}(4), and adding an unused independent
presentation has no effect. Put
$\rho(p\mid q)=\rho(p,q)-\rho(q)$ (impose $q=0$ as an
extra equation). By part 2 of the lemma, rank
increments are $\ge0$ and decrease under conditioning on
more rows. Adding to an output a combination of the
equation rows changes no rank. In two copies of the same
presentation the variables can be changed by
$(x,x')\mapsto(x+x',x')$ and its inverse, since the source
is a subgroup, the equation span is unchanged and
\eqref{localrestriction} applies both ways.

For outputs of equal arity let $P+Q$ have output $p+q$,
and
\[
                    P\le Q\quad\Longleftrightarrow\quad
                    \rho(p+q)=\rho(q).
\]
Then $\rho(P+Q)\ge\max(\rho(P),\rho(Q))$ (e.g.\ set the variables of $P$ to
zero in \eqref{localrestriction}, keeping all equations as
conditioning rows), and $\rho(P+P)=\rho(P)$ by the change
of variables above. For three presentations of common
output arity,
\begin{equation}\label{excessred}
    \rho(p+q+t)-\rho(q+t)\le \rho(p+q)-\rho(q).
\end{equation}
Indeed the left side is $\rho(p)-\rho(p\mid p+q+t)$ by row
operations and independent blocks, and conditioning also
on $t$ decreases the last term to $\rho(p\mid p+q)$.

So if $P\le Q$, removing $P$ from any sum containing $Q$
does not change its rank. Hence transitivity: if also
$Q\le T$ then $\rho(P+T)\le\rho(P+Q+T)=\rho(T)$. Identify
$P,Q$ if $P\le Q\le P$, equivalently if they are
comparable of equal rank. Then $P+Q$ is the least upper
bound: it dominates each input since
$\rho(P+P+Q)=\rho(P+Q)$, and if $P,Q\le T$ both can be
removed from $P+Q+T$. The zero output is zero; the
identity on the ambient power without equations is top,
since no $n$-row output has rank $>n$, even before
conditioning.

The meet is the presentation on the product with extra
equation $p-q=0$ and output $p$, of rank
\begin{equation}\label{redmeet}
             \rho(p\mid p-q)=\rho(P)+\rho(Q)-\rho(P+Q).
\end{equation}
Here changing signs is an invertible change of variables.
It lies below $P$, since for an independent copy $p'$,
$\rho(p+p'\mid p-q)\le\rho(p+p')=\rho(P)$, and below $Q$
by switching outputs modulo the new equation. If
$T\le P,Q$, adding $T$ to the meet gives rank
\[
 \rho(p+t\mid p-q)
    =\rho(p+t,q+t)-\rho(p-q)
    \le \rho(P)+\rho(Q)-\rho(P+Q),
\]
by subadditivity of joint rank. This proves the meet
assertion, so the rank is strictly increasing and modular.

\subsection{Linear operations and realization}\label{localreal}
\sectionopening{In this subsection, we define images, inverse images and products of presentations, realize the completed lattice by an abelian group $W_V$, and show that reduction $X\mapsto\bar X$ is a contraction, exact on neutral subspaces.}
For an integer matrix $A$ let $AP$ have output $Ap$. This
respects order:
\[
        \rho(p+q\mid A(p+q))\ge \rho(q\mid Aq)
\]
by setting the variables of $P$ to zero in
\eqref{localrestriction}, so
$\rho(Ap+Aq)-\rho(Aq)\le \rho(p+q)-\rho(q)$; this also
bounds the image distance by the input distance.

For $A$ with $n$ input coordinates, $A^{-1}Q$ has output a
fresh unrestricted $n$-tuple $x$ with extra equation
$Ax-q=0$, and rank
\[
                  n+\rho(Q)-\rho(A\top+Q).
\]
Adding $P$ of arity $n$ to it changes the rank by
$\rho(Ap+q)-\rho(q)$, since
\[
     \rho(x+p,Ax-q)=\rho(x+p,Ap+q)=n+\rho(Ap+q),
\]
where for the second equality replace $x$ by $x-p$ on the
product of the sources, which is invertible and changes
none of the original equations. Thus
$P\le A^{-1}Q\iff AP\le Q$, so inverse images are well
defined. They do not increase distances: for nested
inputs by the displayed rank formula and monotonicity of
the sum, in general by comparing through the meet.

Products concatenate outputs on separate sources, and
$(p_1,p_2)\le Q_1\times Q_2\iff p_i\le Q_i$ for $i=1,2$:
$\Rightarrow$ by projection, $\Leftarrow$ by
$\rho(p_1+q_1,p_2+q_2)\le\rho(p_1+q_1)+\rho(p_2+q_2)$.
Also $P\cap A^{-1}Q$ is presented by $p$ with extra
equation $Ap-q=0$: the meet imposes $p=x$ and $Ax=q$;
after substituting $x-p$ as an independent unrestricted
block, its sole constraint is to vanish, and it can be
deleted. Consequently
\[
 A(P\cap A^{-1}Q)=AP\cap Q,\qquad
 \rho(P\cap A^{-1}Q)=\rho(P)+\rho(Q)-\rho(AP+Q),
\]
using $\rho(p,Ap-q)=\rho(p,q)$; $Q=0$ gives rank-nullity.

The witness identity \eqref{projidentity} holds here too:
if $Y$ has output $(y_1,y_2)$ and $T$ output $t$, the
presentation of the left side has fresh block $x$ and
extra equations $At=y_1$, $x=y_2$; eliminating the second
equation and the unused $x$ as above leaves exactly the
right side. A presentation whose second output has rank
zero is the product of its first output with zero: it is
contained in that product by the marginals, and has the
full rank of that product by subadditivity and projection.

Take the metric completion of this lattice for the rank
distance. Meets and sums are contractions in each
variable by modularity; products by rank additivity and
$(P\cap P')\times Q\le(P\times Q)\cap(P'\times Q)$; the
bounds for images and inverse images were given above.
Strictness after completion follows from the distance
formula. The rank, projection and witness identities
persist; e.g.\ the assertion on a zero second output
follows again by subadditivity and projection, and the
adjunction for images and inverse images from
monotonicity and $AA^{-1}Q\le Q$, $P\le A^{-1}AP$, which
pass by continuity. The graph of an integer map on a
presentation has output $(p,Ap)$, so the usual graph and
composition identities hold and persist. These are the
properties used in the proof of Lemma~\ref{genericgroup};
that construction gives an abelian group $W_V$ with a
complete lattice of specified subgroups of each finite
power realizing these presentations and their limits.
For completeness: an arbitrary join is the limit of
increasing finite joins whose ranks tend to the supremum
of the finite join ranks; it dominates each member, since
adjoining that member cannot increase the rank, and lies
below every upper bound. Meets are dual.

Let $\bar X$ have source $X$, no equations and identity
output. Then
\begin{equation}\label{redidentity}
     \rho(\bar X)=rX,\qquad
     \rho(f\bar X)=R_X(f),\qquad
     fX\le Y\ \Longrightarrow\ f\bar X\le\bar Y.
\end{equation}
For the implication, $(x,y)\mapsto(x,fx+y)$ is an
invertible integer change of variables on $X\times Y$ if
$fX\le Y$, so $\rho(f\bar X+\bar Y)=rY$. Products, zero
and top reduce to products, zero and top. In particular
$\overline{X\cap Y}\le\bar X\cap\bar Y$, so reduction is a
contraction. For an integer matrix $f$,
$\overline{\Gamma_X(f)}$ is the graph of $f$ on $\bar X$
by inclusion and equality of ranks. If $X$ is neutral,
then $f\bar X=\overline{fX}$ by \eqref{localcost} and
equality of ranks, and
$\overline{X\cap\ker f}=\bar X\cap\ker f$ by rank-nullity.

\subsection{Independence after reduction}\label{redproduct}
\sectionopening{In this subsection, we prove Theorem~\ref{redtensor}: for $Z$ generated by reductions supported in $I$ and $Y$ supported off $I$, the rank of $Z\boxtimes\bar Y$ is $\rho(Z)\,rY$.}
The same $\nu$ enters both factors below, so the two
reductions cannot be treated as independent changes of
coefficient field; instead the corner identity
\eqref{cornerexact} computes the needed rank.

\begin{theorem}\label{redtensor}
Let $Z$ belong to the closed family generated from
reductions of subspaces with a countable support contained
in $I$ by products,
meets and integer images and inverse images. If $Y$
has support disjoint from $I$, then
\begin{equation}\label{redtensorformula}
                    \rho(Z\boxtimes\bar Y)=\rho(Z)\,rY .
\end{equation}
\end{theorem}
\begin{proof}
It suffices to treat a presentation with source $X$
supported in $I$, equations $f$ and output $p$ of arity
$k$: finite combinations of the generators have this form
by the explicit formulas above, and by continuity their
closures form a family closed under the indicated
operations.

Let $N$ be the arity of $Y$ and $y=rY$. In the original
system form two nested graphs in $x\in X$ and an auxiliary
$k$-tuple $v$,
\[
   A=\{(x,v,fx,px-v):v\in W^k\},\qquad
   A'=\{(x,0,fx,px)\},
\]
and let $D$ be the weights $0$ on the two input blocks and
$-V$ on the two output blocks. Then
\[
       -V_D(A')/\nu=R_X(f,p),\qquad
       -V_D(A)/\nu=R_X(f)+k ,
\]
the second since the invertible change $v\mapsto px-v$
makes the output rows the independent pair $fx,v$.

Take $N$ columns of this graph, each row of the auxiliary
block allowed to lie in $Y$. The resulting subspace is
\begin{equation}\label{graphcorner}
             B=(A'\boxtimes\top_N)+(A\boxtimes Y),
\end{equation}
since both summands obey the conditions and any allowed
array splits into its parts with $v=0$ and with $x=0$.
With $D$ repeated on the columns, \eqref{tensorvalue} and
\eqref{cornerexact} give
\begin{equation}\label{volcorner}
           V_{D\boxplus 0}(B)=(N-y)V_D(A')+y V_D(A).
\end{equation}
For finite heights apply those identities at the stated
weights and at zero, and subtract; extend to arbitrary
$X,Y$ by continuity. To keep disjointness, approximate
each by finite-height subspaces and move the parts of the
countable supports of the approximations outside the
original supports into two disjoint fresh sets, fixing
each original support pointwise; distances to the
originals are unchanged.

In the reduced system $L(Z)+R(\bar Y)$ has outputs $px-v$
with $fx=0$ in every column and the rows of $v$ supplied
by independent copies of $\bar Y$. Its rank is the joint
rank of the equation and output rows minus the rank of
the equations, i.e.\ by \eqref{localrow}, \eqref{presrank}
and \eqref{volcorner},
\begin{align*}
       -V_{D\boxplus 0}(B)/\nu-N R_X(f)
       &=(N-y)R_X(f,p)+y(R_X(f)+k)-N R_X(f)\\
       &=(N-y)\rho(Z)+ky .
\end{align*}
Subtracting from $N\rho(Z)+ky$ proves \eqref{redtensorformula}.
\end{proof}

\subsection{Distance and logarithmic depth}\label{reddepth}
\sectionopening{In this subsection, we express the distance of reductions in the original system by \eqref{depthformula}, bound its loss by heights in \eqref{depthsum}, and prove the depth monotonicity \eqref{depthmonotone} and the limit \eqref{depthlim}.}
The distance of two reductions can be computed in the
original system:
\begin{equation}\label{depthformula}
  d_V(X,Y)=\operatorname{dist}(\bar X,\bar Y)
         =2R_{X\times Y}(x-y)-rX-rY ,
\end{equation}
with $x-y$ the difference map, by the sum formula and
\eqref{redidentity}. This is a pseudometric, additive on
products and $\le\operatorname{dist}$. For finite-height
$X,Y$ and finitely many pairwise disjoint divisors
$V_i\ge0$ of degrees $\nu_i>0$,
\begin{equation}\label{depthsum}
 \frac12\sum_i\nu_i
     \big(\operatorname{dist}(X,Y)-d_{V_i}(X,Y)\big)
     \le H(X)+H(Y)-H(X\cap Y)-H(X+Y).
\end{equation}
Indeed $\ell_{\sum V_i}=\sum_i\ell_{V_i}$ by
\eqref{placelocal}; apply \eqref{localcost} to the
difference map, whose kernel has height $H(X\cap Y)$ by
diagonal insertion and projection. Also
\begin{equation}\label{tensordistance}
 d_V(X\boxtimes Y,X'\boxtimes Y)=rY\,d_V(X,X')
\end{equation}
if $X,X'$ have supports disjoint from that of $Y$:
$\overline{X\boxtimes Y}=\bar X\boxtimes\bar Y$ by
inclusion and Theorem~\ref{redtensor}, which applies once
more to $\bar X\cap\bar X'$.

For $0<s\le t$ the depth estimates are
\begin{equation}\label{depthmonotone}
       d_{sV}(X,Y)\le d_{tV}(X,Y),\qquad
       s\big(\operatorname{dist}(X,Y)-d_{sV}(X,Y)\big)
       \le t\big(\operatorname{dist}(X,Y)-d_{tV}(X,Y)\big).
\end{equation}

For $a\ge0$ let $L(a)=\ell_{aV}(f;Z)$. As in the proof of
Lemma~\ref{rowrules}, by comparison with the graph on the
kernel, $L(b)-L(a)\in[0,(b-a)\nu r(fZ)]$ for $0\le a\le b$.
For $h\ge0$ apply \eqref{listmod} on the graph to
\[
              ((b-a)V,-(a+h)V),\qquad (0,-aV),
\]
with minimum $(0,-(a+h)V)$ and maximum $((b-a)V,-aV)$.
Subtracting the common translation $(b-a)V$ in the two
lists where it occurs gives
\[
                 L(a+h)-L(a)\le L(b+h)-L(b).
\]
So $L$ is midpoint convex, continuous by the increment
bound, hence convex by dyadic interpolation; as $L(0)=0$,
$t\mapsto L(t)/t$ is nondecreasing on $t>0$. For the
difference map on $X\times Y$, \eqref{depthformula} gives
\[
 t\big(\operatorname{dist}(X,Y)-d_{tV}(X,Y)\big)
 =2\big(t\,r(X+Y)-L(t)/\nu\big).
\]
The right side is nondecreasing by the increment bound.
After division by $t$ it is nonincreasing by convexity.
These are the two comparisons in \eqref{depthmonotone}.

In the scaled system, if $V$ is represented by $V_j\ge0$
with $\overline{\deg}_j V_j\to\nu>0$, then
\begin{equation}\label{depthlim}
                 d_V(X,Y)=\lim_j d_{V_j}(X_j,Y_j)
\end{equation}
for any retained representatives (using only indices with
$\deg_j V_j>0$), by the volume limit and
\eqref{depthformula}, without optimality of either
representative.

\section{Polynomial sections with arithmetic marks}\label{arithpoly}
\sectionopening{In this section, we realize marked polynomial sections by block matrices of factorial size in the system of Theorem~\ref{chargedmodel}, which is conditional on \eqref{twopublic}, and bound the heights of their jet spaces in Proposition~\ref{opheight}.}
We implement the first algebraic steps of the marked line
construction of \emph{constantterm} \cite{CT} in the system of
Theorem~\ref{chargedmodel}. Fix a site for the action of
$\mathfrak A$ and let $L=n!$ be the internal length at
index $n$. An $a\times b$ block matrix is a sequence of
$aL\times bL$ matrices over $K$ satisfying the uniform
bound \eqref{factorialbound}, with $a,b$ fixed as $n$
varies. Each block gives an operator, so the matrix gives
an additive map $W^b\to W^a$ with finite-height graph,
respecting matrix arithmetic and eventual identities. For
$X$ supported off the chosen site, such a matrix maps
blocks in $X$ to blocks in $X$, by off-support
preservation and closure under addition.

\subsection{Bounds for block matrices}\label{matrixreduce}
\sectionopening{In this subsection, we show that block matrices with a common asymptotic bound have graphs of degree zero, bound the heights of their images by \eqref{blockheight}, and prove in Lemma~\ref{localgraph} that integral operators reduce to operators.}
If all blocks have the same asymptotic upper bound $D$,
then the whole graph $G$ has degree zero at $(0,D)$. Take
the product of the individual graphs, with an input for
each output-input pair, and restrict the inputs to
repetitions of a common $b$-tuple; this input subspace has
degree zero at zero weights by integer insertion and
projection. As in the proof of \eqref{restrictedgraph},
supermodularity and first projection give restricted graph
degree zero. Summing the outputs in each row and keeping
the $b$ inputs is integral at the given weights and
injective on the restricted graph, giving the lower bound
zero; first projection gives the upper bound. Zero block
dimensions are immediate. In particular, for $D\ge0$,
\begin{equation}\label{blockheight}
            H(\operatorname{im}G)\le H(G)\le b\deg D ,
\end{equation}
where $\operatorname{im}G$ is the output projection. Use
the unweighted kernel and image bound, then increase both
blocks to the common weight $D$.

\begin{lemma}\label{localgraph}
Suppose $V\ge0$ has degree $\nu>0$ and $U\ge0$ has
$U\wedge V=0$. If an additive operator from $b$ to $a$
coordinates has a finite-height graph $G$ with
$d_{(0,U)}(G)=0$, its reduction $\bar G$ is the graph
of an additive operator on the reduced powers. If also
$d_{(0,U-V)}(G)=0$, the reduced operator is zero.
\end{lemma}
\begin{proof}
By \eqref{placelocal} and first projection,
\[
     V_{(-V,0)}(G)=d_{(-V,U)}(G)-d_{(0,U)}(G)
                                             \le -b\nu .
\]
The left side is $-\nu R_G(\operatorname{pr}_1)$, by
suppressing the duplicated input coordinates, keeping the
one of lower weight in each pair; this preserves degrees by integral
projection and inverse insertion, also at zero weights.
So the first projection of $\bar G$ has full rank
$b=\rho(\bar G)$, giving the graph assertion. In the
second case
$V_{(0,-V)}(G)=d_{(0,U-V)}(G)-d_{(0,U)}(G)=0$,
so the output projection has rank zero.
\end{proof}

If $\bar G$ is functional with full domain, let $\bar T$
be its operator and $T$ the original one. If $TX\le Y$
then $\bar T\bar X\le\bar Y$: the reduced graph over $X$
lies in $\bar G$ and in $\bar X\times\bar Y$ and has rank
$rX$, hence projects onto $\bar X$. Similarly simultaneous
graphs of several such maps with the same inputs reduce
to the simultaneous graphs: the individual equations hold
by containment, and the ranks agree.

Hence sums and composites agree after reduction whenever
all indicated graphs reduce to operators: for sums use the
integer map adding the two output blocks and keeping the
input; for composition the simultaneous graph of $T$ and
$ST$ satisfies the graph equation for $S$ on its last two
blocks, and this inclusion passes to reduction.

Take $V=\Delta[\pp]$, $\Delta>0$. A block matrix
entrywise integral at $\pp$ reduces to an operator (take a
common asymptotic bound $U\ge0$ with $U_{\pp}=0$). If for
some fixed $e\ge0$ and all sufficiently large $n$ all
entries at index $n$ have $\pp$-adic order $\ge eL$, the
reduced operator is zero for $\Delta\le e\ell_\pp$, since
then $U-\Delta[\pp]$ is also an asymptotic bound. This is
why valuations in a block of length $L$ are measured in
units of $L$.

\subsection{Polynomial and Taylor operations}\label{opTaylor}
\sectionopening{In this subsection, we define the Taylor maps $J_c^m$ and the marked section spaces $\mathcal P_Y(D)$, verify that the polynomial operations used later are admissible block matrices, and prove the flag count \eqref{flagcount}.}
Take $K=F$ with $d=[F:\Q]$. Fix a nonempty finite set
$Y\subset F$ and subspaces $M_c\le W$ for $c\in Y$,
all neutral and supported off the chosen matrix site.
Put $U_Y=\{c\in Y:M_c=W\}$, $n_Y=|Y|$ and $u_Y=|U_Y|$.
In this section a degree parameter $D\in\mathbb Z_{\ge0}$ means $D$
blocks; $W^D$ holds the coefficient tuples of polynomials
of degree $<DL$, ordinary coefficient matrices at index $n$
acting through the block action. The Taylor map $J_c^m$
has $m$ output blocks and scalar entry in row $j$, column
$i$
\[
     \binom ij c^{i-j}\quad(i\ge j),\qquad
     0\quad (i<j),\qquad 0\le j<mL,\quad 0\le i<DL.
\]
Write
\[
 \mathcal P_Y(D)=\bigcap_{c\in Y}(J_c^m)^{-1}(M_c^m),
 \quad f_Y(D)=r\mathcal P_Y(D),\qquad
 S_Y(a,j)=J_a^1\mathcal P_Y(j+1),
\]
with zero sections and rank zero for $D\le0$. For
unrestricted $a$ the value is $V_Y(a,i)=S_Y(a,i n_Y)$, as
in Section~\ref{jets} for ordinary spaces; here a single
input or output block has rank one. Polynomial
descriptions below always specify finite identities of
block operators; membership of the original subspaces is
imposed in $W$, with no ordinary representatives for the
marks.

Size checks for this convention: a sequence of scalar
entries formed by sums of $e^{O(L)}$ terms, each an
integer of modulus $e^{O(L)}$ times a monomial of total
degree $O(L)$ in a fixed finite list of field elements,
satisfies \eqref{factorialbound} (at infinity multiply the
ordinary absolute value bounds before taking the $d$th
power; at a finite prime use the maximum, which is $\le1$
outside the finitely many denominators). Reciprocals of
fixed nonzero elements can be included in the list. This
covers Taylor shifts, dilations by fixed nonzero scalars
in both directions, multiplication by products of powers
$(T-c)^s$ with $s=O(L)$, and inversion of such products at
any other point through order $O(L)$; for the last use
\[
        (a-c+Z)^{-s}=
        \sum_{j\ge0}(-1)^j\binom{s+j-1}{j}
                              (a-c)^{-s-j}Z^j\quad(s>0).
\]
Binomial coefficients with upper index $O(L)$ are
$e^{O(L)}$, and products of a fixed number of these series
up to the specified order satisfy the same bounds. All
constants may depend on the fixed points and block
dimensions. No inverse of an arbitrary growing matrix is
used.

Multiplication by a fixed product of such factors followed
by evaluation of the Taylor coefficients at $c$ is convolution by its
Taylor series at $c$ truncated at the output length. If
the multiplier is nonzero at $c$, this convolution and its
inverse preserve $M_c^m$, since their blocks act off the
support of $M_c$; so the multiplier can be inserted or
removed when checking the conditions at $c$. Divisibility
by $(T-a)^{kL}$ means vanishing of the first $k$ Taylor
blocks at $a$, and the inverse on the kernel is: change to
Taylor coordinates, delete these blocks, change back.
These identities hold in $W$ since the scalar matrix
identities hold at each $n$. If the degree is below the
required order, the kernel is zero.

For $D=mn_Y$ the simultaneous Taylor map at all sites in
$Y$ is invertible: to interpolate at $c$, multiply the
prescribed jet by the truncated inverse of
$\prod_{b\ne c}(T-b)^{mL}$ there, read it as a polynomial
in $T-c$ of degree $<mL$, multiply by that product, and
sum over $c$. This admissible right inverse is a left
inverse at each index by divisibility and degree, hence in
the model. The same holds for any subset of sites and any
common length $\ge0$. If $D\ge m(n_Y-u_Y)$, imposing the
jets only at the restricted sites gives a map that is
split surjective by this interpolation. Thus
\begin{equation}\label{rankpoly}
           f_Y(D)=D-m\sum_{c\in Y}(1-rM_c).
\end{equation}
For $a\in U_Y$ the kernel of the first Taylor block on
$\mathcal P_Y(j+1)$ identifies with $\mathcal P_Y(j)$ by
division by $(T-a)^L$; here the image of an injective block
operator has the rank of its domain by the two integer
projections of its graph. Consequently
\begin{equation}\label{polysteps}
   S_Y(a,j)\le S_Y(a,j+1),\qquad
   \sum_{j=0}^{D-1}rS_Y(a,j)=f_Y(D),\qquad
   S_Y(a,j)=W\quad(j\ge m(n_Y-u_Y)),
\end{equation}
the first by zero padding, the last by \eqref{rankpoly}
for two successive indices. For $0\le D\le m$ the sections
are exactly $(\bigcap_{c\in Y}M_c)^D$: take Taylor
coordinates at each $c$ and invert the triangular change
of basis. All these comparisons hold for marks of
arbitrary height off the matrix site.

\proofstep{Changing the marks}
Let $e(A,B)=rA-r(A\cap B)$. For two marked sets use their
union, padding omitted sites by $W$, with $a$ unrestricted
in both. Then for all $D\ge0$
\begin{equation}\label{stepexcess}
 \sum_{j<D}e(S_Y(a,j),S_{Y'}(a,j))
                \le m\sum_c e(M_c,M'_c).
\end{equation}
Indeed intersecting the two systems of marks gives the
intersection of the sections, with steps contained in both
steps, so by \eqref{polysteps} the left side is at most
the excess of the section spaces; imposing the extra jet
conditions one point at a time loses at most the right
side by rank-nullity. Adding the reverse inequality bounds
the sum of distances. Likewise, for $Z$ supported off the
matrix site,
\begin{equation}\label{excessone}
      \sum_{j<D} e(Z,S_Y(a,j))\le m\sum_c e(Z,M_c).
\end{equation}
For this take all coefficients in $Z$; their images under
Taylor operations lie in powers of $Z$. Imposing the marks
leaves rank $\ge D rZ-m\sum_c e(Z,M_c)$, the successive
kernel calculation on these restricted coefficients holds
unchanged, and the resulting steps lie in $Z\cap S_Y(a,j)$.

At $D=mn_Y$ the same restricted calculation uses full
interpolation inside $Z$, so
\[
          \sum_{j<mn_Y}r(Z\cap S_Y(a,j))
                    \ge m\sum_c r(Z\cap M_c).
\]
Letting $Z$ run through the steps of a centered flag $Q$
supported off the matrix site gives
\begin{equation}\label{flagcount}
              \sum_{j<mn_Y} Q[S_Y(a,j)]
                          \ge m\sum_c Q[M_c],
\end{equation}
for finite flags by summation by parts, the total ranks
being equal by \eqref{rankpoly}; for general flags
truncate and round the weights, then pass to the limit by
domination of the restricted measures by the flag law as
in Section~\ref{charges}.

\subsection{Extension of a prescribed Taylor block}\label{opjet}
\sectionopening{In this subsection, we show that the differential construction of Section~\ref{jets} is one admissible operator with prescribed jet at $a$, and deduce that dilations about unrestricted roots interlace the sampled values.}
For the extension of sections take $a$ unrestricted. Fix
$k\ge1$, let $K_0=kL$, and let $A$, as in Section~\ref{jets}, be an admissible
sequence of scalar $K_0\times K_0$ matrices preserving the
ideals $(Z^j)$ in the truncated polynomial module. At
index $n$ use
\[
 \begin{gathered}
    G(T)=\prod_{c\in Y\setminus\{a\}}(T-c)^{K_0},
    \qquad G(a+Z)^{-1}A(Z^r)=Z^r B_r(Z)\pmod {Z^{K_0}},
       \qquad \deg B_r<K_0-r,\\
    P(a+Z)\longmapsto
     G(a+Z)\sum_{r=0}^{K_0-1}B_r(Z)
                    p_r(Z\,d/dZ)P(a+Z),\\
    p_r(X)=\prod_{\substack{0\le j<K_0\\j\ne r}}
                                      \frac{X-j}{r-j}.
 \end{gathered}
\]
For integral $0\le i<K_0$, $p_r(i)=\one_{i=r}$.
For $i\ge K_0$ cancel factorials to obtain
\[
           p_r(i)=(-1)^{K_0-1-r}
                  \binom ir\binom{i-r-1}{K_0-1-r}.
\]
So these eigenvalues on monomials of degree $O(L)$ are
integers bounded by $e^{O(L)}$; no factorial denominators
remain. The coefficients of the $B_r$ satisfy a common
exponential bound, since the truncated inverse of $G$ does
and $A$ is admissible, and the sum has only $kL$ terms.
With Section~\ref{opTaylor} this proves admissibility of
the full map, whose degree parameter increases by
$\le k n_Y$.

The output has prescribed jet $A$ at $a$ and zero jet of
length $k$ blocks at every other point. At $c\ne a$ the
first $mL$ Taylor coefficients of the output depend only
on those of the input: an input divisible by $(T-c)^{mL}$
loses at most $K_0-1$ orders under each differential
operator and regains at least $K_0$ by multiplication by
$G$. Equivalently, the high-to-low block of the composite
matrix in Taylor coordinates at $c$ is zero; the remaining
block is admissible by the preceding bounds, so it
preserves the repeated mark. For $a\in U_Y$ there is no
mark at $a$ to check. These scalar matrix identities prove
the extension property for all sections in the model.

The section ranks are invariant under an affine change of
variable transporting all the marks: substitution and its
inverse are admissible, and a Taylor coefficient is
multiplied by a power of the nonzero linear coefficient.
Translations preserve the value spaces at the translated
roots. Under a dilation about an unrestricted root, the
first block is acted on by the invertible diagonal matrix
$\operatorname{diag}(c^i)_{0\le i<L}$ for fixed
$c\in F^\times$; it need not preserve the individual step,
but sends $S_Y(a,j)$ into $S_Y(a,j+n_Y)$ by the extension
property with $k=1$, and likewise its inverse. So after
such a change the two sequences of sampled values
interlace with a shift by one sample, and their summed
distances over $0\le i<m$ are $\le2$, by comparing each to
the next step on the other side and telescoping the two
rank increments.

\subsection{Integral jets and their windows}\label{integraljets}
\sectionopening{In this subsection, we form the jet images $F_Y^\alpha$ and their windows $S_{Y,l}^\alpha$, bound their heights by \eqref{jetcost}, and construct the finite-height approximations of Proposition~\ref{opheight}.}
Use the notation of Sections~\ref{poly} and~\ref{jets}
with $L$ for the internal length. For $0\le\alpha\le m$
let $J$ be the block matrix with the identity rows and
entries \eqref{cauchyjet} for $Y$ at a radius
$(\rho,R)$, and $F_Y^\alpha$ its image, of rank
$\alpha n_Y$ by the initial identity rows. Its entries are
integral of ordinary modulus $\le e^{RmL}$ at every
embedding, so \eqref{blockheight} gives
\begin{equation}\label{jetcost}
                 H(F_Y^\alpha)\le d m \alpha n_Y R ,
\end{equation}
the exponent $d$ coming from $|\cdot|_\infty^*$. The
radius $\rho$ is distinct from the rank of a reduction,
here denoted $r_{\rm red}$.

For $0\le l\le m$ let $Q_{Y,l}$, in the $mn_Y$ output
coordinates, impose the repeated marks at the restricted
sites and zero on the first $l$ blocks at the unrestricted
sites; it is neutral. Put
\[
      S_{Y,l}^\alpha=F_Y^\alpha\cap Q_{Y,l},\qquad
      R_Y(\alpha,l)= f_Y((\alpha n_Y-lu_Y)_+).
\]
Then $rS_{Y,l}^\alpha=R_Y(\alpha,l)$. Indeed the free
first $\alpha$ blocks in Section~\ref{poly} are obtained
by simultaneous interpolation followed at each point by
multiplication by an invertible truncated series and
dilation, maps admissible with their inverses by
Section~\ref{opTaylor}; the same partial fraction identity
gives $J$, and dividing by $\prod_{c\in U_Y}(T-c)^{lL}$
removes the first $l$ zero blocks. All transformations
checking the other marks preserve their repeated subspaces
in both directions.

For $l+k\le m$ the projection $w_l$ to the next $k$ blocks
at unrestricted points has kernel $S_{Y,l+k}^\alpha$ on
$S_{Y,l}^\alpha$, and image $W_{Y,l}^\alpha$ given by the
formula for $\Phi_a$ in Section~\ref{jets}; this formula
and its inverse are admissible by the truncated series
estimates above. Keeping one block in place, inserting an
initial block in a later position and zero padding have
entries $0$ or $1$. So the two applications of the
extension property in the proof of \eqref{jetinclusions}
are valid with these marks; in particular the division by
$(T-a)^{pL}$ in the upper inclusion uses a polynomial
whose lower blocks at $a$ are already zero. Consequently
\eqref{jetinclusions} holds verbatim whenever
\[
     \alpha=i+q_l,\qquad
      lu_Y+k n_Y<q_l n_Y\le lu_Y+4k n_Y ,
\]
with the window set to top for $\alpha\ge m$ as in that
proof. For a single set $Y$ and $k=1$, the choice
$q_l=\lfloor lu_Y/n_Y\rfloor+2$ allows the shift $3$
instead of $5$, since then $q_l n_Y\le lu_Y+2n_Y$.

\begin{proposition}\label{opheight}
For $a\in U_Y$ and $0\le i<m$ there are finite-height
subspaces $V'_a(i)$ satisfying
\begin{equation}\label{newheight}
   V_Y(a,i)\le V'_a(i)\le V_Y(a,i+3),\qquad
   \sum_{a,i}H(V'_a(i))\le d R n_Y m^2 .
\end{equation}
For each $a$ the sum over $i$ of the distances from
$V_Y(a,i)$ is $\le3$, also after reduction at
any positive depth.
\end{proposition}

\begin{proof}
Take $k=1$. By submodularity and neutrality
$H(S_{Y,0}^\alpha)\le H(F_Y^\alpha)$. Splitting off each
next window by the unweighted fibre inequality and summing
over $l$,
\[
    \sum_{l<m} H(W_{Y,l}^\alpha)\le H(S_{Y,0}^\alpha)
                            \le d R m\alpha n_Y .
\]
Sum over $\alpha<m$ and fix one $l$ with total window
height $\le d R n_Y m^2$; at this $l$ take $\alpha=i+q_l$
as above. For each selected window take the projections to
the successive points in a fixed order, each restricted to
the kernel of all earlier ones; the images give $V'_a(i)$
with the desired inclusions, since the smaller product
lies inside the window. For $\alpha\ge m$ take top at
every point. The unweighted fibre inequality telescopes
again, giving \eqref{newheight}. The distance bound
follows by nesting and the three-step shift, and the
reduced version by contraction.
\end{proof}

\section{Simultaneous prime estimates and separation}\label{arithprime}
\sectionopening{In this section, we compare reduced jet spaces of a full set with those of its cells at many primes and, under \eqref{twopublic}, prove in Theorem~\ref{eventuallyapart} that marked value lists, averaged over the box, separate id\`ele classes.}

\subsection{Comparison with the separate balls}\label{primeblocks}
\sectionopening{In this subsection, we define the defects $E_{Y,l}^\alpha(\Delta)$ of reduced jet spaces and prove in Theorem~\ref{arithmeticmodel} the simultaneous prime bounds \eqref{opcount} and the value distance bound \eqref{opvalues}.}
Let $X$ have $n_X$ sites with radius $(\rho,R)$.
Use the partitions, cell radii and parameters of
Section~\ref{poly}, with the additional condition
$h m s_\pp\ge1$ for all primes considered, and marks as in
Section~\ref{opTaylor}. Use $A_Y$ and $\mathcal D_\pp$
from Section~\ref{poly} with the new ranks
$R_Y(\alpha,l)$; by the domain rank bound
$0\le R_Y(\alpha,l)\le\alpha n_Y$, so $0\le A_Y\le1$ and
$-1\le\mathcal D_\pp\le1$. Put $b_\pp=h m s_\pp\ell_\pp$.
For a cell $Y$ or the full $X$ and depth $\Delta>0$ at
$\pp$ define
\[
 T_{Y,l}^\alpha(\Delta)=
  \overline{F_Y^\alpha}\cap\overline{Q_{Y,l}},\qquad
 E_{Y,l}^\alpha(\Delta)=r_{\rm red}(T_{Y,l}^\alpha(\Delta))
                                  -R_Y(\alpha,l),
\]
with $V=\Delta[\pp]$. The defect $E$ is $\ge0$, since
$\overline{S_{Y,l}^\alpha}\le T_{Y,l}^\alpha$, and by the
distance formula for a meet it equals
\[
    \tfrac12\big(\operatorname{dist}(F_Y^\alpha,Q_{Y,l})
                       -d_V(F_Y^\alpha,Q_{Y,l})\big),
\]
so it is nonincreasing with depth.

First use the common radius parameter $\rho$ on all sets.
In a cell the defect is unchanged when $\rho$ is replaced
by $\rho_Y$: the diagonal scaling of the jet coordinates
by $(\rho_Y/\rho)^i$ at internal index $i$ and its inverse
are admissible and integral at $\pp$, hence reduce to
mutually inverse operators by Lemma~\ref{localgraph}, and
preserve the repeated marks and the prescribed zero
blocks; the input scaling is also invertible, so the
images for the two radii correspond by this output
scaling, before and after reduction.

For fixed $\alpha,l$, \eqref{depthsum}, neutrality of
$Q_{Y,l}$ and \eqref{jetcost} give
\begin{align}
  \sum_{\pp\in\mathcal T} b_\pp E_{X,l}^\alpha(b_\pp)
         &\le d R n_X m^2,\label{opglobal}\\
  \sum_{Y\in\mathcal B_\pp} E_{Y,l}^\alpha(b_\pp)
         &\le d h n_X m,\label{opcell}
\end{align}
for any finite set $\mathcal T$ of primes as above, with
$\mathcal B_\pp$ the indicated partition at $\pp$; the
second bound uses the cell radii of size
$h^2s_\pp\ell_\pp$ and division by $b_\pp$.

Now compare the jet maps on $X$ and on the separate cells
at logarithmic depth $\Delta=h'ms_\pp\ell_\pp$, $h'\ge h$,
using $\rho$ on every cell; the difference is supported on
the off-diagonal cell blocks. Let $e=\lceil h'ms_\pp\rceil$.
At index $n$, $L=n!$, use the expansion in the proof of
Theorem~\ref{markedcomparison} for \eqref{cauchyjet},
truncated at $eL$ in the summation variable $w$: for $c$
in a source cell $Y$ with center $z_Y\in Y$ and $a\notin Y$,
the two factors for $0\le w<eL$ are
\[
    (-1)^j\binom{j+w}{j}
             \left(\frac{\rho}{a-z_Y}\right)^{j+w+1},
    \qquad
    \one_{w\ge t}\binom wt
             \left(\frac{c-z_Y}{\rho}\right)^{w-t},
\]
with row and column indices $i=\alpha L+j$ and
$v=\alpha L-1-t$ in the notation of \eqref{cauchyjet}.
For targets in $Y$ and all initial identity rows the first
factor is zero.

Both factors are admissible by the size check in
Section~\ref{opTaylor}. By the geometric series
calculation of Section~\ref{poly}, their product through
the $e$ blocks per cell, summed over the cells, differs
from the difference of the jet maps by entries of order
$\ge eL$ at $\pp$; so the product is integral at $\pp$ and
its error reduces to zero. One of its factors may have
poles at $\pp$; to bound the rank after reduction use the
rank bound \emph{before} reduction and the inclusion of
the reduced image in the reduction of that image. Thus the
two reduced jet maps differ by an operator of rank at most
\begin{equation}\label{opdiff}
         e|\mathcal B_\pp|\le 2h'm n_X ,
\end{equation}
using $h'ms_\pp\ge1$.

Each reduced jet map is injective by the identity rows,
so by equality of ranks its image is the reduction of the
original image. The two maps agree on the kernel of the
difference, so their reduced images have equal rank and
distance $\le4h'm n_X$. Intersecting with the common row
conditions preserves this bound, and the resulting ranks
differ by $\le2h'm n_X$, since each directed excess is
bounded by that of the two images before intersection,
hence by \eqref{opdiff}. Put
\[
             \mathcal L_\pp(\alpha,l)
                    =\sum_{Y\in\mathcal B_\pp}R_Y(\alpha,l)
                                             -R_X(\alpha,l).
\]
At $h'=h$ we have proved
\begin{equation}\label{oploss}
 \left|\mathcal L_\pp(\alpha,l)-E_{X,l}^\alpha(b_\pp)
            +\sum_{Y\in\mathcal B_\pp} E_{Y,l}^\alpha(b_\pp)
                                  \right|\le2hm n_X .
\end{equation}

\begin{theorem}\label{arithmeticmodel}
With the preceding assumptions,
\begin{equation}\label{opcount}
\begin{aligned}
 \mathcal D_\pp&\ge-(d+2)h,\\
 \sum_{\pp\in\mathcal T}hs_\pp\ell_\pp
                     (\mathcal D_\pp-2h)_+&\le dR .
\end{aligned}
\end{equation}
For a single $\pp$ suppose moreover that the unrestricted
proportion in every cell differs from that in $X$ by at
most $1/g$, where $m=gk$. Let $Y(a)$ be the cell of $a$.
At $V=h'ms_\pp\ell_\pp[\pp]$ with $h'\ge h$,
\begin{equation}\label{opvalues}
 \begin{split}
  &\frac1{mn_X}\sum_{i<m}\sum_{a\in U_X}
        d_V(V_X(a,i),V_{Y(a)}(a,i))\\
  &\hspace{15mm}\le 10/g+4h'+
           2(g+1)\big(\mathcal D_\pp+(2d+2)h\big).
 \end{split}
\end{equation}
\end{theorem}
\begin{proof}
Average \eqref{oploss} over $\alpha<m$ and $l=jk$,
$0\le j\le g$; the mean of $\mathcal L_\pp$ is
$mn_X\mathcal D_\pp$. Dropping the global defect ($\ge0$)
and applying \eqref{opcell} gives the first inequality in
\eqref{opcount}. Dropping the cell defects ($\ge0$) gives
$mn_X(\mathcal D_\pp-2h)_+\le\langle E_{X,l}^\alpha(b_\pp)\rangle$;
multiply by $b_\pp$, sum and apply \eqref{opglobal}.

For the values use the windows of
Section~\ref{integraljets}. Let $T_l,S_l,W_l$ be the
spaces at fixed $\alpha,Y$ and the indicated depth. In the
reduced system $\ker w_l\cap T_l=T_{l+k}$, since the
relevant kernel cut of $Q_{Y,l}$ passes exactly to
reduction by neutrality. Moreover
$r(w_l T_l)-r(\bar W_l)
=E_{Y,l}^\alpha(\Delta)-E_{Y,l+k}^\alpha(\Delta)$, and the
common subspace $w_l\bar S_l$ has codimension
$\le E_{Y,l}^\alpha(\Delta)$ in $w_l T_l$; so the distance
is at most the sum of the two defects.

For fixed $\alpha$ compare $T_l$ for $X$ with the product
for the cells. At $l=0$ their distance is $\le4h'm n_X$ by
\eqref{opdiff}. As in the proof of Theorem~\ref{jetcomp},
the distance of their $w_l$ images is at most the drop of
distance from $l$ to $l+k$ (use the image of the
intersection as a common subspace and subtract its kernel
rank), so the sum over $j<g$ costs $\le4h'm n_X$. Passing
to the reduced windows counts each defect at most twice.
By depth monotonicity, \eqref{oploss} and \eqref{opcell},
the combined defect at each $\alpha,l$ is at most
\[
 E_{X,l}^\alpha(\Delta)+
       \sum_Y E_{Y,l}^\alpha(\Delta)
       \le \mathcal L_\pp(\alpha,l)+(2+2d)hm n_X .
\]
Use the common shifts $q_l$ of Section~\ref{jets} and the
inclusions of Section~\ref{integraljets}. Since reduction
contracts distance, replacing the samples repeated $k$
times by the windows costs $\le5k^2u_X$ on each side for
each $j$, summed over $i$. As before, for fixed $j$ the
indices $i+q_l<m$ are distinct and the remaining windows
are full on both sides. Summing the window estimate over
$\alpha<m$ and adding the two approximation errors bounds
$m$ times the sum of value distances by
\[
    4h'm^2n_X+2m^2(g+1)n_X
         \big(\mathcal D_\pp+(2+2d)h\big)+10g k^2 u_X .
\]
Division by $m^2 n_X$ proves \eqref{opvalues}.
\end{proof}

\subsection{Box averages in the arithmetic model}\label{arithboxes}
\sectionopening{In this subsection, we define the box averages $F_{g,k}$ and the mean distances $D^0_m$ and $D_{\pp,b,m}$ for a marking, and derive the estimates \eqref{modelwindow} and \eqref{modelpower} from Theorem~\ref{arithmeticmodel} and \eqref{modelrevloss} from the height bound \eqref{modelboxheight}.}
Use $\mathcal B,\lambda,X(x,z),\eta,R_0$ of
Section~\ref{ordinarybox}. A marking takes finitely many
neutral values supported off the matrix site, on a
partition as in that section, with restricted set exactly
the half-box $\max_{v\mid\infty}|z_v|^{\rm ord}\le1/2$.
For fixed $m$ let $V(x,z,i)=V_{X(x,z)}(0,i)$ if the root
$z$ is unrestricted and $0$ otherwise. Let $D^0_m(x,x')$
be the mean of $\operatorname{dist}(V(x,z,i),V(x',z,i))$
over $z\sim\lambda$ and uniform $0\le i<m$, and
$D_{\pp,b,m}$ the same with $d_{b[\pp]}$, $b>0$. For
$m=gk$ put
\[
           F_{g,k}(x)=\int_{\mathcal B}A_{X(x,z)}
                                                    \dd\lambda(z).
\]
For each fixed id\`ele only finitely many marked
configurations occur (only finitely many sites occur in
the box and the marking is finite), so these means are
measurable finite sums. As in Section~\ref{ordinarybox}
the section count is continuous and descends to $C_F$, now
by affine invariance in Section~\ref{opjet}. The value
distances before taking a limit need not descend; by the
interlacing proved there, replacing an id\`ele by a
principal multiple changes the value list in mean distance
by $\le2/m$.

With the same choices of order as for \eqref{boxheight},
\eqref{newheight} gives approximations $V'(x,z,i)$, zero
on restricted roots, of mean distance $\le3/m$, with
\begin{equation}\label{modelboxheight}
    \int_{\mathcal B}\frac1m\sum_{i<m}H(V'(x,z,i))\dd\lambda(z)
                                   \le dR_0 m/|x|\qquad (|x|\le1).
\end{equation}

To check this choose $\rho_x$ once for all roots and the
least minimizing $l$ in the proof of
Proposition~\ref{opheight}, using the translation
invariant order on $F$. After rerooting, the matrix
\eqref{cauchyjet} depends only on point differences, so
the chosen subspaces at each site become the chosen
subspaces at zero. Apply \eqref{reroot} and divide
\eqref{newheight} by $m n_Y$ within each configuration,
with $R=R_0/|x|$.

Fix $g$ and $h_0>0$. For $v=|x|$ sufficiently small and
$\pp$ off a finite set of primes,
\[
        F_{g,k}(xu_\pp^j)\le F_{g,k}(x)+(d+2)h_0
                   \qquad(j\ge0)
\]
by \eqref{opcount} with $h=h_0$, the cells of
\eqref{cellbox} and $s_\pp=\eta/v$: the cell average
integrated over the root is $F_{g,k}(x)$ by
\eqref{reroot} and translation, the global average is
$F_{g,k}(xu_\pp^j)$, and the same radius and house
comparisons as before apply. Take $v\le h_0\eta$, so that
$h_0ms_\pp\ge1$. The exceptional set may depend on the
marking and $h_0$, not on $j,k$. Since $h_0>0$ is
arbitrary, the infimum argument in
Section~\ref{qualitative} gives convergence of $F_{g,k}(x)$
as $|x|\to0$ for each fixed $g,k$.

Now take
\[
           h=g^{-2},\qquad h_0=\min(h,1/(g\eta)).
\]
For $|y|=|x/u_\pp|$ sufficiently small the cell comparison
uses $s_\pp=\eta/|y|$ and global radius $R_0/|x|$. As in
Section~\ref{ordinarybox}, integrating the simultaneous
bound in \eqref{opcount} with $h$, and using convexity and
$|y|=q_\pp|x|$, gives for every eligible finite set
\begin{equation}\label{modelwindow}
    h\sum_\pp\frac{\ell_\pp}{q_\pp}
             (F_{g,k}(x/u_\pp)-F_{g,k}(x)-2h)_+
                                     \le dR_0/\eta.
\end{equation}
For $x=yu_\pp^j$ with $j\ge1$ apply \eqref{opvalues}
with $h_0$ in place of $h$ and $h'=t/\eta$ for
$t\ge1/g$; then $h'\ge h_0$. Integrating and rerooting as in
\eqref{boxprime} (translation leaves the Taylor variable
unchanged) gives
\begin{equation}\label{modelpower}
 \begin{split}
     D_{\pp,tm\ell_\pp/|y|,m}(x,y)
        \le{}&10/g+4t/\eta\\
             &+2(g+1)\big(F_{g,k}(y)-F_{g,k}(x)+(2d+2)h_0\big).
 \end{split}
\end{equation}
For both estimates the smallness threshold $v_g$ for $|y|$
can be fixed independently of $k$ and the marking: only
the total box, the fixed half-box and $|y|\le h_0\eta$
enter it. Exclude the primes dividing the marking modulus,
the exceptions in \eqref{fixedradius} and those with
$\ell_\pp<R_0/(h_0^2\eta)$; this finite set works for all
$k,j,t$. By \eqref{modelboxheight},
\eqref{depthsum} for a single prime and the mean
approximation error, for $|u|=1$ and $b=m\ell_\pp/(g|y|)$,
\begin{equation}\label{modelrevloss}
    D_{\pp,b,m}(y,uy)\ge D^0_m(y,uy)-12/m-4dR_0g/\ell_\pp .
\end{equation}

Thus \eqref{windowlaws} holds in its weaker middle form
with $C=\max(12,dR_0/\eta,4dR_0)$ and
$C_1=10+4/\eta+4(C+2d+3)$, taking $j=1$, $t=1/g$. Shrink
the threshold for $|y|$ (now depending on $m$ and the
marking) so that the oscillation of $F_{g,k}$ on this tail
is $\le g^{-2}$; then \eqref{modelpower} gives
\begin{equation}\label{strongmodelpower}
 D_{\pp,tm\ell_\pp/|y|,m}(yu_\pp^j,y)\le C_2 t,
 \qquad C_2=10+4/\eta+4(2d+3)
\end{equation}
uniformly in $t\ge1/g$ and $j\ge1$, with the original
exceptional set unchanged.

\subsection{Separation of id\`ele classes}\label{modelapart}
\sectionopening{In this subsection, we prove Theorem~\ref{eventuallyapart}: under \eqref{twopublic}, multiplication by a modulus-one id\`ele of nontrivial class moves the marked value lists by a mean distance bounded below.}
\begin{theorem}\label{eventuallyapart}
Under \eqref{twopublic}, for any modulus-one id\`ele
$u$ of nontrivial class there are a single marking
as in Section~\ref{arithboxes}, $\delta>0$ and an
integer $g_0>0$ such that
\begin{equation}\label{apartsmall}
            D^0_m(x,ux)\ge\delta
\end{equation}
for all sufficiently large multiples $m$ of $g_0$ and
all $|x|$ sufficiently small depending on $m$.
\end{theorem}
\begin{proof}
Use Theorem~\ref{chargedmodel} with all binary sites off the
matrix site. Every mark $Y(f)$ in
Proposition~\ref{chargeprop} is the image of a neutral
step under a permutation of the binary vectors, hence neutral, and both flag witnesses have steps
supported off the matrix site, also after the specified
permutations. So Proposition~\ref{digitmarks} furnishes markings
on every prescribed compact interval of moduli, with
common constants $c,\epsilon,B$ and any prescribed score
error $\xi>0$.

For roots outside the half-box let $Y=X(x,z)$ and
$Y'=X(ux,z)$. Restrict to $|x|$ so small that the half-box
contains a restricted site (Lemma~\ref{boxpoints} at
$ux$). Define
\[
          \gamma=\max_{\substack{D\in\Z\\0\le D\le mM'}}
              \frac{D(s-c)-f_{Y'}(D)}{mM'}
\]
as in Section~\ref{twoflags} with the new section ranks,
where $M'$ is the number of restricted sites in $Y'$ and
$s$ their common mark rank. The proof of \eqref{sepgain}
applies with this $\gamma$ and the rank metric:
\eqref{polysteps} gives the exact telescope and eventual
fullness, \eqref{flagcount} the two lower score bounds on
the respective sections, and the upper witness inequality
holds on \emph{all} value steps by
Proposition~\ref{chargeprop}, each being a subspace of the
same one-coordinate space $W$ (no repeated-flag extension
is needed). The linear rank term cancels by
\eqref{rankpoly} at $mM'$, and by nesting and
\eqref{flagmodulus} replacing each of the two lists by its
samples costs $\le\sqrt{B/m}$ per list.

The positive lower bound for $\gamma$ uses the second,
short-cell argument of Section~\ref{twoflags}. For $|x|$
sufficiently small the restricted sites alone have a
partition at a prime with $d'_0/2<q_\pp|x|<d'_0$ into
cells of sizes in $[2,K_1]$, $K_1\ge2$ fixed, by
Lemma~\ref{qual} and then Lemma~\ref{boxpoints} for the
half-box with $d'_0$ small. Indeed, apply the cell decomposition
to $X(ux,z)$ with initial parameter $ux/u_\pp$ and exponent
one. This uses only the sets of sites. Only the fixed exceptions to
the radius assertion need be avoided, since no
translation of the marks to a prescribed second marking
is used. Each cell has radius $\le2R_0/d'_0$, with the same
local absolute value as the global radius by
\eqref{fixedradius}.

Fix $h=c/(4K_1(d+2))$. Take $|x|$ so small that
$2R_0/d'_0\le2h^2\ell_\pp$ and $m$ so large that
$2hm\ge1$, $m\ge K_1$. Put $j=\lfloor m/K_1\rfloor$ and
$D=jM'$. In a cell of size $n_B$ the degree parameter
$j n_B\le m$, so all coefficients lie in the intersection
of its marks, and the marks at any two distinct sites there have
intersection rank $\le s-2c$. Hence \eqref{oploss} and
\eqref{opcell} with $s_\pp=2$, $\alpha=j$, $l=0$ yield
\[
          f_{Y'}(D)\le D(s-2c)+(d+2)hmM',
   \qquad \gamma\ge cj/m-(d+2)h\ge c/(4K_1)=:\gamma_* .
\]
Omitting the unrestricted sites in $Y'$ changes no
section space.

Let $\mu=2^{-d}$ and choose $\xi>0$ with
$3\xi\le\epsilon\gamma_*\mu/8$. On a sufficiently small
tail $|x|\le b_0$, $\alpha'\ge\mu/2$ and
$|\alpha-\alpha'|\le\xi$ by Lemma~\ref{boxpoints}, and the
short-cell argument applies. For any $a_0\in(0,b_0)$
choose the marking for $[a_0,b_0]$, and take $m$ so large
that also $2\sqrt{B/m}\le\epsilon\gamma_*\mu/8$.
Integrating \eqref{sepgain} over the outer roots gives
\[
        D_m^0(x,ux)\ge
               \frac{1-\mu}{B}\big(\epsilon\gamma_*\mu/4\big)^2 ,
\]
a lower bound independent of the interval. Conclude by
Proposition~\ref{windowpass} with
\eqref{modelwindow}--\eqref{modelrevloss}.
\end{proof}

\section{A family detecting the character}\label{faithful}
\sectionopening{In this section, we assume \eqref{twopublic} and construct, for each character, the nonconstant uniformly continuous family of subspaces of Theorem~\ref{faithfulfamily}, with its height and prime-power bounds.}
We construct the input for the geometric argument on a
quotient of $C_F$; only finitely many markings are needed
for each character. Let $E(z)=e^{t(z)}$. For a nonzero
integral ideal $\mathfrak n$ let $U(\mathfrak n)$ be the
image in $C_F$ of the id\`eles equal to one at infinity
whose finite components are units congruent to one modulo
$\mathfrak n$.

\subsection{Continuity before rescaling}\label{familycont}
\sectionopening{In this subsection, we show for a fixed marking that the mean distance $D^0_m(x,x')$ is small when $x'/x$ lies in a small identity neighborhood containing $U(\mathfrak n)$, proving \eqref{nearfamily}.}
Fix one marking of Section~\ref{arithboxes}, of finite
modulus $\mathfrak n$. For every $\delta>0$ there is
an identity neighborhood $\mathcal V$ in $C_F$ containing
$U(\mathfrak n)$ such that, uniformly for $|x|$
sufficiently small and all $m\ge1$,
\begin{equation}\label{nearfamily}
      x'/x\bmod F^\times\in\mathcal V
      \quad\Longrightarrow\quad
      D^0_m(x,x')\le\delta+5/m .
\end{equation}
First let $x'=vx$ with $v_f$ in the indicated finite unit
subgroup and $v_\infty$ sufficiently close to one. For every root $z$
the finite conditions on the site variable and all finite
labels are unchanged. If a site occurs for $x$ or $x'$,
its two archimedean positions differ by at most
$4\max_{w\mid\infty}|v_w-1|^{\rm ord}$, provided this
maximum is $<1/2$, by the ordinary bounds by two on the
difference between the root and a point of the box. So
the sites changing membership or mark have original
positions in a thin neighborhood of the finitely many
partition boundaries, including the boundary of the full
box.

For any $\eta'>0$ the number $e$ of such sites can be made
$\le\eta'\min(n,n')$, $n,n'$ the two site counts,
uniformly in $z$ for small $|x|$: cover the compact
boundaries by finitely many open rectangles of arbitrarily
small total volume; the lattice tiling argument of
Lemma~\ref{boxpoints} applies also to these bounded
rectangles beyond the original box, and $|x'|/|x|$ stays
bounded above and below. In particular $|n-n'|\le e$.

At an unrestricted root let $A_j,B_j$ be the two
sequences of steps. Each changed mark contributes distance
$\le1$, so by \eqref{stepexcess} in both directions the
sum of the distances of corresponding steps up to index
$mn-1$ is $\le me$. Hence the average distance between
$A_{in}$ and $B_{in}$, $i<m$, is $\le e/n+2/m$: replace
the first step of each length-$n$ block in each list by
the steps within that block and average, each change
costing $\le1/m$ by nesting. To compare $B_{in}$ and
$B_{in'}$ telescope the rank increments; each lies in at
most $1+me/\min(n,n')$ of the index intervals between
$in$ and $in'$, since the starting indices have spacing
$\min(n,n')$ and the interval lengths are $\le me$. This
adds $\le1/m+e/\min(n,n')$. At restricted roots both
values are zero. Take $2\eta'\le\delta$. Passing to the
open image of this set of multipliers in $C_F$ costs
another $\le2/m$ by principal dilation, proving
\eqref{nearfamily}; for a multiplier in the exact finite
unit subgroup all configurations agree, up to the possible
principal change. Everything here applies to the reduced
distances by contraction.

\subsection{Averaging inside one coordinate}\label{codeavg}
\sectionopening{In this subsection, we use the neutral isomorphism \eqref{newpack} and the tensor laws to average a list of one-coordinate subspaces into a single one, as in \eqref{packmeans}.}
For each $b\ge1$ one can assign a single subspace
$P(X)$ in $W$ to each list $X=(X_1,\ldots,X_b)$ of
one-coordinate subspaces so that
\begin{align}
  H(P(X))&=\frac1b\sum_i H(X_i)
                        &&\text{for finite heights},\notag\\
  d_V(P(X),P(Y))&=\frac1b\sum_i d_V(X_i,Y_i)
                        &&(V\ge0,\ \deg V>0),\label{packmeans}
\end{align}
and the distance identity holds also in the original rank
metric. Take $\Phi:Q^b\to W$ from \eqref{newpack} and move
all lists by one fixed injection of the sites into the
complement of a countable support of $Q$ and the graph of
$\Phi$; it preserves ranks, heights and reduced distances
(the latter by \eqref{depthformula} and a common
permutation extension for each pair). In the moved
coordinates put
\[
                  P(X)=\Phi\big((\textstyle\prod_i X_i)\cap Q^b\big).
\]
The argument of $\Phi$ is the tensor product of the list
product and $Q$; its height and distances have the
required values by $H(Q)=0$, $rQ=1/b$,
\eqref{tensorvalue}, \eqref{prodrk} and
\eqref{tensordistance}. The map $\Phi$ preserves height: intersect
the neutral graph with the prescribed input times top and
project to the output; submodularity and the projection
bound show no increase; apply the reverse argument to the
inverse graph. After reduction the graph is an isomorphism
from $\bar Q^b$ onto the reduced group, since both
projections on the neutral graph preserve their image
ranks by \eqref{localcost}. For any subspace of the domain
the restricted graph reduces inside this graph with
unchanged rank, hence identifies the reductions of that
subspace and of its image. This proves \eqref{packmeans}.

\subsection{A single limit for all powers}\label{familylimit}
\sectionopening{In this subsection, we prove Theorem~\ref{faithfulfamily}, assuming \eqref{twopublic}: a nonconstant family $A(z)$ on $Z=C_F/S$ with the height bound \eqref{actualheight} and the prime-power distance bounds \eqref{actualpower}.}
\begin{theorem}\label{faithfulfamily}
Assume \eqref{twopublic}. For each character $\chi$ one
can choose a closed subgroup $S\subset H_F$ between two
congruence subgroups of the finite-place units
\[
              U(\mathfrak n')\subset S\subset
              U(\mathfrak n)\subset\ker\chi
\]
and a scaled system of Theorem~\ref{scaledworld} with
pairwise disjoint nonnegative divisors $D_\pp$ of degree
one, and a nonconstant uniformly continuous family
of subspaces $A(z)$ in one coordinate, on
$Z=C_F/S=\R\times (H_F/S)$. It has a common countable
support and satisfies
\begin{align}
   H(A(z))&\le d R_0 E(z),\label{actualheight}\\
   d_{h E(z)\ell_\pp D_\pp}\big(A(z(p^*)^j),A(z)\big)
                   &\le C_2 h,\qquad p^*=u_\pp\bmod S .
                                           \label{actualpower}
\end{align}
For each $h>0$ the latter holds off a finite set of primes
independent of $z\in Z$ and $j\ge1$. The only $v\in H_F/S$
with $A(zv)=A(z)$ for every $z$ is the identity.
\end{theorem}

\begin{proof}
Using the finite conductor, choose $U=U(\mathfrak n)$ in
the kernel, shrunk if needed so that $H_F/U$ is
nontrivial. For instance a finite unit equal to $-1$ at a
place of odd residue characteristic and one elsewhere is
excluded by imposing congruence there, since the infinite
components determine the only possible principal
correction.

A metric argument gives the next choice. Let $Z_U=C_F/U$
with logarithmic norm $t$. The positive real and nonzero
complex components at infinity, with finite components
one, map onto an open subgroup (adjoin the open finite
congruence group before taking the open quotient map).
The kernel consists of the infinite components of units
satisfying the finite congruences and the real signs; it
is discrete since $\OO_F$ is a lattice in $F_\infty$ by
\cite[Prop.~4.26]{ANT}. As the exponential is locally a
homeomorphism and open, componentwise exponential presents
this open subgroup as a finite-dimensional real vector
space modulo a discrete subgroup $\Gamma$.

On each coset in $Z_U$ use the quotient Euclidean distance
truncated at one, and distance one between cosets; adding
$|t(x)-t(y)|$ gives the required compatible metric. Choose
$0<r_0<1$ such that the Euclidean ball of radius $4r_0$
contains no nonzero element of $\Gamma$. A nonzero vector
of norm $<r_0$ has a positive integer multiple of norm in
$[r_0,2r_0]$, whose class has distance $\ge r_0$ from the
identity by the choice of $\Gamma$; so the indicated
metric ball contains no nontrivial subgroup, and neither
does its restriction to $H_F/U$, an open identity
neighborhood. Since $H_F/U$ is nontrivial, the complement
$K$ in $H_F$ of its preimage is nonempty, compact and
avoids the identity.

At each $u\in K$ choose a representative and the marking,
$\delta$ and $g_0$ of Theorem~\ref{eventuallyapart}. By
\eqref{nearfamily} at $ux$ with tolerance $\delta/4$,
choose an open neighborhood $O$ of $u$ in $H_F$ on which
\[
          D^0_m(x,vx)\ge\delta/2\qquad(v\bmod F^\times\in O)
\]
uniformly for all sufficiently large multiples $m$ of
$g_0$ and $|x|$ sufficiently small depending on $m$.
Select a finite subcover of $K$ and index the resulting
markings and their data by $a=1,\ldots,l$.

Put $m_n=n!$ and choose $c_n\ge n m_n$ so large that,
for $\delta_n=r(\log(c_n/m_n))$ and all $|x|\le n$,
\[
             |x\delta_n|=|x|m_n/c_n\le1
\]
lies in all the required tails for the selected
separations and for \eqref{strongmodelpower} for $g\le n$
at $m=m_n$; for separation ignore the finitely many
initial $n$ before the size and divisibility conditions
hold. In the scaled limit with scales $c_n$ put
$D_\pp=(c_n[\pp])_n$, which have the asserted degrees and
disjointness.

Choose a countable dense subgroup $B\subset C_F$ containing
all $u_\pp$ and a countable dense subset of $H_F$: each
local field has a countable base by density of $F$ and the
local metric; the restricted product still has one
(arbitrary basic factors at only finitely many places);
and the quotient map is open, which gives second
countability also for the subspace $H_F$. Fix
representatives $\tilde x$ of $x\in B$ and an enumeration
of $B$.

For one marking $a$ at stage $n$, use a common random
$(z,i)$ for the first $n$ elements of $B$, and consider
the list of their approximations $V'(\tilde x\delta_n,z,i)$
of \eqref{modelboxheight}, with zero at an entry at the
finitely many early stages where $|x|>n$. The joint
distribution has finite support. Replace its masses by
nonnegative rationals of sum one with total absolute error
$\le1/(n(1+M))$, $M$ the largest of the finitely many
heights (round down to a common denominator and distribute
the remainder). Unfold the rational masses into a uniform
list of outcomes and apply \eqref{packmeans} to the list
for each $x$, with the same map for all. Call the result
$A_{a,n}(x)$, set to zero at entries beyond the first $n$.
Since the rank diameter in one coordinate is $\le1$, any
mean height or mean distance changes by $\le1/n$,
simultaneously at every depth.

For fixed $x,y\in B$ and all sufficiently large $n$,
\[
  H(A_{a,n}(x))/c_n\le dR_0 E(x)+1/(nc_n),
\]
and the rank distance for this pair differs from
$D^0_{m_n}(\tilde x\delta_n,\tilde y\delta_n)$ by
$\le6/m_n+1/n$; by contraction and the approximation error
in \eqref{modelboxheight}, the same bound holds for the
distance at any depth $b[\pp]$ versus $D_{\pp,b,m_n}$. So
$A_a(x)=[A_{a,n}(x)]$ exists by \eqref{recoverheight}, has
the required height bound, and its ordinary and reduced
distances are the limits of the corresponding means, with
depth $c_n b$ at stage $n$ for $bD_\pp$, by
\eqref{depthlim}. Changing the representatives in the
means costs $\le4/m_n$.

By \eqref{nearfamily} the family is uniformly continuous
on $B$, so it extends uniquely to $C_F$ by completeness,
and \eqref{actualheight} persists by lower
semicontinuity. For $u$ in the finite congruence group of
the marking take sequences in $B$ converging to $x$ and
$xu$; their ratios eventually lie in the neighborhood in
\eqref{nearfamily} for each tolerance, so
$A_a(x)=A_a(xu)$. Also
\[
       \operatorname{dist}(A_a(1),A_a(v))\ge\delta_a/2
                                           \qquad (v\in O_a)
\]
by the finite cover construction, first for $B\cap O_a$
and then by density in $H_F$.

For $h>0$ choose an integer $g\ge1/h$. For $x\in B$ all
$x u_\pp^j$ belong to $B$, and
\[
        \frac{h m_n\ell_\pp}{|\tilde x\delta_n|}
                      = c_n h E(x)\ell_\pp .
\]
Apply \eqref{strongmodelpower} with this $g$ and $t=h$;
the finite exceptional set depends on $a,g$ only. For each
remaining $\pp$, pass to the limit separately for each fixed
$x\in B$ and $j\ge1$. This gives
\eqref{actualpower} for $A_a$; no intersection of
infinitely many sets of stage indices is involved. For
fixed positive depth the distance is continuous in the two
spaces by contraction, and it is jointly continuous also
in the depth $>0$, since by \eqref{depthmonotone} the
change from depth $s$ to $t\ge s$ is at most $(1-s/t)$
times the ordinary distance. So the power bound holds on
all of $C_F$ with the same exceptions.

Finally let $A$ be the average of the $l$ families by
\eqref{packmeans} in the scaled system. The two bounds
follow by averaging, after taking the finite union of
exceptional sets. The family has a common countable
support by continuity from $B$ and closedness of the set
of spaces fixed by each site permutation. Let
\[
          S=\{v\in H_F:A(xv)=A(x)\text{ for all }x\in C_F\}.
\]
This closed subgroup contains the intersection of $U$ with
all the marking congruence groups, hence
$U(\mathfrak n')$ for a common multiple $\mathfrak n'$. It
avoids $K$ by the strict separation on every $O_a$ and the
distance identity in \eqref{packmeans}, so its image in
$H_F/U$ is trivial. Thus $S\subset U$, and $A$ is
nonconstant since $K\ne\varnothing$. The family descends
through the open quotient, uniformly continuous by using
images of identity neighborhoods.
\end{proof}

\paperpart{Translation, growth and sections}\label{part:growth}
\section{A geometric sufficient condition for the upper bound}\label{geometry}
\sectionopening{In this section, we isolate the counting argument behind the square root in \eqref{W}, reducing it to prime returns \eqref{return} and the crossing inequality \eqref{bez}, whose proof uses the local comparisons of Section~\ref{localproof}.}
 Theorems
\ref{main} and~\ref{sharp} do not depend on this section.

\subsection{Prime classes and periods}
\sectionopening{In this subsection, we fix the quotient $Z$ of $C_F$, show that the prime classes $p^*$ are independent, construct the test $f$ of weighted mass $\mu^2$, and state the return condition \eqref{return}.}
Let $Z=\R\times H$, $H$ compact abelian (multiplicative
notation), $t$ the first coordinate, $E(z)=e^{t(z)}$, with
Lebesgue measure times probability Haar measure. For fixed
$\chi$ take a $t$-preserving quotient $q:C_F\to Z$ through
which $\chi$ factors, e.g.\ the quotient by the image of the
finite-place units with entries $1$ at infinity and $\equiv1$
at the finite conductor; this image is compact and
contained in $H_F$, and quotient Haar measure has the specified
normalization since probability Haar measure pushes forward
to probability Haar measure.

Write $p^*=q(u_\pp)$. For this quotient the prime
classes generate a free abelian group with basis the primes:
a relation makes $\prod_\pp u_\pp^{n_\pp}$
a principal id\`ele times such a finite unit; the
infinite components force the principal element to be $1$,
and then the valuations force all $n_\pp=0$. In particular
distinct classes have no common positive power.
We require this independence for any other quotient used.

Take $\psi\in C_c(Z)$, $\psi\ge0$, with
\[
        \int\psi=\int E\psi=\mu>0,\qquad
        f(u)=\int_Z E(v)\psi(v)\psi(vu)\dd v .
\]
The profiles used below are constructed in
Section~\ref{commondrift}; their balance follows from
Corollary~\ref{balanceproved}. Then $f$ is
continuous (compact integration), $f(1)>0$,
$\supp f\subset(\supp\psi)^{-1}\supp\psi$, and $w=vu$
gives
\begin{equation}\label{mass}
       \int E(u) f(u)\dd u
       =\left(\int\psi\right)\left(\int E\psi\right)=\mu^2 .
\end{equation}
The same holds for $f\circ q$. Small enough
$\supp\psi$ ensures both localization conditions in
\eqref{W}; $f\circ q$ has compact support since $t$ is bounded
there and $H_F$ is compact.

Let $\pi_\gamma\in Z$, $\gamma\in\mathcal G$, be periods
with lengths $l_\gamma=t(\pi_\gamma)>0$. Assume that for all
$L_0>0$, all but finitely many $\pp\in\PP_F$ satisfy
\begin{equation}\label{return}
       p^*=\pi_{\gamma(\pp)}^{m_\pp},\qquad
       l_{\gamma(\pp)}>L_0,\qquad m_\pp\ge1 \text{ integral}.
\end{equation}
By independence, $\gamma(\pp)\ne\gamma(\pp')$ for $\pp\ne\pp'$.
The difficulty is to obtain \eqref{return} for the
\emph{same} periods on which the next bound holds.

\subsection{Why approximate returns can be exact}\label{exactreturn}
\sectionopening{In this subsection, we give a criterion, Lemma~\ref{approxreturn}, under which approximate returns of the powers of $p^*$ to random subgroups become the exact returns \eqref{return}, and explain how the depth estimate enters.}
 Suppose $Z$ has
a compatible translation-invariant metric with $t$
$1$-Lipschitz, and some $r>0$ such that the only subgroup
contained in $\{\operatorname{dist}(\cdot,1)<r\}$ is $\{1\}$.
Both hold for the explicit quotient above:
apply the construction in the proof of
Theorem~\ref{faithfulfamily} with the finite congruence
subgroup defining the quotient; the quotient metric there is
translation invariant, dominates $|\Delta t|$,
and admits such a ball.
The full group of finite units would not have this property.

The case $Z=C_F/S$ of Theorem~\ref{faithfulfamily} has
the same metric properties: the image of the indicated
open archimedean subgroup is still open, and in exponential
coordinates its kernel is discrete, being a finite
union of translates of the kernel for $U(\mathfrak n')$, since
$S/U(\mathfrak n')\subset U(\mathfrak n)/U(\mathfrak n')$, finite by
finiteness of the residue rings. Prime independence on $Z$ follows
by mapping to $C_F/U(\mathfrak n)$. The symbol $p^*$
labels the prime ideal $\pp$, even when several primes have
the same norm; for $\pp\nmid\mathfrak n'$ changing the uniformizer
does not change $p^*$, the ratio lying in
$U(\mathfrak n')$. The finitely many remaining primes cease
to contribute for large translates of a fixed compact test.

\begin{lemma}\label{approxreturn}
For each prime let $H_\omega\le Z$ be a random subgroup on a
probability space depending on $\pp$. Assume, as $\pp$ leaves finite sets:
\begin{enumerate}
\item for every compact $K\subset Z\setminus\{1\}$,
$\Pr\{H_\omega\cap K\ne\emptyset\}\to0$;
\item for each $a>0$,
$\sup_{j\ge1}\Pr\{\operatorname{dist}((p^*)^j,H_\omega)\ge a\}\to0$.
\end{enumerate}
Then with probability tending to one $H_\omega$ is cyclic with
a generator of length $>L_0$ and contains $p^*$, for any fixed
$L_0>0$. The estimates may also be interpreted with outer
probabilities of the exceptional sets.
\end{lemma}
\begin{proof}
Set $M=\max(L_0,3r)$ and exclude subgroups meeting the compact set
$\{|t|\le M,\ \operatorname{dist}(\cdot,1)\ge r\}$. For a remaining
$H_\omega$, every $h\in H_\omega$ with $|t(h)|\le M$ satisfies
$\operatorname{dist}(h,1)<r$, and so do all $h^n$, $n\ge1$: if
$h^{n-1}$ does, then $|t(h^n)|\le2r$ by the Lipschitz property.
As inversion preserves distance to $1$, the small subgroup
hypothesis gives $h=1$.

Let $B_j=\{\operatorname{dist}((p^*)^j,H_\omega)\ge r/2\}$ (a
measurable hull if necessary). If
$\operatorname{dist}((p^*)^k,H_\omega)\ge r$ for some $k\ge1$,
then, taking a quotient of approximate representatives, $B_j\cup
B_{j+k}$ occurs for every $j\ge1$; so among the first $n+k$ indices
at least $n/2$ are bad, and the lower density of bad indices is
$\ge1/2$. Fatou's lemma on the averages of the indicators bounds
this exceptional probability by $2\sup_j\Pr(B_j)$; this uses
uniformity in $j$ without summing infinitely many error bounds.

Outside the two exceptions choose $h_j\in H_\omega$ with
$\operatorname{dist}(h_j,(p^*)^j)<r$, $j\ge1$. Then
$|t(h_{j+1}/(h_jh_1))|\le3r$, so $h_j=h_1^j$;
all powers of $p^*/h_1$ lie within $r$ of $1$, so $p^*=h_1$.
Now $t$ embeds $H_\omega$ into $\R$ with nonzero image and
$t(H_\omega)\cap[-M,M]=\{0\}$. Two positive elements closer than
$M$ coincide, so the positive infimum is attained, and division
with remainder shows the least positive element generates the
image. This gives \eqref{return}
when the periods are the generators of these stabilizers.
\end{proof}

To check the first assumption, let $A$ be a continuous
injective map from $Z$ into a metric space and $A_\omega$ maps
with $d(A_\omega u,A_\omega v)\le d(Au,Av)$.
Suppose $A_\omega(u)=A_\omega(1)$ for $u\in H_\omega$ and
$d(A_\omega(1),A_\omega(v))\to d(A(1),A(v))$ in
probability for fixed $v$.
For compact $K\not\ni1$, let $d_0=\min_K d(A(1),A(\cdot))>0$ and
cover $A(K)$ by finitely many balls of
radius $d_0/3$ centered in $A(K)$. If $H_\omega\cap K\ne\emptyset$,
some center has specialized distance $\le d_0/3$ from
$A_\omega(1)$; a finite union bound proves the first assertion.

For the second assumption it suffices that for each $a>0$ there
is a threshold $b=b(a)>0$ independent of the prime and, for
each prime, a measurable $D_\omega\ge0$ with
$D_\omega(v)<b\Rightarrow\operatorname{dist}(v,H_\omega)<a$ and
$\sup_{j\ge1}\mathbb E D_\omega((p^*)^j)=o(1)$,
by Markov's inequality. The essential requirement
is a separation estimate on the entire sequence of powers.

\proofstep{How the depth estimate enters}
In abstract metric terms: let $Z$ act
isometrically by $T_z$ on a space of observables with metric $d$,
height $H\ge0$ and nonexpanding evaluations $v_\omega$.
Use the law on the fibre of $\pp$ and assume reduced
pseudometrics $d_{\pp,b}$ for $b>0$ satisfying
\begin{align*}
 \mathbb E_\pp d(v_\omega U,v_\omega V)&\le d_{\pp,b}(U,V),
 \qquad \lim_{b\downarrow0}d_{\pp,b}(U,V)=
                  \mathbb E_\pp d(v_\omega U,v_\omega V),\\
 d_{\pp,b}(U,V)&\ge d(U,V)-2(H(U)+H(V))/b .
\end{align*}
Suppose for each observable of a dense family
$H(T_zU)\le A_U E(z)$ and for every $h>0$, off a finite set
depending on $U,h$, for \emph{all} $z$ and $j\ge1$,
\[
 d_{\pp,b}(T_{z(p^*)^j}U,T_zU)\le C_U h,\qquad
 b=h E(z)\ell_\pp .
\]
These height, reduction and congruence laws are assumptions.
At $z=1$ they give the required small mean
discrepancy uniformly in the powers, provided some
separating observable has discrepancy detecting distance
to the stabilizer as above.

Conversely fix $U,V$ in the family and take $z=(p^*)^{-j}$.
For $\ell_\pp\ge\max(A_U,A_V)/h^2$ both translated heights
are $\le hb$, and the two congruences, isometry and the lower
bound yield
\[
 d_{\pp,b}(U,V)\ge d(U,V)-(C_U+C_V+4)h .
\]
At fixed such $\pp$ let $j\to\infty$, so $b\downarrow0$;
this bounds the mean loss of distance. Taking the upper limit
over primes and then $h\downarrow0$, the mean
loss is $o(1)$; as it is $\ge0$ by contraction,
it $\to0$ in probability. Approximating both observables
extends this to the closure by the triangle inequality,
proving the distance assertion used for compact sets.

For the injectivity required there, suppose $A(z)=T_zU_0$,
$H(A(z))>0$ for some $z$, $H(A(z))\le A_0E(z)$, and
the only element of $\ker t$ fixing $A(Z)$ pointwise is the identity.
If $A(z)=A(z')$, then $u=z'/z$ is a common period.
If $t(u)\ne0$, iterating $u$ or $u^{-1}$ at the point of
positive height drives the upper bound to zero, a
contradiction; so $t(u)=0$ and $u=1$. The
existence of positive height and of a separating observable cannot
be inferred from qualitative prime equidistribution.

\subsection{Translation of rank and a lower height bound}\label{familyheight}
\sectionopening{In this subsection, we deduce from the first-power congruence and \eqref{summableloss} the translation invariance of distances and the lower height bound \eqref{robustbound} in Proposition~\ref{robustheight}, and apply them in Corollary~\ref{actualinjective} to the family of Theorem~\ref{faithfulfamily}, which is constructed under \eqref{twopublic}.}
 Here $Z$ is the quotient
above and $d$ denotes rank distance.

Assume $A:Z\to\mathcal X$ is uniformly continuous with
$H(A(z))\le C E(z)$, $\mathcal X$ a space with height $H\ge0$.
Suppose the reduced pseudometrics $d_{\pp,b}\le d$ are
nondecreasing in $b$ and satisfy, for finite-height $U,V$,
\begin{equation}\label{summableloss}
 \sum_{\pp\in S} b_\pp\big(d(U,V)-d_{\pp,b_\pp}(U,V)\big)
                       \le2(H(U)+H(V))
\end{equation}
for all finite $S$ and all depths $b_\pp>0$ (the
form suggested by Lemma~\ref{pluckerloss}).
Assume that $\forall\epsilon>0\ \exists h>0$ such
that for all but finitely many $\pp$, uniformly in $z$,
\[
 d_{\pp,hE(z)\ell_\pp}(A(zp^*),A(z))\le\epsilon .
\]
This is the first-power congruence, with $d_{bD_\pp}=d_{\pp,b}$.
Write $w_\pp=\ell_\pp/q_\pp$.

\begin{proposition}\label{robustheight}
Under these assumptions $d(A(vy),A(vy'))=d(A(y),A(y'))$ for all
$v,y,y'$, and $y\mapsto d(A(y),X)$ is constant for each $X$ with
$H(X)=0$; in particular the rank is
constant if it is the distance to a zero object of height
zero. If $A$ is nonconstant there is $a>0$ such that
\begin{equation}\label{robustbound}
          d(X,A(z))<a\quad\Longrightarrow\quad H(X)\ge a E(z)
\end{equation}
for every $z$ and every $X$.
\end{proposition}
\begin{proof}
Fix $\epsilon>0$. Choose $h>0$ for the first-power
congruence at tolerance $\epsilon/8$, then a relatively
compact symmetric identity neighborhood $V$ with
$d(A(zv),A(z))<\epsilon/8$ for all $z$ and $v\in V$. By
Lemma~\ref{qual}, applied with a fixed continuous minorant
$\ge0$ of positive integral (pulled back to $Z$), for all $u$
with $t(u)$ sufficiently large the primes in $uV$ have total
weight $\ge c>0$. Here and below prime windows use
degree-one primes; every prime in the window eventually
avoids the fixed exceptions.

For fixed $y,y'$ take these primes with
$b_\pp=h\min(E(y),E(y'))w_\pp$. The congruence at
$y/p^*$, decreasing depth, and $p^*\in uV$ give reduced distance
$\le\epsilon/4$ from $A(y)$ to $A(y/u)$; likewise for $y'$.
The $b_\pp$-weighted sum of losses over this window is $o(1)$
for the fixed pair $A(y),A(y')$ by summability in
\eqref{summableloss}, and for the pair $A(y/u),A(y'/u)$
by \eqref{summableloss} and the
height upper bound. Since $\sum_\pp b_\pp\ge ch\min(E(y),E(y'))$,
averaging the reduced triangle inequalities gives
\[
 |d(A(y),A(y'))-d(A(y/u),A(y'/u))|
                      \le\epsilon/2+o(1).
\]
As $\epsilon$ is arbitrary,
$\lim_{t(u)\to\infty}d(A(y/u),A(y'/u))=d(A(y),A(y'))$.
Replacing $(y,y',u)$ by $(vy,vy',uv)$ leaves the moving pair
unchanged, which proves invariance.

For fixed $X$ of finite height take instead
the window $zuV$ and $b_\pp=hE(z)w_\pp$; the moving
point $A(u^{-1})$ is compared with $A(z)$ as before,
$c$ is unchanged, and the moving pair incurs
total weighted loss $\le2H(X)+o(1)$. Thus for
$k=ch/2$, independent of $z,X$, eventually in $t(u)$,
\[
 |d(A(z),X)-d(A(u^{-1}),X)|
                 \le\epsilon+H(X)/(kE(z)).
\]
For $H(X)=0$ compare two values of $z$ with the same moving
point and let $\epsilon\downarrow0$.

Finally choose $y,y'$ with $d(A(y),A(y'))=8\epsilon>0$
and apply the last estimate for this $\epsilon$ with
$u/y,u/y'$ in place of $u$. If $d(A(z),X)<a$ and
$H(X)/E(z)<a$ with $a=\epsilon\min(1,k)$, then
$A(y/u),A(y'/u)$ eventually lie within $3\epsilon$
of $X$, contradicting translation invariance.
\end{proof}

\begin{corollary}\label{actualinjective}
The family of Theorem~\ref{faithfulfamily} is injective,
has constant rank $0<r<1$ and satisfies \eqref{robustbound}.
More generally any finite product
\[
                  B(y)=\prod_i g_i A(z_i y)
\]
with fixed site permutations $g_i$ and points $z_i$
has translation-invariant pair distances and constant
distance to each fixed neutral subspace of its ambient
power. In particular the rank of the intersection with
any such subspace is constant in $y$.
\end{corollary}
\begin{proof}
Use \eqref{depthsum} for \eqref{summableloss} and
\eqref{actualpower} at $j=1$ for the first-power
congruence. For a product
of $b\ge1$ entries choose first tolerance $\epsilon/b$
and its depth parameter $h$, then use
$h\min_i E(z_i)$ by \eqref{depthmonotone}. Site permutations
preserve degrees and distances, and the product height bound has
constant $dR_0\sum_i E(z_i)$, so
Proposition~\ref{robustheight} applies in either arity.
The intersection assertion follows from the distance
formula; ranks $0$ and $1$ are impossible for the
nonconstant scalar family. If $A(y)=A(yv)$ for one $y$, then
for all $y$ by invariance. If $E(v)\ne1$, then
$\inf_{j\in\mathbb Z}H(A(yv^j))=0$
by \eqref{actualheight}, contradicting \eqref{robustbound}.
Hence $v\in H_F/S$, and $v=1$ by
Theorem~\ref{faithfulfamily}.
\end{proof}

\subsection{Translation of subspaces generated by the family}\label{actionrank}
\sectionopening{In this subsection, we extend $A(z)\mapsto A(zy)$ to a continuous isometric action $T_y$ on the closed spaces generated by the family of Theorem~\ref{faithfulfamily}, with the height and power bounds of Proposition~\ref{actprop}.}
In the system of Theorem~\ref{faithfulfamily} take all
neutral constants and all $gA(z)$ ($g$ a site permutation,
$z\in Z$), form expressions by finitely many
products, intersections, integer linear images and
inverse images (these include sums), and in
each arity take the closure for the rank metric.
The argument also works for the families
in Section~\ref{familyclosure}.

\begin{proposition}\label{actprop}
There is a continuous isometric action $T_y$ on these
closed spaces, fixing all neutral constants, commuting
with site permutations and the indicated operations
and sending $A(z)$ to $A(zy)$. Each finite expression
$X$ admits constants $M_X,C_X$ such that
\begin{align}
 H(T_yX)&\le M_X E(y),\notag\\
 d_{hE(y)\ell_\pp D_\pp}(T_{y(p^*)^j}X,T_yX)
                  &\le C_X h ,\label{exprpower}
\end{align}
for all $y$ and $j\ge1$, with the exceptions for the second bound
depending only on $X$ and $h>0$.
\end{proposition}
\begin{proof}
Translating the symbols in a presentation of $X$
gives a family of the form
\begin{equation}\label{exprform}
      X(y)=f S(y),\quad S(y)=P(y)\cap K,\qquad
      P(y)=\prod_i g_iA(z_i y)\times\top^a,
\end{equation}
with $f$ an integer matrix and $K$ neutral. For a neutral constant
$C$, take a free variable in $P(y)$ and impose membership in $C$
in $K$. A generator uses its own variable, products
concatenate variables, intersection imposes
equality of the two outputs in $K$, images
compose matrices, and an inverse image
under $L$ adjoins a free variable $w$ with
$fx=Lw$ and output $w$. Each relation stays
neutral by the integral graph rules.

By Corollary~\ref{actualinjective}, allowing also constant
top factors in its proof, $rS(y)$ and
$r(S(y)\cap\ker f)$ are independent of $y$, hence so is
$rX(y)$; applied to the intersection of two
expressions this gives distance invariance. So translation is
well defined on the generated subspaces and
extends to the closures by isometry; the group law
and commutation pass by continuity. Each
orbit map is uniformly continuous by the finite
expression formula and uniform approximation via
isometry, giving joint continuity; commutation
with permutations preserves every support.

With $M=dR_0\sum_i E(z_i)$ and $C=C_2\sum_i E(z_i)^{-1}$,
\[
         H(X(y))\le H(S(y))\le H(P(y))\le M E(y).
\]
Fix $h>0$, put $V=hE(y)\ell_\pp D_\pp$, $\nu=\deg V$,
and let a prime on an expression denote the substitution
$y\mapsto y(p^*)^j$. By \eqref{actualpower} with
parameters $h/E(z_i)$, $d_V(P',P)\le Ch$, and
the two defects at the original position satisfy
\begin{align*}
  \rho(\bar P\cap\bar K)-rS&\le (H(P)-H(S))/\nu,\\
              rX-\rho(f\bar S)&\le (H(S)-H(X))/\nu
\end{align*}
by \eqref{depthsum} and \eqref{localcost}. Since
$\bar S'\subset\bar P'\cap\bar K$, comparing first with
$\bar P\cap\bar K$ and then with $\bar S$, the directed excess
of $\bar S'$ over $\bar S$ is $\le$ that of
$\bar P'$ over $\bar P$ plus the first defect.
As $\bar S,\bar S'$ have equal ranks, we may reverse the direction. The
excess of $\bar X$ over $\bar X'$ is $\le$ the second defect
plus that of $f\bar S$ over $f\bar S'$, these
images lying in the respective reductions, and integer
images contract directed excess. Doubling,
\[
          d_V(X',X)\le d_V(P',P)+2H(P)/\nu
                      \le Ch+2M/(h\ell_\pp).
\]
Thus $M_X=M$, $C_X=C+1$ suffice after excluding also
$\ell_\pp<2M/h^2$. The height of the
translated expression at the prime power does not occur
in this error.
\end{proof}

The limit $d_{\pp,0}=\lim_{b\downarrow0}d_{bD_\pp}$
exists by \eqref{depthmonotone}, and the inverse-power
argument of Section~\ref{exactreturn} applies
to it, giving for fixed $X,Y$ in the
closures
\begin{equation}\label{actionzero}
 \begin{split}
    d_{\pp,0}(X,Y)&\longrightarrow\operatorname{dist}(X,Y),\\
    \sup_{y\in Z,\ j\ge1}d_{\pp,0}(T_{y(p^*)^j}X,T_yX)
                       &\longrightarrow0
 \end{split}
\end{equation}
as $\pp$ leaves finite sets; the second assertion
uses \eqref{exprpower} and isometric approximation.
The individual stabilizers used in Lemma~\ref{approxreturn}
will be detected in Theorem~\ref{detector}.

\subsection{The crossing inequality before optimization}\label{crossing}
\sectionopening{In this subsection, we state the crossing inequality \eqref{bez} and the height requirement \eqref{uniformheight}, and show that the dimension estimate \eqref{globaldim} bounds the codimension in \eqref{globalcap} by the two heights.}
Let $u,w\ge0$ be continuous of compact support with
$uw=0$ and $\int u+\int w=k\in\mathbb Z_{>0}$. For $C\ge0$ put
\begin{equation}\label{cost}
 I(u,w;\pi,B)=
 \int_B E(v)\left(u(v)w(v\pi)-Cw(v\pi)^2
                          -\frac{C}{E(\pi)}u(v)^2\right)\dd v .
\end{equation}
Each orbit is counted once, up to translation; its full stabilizer is
generated by $\pi_\gamma$, $l_\gamma=t(\pi_\gamma)>0$.
For each $\gamma$ in a finite set $J$ choose a power
$p_\gamma=\pi_\gamma^{j_\gamma}$ and a bounded measurable
$B_\gamma\subset Z$. The numerical inequality is
\begin{equation}\label{bez}
 \sum_{\gamma\in J} l_\gamma
       I(u,w;p_\gamma,B_\gamma)
       \ \le\ H_k(u)+H_k(w),
\end{equation}
where $H_k$ is a height, and we need
\begin{equation}\label{uniformheight}
 H_k(\lambda\psi(\cdot\,z^{-1}))
 \le \lambda E(z)\big(k\mu+D\lambda\big)
 \quad(\lambda>0,\ z\in Z),\qquad D=C_0^2 .
\end{equation}
The constants $C,C_0$ are fixed before $\lambda,z,J$ and
the powers. The length multiplier in \eqref{bez} is
$l_\gamma$, even for $j_\gamma>1$. Theorem~\ref{provedheight} verifies the height estimate;
the crossing estimate requires the local comparisons
of Section~\ref{localproof}.

\proofstep{Rank conventions}
In each ambient space use subobjects $A,B$ with sum $A+B$ and
intersection $A\cap B$, and a monotone rank $r$ (real values allowed),
additive on direct sums, with $r(0)=0$ and
$r(A+B)+r(A\cap B)=r(A)+r(B)$. Write
\[
 e(A,B)=r(A+B)-r(B)=r(A)-r(A\cap B),\qquad
 c(B)=e(\top,B),
\]
$\top$ the whole space.
Then $e$ increases in its first argument, decreases in its second,
and satisfies the triangle inequality, since
$r(A+D)\le r(A+B+D)\le r(B+D)+e(A,B)$.
In particular
\[
 e(A,\bigcap B_i)\le\sum_i e(A,B_i),\qquad
 e(\sum A_i,\sum B_i)\le\sum_i e(A_i,B_i).
\]
For the first, intersect successively with the
$B_i$ and telescope; for the second, add the $A_i$
successively to $\sum B_i$. The distance is $e(A,B)+e(B,A)$
(identifying zero distances); $r$ is $1$-Lipschitz.

\proofstep{Kernel and section hypotheses}
For bounded measurable $\phi\ge0$ of bounded
support assume kernels $K_k(\phi)$ in rank $k$ with
\begin{equation}\label{kernelrank}
 rK_k(\phi)=(k-\textstyle\int\phi)_+,\quad
 K_k(\phi)\cap K_k(\phi')=K_k(\max(\phi,\phi')) .
\end{equation}
Thus the order is reversed. We use the kernels of
Theorem~\ref{allgraphs}, which satisfy this by
\eqref{graphkernel} and \eqref{movingrank}; their compatibility
under widening concerns inverse images along padding by zeros.
Write $H_k(\phi)=\operatorname{ht}K_k(\phi)$.
For the two profiles in \eqref{bez} suppose that sections in a
second direction of integer width $n$ give spaces $D_n(\phi)$
in rank $nk$, preserving zero intersections, with
\begin{equation}\label{globaldim}
 rD_n(\phi)\ \ge\ n\,rK_k(\phi)-H_k(\phi).
\end{equation}
We derive this bound below from a variational identity.
Then $D_n(u)\cap D_n(w)=0$ by \eqref{kernelrank},
as $\int\max(u,w)=k$, and $rK_k(u)+rK_k(w)=k$.
Hence, with $D_*=D_n(u)+D_n(w)$,
\begin{equation}\label{globalcap}
 c(D_*)\le H_k(u)+H_k(w).
\end{equation}
The issue is to bound the total local conditions by this
\emph{single} codimension.

\subsection{A variational section formula}\label{rr}
\sectionopening{In this subsection, we define the variational functions $h^0,h^1$ of \eqref{variational} and prove in Lemma~\ref{hn} the existence and monotonicity of largest maximizers, with the basic properties of $h^0,h^1$.}
 The correction in the
section formula is defined by a supremum, so no
vector spaces representing cohomology groups are needed.

\proofstep{Heights and slopes}
Assume the rank metric is complete, the ambient rank is finite,
and $H$ is $[0,\infty]$-valued, lower semicontinuous,
vanishes at $0,\top$, and satisfies
\[
  H(A+B)+H(A\cap B)\le H(A)+H(B),
\]
in each ambient space; $H_k(\phi)=H(K_k(\phi))$. For $B\subset Y$
of finite height put $F_x(A)=x rA-H(A)$ and
\begin{align}
 h^0(B,Y;x)&=\sup_{B\subset A\subset Y}(F_x(A)-F_x(B)),\notag\\
 h^1(B,Y;x)&=h^0(B,Y;x)-F_x(Y)+F_x(B).\label{variational}
\end{align}
Inclusions in this section allow equality; $h^0,h^1\ge0$ by the endpoint choices.
We say $Y/B$ has slopes $\le a$ if $H(B)-H(A)\le a(rA-rB)$ for all
$B\subset A\subset Y$, and slopes $\ge a$ if $H(A)-H(Y)\ge a(rY-rA)$
for all such $A$. Slopes $\ge-v_0$ imply
$h^1(B,Y;v)=0$ for all $v\ge v_0$.

\begin{lemma}\label{hn}
There is a largest maximizer $S_x$ in \eqref{variational};
it increases with $x$, $S_x\to B$ as $x\to-\infty$, and
$Y/S_x$ has slopes $\le-x$. Moreover $h^0$ is Lipschitz
in $x$ and
\[
 h^0(B,Y;y)\ge h^0(B,Y;x)+(y-x)(rS_x-rB),
\]
and $h^1(B,Y;x)\to0$ as $x\to+\infty$.
\end{lemma}
\begin{proof}
By the excess inequalities, sums and intersections are continuous
in rank distance, so order intervals are closed. Let $M<\infty$
be the supremum of $F_x$ on the interval and
$R_\delta=\sup\{rA:F_x(A)\ge M-\delta\}$.
Choose $A_n$ with $F_x(A_n)\ge M-1/n$ and $rA_n\ge R_{1/n}-1/n$.
By supermodularity $F_x(A_n+A_j)\ge M-1/n-1/j$, so
$r(A_n+A_j)\le R_{1/n+1/j}$;
as $\lim_{\delta\downarrow0}R_\delta$ exists,
$2r(A_n+A_j)-rA_n-rA_j\to0$. Completeness and lower semicontinuity give
a maximizer of maximal rank; its sum with any other maximizer
is a maximizer, hence equal to it.

If $x<y$, supermodularity and $r(S_x+S_y)\ge rS_y$ give
\[
 F_x(S_x\cap S_y)+F_y(S_x+S_y)\ge F_x(S_x)+F_y(S_y),
\]
so $S_x\subset S_y$ by maximality. Testing against
$B$ for $x<0$ gives $|x|(rS_x-rB)\le H(B)$; comparing with
larger subobjects gives the upper slope bound.
The affine functions defining $h^0$ have slopes in $[0,rY-rB]$,
and $S_x$ as a competitor at $y$ gives the displayed
inequality. Finally for $x>0$,
\[
 0\le h^1(B,Y;x)=H(Y)-H(S_x)-x(rY-rS_x),
\]
so $S_x\to Y$, and $h^1\to0$ by lower
semicontinuity.
\end{proof}

\subsection{Tensor estimates from upper slopes}\label{tensorrr}
\sectionopening{In this subsection, we prove subadditivity and transposition properties of $h^0,h^1$ on intervals and bound them on tensor products of intervals in Lemma~\ref{tensorbound}, so that lower slope bounds add.}
For an interval $P=[A,B]$ with finite-height endpoints
write $rP=rB-rA$,
$\deg P=H(A)-H(B)$, $h^i(P;u)=h^i(A,B;u)$.
First, for any intermediate $C$ of finite height,
\begin{equation}\label{subaddrr}
 h^i(A,B;u)\le h^i(A,C;u)+h^i(C,B;u)\qquad(i=0,1).
\end{equation}
For $i=0$ apply supermodularity of $F_u$ to $C$ and a competitor
$L$, using $L\cap C,L+C$ in the two smaller intervals; for $i=1$
subtract the endpoint difference. By the supremum definitions,
$h^0$ decreases on lowering the upper endpoint and $h^1$ on raising
the lower endpoint.

Second, the intervals $[M\cap N,M]$ and $[N,M+N]$ correspond
via $L\mapsto L+N$ and $L'\mapsto L'\cap M$, by the modular
identity $L+(M\cap N)=M\cap(L+N)$ for $L\subset M$ (inclusion
and equality of ranks). The correspondence
preserves rank differences, and height differences when
\begin{equation}\label{transposition}
 H(M\cap N)+H(M+N)=H(M)+H(N)<\infty.
\end{equation}
Indeed for $M\cap N\subset L\subset M$ the defect in this equality
is the sum of the two nonnegative defects for $L,N$ and $M,L+N$;
by submodularity $H(L)<\infty\iff H(L+N)<\infty$.
Without equality, $h^0$ on the first interval is still
$\le$ that on the second, by supermodularity of $F_u$ applied to
$L,N$.

For independent coordinates assume an operation $\otimes$ on
finite-height subobjects, preserving simultaneous intersections,
with
\[
 r(M\otimes N)=rM\,rN,\qquad
 H(M\otimes N)=rN\,H(M)+rM\,H(N).
\]
For $P=[A,B]$, $Q=[C,D]$ define
\[
 P\otimes Q=[A\otimes D+B\otimes C,\ B\otimes D].
\]
Require \eqref{transposition} for $M=A\otimes D$, $N=B\otimes C$
and all such subintervals, and require independence to persist
for the maximizers of Lemma~\ref{hn}. Then
\begin{equation}\label{tensorend}
 r(P\otimes Q)=rP\,rQ,\qquad
 \deg(P\otimes Q)=rQ\,\deg P+rP\,\deg Q
\end{equation}
by subtracting the contribution of $A\otimes C$. The remaining
slope hypothesis, a substantial condition on independent
coordinates, is: if $P,Q$ have slopes $\le b,\le c$, then
$P\otimes Q$ has slopes $\le b+c$. In
the systems of Theorems~\ref{chargedmodel} and~\ref{scaledworld}
all these requirements hold with $\otimes=\boxtimes$:
the rank, height, transposition and upper slope assertions
follow from Theorem~\ref{tensorfinal} with zero weights, and
a largest maximizer is supported on the sites of its
endpoints by uniqueness and permutation invariance.

\begin{lemma}\label{tensorbound}
Under these hypotheses, for $u,v\in\R$ and $i=0,1$,
\begin{equation}\label{tensorcost}
 h^i(P\otimes Q;u+v)
 \le rQ\,h^i(P;u)+rP\,h^i(Q;v).
\end{equation}
In particular lower slope bounds add.
\end{lemma}
\begin{proof}
If $A\subset A_1\subset A_2\subset B$, the cut from
$A_1\otimes D+B\otimes C$ to $A_2\otimes D+B\otimes C$
has the same variational functions as $[A_1,A_2]\otimes Q$:
intersecting the former with $A_2\otimes D$ makes the
lower endpoint $A_1\otimes D+A_2\otimes C$
by modularity, and ranks and degrees agree by
\eqref{tensorend} and subtraction, which is precisely
\eqref{transposition}. Likewise in the other
coordinate. Thus by \eqref{subaddrr}, for any two finite subdivisions
of the factors at finite-height cuts retaining independent supports,
$h^0$ is $\le$ the sum over the rectangular
pieces.

Cut $P$ at $S_{-M}$, $M\gg0$. The contribution of
$[A,S_{-M}]\otimes Q$ is $o(1)$: in the product interval
this piece starts at the fixed lower endpoint
$V=A\otimes D+B\otimes C$ and its rank $\to0$ by
Lemma~\ref{hn}, so every maximizing competitor
tends to $V$ and lower semicontinuity bounds the limiting
upper gain by $0$. For fixed $M$, likewise discard the
initial piece of $Q$ at $S_{-M'}$, with error $\to0$
as $M'\to\infty$.

Subdivide $[-M,u]$, $[-M',v]$
with mesh $\le\delta$, using the successive maximizers and
appending the top endpoints; the last interval in
each list starts at $S_u$, resp.\ $S_v$. A piece $P_j$ beginning
at $S_{t_j}$ has slopes $\le-t_j$. Hence
\[
 \sum_j rP_j\,(u-t_j)_+\le h^0(P;u)+\delta rP .
\]
Indeed on every piece but the last the right endpoint
maximizes at $t_{j+1}$, so its degree gain is
$\ge-t_{j+1}rP_j$; sum the gains of $F_u$ and use
$F_u(S_{-M})\ge F_u(A)$ for $u\ge-M$;
the last term on the left is zero. With parameters
$s_l$ for $Q_l$, the rectangular contribution is at most
\[
 rP_j\,rQ_l\,(u+v-t_j-s_l)_+
 \le rP_j\,rQ_l\,\big((u-t_j)_++(v-s_l)_+\big).
\]
Summation, followed by $\delta\downarrow0$, $M'\to\infty$ and
$M\to\infty$, gives \eqref{tensorcost} for $i=0$.
Subtracting the endpoint terms via \eqref{tensorend} gives
$i=1$. For lower slope bounds $-u,-v$ the right side for
$i=1$ vanishes, which is exactly the lower slope bound $-u-v$.
\end{proof}

\subsection{Section comparisons and the rank identity}\label{sectioncomp}
\sectionopening{In this subsection, we list the comparisons \eqref{cutcompare} and \eqref{zeroslope} required of sections and prove the rank identity \eqref{sectionformula}, which yields \eqref{globaldim} when the kernels are resolved and their sections agree with $D_n$.}
\proofstep{Required comparisons for sections}
Write $\Gamma_n(Y)$ for the space in a section direction of
width $n\in\mathbb Z_{\ge0}$, and $\Delta_{n,x}(B)$ for the space with
the condition $B$ imposed only on the part beyond $x\le n$.
We assume, including the case $x<0$:
\begin{enumerate}
\item Sections preserve inclusions, intersections and decreasing
limits, $\Gamma_n(0)=0$, $\Gamma_n(\top)=\top$, $r\Gamma_n(\top)=n\,r\top$.
The spaces $\Delta_{n,x}(B)$
increase in each argument, contain $\Gamma_n(B)$, are full at
$x=n$, $\Delta_{n,x}(0)=T_n(x)$ (the coordinate flag)
in each component for $0\le x\le n$, and are compatible
under widening. For fixed $x,Y$,
$r(\Gamma_n(Y)\cap\Delta_{n,x}(0))$ is independent of $n\ge x$.
\item There is a function $R(A)\le rA$; $A$ is resolved
if $R(A)=rA$, and $0,\top$ are resolved.
For $B\subset A$ and $y\le x\le n$ require
\begin{equation}\label{cutcompare}
 e\big(\Delta_{n,y}(A)\cap\Delta_{n,x}(B),
             \Delta_{n,y}(B)\big)\le(x-y)(R(A)-R(B)).
\end{equation}
\item The vanishing comparison required is
\begin{equation}\label{zeroslope}
 \Gamma_n(Y)\cap\Delta_{n,x}(B)\subset\Gamma_n(B)
 \quad\text{if the slopes of }Y/B\text{ are at most }a<-x .
\end{equation}
This concerns sections of negative slope and carries no assertion
about the zeros of a complex function.
\end{enumerate}
These are used for the objects of finite height in question,
including the intermediate $S_x$.

\begin{lemma}\label{jx:gineq}
Assume \eqref{cutcompare}, \eqref{zeroslope} and the requirements
above. Let $B\subset Y$ have finite height, $B$ resolved, $n\in\Z_{\ge0}$, and
\[
 g(x)=r\big(\Gamma_n(Y)\cap\Delta_{n,x}(B)\big)\quad(x\le n),\qquad
 h(x)=h^0(B,Y;x)\quad(x\in\R).
\]
Then $g-h$ is nonincreasing on $(-\infty,n]$, and
\begin{equation}\label{gineq}
 r\Gamma_n(Y)-h(n)\le g(x)-h(x)\le r\Gamma_n(B)
                         \qquad(x\le n).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{One step} Put $W_x=\Gamma_n(Y)\cap\Delta_{n,x}(B)$. Let
$y\le x\le n$, $\epsilon>0$, and $S=S_{x+\epsilon}\in[B,Y]$ the largest
maximizer of Lemma~\ref{hn}; $H(S)<\infty$ as
$F_{x+\epsilon}(S)\ge F_{x+\epsilon}(B)$. By Lemma~\ref{hn}, $Y/S$ has
slopes $\le-x-\epsilon<-x$, so \eqref{zeroslope} with $S$ in place of
$B$, monotonicity of $\Delta_{n,x}$ and requirement~(1) give
\begin{equation}\label{jx:gincl}
 W_x\subset\Gamma_n(Y)\cap\Delta_{n,x}(S)\subset\Gamma_n(S)
 \subset\Delta_{n,y}(S).
\end{equation}
As $\Delta_{n,y}(B)\subset\Delta_{n,x}(B)$, $W_x\cap\Delta_{n,y}(B)=W_y$.
By monotonicity of $e$ in its first argument (Subsection~\ref{crossing}),
\eqref{jx:gincl}, \eqref{cutcompare} with $A=S$, $R(S)\le rS$ and
$R(B)=rB$,
\[
 g(x)-g(y)=e\big(W_x,\Delta_{n,y}(B)\big)
 \le e\big(\Delta_{n,y}(S)\cap\Delta_{n,x}(B),\Delta_{n,y}(B)\big)
 \le(x-y)(rS-rB).
\]
For $y<x$ take $\epsilon=x-y$, so $x+\epsilon=y+2\epsilon$. The
inequality of Lemma~\ref{hn} at the points $y+2\epsilon\le x+2\epsilon$ gives
$h(x+2\epsilon)-h(y+2\epsilon)\ge(x-y)(rS-rB)$; hence
\begin{equation}\label{jx:gstep}
 g(x)-g(y)\le h(x+2\epsilon)-h(y+2\epsilon)\qquad(y<x\le n,\ \epsilon=x-y).
\end{equation}

\proofstep{Telescoping} Fix $y<x\le n$, $m\ge1$, $\delta=(x-y)/m$,
$x_i=y+i\delta$. Summing \eqref{jx:gstep} over $[x_{i-1},x_i]$,
$1\le i\le m$,
\[
 g(x)-g(y)\le h(x+2\delta)-h(y+2\delta)\le h(x)-h(y)+4\Lambda\delta,
\]
$\Lambda$ a Lipschitz constant of $h$ (Lemma~\ref{hn}). Letting
$m\to\infty$, $(g-h)(x)\le(g-h)(y)$.

\proofstep{The bounds} By monotonicity and fullness of $\Delta_{n,n}(B)$,
$(g-h)(x)\ge(g-h)(n)=r\Gamma_n(Y)-h(n)$. For $x'\le x$, $h\ge0$ and
\eqref{jx:gincl} with $(x',x',1)$ in place of $(x,y,\epsilon)$ give
\[
 (g-h)(x)\le(g-h)(x')\le g(x')\le r\Gamma_n(S_{x'+1}).
\]
As $x'\to-\infty$, $S_{x'+1}$ decreases to $B$ (Lemma~\ref{hn}); $\Gamma_n$
preserves decreasing limits and $r$ is $1$-Lipschitz, so
$r\Gamma_n(S_{x'+1})\to r\Gamma_n(B)$.
\end{proof}

\begin{proposition}\label{rankidentity}
For resolved $Y$ of finite height and $0\le x\le n$,
\begin{equation}\label{sectionformula}
 r(\Gamma_n(Y)\cap\Delta_{n,x}(0))=h^0(0,Y;x)
                          =x\,rY-H(Y)+h^1(0,Y;x).
\end{equation}
Consequently \eqref{globaldim} follows if the two kernels are
resolved and their sections agree with $D_n$.
\end{proposition}
\begin{proof}
Fix resolved $B\subset Y$ of finite height and put
$g(x)=r(\Gamma_n(Y)\cap\Delta_{n,x}(B))$,
$h(x)=h^0(B,Y;x)$. Lemma~\ref{jx:gineq} gives \eqref{gineq}.

Apply \eqref{gineq} on $[Y,\top]$ at $x=n$:
as $H\ge0$, $n\ge0$, the maximum is attained
at $\top$, and subtracting from $n\,r\top$ gives
$r\Gamma_n(Y)\ge n\,rY-H(Y)$. Then \eqref{gineq} on $[0,Y]$
puts the difference between the far left of
\eqref{sectionformula} and $h^0(0,Y;x)$ in
$[-h^1(0,Y;n),0]$. At fixed $x$ this difference is independent
of $n$, so Lemma~\ref{hn} gives equality.
\end{proof}

\proofstep{Images and generation}
Let $f$ respect the section coordinates, with $Y$ and
$B=Y\cap\ker f$ resolved, kernel on sections
$\Gamma_n(B)$, and preimage of the target flag of width $x$
in $\Gamma_n(Y)$ equal to
$\Gamma_n(Y)\cap\Delta_{n,x}(B)$. Then the image
in that flag has rank $g(x)-r\Gamma_n(B)\to h^0(B,Y;x)$
as $n\to\infty$ at fixed $x$, since
\eqref{gineq} bounds the difference above by zero and below by
\[
 r\Gamma_n(Y)-r\Gamma_n(B)-h^0(B,Y;n)
 =h^1(0,Y;n)-h^1(0,B;n)-h^1(B,Y;n),
\]
which tends to zero. This extends the section rank formula to
an image object: if the
images in a fixed flag are nested in $n$ and their
closed sum defines the image sections, its rank is their
limit by completeness and monotonicity. More generally one
can allow all sections liftable for every sufficiently
large width; their rank is no larger by the upper bound just
proved, provided the liftable pieces are directed and each
obeys the same image comparison.

For $0\le v_0\le v\le n$, $Y,B$ as above,
and $Y(v)=\Gamma_n(Y)\cap\Delta_{n,v}(0)$ (of rank $rY(v)$), the
excess of $f(Y(v))$ over the target flag of width $v_0$ is
at least
\begin{equation}\label{generate}
       (v-v_0)(rY-rB)-h^1(0,Y;v_0).
\end{equation}
Indeed the preimage of the flag in $Y(v)$ contains $Y(v_0)$,
with excess over $Y(v_0)$ $\le(v-v_0)rB$ by
\eqref{cutcompare} (subobjects $0\subset B$, endpoints $v_0,v$);
subtract its rank from
$rY(v)$ and use \eqref{sectionformula} at both widths and
$h^1(0,Y;v)\ge0$.

In particular, for finitely many $Y_i$ take $Y=\bigoplus Y_i$
and $f$ the addition map, assuming sections commute with finite
direct sums and $rY-rB=r(\sum Y_i)$. If $\bigoplus Y_i$ and
$\sum Y_i$ have slopes $\ge-v_0$ relative to zero and
the relevant objects are resolved, \eqref{generate} gives
\[
 (v-v_0)r(\textstyle\sum Y_i)
 \le r(\textstyle\sum\Gamma_v(Y_i))
 \le v\,r(\textstyle\sum Y_i)-H(\textstyle\sum Y_i),
\]
where $\Gamma_v$ denotes sections in the flag of width $v$;
the upper bound follows from inclusion in sections of the sum
and \eqref{sectionformula}. This reduces the section estimates
in the height argument to the comparisons above; establishing
\eqref{cutcompare}, \eqref{zeroslope} and the resolution
properties for all required objects is an essential part
of constructing the model.

\section{A model for the section comparisons}\label{towermodel}
\sectionopening{In this section, we construct section spaces $\Gamma_n$, $\Delta_{n,x}$ from numerical stage data and prove the comparisons \eqref{cutcompare} and \eqref{zeroslope} required in Section~\ref{sectioncomp}.}
 There are two scales: at one a single point
has mass $D\to0$; at the other only the
part between two neutral subspaces with rank difference
$\sim nu$, for fixed section width $n$, is kept. The distinction
matters when discarding errors. The input
data are stated explicitly; Sections~\ref{produce}--\ref{neutquot}
supply the data and the coordinate identifications.

\subsection{The cost of a neutral approximation}
\sectionopening{In this subsection, we derive rank identities for independent scalars and define the cost $L_p(A)$ of approximating $A$ by neutral subspaces, with the lower bounds of Lemma~\ref{hull}.}
\emph{Neutral} means of height zero. Assume the rank and
height laws of Sections~\ref{rr} and~\ref{tensorrr}, with
integer ambient ranks, and that the usual coordinate operations
(projections, preimages, kernels of scalar matrices)
preserve neutrality and satisfy rank-nullity. For an independent
scalar $J$ and a vector object $A$ of ambient rank $b$ put
$A\otimes J=A\cap J^b$, so $r(A\cap J^b)=rA\,rJ$.
Use these identities also for disjoint sets of coordinates
(sites), and assume operations on a family stay on
its sites. E.g.\ for $A,B$ independent of the sites of
$J$,
\[
 (A+J^b)\cap(B+J^b)=(A\cap B)+J^b,
\]
as $\supset$ is immediate and $r(A+J^b)=b\,rJ+(1-rJ)rA$ gives
equal ranks. Likewise $(A+J^b)\cap(A+K^b)=A+(J\cap K)^b$ if $A$ is
independent of the combined sites of $J,K$, by the same rank
calculation. For an integer
matrix $f$ from $b$ to $b'$ coordinates,
\[
               f^{-1}(A+J^{b'})=f^{-1}A+J^b .
\]
Indeed, with $G=fW^b$, $f(J^b)=G\cap J^{b'}$ by inclusion and
equality of ranks $(b-r\ker f)rJ$ (independence of kernel and
image from $J$), and the independent rank identities give
$G\cap(A+J^{b'})=(G\cap A)+(G\cap J^{b'})$:
the right side lies in the left and
both have rank $(1-rJ)r(G\cap A)+rJ\,rG$.
Take preimages. The same applies to maps with a specified
additive graph on other sites: intersect the graph
with $J^{b+b'}$; its projection on the input has rank
$b\,rJ$ by independence and injectivity, hence fills
$J^b$. For preservation of neutrality
take neutral graphs. Below only integer matrices
are used as coordinate maps.

For $p>0$ define
\[
 L_p(A)=\inf_{X\ \mathrm{neutral}}\{c(X)+p\,e(X,A)\}.
\]
Assume arbitrarily many independent copies $J_i$ of $J$ arise
by site permutations fixing $A$ and preserving rank, height and
all operations, the sites of each $J_i$ being disjoint
from those of the other copies and of $A$; likewise
with either factor copied.

\begin{lemma}\label{hull}
For independent $A,J$ as above,
\[
 L_p(A+J^b)\ge (1-rJ)L_p(A),\qquad
 L_p(A+J^b)\ge (b-rA)L_p(J).
\]
\end{lemma}
\begin{proof}
First inequality: take neutral $X$ and $m$ simultaneous
copies of $(X,A+J^b)$ by those permutations. Sort each list
by the same operations in decreasing order, replacing each
compared pair $U,V$ by $U+V,U\cap V$; a new object is
compared first to the largest, the intersection being carried
to the next comparison. This gives a chain, since both inputs
to the next comparison lie under the preceding sum.
The sum of coranks of the first list is unchanged, and the sum
of excesses of the first over the second does not increase,
since the two new common intersections contain the
sum and the intersection of the old ones, respectively.
The first list stays neutral by submodularity.

By the intersection identity and its sum counterpart, the sorted
second list has entries $A+S_{m,j}^b$, $S_{m,j}$ the $j$th sorted
scalar, where, with
$S_{m,0}=\top$ and $S_{m,j}=0$ for $j>m$,
\[
 S_{m+1,j}=S_{m,j}+(S_{m,j-1}\cap J_{m+1}).
\]
Taking ranks and using independence,
$rS_{m,j}=\Pr(\mathrm{Bin}(m,rJ)\ge j)$, which for fixed $\delta>0$
tends to zero uniformly in $j>m(rJ+\delta)$, since
$\operatorname{Var}/m^2\le1/(4m)$.
For each such $j$ and the corresponding sorted neutral $X_j$,
\[
 c(X_j)+p\,e(X_j,A+S_{m,j}^b)
       \ge L_p(A)-pb\,rS_{m,j}
\]
by the triangle inequality; the other costs are $\ge0$.
Divide the total by $m$, let $m\to\infty$, then
$\delta\downarrow0$, and take the infimum over $X$.

Second inequality: use the coordinate filtration.
Let $A_i$ be the image on coordinate $i$ of the elements of
$A$ with first $i-1$ entries zero; $\sum_i rA_i=rA$ by
rank-nullity. The slices of $A+J^b$ contain, hence equal,
$A_i+J$, as these ranks sum to
$b\,rJ+(1-rJ)rA$. The slices $X_i$ of a neutral $X$ are neutral,
and those of $X\cap(A+J^b)$ lie in $X_i\cap(A_i+J)$, so
\[
 c(X)+p\,e(X,A+J^b)
 \ge\sum_i \big(c(X_i)+p\,e(X_i,A_i+J)\big)
 \ge\sum_i(1-rA_i)L_p(J)
\]
by the first inequality with the scalar $A_i$ copied; no
identification of $b$ coordinates with a single one is needed.
\end{proof}

\subsection{Data at each stage}\label{stage}
\sectionopening{In this subsection, we state the numerical data required at each stage, among them the neutral scalars $K_0\subset K_i$ and the price bounds \eqref{stageprice}, introduce the relation $X\rightsquigarrow G$, and prove the cost estimates of Lemma~\ref{stageslice}.}
Index the stages by $m\to\infty$, limits being taken
along a fixed free ultrafilter on $\mathbb Z_{>0}$: a condition
holds eventually if its index set belongs to
the filter, so of two complementary conditions exactly one
holds eventually. Bounded real
sequences have unique limits (bisect a
bounding interval); $o(1)$, $O(1)$ are in this sense. Suppress
the stage index and divide heights at each stage
by the positive scale defining the limiting height;
all slope parameters below are in these normalized units.

Let $D,s,M,u,p>0$,
$\epsilon=1/(m+1)$, $D\le\epsilon$, $s\ge m+1$,
$M\ge s/D$. A quantity is negligible if it is $o(M^{-j})$
for every fixed integer $j\ge0$. Let $R_*$ be a scalar on
base sites, and $I_i$, $i\ge1$, scalars on mutually disjoint
point sites disjoint from the base; $I_Q=\bigcap_{i\in Q}I_i$
for finite $Q$, $I_\varnothing=\top$. Suppose:
\begin{enumerate}
\item $\top/R_*$ has slopes $\le s$, $\top/I_i$ has slopes
$\le M$, $H(I_i)\le2D$, and for every $Q$ with $d_Q=|Q|D\le2s$
there is $J_Q\subset I_Q$ on its sites with
\begin{equation}\label{blocksmall}
 s\,rJ_Q\le\epsilon,\qquad I_Q/J_Q
              \text{ has slopes at most }\epsilon-d_Q .
\end{equation}
The point sites are interchangeable by permutations fixing the
base and any prescribed countable set of outside sites.
\item There are neutral scalars $K_0\subset K_i$, $i\ge1$,
with
\begin{align*}
 c(K_0)&\le u(s+\epsilon),&
 M^m p\,e(K_0,R_*)&\le u,\\
 c(K_i)&\le uD(1+\epsilon/s),&
 M^m p\,e(K_i,R_*+I_i)&\le u ,
\end{align*}
and
\begin{equation}\label{stageprice}
 L_p(R_*)\ge u(s-\epsilon),\qquad
 L_p(R_*+I_i)\ge uD(1-\epsilon).
\end{equation}
\end{enumerate}
In particular $c(K_0)/u=s+o(1)$ by
\eqref{stageprice}.

For a neutral $X$ of ambient rank $b$ and $G$ off the base
write $X\rightsquigarrow G$ if
\[
             (p/u)\,e(X,R_*^b+G)\quad\text{is negligible}.
\]
The symbols stand for sequences. The relation survives enlarging $G$,
decreasing $X$ among neutral spaces, and simultaneous sums and
intersections; for intersections use the independent scalar
identity above and bound the new error by the sum of the old
ones, which also works for $O(M)$ intersections with uniformly
negligible errors. Images and preimages under an integer
coordinate matrix $f$ preserve it: for images apply $f$ to
the common intersection; for preimages use the preimage
identity and rank-nullity. With $C_Q=\bigcap_{i\in Q}K_i$,
$C_Q^b\rightsquigarrow I_Q^b$ when $d_Q\le2s$.

\proofstep{Using a strictly negative slope difference}
Let $G'\subset G$ off the base, $\top/G$ of slopes
$\le B$, $B\ge0$, and $G/G'$ of slopes $\le-s-\delta$,
$\delta>0$. For neutral $X$,
\begin{equation}\label{slopeloss}
 \delta\,e(X,R_*^b+G')\le(\delta+s+B)e(X,R_*^b+G).
\end{equation}
Indeed for $U=R_*^b+G$, $U'=R_*^b+G'$, $U/U'$ has slopes
$\le-\delta$ by the upper tensor bound for
$[G',G]$ and $[R_*,\top]$, whose product
is $[G'+(G\cap R_*^b),G]$, transposed to $[U',U]$;
the height equality for transposition follows by subtracting
the endpoint formulas for $H(G+R_*^b)$ and
$H(G'+R_*^b)$ from \eqref{tensorend} with upper factor $\top$.
Likewise $\top/U$ has slopes $\le s+B$. Upper bounds
persist on intersecting the endpoints with $X$, by the
$h^0$ comparison preceding Lemma~\ref{tensorbound}. Therefore
\[
 \delta\big(r(X\cap U)-r(X\cap U')\big)
 \le H(X\cap U)-H(X\cap U')
 \le H(X\cap U)\le(s+B)e(X,U),
\]
using $H(X)=0$, proving \eqref{slopeloss}. For fixed
$\delta$ and $B=O(M)$ it gives $X\rightsquigarrow G\Rightarrow
X\rightsquigarrow G'$.

\begin{lemma}\label{stageslice}
For $d_Q\le 2s$, every $X\rightsquigarrow I_Q^b$ satisfies
\[
 c(X)/u\ge b\min(d_Q,s)-o(1),\qquad e(X,C_Q^b)/u=o(1).
\]
In particular $c(C_Q)/u=\min(d_Q,s)+o(1)$.
\end{lemma}
\begin{proof}
First let $d_Q\ge s+2\delta$, $\delta>0$ fixed.
Then $\top/I_Q$ has slopes $\le M$: this property
is closed under intersecting lower endpoints by
\eqref{subaddrr} and the comparison from $[A\cap B,A]$ to
$[B,A+B]$, and passes to coordinate powers by additivity for
direct sums. (Here and below heights are additive on direct sums;
the variational functions then add, by direct
sums of maximizers for the lower bound and cutting at one
summand, using transposition, for the upper bound.)
By \eqref{blocksmall} and \eqref{slopeloss},
$X\rightsquigarrow J_Q^b$, hence
\[
 c(X)/u\ge b(1-rJ_Q)L_p(R_*)/u-o(1)\ge bs-o(1)
\]
by Lemma~\ref{hull} with $A=J_Q^b$.
In general extend $Q$ to $Q'$ with
$|Q'|=\max(|Q|,\lceil(s+2\delta)/D\rceil)$; then
$X\cap C_{Q'\setminus Q}^b$ is admissible for $I_{Q'}^b$, with
added cost $/u$ at most
$b(d_{Q'}-d_Q)(1+\epsilon/s)$ by the pointwise upper bounds;
let $\delta\downarrow0$.
For $C_Q$ the opposite bound follows by summing the
point costs and $K_0\subset C_Q$. Finally apply the first assertion
to $X+C_Q^b$ and use $e(X,C_Q^b)=c(C_Q^b)-c(X+C_Q^b)$.
\end{proof}

\subsection{Taking sections and imposing a point}\label{sectionslice}
\sectionopening{In this subsection, we define the section spaces $\Gamma_n(Y)$, $\Delta_{n,x}(Y)$ in metric limits of neutral intervals and the optimal point cost $R(Y)$, and prove the comparison \eqref{cutcompare} in Proposition~\ref{pointproof}.}
For the metric limit of stage objects, identify sequences with
rank distance $\to0$; the excess inequalities give
well-defined sums, intersections and ranks. Assume the limiting
height is $\le$ the limit of the stage heights of
any representative, with equality attainable for finite-height
objects. We consider objects $Y$ with representatives $Y_m$
of finite height $o(s)$ supported off the base and all point
sites, and assume height-attaining representatives
can be so chosen for finite-height objects. All supports
involved are assumed countable. Sums and intersections of
representatives keep the support and $o(s)$ height
bounds by submodularity; attainment of the optimal height
is a separate condition, used for representatives
selected for that purpose.
The same support property is required for slope steps.

For fixed $x\in\R$ let $Q_x$ be the first
$\lfloor(s-x)/D\rfloor$ points at sufficiently large stages, so
$d_{Q_x}=s-x+o(1)$. For each integer $n\ge0$ take the
metric limit of the neutral intervals
\[
                 [K_0^b,C_{Q_n}^b]
\]
with rank above $K_0^b$ and distances divided by $u$;
the ambient rank is $nb$ by Lemma~\ref{stageslice}, and
$C_{Q_x}^b$ has rank $b\max(x,0)$ there for $x\le n$.
Let $\Gamma_n(Y)$ be the largest class represented by a
neutral $X$ in this interval with $X\rightsquigarrow Y_m$
for some representative of $Y$, and $\Delta_{n,x}(Y)$
likewise with target $Y_m+I_{Q_x}^b$.

These maxima exist. The family contains $K_0^b$ and is directed
by sums (adding the two representatives of $Y$ if necessary).
For each integer $j\ge1$ take a pair of sequences within $1/j$
of the supremal rank. At stage $m$ use the largest $j\le m$
such that the stage rank is within $2/j$ of the supremum, the
representative of $Y$ is within rank distance $1/j$ of a fixed
representative, its height$/s$ is $\le1/j$,
and the error in $\rightsquigarrow$ is $\le M^{-j}$;
if no such $j$ exists use the bottom space and the fixed
representative. Each fixed $j$ qualifies eventually, so the chosen
index $\to\infty$ and the resulting pair attains the
supremum; by directedness and strict increase of rank under
strict inclusion it is the maximum. The diagonal argument
also works for $Y_j\to Y$, allowing the extra
distance $\operatorname{dist}(Y_j,Y)$ when testing representatives;
in particular the sectional rank at $Y$ is $\ge$ the upper
limit of the sectional ranks at $Y_j$ (take a subsequence
approaching the upper limit).

Order is preserved (add a representative of the larger
object), so by the preceding rank bound and nesting, decreasing
sequences of sections converge to the sections of the limit.
Intersections are preserved by the intersection rule for
$\rightsquigarrow$ and distributivity of the independent
$I_{Q_x}^b$. The top is admissible for $\Gamma_n(\top)$ and
$\Delta_{n,n}(Y)$. Restricting to width $j\le n$ is
intersecting with $C_{Q_j}^b$ and preserves admissibility
for spaces already in that interval. Section~\ref{seccoords} identifies this interval with
a lattice in $n$ actual section coordinates.

\proofstep{Optimal point cost}
At a single point, say point $1$, put
\[
 b-R(Y)=\inf\lim_m c(X)/(uD),\qquad
              X\rightsquigarrow Y_m+I_1^b ,
\]
with the infimum over representatives as above and neutral $X$
in the whole ambient space (infinite limiting cost allowed).
$X=K_1^b$ gives $R(Y)\ge0$. By Lemma~\ref{hull} with
$A=Y_m$, $J=R_*+I_1$, every competitor satisfies
\[
 c(X)/(uD)\ge(b-rY_m)(1-\epsilon)-o(1),
\]
as the negligible error stays $o(1)$ after division by
$D$ ($1/D\le M$). Thus $R(Y)\le rY$.
The infimum is attained by the preceding diagonal choice with
normalized cost in place of rank; likewise
$R(Y)\ge\limsup_j R(Y_j)$ if $Y_j\to Y$.
Permuting sites transfers a minimizer to every point $i$,
fixing its representative of $Y$, with identical costs and
errors; conversely the bound defining $R(Y)$ applies to any
sequence of single points, moving each to point $1$.

\begin{proposition}\label{pointproof}
The comparison \eqref{cutcompare} holds in this model. The
resolved objects are closed under rank limits and the operations
\[
                  (Y,Z)\longmapsto(Y\cap f^{-1}Z,\ fY+Z)
\]
for every fixed integer coordinate matrix $f$ whose images and
inverse images preserve the stated class of representatives.
\end{proposition}
\begin{proof}
Let $y\le x\le n$, $Q=Q_y\setminus Q_x$,
$X$ a neutral representative imposing $A$ on $Q_y$,
and $X'$ one imposing $B$ on $Q_x$. For $i\in Q$ let $Z_i$ be
optimal for $B$ with uniform cost
$c(Z_i)/(uD)=b-R(B)+o(1)$, all obtained by moving
one minimizer while fixing the support of its target
representative $B_m$, so the intersection imposes the
same $B_m$ at every point. As $B\subset A$, $X+Z_i$ is admissible for
$A$ at $i$ (with the sum of the
representatives of $A,B$). Hence
\[
 \frac{e(X,Z_i)}{uD}
  =\frac{c(Z_i)-c(X+Z_i)}{uD}\le R(A)-R(B)+o(1)
\]
uniformly; otherwise moving a worst point at each nonempty
stage to point $1$ contradicts the infimum.
The errors in the point relations are uniformly negligible
and $|Q|=O(M)$, so $\bigcap_{i\in Q} Z_i$ imposes $B$ on
$Q$ by independent distributivity, and its intersection with $X'$
imposes $B$ on $Q_y$ (summing the two representatives
of $B$ if necessary). Adding $K_0^b$ ensures
membership in the neutral interval and keeps admissibility, as
$K_0^b\rightsquigarrow0$. The excess of $X\cap X'$ over this
competitor, divided by $u$, is
$\le|Q|D(R(A)-R(B)+o(1))$; as $|Q|D\to x-y$, maximizing $X,X'$
gives \eqref{cutcompare}.

This also gives $\Delta_{n,y}(0)=C_{Q_y}^b$:
the definition permits representatives of zero of
vanishing but possibly positive rank; the same calculation
with $A=B=0$, $x=n$, $X'=C_{Q_n}^b$, $Z_i=K_i^b$
(normalized costs $\to b$) shows the excess over
$C_{Q_y}^b$, divided by $u$, vanishes, and the reverse inclusion
is immediate. With $y=0$, $\Gamma_n(0)=0$.
This proves the required flag and widening properties.

At a single point choose minimizers $X,W$ for $Y,Z$.
Then $X\cap f^{-1}W,fX+W$ are admissible for the indicated
pair, and their codimensions add to $c(X)+c(W)$ by rank-nullity
for $X\to(fX+W)/W$. Passing to infima,
\[
 R(Y)+R(Z)\le R(Y\cap f^{-1}Z)+R(fY+Z).
\]
For resolved inputs the left side equals the sum of the two
output ranks by the same identity; as $R\le r$, both outputs
are resolved. Closure under
limits follows from upper semicontinuity; $0,\top$
are resolved by the bounds and the full-space competitor.
\end{proof}

\subsection{The vanishing comparison}\label{towernegative}
\sectionopening{In this subsection, we discard small summands as in \eqref{dropterm}, bound two layers by \eqref{twolayer}, and deduce the vanishing comparison \eqref{zeroslope} in Proposition~\ref{towerproof} under additional site-moving and height-comparison assumptions.}
First we discard a small summand without
dividing its rank by the possibly much smaller $u$.
Let $X\rightsquigarrow G+J^b$, with $F=R_*^b+G$
independent of the scalar $J$ and $s\,rJ\le\epsilon$.
Then there is a neutral $X'$ with
\begin{equation}\label{dropterm}
                X'\rightsquigarrow G,\qquad e(X,X')/u=o(1).
\end{equation}
Choose $j\to\infty$ slowly enough that $j+2\le m$ and
$\lambda e(X,F+J^b)\le u/(j+1)$ for $\lambda=p M^{j+2}$;
this is possible by negligibility, taking the largest allowed
$j$ at each stage. Testing with $K_0^b$ gives
$L_\lambda(F)\le3bus$; choose neutral $X'$ within $u/(j+1)$
of this infimum. Then
\[
 M^j(p/u)e(X',F)\le (3bs+1)/M^2\to0 .
\]
By Lemma~\ref{hull} and the competitor $X+X'$,
\begin{align*}
 (1-rJ)L_\lambda(F)
 &\le c(X+X')+\lambda e(X,F+J^b)+\lambda e(X',F)\\
 &\le L_\lambda(F)+2u/(j+1)-e(X,X').
\end{align*}
As $rJ L_\lambda(F)\le3bu\epsilon$, this proves \eqref{dropterm}.

\proofstep{Two layers}
For nested stage objects $B'\subset B_1\subset Y_1$ independent
of a scalar $I$ put $G=Y_1\cap(B_1+I^b)$. For any $U,V\in\R$,
\begin{align}
 h^0(B',G;U)
 &\le h^0(B',Y_1;U-V)+(rY_1-rB')h^0(0,I;V)\notag\\
 &\qquad+h^0(B',B_1;U)+(rB_1-rB')H(I).\label{twolayer}
\end{align}
Cut at $L=B'+(Y_1\cap I^b)=Y_1\cap(B'+I^b)$.
The first interval $[B',L]$ is the transpose of
$[B',Y_1]\otimes[0,I]$ with equal degree, since
$[L,Y_1]=[B',Y_1]\otimes[I,\top]$ and subtraction of
\eqref{tensorend} gives the degree equality.
The second interval $[L,G]$ is the restriction of
$[B'+I^b,B_1+I^b]$ by intersection with $Y_1$, the latter
a transpose of $[B',B_1]\otimes[I,\top]$ as in
\eqref{slopeloss}. Apply \eqref{subaddrr} and \eqref{tensorcost}
with parameters $(U-V,V)$ and $(U,0)$, using $rI\le1$ and
$h^0(I,\top;0)=H(I)$.

\begin{proposition}\label{towerproof}
Assume in addition that finitely many point sites can be moved
to fresh sites outside the reserved ones, fixing the base, other
designated point sites and any countable set of outside sites,
and the limiting height comparison for bounded-height
competitors between fixed representatives. Then
\eqref{zeroslope} holds.
\end{proposition}
\begin{proof}
Fix $x\le n$ and an upper slope bound $a<-x$ on $Y/B$.
Let $A=Q_n$, $C=Q_x\setminus A$,
\[
 \eta=-x-a,\qquad U=n+\eta/2,\qquad
 V=n-x-\eta/2,\qquad w=-n-\eta/4 ,
\]
so $U-V=-a$, $V<n-x$, $w+U=\eta/4>0$.
Take maximizing representatives $X_1,X_2,Z$ for
$\Gamma_n(Y),\Delta_{n,x}(B),\Gamma_n(B)$ with
targets $Y_0,B_0+I_{Q_x}^b,B_2$, and a representative $B'$
attaining the limiting height of $B$. Move the sites of $C$
by a permutation $g$ to fresh sites, fixing the base, the sites
of $A$ and those of $Y_0,B_0,B_2,B'$. For $X=X_1\cap X_2$
and $I=gI_C$,
\[
 gX\rightsquigarrow Y_0\cap(B_0+I^b),\qquad
 gX\rightsquigarrow I_A^b ,
\]
the latter by $X\subset C_A^b$ and the fixed sites
of $I_A$ ($gC_A=C_A$ is not required).

Replacing a representative $D_0$ by the maximizer
$S_{-s}$ of $[D_0,\top]$ raises the rank by at most
$H(D_0)/s=o(1)$, does not raise the height, and makes the
ambient quotient of slopes $\le s$. Doing this to
$B'+B_0$, then to $B_1+Y_0$ ($B_1$ the result), gives
$B'\subset B_1\subset Y_1$ representing $B,B,Y$.
If $h^0(B,Y;t)=0$, then $h^0(B',Y_1;t)\to0$:
maximizing competitors have heights $\le
H(B')+|t|b$ and limiting objects between $B$ and
$Y$, so a positive limiting gain would contradict the assumed
height comparison, as $H(B')\to H(B)$. Likewise
for $[B',B_1]$ and any fixed $t$.

Put $G=Y_1\cap(B_1+I^b)$; $H(I)\le2d_C=O(1)$, and
$h^0(0,I;V)\to0$ by cutting at $gJ_C$:
the lower piece contributes $\le V_+rJ_C$ as $H\ge0$,
and the upper piece contributes $0$ at
large stages since $\epsilon-d_C\to x-n<-V$.
So all four terms on the right of \eqref{twolayer} tend to
zero, and for $G'=S_{-w}$ in $[B',G]$,
\[
 (w+U)(rG'-rB')\le h^0(B',G;U)\to0,\qquad
 H(G')\le H(B')-w(rG'-rB').
\]
Thus $G'$ represents $B$ outside the reserved sites,
$G/G'$ has slopes $\le w$, and $\top/G$ slopes
$\le2M$ by the upper tensor bound on the quotient
by $B_1+I^b$ and closure under intersections.

Now $gX\rightsquigarrow G\cap I_A^b$, and
\[
 [(G'\cap I_A^b)+(G\cap J_A^b),\ G\cap I_A^b]
                  =[G',G]\otimes[J_A,I_A]
\]
has slopes $\le w+\epsilon-d_A\le-s-\eta/8$ eventually,
as $d_A=s-n+o(1)$, and its upper endpoint has ambient quotient
slopes $\le2M$. By \eqref{slopeloss} and enlargement,
$gX\rightsquigarrow G'+J_A^b$; by \eqref{dropterm} there is
$X'\rightsquigarrow G'$ with $e(gX,X')=o(u)$; and
$e(gX,C_A^b)=o(u)$ by Lemma~\ref{stageslice}.
So $gX$ has excess $o(u)$ over
$(X'+K_0^b)\cap C_A^b$, admissible for $\Gamma_n(B)$, and
maximality of $Z$ gives $e(gX,Z)=o(u)$.
Undo the permutation: $g^{-1}Z\rightsquigarrow B_2$ since the base and
$B_2$ were fixed, and adding $K_0^b$ and cutting by $C_A^b$
does not increase the excess from $X$. Hence $X$ lies
in the limiting $\Gamma_n(B)$.
\end{proof}

\proofstep{Closure under slope steps}
For resolved $B,Y$ let $g_n$ be the function $g$ of
\eqref{gineq} at width $n$. As shown after that inequality,
$g_n(z)-r\Gamma_n(B)\to h^0(B,Y;z)$ for fixed $z\in\R$
as $n\to\infty$, by \eqref{sectionformula} at width $n$ and
the vanishing of the three $h^1$ corrections. For $z<x<t$,
\eqref{zeroslope} for $Y/S_t$ and then \eqref{cutcompare}
give
\[
 (x-z)(rS_z-rB)
 \le h^0(B,Y;x)-h^0(B,Y;z)
 \le (x-z)(R(S_t)-R(B)),
\]
the first by Lemma~\ref{hn}, the second as the limit of
the bounds on $g_n(x)-g_n(z)$. As $t\downarrow z$, $S_t\downarrow S_z$:
the $S_t$ are Cauchy in rank and
the limit maximizes at $z$ by lower semicontinuity and continuity
of $h^0$, so maximality gives equality. Taking $x=(z+t)/2$
and upper semicontinuity of $R$ gives $R(S_z)=rS_z$.
Thus the point and slope arguments propagate resolution from
initial examples, which we produce next together with the stage data.

\section{Producing the stage data from a family}\label{produce}
\sectionopening{In this section, we derive the stage inequalities of Section~\ref{stage} from the growth hypothesis \eqref{grow} on sums of independent copies of a family, keeping track of the factors $D$, $s$, $M^m$.}
 Heights are in their original units for now.

\subsection{An elementary estimate for products}
\sectionopening{In this subsection, we prove the variance bound \eqref{variancecost} for the variational functions of tensor powers $P^{\otimes k}$ of an interval, define suitable scalars by \eqref{moderate}, and deduce the price comparison \eqref{priceratio}.}
Let $P$ be a finite-height interval of rank $q>0$, of one of
two types:
\begin{enumerate}
\item $P=[0,I]$, with $H(X)+\tau(rI-rX)\ge qd$ for $X\subset I$,
\item $P=[Y,\top]$, with $H(X)+\tau(rX-rY)\ge qd$ for $X\supset Y$.
\end{enumerate}
The objects are scalar, $\tau,d>0$, and we assume the independent
tensor hypotheses of Section~\ref{tensorrr} for all copies
and their subintervals. For $k$ independent copies,
$P^{\otimes k}=[0,\bigcap I_i]$, resp.\ $[\sum Y_i,\top]$, and
for $0<w<kd$
\begin{equation}\label{variancecost}
 q^{-k}
 \begin{cases}
 h^0(P^{\otimes k};w)&\text{in case 1},\\
 h^1(P^{\otimes k};-w)&\text{in case 2}
 \end{cases}
 \ \le\frac{\tau kd}{4(kd-w)} .
\end{equation}
Here and below, equal copies means that all numerical
data agree under the site permutations.

Proof: subdivide $[0,\tau]$ with mesh $\le\delta$.
In case 1 cut the interval of objects at the maximizers $S_t$
in increasing order, with endpoints $0$ and $I$, and
assign $T=t$ to $[S_t,S_{t'}]$ ($t<t'$ consecutive),
$T=0$ to $[0,S_0]$, $T=\tau$ to $[S_\tau,I]$;
each piece has slopes $\le-T$.
Choose each piece with probability its rank$/q$.
The height rise from $S_t$ to $S_{t'}$ is $\le t'$ times
the rank gain, and $H(S_0)=0$, so
\[
 q\,\mathbb E T\ge H(S_\tau)+\tau(rI-rS_\tau)-\delta q
                       \ge q(d-\delta).
\]
In case 2 use $S_{-t}$ in decreasing parameter order, with
$T=\tau$ on $[Y,S_{-\tau}]$, $T=t$ on
$[S_{-t'},S_{-t}]$ for $t<t'$, and $S_0=\top$.
These pieces have slopes $\ge T$, by comparing
the upper endpoint with all intermediate competitors,
and the height fall on the latter pieces is $\le t'$ times
the rank gain; so
$q\,\mathbb E T\ge H(S_{-\tau})+\tau(rS_{-\tau}-rY)-\delta q$.

As in Lemma~\ref{tensorbound}, subdividing successively in
each factor bounds the variational function by the sum of the
rectangular contributions, which after division by
$q^k$ is $\le\mathbb E(w-W)_+$, $W$ the sum
of $k$ independent copies of $T$ (upper slopes in case 1,
lower slopes in case 2). Let $b_0=\mathbb E W$.
For small $\delta$, $b_0\ge k(d-\delta)>w$, and
\[
 (w-y)_+\le\frac{(y-b_0)^2}{4(b_0-w)},\qquad
 \operatorname{Var} W\le\tau b_0 ,
\]
by completing a square and $0\le T\le\tau$.
As $b_0/(b_0-w)$ decreases in $b_0$,
$\delta\downarrow0$ gives \eqref{variancecost}.

\proofstep{A useful scalar}
For $0<\alpha\le1/5$, $Q,S>0$, call $I$ suitable at size $D$
if $0<D\le\alpha S$, $\top/I$ has slopes $\le QS$,
$H(I)\le2D$ and
\begin{equation}\label{moderate}
 D\le H(X)+(\alpha^3 S/8)(rI-rX)\quad(X\subset I).
\end{equation}
For $kD\le2S$ the maximizer $J$ at parameter $kD-\alpha S$
in $[0,\bigcap I_i]$ has $rJ\le\alpha$:
if $kD\le\alpha S/2$ the parameter is negative and
$J=0$; otherwise take $w=kD-\alpha S/2$,
$d=D$ in case 1 (valid as $q\le1$ and $rI>0$ by
\eqref{moderate}); testing at $J$ gives
\[
 \tfrac12\alpha S\,rJ
 \le h^0(0,\textstyle\bigcap I_i;w)
 \le\frac{(\alpha^3S/8)kD}{2\alpha S},
\]
so even $rJ\le\alpha/4$. The slopes above $J$ are
$\le\alpha S-kD$.

Let $R$ be independent of the copies, $\top/R$ of slopes
$\le S$, and $N=(\alpha+1+Q)/\alpha$. For every $a>0$,
\begin{equation}\label{priceratio}
       \frac DS L_a(R)\le (1+5\alpha)L_{Na}(R+I).
\end{equation}
Indeed let $k=\lceil(1+2\alpha)S/D\rceil$, so
$kD\le(1+3\alpha)S\le2S$. By independence and the excess
inequality, intersecting neutral competitors
for $R+I_i$ gives a competitor for $R+\bigcap I_i$ of total cost
$\le$ the sum of their costs. With $G=\bigcap I_i$, $G'=J$,
$s=S$, $B=QS$, the slope difference in \eqref{slopeloss} is
$\ge\alpha S$. Thus
\[
 (1-\alpha)L_a(R)\le L_a(R+J)
 \le L_{Na}(R+G)\le kL_{Na}(R+I)
\]
by Lemma~\ref{hull}, and $(1+3\alpha)/(1-\alpha)\le1+5\alpha$.

\subsection{Uniformity in position}
\sectionopening{In this subsection, we state the growth assumption \eqref{grow}, minimize the height over a class of families closed under translated rescaled limits to obtain robust positions \eqref{robust}, and construct the suitable scalars of Lemma~\ref{blockfamily}.}
Let $A(z)$, $z\in Z$, be a scalar family as in
Section~\ref{geometry}, on a common countable support,
of constant rank $0<r<1$. Write $b=1-r$, let $z_x$ be
the real one-parameter subgroup with $t(z_x)=x$, and assume
\[
             a_0 E(z)\le H(A(z))\le C_1 E(z),\qquad a_0>0.
\]
Growth assumption: $\forall\delta>0\ \exists C_\delta<\infty$
such that for $j$ independent copies
$A_i(z_i)$ with $t(z_i)$ in an interval of length $W$, some
neutral scalar $K$ satisfies
\begin{equation}\label{grow}
 c(K)\le C_\delta e^{W+\delta j}b^j,\qquad
 e(K,\textstyle\sum_i A_i(z_i))\le e^{-j/\delta} b^j .
\end{equation}
This is a strong simultaneous assertion at two exponential rates.

Assume a nonempty class of such families with common constants,
closed under translated, rescaled rank limits: for
families $A_j$ and shifts $\xi_j\in\R$, the limit of
$A_j(zz_{\xi_j})$, with stage heights divided by $e^{\xi_j}$,
lies in the class, with height $\le$
any limiting height of representatives at vanishing
rank distance; and the site, height and product laws
hold within the class.

For the lower bound,
Proposition~\ref{robustheight} gives a sufficient
condition. Suppose its conclusion holds with a common $a$
at the stages and every finite-height object of the limit
has a height-attaining representative. For an object
at distance $<a$ from the limiting $A(z)$, such a
representative eventually has distance $<a$ at the
stages, so its rescaled height is
$\ge a E(zz_{\xi_j})e^{-\xi_j}=a E(z)$; limits preserve
\eqref{robustbound} itself. The upper bound follows from
the one-sided inequality for representatives.

Minimize $\sup_x e^{-x}H(A(z_x))$ over the class; a minimizing
sequence and a limit with zero shifts attain the infimum
$L\ge a_0$. For this family, $\forall\gamma>0\ \exists n\in\mathbb Z_{\ge1}$
such that each interval $[\xi-n,\xi+n]$
contains an $x$ with
\begin{equation}\label{robust}
 \operatorname{dist}(X,A(z_x))\le1/(n+1)
 \quad\Longrightarrow\quad H(X)\ge(1-\gamma)H(A(z_x)).
\end{equation}
Otherwise take for each $n$ a failing interval with center
$\xi_n$; for fixed $y$ and $n\ge |y|$ the position
$\xi_n+y$ has a violating competitor; these represent
the same object in the translated limit, with rescaled height
$\le(1-\gamma)L e^y$, contradicting minimality.

\begin{lemma}\label{blockfamily}
Fix $\alpha,Q$ as above. For every $S=e^\xi$ there are
$x\in\R$ and $k\in\mathbb Z_{>0}$, with $|x-\xi|$ and $k$
bounded independently of $\xi$, and a suitable $I$
at size $D=(1-\alpha)QS b^k$ containing the sum of $k$
independent copies of $A(z_x)$ and supported on their sites.
\end{lemma}
\begin{proof}
Choose $\gamma>0$ with $112\gamma\le\alpha^2$,
$16\gamma Q\le\alpha^3$; $n$ as in \eqref{robust};
and $k_0$ with
$\gamma k_0\ge1$, $\gamma^2 k_0\ge n+1$,
$\alpha k_0\ge5$ and $Q b^{k_0}\le\alpha$.
Let $c=Qb/(1+\alpha/4)$,
$w=\log(c/(C_1 k_0))$, $x\in[\xi+w-2n,\xi+w]$ satisfying
\eqref{robust}, and
\[
 A=A(z_x),\quad k=\lfloor cS/H(A)\rfloor,\quad
 \sigma=k H(A)/b,\quad J=\sum_{i=1}^k A_i
\]
with independent copies $A_i$. Then $k_0\le k\le c e^{2n-w}/a_0$
and
\[
       (1+\alpha/4)\sigma\le QS\le(1+\alpha/2)\sigma ,
\]
the last by $(1+\alpha/4)(1+1/k)\le1+\alpha/2$.
The independent product laws and \eqref{tensorend} for the quotient
intervals give $c(J)=b^k$,
$H(J)=\sigma b^k$. For all $X$,
\[
 (1-\gamma)H(A)\le H(X)+\gamma^2\sigma\operatorname{dist}(X,A),
\]
by \eqref{robust} if $\operatorname{dist}(X,A)\le1/(n+1)$, and by
the last term alone otherwise.

Set $Y=S_{2\gamma\sigma}$ on $[0,A]$ and $e_0=b/k$.
Then $H(Y)\le H(A)-2\gamma\sigma(rA-rY)$ by comparison
with $A$, and the last estimate at $Y$ gives
$rA-rY\le e_0/(2-\gamma)\le e_0$, so
$c(Y)^k\le(1+1/k)^k b^k\le3b^k$.
For $X\supset Y$, $\operatorname{dist}(X,A)\le rX-rY+e_0$ gives
\[
 H(X)+\gamma^2\sigma(rX-rY)
 \ge(1-\gamma-\gamma^2)\sigma e_0
 \ge (1-3\gamma)\sigma\, c(Y)/k ,
\]
as $c(Y)\le(1+\gamma)b$. For $J'=\sum Y_i$ on the
corresponding sites, case 2 of \eqref{variancecost} with
$d=(1-3\gamma)\sigma/k$, $\tau=\gamma^2\sigma$,
$w'=(1-\gamma)kd$ gives
\[
 h^1(J',\top;-w')\le(\gamma\sigma/4)c(Y)^k .
\]
Each $Y_i$ has slopes $\ge-2\gamma\sigma$ relative to zero
by maximality, and so does their sum: for a subobject $D$
of the sum add the $Y_i$ successively;
by supermodularity of $F_{2\gamma\sigma}$ each addition
has gain $\ge0$, by comparison with the intersection.
So submodularity of height at $X,J'$ gives
$H(X+J')\le H(X)+2\gamma\sigma e(J',X)$. Testing the last
$h^1$ bound at $X+J'$, with $J'\subset J$, $w'\ge(1-4\gamma)\sigma$
and $c(X+J)\le b^k$,
\begin{equation}\label{robustsum}
 \sigma c(X+J)-7\gamma\sigma b^k
                   \le H(X)+2\gamma\sigma e(J,X).
\end{equation}

Finally let $I=S_{-QS}$ on $[J,\top]$. Then
$H(I)\le H(J)-QS(rI-rJ)$, $\top/I$ has slopes $\le QS$,
and \eqref{robustsum} at $X=I$ gives
$(QS-\sigma)(rI-rJ)\le7\gamma\sigma b^k$,
so $rI-rJ\le\alpha b^k/4$. Now $D\le\alpha S$,
$H(I)\le\sigma b^k\le2D$, and for $X\subset I$
\eqref{robustsum} gives
\[
 H(X)+2\gamma\sigma(rI-rX)
 \ge \sigma(1-\alpha/4-7\gamma)b^k\ge D,
\]
using $(1-\alpha)(1+\alpha/2)\le1-\alpha/4-7\gamma$;
as $2\gamma\sigma\le\alpha^3 S/8$, this is \eqref{moderate}.
\end{proof}

\subsection{Selecting a scale and a price}
\sectionopening{In this subsection, we choose, for every price multiplier $P\ge1$, a scale, a price and independent scalars $R,I$ with enlargements $Y_j$ satisfying the price bounds \eqref{sharpprice}.}
Fix $z_1,\ldots,z_l$ and $0<\beta\le1/8$.
There are $Q,M_0>0$ such that for \emph{every}
price multiplier $P\ge1$ there are $S=e^\xi$, $\Lambda>0$,
independent $R,I$ and $D>0$ with:
\begin{enumerate}
\item $\top/R$ has slopes $\le S$, $L_\Lambda(R)>0$,
$I$ is suitable with parameter $\beta$ and size $D$,
and $S/D\le M_0$;
\item for each $j$ there is an enlargement $Y_j$ of
$A(z_jz_\xi)$ on the same sites, of rank gain $\le\beta$
and no greater height, such that, for independent
copies of the $Y_j$ off $R,I$ and $V=(D/S)L_\Lambda(R)$,
\begin{equation}\label{sharpprice}
 L_{P\Lambda}(R+I)\le(1+\beta)V,\qquad
 L_{P\Lambda}(R+I+Y_j)\le b(1+\beta)V .
\end{equation}
\end{enumerate}

Choose $0<\alpha\le\beta$ so small that
$(1+\alpha)^2\le(1+\beta)(1-\alpha)^{l+1}$.
Choose $t_0\ge\max_j |t(z_j)|$, $t_0>0$, with
$C_1E(z_j)\le t_0\alpha b$ for all $j$. Put
$Q=(1+l t_0)/\alpha$, $G=(1+\alpha)Q$.
For each $\xi$ apply Lemma~\ref{blockfamily} at $S=e^\xi$
with the smaller $\alpha$, and enlarge $A(z_jz_\xi)$ to the
maximizer at parameter $-t_0 S$ on $[A(z_jz_\xi),\top]$:
the rank gain is $\le H(A(z_jz_\xi))/(t_0S)\le\alpha b$,
and the quotient above has slopes $\le t_0S$.
Let $T_\xi$ be the sum of the block $I$ and these $l$ enlargements
on disjoint sites, $k_\xi$ the number of original
copies in $I$, and $h_\xi=k_\xi+l$; for a fixed $K$,
$1\le h_\xi\le K$. The quotient above $T_\xi$ has slopes
$\le(Q+l t_0)S=(G-1)S$ by the independent upper slope bound,
and $T_\xi$ contains $h_\xi$ original copies with $t$-positions
within a fixed $w_0$ of $\xi$.

Let $R_0=0$ and
$R_{i+1}=R_i+T_{i\log G}$ on fresh sites. Then $\top/R_i$
has slopes $\le G^i$, and $R_i$ contains $p_i$ original
copies, $i\le p_i\le Ki$, with positions in
$[-w_0,i\log G+w_0]$. Some $i$ has
$L_{P^i}(R_i)>0$ and
\[
 L_{P^{i+1}}(R_{i+1})
       \le (1+\alpha)G b^{h_{i\log G}}L_{P^i}(R_i).
\]
Otherwise, as $L_1(0)=1$,
$L_{P^i}(R_i)\ge((1+\alpha)G)^i b^{p_i}$ for all $i$,
while for $\delta>0$ with $e^{K\delta}<1+\alpha$ and
$P\le e^{1/\delta}$ the competitor in \eqref{grow} gives
\[
 L_{P^i}(R_i)\le
  \big(C_\delta e^{2w_0}G^i e^{K\delta i}+1\big)b^{p_i},
\]
a contradiction for large $i$.

Take such $i\ge0$, $\xi=i\log G$, $R=R_i$,
$\Lambda=P^i$.
By Lemma~\ref{hull}, deleting one $Y_j$ from the estimate costs at most a
factor $((1-\alpha)b)^{-1}$, so keeping $h\in\{0,1\}$ of them gives
\[
 \frac{(1+\alpha)^2Q b^{k_\xi+h}}{(1-\alpha)^{l-h}}
 L_\Lambda(R)
 \le b^h(1+\beta)\frac DS L_\Lambda(R),
\]
as $D/S=(1-\alpha)Q b^{k_\xi}$. This proves
\eqref{sharpprice} with $M_0=1/((1-\alpha)Q b^K)$;
suitability persists on increasing $\alpha$ to $\beta$.

\subsection{Verification of the stage constants}
\sectionopening{In this subsection, we verify the stage data of Section~\ref{stage} from the preceding selection, and prove resolution of the translated family members by Proposition~\ref{pointproof}.}
At stage $m$ set $s=e^m$, $\epsilon=1/(m+1)$, choose
$0<\beta\le1/8$ with $8\beta s\le\epsilon$, and
apply the preceding selection to the desired finite list
shifted by $z_{-m}$. With $Q,M_0$ fixed,
take
\[
 M=\max(1,Qs,M_0),\qquad N=(\beta+1+Q)/\beta,\qquad
 P=16sM^{m+1}N^2.
\]
Use the resulting data with heights and $D$ divided
by $S/s$ ($D$ henceforth the rescaled size);
the net translation of the original list is
$z_{-m}z_\xi=z_{\log(S/s)}$. Put
\[
 R_*=R,\quad p=N\Lambda,\quad
 u=L_\Lambda(R)/s,\quad P_0=P\Lambda/N=16s M^{m+1}p .
\]
Then $s/D\le M$, $D\le\beta s\le\epsilon$, and the point copies
of $I$ obey the desired height and slope bounds.
For $d_Q\le2s$ ($Q$ as a subscript a set of points) the
small-rank conclusion after \eqref{moderate}
gives \eqref{blocksmall}, as $\beta s\le\epsilon$.

The first inequality of \eqref{stageprice} follows by
monotonicity in the price; \eqref{priceratio} at $\Lambda$
gives $L_p(R+I)\ge uD/(1+5\beta)\ge(1-\epsilon)uD$;
the same at $P_0$ together with \eqref{sharpprice} give
\[
 L_{P_0}(R)\le (1+5\beta)(1+\beta)us
                         <(1+8\beta)us .
\]
Take neutral $K_0$ with cost at $P_0$ below the latter bound
and, for each independent copy $I_i$ fixing the base, by
\eqref{sharpprice} a neutral
$K'_i$ of cost $<(1+2\beta)uD$ at $NP_0$ for $R+I_i$;
set $K_i=K_0+K'_i$.
Then $c(K_0)\le u(s+\epsilon)$,
$c(K_i)\le(1+2\beta)uD\le uD(1+\epsilon/s)$,
and $P_0$ times the base excess, or times the sum of the two
excesses at a point, is $\le4us$, as
$\beta\le1/8$ and $D\le\beta s$; dividing by $P_0$ and
multiplying by $M^m p$ gives the required bounds.

Finally, on the enlarged list the second inequality of
\eqref{sharpprice} gives neutral $X_j$ of cost $<
(b+2\beta)uD$ at $NP_0$ for $R+I_1+Y_j$. Place a common copy of
the entire translated family off the
base and all point sites, and for each $j$ move the enlargement with
its witness separately onto it by a permutation
fixing $R,I_1$ (this needs fresh sites and
extension of such partial permutations; the point infima allow
different witnesses at different positions). Hence
$(p/u)e(X_j,R+I_1+Y_j)$ is negligible and $c(X_j)/(uD)\le b+2\beta$.
The enlarged objects represent the same limits as the original
translated list, their rank gains being $\le\beta\to0$, and
their normalized heights stay bounded at each fixed original
position; so the optimal point cost, applied with arity one (so that
its $b$ is not the $b=1-r$ above), proves resolution for the
resulting members. A countable dense list is treated
by including the first $m$ members at stage $m$; with a common
modulus of continuity, density and Proposition~\ref{pointproof}
give resolution at all positions.

Section~\ref{growthstep} verifies the growth and
closure hypotheses used in this construction.

\section{From disjoint congruences to the growth estimate}\label{growthstep}
\sectionopening{In this section, we assume \eqref{twopublic}, prove the growth estimate \eqref{grow} for the constant rank family of Corollary~\ref{actualinjective} using only the first powers in \eqref{actualpower}, and verify the closure hypotheses of Section~\ref{produce}.}

\subsection{Producing disjoint congruences}\label{disjoint}
\sectionopening{In this subsection, we derive from the first-power congruence \eqref{onepower} arbitrarily many disjoint divisors $V_i$ of degree bounded below with neutral approximations $Y_i(z)$ as in \eqref{manydiv}.}
Use real divisors $V\ge0$ with additive degree,
$\deg V>0$ on the divisors considered; for
finite prime supports these are vectors of coefficients $\ge0$
at primes, with degree their sum. $V,V'$ are disjoint if
$\min(V,V')=0$. For each $V$ assume a reduced
pseudometric $d_V$ on subobjects, $d_V\le$ rank distance,
with $\lambda\mapsto d_{\lambda V}$ nondecreasing on $\lambda>0$,
and $\deg(V)d_V$ additive over disjoint summands. Let $D_\pp$
be disjoint unit divisors of degree one and $p^*=q(u_\pp)$ as above.

The only prime congruence needed here: $\forall\epsilon>0\
\exists h>0$ such that off a finite
set of primes, simultaneously for all $z$,
\begin{equation}\label{onepower}
 d_{h E(z)\ell_\pp D_\pp}\big(A(zp^*),A(z)\big)\le\epsilon .
\end{equation}
We use the limit in Theorem~\ref{scaledworld} at scale
one; the distance properties above follow
from \eqref{depthformula}, \eqref{depthmonotone},
\eqref{placelocal}, and persist by \eqref{depthlim}.
Then in such a limit, $\forall\epsilon>0\ \exists c>0\ \forall n$
there are $n$ disjoint effective $V_i$ with $\deg V_i\ge c$
and neutral $Y_i(z)$ on the family sites, of rank $r$, with
\begin{equation}\label{manydiv}
           d_{E(z)V_i}(A(z),Y_i(z))\le\epsilon
                         \quad\text{for every }z .
\end{equation}
For every $n$ in a single limit, carry out the
following construction simultaneously for a countable sequence
of tolerances decreasing to zero.

Fix a tolerance, $h$ in \eqref{onepower} at half of it, and a
radius in the invariant metric for uniform
continuity at the other half. By \eqref{ordinary} with trivial
character and a nonzero bump $\ge0$ supported in $(0,1)$,
the prime weight $\sum\ell_\pp/E(p^*)$ in each sufficiently
distant unit window is bounded below by a positive constant.
Translating the window to $[0,1]\times H$ and covering it by
finitely many balls of the chosen radius, one ball has
weight $\ge a>0$, $a$ independent of the window. Use disjoint
windows tending to infinity, avoiding the exceptional primes.
For a ball with center $u$ (original coordinates) and weight
$W$ over its chosen primes set
\[
 V=\frac{ha}{W}\sum_{\pp}\frac{\ell_\pp}{E(p^*)} D_\pp ,
\]
so $\deg V=ha$. At each summand apply \eqref{onepower} at $z/p^*$,
decrease depth by $a/W$, and use the
closeness of $A(z/p^*)$ to $A(z/u)$; adding over the disjoint
prime divisors gives $d_{E(z)V}(A(z),A(z/u))\le\epsilon$,
and $H(A(z/u))\to0$ at each fixed $z$.
Taking the $i$th of successively more disjoint windows at each
stage, even the first escaping to infinity, gives
\eqref{manydiv} with $c=ha$ in the limit; independence of the
$Y_i$ in $i$ is not required. Explicitly,
at stage $n$ use the first $n$ tolerances, with $n$
disjoint escaping windows for each, and set unused divisor
entries to zero so that for each tolerance the
divisors are disjoint at every index.

\subsection{A weighted presentation of the congruences}\label{weightedgrowth}
\sectionopening{In this subsection, we prove the weighted degree identity \eqref{growthpresentation} and the threshold formula \eqref{thresholdgrowth}, and deduce \eqref{grow} from \eqref{manydiv} in Proposition~\ref{growproof}.}
 The construction of
\emph{constantterm} \cite{CT} imposes several congruences in one
object before taking products; we implement this by
a list of weights on an ordinary sum map.

For a scalar $X$ and neutral scalar subspaces $Y_i$,
$i=1,\ldots,n$, let $J_i\ge0$ be disjoint of positive
degrees $\nu_i$, $D=\sum J_i$, $T=\deg D$, and
\[
 \begin{split}
   U&=W\times\prod_{i=1}^n Y_i,\qquad
   \pi(x_0,\ldots,x_n)=\sum_{i=0}^n x_i,\qquad
   U_X=U\cap\pi^{-1}(X),\qquad N=U_0,\\
   \mathbf D&=(-D,J_1-D,\ldots,J_n-D).
 \end{split}
\]
Let $e(X,Y)=r(X+Y)-rY$ and
$e_J(X,Y)=\rho(\bar X+\bar Y)-\rho(\bar Y)$ be the directed
excesses before and after reduction at $J$.
Then for every finite-height $X$,
\begin{equation}\label{growthpresentation}
 d_{\mathbf D}(U_X)-d_{\mathbf D}(N)
           =-H(X)-\sum_i\nu_i e_{J_i}(X,Y_i).
\end{equation}
Here $d_{\mathbf D}$ with one argument is weighted
degree. The change of variables $x_0\mapsto x=\pi(x_0,\ldots,x_n)$
is an integer isomorphism with integer inverse, so
$H(U_X)=H(X)$, $rU_X-rN=rX$, and $N$ is
neutral. On the part of the weights supported on $J_i$
the weight is $0$ at $i$ and $-J_i$ elsewhere, and
the negative volume is the length of the projection to
all coordinates except $i$, by \eqref{localrow}, since
graph insertion from the weighted domain and inverse
projection using the weighted copies are integral.
In the new variables the projected rows are integrally
equivalent to $x-x_i$ and all $x_j$, $j\ne0,i$, whose
length is, by Lemma~\ref{rowrules} and \eqref{redidentity},
\[
      \nu_i\Big(\rho(\bar X+\bar Y_i)+\sum_{j\ne i,\ j>0}rY_j\Big).
\]
Subtracting the result for $X=0$, adding over the disjoint
places by \eqref{placelocal}, and including the unweighted
height difference proves \eqref{growthpresentation}.
By the kernel property every intermediate subspace in $[N,U]$
is $U_X$ for its image $X$; in particular $[N,U]$ has
slopes $\le0$ at these weights.

\proofstep{Thresholds on disjoint supports}
For scalar subspaces $X_k$ on pairwise disjoint sites put
\[
 B_v(X_1,\ldots,X_j)=
     \sum_{|L|=v}\bigcap_{k\in L}X_k\qquad(1\le v\le j),
\]
with $B_0=\top$ and $B_v=0$ for $v>j$. Then
\begin{equation}\label{thresholdgrowth}
 B_v(X)=\bigcap_{|L|=j+1-v}\sum_{k\in L}X_k
                         \qquad(1\le v\le j),
\end{equation}
and $rB_v(X)$ is the probability of at least $v$ successes
in independent trials with probabilities $rX_k$.
Proof: intersection with $X_j$ distributes over
a sum of two subspaces on the other sites (the
evident inclusion is equality by the rank product rule
for the two subspaces, their intersection and their
sum); dually addition of $X_j$ distributes over intersection,
by the rank identity for sums and intersections. With
$B'_v$ formed on the first $j-1$ sites, the sum definition
gives $B'_v+(X_j\cap B'_{v-1})$, and grouping the intersection
definition by $j\in L$ or $j\notin L$ gives
$(X_j+B'_v)\cap B'_{v-1}$ by induction, with the same
endpoint conventions; these agree by modularity as
$B'_v\subset B'_{v-1}$. The rank is
$(1-rX_j)rB'_v+rX_j\,rB'_{v-1}$, giving the probability
formula by induction.

\begin{proposition}\label{growproof}
Let $A$ be a scalar family of constant rank $r\in(0,1)$
in a system of Theorem~\ref{scaledworld}, satisfying the
upper height bound. Suppose that $\forall\epsilon>0\ \exists c>0$
$\forall n$ there are $n$ pairwise disjoint effective divisors $V_i$
with $\deg V_i\ge c$ and neutral rank-$r$ objects $Y_i(z)$
on the family sites satisfying \eqref{manydiv}
for all $z$ and $1\le i\le n$. Then \eqref{grow} holds,
with neutral witness on the indicated sites only.
\end{proposition}
\begin{proof}
Fix $\delta>0$, $b=1-r$. Choose $0<x,\theta<1$ with
$x^{-\theta}(b+x)\le e^\delta b$ ($x$ small first,
then $\theta$ small), then $\epsilon>0$ with
$q_0=8\epsilon/\theta\le1$ and
$2q_0^{\theta/4}\le b e^{-1/\delta}$, and $c$ as in
\eqref{manydiv} for this $\epsilon$. For $j\ge1$ let
$\xi=\min_k E(z_k)$, $n=\lfloor C_1e^W/(\epsilon c)\rfloor+1$,
$J_i=\xi V_i$, $D=\sum_{i=1}^n J_i$ and $T=\deg D$.
With $A_k,Y_{ik}$ the copies at the prescribed $z_k$,
\begin{equation}\label{congheight}
 H(A_k)\le\epsilon T,\qquad
 \sum_i\deg(J_i)d_{J_i}(A_k,Y_{ik})\le\epsilon T
\end{equation}
since $T\ge n\xi c$ and $\xi\le E(z_k)\le \xi e^W$.

With the threshold notation of \eqref{thresholdgrowth} take
\[
 a=\lceil\theta j\rceil,\qquad v=\lceil\theta j/4\rceil,\qquad
 K=\bigcap_{i=1}^n B_a(Y_{i\bullet}).
\]
$K$ is neutral by submodularity. By the tensor identities, for each
$i$ the rank lost by $B_a$ is the probability of fewer than $a$
successes in $j$ independent trials of probability $r$, and on this
event $x^{\#\mathrm{successes}}\ge x^{\theta j}$. Hence
\[
 c(K)\le n x^{-\theta j}(b+rx)^j
       \le (1+C_1/(\epsilon c))e^W e^{\delta j}b^j .
\]

Use \eqref{growthpresentation} at each site $k$ with
$Y_i=Y_{ik}$, take
\[
                 s=-(1-\theta/4)T
\]
and the largest maximizer $G_k$ of
$d_{\mathbf D}(G)-s\,rG$ on $[N_k,U_k]$, which exists by
the proof of Lemma~\ref{hn}, the weighted degree
being bounded above, upper semicontinuous and supermodular;
by uniqueness the indicated sites are a support. Put
$P_k=\pi G_k$. By maximality $[G_k,U_k]$ has upper slope
$\le s$. We claim
\begin{equation}\label{stepex}
                   e(P_k,A_k)\le q_0 .
\end{equation}
Suppress $k$; let $e=e(P,A)$. Comparison with
$G\cap U_A$ and supermodularity give
\[
 s e\le d_{\mathbf D}(G)-d_{\mathbf D}(G\cap U_A)
        \le d_{\mathbf D}(U_{P+A})-d_{\mathbf D}(U_A).
\]
As $rY_i=rA$, the reduced excess of $P+A$ over
$Y_i$ is $\ge r(P+A)-rY_i=e$, so by
\eqref{growthpresentation} and \eqref{congheight}
\[
 (T+s)e\le H(A)+\sum_i\nu_i d_{J_i}(A,Y_i)
            \le2\epsilon T,
\]
proving \eqref{stepex}.

Now let $\mathcal U=\boxtimes_{k=1}^j U_k$ with
weights $\mathbf D^{\boxplus j}$ (sum of the
weights of the individual indices), $\Phi$ the sum of
all coordinates, $\mathcal U_X=
\mathcal U\cap\Phi^{-1}X$. By induction from the row and
column description, each coordinate indexed
by a word in $\{0,\ldots,n\}^j$ belongs independently to
the intersection of the corresponding $Y_{ik}$,
index zero contributing $\top$.
All these coordinate spaces are neutral, and the
all-zero word gives an unrestricted coordinate,
so the same sum substitution as before gives
\[
            H(\mathcal U_X)=H(X),\qquad
            r\mathcal U_X-r\mathcal U_0=rX.
\]

For $|L|=j+1-v$ take the tensor product of the
intervals $[G_k,U_k]$, $k\in L$, and $[N_k,U_k]$, $k\notin L$.
Its lower endpoint is
$\mathcal U_R$, $R=\sum_{k\in L}P_k$:
the endpoint is the sum of the products with
one factor replaced by its lower endpoint (products on
independent sites distribute over sums in either argument,
by inclusion, preservation of intersections and equality
of ranks); summing the entries
along that factor first gives inclusion in
$\mathcal U_R$; and by the product rank identity the
interval rank is $\prod_{k\in L}(1-rP_k)=1-rR$,
by \eqref{thresholdgrowth}
at threshold one, whence equality. Theorem~\ref{tensorfinal} bounds the upper
slope by $(j+1-v)s$ at the stated weights.

For finite-height $X\subset K$ we prove the reverse
comparison
\begin{equation}\label{wordbound}
 d_{\mathbf D^{\boxplus j}}(\mathcal U_K)
      -d_{\mathbf D^{\boxplus j}}(\mathcal U_X)
        \ge H(X)-(j-a)T(rK-rX).
\end{equation}
Fix $i$ and keep in $\mathcal U$ only the words with
$a$ occurrences of $i$ and zeros elsewhere, the
other coordinates set to zero; the resulting neutral
subspace $S_i$ has image $B_a(Y_{i\bullet})\supset
K$. With $L_Z=S_i\cap\Phi^{-1}Z$, $L_K$ is neutral,
$H(L_X)\ge H(X)$ by the integral sum map, and
\[
       \mathcal U_K=\mathcal U_X+L_K,\quad
       \mathcal U_X\cap L_K=L_X,\quad
       rL_K-rL_X=rK-rX,
\]
the sum equality by lifting each image in $K$
through $S_i$. On the part of the weights supported
on $J_i$ all coordinates in $S_i$ have weight
$-(j-a)J_i$, so by supermodularity the
degree difference on the left, at this part, is
$\ge$ that on $L_K,L_X$, namely
\[
         H(L_X)-(j-a)\nu_i(rK-rX).
\]
Summing over $i$ by \eqref{placelocal} and subtracting
$n-1$ copies of the unweighted difference $H(X)$
proves \eqref{wordbound}.

Let $X=K\cap R$. By supermodularity the left side
of \eqref{wordbound} is $\le$ the degree increment
from $\mathcal U_R$ to $\mathcal U_{K+R}$, hence
$\le(j+1-v)s(rK-rX)$. But
\[
           (j+1-v)s<-(j-a)T
\]
as $v-1<\theta j/4$ and $a\ge\theta j$; thus
$K\subset R$. Intersecting over $L$ and using
\eqref{thresholdgrowth}, $K\subset B_v(P)$.
For $|L'|=v$,
$e(\bigcap_{k\in L'}P_k,\sum A_k)\le
\prod_{k\in L'}e(P_k,A_k)$, since the tensor
interval with factors $[P_k\cap A_k,P_k]$,
$k\in L'$, has exactly this rank and lower
endpoint in $\sum A_k$. Subadditivity of excess
and \eqref{stepex} give
\[
 e(K,\textstyle\sum A_k)
      \le\binom jv q_0^v\le(2q_0^{\theta/4})^j
      \le e^{-j/\delta} b^j .
\]
For the empty list use the full scalar, with
$C_\delta\ge1$. This proves \eqref{grow}.
\end{proof}

\subsection{Closure under changing the height scale}\label{familyclosure}
\sectionopening{In this subsection, we show, under \eqref{twopublic}, that the family of Corollary~\ref{actualinjective} satisfies the hypotheses of Section~\ref{produce}, including closure of the class under translated rescaled limits.}
 Take
first the limit giving \eqref{manydiv} with scales
one: \eqref{robustbound}
persists by \eqref{recoverheight}, as explained in
Section~\ref{produce}, the upper bound
by the same formula, ranks and the common modulus
of continuity are unchanged, and Proposition~\ref{growproof}
gives \eqref{grow} in that system.

We require multiplication by each nonzero integer to be bijective
on the ambient group and on every specified subgroup. This property
persists under the limits used here, as proved below before the
quotient construction. The class consists of all such systems with families on
this $Z$ having the resulting common rank, bounds
\eqref{actualheight}, \eqref{actualpower},
\eqref{robustbound}, \eqref{grow} with the same constants
and the same exceptional sets for \eqref{actualpower},
the same upper modulus of continuity, the
common countable support property, the
same translation-invariant distance function for
pairs in the family, and the neutral operators
approximating permutations constructed after
\eqref{newpack}. We first show that this last property
passes to the limit, using the following consequence
of the construction after \eqref{newpack}: if a site
permutation $\pi$ fixes a countable set $J$ pointwise, any
finite list $X_i$ can be moved within $\delta>0$ of
$\pi X_i$ by one additive automorphism $g$ of $W$ with
neutral graph supported off $J$. For the initial system
use a common finite support of approximations, or apply
the single-object assertion to their product. The
property persists in every scaled limit used here:
take representatives and at each stage such a
graph with errors $\to0$; the limiting graph
is neutral and supported off $J$ (countable
union of graph supports), and the two projections still have
zero kernels and full images by the termwise operations
of Section~\ref{scalesystem}, so the graph gives a
genuine automorphism acting exactly as required on the
fixed list in the limit. Explicitly, if $G=[G_m]$ is
the graph and $X=[X_m]$ has arity $b$, then after
regrouping coordinates
\[
     \operatorname{pr}_2(G^b\cap(X\times W^b))
                         =[g_m X_m]=[\pi X_m]=\pi X.
\]
The limiting graph has neutral representatives at
every stage.

We now check the closure needed in Section~\ref{produce}.
Take families $A_n$ in this class and $\xi_n\in\R$.
Apply Theorem~\ref{scaledworld} with scales $e^{\xi_n}$
to $A_n(zz_{\xi_n})$ with the divisors
$(e^{\xi_n}D_{\pp,n})_n$, disjoint of degree one.
Distances are unchanged by common translation,
the height bounds pass as before, and \eqref{depthlim}
preserves \eqref{actualpower} with the same exceptions,
as $E(zz_{\xi_n})=E(z)e^{\xi_n}$. The countable union of the
supports supports the
limit family. Take fixed permutations sending the union of stage
supports into disjoint sets, and apply the stage growth
bound at the shifted positions (spread $W$
unchanged) with these permutations. The witnesses
have height zero, so their class is retained, neutral,
and satisfies both inequalities by convergence of ranks
and excesses. Every disjoint placement of the common
support gives such a construction; if smaller supports
are used in the limit, move the additional sites of
each copy into disjoint fresh sets fixing its assigned
support, as in Section~\ref{scalesystem}.
This proves closure. In particular the minimization
and the choice of robust positions need no new
assumption on the distribution of heights.

This supplies the stage estimates before
constructing any sections.

\section{Normalized quotients and section coordinates}\label{neutquot}
\sectionopening{In this section, we transfer the section spaces of Section~\ref{sectionslice} to coordinate subspaces of the arithmetically scaled limit and prove in Theorem~\ref{coordinateproof} that, under \eqref{twopublic}, they satisfy the comparisons of Section~\ref{sectioncomp}.}
 The interpolation
intervals are those of \emph{constantterm} \cite{CT}. The quotient
is realized by a Vandermonde matrix with
small rank defect; only a relative error $\to0$
in the quotient is needed, so no
classification of neutral spaces up to isomorphism is used.

\subsection{Permutations and the ground field}
\sectionopening{In this subsection, we record that neutral automorphisms realize permutations in the scaled limit and that multiplication by a nonzero integer is bijective on specified subgroups, which are thus closed under rational linear combinations.}
The neutral automorphisms implementing any prescribed
permutation on a finite list in the scaled limit were
constructed above; we retain their neutral
representatives when passing to the quotient.

Multiplication by an integer $a\ne0$ is bijective, also on
every specified subgroup. Initially use the constant scalar
matrices $a,1/a$
in \eqref{factorialbound}, with mutually inverse graphs;
the integer action is repeated group
addition, with sign, and its zero kernel and full
image persist by the termwise properties in
Section~\ref{scalesystem}. On a specified subgroup
$X$, $aX\subset X$ with $r(aX)=rX$,
hence $aX=X$. So all systems used in
Section~\ref{familyclosure} may be required to
have this property; in particular every such subgroup
is closed under rational linear combinations.

\subsection{A quotient represented in one coordinate}
\sectionopening{In this subsection, we prove the Vandermonde bound \eqref{vandquot} and use it to represent the quotient by a neutral scalar $E$ in one coordinate, with the rank and height estimates of Lemma~\ref{normaldown}.}
Let $E=E_m$ be neutral scalars at successive stages of
a scaled limit, $\gamma=1-rE>0$ eventually (unused stages
may be changed arbitrarily). For $m\ge2$
choose $N$ with $L=N\gamma\ge m^3$; put $n=\lfloor L\rfloor$,
$r_0=\lfloor L-L^{2/3}\rfloor$. All operations with
growing arities are finished within each stage.

Reserve (by permutations) a countable set of sites $P$ off all
$E_m$ for the neutral isomorphisms $\Phi:Q^n\to W$ of
\eqref{newpack} at every stage. Off $P$ take independent copies $E_i$
of $E$, $1\le i\le N$, and let $C_{ij}=i^{j-1}$, an
$N\times n$ integer matrix. We claim
\begin{equation}\label{vandquot}
 r\{x\in W^n:(Cx)_i\in E_i\text{ for all }i\}
                       \le n-r_0+r_0 L^{-1/3}.
\end{equation}
Project onto the last $n-r_0$ coordinates. On the
kernel each of the first $r_0$ coordinates lies in
$\bigcap_{|J|=r_0}\sum_{i\in J}E_i$, since each
square submatrix with rows $J$ and the first $r_0$
columns is invertible over $\Q$ (polynomial
interpolation at distinct integers). By \eqref{thresholdgrowth}
this intersection has rank
$\Pr(\mathrm{Bin}(N,\gamma)<r_0)\le L^{-1/3}$, the mean
being $L$ and the variance $\le L$.
Rank-nullity gives \eqref{vandquot}.

By the permutation property choose automorphisms $g_i$ with
neutral graphs off $P$ and
$\operatorname{dist}(g_iE_i,E)<\gamma/m$, and let
\[
     F:W^n\longrightarrow W^N,\qquad
     F(x)_i=g_i((Cx)_i).
\]
Its graph is neutral (impose the equations on
the product of the individual graphs and project).
If $k=rF^{-1}(E^N)$, then
\begin{equation}\label{nearquot}
 k\le n-r_0+r_0 L^{-1/3}+L/m=o(n),\qquad
 c(FW^n+E^N)=N\gamma-n+k=o(n).
\end{equation}
Indeed inverse images contract excess, so changing the
conditions from $E_i$ to $g_i^{-1}E$
costs at most $N\gamma/m$ in rank; the
second equality is rank-nullity modulo $E^N$
(subtract $rF^{-1}(E^N)$).

Take a countable set $S$ containing the supports of
all these data at all stages, any given countably
many additional sites, and a countably
infinite reserve $P'$ disjoint from these supports,
with $P\cup P'\subset S$.
Let $\iota$ be an injection on sites sending $P\cup P'$
into $P'$ and fixing all other sites; as in
Section~\ref{codeavg} it acts on any object by extending
on its countable support, and commutes with every
permutation fixing $S$ pointwise. For fixed arity $b$
and $X\subset W^b$ put
\begin{equation}\label{quotdown}
 \begin{split}
  L_X&=F_b^{-1}\big((\iota(X+E^b))^N\big),\\
  D_b(X)&=\Phi^b\big(L_X\cap Q^{nb}\big).
 \end{split}
\end{equation}
Here $F_b$ applies $F$ in each of the $b$ coordinates,
grouping the outputs as $N$ blocks of length $b$.

\begin{lemma}\label{normaldown}
Uniformly in $X$ at fixed $b$,
\begin{equation}\label{quotestimate}
  rD_b(X)=\frac{e(X,E^b)}{\gamma}+o(1),\qquad
  H(D_b(X))\le (N/n)H(X)
\end{equation}
the second whenever $H(X)<\infty$.
On the interval above $E^b$ the maps preserve
intersections, products and inverse images by integer
matrices, and preserve directed excess divided by
$\gamma$ and sums up to $o(1)$ in the output rank
metric. They commute with permutations fixing $S$
pointwise. If $Y$ is supported off $S$, then
$Y\subset D_b(Y)$ and $\operatorname{dist}(D_b(Y),Y)=o(1)$.
\end{lemma}
\begin{proof}
$L_X$ is supported off $P$. Let
$U=L_X\cap Q^{nb}$. Independence and $rQ=1/n$ give
$rU=rL_X/n$ and, for finite heights,
$H(U)=H(L_X)/n$ by \eqref{tensorvalue} and neutrality of $Q$.
$\Phi^b|_U$ preserves rank and
height: intersecting its neutral graph
with $U\times W^b$, submodularity and nonnegativity bound
the height of the result by $H(U)$, projection
onto the output does not increase it, and the same
reasoning for the inverse graph gives equality (the
graph is used only on its domain $Q^{nb}$).
Likewise intersecting the graph of $F_b$ with the
target condition and projecting gives
$H(L_X)\le N H(X+E^b)\le N H(X)$. As $\iota$
fixes $E$, the target condition has rank $Ne(X,E^b)$ modulo
$(E^b)^N$; intersecting it with the image
modulo $(E^b)^N$ loses rank $\le b(N\gamma-n+k)$
by \eqref{nearquot}, and pulling back adds rank $bk$.
Thus
\[
  Ne(X,E^b)-b(N\gamma-n+k)+bk\le rL_X
                             \le Ne(X,E^b)+bk.
\]
With $e(X,E^b)\le b\gamma$ and $0\le N\gamma-n<1$ this gives
\eqref{quotestimate}, with rank
error $\le b(k+1)/n=O_b(1/m)$ as
$L\ge m^3$. The possible growth of $N/n$ in the
height bound is harmless for neutral inputs.

Above $E^b$ the sum with $E^b$ can be omitted, and
intersections and products commute with every
step of \eqref{quotdown}. An integer matrix from
$b$ to $b'$ coordinates has inverse image of a
subspace above $E^{b'}$ containing $E^b$, and its action
commutes with the repeated $F$ and $\Phi$, taking
$Q$-coordinates to $Q$-coordinates; this gives
the inverse image assertion. Excesses follow from the rank estimate
on two subspaces and their intersection; for sums use the
evident inclusion and equality of ranks up to $o(1)$ by modularity.
Equivariance follows from that of $\iota$ and the
choice of $S$.

Finally let $Y$ be supported off $S$. Each $g_i$
preserves $Y$ diagonally: the graph
of $g_i$ repeated $b$ times meets $Y\times Y$ in rank
$rY$ by independence, so both
projections fill $Y$; thus $Y^n\subset L_Y$. Similarly
the repeated graph of $\Phi$ meets
$Y^{n+1}$ (after rearranging coordinates) in rank $rY$,
so the projection onto the output
fills $Y$, giving $Y\subset D_b(Y)$. By independence
$e(Y,E^b)=\gamma rY$, and \eqref{quotestimate} gives
the distance assertion.
\end{proof}

In particular, on sequences of neutral subspaces
above $E^b$, with source rank $(rX-brE)/\gamma$ and
sequences at vanishing normalized distance identified,
the maps give a rank-preserving lattice
embedding in the same limit system, with
outputs represented by stagewise neutral subspaces;
only these sequences are used below.

\subsection{Interpolation in the neutral intervals}\label{seccoords}
\sectionopening{In this subsection, we construct the interpolation bases \eqref{interpbases} in the neutral intervals and use them to transfer the section spaces of Section~\ref{sectionslice} to coordinate subspaces of the scaled limit.}
Use the stages of Section~\ref{stage} with the limiting
height of Section~\ref{scalesystem}; a
sequence of such stages with the stated resolutions
exists by Sections~\ref{produce} and~\ref{familyclosure}.
Keep the base and all point sites, the supports of all
$K_i$, and the auxiliary sites of Lemma~\ref{normaldown}
in one countable set $S$. The common copy of the family
in Section~\ref{produce} can be placed off $S$
by choosing its position last; a different
permutation may be used at each stage, since
the stage families are chosen within the class, whose requirements
are invariant under relabeling. In the definition of
admissibility the target representatives need
only avoid the stage base and point sites; the larger
set $S$ records the entire direction for equivariance.
If a limit object has
a countable support off $S$, its representatives can be
chosen supported off $S$ by the relabeling argument
in Section~\ref{scalesystem}; this applies to optimal
representatives and to stagewise neutral ones
when available, and such choices are made before selecting
the associated witnesses. In the proof of
Proposition~\ref{towerproof} the new point sites can
avoid $S$ and all target supports. Finite limiting heights
give bounded
scaled heights on an eventual set for the optimal
representatives, hence heights $o(s)$ in normalized
stage units. Every retained object has representatives
of height $o(s)$ by \eqref{tamelim}, choosing
tolerance $1/j$ with $j\to\infty$
slowly enough that the corresponding bound is $\le
s/j$; the diagonal argument uses the first $m$ choices
at stage $m$ and maximizes the eligible $j$. This gives
the representative properties of
Section~\ref{sectionslice}. Slope steps are supported
on the data sites by uniqueness; the extra permutations
in Proposition~\ref{towerproof} exist by extending the
prescribed injections on countable sets; the required
height comparisons follow from \eqref{recoverheight}.

A constant in the limiting system is \emph{strict}
if it has neutral representatives at the stages.
Strict constants are closed under finite integer
operations and rank limits (for limits
choose stagewise neutral representatives of successive
approximants and a diagonal sequence converging
in rank to the prescribed class, as above). Every
strict constant is neutral, but we use the representative
property explicitly.

With $Q_x$ as in Section~\ref{sectionslice} and
$C_Q=\bigcap_{i\in Q}K_i$, put
\begin{equation}\label{interpbases}
 \begin{split}
    T_j^*&=C_{Q_j},\qquad E=C_{Q_{-1}\setminus Q_0},\\
    B_j&=C_{Q_{j+1}\cup(Q_0\setminus Q_j)}
                                   \qquad (j=0,1,\ldots).
 \end{split}
\end{equation}
The same $E$ is used in \eqref{quotdown} for
all widths; formulas at a fixed finite list of
widths hold at sufficiently large stages. Then
\begin{align}
    \gamma=1-rE&=u+o(u),&
        rT_j^*-rK_0&=ju+o(u),\notag\\
    rB_j-rK_0&=u+o(u),&
        r(B_j\cap E)-rK_0&=o(u),\notag\\
    c(B_j+E)&=o(u),&
        B_j\cap T_j^*&=T_0^*,\qquad B_j\subset T_{j+1}^* .
                                               \label{basisranks}
\end{align}
Indeed $D|Q_j|=s-j+o(1)$ for each fixed $j$, and
the index sets of $E,B_j,B_j\cap E$
have $D\cdot$size $1+o(1)$,
$s-1+o(1)$, $s+o(1)$; Lemma~\ref{stageslice}
and $c(K_0)/u=s+o(1)$ give the rank statements
(the sum by modularity), and the remaining
relations follow by taking unions of index sets.

For fixed $k$ consider the neutral subspaces modulo
$K_0^{kb}$ inside $\prod_{j<k}B_j^b$, and the two
maps of this ambient quotient
\begin{equation}\label{twoproject}
 \begin{split}
  \sigma:(x_j)_{j<k}&\longmapsto\sum_{j<k}x_j
                        \quad\text{modulo } K_0^b
                             \ \text{in }(T_k^*)^b,\\
  \pi:(x_j)_{j<k}&\longmapsto(x_j\bmod E^b)_{j<k}
                             \quad\text{in }(W/E)^{kb}.
 \end{split}
\end{equation}

Subspaces of a quotient are given by their
lifts above its kernel, ranks counted relative
to that kernel; images adjoin the
target kernel, inverse images are ordinary inverse
images in the indicated domain. So all
operations on neutral lifts preserve neutrality.

Both maps in \eqref{twoproject} have kernel and
cokernel ranks $o(u)$: for $\pi$ coordinatewise
by \eqref{basisranks}; for $\sigma$,
the sum of the first $j$ blocks lies in $(T_j^*)^b$,
so adding block $j$ loses $\le b(rT_0^*-rK_0)=o(u)$
in relative rank, and domain and target have rank
$kbu+o(u)$. For fixed $k,b$,
pullback followed by image loses at most the cokernel
rank, and image followed by pullback adds at most
the kernel rank (the compositions intersect
with the image, resp.\ add the kernel).
Thus after dividing ranks by $u$ the maps induce
isomorphisms of the corresponding metric limits of
neutral intervals, respecting sums and intersections:
images and inverse images contract
excess by rank-nullity, give mutually inverse order
preserving maps after identification at distance
$o(u)$, and preserve the rescaled ranks in the limit.

For a sequence $K_0^b\subset X_m\subset(T_k^*)^b$ of
neutral subspaces define
\begin{equation}\label{psiwidth}
  \Psi_k(X)=\left[
    D_{kb}\left(\left\{(x_j)\in\prod_{j<k}B_j^b:
                                      \sum_{j<k}x_j\in X_m
                         \right\}\right)\right].
\end{equation}
This is pullback by $\sigma$, then
image by $\pi$, then Lemma~\ref{normaldown}. As
$\gamma/u\to1$, it embeds the limiting interval as
a lattice of strict constants in $kb$ coordinates,
preserving rank and excess, with endpoints mapped
to $0,\top$; width zero uses the zero group.
It commutes with permutations fixing
$S$ pointwise and with products after the corresponding
coordinate rearrangement.

An integer matrix $f$ from $b$ to $b'$ coordinates
acts blockwise on \eqref{twoproject}, preserving
each defining scalar condition, and the squares of
maps commute. Thus $\Psi_k$ intertwines inverse images
in the intervals with ordinary inverse images by
$f$ repeated on the $k$ blocks: for the image by $\pi$,
replace it in the limit by the inverse of pullback by $\pi$;
pullbacks commute in the square already at the stages, and
all maps on the square induce maps on the limits by
contraction of excess. The
same argument for padding a shorter list by zero gives,
for $l\le k$ and the blockwise inclusion $i_{l,k}$,
\begin{equation}\label{actualwiden}
    i_{l,k}^{-1}\Psi_k(X)=
                   \Psi_l\big(X\cap(T_l^*)^b\big).
\end{equation}
In particular, by inclusion and rank, the image of the shorter
top interval is the first $l$ coordinate blocks.
Here powers, inclusions and preimages
are interpreted stagewise on the left of the embedding.

Only now apply $\Psi_k$ to the maxima defining
$\Gamma_k,\Delta_{k,x}$ in Section~\ref{sectionslice}
(the coarser errors $o(u)$ in the interpolation are
never used to infer negligibility in
$\rightsquigarrow$), keeping the same symbols for the
resulting coordinate subspaces. By
Proposition~\ref{pointproof}, Lemma~\ref{stageslice}
and product compatibility, the flag
$T_k(v)=\Delta_{k,v}(0)$ in one coordinate has rank
$v$ for $0\le v\le k$, is strict, and gives the
coordinatewise flag in higher arity. So restriction
to the flag does not increase height, by submodularity;
restriction to a smaller width uses a neutral coordinate
inclusion and projection, also without height increase.

\subsection{Preimages and independent directions}\label{actualsections}
\sectionopening{In this subsection, we show that sections commute with preimages \eqref{secpreimage} and direct sums, and prove Theorem~\ref{coordinateproof}: under \eqref{twopublic}, there is a scaled system with a section direction satisfying the comparisons of Section~\ref{sectioncomp}.}
For $Y$ supported off $S$ the coordinates
of $\Gamma_k(Y),\Delta_{k,x}(Y)$ are supported in the
union of $S$ with any such support of $Y$, since
permutations fixing $S$ preserve the defining relations
at every stage, transport the admissible representatives
and commute with $\Psi_k$. For an integer
matrix $f$ on the original coordinates, repeated on
blocks as $f_k$, we prove
\begin{align}
    f_k^{-1}\Gamma_k(Y)&=\Gamma_k(f^{-1}Y),\notag\\
    f_k^{-1}\Delta_{k,x}(Y)&=\Delta_{k,x}(f^{-1}Y).
                                         \label{secpreimage}
\end{align}
For $\subset$ take a maximizing
neutral witness and a target representative $Y_m$ as
in Section~\ref{sectionslice}, and its preimage by
$f$ in the appropriate interval. By the
independent preimage identity of Section~\ref{towermodel},
first for $R_*$ and then for $I_{Q_x}$ if present,
the preimage of the target condition is the one for $f^{-1}Y_m$;
the rank error does not increase; the new
target representatives have height $o(s)$ by the neutral
graph inequality, with limit the required
preimage. Conclude by the inverse image
compatibility just proved.

For $\supset$ take a maximizing witness for the
right side with target representative $Z_m$ of
$f^{-1}Y$. Its image by $f$, enlarged by the target
bottom $K_0^{b'}$, is admissible on the left before
pullback, with representative $fZ_m+Y_m$
of $Y$ for any eligible $Y_m$: it has height $o(s)$
by submodularity and the image bound, and limit
$f(f^{-1}Y)+Y=Y$; the scalar conditions are preserved,
errors contract, and the added bottom has negligible
error. Pulling back gives the inclusion. By coordinate
projections and intersection, sections therefore
commute with direct sums. With $B=Y\cap\ker f$ the
kernel on $\Gamma_k(Y)$ is $\Gamma_k(B)$ by
\eqref{secpreimage}, and for $0\le x\le k$
\[
 \begin{split}
 \Gamma_k(Y)\cap f_k^{-1}T_k(x)^{b'}
 &=\Gamma_k(Y)\cap\Delta_{k,x}(\ker f)\\
 &=\Gamma_k(Y)\cap\Delta_{k,x}(B).
 \end{split}
\]
For the second equality use $\Gamma_k(Y)\subset
\Delta_{k,x}(Y)$ and preservation of intersections by
$\Delta_{k,x}$. These are the preimage hypotheses used
for \eqref{generate}.

\begin{theorem}\label{coordinateproof}
Under \eqref{twopublic} there is a scaled system with
the family of Theorem~\ref{faithfulfamily} satisfying
\eqref{robustbound}, \eqref{grow} and the prime-power
bound, and a section direction on countably many
other sites with the following properties.
\begin{enumerate}
 \item The comparisons of Section~\ref{sectioncomp}
 and \eqref{secpreimage} hold for objects off these
 sites, with the finite-height restrictions there.
 In particular \eqref{sectionformula} holds for
 resolved objects.
 \item All members of the family placed on its chosen
 exterior sites are resolved. So are all strict
 constants off the direction. Resolution passes to
 their exterior copies, rank limits, integer operations
 and finite-height slope steps on resolved intervals.
 \item Independent directions can be taken in this
 same system. For a strict constant $Y$ off a direction,
 its sections of width $k$ equal $Y^k$. Consequently
 that direction commutes with intersection by exterior
 strict constants, in the sense of \eqref{sectensor}
 below.
\end{enumerate}
\end{theorem}
\begin{proof}
Use the sequence chosen at the end of
Section~\ref{produce}, with a countable dense list in
$Z$ and the limiting system of Theorem~\ref{scaledworld}.
The common distance function, congruence and growth
laws persist by Section~\ref{familyclosure}, and the
construction above supplies the coordinates, so the
first assertion follows from Propositions~\ref{pointproof}
and~\ref{towerproof} and the rank argument of
Section~\ref{sectioncomp}. The family is resolved by
the point-cost construction at the end of
Section~\ref{produce}; equivariance for permutations
fixing $S$ gives all placements of the indicated
support off $S$.

Let $Y$ be strict, supported off $S$, in $b$ coordinates,
with neutral representatives $Y_m$ off $S$. Here we avoid the
whole countable set $S$, including the stage supports used for
$K_1,B_j,E$, even when larger than the point sites.
Thus independence in both computations applies to the same
representatives. The
competitor $Y_m+K_1^b$ is admissible in the point
infimum, of corank $(b-rY_m)c(K_1)$ by independence, and
by \eqref{stageprice} and the point bounds
\[
  1-\epsilon-M^{-m}/D\le c(K_1)/(uD)\le1+\epsilon/s ,
       \qquad M^{-m}/D\le M^{1-m}/s .
\]
Hence $R(Y)=rY$. Closure follows from
Proposition~\ref{pointproof} and the slope-step proof
after Proposition~\ref{towerproof}.

For $\Gamma_k(Y)$ the witness
$K_0^b+(Y_m\cap(T_k^*)^b)$ is admissible with target
$Y_m$, and in \eqref{psiwidth} its pullback contains
$\prod_{j<k}(Y_m\cap B_j^b)$, each factor having rank
modulo $E$
\[
               rY_m\big(rB_j-r(B_j\cap E)\big)
                            =u\,rY_m+o(u)
\]
by independence and \eqref{basisranks}. This factor
lies in the image of $Y_m$ modulo $E$, of rank
$\gamma rY_m$, the difference being exactly
$rY_m\,c(B_j+E)=o(u)$. Dividing by $\gamma$,
Lemma~\ref{normaldown} gives
$Y^k\subset\Gamma_k(Y)$. Both have rank $k\,rY$ by
\eqref{sectionformula}, as $H(Y)=0$ and the top
endpoint maximizes on $[0,Y]$ at $k\ge0$. Thus
$\Gamma_k(Y)=Y^k$.

Move the entire construction by permutations sending
$S$ to disjoint sets of sites, fixing the chosen
exterior support of the family; the copies are defined
on all objects off their own sites. Let $\Gamma_k$,
$\Gamma'_l$ be two directions, and for real
$0\le v\le k$ let $\Gamma_v$ be $\Gamma_k$
intersected with the flag of width $v$, likewise
for the other direction. Let $P,P'$ be scalar
objects off both directions with disjoint supports.
Then $Y=\Gamma'_{v'}(P')$ is strict and supported
off the first direction, and by intersection and direct
sum compatibility
\begin{equation}\label{sectensor}
  \Gamma_v(P^l\cap Y)
       =\Gamma_v(P)^l\cap Y^k
       =\Gamma_v(P)\boxtimes\Gamma'_{v'}(P')
\end{equation}
after the fixed coordinate rearrangement: the
first equality by $\Gamma_k(Y)=Y^k$ with the first flag on every
column, the second by the array definition.
Both identifications hold simultaneously for any
finite list with these same directions.
\end{proof}

\section{Images with local conditions}\label{presentations}
\sectionopening{In this section, we introduce, following \emph{constantterm} \cite{CT}, sheaves: presentations of images with local conditions, whose height $\mathsf h$ may exceed that of the saturation, and establish their products, slopes, sections and lengths.}
 Here \emph{sheaf}
refers to the following algebraic objects; all
presentations are finite and no topological space of
points is presupposed.

\subsection{Presentations and their order}
\sectionopening{In this subsection, we define presentations $P=(X,D,f)$, their height $\mathsf h(P)$ and the factorization order, realize them as subgroups of $\mathcal L^b$, and define sheaves as their classes under mutual inclusion.}
A presentation $P=(X,D,f)$ consists of a finite-height
subspace $X\subset W^a$, a list $D=(D_i)_{i=1}^a$
of nonnegative divisors and an integer matrix $f$ with
$a$ columns and $b$ rows. Set
\begin{equation}\label{sfdef}
 \begin{split}
   K_P&=X\cap\ker f,\qquad \bar P=fX,\qquad rP=r\bar P,\\
   \mathsf h(P)&=d_{-D}(K_P)-d_{-D}(X),\qquad
   v(P)=(rP,-\mathsf h(P)).
 \end{split}
\end{equation}
Order $\R^2$ lexicographically. Call $\bar P$ the
saturation and write $[X]=(X,0,1)$, so $\mathsf h([X])=H(X)$;
the degree inequality for $f$ from weights $-D$ to zero
gives $\mathsf h(P)\ge H(\bar P)$.

For $P$ and $Q=(Y,E,g)$ of the same output size, $P$
factors through $Q$ if some integer matrix $T$ satisfies
\[
       TX\subset Y,\quad gT|_X=f|_X,\quad
             T_{ji}=0\quad\text{unless }D_i\ge E_j.
\]
Then $\bar P\subset\bar Q$ and $v(P)\le v(Q)$: only
$rP=rQ$ needs proof, and then $TX+K_Q=Y$,
$X\cap T^{-1}K_Q=K_P$, so \eqref{fibredeg} for $T$ with
weights $-D,-E$ and inputs $X,K_Q$ gives
$\mathsf h(P)\ge\mathsf h(Q)$.

\emph{Realization.} For each pair $t=(Z,B)$ of input
space and list, let $L_t$ be the group of functions
$Z\to W$ generated by the coordinates $z_i$, let
$L_t(U)=\langle z_i:B_i\ge U\rangle$, and put
$\mathcal L=\bigoplus_t L_t$. Represent $P$ by
\[
 \{fx:\ x_i\in\textstyle\bigoplus_t L_t(D_i),\ x|_t\text{ takes values in }X\ \forall t\}\subset\mathcal L^b.
\]
A factorization gives inclusion by composition.
Conversely, test inclusion at $t=(X,D)$ with the
coordinate vector there and zero elsewhere: a lift
through $Q$ writes the lifting coordinates as integer
combinations of the allowed $x_i$, whose coefficients
are $T$. Hence $v$ and saturation are well defined on
these preliminary subgroups.

These subgroups contain zero and top and are closed
under products, integer images, intersections and
integer preimages: products concatenate variables and
weights, images compose output maps, and for a matrix
$A$ from the outputs of $P$ to those of $Q$,
$P\cap A^{-1}Q$ has input
\[
             R=\{(x,y)\in X\times Y:Af x=g y\}
\]
with concatenated weights and output $f x$ (for
preimages alone take $P=[\top]$). Sums use the sum map
on the product. All these inputs have finite height,
and saturation preserves the operations by the same
formulas without weights. If $\bar P\subset Z$ with
$Z$ of finite height, then $P$ factors through $[Z]$
via $f$.

The exact identity
\begin{equation}\label{sheaffibre}
      v(P\cap A^{-1}Q)+v(AP+Q)=v(P)+v(Q)
\end{equation}
holds also for the second component: the kernel on $R$ of the first
term is $K_P\times K_Q$; present $AP+Q$ by $Af x-g y$ on
$X\times Y$, with kernel $R$; the weighted degrees of $R$
cancel and product additivity applies.

\proofstep{Passing to zero excess}
For these subgroups write
\[
  \delta(P,Q)=v(P+Q)-v(Q)=v(P)-v(P\cap Q).
\]
By these formulas and monotonicity, $\delta\ge0$ is
increasing in $P$ and decreasing in $Q$, and inserting $Q$ gives
\[
   \delta(P,R)\le\delta(P+Q,R)
       =\delta(P,Q+R)+\delta(Q,R)\le\delta(P,Q)+\delta(Q,R).
\]
Declare $P\le Q$ when $\delta(P,Q)=0$ and identify mutual
inclusions; a sheaf is an equivalence class. Both $v$
and saturation are invariant (the latter since rank is
strictly increasing on ordinary subspaces). Each class
has a countable support, and permutations act by
transporting the source subspace of a presentation.

Sums and intersections descend, since
$\delta(P+R,Q+R)=\delta(P,Q+R)\le\delta(P,Q)$
and
$\delta(P\cap R,Q\cap R)=\delta(P\cap R,Q)\le\delta(P,Q)$.
By \eqref{sheaffibre}, $\delta(AP,Q)=\delta(P,A^{-1}Q)$,
so images and inverse images contract $\delta$, e.g.
$\delta(AP,AQ)=\delta(P,A^{-1}AQ)\le\delta(P,Q)$, and
dually via $AA^{-1}P\subset P$. These give the sum and
meet order rules in the quotient; products are
intersections of coordinate preimages. Hence all finite
subgroup identities in these operations descend, the
generic tuple proof of Lemma~\ref{genericgroup} applies
verbatim, and sheaves may be regarded as subgroups of
powers of an abelian group, with saturation preserving
the operations with values in the original system.

In particular rank and $\mathsf h$ are modular, $\mathsf h$
strictly decreases on a strict inclusion at equal rank,
and $rP=0\Rightarrow P=0$ (then $K_P=X$ in \eqref{sfdef}).
Moreover $P\le[Z]\Leftrightarrow\bar P\subset Z$ and
\begin{equation}\label{sfrestrict}
        P\cap[Z]=(X\cap f^{-1}Z,D,f).
\end{equation}
For the latter, remove the extra weight-zero
variable $y=fx$ of the intersection presentation;
insertion and projection give factorizations both ways.
The sheaf sum $[X]+[Y]$ and its saturation $X+Y$ may
have different heights.

\subsection{Divisors and independent products}\label{sfproducts}
\sectionopening{In this subsection, we define the ideals $\mathcal I(V)$ of divisors and the independent product $P\boxtimes Q$ of presentations, and prove the rank and height formulas \eqref{sfph}.}
For $V\ge0$ the scalar ideal $\mathcal I(V)=(W,V,1)$
has full rank and $\mathsf h(\mathcal I(V))=\deg V$, is
decreasing in $V$, and
\begin{align}
 \mathcal I(V)\cap\mathcal I(U)&=\mathcal I(V\vee U),
   &\mathcal I(V)+\mathcal I(U)&=\mathcal I(V\wedge U).
                                             \label{sfideal}
\end{align}
The diagonal with weights $(-V,-U)$ has degree
$-\deg(V\vee U)$ by the minimum-weight diagonal calculation
of Section~\ref{localforms}, so the
inclusion $\supset$ in the first identity is equality by
equal rank and height; the second follows by modularity
and $\subset\mathcal I(V\wedge U)$. By \eqref{sfrestrict},
$(X,D,1)=[X]\cap\prod_i\mathcal I(D_i)$.

Let $P=(X,D,f)$ and $Q=(Y,E,g)$ have disjoint supports
(as sheaf classes). Moving surplus sites into fresh
disjoint countable sets while fixing a support of each
class, choose presentations with disjoint source
supports and define
\begin{equation}\label{sfproduct}
       P\boxtimes Q=(X\boxtimes Y,D\boxplus E,f\otimes g)
\end{equation}
with the integer array map on outputs.

For these choices
\begin{align}
 \overline{P\boxtimes Q}&=\bar P\boxtimes\bar Q,
                   &r(P\boxtimes Q)&=rP\,rQ,\notag\\
 \mathsf h(P\boxtimes Q)&=rQ\,\mathsf h(P)+rP\,\mathsf h(Q).
                                             \label{sfph}
\end{align}
Indeed $f$ in the first direction maps $X\boxtimes Y$ onto
$fX\boxtimes Y$ (inclusion is clear; the kernel
$K_P\boxtimes Y$ gives equal ranks); repeating in the
second direction gives the saturation. The input kernel
contains, hence by the product rank identity and
rank-nullity equals, $K_P\boxtimes Y+X\boxtimes K_Q$;
\eqref{tensorvalue} and \eqref{cornerexact} at weights
$-D,-E$ give \eqref{sfph}.

\emph{Independence of choices.} Fix the presentation of
$Q$ and let $P,P'$ have sources off its source sites.
Concatenating independent blocks of variables,
$P\boxtimes Q+P'\boxtimes Q=(P+P')\boxtimes Q$. If $P\le P'$
then $P+P'=P'$, and the saturation and height formulas
for the sum give $P\boxtimes Q\le P'\boxtimes Q$. This
proves independence in one factor under the indicated
support condition.

For simultaneous changes: the intersection of two
countable supports $I,J$ is a support. Indeed if $g$
fixes $I\cap J$, choose $h$ fixing $I$ and moving
$g(I)\setminus I$ off $J$; extending the partial
bijection, $hg|_I$ agrees with a permutation fixing $J$;
both fix the object, hence so does $g$. Given two choices
of disjoint presentation pairs, the intersection of the
two first supports supports the first sheaf and is
disjoint from both second supports; moving the remaining
source sites of a first presentation to fresh sites
fixing it gives an intermediate presentation, which
allows changing one factor at a time.

By equivariance and independence of choices, the product
is supported in the union of the two supports. On
disjoint lists it is associative and symmetric up to
coordinate permutations, commutes with integer images in
either direction, and in one argument preserves sums (as
above) and intersections (by inclusion and equal ranks
and heights, using modularity and \eqref{sfph}); in each
such assertion the entire varying list must have support
disjoint from that of the fixed factor.

\begin{lemma}\label{sfsaturated}
For $X$ of finite height and a sheaf $Q$ of disjoint
support, the product $[X]\boxtimes Q$ is the intersection
of the condition $[X]$ on the columns and $Q$ on the
rows. In particular for a scalar $B$ off the sites of
$Q$ the product is $[B]^b\cap Q$ in output size $b$.
\end{lemma}
\begin{proof}
Take $Q=(Y,E,g)$ with $Y$ off the support of $X$.
Let $a$ be the number of coordinates of $X$. By
\eqref{sfrestrict} the intersection is presented on $Y^a$
with the condition that the rowwise $g$-image has columns
in $X$, i.e.\ with input
\[
              X\boxtimes Y+\top_a\boxtimes K_Q.
\]
The first summand maps onto $X\boxtimes gY$ and the second
is the kernel, so the product sheaf (first input only)
lies in the intersection with the same saturation. The
heights agree by \eqref{cornerexact} for $[X,\top_a]$ and
$[K_Q,Y]$ at weights $0$ and $-E$: adding the kernel
changes the degree of the first input by
$d(\top_a\boxtimes K_Q)-d(X\boxtimes K_Q)$, exactly the
change in kernel degree. Thus the two sheaves agree.
\end{proof}

Since $\mathcal I(V)$ has empty support, $\boxtimes\,\mathcal I(V)$
is defined at all sites; by \eqref{sfproduct} it adds $V$
to every input divisor, decreases the sheaf, preserves
saturation and adds $rP\deg V$ to the height. In
particular $\mathcal I(V)\boxtimes\mathcal I(U)=\mathcal I(V+U)$.
For an integer matrix $f$ and $P=f[X]$ with $H(X)<\infty$,
\begin{equation}\label{sflength}
    \mathsf h(P\cap\mathcal I(V)^b)-\mathsf h(P)
                             =\ell_V(f;X).
\end{equation}
Indeed the intersection uses the graph of $f$ on $X$ with
weights $(0,-V)$ and output the last block; the kernel is
$K_P\times0$, so the change of height is minus the change
of graph degree from weights zero.

\subsection{Slopes and sections of images}\label{sfslope}
\sectionopening{In this subsection, we express the variational functions of sheaves by weighted ones on presenting intervals as in \eqref{sfrr}, show that lower slope bounds add, and prove the section formula of Theorem~\ref{sfsection}.}
For sheaves $G\le P$ use \eqref{variational} with height
$\mathsf h$, and the same slope conventions. Put
$P=(X,D,f)$, $X_0=X\cap f^{-1}\bar G$, $G_*=P\cap[\bar G]$.
In the notation of Section~\ref{limitsections},
\begin{align}
  h^0(G,P;w)&=h^0_{-D}(X_0,X;w)
                         +\mathsf h(G)-\mathsf h(G_*),\notag\\
  h^1(G,P;w)&=h^1_{-D}(X_0,X;w).                  \label{sfrr}
\end{align}
Indeed $A\mapsto P\cap[\bar A]$ enlarges any intermediate
$A$ at equal rank without increasing height; by
\eqref{sfrestrict} these correspond to finite-height
$Z\in[X_0,X]$ via $Z=X\cap f^{-1}\bar A$, $\bar A=fZ$, all
with input kernel $K_P$. Subtracting the value at $G_*$
and correcting the lower endpoint gives the first
formula; subtracting the top value gives the second.

By the proof of Lemma~\ref{hn} at weights $-D$, the
largest maximizer is obtained from the corresponding weighted step,
and $P$ has slopes $\ge a$ relative to zero iff the
weighted interval $[K_P,X]$ does. For independently
supported $P,Q$ such lower bounds add on $P\boxtimes Q$,
by the weighted Lemma~\ref{tensorbound} for the two
presenting intervals and Theorem~\ref{tensorfinal} for
the weighted degree. Here, for $A\subset B$ of ambient
rank $N$, the bound $d_D(X)\le b(D)N$ replaces
nonnegative height at the endpoints in the proof of
Lemma~\ref{hn}; testing the maximum at $A$ and at $B$
gives
\[
 M(rS_{-M}-rA)\le b(D)N-d_D(A),\qquad
 x(rB-rS_x)\le b(D)N-d_D(B)
 \quad (M,x>0),
\]
and upper semicontinuity of the weighted degree at the
endpoints gives the two limits. On finite subdivisions the
proof of Lemma~\ref{tensorbound} uses differences of
weighted degrees and the same maximizing inequalities;
each step has the support of its data, and the lower
endpoint is the product kernel used for \eqref{sfph}.

\proofstep{The class resolved off a direction}
Fix a section direction as in Theorem~\ref{coordinateproof}
with site set $S$. A subspace is regular if for some
countable support $I$ every copy obtained by moving $I$
off $S$ is resolved; one placement suffices, since a
permutation between two placements extends on the
complement of $S$. The class is permutation invariant,
contains the members of the family and all strict
constants, and is closed under rank limits, finite
integer operations and slope steps on ordinary
finite-height intervals: move the union of the countably
many supports of the data off $S$ and apply
Theorem~\ref{coordinateproof}. A regular object with a
support off $S$ is resolved (move the remaining sites of
$I$ off $S$ fixing that support).

A regular sheaf is $P=f[X]$ with $X$ regular of finite
height and $f$ an integer matrix (so input weights are
zero). By the presentations above these are closed under
the finite integer operations (the fibre input is regular,
as $Afx=gy$ is an integer equation); the saturation is
regular; slope steps on an interval of regular sheaves
are regular by \eqref{sfrr}, the input lower endpoint
being regular; and products on disjoint supports are
regular, the array condition being a finite intersection.
If a regular sheaf $P$ is supported off $S$, moving surplus sites gives a
regular presentation off $S$, so $X$ and $X\cap\ker f$ are
resolved in that direction.

\proofstep{Sections defined by lifts}
For a sheaf $P$ of output size $b$ and width $k$, let
$\mathcal G_k(P)$ be the closed sum of all strict
subspaces $U$ of the $kb$ coordinates such that, for some
resolved finite-height $X$ off $S$, integer matrix $f$
with $f[X]\le P$, and integer $m\ge k$,
\begin{equation}\label{sflift}
                  i_{k,m} U\subset f_m\Gamma_m(X).
\end{equation}
Here $i_{k,m}$ pads by zeros; the property persists at
all larger widths by \eqref{actualwiden} and compatibility
of $\Gamma$ with widening. The subspaces are directed
under sums (take a common width, the product of the
input spaces and the sum of the output maps; sections
commute with products and the sum of the image sheaves
lies in $P$). Hence the closed sum is the rank limit of
an increasing sequence of them (approach the supremum of
ranks by successive sums), and is strict.

The operator $\mathcal G_k$ is monotone, equivariant for permutations
fixing $S$, and commutes with inverse images of widening
(pull back a piece at larger width or pad one at smaller
width; both stay strict and \eqref{sflift} persists). If
$\bar P$ is supported off $S$, then
\begin{equation}\label{sfsaturation}
                 \mathcal G_k(P)\subset\Gamma_k(\bar P),
\end{equation}
since $fX\subset\bar P$ and \eqref{secpreimage} give
$f_m\Gamma_m(X)\subset\Gamma_m(\bar P)$; restrict to width
$k$ and take the closed sum. For $P=[Y]$, $Y$ resolved of
finite height off $S$, the identity presentation gives
equality.

For every integer matrix $A$ and sheaf $Q$ of matching size,
\begin{equation}\label{sfgammafibre}
  \mathcal G_k(P\cap A^{-1}Q)
     =\mathcal G_k(P)\cap A_k^{-1}\mathcal G_k(Q).
\end{equation}
The inclusion $\subset$ follows by monotonicity and composing the output
map with $A$. For $\supset$, take pieces $U,V$ on the right
with lifts at a common width $m$ by $f[X]$, $g[Y]$. Then
$U\cap A_k^{-1}V$ is strict, and each padded element lifts
to a pair of sections with $Afx=gy$ on every block; by
\eqref{secpreimage}, products and intersection, the pair
lies in the sections of the fibre input of the proof of
\eqref{sheaffibre}, a resolved finite-height input giving
an admissible presentation inside $P\cap A^{-1}Q$. So the
intersection is a piece on the left; pass to limits by
continuity. Taking $A=1$ or $P=\top$ gives preservation of
intersections or of inverse images separately.

\begin{theorem}\label{sfsection}
Let $P$ be a regular sheaf supported off $S$. Write
$\mathcal G_v(P)=\mathcal G_k(P)\cap T_k(v)^b$
for $0\le v\le k$. Then
\begin{equation}\label{sfsec}
      r\mathcal G_v(P)=h^0(0,P;v)
                         =v\,rP-\mathsf h(P)+h^1(0,P;v).
\end{equation}
For every integer output map $A$ to $b'$ coordinates
and $0\le w\le v$ we have
\begin{equation}\label{sfgenerate}
 e(A_k\mathcal G_v(P),T_k(w)^{b'})
          \ge(v-w)r(A\bar P)-h^1(0,P;w).
\end{equation}
\end{theorem}
\begin{proof}
For a piece as in \eqref{sflift} set $B=X\cap\ker f$. By
the image calculation after \eqref{gineq} and \eqref{sfrr},
\[
 r\big(f_m\Gamma_m(X)\cap T_m(v)^b\big)\le h^0(B,X;v)=h^0(0,f[X];v)\le h^0(0,P;v),
\]
the last by inclusion of competitors. Compatibility of
flags with widening gives the same bound in the flag of
width $v$, and the directed limit gives the upper bound.
For the lower bound take a resolved exterior presentation
$P=f[X]$ and pull back $f_m\Gamma_m(X)$ by $i_{k,m}$,
$m\ge k$. For $0\le v\le k$, widening gives
$i_{k,m}T_k(v)\subseteq T_m(v)$, with equality since both
have rank $v$. Thus the intersection with the larger flag is
already in the image of the padding map. The pullback is a
strict piece whose rank in the flag of
width $v$ tends to $h^0(B,X;v)$ by the three vanishing
corrections after Proposition~\ref{rankidentity}. This
proves \eqref{sfsec}.

For \eqref{sfgenerate}, put $Y=\bar P$, $B=Y\cap\ker A$. By
\eqref{sfsaturation} and \eqref{secpreimage},
\[
  \mathcal G_v(P)\cap A_k^{-1}T_k(w)^{b'}\subset\mathcal G_v(P)\cap\Delta_{k,w}(B),
\]
whose excess over $\mathcal G_w(P)$ is $\le(v-w)rB$ by
\eqref{cutcompare}, since $\mathcal G_v(P)\subset\Delta_{k,v}(0)$
and $\mathcal G_v(P)\cap\Delta_{k,w}(0)=\mathcal G_w(P)$.
Subtract its rank from the rank at $v$ and apply
\eqref{sfsec} at $v,w$, with $h^1(0,P;v)\ge0$ and
$rY-rB=r(A\bar P)$.
\end{proof}

\begin{corollary}\label{sfpaired}
In Section~\ref{pairedheight}, the first two sets of
section identities hold for regular scalar factors
$P_i,P'_i$, disjointly supported within each pair and
both off two disjoint section directions, provided $P_i$
has slopes $\ge-u$ and $P'_i$ has slopes $\ge-u'$
relative to zero, $u,u'\ge0$. Here sums are sheaf sums,
sections are $\mathcal G$, the rank of a sum of images is
the rank of its saturation, and different pairs may
overlap.
\end{corollary}
\begin{proof}
By \eqref{sfgammafibre} sections commute with intersections
and powers, and on a strict constant supported off the
direction they take the value of
Theorem~\ref{coordinateproof}. Write $C_i=\mathcal G_v(P_i)$,
$C'_i=\mathcal G'_{v'}(P'_i)$ for the two directions, of
ambient widths $k,k'$. By Lemma~\ref{sfsaturated} the
primed summand is $[C'_i]\cap P_i^{k'}$; its first sections
at width $k$ are $\mathcal G_k(P_i)^{k'}\cap(C'_i)^k$, and
imposing the first flag on every column gives
\[
           C_i^{k'}\cap(C'_i)^k=C_i\boxtimes C'_i .
\]
The other direction gives the transpose, with the same
coordinate permutation for all $i$, so the two sums of
section images have equal ranks as in \eqref{sectensor}
(no commutation of sections with sheaf sums is used).
Each summand $Y_i$ before taking first sections is a
product of $P_i$ with a strict constant on disjoint
supports, hence has slopes $\ge-u$ by \eqref{sfrr} and the
product bound; so does the direct sum (cut at the
summands) and its sheaf image $Y$ under addition (take
preimages of subsheaves; \eqref{sheaffibre} preserves rank
and height differences). Thus the $h^1$ terms vanish at
levels $\ge u$ for the direct sum and $Y$. Apply
\eqref{sfgenerate} with the addition map and $w=u$, and
\eqref{sfsec} for $Y$; likewise with $u'$ in the other
direction.
\end{proof}

\subsection{Lengths and convergence of vanishing spaces}\label{lengthvan}
\sectionopening{In this subsection, we prove the inequalities \eqref{lengthfi}--\eqref{lengthfiv} for the lengths $L_J$ and use them in Proposition~\ref{vancriterion} to obtain limiting vanishing spaces $N_k(J)$.}
For a nonnegative divisor $J$ of degree $d$ define
\[
  L_J(F)=\mathsf h(F\cap\mathcal I(J)^b)-\mathsf h(F)
        =bd-\mathsf h(F+\mathcal I(J)^b)
\]
on sheaves in $b$ coordinates. We isolate the inequalities
used below, so that the argument applies to any further
nonnegative profile $J$ of mass $d$ whose lengths satisfy
them:
\begin{align}
    0\le L_J(F)&\le d\,rF,\qquad
               d\,rF-L_J(F)\le\mathsf h(F),\label{lengthfi}\\
    L_J(F+G)&\le L_J(F)+L_J(G),\qquad
               L_J(F^a)=a L_J(F),\label{lengthfii}\\
    0\le L_J(F)-L_J(G)&\le\mathsf h(G)-\mathsf h(F)
                       &&(G\le F,\ rG=rF),\label{lengthfiii}\\
    0\le L_J(F)-L_J(F\cap[X])&\le d\,(rF-rX)
                              &&(X\subset\bar F).\label{lengthfiv}
\end{align}
Here $H(X)<\infty$ in the last formula,
$F^a=F\times\cdots\times F$, and $L_J$ is monotone under
all inclusions. Indeed
$\delta(F,\mathcal I(J)^b)=(0,L_J(F))$, giving
monotonicity, nonnegativity and subadditivity on sums; products
give additivity. By Lemma~\ref{sfsaturated} and
\eqref{sfph}, $L_J([\bar F])=d\,rF$, and
$F\cap\mathcal I(J)^b\le[\bar F]\cap\mathcal I(J)^b$ at
equal rank; this gives \eqref{lengthfi}, and the same
argument for $G\le F$ with $rG=rF$ gives \eqref{lengthfiii}.

For \eqref{lengthfiv} put $B=F\cap[X]$, $U=F\cap\mathcal I(J)^b$.
By modularity the difference of lengths is
$\mathsf h(B+U)-\mathsf h(F)$. As
$\mathcal I(J)\boxtimes F\le U$ with the same saturation,
replacing $U$ by it gives an upper bound; its intersection
with $B$ is $\mathcal I(J)\boxtimes B$ by \eqref{sfrestrict}
(with $J$ added to every input weight). Modularity and the
two twist heights give $\le d(rF-rX)$.

\begin{proposition}\label{vancriterion}
Suppose $L_J$ has the preceding properties for some
$d\ge0$. Assume there are regular scalar sheaves $I$
off the section sites with
\begin{equation}\label{vanapprox}
      rI\to1,\qquad \mathsf h(I)\to d,\qquad L_J(I)\to0 .
\end{equation}
Then $\mathcal G_k(I)$ converges to a strict subspace
$N_k(J)$, independent of the approximants and compatible
with widening, and with $N_v(J)=N_k(J)\cap T_k(v)$,
$0\le v\le k$,
\begin{align}
            rN_v(J)&=(v-d)_+,\label{vanrank}\\
       0\le L_J(F)-e(\mathcal G_v(F),N_k(J)^b)
                     &\le h^1(0,F;v-d)              \label{vanboth}
\end{align}
for every regular $F$ off the section sites. The existence
of the limit and the upper bound on excess use only
monotonicity and \eqref{lengthfi}--\eqref{lengthfii}.
\end{proposition}
\begin{proof}
Put $\epsilon_I=\mathsf h(I)-d\,rI+L_J(I)\ge0$.
Take a maximizer $G\le F$ for $h^0(0,F;v)$, regular
and supported off the section sites by \eqref{sfrr}.

By modularity and the lower height bound on $G+I^b$,
\[
 \mathsf h(G\cap I^b)
      \le\mathsf h(G)+b\mathsf h(I)-bd\,rI+L_J(G+I^b)
      \le\mathsf h(G)+L_J(F)+b\epsilon_I .
\]
As $r(G\cap I^b)\ge rG-b(1-rI)$, the variational
formula \eqref{sfsec} for $F$ and $F\cap I^b$, and
\eqref{sfgammafibre}, give
\begin{equation}\label{finitevancost}
  e\big(\mathcal G_v(F),\mathcal G_k(I)^b\big)
                \le L_J(F)+b\epsilon_I+bv(1-rI).
\end{equation}
Taking $v=k$, $F$ another approximant, and interchanging
gives the Cauchy property, also for two different
sequences; completeness and closure of strict constants
give the limit, and widening and the excess bound pass by
continuity. If approximants avoiding any given countable
set of sites exist and the length test is permutation
invariant, then $N_k(J)$ is supported on the section sites
alone, since a permutation fixing them maps one sequence
of approximants to another.

For $G\le I$, $\mathsf h(G)\ge d\,rG-L_J(I)$, so the
variational rank at $v$ is $\le(v-d)_++L_J(I)$; testing
with $0,I$ gives \eqref{vanrank} in the limit.

For the reverse inequality in \eqref{vanboth} take
a maximizer $A$ for $h^0(0,F\cap I^b;v)$ and set
$B=F\cap[\bar A]$. By \eqref{lengthfiii}--\eqref{lengthfiv},
\[
  \mathsf h(A)-\mathsf h(B)\ge L_J(B)-L_J(A)
    \ge L_J(F)-d(rF-rA)-bL_J(I).
\]
Rearranging with $rB=rA$,
\[
   v\,rA-\mathsf h(A)
       \le h^0(0,F;v-d)+d\,rF-L_J(F)+bL_J(I).
\]
The left side is $r(\mathcal G_v(F)\cap\mathcal G_k(I)^b)$.
Subtract from $h^0(0,F;v)$, use \eqref{sfrr} or the
definition of $h^1$, drop $h^1(0,F;v)\ge0$, and pass to
the limit.
\end{proof}

\proofstep{Combining profiles}
For actual divisors, $L_{J'}(F)-L_J(F)\le b\deg((J'-J)_+)$,
by the formula with $F+\mathcal I(J)^b$, first for
comparable divisors and then via the maximum; monotonicity
in $J$ follows since $\delta(F,\mathcal I(J)^b)$ decreases in
its second argument. Also
$L_{J\vee J'}(F)\le L_J(F)+L_{J'}(F)$ by \eqref{sfideal} and
modularity for the two intersections with $F$, whose sum
lies in $F\cap\mathcal I(J\wedge J')^b$ at equal rank.

Assume these length comparisons for the profiles
considered, with mass an integral and $\wedge,\vee$
pointwise. If $I,I'$ approximate $J,J'$ as in
\eqref{vanapprox}, then $I+I'$ and $I\cap I'$ approximate
$J\wedge J'$ and $J\vee J'$: both ranks tend to $1$, the
lengths tend to $0$ by monotonicity and the two
subadditivities, so by \eqref{lengthfi} each height is
$\ge$ the corresponding mass $-o(1)$, while by modularity
the sum of the two heights tends to the sum of the masses;
hence both converge as claimed. In particular
\begin{equation}\label{vanlattice}
 \begin{split}
     N_k(J\vee J')&=N_k(J)\cap N_k(J'),\\
     e(N_k(J),N_k(J'))&\le\int(J'-J)_+ .
 \end{split}
\end{equation}
For the identity: $I\cap I'$ is a regular approximant of
$J\vee J'$, so $\mathcal G_k(I\cap I')\to N_k(J\vee J')$, while
$\mathcal G_k(I\cap I')=\mathcal G_k(I)\cap\mathcal G_k(I')$ by
\eqref{sfgammafibre} with $A=1$, and intersection is
continuous for the rank distance. The inequality follows
by subtracting ranks via \eqref{vanrank}, or from
\eqref{finitevancost}. If $J_i\to J$ in $L^1$, $J\ge0$ has
these length comparisons and each $J_i$ has approximants,
then so does $J$: choose one for each $J_i$ with all three
errors $\le1/i$ and use $L_J(I)\le L_{J_i}(I)+\int|J-J_i|$.
Thus the section spaces converge once the three numerical
assertions in \eqref{vanapprox} are known.

\paperpart{Local orders, evaluations and prime periods}\label{part:orders}
\section{Prime windows and simultaneous evaluation}\label{probeevaluation}
\sectionopening{In this section, we construct, in the system of Theorem~\ref{coordinateproof}, which is conditional on \eqref{twopublic}, strict constants $Y_i(z)$ and divisors $J_i(B)$ whose pairwise overlaps for distinct indices have degree zero, and show that the substitutions $q_i$ sending $A(z)$ to $Y_i(z)$ are isometric for all but countably many $i$.}
The localized lower rank estimates use substitutions
sending the whole varying family to strict constants. We
construct them on any prescribed countable collection of
expressions and all their translates, from the
prime-window argument of \emph{constantterm} \cite{CT}, keeping the
full offset of a prime within each window.

\subsection{Neutral families with disjoint divisors}
\sectionopening{In this subsection, we construct strict constants $Y_i(z)$ and nonnegative divisors $J_i(B)$ indexed by cells satisfying the inequality \eqref{probeineq} of Proposition~\ref{probeexistence}.}
Use the quotient $Z$ of Theorem~\ref{faithfulfamily}
and write $z_s$ for its real subgroup, $t(z_s)=s$.
Let $|B|$ be the Haar measure of $B\subset Z$. A cell is a
bounded Borel set with null boundary, e.g.\ $[k,k+1)\times H$,
$k\in\Z$. Every point has arbitrarily small
positive-measure cells: balls in the invariant metric of
Section~\ref{exactreturn}, omitting the countably many
radii whose spheres have positive measure. Bounded sets
have compact closure. Put
\[
              d_A(z,w)=\operatorname{dist}(A(z),A(w)).
\]

\begin{proposition}\label{probeexistence}
In the system of Theorem~\ref{coordinateproof} one can
arrange that for each $i\in\R$ there are strict constants
$Y_i(z)$ on the chosen sites of $A$ and nonnegative
divisors $J_i(B)$ indexed by cells such that:
\begin{enumerate}
 \item $\operatorname{dist}(Y_i(z),Y_i(w))=d_A(z,w)$.
 \item $\deg J_i(B)=|B|$; each $J_i$ is finitely additive
 and takes disjoint cells to disjoint divisors; and
 $\deg(J_i(B)\wedge J_{i'}(B'))=0$ for $i\ne i'$ and all
 cells $B,B'$.

 \item For all $b>0$, cells $B$ with $|B|>0$ and $z,\tau\in Z$,
 \begin{equation}\label{probeineq}
 d_{bJ_i(B)}(A(z),Y_i(z\tau))
       \le C_2 b/E(z)+\sup_{\sigma\in B}d_A(\sigma,\tau).
 \end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
Add data to the first limit with scales one of
Section~\ref{familyclosure}: at its $n$th stage set
$P=n e^i$ and
\begin{equation}\label{probedata}
 \begin{split}
      Y_{i,n}(z)&=A(zz_{-P}),\\
      J_{i,n}(B)&=\sum_{\substack{\pp\in\PP_F\\
                       z_P/p^*\in B}}
                               w_\pp D_\pp,\qquad
                    w_\pp=\ell_\pp/q_\pp .
 \end{split}
\end{equation}
Translation invariance gives the distance identity, and
for fixed $z$ the heights tend to $0$ by
\eqref{actualheight}. The prime limit in the last
paragraph of the proof of Lemma~\ref{qual}, after inversion
and pullback along $C_F\to Z$, gives $\deg J_{i,n}(B)\to|B|$;
for the indicators use continuous compactly supported
majorants and minorants converging pointwise off the
boundary, built from truncated distances to $\bar B$ and to
the complement of the interior of $B$. Additivity and
disjointness for fixed $i$ hold termwise. For $i\ne i'$ and
fixed cells the two ranges of $\ell_\pp$ are eventually
disjoint since $n|e^i-e^{i'}|\to\infty$. Hence (2) holds in
the limit.

Take $h=b/E(z)$ and the first power in \eqref{actualpower}
at $z/p^*$, of depth $b w_\pp D_\pp$. For $\sigma=z_P/p^*$,
$A(z/p^*)=Y_{i,n}(z\sigma)$, and every prime in the window
eventually avoids the fixed exceptions; so the reduced
distance between $A(z)$ and $Y_{i,n}(z\tau)$ at that depth is
at most the right side of \eqref{probeineq}. Averaging with
weights $w_\pp$ (degree times distance is disjointly
additive) and \eqref{depthlim} give the estimate.

Retain these data in the class of
Section~\ref{familyclosure}, requiring neutrality of the
$Y_i$ and the common support property but not yet
strictness. Under a translated scaled limit with data
indexed by $n$ and shifts $\xi_n$, put
\[
    Y_i(z)=[Y_{i,n}(zz_{\xi_n})],\qquad
    J_i(B)=(e^{\xi_n}J_{i,n}(B))_n .
\]
Properties (1),(2) persist; for (3) use \eqref{probeineq}
at $zz_{\xi_n}$ with depth parameter $b e^{\xi_n}$, leaving
the right side unchanged. The support union stays
countable, one support working for all $i,z$ at each
stage. Minimize and choose the stages inside this class,
with the same site placements for $Y_i$ as for $A$; in the
last limit the $Y_i$ have neutral representatives at every
stage, hence are strict. This proves the proposition,
simultaneously with the section construction.
\end{proof}

\subsection{Exact substitution on prescribed data}
\sectionopening{In this subsection, we prove in Theorem~\ref{probepoint} that, outside a countable set of indices $i$, the substitution $q_i$ induces an isometric embedding of $\mathcal A$ into the strict constants.}
Fix countably many strict constants and a countable
group of permutations of the sites. Let $\mathcal A$
be the closed system generated from these constants
and the $A(z)$ by these permutations and the integer
operations of Section~\ref{actionrank}. For $i\in\R$
consider the formal substitution
\[
    q_i:A(z)\longmapsto Y_i(z)
\]
fixing the prescribed constants and respecting the
specified permutations and operations; a priori it acts
only on expressions.

\begin{theorem}\label{probepoint}
Outside a countable set of $i$ depending on the
prescribed data, $q_i$ induces an isometric embedding
of $\mathcal A$ into the strict constants, preserving all
ranks, finite integer operations and the chosen
permutation action; for the same $i$, reduction at
$bJ_i(B)$ is isometric on $\mathcal A$ and preserves those
operations, for all $b>0$ and cells $B$ with $|B|>0$.
\end{theorem}
\begin{proof}
By continuity of the operations it suffices to treat a
countable dense collection of finite expressions in each
arity, taking all positions in a fixed countable dense subgroup
of $Z$ and closing the collection under translations by this
subgroup. Fix two such expressions $X,Y$ of finite height,
a slab $B=[j,j+1)\times H$ with $j\in\Z$, and rational $b>0$. The sum of
\[
      b|B|\big(\operatorname{dist}(X,Y)
                       -d_{bJ_i(B)}(X,Y)\big)
\]
over any finite set of indices is at most $2(H(X)+H(Y))$
by \eqref{depthsum}; here each divisor of the finite set is
replaced by the positive part of its difference from the
sum of the others. The new divisors are pointwise
disjoint, and each discarded part has degree zero by the
pairwise overlap condition and subadditivity of $\wedge$
against a sum. To justify the change: for lists $D,D'$ and
$U=\bigvee_a|D_a-D'_a|$, $D-U\le D'\le D+U$, so for fixed
$X$ of finite height monotonicity in the weights and common
translation give $|d_D(X)-d_{D'}(X)|\le rX\deg U$; in
particular volume is unchanged at degree distance zero.
Applying this to the graph of the difference map $f$ on
$X\times Y$, of rank $rX+rY$, \eqref{localrow} gives
\[
 \big|\ell_V(f;X\times Y)-\ell_{V'}(f;X\times Y)\big|
      \le(rX+rY)\deg|V-V'|.
\]
At degree distance zero the normalizing positive degrees
also agree, so the distances are unchanged by
\eqref{depthformula}.

A nonnegative family with bounded finite subsums has
countable positive support (thresholds $1/n$). Discard the
union of these exceptional sets over the countably many
choices. For the countable family of finite-height expressions,
\eqref{depthmonotone} extends equality of distances on each
slab to all positive depths. The losses for a positive-measure
subcell and its complement, multiplied by their degrees, are
nonnegative and sum to zero. For a null complement use the
degree estimate above. Adding over finitely many slabs gives
the result on all bounded cells. Finally, for every such divisor
$V$ of positive degree, contraction gives
\[
 |d_V(X,Y)-d_V(X',Y')|
 \le\operatorname{dist}(X,X')+\operatorname{dist}(Y,Y').
\]
Thus equality passes to rank limits in $\mathcal A$ with
no further exceptional indices.

Reduction preserves intersections on $\mathcal A$
(\eqref{redidentity} gives inclusion, the isometry equal
ranks), in particular with integer kernels. By
\eqref{localcost} on top and rank-nullity, the kernel of an
integer map reduces exactly to the reduced kernel; so the
reduced image has the original rank and \eqref{redidentity}
gives equality with the reduction of the image. Products,
intersection with integer graphs and projection give the
inverse image assertion. The same holds on arbitrary
neutral subspaces, \eqref{depthsum} having zero right side
for a neutral pair; the two systems are treated separately,
and no preservation of mixed intersections is asserted.

For a finite expression of the form \eqref{exprform}, fix a
cell $B$ with $|B|>0$, set $V=bJ_i(B)$, and apply the two
preservation results to the expression and to its formal
substitute separately. In the reduced group both use the
same neutral relations and integer maps; products add
distances, and intersection with a fixed subspace and
projection are contractions. Hence for all $u,\tau\in Z$,
\begin{equation}\label{probeterm}
 \begin{split}
   d_{bJ_i(B)}(T_uX,q_i T_{u\tau}X)
    \ \le\ \frac{C_2 b}{E(u)}\sum_j E(z_j)^{-1}
                +\sum_j\sup_{\sigma\in B}d_A(\sigma,\tau),
 \end{split}
\end{equation}
where $q_i$ is formal substitution and \eqref{probeineq}
applies to each generator after the same site permutation
in both arguments (the reduced distance is invariant).
Taking $u=\tau=1$, $b\downarrow0$ and $B$ shrinking to the
identity, the triangle inequality and the two isometries
show that the distance between two expressions equals that
between their substitutions. This gives well-definedness,
isometry and (comparing with zero) rank preservation on
expressions; the embedding extends by continuity and
closure of the strict constants, and the operations
commute with it since they do on expressions.
\end{proof}

The countable exclusion is made \emph{after} the choice of
constants and permutations. With all strict constants fixed
simultaneously the statement is false: an injective
substitution fixing its entire range is the identity, and
\eqref{robustbound} forbids $A(z)$ of height zero. For a
prescribed countable collection of elements of the rank
closure, with arbitrary strict coefficients and site
permutations, choose a sequence of expressions for each
element and include all resulting data; one index then
works for the whole collection and all its translates.

\section{Local orders from pairs of images}\label{placespairs}
\sectionopening{In this section, we define the overlap pairing $C$ and the mass $m$ on pairs of images, decompose pairs into ideal levels, and represent them by laws of local orders on a measure space of places.}
 A general image can have several orders at
one place, so even two copies of it must be compared via
independent choices of these orders.

\subsection{Four calculations with independent copies}
\sectionopening{In this subsection, we define the operations $+,\ominus,\wedge,\vee$, the mass $m$ and the overlap $C$ on pairs $(A,U)$ of sheaves, and prove the relations \eqref{massbasic}--\eqref{massshift}.}
Use the sheaves of Section~\ref{presentations} in all finite
numbers of coordinates; here $AB=A\boxtimes B$ with
disjointly supported factors. Consider pairs $x=(A,U)$ with
\[
          A\le U,\qquad \bar A=\bar U,\qquad rU>0,
\]
identified under simultaneous site permutations and
reindexing of output coordinates. Every operation uses
disjoint supports for different arguments, including
distinct occurrences of the same pair; this determines the
result up to these identifications. Indeed, for each
argument intersect the first support with the inverse image
of the second under a permutation identifying the copies;
by Section~\ref{sfproducts} these still support the
arguments, and on them the identifying maps combine into a
partial bijection of countable sets, extending to a
permutation. Use the product reindexing on the array.

For $y=(B,V)$ put
\begin{align*}
 x+y&=(AB,UV),& x\ominus y&=(AV\cap UB,UB),\\
 x\wedge y&=(AV+UB,UV),& x\vee y&=(AV\cap UB,UV).
\end{align*}
By \eqref{sfph} all entries have the required saturation.
Distributing the independent product over sum and
intersection, $+,\wedge,\vee$ are commutative and
associative; $0=(\top,\top)$ in one coordinate is neutral
for $+$. No idempotence of $\wedge,\vee$ is assumed.

Define
\[
 m(x)=\frac{\mathsf h(A)-\mathsf h(U)}{rU},\qquad
 C(x,y)=m(x\wedge y),\qquad e_*(x,y)=m(x\ominus y).
\]
These numbers are nonnegative and
\begin{equation}\label{massbasic}
 \begin{split}
 m(x+y)&=m(x)+m(y),\qquad
 m(x\vee y)=m(x)+m(y)-C(x,y),\\
 e_*(x,y)&=m(x)-C(x,y),\qquad 0\le C(x,y)\le\min(m(x),m(y)),
 \end{split}
\end{equation}
by \eqref{sfph} and modularity; in particular $C$ is
symmetric. By the same formulas, multiplying both ends of an
interval by a common independent factor of positive rank
preserves $m$ and all $C$.

\emph{Notation.} For independent slots $i$ with pairs
$(A_i,U_i)$, let $[i_1\cdots i_j]$ (in this calculation only, a
product of sheaves) have the lower entry in the indicated
slots and the upper entry elsewhere. Put $R=\prod_i rU_i$,
$h=\mathsf h/R$, and on the common saturation
\[
 l(P,Q)=h(Q)-h(P+Q)=h(P\cap Q)-h(P),
\]
the second component of the directed excess divided by $R$.
So $l$ satisfies the triangle inequality and contracts under
a common sum or intersection; $e_*(x,y)=l([y],[x])$ in two
slots; and extra slots with a fixed entry on both sides do
not affect $l$.

First,
\begin{equation}\label{masssuper}
 \begin{split}
 C(z,x)+C(z,y)&\le C(z,x\wedge y)+C(z,x\vee y),\\
 C(z,x\wedge y)&\le C(z,x)\le C(z,x\vee y)\le C(z,x+y).
 \end{split}
\end{equation}
Indeed, with $P=[z],B=[x],D=[y]$ in three slots, modularity
for $P+B,P+D$, whose intersection contains $P+(B\cap D)$ at
equal saturation, gives the first assertion; the second uses
$B+D\ge B\ge B\cap D\ge[xy]$ and that height decreases.

Second, the exact increment is
\begin{equation}\label{massinc}
          C(z,x+y)-C(z,x)=C(z\ominus x,y)\le C(z,y).
\end{equation}
By $[xy]\le B$ and modularity the difference is
\[
 h(P+[xy])-h(P+B)=h((P\cap B)+[xy])-h(B),
\]
the middle term of \eqref{massinc}; replacing $P\cap B$ by
$[zx]$ gives an upper bound with a common lower entry in
slot $x$, which cancels.

Third,
\begin{equation}\label{masscontract}
 \begin{split}
 e_*(x+y,x'+y')&\le e_*(x,x')+e_*(y,y'),\\
 e_*(x\ominus y,x'\ominus y')&\le e_*(x+y',x'+y).
 \end{split}
\end{equation}
For the first, insert $[xy']$ between $[x'y']$ and $[xy]$ in
$l$. For the second, the left side is
$l([yx']\cap[yy'],[xy']\cap[yy'])$; drop the common
intersection by contraction.

Finally,
\begin{equation}\label{massshift}
 \big|m((x\ominus z)\vee(y\ominus z))
           -m((x\vee y)\ominus z)\big|\le e_*(z,z).
\end{equation}
Use slots $x,y,z,z'$, $z'$ a fresh copy of $z$. With
$T=[xz']\cap[zz']$ the two masses are
\[
       h(T\cap[yz])-h([zz']),\qquad h(T\cap[yz'])-h([zz'])
\]
(for the second, multiply both entries by the lower entry of
$z'$); contraction of $l$ bounds the difference both ways,
giving \eqref{massshift}.

\subsection{Lying below and the ideal cone}\label{idealcone}
\sectionopening{In this subsection, we axiomatize pair systems, define lying below, and show in Theorem~\ref{idealconethm} that the classes of ideal elements form a lattice-ordered monoid, the ideal cone $D(\Lambda)$.}
The abstract cone and level arguments below use only the relations just
proved. A \emph{pair system} is a set
$\Lambda$ with a commutative monoid law $+$ and neutral element
$0$, two commutative and associative operations $\wedge,\vee$,
a further binary operation $\ominus$ and a function
$m:\Lambda\to[0,\infty)$, such that, with
\[
  C(x,y)=m(x\wedge y),\qquad e_*(x,y)=m(x\ominus y),
\]
the following hold for all $q,x,y,x',y'\in\Lambda$:
\begin{enumerate}
 \item[(P1)] $m(x+y)=m(x)+m(y)$, $m(x\vee y)=m(x)+m(y)-C(x,y)$ and
 $e_*(x,y)=m(x)-C(x,y)$;
 \item[(P2)] $C(q,x)+C(q,y)\le C(q,x\wedge y)+C(q,x\vee y)$ and
 $C(q,x\vee y)\le C(q,x+y)$;
 \item[(P3)] $C(q\ominus x,y)=C(q,x+y)-C(q,x)$;
 \item[(P4)] $e_*(x+y,x'+y')\le e_*(x,x')+e_*(y,y')$ and
 $e_*(x\ominus y,x'\ominus y')\le e_*(x+y',x'+y)$.
\end{enumerate}
By \eqref{massbasic}, \eqref{masssuper}, \eqref{massinc} and
\eqref{masscontract} the classes of pairs $(A,U)$ form a pair
system, where $C(q,x\wedge y)=m(q\wedge(x\wedge y))$;
\eqref{massshift} enters at the level decomposition in
Section~\ref{pairlevels}.

\begin{lemma}\label{pairbasic}
In a pair system:
\begin{enumerate}
 \item $m(0)=0$, $C$ is symmetric, $0\le C(x,y)\le\min(m(x),m(y))$
 and $C(x,0)=0$;
 \item $C(q,x\wedge y)\le\min(C(q,x),C(q,y))$;
 \item $e_*(x,z)\le e_*(x,y)+e_*(y,z)$;
 \item $e_*(x\ominus y,z)=e_*(x,y+z)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $m(0)=m(0+0)=2m(0)$; $C$ is symmetric as $\wedge$ is
commutative; $e_*\ge0$ and (P1) give $C(x,y)\le m(x)$, hence
$C(x,y)\le m(y)$ by symmetry; so $0\le C(x,0)\le m(0)=0$.

(2) By associativity and (1), $C(q,x\wedge y)=m((q\wedge x)\wedge y)
=C(q\wedge x,y)\le m(q\wedge x)=C(q,x)$; the second bound follows
by commutativity of $\wedge$.

(3) By (P1) the claim is $C(x,y)+C(y,z)\le m(y)+C(x,z)$.
Apply (P2) with $q=y$:
$C(y,x)+C(y,z)\le C(y,x\wedge z)+C(y,x\vee z)$. Here
$C(y,x\wedge z)=m(y\wedge(x\wedge z))\le m(x\wedge z)=C(x,z)$
and $C(y,x\vee z)\le m(y)$, by (1).

(4) By (P1) and (P3),
$e_*(x\ominus y,z)=m(x\ominus y)-C(x\ominus y,z)
=(m(x)-C(x,y))-(C(x,y+z)-C(x,y))=e_*(x,y+z)$.
\end{proof}

Write $x\preceq y$ ($x$ \emph{lies below} $y$) if
$e_*(x,y)=0$, i.e.\ $C(x,y)=m(x)$; for pairs of sheaves, the mass of $x$ is
entirely shared with an independent copy of $y$.

\begin{lemma}\label{belowlaws}
Let $x,y,z,x',y'$ be elements of a pair system.
\begin{enumerate}
 \item If $x\preceq y$ and $y\preceq z$ then $x\preceq z$.
 \item If $x\preceq y$ then $m(x)\le m(y)$, and
 $C(q,x)\le C(q,y)$ for every $q$. If moreover
 $m(y)\le m(x)$ then $y\preceq x$.
 \item $0\preceq x$.
 \item If $x\preceq x'$ and $y\preceq y'$ then
 $x+y\preceq x'+y'$. If $x\preceq x'$ and $y'\preceq y$ then
 $x\ominus y\preceq x'\ominus y'$.
 \item If $z\preceq x$ and $z\preceq y$ then $z\preceq x\wedge y$.
 If $x\preceq z$ and $y\preceq z$ then $x\vee y\preceq z$.
 \item If $z\preceq x$ then $z\preceq x\vee y$. If $x\preceq z$ then
 $x\wedge y\preceq z$.
 \item If $x\preceq x'$ and $y\preceq y'$ then
 $x\wedge y\preceq x'\wedge y'$ and $x\vee y\preceq x'\vee y'$.
 \item $x\ominus y\preceq z$ if and only if $x\preceq y+z$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) is Lemma~\ref{pairbasic}(3). For (2),
$m(x)=C(x,y)\le m(y)$. By Lemma~\ref{pairbasic}(3),
$e_*(q,y)\le e_*(q,x)+e_*(x,y)=e_*(q,x)$, and (P1) turns this into
$C(q,x)\le C(q,y)$. If also $m(y)\le m(x)$ then
$C(y,x)=C(x,y)=m(x)\ge m(y)\ge C(y,x)$, so $y\preceq x$.
(3) holds since $C(0,x)=0=m(0)$. (4) is (P4), using in the second
case $e_*(x+y',x'+y)\le e_*(x,x')+e_*(y',y)=0$.

(5) Suppose $z\preceq x,y$. By (P2) with $q=z$ and
Lemma~\ref{pairbasic}(1),
$2m(z)=C(z,x)+C(z,y)\le C(z,x\wedge y)+C(z,x\vee y)
\le C(z,x\wedge y)+m(z)$. Thus $C(z,x\wedge y)\ge m(z)$, and the
reverse inequality is Lemma~\ref{pairbasic}(1). Now suppose
$x,y\preceq z$. Then (P2) with $q=z$ gives
$m(x)+m(y)=C(z,x)+C(z,y)\le C(z,x\wedge y)+C(z,x\vee y)$, and
$C(z,x\wedge y)\le m(x\wedge y)=C(x,y)$. By (P1),
$C(z,x\vee y)\ge m(x)+m(y)-C(x,y)=m(x\vee y)$.

(6) If $z\preceq x$, (P2) with $q=z$ and
Lemma~\ref{pairbasic}(2) give
$C(z,x)+C(z,y)\le C(z,y)+C(z,x\vee y)$, so
$C(z,x\vee y)\ge C(z,x)=m(z)$. If $x\preceq z$, then by
associativity $C(x\wedge y,z)=C(x,y\wedge z)$, and (P2) with
$q=x$ gives $C(x,y)+m(x)\le C(x,y\wedge z)+C(x,y\vee z)\le
C(x,y\wedge z)+m(x)$. So $C(x\wedge y,z)\ge C(x,y)=m(x\wedge y)$.

(7) By (6), $x\wedge y\preceq x'$ and $x\wedge y\preceq y'$, so
(5) applies. The second assertion follows in the same way from
$x\preceq x'\vee y'$ and $y\preceq x'\vee y'$.
(8) is Lemma~\ref{pairbasic}(4).
\end{proof}

Call $x$ \emph{ideal} if $x\preceq x$, and write $x\sim y$ if
$x\preceq y$ and $y\preceq x$. By Lemma~\ref{belowlaws}(3),(4),(7)
the ideal elements contain $0$ and are closed under $+$, $\wedge$,
$\vee$, and $x\ominus y$ is ideal whenever $x$ and $y$ are. The
relation $\sim$ is an equivalence relation on ideal elements by
(1), compatible with $+,\wedge,\vee$ by (4) and (7). Let
$D(\Lambda)$ be the set of classes, with induced operations, and
order $[x]\le[y]$ if $x\preceq y$. Put $\operatorname{sz}[x]=m(x)$,
which is well defined by Lemma~\ref{belowlaws}(2).

\begin{theorem}\label{idealconethm}
For every pair system $\Lambda$:
\begin{enumerate}
 \item $D(\Lambda)$ is a commutative monoid and a lattice with
 meet $\wedge$ and join $\vee$, and $0$ is its least element;
 \item $J\le K$ if and only if $K=J+E$ for some $E$;
 \item $J+K\le J+E$ implies $K\le E$;
 \item $J+(K\wedge E)=(J+K)\wedge(J+E)$;
 \item $\operatorname{sz}$ is additive and strictly increasing.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) The order is reflexive on ideal elements, transitive by
Lemma~\ref{belowlaws}(1), and antisymmetric on classes by
definition of $\sim$. For ideal $x,y$, Lemma~\ref{belowlaws}(6)
gives $x\wedge y\preceq x,y$ and $x,y\preceq x\vee y$, and (5)
gives the universal properties. The monoid laws pass to classes,
and $0\le J$ by Lemma~\ref{belowlaws}(3).

(5) Additivity is (P1). If $J=[x]<K=[y]$ then $m(x)\le m(y)$, and
$m(x)=m(y)$ would give $y\preceq x$ by Lemma~\ref{belowlaws}(2).

(2) If $K=J+E$ with representatives $y\sim x+e$, then
$x=x+0\preceq x+e\preceq y$ by Lemma~\ref{belowlaws}(3),(4).
Conversely let $x\preceq y$ be ideal and $e=y\ominus x$, which is
ideal. Applying Lemma~\ref{belowlaws}(8) to $e\preceq e$ gives
$y\preceq x+e$. Moreover
$m(x+e)=m(x)+m(y)-C(y,x)=m(y)$, since $C(y,x)=C(x,y)=m(x)$.
By Lemma~\ref{belowlaws}(2) also $x+e\preceq y$, so $K=J+[e]$.

(3) Let $x,y,e$ represent $J,K,E$. From $x+y\preceq x+y$ and
Lemma~\ref{belowlaws}(8), $(x+y)\ominus x\preceq y$. Also
$m((x+y)\ominus x)=m(x)+m(y)-C(x+y,x)\ge m(y)$ by
Lemma~\ref{pairbasic}(1), so $y\preceq(x+y)\ominus x$ by
Lemma~\ref{belowlaws}(2). Since $x+y\preceq x+e$,
Lemma~\ref{belowlaws}(8) gives $(x+y)\ominus x\preceq e$. Hence
$y\preceq e$.

(4) By (2), $K\le E\Rightarrow J+K\le J+E$, so the left side
is at most the right side. As $J$ lies below the right side,
(2) writes it as $J+X$, and (3) gives $X\le K$, $X\le E$, so
$X\le K\wedge E$ and $J+X\le J+(K\wedge E)$.
\end{proof}

For two ideal classes, \emph{disjointness} $J\wedge K=0$ means
$C(x,y)=0$ for representatives. We call $D(\Lambda)$ the
\emph{ideal cone} of $\Lambda$.

\subsection{Limits of pair systems}\label{pairlimits}
\sectionopening{In this subsection, we form the space $\Lambda^*$ of bounded sequences in a pair system, with mass the limit along an ultrafilter, show that it is a pair system with a limit property, and prove completeness of its ideal cone in Theorem~\ref{conecomplete}.}
Fix a free ultrafilter $\mathcal U$ on $\mathbb N$ (Zorn's lemma).
Every bounded real sequence $(a_n)$ has a unique limit
$a=\lim_{\mathcal U}a_n$, characterized by
$\{n:|a_n-a|<\ep\}\in\mathcal U$ for all $\ep>0$; it is additive
and preserves weak inequalities, and cofinite sets lie in
$\mathcal U$.

For a pair system $\Lambda$ let
$\Lambda^*=\{(x_n)\in\Lambda^{\mathbb N}:\sup_n m(x_n)<\infty\}$ with
termwise operations and $m^*(x)=\lim_{\mathcal U}m(x_n)$; it is
closed under the operations since $m(x\wedge y)\le m(x)$,
$m(x\ominus y)\le m(x)$ and $m(x\vee y)\le m(x+y)=m(x)+m(y)$ by
(P1) and Lemma~\ref{pairbasic}(1).

\begin{proposition}\label{limitsystem}
$\Lambda^*$ is a pair system, and constant sequences embed
$\Lambda$ into it preserving all operations and $m$. Moreover
$\Lambda^*$ has the following limit property. Let
$z^{(k)}\in\Lambda^*$ and $q^{(i)}\in\Lambda^*$ for
$i,k\in\N$, and suppose
\[
  m^*(z^{(k)})\to a,\qquad C^*(q^{(i)},z^{(k)})\to b_i
  \qquad(k\to\infty)
\]
for each $i$. Then some $y\in\Lambda^*$ has $m^*(y)=a$ and
$C^*(q^{(i)},y)=b_i$ for all $i$.
\end{proposition}
\begin{proof}
The algebraic identities hold termwise, and each of
(P1)--(P4) is an equality or weak inequality among finitely
many values of $m$ at termwise expressions, valid for every
$n$, hence for the $\mathcal U$-limits. Thus $\Lambda^*$ is a
pair system.

For the limit property choose $k_j$ with
$|m^*(z^{(k_j)})-a|<1/(2j)$ and
$|C^*(q^{(i)},z^{(k_j)})-b_i|<1/(2j)$ for $i\le j$. Let $A_j$ be
the set of $n\ge j$ with $|m(z^{(k_j)}_n)-a|<1/j$ and
$|m(q^{(i)}_n\wedge z^{(k_j)}_n)-b_i|<1/j$ for all $i\le j$. Then
$A_j\in\mathcal U$, hence $B_j=A_1\cap\cdots\cap A_j\in\mathcal U$,
with $B_j$ decreasing and $B_j\subset[j,\infty)$. For $n\in B_1$
let $j(n)=\max\{j:n\in B_j\}$ and $y_n=z^{(k_{j(n)})}_n$; put
$y_n=0$ for $n\notin B_1$. If $n\in B_j$ then $j(n)\ge j$ and
$n\in A_{j(n)}$, so
\[
 |m(y_n)-a|<1/j,\qquad |m(q^{(i)}_n\wedge y_n)-b_i|<1/j
 \quad(i\le j).
\]
In particular $m(y_n)\le a+1$, so $y\in\Lambda^*$, and since
$B_j\in\mathcal U$ for all $j$ the limits are $a$ and $b_i$.
\end{proof}

\begin{theorem}\label{conecomplete}
In the ideal cone $D=D(\Lambda^*)$ every decreasing sequence
$J_1\ge J_2\ge\cdots$ has a lower bound $K$ with
$\operatorname{sz}J_n\to\operatorname{sz}K$. Every subset of $D$
bounded above has a least upper bound.
\end{theorem}
\begin{proof}
Let $x_n$ be ideal representatives of $J_n$; the sizes decrease
to some $a\ge0$. For $n\ge i$, $x_n\preceq x_i$, so
$C^*(x_i,x_n)=m^*(x_n)\to a$. Proposition~\ref{limitsystem} with
$z^{(k)}=x_k$, $q^{(i)}=x_i$ gives $y$ with $m^*(y)=a$ and
$C^*(x_i,y)=a$ for all $i$, hence $e_*(y,x_i)=0$, i.e.\ $y\preceq x_i$. By
Lemma~\ref{pairbasic}(3),
\[
 e_*(y,y)\le e_*(y,x_n)+e_*(x_n,y)=m^*(x_n)-C^*(x_n,y)
 =m^*(x_n)-a\to0 .
\]
Thus $y$ is ideal and $K=[y]$ works.

Let $A\subset D$ be bounded above and $s$ the infimum of sizes
of upper bounds. Choose upper bounds $L_i$ with
$\operatorname{sz}L_i\to s$ and put $M_n=L_1\wedge\cdots\wedge L_n$,
decreasing upper bounds; the first part gives a lower bound $K$
of all $M_n$ with $\operatorname{sz}M_n\to\operatorname{sz}K$, so
$\operatorname{sz}K=s$ since $s\le\operatorname{sz}M_n\le
\operatorname{sz}L_n$. For $E\in A$, $K\le K\vee E\le M_n$, so
$\operatorname{sz}K\le\operatorname{sz}(K\vee E)\le
\operatorname{sz}M_n\to\operatorname{sz}K$. Strict monotonicity
gives $K\vee E=K$, so $K$ is an upper bound. If $F$ is another
upper bound, then $K\wedge F$ is an upper bound, so
$\operatorname{sz}(K\wedge F)\ge s=\operatorname{sz}K$ and
$K\wedge F=K$, i.e.\ $K\le F$.
\end{proof}

Thus the ideal cone of $\Lambda^*$ has all the structure of the
positive part of an abstract space of integrable functions
except real scalar multiplication. Next it is represented by
functions on a space of places, with $J\wedge K=0$
corresponding to disjoint supports. These results use no
assertion about prime numbers or zeros.

\subsection{Points of a complete cone}\label{conepoints}
\sectionopening{In this subsection, we represent a complete cone by its space of points, following Kakutani's representation of abstract $L$-spaces, and show in Proposition~\ref{pointspace} that this space is a Baire space.}
 A \emph{complete cone} is a
commutative monoid $D$ with a lattice order and a function
$\operatorname{sz}:D\to\R$ satisfying (1)--(5) of
Theorem~\ref{idealconethm} and the first assertion of
Theorem~\ref{conecomplete}; by those theorems $D(\Lambda^*)$ is
one for every pair system $\Lambda$. In a complete cone
$\operatorname{sz}\ge\operatorname{sz}0=0$; $J\le K$ and
$\operatorname{sz}K\le\operatorname{sz}J$ imply $J=K$; by
cancellation the $E$ with $K=J+E$ is unique; and the second
assertion of Theorem~\ref{conecomplete} holds by the same proof.

\begin{lemma}\label{conefacts}
Let $D$ be a complete cone.
\begin{enumerate}
 \item If $E\le J+K$ and $E\wedge J=0$, then $E\le K$.
 \item If $M=J\wedge K$ and $J=M+A$, $K=M+B$, then $A\wedge B=0$
 and $J\vee K=M+A+B$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $E$ lies below $K+E$ and $K+J$, hence below
$(K+E)\wedge(K+J)=K+(E\wedge J)=K$.
(2) $M+(A\wedge B)=(M+A)\wedge(M+B)=M=M+0$, so cancellation in
both directions gives $A\wedge B=0$. Clearly $J,K\le M+A+B$.
Write $J\vee K=M+B+E$. From $M+A\le M+B+E$ we get $A\le B+E$,
hence $A\le E$ by (1). Thus $M+A+B\le J\vee K$.
\end{proof}

A \emph{point} of $D$ is a subset $P\subset D$, closed under
$\wedge$, such that $J\in P$ if and only if $E\wedge J\ne0$ for
every $E\in P$. Let $\Omega(D)$ be the set of points and
$\operatorname{supp}J=\{P:J\in P\}$.

\begin{lemma}\label{pointlaws}
For $J,K\in D$:
\begin{enumerate}
 \item each point is nonempty and omits $0$; if $J\le K$ then
 $\operatorname{supp}J\subset\operatorname{supp}K$;
 \item $\operatorname{supp}(J\wedge K)=\operatorname{supp}J\cap
 \operatorname{supp}K$ and $\operatorname{supp}(J+K)
 =\operatorname{supp}J\cup\operatorname{supp}K$;
 \item if $J_1\ge J_2\ge\cdots$ are nonzero, some point contains
 every $J_n$; in particular $\operatorname{supp}J\ne\emptyset$
 if and only if $J\ne0$, and $\operatorname{supp}J\cap
 \operatorname{supp}K=\emptyset$ if and only if $J\wedge K=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) If $P$ were empty the defining condition would put every element
in $P$; if $0\in P$ it fails for $J=E=0$. If $J\in P$, $J\le K$
and $E\in P$, then $E\wedge K\ge E\wedge J\ne0$.

(2) The first identity follows from (1) and closure under
$\wedge$, and by (1) $\operatorname{supp}(J+K)$ contains the
union. Let $J+K\in P$, $J\notin P$, and choose $E\in P$ with
$E\wedge J=0$. Then $E'=E\wedge(J+K)\in P$, $E'\le J+K$,
$E'\wedge J=0$, so $E'\le K$ by Lemma~\ref{conefacts}(1) and
$K\in P$ by (1).

(3) The sets $S\subset D$ closed under $\wedge$ with $0\notin S$
and all $J_n\in S$ include $\{J_n\}$ and are closed under unions
of chains, so Zorn's lemma gives a maximal $S$. If $J,E\in S$
then $0\ne E\wedge J\in S$. If $E\wedge J\ne0$ for all $E\in S$,
then $\{F:\exists E\in S,\ E\wedge J\le F\}$ is closed under
$\wedge$, omits $0$ and contains $S$ and $J$, so $J\in S$ by
maximality. Thus $S$ is a point. The rest follows from (2) and
$\operatorname{supp}0=\emptyset$.
\end{proof}

By Lemma~\ref{pointlaws} the sets $\operatorname{supp}J$ form a
basis of a topology on $\Omega(D)$, and any open set meeting
$\operatorname{supp}J$ contains some
$\operatorname{supp}E$ with $0\ne E\le J$, namely
$E=J\wedge E_0$ for a basic $\operatorname{supp}E_0$ inside the
intersection. A set is \emph{meagre} if it is a countable union of
nowhere dense sets, \emph{residual} if its complement is meagre.

\begin{proposition}\label{pointspace}
$\Omega(D)$ is a Baire space: a meagre set has empty interior. For
an open set $s$ the closure $\bar s$ is open. Every $J$ is uniquely
$J=K+L$ with $\operatorname{supp}K\subset\bar s$ and
$\operatorname{supp}L\cap s=\emptyset$.
\end{proposition}
\begin{proof}
Let $U_n$ be dense open and $\operatorname{supp}J\ne\emptyset$.
Put $K_0=J$; given $K_n\ne0$, the nonempty open set
$U_n\cap\operatorname{supp}K_n$ contains some
$\operatorname{supp}K_{n+1}$ with $0\ne K_{n+1}\le K_n$. By
Lemma~\ref{pointlaws}(3) some point lies in all
$\operatorname{supp}K_n$, hence in
$\operatorname{supp}J\cap\bigcap_n U_n$. So countable
intersections of dense open sets are dense, which is
equivalent to the first assertion.

For the splitting let $A=\{E\le J:\operatorname{supp}E\subset
s\}$, let $K$ be its least upper bound and $J=K+L$. Suppose
$\operatorname{supp}K\not\subset\bar s$. The open set
$\operatorname{supp}K\setminus\bar s$ contains
$\operatorname{supp}F$ with $0\ne F\le K$. Write $K=F+M$. For
$E\in A$ the supports of $E$ and $F$ are disjoint, so $E\wedge
F=0$ and $E\le M$ by Lemma~\ref{conefacts}(1). Thus $K\le M$, so
$F+M\le M+0$ and $F=0$, a contradiction. Suppose next
$\operatorname{supp}L$ meets $s$. Choose $0\ne F\le L$ with
$\operatorname{supp}F\subset s$. Then $F\le J$, so $F\in A$ and
$K=F+M$ for some $M$. For $E\in A$ we have $F+E\le L+K=J$ and
$\operatorname{supp}(F+E)\subset s$, so $F+E\le K=F+M$ and $E\le
M$. Again $K\le M$ and $F=0$.

For uniqueness suppose also $J=K'+L'$ with the stated support
conditions. As $\supp L'$ is open and disjoint from $s$, it
misses $\bar s$, so $K\wedge L'=0$, and translation of meets
gives
\[
 K\le(K'+L')\wedge(K'+K)=K'+(L'\wedge K)=K'.
\]
Interchanging the splittings gives $K=K'$; cancel to get $L=L'$.

If $P\in\bar s$, choose $J\in P$ and split it as above. As
$\operatorname{supp}L$ is open and misses $s$, it misses $\bar s$,
so $P\in\operatorname{supp}K\subset\bar s$; hence $\bar s$ is a neighborhood
of $P$.
\end{proof}

A set $s$ has the \emph{Baire property} if $s\triangle u$ is meagre
for some open $u$. These sets form a $\sigma$-algebra
$\mathcal B$ containing the open sets: for open $u$, $\bar
u\setminus u$ is nowhere dense, so $s^c$ differs from the open
set $\Omega(D)\setminus\bar u$ by a subset of $(s\triangle
u)\cup(\bar u\setminus u)$; for unions use
$(\bigcup s_n)\triangle(\bigcup u_n)\subset\bigcup(s_n\triangle
u_n)$. Write $J\Subset s$ if $\operatorname{supp}J\setminus s$ is
meagre. By Proposition~\ref{pointspace}, $J\ne0$ never has
meagre support.

\begin{lemma}\label{partlaws}
For $s\in\mathcal B$ and $J\in D$ there is a largest
$\pi_s J\le J$ with $\pi_sJ\Subset s$. Moreover
$J=\pi_sJ+\pi_{s^c}J$, $\pi_s(J+K)=\pi_sJ+\pi_sK$, and
$\pi_{s\cup t}J=\pi_sJ+\pi_tJ$ for disjoint $s,t\in\mathcal B$.
\end{lemma}
\begin{proof}
Let $s\triangle u$ be meagre with $u$ open, and split $J=K+L$
along $u$. As $\bar u\setminus u$ is nowhere dense, $K\Subset s$
and $L\Subset s^c$. If $X\le J$ and $X\Subset s$, then
$\operatorname{supp}(X\wedge L)\subset(\operatorname{supp}X\setminus
s)\cup(\operatorname{supp}L\cap s)$ is meagre, so $X\wedge L=0$ and
$X\le K$ by Lemma~\ref{conefacts}(1); thus $K=\pi_sJ$. Likewise
$\pi_s(K'+L')=K'$ whenever $K'\Subset s$, $L'\Subset s^c$, and by
symmetry $L=\pi_{s^c}J$. Additivity follows by applying this to
$(\pi_sJ+\pi_sK)+(\pi_{s^c}J+\pi_{s^c}K)$, using
$\operatorname{supp}(X+Y)=\operatorname{supp}X\cup
\operatorname{supp}Y$. For disjoint $s,t$, write
$J=\pi_sJ+L$. Then $\pi_tJ=\pi_t L$ because
$\pi_t\pi_sJ=0$, and $L=\pi_tL+L'$ with $L'\Subset(s\cup t)^c$.
Hence $J=(\pi_sJ+\pi_tJ)+L'$ with the first term $\Subset s\cup t$.
\end{proof}

\subsection{The measure of places and the order functions}\label{conemeasure}
\sectionopening{In this subsection, we construct the measure of places $\mu$, whose null sets are the meagre sets, and the continuous order functions $\operatorname{ord}_J$ of Theorem~\ref{orderrep}.}
For $J\in D$ and $s\in\mathcal B$ put $\mu_J(s)=\operatorname{sz}
\pi_sJ$.

\begin{lemma}\label{massmeasure}
Each $\mu_J$ is a finite measure on $\mathcal B$ of total mass
$\operatorname{sz}J$, with $\mu_{J+K}=\mu_J+\mu_K$. For $s\in
\mathcal B$, $\mu_J(s)=0$ if and only if
$\operatorname{supp}J\cap s$ is meagre.
\end{lemma}
\begin{proof}
Additivity in $s$ and $J$ follows from Lemma~\ref{partlaws}. For
disjoint $s_n\in\mathcal B$ and $t_n=\bigcup_{i\ge n}s_i$,
$\pi_{t_n}J$ decreases; let $K$ be a lower bound with the limit
size. Then $K\Subset t_n$ for all $n$, so off a meagre set each
point of $\operatorname{supp}K$ would lie in some $s_m$ and in
$t_{m+1}$, impossible. Thus $K=0$, $\mu_J(t_n)\to0$, and finite
additivity gives countable additivity. Finally $\mu_J(s)=0$ iff
$\pi_sJ=0$ iff $J\Subset s^c$.
\end{proof}

By Zorn's lemma choose a maximal $S\subset D\setminus\{0\}$ with
pairwise disjoint supports; the union of their supports is open
and dense, since a nonempty $\operatorname{supp}J$ disjoint from
it would enlarge $S$. The measure of places is
\[
          \mu=\sum_{E\in S}\mu_E \qquad\text{on }\mathcal B .
\]

\begin{proposition}\label{nullmeagre}
A set in $\mathcal B$ is $\mu$-null if and only if it is meagre.
Nonempty open sets have positive measure,
$\mu(\operatorname{supp}E)=\operatorname{sz}E$ for $E\in S$, and
every set of positive measure contains a subset of finite
positive measure. For each $J$ there are countably many $E\in S$
whose supports cover $\operatorname{supp}J$ up to a meagre set.
\end{proposition}
\begin{proof}
A meagre set is $\mu_E$-null by Lemma~\ref{massmeasure}.
Conversely let $\mu(s)=0$, $s\triangle u$ meagre, $u$ open. If
$u\ne\emptyset$, by density it meets some
$\operatorname{supp}E$, $E\in S$; as $\mu_E(s)=0$,
$\operatorname{supp}E\cap s$ is meagre, so the nonempty open set
$\operatorname{supp}E\cap u$ is meagre, a contradiction. Hence
$u=\emptyset$ and $s$ is meagre. For $E'\in S\setminus\{E\}$,
$\mu_{E'}(\operatorname{supp}E)=0$, giving
$\mu(\operatorname{supp}E)=\operatorname{sz}E$. If $\mu(s)>0$ then $\mu_E(s)>0$ for
some $E$, and $s\cap\operatorname{supp}E$ works. For the last
assertion let $T=\{E\in S:\mu_J(\operatorname{supp}E)>0\}$
(countable, as $\mu_J$ is finite and the supports are disjoint)
and $W=\bigcup_{E\in T}\operatorname{supp}E$. If the open set
$\operatorname{supp}J\setminus\bar W$ were nonempty it would
contain $\operatorname{supp}F$ with $0\ne F\le J$, and by density
$\operatorname{supp}F$ meets $\operatorname{supp}E$ for some
$E\in S\setminus T$. But $F\wedge E\le J$ and
$\operatorname{supp}(F\wedge E)\subset\operatorname{supp}E$, so by
the maximality in Lemma~\ref{partlaws}
$\mu_J(\operatorname{supp}E)\ge\operatorname{sz}(F\wedge E)>0$, a
contradiction. Hence $\operatorname{supp}J\setminus W$ lies in the
nowhere dense set $\bar W\setminus W$.
\end{proof}

\begin{lemma}\label{residualcont}
Let $g:\Omega(D)\to[0,\infty]$ be $\mathcal B$-measurable. Then
$g$ agrees off a meagre set with a continuous function
$\hat g:\Omega(D)\to[0,\infty]$. Two continuous functions that
agree off a meagre set are equal.
\end{lemma}
\begin{proof}
For rational $t\ge0$ choose open $u_t$ with
$\{g<t\}\triangle u_t$ meagre and let $C_t=\bar u_t$, clopen by
Proposition~\ref{pointspace} and differing from $\{g<t\}$ by a
meagre set. If $a<b$ then $C_a\setminus C_b$ is open
and, up to a meagre set, contained in
$\{g<a\}\setminus\{g<b\}=\emptyset$, so it is empty. Put
$\hat g(x)=\inf\{t:x\in C_t\}$. Then $\{\hat g<a\}=\bigcup_{t<a}C_t$
is open. If $\hat g(x)>a$ choose rational $t\in(a,\hat g(x))$;
then $x\notin C_t$, and every $y$ in the open set
$\Omega(D)\setminus C_t$ has $\hat g(y)\ge t$ since the $C_t$
increase. So $\hat g$ is continuous. Off the meagre set
$\bigcup_t(C_t\triangle\{g<t\})$, $x\in C_t\Leftrightarrow g(x)<t$, so
$\hat g(x)=g(x)$. The last assertion holds since residual sets are
dense.
\end{proof}

\begin{theorem}\label{orderrep}
Let $D$ be a complete cone. There are a measure space
$(\Omega,\mathcal B,\mu)$ with a topology for which
$\mu$-null measurable sets are exactly the meagre ones, and
continuous functions $\operatorname{ord}_J:\Omega\to[0,\infty]$,
$J\in D$, such that for all $J,K$ and all $v\in\Omega$:
\begin{enumerate}
 \item $\operatorname{ord}_{J+K}(v)=\operatorname{ord}_J(v)
 +\operatorname{ord}_K(v)$;
 \item $\operatorname{ord}_{J\wedge K}(v)=\min(\operatorname{ord}_J
 (v),\operatorname{ord}_K(v))$ and $\operatorname{ord}_{J\vee K}(v)
 =\max(\operatorname{ord}_J(v),\operatorname{ord}_K(v))$;
 \item $\int\operatorname{ord}_J\dd\mu=\operatorname{sz}J$;
 \item for $s\in\mathcal B$ some $K$ has
 $\operatorname{ord}_K=\one_s\operatorname{ord}_J$ almost
 everywhere;
 \item every nonempty open set contains a point $v$ with
 $\operatorname{ord}_J(v)\ne0$ for some $J$, and every set of
 positive measure has a subset of finite positive measure.
\end{enumerate}
\end{theorem}
\begin{proof}
Take $\Omega=\Omega(D)$ and $\mu$ as above. By
Proposition~\ref{nullmeagre} and Lemma~\ref{massmeasure} the
finite measure $\mu_J$ vanishes on $\mu$-null sets; by
Lemma~\ref{massmeasure} it also vanishes outside the countable union
$W$ of finite-measure supports covering $\operatorname{supp}J$ up to a
null set (Proposition~\ref{nullmeagre}). On $W$ it is countably additive
and absolutely continuous with respect to the $\sigma$-finite
restriction of $\mu$ by \cite[232B(a)]{Fremlin}, so the
Radon--Nikodym theorem \cite[232F]{Fremlin} gives an
integrable density on $W$; extend it by zero. As $\mu$-null sets
are meagre, $\mathcal B$ is $\mu$-complete and the density may be
taken $\mathcal B$-measurable. Let $\operatorname{ord}_J$ be the
continuous version of its nonnegative part
(Lemma~\ref{residualcont}). Since null and meagre sets coincide,
$\int_s\operatorname{ord}_J\dd\mu=\mu_J(s)$ for all $s$, giving (3).
Two integrable functions with equal integrals over every
measurable set agree a.e.\ (integrate the difference over the
set where it is positive). So $\operatorname{ord}_{J+K}$ and
$\operatorname{ord}_J+\operatorname{ord}_K$, both densities of
$\mu_{J+K}=\mu_J+\mu_K$, agree almost everywhere, hence off a
meagre set, hence everywhere by Lemma~\ref{residualcont}: this is
(1). Each $\operatorname{ord}_J$ vanishes a.e.\ off
$\operatorname{supp}J$, since $\mu_J$ does. If $J\wedge K=0$ the
supports are disjoint, so $\min(\operatorname{ord}_J,
\operatorname{ord}_K)=0$ a.e., hence everywhere. For general $J,K$
write $M=J\wedge K$, $J=M+A$ and
$K=M+B$. By Lemma~\ref{conefacts}(2) and (1),
$\operatorname{ord}_J=\operatorname{ord}_M+\operatorname{ord}_A$,
$\operatorname{ord}_K=\operatorname{ord}_M+\operatorname{ord}_B$ and
$\operatorname{ord}_{J\vee K}=\operatorname{ord}_M+
\operatorname{ord}_A+\operatorname{ord}_B$, with one of
$\operatorname{ord}_A(v),\operatorname{ord}_B(v)$ zero. This is
(2). For (4) take $K=\pi_sJ$: $\operatorname{ord}_K=0$ a.e.\ off
$s$, $\operatorname{ord}_{\pi_{s^c}J}=0$ a.e.\ on $s$, and their sum
is $\operatorname{ord}_J$. In (5) a basic open set
$\operatorname{supp}J$ has positive measure, so
$\int_{\operatorname{supp}J}\operatorname{ord}_J\dd\mu
=\mu_J(\operatorname{supp}J)=\operatorname{sz}J>0$. The second
part is Proposition~\ref{nullmeagre}.
\end{proof}

For $D(\Lambda^*)$ with the pairs of this section, the points
$v\in\Omega$ are the \emph{places} and $\operatorname{ord}_J(v)$ is
the \emph{local order} of the ideal class $J$ at $v$. The proof is
a version, for cones without scalars, of the representation in
\cite{Kakutani}; the structure on pairs, the ideal construction and
this representation follow the route of \emph{constantterm} \cite{CT}. For
local length functions we attach to every sheaf a distribution of
local orders at almost every place, in
Sections~\ref{orderlaw}--\ref{sheaflengths}.

\subsection{Divisors as ideal pairs}\label{divisorpairs}
\sectionopening{In this subsection, we show that nonnegative divisors $V$ give ideal pairs $x_V$, so that Theorem~\ref{orderrep} yields order functions $\operatorname{ord}_V$ on the places with $\int\operatorname{ord}_V\dd\mu=\deg V$.}
For a divisor $V\ge0$ let $x_V=(\mathcal I(V),\top)$ in one
coordinate, $\top=[W]=\mathcal I(0)$; it is a pair, as the ideal has
full rank and both entries have saturation $W$.

\begin{proposition}\label{divisorideal}
For nonnegative divisors $V,U$:
\begin{enumerate}
 \item $m(x_V)=\deg V$, $x_V+x_U=x_{V+U}$ and
 $x_V\wedge x_U=x_{V\wedge U}$;
 \item if $V\le U$ then $x_V\preceq x_U$; in particular $x_V$ is
 ideal.
\end{enumerate}
Hence $V\mapsto[x_V]$ is an increasing map of nonnegative divisors
into the ideal cone preserving sums and minima, with
$\operatorname{sz}[x_V]=\deg V$; composing with constant sequences
and Theorem~\ref{orderrep} gives continuous functions
$\operatorname{ord}_V=\operatorname{ord}_{[x_V]}$ on the space of
places with
\[
 \operatorname{ord}_{V+U}=\operatorname{ord}_V+\operatorname{ord}_U,
 \qquad
 \operatorname{ord}_{V\wedge U}=\min(\operatorname{ord}_V,
 \operatorname{ord}_U),\qquad
 \int\operatorname{ord}_V\dd\mu=\deg V .
\]
\end{proposition}
\begin{proof}
The ideal has empty support, so the independence conditions of
Section~\ref{placespairs} hold and its product with any sheaf adds
$V$ to the input divisors; in particular
$\mathcal I(V)\boxtimes\mathcal I(U)=\mathcal I(V+U)$ and
$\mathcal I(V)\boxtimes\top=\mathcal I(V)$.
(1) Since $r\top=1$, $m(x_V)=\mathsf h(\mathcal I(V))-\mathsf h(\top)=\deg V$.
The products stay in one coordinate by the remark after
Lemma~\ref{sfsaturated}. The sum is
$(\mathcal I(V)\boxtimes\mathcal I(U),\top\boxtimes\top)=x_{V+U}$,
and the meet is
$(\mathcal I(V)+\mathcal I(U),\top)=x_{V\wedge U}$ by
\eqref{sfideal}.
(2) $x_V\ominus x_U=(\mathcal I(V)\cap\mathcal I(U),\mathcal I(U))$,
whose lower entry is $\mathcal I(V\vee U)=\mathcal I(U)$ by
\eqref{sfideal}, so $e_*(x_V,x_U)=0$.
The rest follows from Theorem~\ref{orderrep}, Proposition~\ref{limitsystem} and the definitions
$\operatorname{sz}[x]=m(x)$.
\end{proof}

Thus each nonnegative divisor has an order function on the space
of places with integral its degree, and the lattice operations on
divisors become pointwise.

\subsection{Levels of a general pair}\label{pairlevels}
\sectionopening{In this subsection, we decompose a general pair $x$ into ideal levels $L_t(x)$ maximizing $C(x,z)-t\,m(z)$, and prove the integral formula of Proposition~\ref{levelsexist}.}
 Throughout, $\Lambda$ is a pair system satisfying
\begin{enumerate}
 \item[(P5)] $|m((x\ominus z)\vee(y\ominus z))-m((x\vee y)\ominus z)|
 \le e_*(z,z)$,
\end{enumerate}
(true for the pairs of this section by \eqref{massshift}) and the
limit property of Proposition~\ref{limitsystem}; both pass to
$\Lambda^*$ by the proof of that proposition, so $\Lambda^*$ is an
example. For an ideal class $J$ put $C(x,J)=C(x,j)$, $j$ any
representative (well defined by Lemma~\ref{belowlaws}(2)).

\begin{lemma}\label{levelalg}
Let $x,y,q\in\Lambda$ and let $j,d$ be ideal.
\begin{enumerate}
 \item $C(x\ominus j,y\ominus j)=C(x,y)-C(x,j)-C(y,j)+C(j,x\vee y)$.
 \item $C((x\ominus j)\ominus d,q)=C(x\ominus(j+d),q)$, and
 $C(x\ominus j,q)$ depends only on the class of $j$.
 \item Suppose $C(x,z)\le t\,m(z)$ for all $z$, where $t\ge0$. Then
 \[
  \big|C(x,y)-C(x\ominus d,y\ominus d)-t\,C(y,d)\big|
   \le t\,m(d)-C(x,d).
 \]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) As $e_*(j,j)=0$, (P5) gives
$m((x\ominus j)\vee(y\ominus j))=m((x\vee y)\ominus j)$; by (P1) the
two sides are
$m(x)-C(x,j)+m(y)-C(y,j)-C(x\ominus j,y\ominus j)$ and
$m(x)+m(y)-C(x,y)-C(j,x\vee y)$.

(2) By (P3) twice, both sides equal $C(x,j+d+q)-C(x,j+d)$. For the
second statement, (P3) with the arguments in the other order gives
$C(x\ominus j,q)=C(x,q+j)-C(x,j)=C(x,q)+C(x\ominus q,j)-C(x,j)$.
Both $C(x\ominus q,j)$ and $C(x,j)$ depend only on the class of $j$
by Lemma~\ref{belowlaws}(2), valid for any first argument; $q$ need
not be ideal.

(3) By (1) the quantity inside the absolute value is
$Q=C(x,d)+C(y,d)-C(d,x\vee y)-t\,C(y,d)$. By (P2) with $q=d$ and
associativity, $C(x,d)+C(y,d)-C(d,x\vee y)\le C(d,x\wedge y)
=C(x,y\wedge d)\le t\,m(y\wedge d)=t\,C(y,d)$. Thus $Q\le0\le
t\,m(d)-C(x,d)$. For the lower bound, (P2) and (P3) give
\[
 C(d,x\vee y)\le C(d,y+x)=C(d,y)+C(d\ominus y,x)
 \le C(d,y)+t\,m(d\ominus y)=C(d,y)+t\,(m(d)-C(d,y)).
\]
Hence $Q+t\,m(d)-C(x,d)\ge0$.
\end{proof}

\begin{proposition}\label{levelsexist}
Let $x\in\Lambda$. For every $t>0$ there is an ideal class $L_t=
L_t(x)$ maximizing $z\mapsto C(x,z)-t\,m(z)$ over all of
$\Lambda$. Fix one such family $(L_t)_{t>0}$. Then:
\begin{enumerate}
 \item $L_t\le L_s$ for $0<s\le t$, and $m(L_t)=0$ for $t>1$;
 \item $C(x\ominus L_t,z)\le t\,m(z)$ for all $z$;
 \item for every $y\in\Lambda$ the function $t\mapsto C(y,L_t)$ is
 decreasing and
 \[
          C(y,x)=\int_0^1C(y,L_t)\dd t .
 \]
\end{enumerate}
\end{proposition}
\begin{proof}
The set $R=\{(m(z),C(x,z)):z\in\Lambda\}\subset\R^2$ is closed: if
$(m(z_k),C(x,z_k))$ converges, the limit property with $q^{(i)}=x$
gives $y$ realizing the limit. Where $C(x,z)-t\,m(z)\ge M$,
$m(z)\le(m(x)-M)/t$ and $C(x,z)\le m(x)$; so for $M\le0$ this part
of $R$ is compact and nonempty ($z=0$ gives $0$). Let $V$ be the
maximal value and choose $z$ realizing a point of $R$ with value
$V$ and least first coordinate. Then $z\wedge z$ is also a
maximizer: by (P2), $2C(x,z)\le C(x,z\wedge z)+C(x,z\vee z)$,
and $C(x,z\vee z)-t\,m(z\vee z)\le V$ with
$m(z\vee z)=2m(z)-C(z,z)$ and $m(z\wedge z)=C(z,z)$. Combining,
$C(x,z\wedge z)-t\,m(z\wedge z)\ge 2C(x,z)-V-2t\,m(z)=V$. By
minimality $C(z,z)=m(z\wedge z)\ge m(z)$, so $z$ is ideal, and by
Lemma~\ref{belowlaws}(2) every representative of its class is a
maximizer.

(1) Let $a,b$ represent $L_t,L_s$ with $s<t$. Maximality of $b$ at
$a\vee b$ and of $a$ at $a\wedge b$ give
\begin{align*}
 C(x,a\vee b)-s\,(m(a)+m(b)-C(a,b))&\le C(x,b)-s\,m(b),\\
 C(x,a\wedge b)-t\,C(a,b)&\le C(x,a)-t\,m(a).
\end{align*}
Adding and using $C(x,a)+C(x,b)\le C(x,a\wedge b)+C(x,a\vee b)$
gives $(t-s)m(a)\le(t-s)C(a,b)$, so $a\preceq b$. For $t>1$,
comparison with $z=0$ gives $t\,m(L_t)\le C(x,L_t)\le m(L_t)$, so
$m(L_t)=0$.

(2) Maximality at $L_t+z$ and (P3) give
$C(x\ominus L_t,z)=C(x,L_t+z)-C(x,L_t)\le t\,m(z)$.

(3) Monotonicity follows from (1) and Lemma~\ref{belowlaws}(2), so
$g(t)=C(y,L_t)$ is measurable and $0\le g\le m(y)$. Put
$H(t)=C(x\ominus L_t,y\ominus L_t)$, well defined by
Lemma~\ref{levelalg}(1), and
\[
     R(t)=H(t)+t\,g(t)-\int_0^tg,\qquad u(t)=m(L_t)+g(t).
\]
Let $0<s\le t$, $L_s=L_t+D$, and apply Lemma~\ref{levelalg}(3) to
$x\ominus L_t$, $y\ominus L_t$, $D$ (allowed by (2)). The shifted
term is $H(s)$: apply Lemma~\ref{levelalg}(2) in the first
argument, use symmetry of $C$, apply it in the other argument, and
use that $C(x\ominus j,y\ominus j)$ depends only on the class of $j$
(Lemma~\ref{levelalg}(1)). By (P3), $C(y\ominus L_t,D)=g(s)-g(t)$ and
$C(x\ominus L_t,D)=C(x,L_s)-C(x,L_t)\ge s\,m(D)$ (maximality of $L_s$
at $L_t$), with $m(D)=m(L_s)-m(L_t)$. Hence
\[
 |H(t)-H(s)-t(g(s)-g(t))|\le(t-s)\,m(D).
\]
As $g$ decreases, $0\le(t-s)g(s)-\int_s^tg\le(t-s)(g(s)-g(t))$, so
\[
       |R(t)-R(s)|\le(t-s)\,(u(s)-u(t)) .
\]
Bisecting $[s,t]$ $n$ times, as $u$ decreases, the bound holds with
an extra factor $2^{-n}$; so $R$ is constant on $(0,\infty)$. At
$t=2$, $m(L_2)=0$, so $g=0$ on $(1,2]$ and $H(2)=C(x,y)$ by
Lemma~\ref{levelalg}(1); thus $R(2)=C(x,y)-\int_0^1g$. As
$s\downarrow0$, (2) gives $0\le H(s)\le s\,m(y\ominus L_s)\le
s\,m(y)$, and $0\le s\,g(s),\int_0^sg\le s\,m(y)$; so $R(s)\to0$ and
$C(y,x)=C(x,y)=\int_0^1g$.
\end{proof}

\subsection{The law of local orders}\label{orderlaw}
\sectionopening{In this subsection, we define the law of local orders $\rho_x(v)$ from the levels and prove in Theorem~\ref{lawformula} that it determines the pairing $C(x,Z)$ with every ideal class.}
As $\Lambda$ has the limit property, the proof of
Theorem~\ref{conecomplete} applies verbatim and $D(\Lambda)$ is
complete. Let $\Omega,\mu,\operatorname{ord}$ be as in
Theorem~\ref{orderrep} for $D(\Lambda)$, fix $x\in\Lambda$ and levels
$L_t$ as in Proposition~\ref{levelsexist}, and for $v\in\Omega$,
$t>0$ put
\[
 \lambda_x(v,t)=\sup_{s\in\Q,\ s>t}\operatorname{ord}_{L_s}(v),
\]
and let $\rho_x(v)$ be the image of Lebesgue measure on $(0,1]$
under $t\mapsto\lambda_x(v,t)$: a probability measure on
$[0,\infty]$, the \emph{law of local orders} of $x$ at $v$ (a
priori depending on the levels; see the remark after
Theorem~\ref{lawpointwise}).

\begin{theorem}\label{lawformula}
For every $x\in\Lambda$ and ideal class $Z$,
\[
 C(x,Z)=\int_\Omega\int_{[0,\infty]}\min\!\big(e,
 \operatorname{ord}_Z(v)\big)\,\rho_x(v)(\mathrm de)\dd\mu(v).
\]
If $x$ is ideal then, for every $v$, $\rho_x(v)$ is the point mass
at $\operatorname{ord}_{[x]}(v)$.
\end{theorem}
\begin{proof}
If $J\le K$ then $K=J+E$ and
$\operatorname{ord}_K=\operatorname{ord}_J+\operatorname{ord}_E\ge\operatorname{ord}_J$
everywhere.
So $t\mapsto\operatorname{ord}_{L_t}(v)$ decreases and
$\lambda_x(v,t)=\operatorname{ord}_{L_t}(v)$ off its countably many
discontinuities; $\lambda_x$ is jointly measurable as a countable
supremum of products of measurable functions with indicators of
half-lines.

Let $S=\bigcup_{s\in\Q_{>0}}\{\operatorname{ord}_{L_s}>0\}$. Since
$\operatorname{ord}_{L_s}$ is integrable,
$\mu\{\operatorname{ord}_{L_s}>1/n\}<\infty$, so $S$ is
$\sigma$-finite, and $\lambda_x=0$ off $S$. By
Proposition~\ref{levelsexist}(3) with $y$ a representative of $Z$
and Theorem~\ref{orderrep}(2),(3),
\[
 C(x,Z)=\int_0^1\int_\Omega\min(\operatorname{ord}_{L_t},
 \operatorname{ord}_Z)\dd\mu\dd t
 =\int_0^1\int_S\min(\lambda_x(\cdot,t),\operatorname{ord}_Z)\dd\mu\dd t .
\]
For the second equality, fix $t$ off the countable discontinuity
set of the decreasing function
$t\mapsto\int_\Omega\min(\operatorname{ord}_{L_t},\operatorname{ord}_Z)\dd\mu$.
For rationals $s\downarrow t$ the integrands increase to
$\min(\lambda_x(\cdot,t),\operatorname{ord}_Z)$ and are
$\le\min(\operatorname{ord}_{L_t},\operatorname{ord}_Z)$; monotone
convergence and continuity at $t$ give equality. Tonelli's theorem
\cite[252H(b)]{Fremlin25} for the restriction of $\mu$ to
$\mathcal B\cap S$ and Lebesgue measure on $(0,1]$, applied to a
$[0,\infty]$-valued jointly measurable integrand, exchanges the
integrals, and the inner $t$-integral is the integral of
$\min(e,\operatorname{ord}_Z(v))$ against $\rho_x(v)$. Off $S$ both
sides vanish.

If $x$ is ideal and $t<1$, then
$C(x,z)-t\,m(z)\le(1-t)C(x,z)\le(1-t)m(x)$ for all $z$, with
equality at $z=x$, so $[x]$ is a maximizer; any maximizer $L$ has
$C(x,L)-t\,m(L)=(1-t)m(x)$, forcing $C(x,L)=m(L)=m(x)$, so
$L\preceq x$ with equal size and $L=[x]$. For $t>1$, $m(L_t)=0$
gives $L_t=0$. Hence $\lambda_x(v,t)=\operatorname{ord}_{[x]}(v)$
for $t<1$.
\end{proof}

For a pair $x=(A,U)$ from sheaves, $\rho_x(v)$ is a candidate for
the distribution of local orders in Section~\ref{sheaflengths},
$A_F(v,a)$ corresponding to the suitably normalized $\rho$-mass of
$[0,a]$; Theorem~\ref{lawformula} recovers every pairing of $x$
with an ideal class. Laws of sums, meets and joins are identified
in Section~\ref{sumlaws}.

\subsection{Sums and meets of laws}\label{sumlaws}
\sectionopening{In this subsection, we show that sums, meets and joins of pairs correspond to convolution and to the images under minimum and maximum of their laws, first against ideal classes (Theorem~\ref{lawproducts}) and then pointwise almost everywhere (Theorem~\ref{lawpointwise}).}
Keep the notation of Theorem~\ref{lawformula}, fix levels $L_s(x)$,
$L_t(y)$ for $x,y\in\Lambda$, with functions $\lambda_x,\lambda_y$.

\begin{theorem}\label{lawproducts}
For every ideal class $Z$,
\begin{align*}
 C(x+y,Z)&=\int_\Omega\int_0^1\!\!\int_0^1
   \min\big(\lambda_x(v,s)+\lambda_y(v,t),\operatorname{ord}_Z(v)\big)
   \dd s\dd t\dd\mu(v),\\
 C(x\wedge y,Z)&=\int_\Omega\int_0^1\!\!\int_0^1
   \min\big(\lambda_x(v,s),\lambda_y(v,t),\operatorname{ord}_Z(v)\big)
   \dd s\dd t\dd\mu(v),\\
 C(x\vee y,Z)&=\int_\Omega\int_0^1\!\!\int_0^1
   \min\big(\max(\lambda_x(v,s),\lambda_y(v,t)),\operatorname{ord}_Z(v)\big)
   \dd s\dd t\dd\mu(v),\\
 C(x,y)&=\int_\Omega\int_0^1\!\!\int_0^1
   \min\big(\lambda_x(v,s),\lambda_y(v,t)\big)\dd s\dd t\dd\mu(v).
\end{align*}
Thus the convolution $\rho_x(v)*\rho_y(v)$, respectively the image
of $\rho_x(v)\otimes\rho_y(v)$ under the minimum or the maximum,
reproduces every pairing of $x+y$, respectively $x\wedge y$ or
$x\vee y$, with ideal classes.
\end{theorem}
\begin{proof}
Let $z$ represent $Z$. For an ideal class $J$ and all $w$, (P3) and
symmetry give $C(w+J,z)=C(z\ominus J,w)+C(z,J)$, so
Proposition~\ref{levelsexist}(3) applied to $C(z\ominus J,w)$ yields
\[
 C(w+J,z)=\int_0^1C(L_s(w)+J,z)\dd s .
\]
Exchanging roles, $C(x+w,z)=C(z\ominus x,w)+C(z,x)$ gives
$C(x+y,z)=\int_0^1C(x+L_t(y),z)\dd t$; combining, with $w=x$ and
$J=L_t(y)$,
\[
 C(x+y,Z)=\int_0^1\!\!\int_0^1 C(L_s(x)+L_t(y),Z)\dd s\dd t .
\]
For meets, $C(x\wedge y,z)=C(y,x\wedge z)$, Proposition~\ref{levelsexist}(3)
first for $y$ and then for $x$, and associativity give
\[
 C(x\wedge y,Z)=\int_0^1\!\!\int_0^1 C(Z\wedge L_t(y),L_s(x))\dd s\dd t.
\]
Similarly $C(x,y)=\int_0^1\int_0^1 C(L_s(x),L_t(y))\dd s\dd t$.
For joins, associativity of $\vee$ and (P1) applied to
$m((z\vee x)\vee y)=m(z\vee(x\vee y))$ give
\[
 C(z,x\vee y)=C(z\vee x,y)-C(x,y)+C(z,x)
\]
for all $x,y,z$. By Proposition~\ref{levelsexist}(3) in $y$ for the
first two terms, the right side is
$\int_0^1C(z,x\vee L_t(y))\dd t$; the same identity with $x$ and
$L_t(y)$ exchanged gives
$C(x\vee y,Z)=\int_0^1\int_0^1C(L_s(x)\vee L_t(y),Z)\dd s\dd t$.

By Theorem~\ref{orderrep}(1)--(3) the integrands are
$\int_\Omega\Phi(\operatorname{ord}_{L_s(x)},\operatorname{ord}_{L_t(y)},
\operatorname{ord}_Z)\dd\mu$ with $\Phi(a,b,c)=\min(a+b,c)$,
respectively $\min(a,b,c)$ or $\min(\max(a,b),c)$, and
$\Phi(a,b)=\min(a,b)$ for the last formula; all are continuous,
increasing in each argument and bounded by their (integrable)
last argument. (For $\Phi(a,b)=\min(a,b)$ read
$\operatorname{ord}_{L_t(y)}$ for $\operatorname{ord}_Z$ below.) Fix
$t$; then
$F(s)=\int_\Omega\Phi(\operatorname{ord}_{L_s(x)},\operatorname{ord}_{L_t(y)},\operatorname{ord}_Z)\dd\mu$
decreases in $s$. For rationals $r\downarrow s$ the integrands
increase to
$\Phi(\lambda_x(\cdot,s),\operatorname{ord}_{L_t(y)},\operatorname{ord}_Z)$
and are bounded by the integrand of $F(s)$, so by monotone
convergence the integral of the limit is $F(s+)$, which equals
$F(s)$ off a countable set. Let $S_x,S_y$ be the $\sigma$-finite
sets of the proof of Theorem~\ref{lawformula}. For rational
$0<r<t$, $L_t(y)\le L_r(y)$, so $\operatorname{ord}_{L_t(y)}=0$ off
$S_y$; as $\Phi(0,0,c)=0$, all integrands vanish off
$S=S_x\cup S_y$. By Tonelli's theorem \cite[252H(b)]{Fremlin25} on
$S\times(0,1]$,
\[
 \int_0^1F(s)\dd s=\int_\Omega\int_0^1\Phi\big(\lambda_x(v,s),
 \operatorname{ord}_{L_t(y)}(v),\operatorname{ord}_Z(v)\big)\dd s
 \dd\mu(v)=:G(t).
\]
Now $G$ decreases in $t$, and the same argument replaces
$\operatorname{ord}_{L_t(y)}$ by $\lambda_y(\cdot,t)$ for all but
countably many $t$; Tonelli's theorem on $S\times(0,1]^2$, with
jointly measurable integrand, proves all four formulas.
\end{proof}

Theorems~\ref{lawformula} and~\ref{lawproducts} are integrated
statements; they become pointwise by the following uniqueness
lemma.

\begin{lemma}\label{lawunique}
Let $K_0\subset[0,\infty)$ contain $0$ and let $K$ be its closure
in $[0,\infty]$. Let $\rho,\rho'$ be probability measures on
$[0,\infty]$ with $\rho([0,\infty]\setminus K)=\rho'([0,\infty]
\setminus K)=0$ and
\[
 \int\min(e,c)\,\rho(\mathrm de)=\int\min(e,c)\,\rho'(\mathrm de)
 \qquad(c\in K_0).
\]
Then $\rho=\rho'$.
\end{lemma}
\begin{proof}
For finite $c\ge0$ put $\varphi(c)=\int\min(e,c)\,\rho(\mathrm de)=
\int_0^c\rho((u,\infty])\dd u$, which is $1$-Lipschitz, so the two
truncated means agree on $K\cap[0,\infty)$. On each bounded
component of $[0,\infty)\setminus K$ both are affine (no mass
there) with equal endpoint values, hence equal; if $K$ is bounded
both are constant beyond $\max K$. This covers all finite $c$,
since $0\in K$ and $\infty\in K$ forces $K_0$ unbounded. Right
derivatives at $c\ge0$ and right continuity of tails give
$\rho((c,\infty])=\rho'((c,\infty])$; with equal total mass,
$\rho=\rho'$.
\end{proof}

\begin{theorem}\label{lawpointwise}
For $x,y\in\Lambda$ and almost every place $v$,
\[
 \rho_{x+y}(v)=\rho_x(v)*\rho_y(v),\quad
 \rho_{x\wedge y}(v)=\min{}_*\big(\rho_x(v)\otimes\rho_y(v)\big),\quad
 \rho_{x\vee y}(v)=\max{}_*\big(\rho_x(v)\otimes\rho_y(v)\big),
\]
where $\min_*,\max_*$ are the images under $(e,e')\mapsto\min(e,e')$
and $\max(e,e')$, each law formed with any fixed choice of levels.
\end{theorem}
\begin{proof}
We treat sums; meets and joins are identical, using the
corresponding formulas of Theorem~\ref{lawproducts}. Let
$\mathcal Z$ be the countable set of ideal classes generated from
$0$ and $L_r(x),L_r(y),L_r(x+y),L_r(x\wedge y),L_r(x\vee y)$,
$r\in\Q_{>0}$, by finite sums, meets and joins. For $Z\in\mathcal Z$
and $s\in\mathcal B$ apply Theorems~\ref{lawformula}
and~\ref{lawproducts} to $\pi_sZ$, with order
$\one_s\operatorname{ord}_Z$ a.e.\ (Theorem~\ref{orderrep}(4)): both
sides become integrals over $s$ of measurable functions of $v$
bounded by $\operatorname{ord}_Z$, which therefore agree a.e. As
$\mathcal Z$ is countable, for a.e.\ $v$ and all $Z\in\mathcal Z$,
$\operatorname{ord}_Z(v)<\infty$ and
\[
 \int\min(e,\operatorname{ord}_Z(v))\,\rho_{x+y}(v)(\mathrm de)
 =\int\min(e,\operatorname{ord}_Z(v))\,
   (\rho_x(v)*\rho_y(v))(\mathrm de).
\]
Fix such $v$ and $K_0=\{\operatorname{ord}_Z(v):Z\in\mathcal Z\}$.
By Theorem~\ref{orderrep}(1), $\lambda_{x+y}(v,t)$ is a limit of
$\operatorname{ord}_{L_r(x+y)}(v)$ and $\lambda_x(v,s)+\lambda_y(v,t)$
an increasing limit of $\operatorname{ord}_{L_r(x)+L_{r'}(y)}(v)$; so
both laws are concentrated on $\bar K_0$ and Lemma~\ref{lawunique}
applies. For meets and joins use
$\operatorname{ord}_{L_r(x)\wedge L_{r'}(y)}=\min(\operatorname{ord}_{L_r(x)},
\operatorname{ord}_{L_{r'}(y)})$ and the corresponding identity for
the maximum.
\end{proof}

For two choices $L,L'$ of levels, the comparison in the proof of
Proposition~\ref{levelsexist}(1) gives $L'_s\le L_r$ for $s,r\in\Q$,
$s>r>t$; taking suprema and reversing roles, both choices give
the same $\lambda_x(v,t)$ for all $v$ and $t>0$. For each fixed pair the product laws
for sums, meets and joins hold a.e.; see
Section~\ref{sheaflengths} for the length functions $A_F$.

\subsection{Mean order and hidden part}\label{hiddenpart}
\sectionopening{In this subsection, we split the mass $m(x)$ into the mean order $\bar m(x)$ and the hidden part $h(x)$, and prove their additivity and extremal descriptions in Proposition~\ref{hiddenprop}.}
For $x\in\Lambda$ put
\[
 \bar m(x)=\int_\Omega\int e\,\rho_x(v)(\mathrm de)\dd\mu(v),\qquad
 h(x)=m(x)-\bar m(x).
\]

\begin{proposition}\label{hiddenprop}
For $x,y\in\Lambda$:
\begin{enumerate}
 \item $\bar m(x)=\int_0^1m(L_t(x))\dd t$, and $0\le h(x)\le m(x)$;
 \item $\bar m(x+y)=\bar m(x)+\bar m(y)$, $h(x+y)=h(x)+h(y)$,
 $h(x\vee y)=h(x)+h(y)$ and $h(x\wedge y)=0$;
 \item $h(x)=0$ if $x$ is ideal;
 \item $\bar m(x)=\sup_ZC(x,Z)$ and $h(x)=\inf_Ze_*(x,Z)$, over ideal
 classes $Z$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) As in the proof of Theorem~\ref{lawformula},
$\operatorname{ord}_{L_r}\uparrow\lambda_x(\cdot,t)$ for rationals
$r\downarrow t$, so by monotone convergence
$\int_\Omega\lambda_x(\cdot,t)\dd\mu$ is the right limit of the
decreasing function $t\mapsto m(L_t)$, equal to $m(L_t)$ off a
countable set; Tonelli's theorem on $S\times(0,1]$ gives the formula
for $\bar m$. For $0<s\le1$ let $\ell$ represent $L_s$; by
Proposition~\ref{levelsexist}(1),(3),
\[
 m(x)\ge C(\ell,x)=\int_0^1C(\ell,L_t)\dd t\ge\int_s^1m(L_t)\dd t,
\]
as $L_t\le L_s$ for $t\ge s$, so that $C(\ell,L_t)=m(L_t)$. Let
$s\downarrow0$.

(2) By Theorem~\ref{lawpointwise}, for a.e.\ $v$ the mean of
$\rho_{x+y}(v)$ is the sum of the means of $\rho_x(v)$, $\rho_y(v)$;
integrate and use additivity of $m$. For independent $a,b$ with
laws $\rho_x(v),\rho_y(v)$, $\max(a,b)+\min(a,b)=a+b$, so by
Theorem~\ref{lawpointwise} and the last formula of
Theorem~\ref{lawproducts},
$\bar m(x\vee y)=\bar m(x)+\bar m(y)-C(x,y)$ and
$\bar m(x\wedge y)=C(x,y)$. Compare with
$m(x\vee y)=m(x)+m(y)-C(x,y)$ and $m(x\wedge y)=C(x,y)$.

(3) By Theorem~\ref{lawformula}, $\rho_x(v)$ is the point mass at
$\operatorname{ord}_{[x]}(v)$, so $\bar m(x)=\int\operatorname{ord}_{[x]}
\dd\mu=m(x)$.

(4) By Theorem~\ref{lawformula}, $C(x,Z)\le\iint e\,\rho_x(v)(\mathrm
de)\dd\mu=\bar m(x)$. Conversely let $0<s\le1$, $Z=L_s$. For $t>s$
and rationals $r>t$, $\operatorname{ord}_{L_r}\le
\operatorname{ord}_{L_s}$, so $\lambda_x(v,t)\le
\operatorname{ord}_{L_s}(v)$; as $\rho_x(v)$ is the image of Lebesgue
measure under $\lambda_x(v,\cdot)$,
\[
 C(x,L_s)=\int_\Omega\int_0^1\min\big(\lambda_x(v,t),
 \operatorname{ord}_{L_s}(v)\big)\dd t\dd\mu(v)\ge
 \int_\Omega\int_s^1\lambda_x(v,t)\dd t\dd\mu(v),
\]
which tends to $\bar m(x)$ as $s\downarrow0$ by monotone convergence.
The second formula follows from $e_*(x,Z)=m(x)-C(x,Z)$.
\end{proof}

\subsection{Local lengths of sheaves}\label{sheaflengths}
\sectionopening{In this subsection, we attach to each sheaf $F$ its law of local orders and its hidden height $h_F$, prove the length formula of Theorem~\ref{sheaflength}, and derive monotonicity, submodularity and the tail bounds for $L_J$.}
Let $F$ be a sheaf in $b$ coordinates. By
Section~\ref{presentations}, $rF=0\Rightarrow F=0$. If $F\ne0$, then
$x_F=(F,[\bar F])$ is a pair ($F\le[\bar F]$, equal saturations,
$rF>0$). A permutation fixing $F$ fixes $\bar F$, hence $[\bar F]$,
so every support of $F$ supports $[\bar F]$, and the independence
conditions for such pairs are those for the sheaves. View $x_F$ in
$\Lambda^*$ via constant sequences (the places are those of the
ideal cone of $\Lambda^*$), let $\rho_F$ be its law of local orders,
and put
\[
 p_F=rF,\qquad A_F(v,a)=p_F\,\rho_F(v)([0,a]),\qquad R_F=p_F-A_F,
 \qquad h_F=p_F\,h(x_F)+\mathsf h(\bar F),
\]
where $\mathsf h(\bar F)=\mathsf h([\bar F])$. For $F=0$ put
$p_F=A_F=R_F=h_F=0$ and $\rho_0=\delta_0$. Sheaf heights are
nonnegative: by Section~\ref{presentations}, $\mathsf h(P)\ge H(\bar P)\ge0$ and
$\mathsf h([X])=H(X)$; also $\mathsf h(\top)=\mathsf h(\mathcal
I(0))=0$ and $\mathsf h(0)=0$: for the zero sheaf $0_b$ in $b$
coordinates, $0_b\boxtimes0_1$ has rank zero, so equals $0_b$, and
\eqref{sfph} gives $\mathsf h(0_b)=r(0_1)\mathsf h(0_b)+r(0_b)\mathsf
h(0_1)=0$.

For disjointly supported sheaves $F,G$ in $b$ and $c$ coordinates
put
\[
 F\Cap G=(F\boxtimes[\bar G])\cap([\bar F]\boxtimes G),
\]
in $bc$ coordinates. If $G$ is scalar, $F\Cap G=F\cap G^b$, since by
Lemma~\ref{sfsaturated} $F\boxtimes[\bar G]=F\cap[\bar G]^b$,
$[\bar F]\boxtimes G=[\bar F]\cap G^b$, and $F\le[\bar F]$,
$G^b\le[\bar G]^b$.

Monotonicity follows from comparing increments of pairings. The use
of increments and the normalization of laws by rank follow the route
of \emph{constantterm} \cite{CT}, where the corank is carried as mass at
infinite order; the arguments below are given directly from the pair
calculus.

\begin{lemma}\label{incrlaw}
Let $x,x'\in\Lambda^*$ and $c'\ge c\ge0$. Suppose that for all
$z,y\in\Lambda^*$
\begin{equation}\label{incrhyp}
 c'\big(C(z+y,x')-C(z,x')\big)-c\big(C(z+y,x)-C(z,x)\big)
 \le(c'-c)\,m(y).
\end{equation}
Then for almost every $v$ and all $a\ge0$,
$c\,\rho_x(v)([0,a])\le c'\rho_{x'}(v)([0,a])$.
\end{lemma}
\begin{proof}
For $b'\in[0,\infty]$ put $g_x(v,b')=\int\min(e,b')\,\rho_x(v)(\mathrm
de)$, equal to $\int_0^{b'}(1-\rho_x(v)([0,a]))\dd a$ for finite $b'$
and $1$-Lipschitz in $b'$, and put $\varphi(v,a)=c'\rho_{x'}(v)
([0,a])-c\,\rho_x(v)([0,a])$. For ideal classes $Z,Y$,
Theorem~\ref{lawformula} for $Z+Y$ and $Z$,
$\operatorname{ord}_{Z+Y}=\operatorname{ord}_Z+\operatorname{ord}_Y$
and $m(Y)=\int\operatorname{ord}_Y\dd\mu$ turn \eqref{incrhyp} into
$\int\Theta\dd\mu\ge0$, where on the conull set
$\{\operatorname{ord}_Z,\operatorname{ord}_Y<\infty\}$
\[
 \Theta(v)=(c'-c)\operatorname{ord}_Y(v)-c'\Delta_{x'}(v)+c\,
 \Delta_x(v),\qquad
 \Delta_x(v)=g_x(v,\operatorname{ord}_Z(v)+\operatorname{ord}_Y(v))
 -g_x(v,\operatorname{ord}_Z(v)),
\]
and both increments and $\Theta$ are $0$ elsewhere. As
$0\le\Delta_x,\Delta_{x'}\le\operatorname{ord}_Y$,
$|\Theta|\le(|c'-c|+|c|)\operatorname{ord}_Y\in L^1(\mu)$ a.e.
Replacing $Y$ by $K$ with $\operatorname{ord}_K=\one_s\operatorname{ord}_Y$
a.e.\ (Theorem~\ref{orderrep}(4)) gives $\int_s\Theta\dd\mu\ge0$ for
all $s\in\mathcal B$, so $\Theta\ge0$ a.e. Where both orders are
finite,
$\Theta(v)=\int_{\operatorname{ord}_Z(v)}^{\operatorname{ord}_Z(v)+
\operatorname{ord}_Y(v)}\varphi(v,a)\dd a$.

Let $\mathcal Z$ be the countable set of ideal classes generated by
$0$ and $L_s(x),L_s(x')$, $s\in\Q_{>0}$, under finite joins. For
$Z,W\in\mathcal Z$ the algebraic order gives $Y_{Z,W}$ with $Z\vee W=Z+Y_{Z,W}$, and
$\operatorname{ord}_{Z\vee W}=\max(\operatorname{ord}_Z,
\operatorname{ord}_W)$. Applying the preceding paragraph to the
countably many pairs $Z,Y_{Z,W}$: off a null set, all
$\operatorname{ord}_Z(v)$, $Z\in\mathcal Z$, are finite and
\[
 \int_\alpha^\beta\varphi(v,a)\dd a\ge0
\]
for all $\alpha<\beta$ in $Q_v=\{\operatorname{ord}_Z(v):Z\in\mathcal
Z\}$, hence by continuity for finite $\alpha<\beta$ in the closure
$K_v\ni0$ of $Q_v$ in $[0,\infty)$. For rational $0<r<t$,
$\lambda_x(v,t)\le\operatorname{ord}_{L_r(x)}(v)<\infty$, so each
$\lambda_x(v,t)$, $t>0$, is a finite limit of points of $Q_v$, and
$\rho_x(v)$, likewise $\rho_{x'}(v)$, is carried by $K_v$.

Fix such $v$ and $a\ge0$; $\varphi(v,\cdot)$ is right continuous.
\begin{enumerate}
 \item If $a\ge\sup K_v$, both distribution functions equal $1$ at
 $a$ and $\varphi(v,a)=c'-c\ge0$.
 \item If $a\in[\alpha,\beta)$ for a bounded component
 $(\alpha,\beta)$ of the complement of $K_v$, neither law has mass
 in $(\alpha,\beta)$, so $\varphi(v,\cdot)$ is constant on
 $[\alpha,\beta)$ with nonnegative integral over $[\alpha,\beta]$,
 and $\varphi(v,a)\ge0$.
 \item Otherwise $a\in K_v$ is a limit of $\beta_n\in K_v$,
 $\beta_n\downarrow a$, and $\varphi(v,a)=\lim_n(\beta_n-a)^{-1}
 \int_a^{\beta_n}\varphi(v,e)\dd e\ge0$.
\end{enumerate}
\end{proof}

\begin{theorem}\label{sheaflength}
For sheaves $F,G$:
\begin{enumerate}
 \item $A_F(v,\cdot)$ is increasing with values in $[0,p_F]$, and
 \[
 \mathsf h(F)=h_F+\int_\Omega\int_0^\infty R_F(v,a)\dd a\dd\mu(v),
 \qquad h_F\ge\mathsf h(\bar F)\ge0;
 \]
 \item if $F$ is saturated, then $A_F(v,a)=p_F$ for $a\ge0$ and
 $h_F=\mathsf h(F)$; for a divisor $V\ge0$,
 $A_{\mathcal I(V)}(v,a)=\one\{\operatorname{ord}_V(v)\le a\}$ and
 $h_{\mathcal I(V)}=0$;
 \item if $F,G$ have disjoint supports, then $p_{F\boxtimes G}=p_Fp_G$,
 for $F,G\ne0$ and almost every $v$ the law $\rho_{F\boxtimes G}(v)$ is
 the convolution of $\rho_F(v)$ and $\rho_G(v)$, and
 $h_{F\boxtimes G}=p_Gh_F+p_Fh_G$;
 \item if $F,G$ have disjoint supports, then $p_{F\Cap G}=p_Fp_G$,
 for almost every $v$ and all $a$
 $A_{F\Cap G}(v,a)=A_F(v,a)A_G(v,a)$, and
 $h_{F\Cap G}=p_Gh_F+p_Fh_G$;
 \item if $F\le G$ and $\bar F=\bar G$, then for almost every $v$,
 $A_F(v,a)\le A_G(v,a)$ for all $a\ge0$.
\end{enumerate}
\end{theorem}
\begin{proof}
The remaining assertions are trivial if one sheaf is $0$, as $0\boxtimes G=0$
and $0\Cap G=0$ (rank zero) and $\rho_0=\delta_0$; the law clause of
(3) concerns only nonzero sheaves. So assume $F,G\ne0$.

(1) $m(x_F)=(\mathsf h(F)-\mathsf h(\bar F))/p_F=\bar m(x_F)+h(x_F)$
with $h(x_F)\ge0$ (Proposition~\ref{hiddenprop}(1)), and
$\bar m(x_F)=\int\int_0^\infty\rho_F(v)((a,\infty])\dd a\dd\mu$ by
$\int e\,\rho(\mathrm de)=\int_0^\infty\rho((a,\infty])\dd a$.
Multiply by $p_F$.

(2) If $F$ is saturated, $x_F=(F,F)$ has $m(x_F)=0$, so
$C(x_F,x_F)=e_*(x_F,x_F)=0$ and $x_F$ is ideal of size zero; its
class is $0$ (size is strictly increasing), Theorem~\ref{lawformula}
gives $\rho_F(v)=\delta_0$, and $h(x_F)=0$ by
Proposition~\ref{hiddenprop}(3), so $h_F=\mathsf h(F)$. The product
with $\mathcal I(V)$ preserves saturation, so
$\overline{\mathcal I(V)}=\top$ and $x_{\mathcal I(V)}=x_V$, ideal by
Proposition~\ref{divisorideal}; so $\rho$ is the point mass at
$\operatorname{ord}_V$ and $h(x_V)=0$; finally $p=1$ and
$\mathsf h(\top)=0$.

(3), (4) By \eqref{sfph}, $\overline{F\boxtimes G}=\bar F\boxtimes\bar
G$ and $r(F\boxtimes G)=p_Fp_G$. By \eqref{sfproduct},
$(X,0,1)\boxtimes(Y,0,1)=(X\boxtimes Y,0,1)$, so $[\bar
F]\boxtimes[\bar G]=[\bar F\boxtimes\bar G]=[\overline{F\boxtimes
G}]$. The definitions of the operations give
\[
 x_F+x_G=x_{F\boxtimes G},\qquad x_F\vee x_G=x_{F\Cap G},
\]
all entries having the required saturations; in particular
$\overline{F\Cap G}=\bar F\boxtimes\bar G$ and $p_{F\Cap G}=p_Fp_G$.
Theorem~\ref{lawpointwise} gives the convolution for sums and, for
joins, the law of the maximum of independent orders, whose
distribution function is the product; multiply by $p_Fp_G$. For the
hidden parts, Proposition~\ref{hiddenprop}(2) gives
$h(x_F+x_G)=h(x_F\vee x_G)=h(x_F)+h(x_G)$, and \eqref{sfph} gives
$\mathsf h(\bar F\boxtimes\bar G)=p_G\mathsf h(\bar F)+p_F\mathsf
h(\bar G)$. Thus both hidden parts equal
\[
 p_Fp_G\big(h(x_F)+h(x_G)\big)+p_G\mathsf h(\bar F)+p_F\mathsf h(\bar G)
 =p_Gh_F+p_Fh_G .
\]

(5) Put $U=[\bar F]=[\bar G]$. Let $z=(B,V)$, $y=(B',V')$ be pairs
of sheaves on mutually disjoint supports, and move $F,G$ together by
one permutation away from both (preserving the inclusion), keeping
these placements on both sides before passing to the limit. Then
\[
 x_F\ominus z=(F\boxtimes V\cap U\boxtimes B,\;U\boxtimes B),
\]
and $(x_F\ominus z)\wedge y$ has lower entry $(F\boxtimes V\cap
U\boxtimes B)\boxtimes V'+U\boxtimes B\boxtimes B'$ and upper entry
$U\boxtimes B\boxtimes V'$, and likewise for $G$. The independent
product is monotone in each factor (Section~\ref{sfproducts}), so the
lower entry for $F$ lies in that for $G$, with the same upper entry,
whose saturation both have; height decreases under inclusion at equal
rank, so $C(x_F\ominus z,y)\ge C(x_G\ominus z,y)$. Pass to the
$\mathcal U$-limit for elements of $\Lambda^*$. By \eqref{massinc} and
symmetry of $C$,
\begin{equation}\label{incrmono}
 C(z+y,x_F)-C(z,x_F)\ge C(z+y,x_G)-C(z,x_G)\qquad(z,y\in\Lambda^*).
\end{equation}

Lemma~\ref{incrlaw} with $x=x_F$, $x'=x_G$, $c=c'=p_F=p_G$ concludes.
\end{proof}

Saturated subsheaves give a pointwise lower bound, also across
inclusions changing the saturation.

\begin{proposition}\label{satsub}
Let $G\ne0$ be a sheaf and $Z$ a subspace of finite height with
$[Z]\le G$. Put $q=rZ/p_G$. Then $C(x_G,z)\le(1-q)\,m(z)$ for every
$z\in\Lambda^*$, and for every $v$
\[
 \rho_G(v)(\{0\})\ge q,\qquad A_G(v,a)\ge rZ\quad(a\ge0).
\]
\end{proposition}
\begin{proof}
Let $z=(B,V)$ be a pair of sheaves supported off $G$ and $[Z]$, and
$U=[\bar G]$. Then $Z\subset\bar G$, $rB=rV$, and
\[
 C(x_G,z)=\frac{\mathsf h(G\boxtimes V+U\boxtimes B)-\mathsf
 h(U\boxtimes V)}{rU\,rV}.
\]
Put $P=[Z]\boxtimes V$, $Q=U\boxtimes B$. As $P\le G\boxtimes V$ and
$P+Q$, $G\boxtimes V+Q$ both have saturation $\bar G\boxtimes\bar V$
($\bar B=\bar V$, $Z\subset\bar G$), height decreases from the first
to the second, so the numerator is $\le\mathsf h(P+Q)-\mathsf
h(U\boxtimes V)$. By Lemma~\ref{sfsaturated}, $P$ and $Q$ impose
$[Z]$, resp.\ $U$, on the columns and $V$, resp.\ $B$, on the rows;
so $P\cap Q$ imposes $[Z]\cap U=[Z]$ and $V\cap B=B$, i.e.\
$P\cap Q=[Z]\boxtimes B$. Modularity and \eqref{sfph} give
\begin{align*}
 \mathsf h(P+Q)-\mathsf h(U\boxtimes V)
 &=\mathsf h([Z]\boxtimes V)+\mathsf h(U\boxtimes B)
 -\mathsf h([Z]\boxtimes B)-\mathsf h(U\boxtimes V)\\
 &=(rU-rZ)\big(\mathsf h(B)-\mathsf h(V)\big),
\end{align*}
the terms in $\mathsf h(Z)$, $\mathsf h(U)$ cancelling by $rB=rV$.
Divide by $rU\,rV$ and use $m(z)=(\mathsf h(B)-\mathsf h(V))/rV$; for
elements of $\Lambda^*$ pass to the $\mathcal U$-limit.

For $t>1-q$, $C(x_G,z)-t\,m(z)\le(1-q-t)m(z)\le0$ for all $z$, with
value $0$ at $z=0$; so $L_t$ has size zero, $L_t=0$, and
$\operatorname{ord}_{L_t}=0$ everywhere. Indeed
$\operatorname{ord}_0=2\operatorname{ord}_0$ takes only the values
$0,\infty$, and $\{\operatorname{ord}_0=\infty\}$ is open (continuity)
and null ($\int\operatorname{ord}_0\dd\mu=0$), hence empty, as
nonempty open sets have positive measure
(Propositions~\ref{nullmeagre} and~\ref{pointspace}). Hence
$\lambda_{x_G}(v,t)=0$ for $t>1-q$ and all $v$, so
$\rho_G(v)(\{0\})\ge q$. Multiply by $p_G$.
\end{proof}

In particular, for $C$ saturated and any sheaf $X$,
$A_{X+C}(v,a)\ge rC$ for all $v$ and $a\ge0$, since $C\le X+C$ (sheaf
sum, before saturation).

$A_0=0$. For $F\ne0$, $A_F$ is jointly measurable: it equals $p_F$
off the $\sigma$-finite set $S$ of the proof of
Theorem~\ref{lawformula}, and on $S$ it is
$p_F\,|\{t:\lambda_{x_F}(v,t)\le a\}|$, measurable by Tonelli's
theorem. For measurable $J\ge0$ on $\Omega$ with
$d=\int J\dd\mu<\infty$ put
\[
 L_J(F)=\int_\Omega\int_0^{J(v)}A_F(v,a)\dd a\dd\mu(v).
\]
As $0\le A_F\le p_F$, $|L_J(F)-L_{J'}(F)|\le p_F\int|J-J'|\dd\mu$. For a nonnegative
$L^1$ class we always choose a nonnegative representative.

\begin{proposition}\label{monoall}
If $F\le G$ are sheaves on the same coordinates, then for almost every
$v$, $A_F(v,a)\le A_G(v,a)$ for all $a\ge0$. Hence
$L_J(F)\le L_J(G)$ for every measurable $J\ge0$ of finite mass.
\end{proposition}
\begin{proof}
Assume $F\ne0$. Put $M=[\bar F]$, $H=G\cap M$. Then $F\le H\le M$, so
$\bar H=\bar F$ (as $P\le[Z]\Leftrightarrow\bar P\subset Z$),
$x_H=(H,M)$, and $A_F\le A_H$ a.e.\ by Theorem~\ref{sheaflength}(5).
To compare $H$ with $G$, put $U=[\bar G]\ge M$, $c=p_H=rM$,
$c'=p_G=rU$; we verify \eqref{incrhyp} for $x=x_H$, $x'=x_G$, and
Lemma~\ref{incrlaw} gives $A_H\le A_G$ a.e.

Let $z=(B,V)$ and $y=(B',V')$ be pairs of sheaves on mutually
disjoint supports off those of $G$ and $F$, which support $M$. By \eqref{massinc} the increments in
\eqref{incrhyp} are $C(x_G\ominus z,y)$ and $C(x_H\ominus z,y)$. Here
$x_G\ominus z=(A_1,U_1)$ with $A_1=G\boxtimes V\cap U\boxtimes B$ and
$U_1=U\boxtimes B$, and $(x_G\ominus z)\wedge y=(E_G,U_1\boxtimes V')$
with $E_G=A_1\boxtimes V'+Q$, $Q=U_1\boxtimes B'$. Let $\omega$ be the
saturated sheaf imposing $M$ on the coordinates coming from $G$ in
each product space involved (in a larger product, the product of the
smaller one with the top sheaf of the new factor), so
$(A_1\cap\omega)\boxtimes V'\le\omega$. By Lemma~\ref{sfsaturated},
$M\boxtimes S=U\boxtimes S\cap\omega$ for every disjointly supported
$S$ (both sides impose $M$ on the columns and $S$ on the rows); with
distributivity of the independent product over intersection,
\[
 x_H\ominus z=(A_1\cap\omega,\,U_1\cap\omega),\qquad
 (x_H\ominus z)\wedge y=(E_H,\,U_1\boxtimes V'\cap\omega),
\]
with $E_H=(A_1\cap\omega)\boxtimes V'+Q\cap\omega$: indeed
$H\boxtimes V=G\boxtimes V\cap M\boxtimes V$ and $M\boxtimes B=
U\boxtimes B\cap\omega\le M\boxtimes V$, so the lower entry
$H\boxtimes V\cap M\boxtimes B$ of $x_H\ominus z$ is $G\boxtimes
V\cap U\boxtimes B\cap\omega$; the same identity for $B',V'$ gives
the meet with $y$.

Multiply \eqref{incrhyp} by $rB\,rV'$ ($rB=rV$, $rB'=rV'$). Then
$c'C(x_G\ominus z,y)\,rB\,rV'=\mathsf h(E_G)-\mathsf h(U_1\boxtimes
V')$, similarly for $H$, and \eqref{sfph} gives for the upper terms
\[
 \mathsf h(U_1\boxtimes V')-\mathsf h(U_1\boxtimes V'\cap\omega)
 +(c'-c)\,rB\big(\mathsf h(B')-\mathsf h(V')\big)
 =\mathsf h(Q)-\mathsf h(Q\cap\omega).
\]
Indeed $U_1\boxtimes V'\cap\omega=(M\boxtimes B)\boxtimes V'$ and
$Q\cap\omega=(M\boxtimes B)\boxtimes B'$, and both differences equal
$rV'\big(\mathsf h(U\boxtimes B)-\mathsf h(M\boxtimes B)\big)$ plus
$(c'-c)rB\,\mathsf h(V')$, resp.\ $(c'-c)rB\,\mathsf h(B')$. As
$m(y)\,rV'=\mathsf h(B')-\mathsf h(V')$, \eqref{incrhyp} becomes
\[
 \mathsf h(E_G)-\mathsf h(E_H)\le\mathsf h(Q)-\mathsf h(Q\cap\omega).
\]

Now $E_H\le E_G\cap\omega$, both with saturation
$\bar U_1\boxtimes\bar V'\cap\bar\omega$ (for $E_H$ that of the upper
entry of a pair; for $E_G\cap\omega$ it lies between that of $E_H$
and $\bar E_G\cap\bar\omega$); as height decreases under inclusion at
equal rank, $\mathsf h(E_H)\ge\mathsf
h(E_G\cap\omega)$. By modularity $\mathsf h(P)-\mathsf
h(P\cap\omega)=\mathsf h(P+\omega)-\mathsf h(\omega)$ for all $P$.
As $Q\le E_G$ with the same saturation $\bar U_1\boxtimes\bar V'$,
$Q+\omega\le E_G+\omega$ at equal saturation, so $\mathsf
h(E_G+\omega)\le\mathsf h(Q+\omega)$. Combining,
\[
 \mathsf h(E_G)-\mathsf h(E_H)\le\mathsf h(E_G)-\mathsf
 h(E_G\cap\omega)=\mathsf h(E_G+\omega)-\mathsf h(\omega)\le
 \mathsf h(Q)-\mathsf h(Q\cap\omega).
\]
Pass to the $\mathcal U$-limit for elements of $\Lambda^*$; the last
assertion follows by integrating over $0<a\le J(v)$.
\end{proof}

\begin{proposition}\label{hiddenmono}
Let $G\le F$ be sheaves with $rG=rF$. Then $h_G\ge h_F$. Hence for
every measurable $J\ge0$ of finite mass
\[
 0\le L_J(F)-L_J(G)\le\mathsf h(G)-\mathsf h(F).
\]
\end{proposition}
\begin{proof}
Assume $G\ne0$, so $p=p_F=p_G>0$. As $G\le F$, the saturation $\bar G+\bar F$
of $G+F$ has rank $rF$, so $\bar G\subset\bar F$ by strict monotonicity
of rank on subspaces, and
$\bar G=\bar F$ as $rG=rF$. Put $U=[\bar F]$, so $x_G=(G,U)$,
$x_F=(F,U)$. For a pair of sheaves $z=(B,V)$ supported off $F,G$,
\[
 e_*(x_G,z)=\frac{\mathsf h(G\boxtimes V\cap U\boxtimes B)-\mathsf
 h(U\boxtimes B)}{p\,rB},
\]
and likewise for $F$. The lower entry for $G$ lies in that for $F$,
both with the saturation of $U\boxtimes B$, so
$e_*(x_G,z)\ge e_*(x_F,z)$; this passes to $\Lambda^*$, and
Proposition~\ref{hiddenprop}(4) gives $h(x_G)\ge h(x_F)$, i.e.\
$h_G\ge h_F$.

For the inequality, Theorem~\ref{sheaflength}(5) gives $0\le A_F-A_G=R_G-R_F$,
so $L_J(F)-L_J(G)\le\iint(R_G-R_F)$. By Theorem~\ref{sheaflength}(1)
this equals $\mathsf h(G)-\mathsf h(F)-(h_G-h_F)\le\mathsf h(G)-\mathsf
h(F)$.
\end{proof}

\begin{proposition}\label{lengthagree}
Let $F$ be a sheaf in $b$ coordinates and $V\ge0$ a divisor. Then
\[
 \mathsf h(F\cap\mathcal I(V)^b)-\mathsf h(F)
 =\int_\Omega\int_0^{\operatorname{ord}_V(v)}A_F(v,a)\dd a\dd\mu(v).
\]
Thus the length of Section~\ref{lengthvan} for the divisor $J=V$
equals $L_J(F)$ for the function $J=\operatorname{ord}_V$, of
integral $\deg V$.
\end{proposition}
\begin{proof}
For $F=0$ both sides vanish. Otherwise, $\boxtimes\,\mathcal I(V)$
adds $V$ to every input divisor (remarks after
Lemma~\ref{sfsaturated}); with $\top=\mathcal I(0)$,
$F\boxtimes\top=F$ and $[\bar F]\boxtimes\top=[\bar F]$; and by the
identity presentation of Section~\ref{sfproducts}, $[\bar
F]\boxtimes\mathcal I(V)=[\bar F]\cap\mathcal I(V)^b$. As
$F\le[\bar F]$, the definition of $\vee$ gives
\[
 x_F\vee x_V=(F\cap\mathcal I(V)^b,[\bar F]).
\]
By \eqref{massbasic}, $m(x_F\vee x_V)=m(x_F)+m(x_V)-C(x_F,x_V)$.
Multiply by $p_F=r[\bar F]$ and cancel $\mathsf h(\bar F)$:
\[
 \mathsf h(F\cap\mathcal I(V)^b)-\mathsf h(F)=p_F\big(\deg V-
 C(x_F,x_V)\big).
\]
We have $\deg V=\int\operatorname{ord}_V\dd\mu$ by Proposition~\ref{divisorideal}, and, by Theorem~\ref{lawformula},
$C(x_F,x_V)=\int g_F(v,\operatorname{ord}_V(v))\dd\mu(v)$ with
$g_F=g_{x_F}$ as in the proof of Lemma~\ref{incrlaw}; both integrals
are finite, $\operatorname{ord}_V<\infty$ a.e., and
$b'-g_F(v,b')=\int_0^{b'}\rho_F(v)([0,a])\dd a$ for finite $b'$.
\end{proof}

\proofstep{Submodularity and images}
Integrated comparisons of laws follow from comparisons of the
pairings themselves rather than of their increments.

\begin{lemma}\label{intlaw}
Let $x_1,\dots,x_n\in\Lambda^*$ and let $c_1,\dots,c_n$ be real
numbers with $\kappa=\sum_ic_i\ge0$. Suppose that
\[
 \sum_ic_i\big(m(z)-C(x_i,z)\big)\ge0\qquad(z\in\Lambda^*).
\]
Then for almost every $v$ and all $a\ge0$,
$\sum_ic_i\int_0^a\rho_{x_i}(v)([0,e])\dd e\ge0$.
\end{lemma}
\begin{proof}
For finite $t\ge0$ put $\Gamma_x(v,t)=\int_0^t\rho_x(v)([0,e])\dd e$,
so $t-\Gamma_x(v,t)=g_x(v,t)$ ($g_x$ as in the proof of
Lemma~\ref{incrlaw}), and $\Psi(v,t)=\sum_ic_i\Gamma_{x_i}(v,t)$,
continuous in $t$ with $\Psi(v,0)=0$. For an ideal class $Z$,
$\operatorname{ord}_Z<\infty$ a.e.; set
$\Psi(v,\operatorname{ord}_Z(v))=0$ where $\operatorname{ord}_Z=\infty$.
Elsewhere $|\Psi(v,\operatorname{ord}_Z(v))|\le(\sum_i|c_i|)\operatorname{ord}_Z(v)$,
so it is integrable. By Theorem~\ref{lawformula} and
$m(Z)=\int\operatorname{ord}_Z\dd\mu$ the hypothesis says
$\int\Psi(v,\operatorname{ord}_Z(v))\dd\mu\ge0$; replacing $Z$ by $K$
with $\operatorname{ord}_K=\one_s\operatorname{ord}_Z$
(Theorem~\ref{orderrep}(4)) gives $\int_s\Psi(v,\operatorname{ord}_Z(v))\dd\mu\ge0$
for every $s\in\mathcal B$, so $\Psi(v,\operatorname{ord}_Z(v))\ge0$ a.e.

Let $\mathcal Z=\{0\}\cup\{L_s(x_i):s\in\Q_{>0}\}$. Off a null set all
$\operatorname{ord}_Z(v)$, $Z\in\mathcal Z$, are finite and
$\Psi(v,\cdot)\ge0$ on the set $Q_v$ of these values, hence by
continuity on the closure $K_v\ni0$ of $Q_v$ in $[0,\infty)$. As in
the proof of Lemma~\ref{incrlaw}, every $\rho_{x_i}(v)$ is carried by
$K_v$. Fix $a\ge0$, $a\notin K_v$. As $K_v$ is closed and contains
$0$:
\begin{enumerate}
 \item either $a\in(\alpha,\beta)$, a bounded component of the
 complement with $\alpha,\beta\in K_v$; no $\rho_{x_i}(v)$ has mass
 there, so $\Psi(v,\cdot)$ is affine on $[\alpha,\beta]$ and
 nonnegative at both ends;
 \item or $K_v$ is bounded and $a>\beta=\max K_v$; then
 $\rho_{x_i}(v)([0,e])=1$ for $e\ge\beta$, so
 $\Psi(v,a)=\Psi(v,\beta)+\kappa(a-\beta)\ge0$.
\end{enumerate}
\end{proof}

For a sheaf $P$ and $z\in\Lambda^*$ put $\Phi_P(z)=p_P\big(m(z)-
C(x_P,z)\big)$, $\Phi_0=0$; for an ideal class $Z$ the proof of
Proposition~\ref{lengthagree} gives $\Phi_P(Z)=\int\int_0^{
\operatorname{ord}_Z(v)}A_P(v,a)\dd a\dd\mu(v)$. Let $F\times F'$ be the
sheaf of pairs with coordinates in $F$ and $F'$; in the subgroup
realization of Section~\ref{presentations} it is
$\iota_1F+\iota_2F'$, with coordinate inclusions $\iota_1,\iota_2$
and projections $\pi_1,\pi_2$.

\begin{proposition}\label{submodlaw}
Let $F\le G$ and $H$ be sheaves in $b$ coordinates, and let $g$ be an
integer matrix with $b$ columns, and $F',H'$ sheaves in any numbers
of coordinates. For almost every $v$ and all $a\ge0$:
\begin{enumerate}
 \item $\int_0^a(A_{G+H}-A_{F+H})(v,e)\dd e\le\int_0^a(A_G-A_F)(v,e)
 \dd e$;
 \item $\int_0^a(A_{gG}-A_{gF})(v,e)\dd e\le\int_0^a(A_G-A_F)(v,e)
 \dd e$;
 \item $A_{F'\times H'}(v,a)=A_{F'}(v,a)+A_{H'}(v,a)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $z=(B,V)$ be a pair of sheaves; as in the proof of
Theorem~\ref{sheaflength}(5), move the sheaves involved by one site
permutation off the supports of $B,V$. For $P$ in $b$ coordinates
put $N(P)=\mathsf h(P\boxtimes V+\top\boxtimes B)$, $\top=[W^b]$. We first
show that
\begin{equation}\label{Nformula}
 N(P)=\mathsf h(\top\boxtimes B)-rV\,\Phi_P(z).
\end{equation}
For $P=0$ this holds as $0\boxtimes V=0$. Otherwise put $M=[\bar P]$.
By Lemma~\ref{sfsaturated}, $M\boxtimes V\cap\top\boxtimes B$ imposes
$M$ on the columns and $V\cap B=B$ on the rows, so equals
$M\boxtimes B$; as $P\boxtimes V+M\boxtimes B\le M\boxtimes V$, its
intersection with $\top\boxtimes B$ is also $M\boxtimes B$, and
modularity gives
\[
 N(P)=\mathsf h(P\boxtimes V+M\boxtimes B)+\mathsf h(\top\boxtimes
 B)-\mathsf h(M\boxtimes B).
\]
Here $x_P\wedge z=(P\boxtimes V+M\boxtimes B,M\boxtimes V)$, so
$\mathsf h(P\boxtimes V+M\boxtimes B)=\mathsf h(M\boxtimes V)+p_P\,
rV\,C(x_P,z)$. By \eqref{sfph}, $\mathsf h(M\boxtimes V)-\mathsf
h(M\boxtimes B)=p_P(\mathsf h(V)-\mathsf h(B))=-p_P\,rV\,m(z)$. This
proves \eqref{Nformula}.

For $F\le G$, $F\boxtimes V+\top\boxtimes B$ and $G\boxtimes
V+\top\boxtimes B$ both have the saturation $W^b\boxtimes\bar V$ of
$\top\boxtimes B$, so the excess of Section~\ref{presentations} is
\[
 \delta(G\boxtimes V,F\boxtimes V+\top\boxtimes B)=\big(0,\ N(F)-N(G)\big)=\big(0,\ rV(\Phi_G(z)-\Phi_F(z))\big).
\]

(1) The product preserves sums in one argument, so
\[
 \delta\big((G+H)\boxtimes V,(F+H)\boxtimes V+\top\boxtimes B\big)
 =\delta\big(G\boxtimes V,F\boxtimes V+H\boxtimes V+\top\boxtimes
 B\big)\le\delta\big(G\boxtimes V,F\boxtimes V+\top\boxtimes B\big),
\]
as $\delta$ decreases in its second argument; all first components
vanish, so $\Phi_{G+H}-\Phi_{F+H}\le\Phi_G-\Phi_F$ at $z$.

(2) Let $\tilde g$ apply $g$ to the columns. As the product commutes
with integer images, $\tilde g(P\boxtimes V)=gP\boxtimes V$ and
$\tilde g(\top_b\boxtimes B)=g\top_b\boxtimes B$; images contract the
excess, and $g\top_b\le\top_c$ ($\top_b=[W^b]$), so
\[
 \delta\big(gG\boxtimes V,gF\boxtimes V+\top_c\boxtimes B\big)
 \le\delta\big(gG\boxtimes V,gF\boxtimes V+g\top_b\boxtimes B\big)
 \le\delta\big(G\boxtimes V,F\boxtimes V+\top_b\boxtimes B\big).
\]
For the first components set $A=G\boxtimes V$,
$C=F\boxtimes V+\top_b\boxtimes B$. As $\bar B=\bar V$,
\[
 \bar A=\bar G\boxtimes\bar V
       \ \subseteq\ W^b\boxtimes\bar V=\bar C .
\]
The first component of the excess measures the rank gained by
adjoining the first argument to the second, so what is needed is
$\overline{A+C}=\bar C$. Saturation respects sums and integer images,
so $\overline{\tilde g A+\tilde g C}=\overline{\tilde g C}$, and this
persists on enlarging the second argument to
$gF\boxtimes V+\top_c\boxtimes B$. Thus all three first components
vanish; comparing second components and dividing by $rV>0$ gives
$\Phi_{gG}-\Phi_{gF}\le\Phi_G-\Phi_F$ at $z$. (In general $\bar A$ can
be strictly smaller than $\bar C$, e.g.\ $b>0$, $G=F=0$, $B=V$ the
full sheaf.)

Passing to the $\mathcal U$-limit, (1) and (2) hold for
$z\in\Lambda^*$. Apply Lemma~\ref{intlaw} to
$x_G,x_F,x_{F+H},x_{G+H}$ with coefficients $p_G,-p_F,p_{F+H},
-p_{G+H}$, resp.\ to $x_G,x_F,x_{gF},x_{gG}$ with $p_G,-p_F,p_{gF},
-p_{gG}$, omitting zero sheaves. Then $\kappa\ge0$: in the first case
$rG-rF\ge r(G+H)-r(F+H)$ by modularity of rank and $F\le
G\cap(F+H)$; in the second $\kappa=r(G\cap\ker g)-r(F\cap\ker g)$ by the
rank part of \eqref{sheaffibre} with $Q=0$. As
$p_P\rho_P(v)([0,e])=A_P(v,e)$, this proves (1) and (2).

(3) $F=0$ in (2) gives $\int_0^aA_{gG}\le\int_0^aA_G$ for all $G,g$;
applied to $\iota_1$ and $\pi_1$, with $\pi_1\iota_1F'=F'$, it shows
that $\iota_1F'$ and $F'$ have the same integrals, likewise
$\iota_2H'$ and $H'$. By (1) with $0\le\iota_1F'$ and $\iota_2H'$ in
place of $F\le G$ and $H$,
$\int_0^aA_{F'\times H'}\le\int_0^a(A_{F'}+A_{H'})$; by (2) with
$\iota_1F'\le F'\times H'$ and $g=\pi_2$ (images $0$ and $H'$),
$\int_0^aA_{H'}\le\int_0^a(A_{F'\times H'}-A_{F'})$. So the integrals
over $[0,a]$ agree for all $a$, a.e.; as $A_P(v,\cdot)$ is increasing
and right continuous, it is the right derivative of its integral,
and (3) follows.
\end{proof}

\begin{corollary}\label{lengthall}
Let $J\ge0$ be measurable with $\int J\dd\mu<\infty$. For sheaves
$F,G$ in $b$ coordinates, an integer matrix $g$ and a sheaf $H'$,
\[
 L_J(F+G)+L_J(F\cap G)\le L_J(F)+L_J(G),\qquad
 L_J(F\times H')=L_J(F)+L_J(H'),
\]
and $L_J(gG)-L_J(gF)\le L_J(G)-L_J(F)$ if $F\le G$. In particular
\eqref{lengthfi}--\eqref{lengthfiii} hold for $L_J$, where
$F^a=F\times\cdots\times F$ is the coordinate power.
\end{corollary}
\begin{proof}
Take $a=J(v)$ in Proposition~\ref{submodlaw} and integrate; for the
first inequality use (1) with $F\cap G\le F$ and $H=G$. Subadditivity
follows as $L_J\ge0$, the power law by induction from
$F^a=F\times F^{a-1}$, and \eqref{lengthfi}, \eqref{lengthfiii} from
Theorem~\ref{sheaflength}(1) and Proposition~\ref{hiddenmono}.
\end{proof}

\proofstep{Upper tails under restriction}
The proof of Lemma~\ref{incrlaw} applies verbatim to finite signed
combinations: if $x_1,\dots,x_n\in\Lambda^*$ and real $c_i$ with
$\kappa=\sum_ic_i\ge0$ satisfy $\sum_ic_i(C(z+y,x_i)-C(z,x_i))\le
\kappa\,m(y)$ for all $z,y\in\Lambda^*$, then $\sum_ic_i\rho_{x_i}(v)
([0,a])\ge0$ for a.e.\ $v$ and all $a\ge0$. Here $\mathcal Z$ is
generated under finite joins by $0$ and all $L_s(x_i)$,
$s\in\Q_{>0}$; $\Theta=\kappa\operatorname{ord}_Y-\sum_i c_i\Delta_{x_i}$
where both orders are finite, with increments and $\Theta$ extended
by zero; as $0\le\Delta_{x_i}\le\operatorname{ord}_Y$, the integrable
majorant is $(|\kappa|+\sum_i|c_i|)\operatorname{ord}_Y$; on the
common conull set for the countably many pairs of orders used,
$\Theta$ is the integral of $\varphi=\sum_i c_i\rho_{x_i}(v)([0,\cdot])$
over $[\operatorname{ord}_Z(v),\operatorname{ord}_Z(v)+
\operatorname{ord}_Y(v)]$; and $\varphi=\kappa\ge0$ beyond $\sup K_v$.

For arbitrary sheaves $P,Q$ in $b$ coordinates and a pair of sheaves
$y=(B',V')$ off their supports put
\[
 c(P,Q)(y)=\frac{\mathsf h(P\boxtimes V'+Q\boxtimes B')-\mathsf
 h((P+Q)\boxtimes V')}{rV'}.
\]
In the next paragraph write $B,V$ for $B',V'$. If $P\le Q$,
$\bar P=\bar Q$ and $rQ>0$, then $c(P,Q)(y)=rQ\,C((P,Q),y)$ by the
definition of $\wedge$; if $rQ=0$ and $P\le Q$, then $P=Q=0$ and the
defining difference vanishes without normalizing the pair. By
modularity:
\begin{enumerate}
 \item $c(P,Q)=c(P\cap Q,Q)$ and $c(P,P+Q)=c(P,Q)$;
 \item if $P\le Q\le Q'$, then $c(P,Q)\le c(P,Q')$;
 \item if $Q\le Q'$, then $c(P,Q)\le c(P,Q')$.
\end{enumerate}
For (1): the product preserves sums and intersections in one
argument, so $(P+Q)\boxtimes V=P\boxtimes V+Q\boxtimes V$, $P\boxtimes
V\cap Q\boxtimes V=(P\cap Q)\boxtimes V$, and $Q\boxtimes B\le
Q\boxtimes V$. With $A=P\boxtimes V+Q\boxtimes B$, modularity gives
$\mathsf h(A)-\mathsf h(A+Q\boxtimes V)=\mathsf h(A\cap Q\boxtimes
V)-\mathsf h(Q\boxtimes V)$, and by the modular law $A\cap Q\boxtimes
V=Q\boxtimes B+(P\cap Q)\boxtimes V$; this is the first identity. The
second holds as $P\boxtimes B\le P\boxtimes V$. For (2), modularity and
\eqref{sfph} give
\[
 rV\,c(P,Q)(y)=rQ\,rV\,m(y)-\big(\mathsf h(P\boxtimes V\cap Q\boxtimes
 B)-\mathsf h(P\boxtimes V)\big).
\]
Here $P\boxtimes B\le P\boxtimes V\cap Q\boxtimes B\le P\boxtimes V$,
both ends with saturation $\bar P\boxtimes\bar V$ ($\bar B=\bar V$);
so for $Q\ge P$ the middle term has this saturation and increases
with $Q$. As height does not increase under inclusion at equal rank,
the bracket decreases in $Q$, while $rQ\,m(y)$ increases ($m(y)\ge0$).
For (3): $c(P,Q)=c(P,P+Q)\le c(P,P+Q')=c(P,Q')$ by (1),(2).

\begin{proposition}\label{tailrestrict}
Let $G$ be a sheaf, $X\subset\bar G$ of finite height, and
$H=G\cap[X]$. Then for almost every $v$ and all $a\ge0$,
\[
 0\le A_G(v,a)-A_H(v,a)\le rG-rX .
\]
Hence for every measurable $J\ge0$ with $d=\int J\dd\mu<\infty$,
$L_J$ satisfies \eqref{lengthfiv}, and so all of
\eqref{lengthfi}--\eqref{lengthfiv}.
\end{proposition}
\begin{proof}
The lower bound is Proposition~\ref{monoall}. For the upper bound
assume $X\ne0$, so $G,H\ne0$, $\bar H=\bar G\cap X=X$ (saturation
preserves the operations) and $p_H=rX$. Put $U=[\bar G]$, $M=[X]$, so
$x_G=(G,U)$, $x_H=(H,M)$. Let $z=(B,V)$, $y=(B',V')$ be pairs of
sheaves on mutually disjoint supports, and move $G$ (with $U,M,H$) by
one permutation off the supports of $B,V,B',V'$, as in the proof of
Theorem~\ref{sheaflength}(5). By \eqref{massinc}, symmetry of $C$ and
$r(U\boxtimes B)=p_G\,rV$,
\[
 p_G\big(C(z+y,x_G)-C(z,x_G)\big)=\frac{c(G\boxtimes V\cap U\boxtimes
 B,\,U\boxtimes B)(y)}{rV}=\frac{c(G\boxtimes V,U\boxtimes B)(y)}{rV},
\]
using (1). Likewise, as $H\boxtimes V\cap M\boxtimes B=G\boxtimes
V\cap M\boxtimes V\cap M\boxtimes B=G\boxtimes V\cap M\boxtimes B$,
\[
 p_H\big(C(z+y,x_H)-C(z,x_H)\big)=\frac{c(G\boxtimes V,M\boxtimes
 B)(y)}{rV}.
\]
As $M\boxtimes B\le U\boxtimes B$, (3) shows that the increment for
$H$ is at most that for $G$; pass to the $\mathcal U$-limit in $z,y$.
The pair $x_\top=([W],[W])$ of the saturated scalar sheaf $[W]$ has
$m(x_\top)=0$, so $C(\cdot,x_\top)=0$ by \eqref{massbasic}, and law
$\delta_0$ by Theorem~\ref{sheaflength}(2). The signed form of
Lemma~\ref{incrlaw} for $x_H,x_\top,x_G$ with coefficients
$p_H,p_G-p_H,-p_G$ ($\kappa=0$) gives $A_H+(p_G-p_H)-A_G\ge0$.

For \eqref{lengthfiv} (with $F$ for $G$), integrate $A_F-
A_{F\cap[X]}\le rF-rX$ over $0<a\le J(v)$ and over $v$; the other
three properties hold by Theorem~\ref{sheaflength}(1),
Corollary~\ref{lengthall} and Proposition~\ref{hiddenmono}.
\end{proof}

Hence Proposition~\ref{vancriterion} and the paragraph on combining
profiles apply to every measurable profile $J$ of finite mass with
approximants \eqref{vanapprox}.

\begin{corollary}\label{driftlip}
Let $C$ be a sheaf, and $X,X'$ subspaces of finite height in the same
coordinates as $C$. Put $D_v(X,a)=A_{[X]+C}(v,a)-rC$. Then for almost
every $v$ and all $a\ge0$,
\[
 \Big|\int_0^a\big(D_v(X,e)-D_v(X',e)\big)\dd e\Big|\le
 a\,\big(r(X+X')-r(X\cap X')\big).
\]
\end{corollary}
\begin{proof}
Put $X_\cap=X\cap X'$, $X_+=X+X'$. Then $[X_\cap]\le[X],[X']\le[X_+]$,
so by Proposition~\ref{monoall},
$D_v(X_\cap,\cdot)\le D_v(X,\cdot),D_v(X',\cdot)\le D_v(X_+,\cdot)$
almost everywhere. By Proposition~\ref{submodlaw}(1) with $H=C$ and
Theorem~\ref{sheaflength}(2),
\[
 \int_0^a\big(D_v(X_+,e)-D_v(X_\cap,e)\big)\dd e\le\int_0^a
 \big(A_{[X_+]}-A_{[X_\cap]}\big)\dd e=a\,\big(rX_+-rX_\cap\big).
\]
Both differences in question lie, up to sign, between $0$ and this
integral.
\end{proof}

\proofstep{Comparisons at every place}
The integrated laws are continuous, which removes the exceptional
sets above.

\begin{lemma}\label{lawcont}
For a sheaf $P$ put $\Theta_P(v,a)=\int_0^aA_P(v,e)\dd e$. Then
$\Theta_P$ is continuous on $\Omega\times[0,\infty)$. For finitely many
depths $a_j$, if a finite linear combination of values
$\Theta_{P_i}(v,a_j)$ and a constant is $\ge0$ for a.e.\ $v$, then it
is $\ge0$ for all $v$. Consequently the pointwise
inequalities of Propositions~\ref{monoall}, \ref{submodlaw}(3)
and~\ref{tailrestrict} and of Theorem~\ref{sheaflength}(5) hold for
the functions $A$ at every place. Proposition~\ref{submodlaw}(1),(2)
and Corollary~\ref{driftlip} hold at every place in their integrated
form.
\end{lemma}
\begin{proof}
We may assume $P\ne0$. By the definition in Section~\ref{orderlaw},
\[
 \Theta_P(v,a)=p_P\Big(a-\int_0^1\min\big(\lambda(v,t),a\big)\dd
 t\Big),\qquad\lambda(v,t)=\sup_{s\in\Q,\ s>t}\operatorname{ord}_{L_s}
 (v),
\]
for the levels $L_s$ of $x_P$; the $\operatorname{ord}_{L_s}$ are
continuous and decrease in $s$. The intervals $((k-1)/n,k/n)$,
$1\le k\le n$, omit only a null set of $[0,1]$, and for $t$ in the
$k$th one, $f_k(v)\le\min(\lambda(v,t),a)\le f_{k-1}(v)$, where
$f_k=\min(\operatorname{ord}_{L_{k/n}},a)$, $k\ge1$, $f_0=a$. Hence
\[
 n^{-1}\textstyle\sum_{k=1}^nf_k\le\int_0^1\min(\lambda(\cdot,t),a)\dd t\le n^{-1}\sum_{k=0}^{n-1}f_k,
\]
continuous bounds differing by $\le a/n$; so the integral is a
uniform limit of continuous functions and $\Theta_P(\cdot,a)$ is
continuous. Being $p_P$-Lipschitz in $a$, $\Theta_P$ is jointly
continuous.

A linear combination as stated is continuous and real valued, so the
set where it is negative is open and null, hence empty
(Proposition~\ref{nullmeagre}). The integrated results are of this
form at a single depth, the pointwise ones after integration over
each $[\alpha,\beta]$; they then hold for $A$ at every place, as
$A_P(v,\cdot)$ is right continuous and the right derivative of
$\Theta_P(v,\cdot)$.
\end{proof}

The same argument applies to the laws themselves. Give the
probability measures on $[0,\infty]$ the weak topology, defined by
integrals of functions in $C([0,\infty])$.

\begin{proposition}\label{lawevery}
For every $x\in\Lambda^*$, and any fixed choice of its levels, the map
$v\mapsto\rho_x(v)$ is continuous on $\Omega$. Let $M(v)$ and $M'(v)$
be finite linear combinations, with constant real coefficients, of
measures $\varphi_*(\rho_{x_1}(v)\otimes\dots\otimes\rho_{x_k}(v))$ with
$x_i\in\Lambda^*$ and $\varphi\colon[0,\infty]^k\to[0,\infty]$
continuous. If $M(v)=M'(v)$ for a.e.\ $v$, then $M(v)=M'(v)$ for all $v$.
Consequently the identities of Theorem~\ref{lawpointwise} and of
Theorem~\ref{sheaflength}(3),(4) hold at every place, and at every
place $\rho_x(v)$ is independent of the choice of levels.
\end{proposition}
\begin{proof}
For $a\ge0$,
\[
 \int\min(e,a)\,\rho_x(v)(\mathrm de)=a-\int_0^a\rho_x(v)[0,e]\dd e
 =\int_0^1\min\big(\lambda_x(v,t),a\big)\dd t,
\]
continuous in $v$ by the proof of Lemma~\ref{lawcont}. The functions
$1$ and $\min(e,a)$ span the continuous piecewise linear functions on
$[0,\infty]$ with finitely many breaks, constant near $\infty$, which
are uniformly dense in $C([0,\infty])$; as the $\rho_x(v)$ are
probability measures, $v\mapsto\int g\,\mathrm d\rho_x(v)$ is continuous
for all $g\in C([0,\infty])$. For $g=g_1\otimes\dots\otimes g_k$ the
integral against $\rho_{x_1}(v)\otimes\dots\otimes\rho_{x_k}(v)$ is the
product of the integrals of the $g_i$, and such products span a
uniformly dense subspace: in coordinates $e\mapsto e/(1+e)$
($\infty\mapsto1$), multilinear interpolation on uniform grids of
$[0,1]^k$ is a finite sum of products of one-dimensional piecewise
linear functions, with error on each cell at most the oscillation
there, tending uniformly to zero. As the product measure has mass
one, continuity passes to all continuous functions on the cube.
Hence, using $g\circ\varphi$ for the images,
$v\mapsto\int g\,\mathrm dM(v)$ is continuous for all $g\in
C([0,\infty])$.

Let $g_j$ run over $1$ and $\min(e,c)$, $c\in\Q_{>0}$. Their integrals
determine a finite signed measure: the truncated means agree by
continuity for all finite $c$, and right differentiation gives all
tails as in Lemma~\ref{lawunique}, by domination by the total
variation. So $\{M(v)\ne M'(v)\}$ is the union of the open sets
$\{\int g_j\,\mathrm dM(v)\ne\int g_j\,\mathrm dM'(v)\}$, each in
$\mathcal B$ and contained in the exceptional null set, hence empty by
Proposition~\ref{nullmeagre}.

The identities of Theorem~\ref{lawpointwise} are of this form, with
$\varphi$ the sum (continuous on $[0,\infty]^2$), the minimum and the
maximum. Independence of the levels holds at every place by the
direct comparison following Theorem~\ref{lawpointwise}. In
Theorem~\ref{sheaflength}(3),(4), for $F,G\ne0$, the assertions are
identities between
$\rho_{F\boxtimes G}(v)$, or $\rho_{F\Cap G}(v)$, and the convolution,
or the image under the maximum, of $\rho_F(v)\otimes\rho_G(v)$; the
distribution function of the latter is the product
$\rho_F(v)[0,a]\rho_G(v)[0,a]$. If $F$ or $G$ is $0$, the assertion of
(4) reads $0=0$.
\end{proof}

\subsection{Sorted copies and quantile profiles}\label{sortedcopies}
\sectionopening{In this subsection, we compute the local laws of the sorted copies of a scalar sheaf in Proposition~\ref{sortedlaw} and use them in Theorem~\ref{quantapprox} to approximate both quantile profiles by sheaves.}
A scalar sheaf can have any rank in $[0,1]$, a latitude needed for
the construction of moving conditions. We follow the sorting
argument of \emph{constantterm} \cite{CT}, using arbitrary arities in the
pairing and computing the hidden part exactly.

\begin{lemma}\label{sumscalar}
Let $F$ have $b$ coordinates and $X$ be scalar, disjointly
supported. At every place and every finite depth $a\ge0$,
\begin{align*}
 b-A_{F+X^b}&=(b-A_F)(1-A_X),\\
 b-p_{F+X^b}&=(b-p_F)(1-p_X),\\
 h_{F+X^b}&=(1-p_X)h_F+(b-p_F)h_X .
\end{align*}
\end{lemma}
\begin{proof}
Write $p=p_F$, $q=p_X$. The rank identity follows by modularity and
$F\cap X^b=F\Cap X$; the cases $p=0$ or $q=0$ follow from products
and the zero-rank rule. For a pair $z=(B,V)$ off both supports, with
$\Phi$ as in \eqref{Nformula}, put
\[
 \Xi_F(z)=b\,m(z)-\Phi_F(z)
          =(b-p)m(z)+p\,C(x_F,z).
\]
Equivalently, by \eqref{Nformula} and \eqref{sfph},
\[
 \Xi_F(z)=
 \frac{\mathsf h(F\boxtimes V+\top_b\boxtimes B)
                   -\mathsf h(\top_b\boxtimes V)}{rV}.
\]
For scalar $X$ this is the mass of the pair $z_X=(X\boxtimes V+B,V)$.
By distribution over sums
\[
 \Xi_{F+X^b}(z)=\Xi_F(z_X),\qquad
 C(x_F,z_X)=\Xi_X(x_F\wedge z).
\]
For the second identity put $M=[\bar F]$; both sides are the mass
between the lower and upper entries
\[
 F\boxtimes V+M\boxtimes B+M\boxtimes X\boxtimes V,
                  \qquad M\boxtimes V,
\]
with the natural indexing of the scalar factor. Thus
\begin{equation}\label{sumtailpair}
 \Xi_{F+X^b}(z)=(b-p)(1-q)m(z)+(b-p)q C(x_X,z)
          +p(1-q)C(x_F,z)+pq C(x_F\wedge x_X,z).
\end{equation}
This passes termwise to all $z\in\Lambda^*$ (fresh placements), and
the coefficients on the right sum to $b$. Subtract both sides from
$b\,m(z)$ and apply Lemma~\ref{intlaw} to the result in both
directions, the signed coefficient sum being zero by the rank
identity. Right derivatives and the minimum law for $x_F\wedge x_X$
give the first assertion a.e., and Proposition~\ref{lawevery} gives
it everywhere, both sides being tails of measures of mass $b$, the
right one the image under the minimum of the product of
$p\rho_F+(b-p)\delta_\infty$ and $q\rho_X+(1-q)\delta_\infty$.

The first two formulas give $R_{F+X^b}=(1-q)R_F+(b-p)R_X+R_FR_X$, and
Theorem~\ref{sheaflength}(4) gives $R_{F\cap X^b}=qR_F+pR_X-R_FR_X$;
so the two integrals add to the sum for $F,X^b$. By modularity the
same holds for hidden parts, and $h_{F\cap X^b}=q h_F+p h_X$.
\end{proof}

\begin{lemma}\label{scalarsupinf}
Let $F\le G$ in $b$ coordinates, $X$ scalar off their supports, and
$K=F+(G\cap X^b)$. At all places and depths
\[
 \begin{split}
 A_K&=A_F+(A_G-A_F)A_X,\qquad
 p_K=p_F+(p_G-p_F)p_X,\\
 h_K&=(1-p_X)h_F+p_X h_G+(p_G-p_F)h_X .
 \end{split}
\]
\end{lemma}
\begin{proof}
Write $\Theta$ for integration from zero to the specified depth.
By Proposition~\ref{submodlaw}(1) and Lemma~\ref{lawcont},
\[
 \Theta_K+\Theta_{G+X^b}\le\Theta_G+\Theta_{F+X^b},
 \qquad
 \Theta_{F+X^b}-\Theta_K\le\Theta_{X^b}-\Theta_{G\cap X^b},
\]
using $K=G\cap(F+X^b)$, resp.\ $G\cap X^b\le X^b$. The two bounds agree
by Lemma~\ref{sumscalar} and Theorem~\ref{sheaflength}(4); this proves
the assertion for $A_K$ by right differentiation. Modularity gives
$p_K=p_G+p_{F+X^b}-p_{G+X^b}$ and the analogous identity for
$\mathsf h$; as the integrals of $R$ satisfy it too, so does $h$.
Apply Lemma~\ref{sumscalar}.
\end{proof}

Let $I$ be a scalar sheaf, $p=p_I$, and $I_1,I_2,\dots$ copies of it
on pairwise disjoint supports off any prescribed countable set of
sites (with the same laws and hidden parts, by the definition of
pairs). Define
\[
 S_{m,0}=[W],\qquad S_{0,k}=0\ (k\ge1),\qquad
 S_{m+1,k+1}=S_{m,k+1}+S_{m,k}\cap I_{m+1}.
\]
So $S_{m,k}$ is supported on the sites of $I_1,\dots,I_m$,
$S_{m,k+1}\le S_{m,k}$ by induction on $m$, and for $k\ge1$ (as
$[W]\cap I_{m+1}=I_{m+1}$) $S_{m,k}$ is obtained from
$0,I_1,\dots,I_m$ by finitely many sums and intersections. For
$0\le p\le1$ let
$\beta_{m,k}(p)=\Pr\{\mathrm{Bin}(m,p)\ge k\}$, the probability that
at least $k$ of $m$ independent trials of success probability $p$
succeed.

\begin{proposition}\label{sortedlaw}
For every $v$ and $a\ge0$,
\begin{equation}\label{sortallranks}
 A_{S_{m,k}}(v,a)=\beta_{m,k}(A_I(v,a)),\quad
 p_{S_{m,k}}=\beta_{m,k}(p),\quad
 h_{S_{m,k}}=\beta'_{m,k}(p)\,h_I .
\end{equation}
\end{proposition}
\begin{proof}
Use induction and Lemma~\ref{scalarsupinf} with $F=S_{m,k+1}$,
$G=S_{m,k}$ and $X=I_{m+1}$. Conditioning on the last trial gives
\[
 \beta_{m+1,k+1}(u)=(1-u)\beta_{m,k+1}(u)+u\beta_{m,k}(u).
\]
This is the recursion for $A$ and $p$, and its derivative at $p$
times $h_I$ is the recursion for $h$; the boundary cases use the
constants $1$ and $0$ for the top and zero sheaves.
\end{proof}

\begin{theorem}\label{quantapprox}
Suppose $0<t<p\le1$. Both quantiles
\[
 Q_t(v)=\inf\{a\ge0:A_I(v,a)>t\},\qquad
 Q_t^-(v)=\inf\{a\ge0:A_I(v,a)\ge t\}
\]
are measurable, with $\int Q_t\dd\mu\le(\mathsf h(I)-h_I)/(p-t)$.
Choose finite representatives up to null sets. For the strict
quantile take $k_m=\lceil tm+m^{2/3}\rceil$, for the weak quantile
$k_m=\lceil tm-m^{2/3}\rceil$, omitting finitely many initial terms.
Writing $Q$ for the selected quantile and $S_m=S_{m,k_m}$, one has
\[
          p_{S_m}\to1,\qquad \mathsf h(S_m)\to\int Q\dd\mu,
             \qquad L_Q(S_m)\to0 .
\]
For regular $I$ these give regular approximants \eqref{vanapprox}
off any prescribed countable set of sites.
\end{theorem}
\begin{proof}
By monotonicity both infima may be taken over rational arguments,
giving measurability. Below $Q_t$, $R_I\ge p-t$; integrating gives
the bound.

Put $B_m=\beta_{m,k_m}$. By Chebyshev's inequality
$B_m(u)\to\one_{\{u>t\}}$ (plus sign) and $B_m(u)\to\one_{\{u\ge t\}}$
(minus sign): for $u\ne t$ the distance from the mean to the
threshold grows linearly in $m$, and for $u=t$ it is
$\ge m^{2/3}-1$. In particular $p_{S_m}\to1$. Below the chosen $Q$,
$B_m(A_I)\to0$, so $L_Q(S_m)\to0$ by domination by
$\one\{0\le a<Q(v)\}$.

For the height, differentiating the binomial sum (adjacent terms
cancel) gives
\[
 B_m'(u)=m\,\Pr\{\mathrm{Bin}(m-1,u)=k_m-1\}.
\]
This is $O_{p,t}(1/m)$ uniformly on $[(p+t)/2,1]$: the deviation is
$\ge(p-t)m/4$ for large $m$, while the fourth centered moment is
$O(m^2)$ uniformly (every surviving term of the expansion has each
index repeated at least twice). Thus $h_{S_m}\to0$. Also, for
$0\le u\le p$,
\[
            0\le B_m(p)-B_m(u)\le C_{p,t}(p-u)
\]
by the derivative bound on the upper interval and the trivial bound
$1$ on the lower one. With $u=A_I$ the middle expression is
$R_{S_m}$, which converges to the indicator of the depth interval
defining $Q$ (up to its endpoint); dominated convergence with
$C_{p,t}R_I$, first in depth and then in the place, gives the height
limit. Regularity follows from closure under permutations, sums and
intersections.
\end{proof}

For the section conclusions below use regular initial scalar sheaves
or independently supplied regular approximants; the numerical sorting
identities alone do not imply regularity. Approximants add: if
$S,S'$ approximate $J,J'$ with disjoint supports, then $S\boxtimes S'$
approximates $J+J'$, since $rS\,rS'\to1$,
$\mathsf h(S\boxtimes S')=rS'\,\mathsf h(S)+rS\,\mathsf h(S')$ by
\eqref{sfph}, its law is the convolution
(Theorem~\ref{sheaflength}(3)), and with
$\int_0^JA_S(v,a)\dd a=p_S\int(J-e)_+\,\rho_S(v)(\mathrm de)$ and
$(u+u')_+\le u_++u'_+$,
$L_{J+J'}(S\boxtimes S')\le p_{S'}L_J(S)+p_SL_{J'}(S')$. Products of
regular sheaves on disjoint supports are regular. By the paragraph
on combining profiles in Section~\ref{lengthvan} and
Proposition~\ref{tailrestrict}, approximants exist for all profiles
obtained from such quantile profiles by finite sums, maxima and
minima, and for their $L^1$ limits, and Proposition~\ref{vancriterion}
applies to every such profile.

\section{Moving conditions and their kernels}\label{moving}
\sectionopening{In this section, we construct sheaves and divisors that vary with the generic substitution, and attach to each moving divisor its kernels $K_k(D)$ in Theorem~\ref{movingkernels}, still under \eqref{twopublic}.}

\subsection{A simultaneous meaning of generic}\label{movingpoints}
\sectionopening{In this subsection, we define generic statements in the parameter $y=(i,u)$ and the germs of strict constants $yB$, and fix the simultaneous representatives used for all translates.}
Work in the system of Theorem~\ref{coordinateproof} with the
additional data of Proposition~\ref{probeexistence}. Write
$\mathcal E$ for finite expressions in the family, its site
permutations and strict constants, and $\mathcal A$ for their rank
closure in all finite arities. Members of $\mathcal A$ are regular
by Section~\ref{sfslope}, but need not have finite height.
Translation $T_u$ is used only on $\mathcal A$.

For parameters $y=(i,u)\in\R\times Z$, a statement $P$ holds \emph{generically} if
\[
  \exists E\subset\R\text{ countable}\quad
       \forall i\notin E\quad\forall u\in Z\quad P(i,u).
\]
Countably many such statements can be imposed at once; with
$w y=(i,wu)$, all translates of a generic assertion hold together
generically. Generically specified families are taken up to generic
equality (germs); for integrable functions, equality at each such
parameter is a.e.\ in the place, with a null set that may depend
on the parameter.

For each $B\in\mathcal A$ there is a germ of strict constants
$yB=q_i T_uB$: choose a countable presentation of $B$ as in the
paragraph after Theorem~\ref{probepoint}; the theorem computes
the values simultaneously for all $u$, and two choices agree by
applying it to their combined data. Thus ranks, distances,
integer operations and each specified permutation are preserved
generically, strict constants being fixed; in particular
\[
          (w y)B=y(T_w B).
\]
For a prescribed countable system of generators one gets one
isometry on the generated closed system including all
translates, preserving every limit taken inside it. On this
separable closed system we always use the simultaneous
representatives characterized by \eqref{movingintrinsic} below;
individual changes on exceptional sets would not preserve a
simultaneous assertion.

To preserve a given support (possibly involving uncountably
many permutations), fix cells $B_j$ of positive
measure shrinking to the identity and numbers $b_j\downarrow0$
with $b_j>0$. For generic $y$ the strict constant $yB$ is the
unique strict constant $C$ satisfying
\begin{equation}\label{movingintrinsic}
                d_{b_j J_i(B_j)}(T_u B,C)\longrightarrow0.
\end{equation}
Indeed \eqref{probeterm} with $\tau=1$ gives this for finite
expressions at each fixed $u$, and approximation in rank extends
it to the closure, since the distances contract and substitutions
and translations are isometric there. Uniqueness: two such strict
constants have rank distance zero, as neutral distances are
preserved under reduction. Hence, by commutation with $T_u$ and
invariance of the distances in \eqref{movingintrinsic}, every
permutation fixing $B$ fixes $yB$, for all such permutations at
once. One may take \eqref{movingintrinsic} as a total convention
(value zero if there is no solution); it commutes with
permutations and satisfies the translation law everywhere, and
its rank identities are used only with the preceding generic
quantifiers.

Call $U_y$ a \emph{family of values} if $U_y=yK$ generically for
some $K\in\mathcal A$; $K$ is unique by the isometry on two
specified objects. These families are closed under the integer
operations and under generic rank limits: if $yK_n\to U_y$
generically, choose one parameter satisfying this and preserving
all distances between the $K_n$; then $(K_n)$ is Cauchy with limit
$K\in\mathcal A$, and imposing preservation of distances to $K$
gives $yK=U_y$ generically. The argument applies with the $K_n$
in any specified closed subclass stable under the operations used.

\subsection{Lifting a presentation}\label{movinglift}
\sectionopening{In this subsection, we define moving sheaves $F_y=f[Y\cap yB]$, show their closure under the lattice and integer operations, and prove in Proposition~\ref{liftsections} that their section spaces form families of values.}
A \emph{moving sheaf} is a germ of the form
\begin{equation}\label{movepresentation}
                F_y=f[Y\cap yB]
\end{equation}
where $f$ is an integer map, $Y$ is regular of finite height
and $B\in\mathcal A$, the brackets denoting the saturated
presentation of Section~\ref{presentations}. Generically $F_y$ is
regular, with a fixed countable support supplied by $\operatorname{supp}Y\cup
\operatorname{supp}B$. Taking $B$ (resp.\ $Y$) to be the whole
space gives the constant regular sheaves (resp.\ the sheaves $[yB]$).

These families are closed under permutations, products of
coordinates, sums, intersections, integer images and inverse
images: for products concatenate variables in $Y$ and $B$; for
intersections and inverse images impose the integer equation
between outputs on $Y$ in the product, as in the fibre
presentation of Section~\ref{presentations}; for images and sums
compose output matrices; for permutations permute $Y,B$ together.

If $F_y$ has support off a specified countable set generically,
one can place $Y,B$ off it: intersect the support supplied
by $Y,B$ with the exterior support of $F_y$ and use the
intersection property of Section~\ref{sfproducts}; one fixed
permutation moving only the unwanted part of the supplied
support to fresh sites, and fixing its exterior part, preserves
$F_y$ generically. Given two families with specified disjoint
countable supports, move the surplus sites of each off both
supports and off one another; their independent product is then
moving by \eqref{sfproduct}, with input
\[
        (Y\boxtimes Y')\cap y(B\boxtimes B'),
\]
since the row and column conditions distribute over intersection
and $y$ respects them generically. The same holds for any fixed
countable list of prescribed placements.

\begin{proposition}\label{liftsections}
If $F_y$ is moving and supported off a section direction $S$
generically, then $\mathcal G_k(F_y)$ is a family of values
for each $k$. For an arbitrary moving sheaf its rank and sheaf
height are each generically constant.
\end{proposition}
\begin{proof}
Take an exterior presentation \eqref{movepresentation} and form,
before specialization, the following objects of $\mathcal A$
for $m\ge k$,
\begin{equation}\label{movingliftformula}
        K_{m,k}=i_{k,m}^{-1}f_m\big(\Gamma_m(Y)\cap B^m\big).
\end{equation}
Since $\Gamma_m(Y)$ is strict, fixing the countably many terms and
maps, generically $y$ fixes all these section spaces, commutes
with the indicated operations, and
\[
 yK_{m,k}=i_{k,m}^{-1} f_m\Gamma_m(Y\cap yB),
\]
using intersection with the strict constant $yB$ (strict off $S$)
in Theorem~\ref{coordinateproof}. The right side lies in
$\mathcal G_k(F_y)$, and its rank tends to $r\mathcal G_k(F_y)$
by the lower-bound calculation for \eqref{sfsec} at $v=k$; hence
it converges in rank distance, and the limit argument of
Section~\ref{movingpoints} gives the first assertion.

For the second, take a copy of the direction off the fixed
support. For every $k$ the rank $a_k$ of the sections in this
direction is generically constant, so on one common generic set,
by \eqref{sfsec},
\[
          a_k=k\,rF_y-\mathsf h(F_y)+h^1(0,F_y;k).
\]
The correction tends to zero for each $y$ by \eqref{sfrr} with
the unweighted presentation and Lemma~\ref{hn}. Hence
$rF_y=\lim_k a_k/k$ and $\mathsf h(F_y)=\lim_k(k\,rF_y-a_k)$, both
independent of $y$ there.
\end{proof}

\subsection{A complete space of moving divisors}\label{movingcone}
\sectionopening{In this subsection, we define moving divisors, prove in Theorem~\ref{movingkernels} that each has unique kernels $K_k(D)\in\mathcal A$ with $yK_k(D)=N_k(D_y)$, and show that the moving divisors form a complete metric space.}
Call a germ of nonnegative integrable functions $J_y$ a
\emph{moving divisor} if some sequence of moving scalar sheaves
$I_{n,y}$ satisfies \eqref{vanapprox} generically, using
$d_y=\int J_y\dd\mu$; we write $D$ for this germ and $D_y=J_y$.
The required length inequalities for these functions are
Corollary~\ref{lengthall} and Proposition~\ref{tailrestrict}; in
particular the use of \eqref{vanapprox} here allows all nonnegative integrable
profiles; no claim is made that all of them admit approximants.

\begin{theorem}\label{movingkernels}
For each section direction $S$ and moving divisor $D$ there
are unique $K_k(D)\in\mathcal A$ such that, generically,
\begin{equation}\label{movingidentity}
                 yK_k(D)=N_k(D_y)\qquad(k=1,2,\ldots).
\end{equation}
They are supported on $S$, commute with restriction under
widening and satisfy
\begin{equation}\label{movingtranslate}
      K_k(D^w)=T_w K_k(D),\qquad (D^w)_y=D_{w y}.
\end{equation}
For a moving sheaf $F_y$, the numbers $L_{D_y}(F_y)$,
$m_D=\int D_y\dd\mu$ and $d(D,D')=\int|D_y-D'_y|\dd\mu$ are
generically constant; $d$ is a complete metric on the moving
divisors, which are closed under addition, $\vee$ and $\wedge$, and
\begin{align}
 r(K_k(D)\cap T_k(v))&=(v-m_D)_+,\qquad 0\le v\le k,\label{movingrank}\\
 K_k(D\vee D')&=K_k(D)\cap K_k(D'),\notag\\
 e(K_k(D),K_k(D'))&\le m_{D\vee D'}-m_D.\label{movingmeet}
\end{align}
\end{theorem}

\begin{proof}
Take approximants and move their joint countable support off
$S$ by one permutation; this preserves the approximation, since
local laws and heights are unchanged. Generically they are
regular approximants for the given profile, so their section
spaces converge to $N_k(D_y)$ by Proposition~\ref{vancriterion}.
These spaces are values by Proposition~\ref{liftsections}; closure
of values gives \eqref{movingidentity} and uniqueness. The same
holds for any independent copy of the direction. Site permutations
$g$ fixing the direction fix $N_k(D_y)$ (permuted approximants are
admissible), so $y(gK_k(D))=yK_k(D)$ generically, and uniqueness
gives the support assertion; widening is analogous. Replacing $B$
by $T_wB$ in the presentations shows $D^w$ is moving, and
\eqref{movingtranslate} follows from $(w y)K_k(D)=y(T_wK_k(D))$
and uniqueness.

By \eqref{vanrank}, generically $k-rK_k(D)=\min(k,\int D_y\dd\mu)$
for every $k$, so the mass is independent of $y$. Since the flags
are strict, apply \eqref{vanrank} first at rational widths
$v\in[0,k]$. For nested flag steps the rank distance is
$|v-v'|$. Contraction under intersection and continuity of
$(v-m_D)_+$ give \eqref{movingrank} at all widths on the same
generic set. For
the length, choose a direction exterior to the supports of $F_y$
and use the associated kernels. At each $k$, generically
$e(\mathcal G_k(F_y),N_k(D_y)^b)$ is an excess between two values,
hence constant, and by \eqref{vanboth}
\[
 \big|e(\mathcal G_k(F_y),N_k(D_y)^b)-L_{D_y}(F_y)\big|
 \le h^1(0,F_y;k-m_D)\to0,
\]
as in Proposition~\ref{liftsections}. Only countably many
requirements on $y$ are imposed.

For the lattice operations and addition, use respectively
intersection, sum and independent product on the approximants,
moving supports apart for the last operation. Section~\ref{lengthvan}
and the calculation at the end of Section~\ref{sortedcopies}
give the required three limits, and \eqref{vanlattice} transfers
to \eqref{movingmeet}. Hence generically
$d(D,D')=2m_{D\vee D'}-m_D-m_{D'}$; this is a metric by the
definition of equality of germs and the triangle inequality at a
common parameter, and equals the rank distance of the two kernels
for $k\ge m_{D\vee D'}$, by \eqref{movingrank} and the
intersection identity.

Let $(D_n)$ be Cauchy. For generic $y$ all pairwise distances are
realized simultaneously in $L^1$, and $D_{n,y}\to J_y\ge0$ in
$L^1$: a subsequence with successive distances $\le2^{-j}$ has
a.e.\ absolutely summable successive differences (by
integration) and converges in $L^1$ by the same bound. For each
$n$ choose a moving scalar approximant $I_{n,y}$
of $D_{n,y}$ with
\[
 1-rI_{n,y}+L_{D_{n,y}}(I_{n,y})+
               |\mathsf h(I_{n,y})-m_{D_n}|<1/n
\]
generically; this is uniform in $y$, since for each term of one
approximating sequence the error is generically constant and
these constants tend to zero by evaluation at one common
parameter. Replacing $D_{n,y}$ by $J_y$ and $m_{D_n}$ by
$\int J_y\dd\mu$ increases the error by at most
$2\|D_{n,y}-J_y\|_1$. Thus $J$ is moving and $D_n\to J$. The same
argument gives closure under any generically defined $L^1$ limit.
\end{proof}

In \eqref{movingidentity} the exceptional set of indices can
be chosen independently of $w$ in $y=(i,w)$, for fixed $D$.
For a continuum of divisors, genericity of each one separately
needs an additional argument. For example, suppose the parameter
space is separable metric, the family is continuous in the
preceding metric, and on a common generic set of $y$ the
proposed values are continuous in $L^1$ in the parameter. Impose
the identities on a countable dense set of parameters and
isometry on the separable closed system generated by the
corresponding kernels. For each surviving $y$ and any parameter,
take a sequence from the dense set tending to it: on the source
side \eqref{movingmeet} passes to the limit; on the target side
use the closure construction after \eqref{vanlattice} and its
distance bound on strict kernels. Hence the identities extend
simultaneously. The common continuity hypothesis is essential:
the functions $(i,t)\mapsto\one_{i=t}$ vanish
generically in $i$ at every fixed $t$, yet for every $i$
one of them has value one.

\section{Evaluation at a place}\label{actualfibres}
\sectionopening{In this section, we realize the local ranks $a_v(F)$ at depth zero by quotients of thin intervals, and obtain in Theorem~\ref{valuereal} a fibre at each place with the product rank law.}
 The
construction preserves disjointness of sites in the sense of a
product rank formula, also on subspaces obtained by imposing
equations after evaluation; the latter does not follow from
preservation of the ranks of the original subspaces.

\subsection{An interval uniform for all its subintervals}
\sectionopening{In this subsection, we define the depth-zero rank $a_v(F)$ and prove in Lemma~\ref{thininterval} that, for finitely many sheaves, some pair $z$ approximates $a_v(F)$ uniformly on all its subintervals.}
For any sheaf $F$ put
\[
             a_v(F)=\widehat{A_F(\cdot,0)}(v),
\]
using the unique continuous representative of
Lemma~\ref{residualcont}. Then $0\le a_v(F)\le p_F$ everywhere and
\begin{equation}\label{evalupper}
           a_v(F)\le A_F(v,0)\le A_F(v,b)\qquad(b>0).
\end{equation}
Indeed for each $b>0$, $a_v(F)\le\Theta_F(v,b)/b$ a.e., hence
everywhere by continuity and positivity on nonempty open sets;
let $b\downarrow0$.

A pair $z=(B,V)$ of Section~\ref{placespairs} can have any
finite arity. Put $l_z=\mathsf h(B)-\mathsf h(V)=rV\,m(z)$.
For a sheaf $F$ in $b$ coordinates independent of the endpoints,
\eqref{Nformula} reads
\begin{equation}\label{intervalphi}
 \mathsf h(B^b)-\mathsf h(B^b+V\boxtimes F)
                  =rV\,\Phi_F(z),\qquad
 \Phi_F(z)=p_F\big(m(z)-C(x_F,z)\big)
\end{equation}
with $\Phi_0=0$; independence is ensured by fresh sites.

\begin{lemma}\label{thininterval}
Fix $v\in\Omega$, finitely many sheaves $F$ and $\epsilon>0$.
There exists a pair $z=(B,V)$ with $l_z>0$ such that for every
positive integer $j$ and all
$B^j\le P\le Q\le V^j$, with $w=(P,Q)$,
\begin{equation}\label{thinuniform}
        \big|\Phi_F(w)-a_v(F)m(w)\big|\le\epsilon m(z)
\end{equation}
for every sheaf in the list. The estimate is on classes of pairs,
so the interval and the test may be repositioned independently.
\end{lemma}
\begin{proof}
Omit zero sheaves. First we find a positive ideal class $N$
in $D(\Lambda^*)$ such that, with $x=x_F$,
\begin{equation}\label{smallideal}
 (s_F-\delta)m(w)\le C(x,w)\le(s_F+\delta)m(w)
 \quad(w\preceq N),\qquad
 s_F=1-a_v(F)/p_F,
\end{equation}
where $\delta>0$ satisfies $p_F\delta<\epsilon$ for each test;
$w\preceq N$ uses any representative of $N$, and $w$ need not be
ideal.

Take an open neighborhood $U$ of $v$ on which
$|1-a_{v'}(F)/p_F-s_F|<\delta$ for all tests. With
$T_x(v',b)=\rho_x(v')((b,\infty])$ we have $|T_x(v',0)-s_F|<\delta$
for a.e.\ $v'\in U$. By
Theorem~\ref{orderrep}(4),(5) there is a class $N_0$ with order
zero almost everywhere off $U$ and positive on a set of positive
measure in $U$ (a point of $U$ with nonzero order has an open
neighborhood in $U$ where the order is positive; restrict to $U$).
Let $N$ be the successive meet of $N_0$ with the levels
$L_{s_F-\delta}(x_F)$ over all tests with $s_F>\delta$. Each such
level has positive order a.e.\ on $U$, since $T_x(v',0)>s_F-\delta$ and
$\lambda_x(v',t)$ decreases in $t$ with
$\lambda_x(v',t)\le\operatorname{ord}_{L_t(x)}(v')$.
Hence $m(N)>0$. On $0\le b<\operatorname{ord}_N(v')$,
\[
              s_F-\delta\le T_x(v',b)\le s_F+\delta
\]
for a.e.\ $v'$: for the lower bound with $s_F>\delta$, every
$t<s_F-\delta$ has $\lambda_x(v',t)>b$ by the defining rational
supremum; for the upper bound use $T_x(v',0)$.

If $w\preceq N$, Theorems~\ref{lawformula} and~\ref{lawproducts}
and the nonnegative hidden part give
\[
 m(w)=C(w,N)=\int\int_0^{\operatorname{ord}_N(v')}T_w(v',b)
                 \dd b\dd\mu(v')
       \le\int\int_0^\infty T_w(v',b)\dd b\dd\mu(v')\le m(w).
\]
Thus $T_w(v',b)=0$ for a.e.\ $(v',b)$ with $b>\operatorname{ord}_N(v')$.
Since $C(x,w)$ integrates $T_xT_w$ by the minimum formula,
\eqref{smallideal} follows.

Represent $N$ by $z_n=(B_n,V_n)$ in the sequence construction.
For any candidate $w_n=(P_n,Q_n)$ between the $j_n$-fold powers
of these endpoints,
\begin{equation}\label{subpaircomparison}
          e_*(w_n,t)\le e_*(z_n,t)\quad\text{for every pair }t.
\end{equation}
At each $n$ use on both sides (even for $t=z_n$) one copy of
$t=(D,U)$ on sites disjoint from the whole nested interval,
including the candidate. The numerator of the left side is the
directed length of $Q_n\boxtimes D$ over $P_n\boxtimes U$, as in
\eqref{massbasic}; replacing $Q_n,P_n$ by $V_n^{j_n},B_n^{j_n}$
increases this upper bound, and the denominator is unchanged as
$rQ_n=j_n\,rV_n$. By distribution over coordinate products, the
resulting numerator and denominator are $j_n$ times their
single-copy versions.

Suppose no $z_n$ is suitable. Since the list is finite and
$m(z_n)\to m(N)>0$ along the ultrafilter, on a set in the
ultrafilter one fixed test violates \eqref{thinuniform} for some
$j_n,w_n$; elsewhere take $w_n=z_n$. By \eqref{subpaircomparison},
$t=0$ gives $m(w_n)\le m(z_n)$, and $t=z_n$ gives $w\preceq N$ for
the represented sequence $w$, since $N$ is ideal. In the limit the
violation gives
\[
 \epsilon m(N)\le p_F\,|s_F m(w)-C(x_F,w)|
                  \le p_F\delta m(w)<\epsilon m(N),
\]
a contradiction.
\end{proof}

\subsection{The quotient calculation}\label{quotientcalc}
\sectionopening{In this subsection, we pass from an interval of Lemma~\ref{thininterval} to the quotient $U=V/B$ and show that the images $\alpha_z(F)$ have ranks close to $a_v(F)$ and nearly exact independent products.}
Here the interval endpoints and all indicated lifts must have
supports disjoint from the test $F$. For such an interval let $U=V/B$, a quotient of the subgroup
realization in Section~\ref{presentations}. Use as subspaces of
$U^j$ the quotients $Y=P/B^j$ for $B^j\le P\le V^j$ and set
\[
                 r_zY=(\mathsf h(B^j)-\mathsf h(P))/l_z .
\]
This is strictly increasing, modular and additive on products,
with $r_z U^j=j$; all such $P$ have saturation $\,\bar V^j$.
Intersections and sums lift to intersections and sums; for an
integer map $f$ to $k$ coordinates, images and preimages lift to
$fP+B^k$ and $V^j\cap f^{-1}Q$, where $Q$ lifts the target
condition (sheaves by the integer operations, applied blockwise).
Since the kernel in $Y$ lifts to $P\cap f^{-1}B^k$, rank-nullity
follows from \eqref{sheaffibre} with $P,B^k$, hence the usual
excess and metric contractions, as in Section~\ref{localreal}.

Write $\alpha_z(F)$ for the image of $V\boxtimes F$ in $U^b$
when the supports are disjoint; it preserves inclusion, sums,
products of coordinate blocks and integer images by
Section~\ref{sfproducts}, and
\begin{equation}\label{alphazrank}
       r_z\alpha_z(F)=\Phi_F(z)/m(z),
       \qquad r_z\alpha_z([X])=rX
\end{equation}
for every finite-height $X$ off the interval sites: the first
identity is \eqref{intervalphi}, the second uses $m(x_{[X]})=0$
for $X\ne0$. For tests of Lemma~\ref{thininterval},
$|r_z\alpha_z(F)-a_v(F)|\le\epsilon$.

For $Y=P/B^j$ with $P$ off the support of $F$, let
$Y\odot_z F$ be the image of $P\boxtimes F$ in $U^{jb}$.
It lies in the array intersection $Y\boxtimes\alpha_z(F)$
(imposing $Y$ on columns and $\alpha_z(F)$ on rows), by enlarging
$F$ to the top, resp.\ $P$ to $V^j$. If $Z=Q/B^j\le Y$ with $Q$
also off the support of $F$, then
\begin{equation}\label{quotientex}
 \big|e_z(Y\odot_z F,Z^b)-a_v(F)(r_zY-r_zZ)\big|
                                             \le j\epsilon ,
\end{equation}
where $e_z$ uses $r_z$ and the uniform estimate for $F$ is
assumed. Indeed the excess equals
\[
 \frac{\mathsf h(Q^b)-\mathsf h(Q^b+P\boxtimes F)}{l_z}
       =\frac{rP}{l_z}\Phi_F((Q,P)),
\]
and we apply \eqref{thinuniform} with $rP=j\,rV$ and
$rP\,m((Q,P))/l_z=r_zY-r_zZ$.

Taking $Z=0$ in \eqref{quotientex} gives the lower bound, and
$(Y,Z)\to(U^j,Y)$ the complementary upper bound,
\[
 \begin{split}
    r_z(Y\odot_z F)&\ge r_zY\,a_v(F)-j\epsilon,\\
    r_z(Y\boxtimes\alpha_z(F))
      &\le j\,r_z\alpha_z(F)-(j-r_zY)a_v(F)+j\epsilon ,
 \end{split}
\]
the second since $U^j\odot_z F$ is the row condition from
$\alpha_z(F)$ with $j$ independent rows. Thus the two array spaces
differ in rank by at most $3j\epsilon$; arbitrary arity in
Lemma~\ref{thininterval} gives this directly, with no scalar
representation of $V/B$.

\subsection{The fibre and its independent products}\label{evalfibre}
\sectionopening{In this subsection, we take an ultralimit of the quotient calculations to construct the evaluation $\alpha_v$ of Theorem~\ref{valuereal}, and deduce the prime probabilities of Corollary~\ref{fibreprime}.}
\begin{theorem}\label{valuereal}
At each $v$ there is a complete system of subspaces with the
integer operations, rank metric and site permutations, and a
map $\alpha_v$ from sheaves to its subspaces satisfying
\begin{align}
 r\alpha_v(F)&=a_v(F),\qquad
 \alpha_v(fF)=f\alpha_v(F),\qquad
 \alpha_v(F+G)=\alpha_v(F)+\alpha_v(G),\label{alphalaws}\\
 \alpha_v(F\boxtimes G)&=\alpha_v(F)\boxtimes\alpha_v(G)
                 \qquad\text{for disjoint supports}.\notag
\end{align}
It preserves products of coordinate blocks and commutes with
site permutations. Families generated from sheaves on disjoint
sets of sites by the integer operations, intersections and rank
limits satisfy the product rank law. The map
\[
           X\longmapsto vX=\alpha_v([X])
\]
on finite-height subspaces preserves rank and inclusion and
extends by contraction to all subspaces. It commutes with
the integer operations and intersections on neutral subspaces.
\end{theorem}
\begin{proof}
Fix $v$. Direct the choices in Lemma~\ref{thininterval} by
increasing finite lists and tolerances $1/n\downarrow0$, moving the
interval sites off any prescribed countable set, and use an
ultrafilter containing the final segments. In each arity take the
quotient of sequences of subspaces of $U^j$ by zero limiting
distance; the operations are well defined, being contractive in
each variable, and rank and distance are ultralimits. Let
$\alpha_v(F)$ be the class of $(\alpha_z(F))$ (zero at indices
with conflicting supports); \eqref{alphazrank} gives its rank.
Products, sums, inclusion (zero directed excess) and integer
images are preserved termwise on a final segment. Restrict to the
system generated by these images and take its metric completion.
All rank, graph, projection and witness identities hold there:
in the quotients they are subgroup identities with rank-nullity
as just proved, and the argument at the end of
Section~\ref{localreal} applies to their metric quotient and then
to the completion. Lemma~\ref{genericgroup} realizes the
resulting system by specified subgroups.

Every finite expression in these images has the form
\begin{equation}\label{evalslice}
                  \{x:(x,0)\in\alpha_v(G)\}
\end{equation}
for a sheaf $G$ on the same sites as its data: the presentation
rules of Section~\ref{formalred} use a product of the sources, a
list of outputs and a list of equations, and $G$ is the joint
integer image of the product sheaf with outputs first and
equations second (also before taking limits). Its rank after
imposing the equations is $a_v(G)-a_v(\pi G)$, $\pi$ selecting the
equation coordinates. Since laws are invariant under simultaneous
site permutations, so are all these ranks (also for
intersections); hence the permutation action on expressions
descends by isometry and extends to the completion.

Let $Y$ be a finite expression in $j$ coordinates generated on
sites disjoint from $F$. At each sufficiently late index its
lift $P$ in the quotient calculation has support contained in
the union of the generating supports and the interval sites,
by the formulas for images, inverse images and intersections, so
\eqref{quotientex} and the subsequent bounds apply. In the limit
the class of $Y_z\odot_z F$ is $Y\boxtimes\alpha_v(F)$, of rank
$rY\,a_v(F)$. For $Y=\alpha_v(G)$ this class is
$\alpha_v(G\boxtimes F)$, since $P=V\boxtimes G+B^j$ and
$B^j\boxtimes F$ vanishes in the quotient. This proves the product
identity in \eqref{alphalaws}.

For any integer map $f$ on the $F$ coordinates,
$Y_z\odot_z F$ maps onto $Y_z\odot_z(fF)$, by commutation of
the independent product with images, and this passes to the
limit. For $f$ the equation projection for \eqref{evalslice} with
$G$ replaced by $F$, the kernel on $Y\boxtimes\alpha_v(F)$ is the
array intersection of $Y$ with the subspace \eqref{evalslice} for
$F$, padded by zeros, of rank
\[
                rY\,a_v(F)-rY\,a_v(fF).
\]
This is the product rank law for two finite expressions. It
passes to limits, since in fixed dimensions the array
intersection is a finite combination of continuous operations.
If disjoint supports are given only for the limiting objects, relocate all
surplus approximation sites into disjoint fresh sets, preserving
distances to the limits by the isometric permutation action.

For finite-height $X$, $r(vX)=rX$ by Theorem~\ref{sheaflength}(2),
and inclusion follows by monotonicity. Thus
$v(X\cap Y)\subset vX\cap vY$, so evaluation contracts rank
distance and extends by density, with products, inclusion and
$f(vX)\subset v(fX)$ persisting (the last from $f[X]\le[fX]$).
Also $v(f^{-1}Y)\subset f^{-1}(vY)$ by inclusion and the image
assertion. For neutral $X$, $\mathsf h(f[X])=H(X)-H(X\cap\ker f)=0$,
so $f[X]$ is saturated and $f(vX)=v(fX)$. For neutral $X,Y$ the
product is neutral and $[X]+[Y]=[X+Y]$ (the same assertion for
the addition map), giving equality for sums, hence for
intersections by ranks. The inverse image rule follows by
intersecting with an integer graph and projecting, the graph and
all inputs being neutral. These identities extend to the rank
closure of neutral objects.
\end{proof}

For fixed $X,Y$ the function $v\mapsto d_v(X,Y)=\operatorname{dist}(vX,vY)$
is continuous, since at
finite height
\begin{equation}\label{valuedist}
              d_v(X,Y)=2a_v([X]+[Y])-rX-rY
\end{equation}
and the general case follows by uniform approximation. These
pseudometrics are invariant under simultaneous site permutations.
If at a given $v$ they preserve all distances on a class closed
under the integer operations and intersections, then evaluation
commutes with those operations on the class: the inclusion into
the intersection is equality by ranks; evaluating the
intersection with the graph of each integer map (exact rule for
the neutral graph), the ranks of images agree by rank-nullity and
the exact kernel rule; inverse images follow by the same graph
construction.

\begin{corollary}\label{fibreprime}
For a divisor $D\ge0$ of degree $d>0$ the probability
measure $\dd\mathbb P_D=\operatorname{ord}_D\dd\mu/d$ satisfies
\begin{equation}\label{fibreexpectation}
    \mathbb E_D d_v(X,Y)=\lim_{b\downarrow0}d_{bD}(X,Y)
                        \le d_{aD}(X,Y)\qquad(a>0).
\end{equation}
In particular the prime probabilities required in
Section~\ref{exactreturn} can be taken to be $\mathbb P_{D_\pp}$.
\end{corollary}
\begin{proof}
By additivity and monotonicity, rational multiplication and then
squeezing give $\operatorname{ord}_{bD}=b\operatorname{ord}_D$
for all $b>0$. For finite-height $X,Y$ use
Proposition~\ref{lengthagree}, \eqref{sflength} with the addition
map, and \eqref{depthformula}, to obtain
\[
 d_{bD}(X,Y)+rX+rY
   =\frac{2}{bd}\int_\Omega
      \int_0^{b\operatorname{ord}_D(v)}
                  A_{[X]+[Y]}(v,a)\dd a\dd\mu(v).
\]
Monotonicity and right continuity of $A$ give the inequality
and the limit: after division by $b$ the inner integral is at
most the ambient rank times $\operatorname{ord}_D$, and the right
limit at zero agrees a.e.\ with the continuous representative in
\eqref{valuedist}. Pass to all $X,Y$ by the two contractions.
\end{proof}

Thus \eqref{actionzero} controls the means of the actual
evaluation distances uniformly over powers; Theorem~\ref{detector}
below converts a small evaluation distance into proximity to an
element of the stabilizer.

\section{Pure offsets and thin layers}\label{pureplaces}
\sectionopening{In this section, we construct the window offsets of Proposition~\ref{windowoffsets}, define the pure places for a generic $y$, and use moving kernels to subdivide vanishing conditions over them, still under \eqref{twopublic}.}
A point may identify two entire translates of the family. We
obtain a positive mass of such places, then use the kernels of
Section~\ref{moving} to subdivide local conditions on them.

\begin{proposition}\label{windowoffsets}
Work in the system of Theorem~\ref{coordinateproof} with its
measure of places from Section~\ref{conemeasure}. Fix $i$. The divisors $J_i(B)$ of
Proposition~\ref{probeexistence}, for cells $B$, are nonnegative divisors
of that system of degree $|B|$, since divisors of scaled systems are
sequences with the pointwise order and the scaled degree; so
Proposition~\ref{divisorideal} applies to them, with
$\int\operatorname{ord}_{J_i(B)}\dd\mu=|B|$ and with sums and minima
preserved. Then there are a measurable $f\ge0$ on the
places and a measurable map $o$ from $\{f>0\}$ to $Z$ with
\[
 o_*(f\,d\mu)=dz,\qquad \operatorname{ord}_{J_i(B)}=f\,\one_B(o)\quad
 \text{a.e.\ for each fixed cell }B.
\]
\end{proposition}
\begin{proof}
Here $Z=\R\times H$ carries the invariant metric and Haar measure
$dz$ of Section~\ref{geometry}; bounded sets have compact
closure, and $d\mu$ is the measure on places. Choose countable locally finite
partitions $\mathcal P_k$ of $Z$ into cells, each cell of
$\mathcal P_{k+1}$ contained in a cell of $\mathcal P_k$, each cell of
$\mathcal P_k$ a finite union of cells of $\mathcal P_{k+1}$, and with mesh
tending to zero: start from the slabs $[j,j+1)\times H$, cover each
closure by finitely many small balls with null boundary spheres and
disjointify, using that differences of cells are cells.
Remove the null set where any of the countably many partition
cell orders is infinite, setting $f=0$ there. Since $J_i$ is
finitely additive and takes disjoint cells to disjoint divisors, and
$\operatorname{ord}$ is additive and takes minima to minima (so
$\operatorname{ord}_0=0$), $f=\sum_{C\in\mathcal P_k}\operatorname{ord}
_{J_i(C)}$ does not depend on $k$, the term of a cell is the sum of the
terms of its subcells, and at each place at most one term is positive.
For $f(v)>0$ let $B_k(v)$ be the cell of $\mathcal P_k$ with positive term;
these cells are nested. Put $o(v)=\bigcap_k\overline{B_k(v)}$, a single
point. The sets $\{B_k=C\}=\{\operatorname{ord}_{J_i(C)}>0\}$ are
measurable, so $o$ is a limit of measurable step maps, and
$\operatorname{ord}_{J_i(C)}=f\one\{B_k=C\}$ for $C\in\mathcal P_k$, so
$\int_{\{B_k=C\}}f\dd\mu=|C|$.

Let $\nu=o_*(f\,d\mu)$. For compact $K$, $o(v)\in K$ forces $\overline{B_m(v)}$ to meet
$K$, so $\nu(K)\le\sum\{|C|:C\in\mathcal P_m,\ \overline C\cap K\ne\varnothing\}$.
These cells cover $K$, and their union lies in the closed
mesh-radius neighborhood of $K$, which is compact by the height
bound and compactness of the height-zero factor; so the sum tends
to $|K|$ by continuity from above. Hence $\nu$ vanishes on cell boundaries, and
$\nu(\operatorname{int}C)\le|C|\le\nu(\overline C)$ for $C\in\mathcal P_k$
gives $\nu(C)=|C|$; moreover $\{B_k=C\}$ and $\{o\in C\}$ differ by an
$f\,d\mu$-null set. The partition cells together with
$\varnothing$ form a $\pi$-system generating the
Borel sets and covering $Z$ countably, so $\nu=dz$. For a general cell
$B$ let $U_m$ be the union of the cells of $\mathcal P_m$ with closure in
the interior of $B$ and $V_m$ that of the cells meeting $\overline B$.
Additivity with $B\setminus U_m$ and $V_m\setminus B$ gives
$\operatorname{ord}_{J_i(U_m)}\le\operatorname{ord}_{J_i(B)}\le
\operatorname{ord}_{J_i(V_m)}$, that is,
$f\one_{U_m}(o)\le\operatorname{ord}_{J_i(B)}\le f\one_{V_m}(o)$ almost
everywhere, and $\nu(V_m\setminus U_m)\to\nu(\partial B)=0$.
\end{proof}

\subsection{Moving quantiles and pure places}
\sectionopening{In this subsection, we define the meeting divisors $M(r,z,t)$ and the pure places with their offsets, and prove in Proposition~\ref{purecuts} that restrictions of moving divisors to pure loci are moving.}
If $I_y$ is a moving scalar sheaf and $0<t<p_{I_y}$ generically,
both quantiles of Theorem~\ref{quantapprox} are moving divisors:
choose the permutations for the sorted copies on the fixed joint
support of the input data; all sorted approximants are moving by
Section~\ref{movinglift}, and for generic $y$ they are the actual
sorted copies, so the three limits follow from that theorem.

Write $p=rA(1)$ and choose $0<\gamma\le1-p$ so small that
\begin{equation}\label{puregap}
        \operatorname{dist}(A(z),C)\ge\gamma
\end{equation}
for all $z$ and all neutral scalar $C$, by \eqref{robustbound}.
The strict constants $C_y(z)=yA(z)$ satisfy, generically,
$\operatorname{dist}(C_y(z),C_y(z'))=d_A(z,z')$ for all $z,z'$;
we restrict to these indices. For $0<r<\gamma$ define
\begin{equation}\label{meetingquant}
 M(r,z,t)_y=Q^-_{p+r/2}\big([A(z)]+[C_y(t)]\big),
\end{equation}
a moving divisor, since the sheaf in parentheses has rank
$\ge p+\gamma/2$; by modularity and nonnegative heights its sheaf
height is $\le H(A(z))$. Consequently
\begin{equation}\label{meetingcost}
             m_{M(r,z,t)}\le\frac{2H(A(z))}{\gamma-r},
 \qquad
 \{M(r,z,t)_y>0\}
       =\{v:d_v(A(z),C_y(t))<r\}
       \quad\bmod\ \mu ,
\end{equation}
the second by right continuity at depth zero, \eqref{valuedist}
and the a.e.\ agreement of $a_v$ with the original value; the weak
quantile in \eqref{meetingquant} is essential for the strict
inequality.

Call $v$ \emph{pure for $y$ with offset $s$} if
\begin{equation}\label{purecriterion}
             vA(z)=vC_y(zs)\qquad\text{for every }z\in Z.
\end{equation}
Let $P_y(S)$ be the locus with offset in $S$, $P_y=P_y(Z)$. On
$P_y$ the offset $o_y(v)$ is unique, since $v$ preserves distances
of strict constants and $A$ is injective, and
\begin{equation}\label{puretranslation}
       P_{w y}=P_y,\qquad o_{w y}=o_y/w,\qquad
       d_v(A(z),C_y(t))=d_A(zo_y(v),t)\quad(v\in P_y),
\end{equation}
by the definitions and $C_{w y}(z)=C_y(zw)$.

\begin{proposition}\label{purecuts}
For any Borel set $S\subset Z$ the locus $P_y(S)$ is measurable.
For every moving divisor $D$ the restriction
$D|_S$ defined by $(D|_S)_y=\one_{P_y(S)}D_y$ is moving.
There is a finite Borel measure $\nu_D$ on $Z$ such that,
generically, simultaneously for all Borel sets $S$,
\begin{equation}\label{puremass}
          \nu_D(S)=m_{D|_S}=\int_{P_y(S)}D_y\dd\mu.
\end{equation}
Every neighborhood in $Z$ contains a compact set $S$ and admits
a moving divisor $D$ of positive mass with $D=D|_S$.
\end{proposition}
\begin{proof}
Fix $D$. The measurable $y$-dependent loci to which $D_y$ restricts
as a moving divisor are closed under countable unions and
intersections (finite maxima and minima, dominated convergence and
Theorem~\ref{movingkernels}), and include the right side of
\eqref{meetingcost} (take $D\wedge nM(r,z,t)$ and the $L^1$ limit).
For compact nonempty $S$, with dense sequences $(z_j)\subset Z$,
$(s_i)\subset S$ and $r_n\downarrow0$ in $(0,\gamma)$,
\[
 P_y(S)=\bigcap_n\bigcup_i\bigcap_{j\le n}
       \{v:d_v(A(z_j),C_y(z_j s_i))<r_n\}.
\]
($\subset$: continuity at the offset for each finite list;
$\supset$: take a convergent subsequence of the chosen $s_i$ in $S$
and pass to each $z_j$, then to all $z$). This gives
measurability and restriction for compact sets. Open and closed
sets in $Z$ are countable unions of compact sets, and the sets $S$
such that $S$ and $S^c$ have both properties form a
$\sigma$-algebra, since the offset is unique and
$P_y(\bigcap_n S_n)=\bigcap_n P_y(S_n)$ for nonempty lists. This
proves the Borel assertion.

For each $S$ the integral in \eqref{puremass} is generically
$m_{D|_S}$. Impose this for a countable algebra generating the
Borel sets of $Z$ (from a countable base). For each remaining $y$
the integrals form a finite measure, and any two of these agree
everywhere: the sets approximable by algebra sets in the sum of
the two measures form a $\sigma$-algebra (complements, finite
unions, truncated countable unions). For each further fixed $S$
take one parameter satisfying also its mass identity. This proves
\eqref{puremass} with the indicated simultaneity.

For positivity use the window decomposition $f_i,o_i$ of
Proposition~\ref{windowoffsets}, whose proof uses only the
arithmetic divisors and the ideal cone, not moving divisors. For
every positive cell $B$ and fixed $z,\tau$,
\[
 \int_{o_i^{-1}(B)} f_i(v)d_v(A(z),Y_i(z\tau))\dd\mu(v)
         \le |B|\sup_{\sigma\in B}d_A(\sigma,\tau)
\]
by \eqref{fibreexpectation} for $D=J_i(B)$ and
\eqref{probeineq} as $b\downarrow0$. On each slab take a finite
partition into cells of arbitrarily small diameter (finite cover
of its compact closure by balls with null boundary, successive
differences) and choose $\tau$ in the cell; null cells carry no
$f_i\dd\mu$ mass. By the triangle inequality and isometry on
strict constants, replacing $\tau$ by $o_i(v)$ costs at most the
same uniform error inside each integral, and the new integrand is
measurable (approximate $o_i$ by simple maps; continuity in
$\tau$). Summing and letting the mesh decrease, for a.e.\ $v$ with
$f_i(v)>0$,
\[
                     vA(z)=vY_i(zo_i(v)).
\]

Imposing this for a countable dense list of $z$ and using
continuity, for $y=(i,u)$ we get purity a.e.\ on $\{f_i>0\}$ with
$o_y=o_i/u$. Since $(o_i)_*(f_i\dd\mu)$ is Haar measure,
$\mu(P_y(S))>0$ for every compact $S$ of positive Haar measure.
Given a neighborhood of $t$, take a compact subneighborhood $S$
of $t$ with $d_A(s,t)<\gamma/2$ for $s\in S$. By
\eqref{puretranslation} and \eqref{meetingcost},
$D=M(\gamma/2,1,t)|_S$ is positive a.e.\ on $P_y(S)$, so $m_D>0$,
and $D|_S=D$.
\end{proof}

\subsection{Exactness near a generic point}\label{genericallyexact}
\sectionopening{In this subsection, we show in Proposition~\ref{nearregular} that, at places near a generic $y$, regular sheaves have full local rank and evaluation is isometric on prescribed countable systems, and compare translates at pure places in Lemma~\ref{evalexpressions}.}
Say that $v$ is near $y$ if $d_v(A(z),C_y(t))<\gamma/2$
for some $z,t$. By \eqref{valuedist} this is an open set of
places containing $P_y$, the same for every translate $w y$. We
need two exactness assertions.

\begin{proposition}\label{nearregular}
For each fixed regular sheaf $F$, generically
\[
          a_v(F)=p_F\qquad\text{at every place near }y .
\]
For each fixed nonnegative integrable profile $J$, generically
$J=0$ almost everywhere near $y$.
For any prescribed countable collection of regular finite-height
subspaces and elements of $\mathcal A$, evaluation at every
place near generic $y$ is an isometry on the closed system
generated from that collection by integer operations and
intersection, and commutes with those operations there.
\end{proposition}

\begin{proof}
Fix a finite nonnegative Borel measure $\nu$ on the place
space. Claim: $\nu(N_i)=0$ for all but countably many $i$, where
$N_i$ is the near set for $(i,1)$ (unchanged at $(i,u)$, since
$C_{(i,u)}(t)=Y_i(ut)$ and every $t$ is allowed).

For fixed $z,t$ the sets $U_i=\{v:d_v(A(z),Y_i(t))<\gamma/2\}$ are
open. If uncountably many have positive measure, then
$\nu(U_i)>1/n$ for some $n$ and uncountably many $i$. Choose
successive distinct such indices: after finitely many choices,
prescribe the strict constants $Y_j(t)$ for the chosen $j$ in the
substitution theorem and choose the next $i$ outside its countable
exceptional set. This ensures
\[
 \operatorname{dist}(Y_i(t),Y_j(t))
   =\operatorname{dist}(A(t),Y_j(t))\ge\gamma
\]
for every earlier $j$. Evaluation preserves these constant
distances at every place, while a place in $U_i\cap U_j$ would
give a strictly smaller distance by the triangle inequality; so the $U_i$
chosen are disjoint, and choosing more than $n\nu(\Omega)$ indices
contradicts finiteness of $\nu$. For a countable dense list of
pairs $(z,t)$, $N_i$ is the union of the corresponding $U_i$, by
continuity and the strict test. This proves the claim.

For a fixed integrable $J\ge0$ apply the claim to $J\dd\mu$.
For fixed $F$ take $\dd\nu=g_F\dd\mu$ with
\[
 g_F(v)=\int_0^1 R_F(v,a)\dd a ,
\]
finite by Theorem~\ref{sheaflength}(1). The integrand being
nonnegative, nonincreasing and right continuous, $R_F(v,0)=0$ a.e.\
on the near set; by full support, the continuous representative
$a_v(F)$ of $A_F(v,0)$ equals $p_F$ throughout that open
set, and by \eqref{evalupper} at all depths there. The exceptional
index set may depend on the measure or sheaf, which must
therefore be fixed before selecting the new index.
For the final assertion approximate each specified member of
$\mathcal A$ by a sequence in $\mathcal E$ and form the countable
system generated before closure; all terms are regular of finite
height. The first assertion applied to every $[X]+[Y]$, with
\eqref{valuedist} and $p_{[X]+[Y]}=r(X+Y)$, gives isometry on that
system, hence on its closure. The assertion on operations follows
from the paragraph after Theorem~\ref{valuereal}.
\end{proof}

\begin{lemma}\label{evalexpressions}
For any $B\in\mathcal A$ and $\epsilon>0$ there are a finite
set $L\subset Z$ and $\delta>0$ such that generically for all
$v,z,t$,
\begin{equation}\label{closecode}
  \max_{w\in L}d_v(A(wz),C_y(wt))\le\delta
       \quad\Longrightarrow\quad
  d_v(T_zB,yT_tB)\le\epsilon .
\end{equation}
In particular, generically at every pure place,
\begin{equation}\label{pureexpressions}
            v(T_zB)=v(yT_{zo_y(v)}B)\quad(z\in Z).
\end{equation}
\end{lemma}
\begin{proof}
First let $B$ be a finite expression. At every step the two inputs
after the two substitutions have equal ranks, as do their
evaluations, so their distance is twice either directed excess.
On the side with $y$ all intermediate objects are strict
constants, so evaluation preserves every operation. On the other
side:
\begin{enumerate}
\item intersection: the evaluation is contained in the
intersection of evaluations; compare the excess in that direction;
\item image: the evaluated image contains the image of the
evaluation; compare the excess from the strict side;
\item inverse image: the evaluation is contained in the inverse
image of the evaluation.
\end{enumerate}
In each case contraction in directed excess bounds the output by
the sum of the input distances; products give the sum exactly,
permutations preserve distances, strict constants contribute
zero. Thus the output distance is at most the sum over generator
occurrences, uniformly in $z,t$, by the simultaneous isometry of
Section~\ref{movingpoints}. For general $B$ approximate within
$\epsilon/3$ by a finite expression and choose $\delta$ making that
sum $\le\epsilon/3$ on the stated event (with $1\in L$ if
necessary); use contraction and both isometries. The last
assertion follows by imposing the result for $\epsilon=1/n$ and
\eqref{purecriterion}.
\end{proof}

\subsection{Changing a vanishing condition}\label{incrlayers}
\sectionopening{In this subsection, we bound the excess $\mathcal L_k(D',D;B,X)$ of a change in a vanishing condition, and prove in Theorem~\ref{thinchain} and Corollary~\ref{universallayer} that it can be made small relative to $m_D-m_{D'}$.}
Write $U^L$ for a subspace $U$ imposed on each column and $X^R$
for a subspace $X$ imposed on each row of a $k$ by $b$ array.
For $D'\le D$ in the moving cone (generic a.e.\ order) define
\[
 \mathcal L_k(D',D;B,X)=
    e\big(\Gamma_k(B)\cap K_k(D')^L,\ K_k(D)^L+X^R\big),
\]
where $B\in\mathcal A$ has finite height and $b$ coordinates, and
$B,X$ are exterior to the section direction. By
\eqref{movingrank} and \eqref{movingmeet},
$\mathcal L_k(D',D;B,X)\le b(m_D-m_{D'})$. For another exterior $Y$,
\begin{equation}\label{layerchange}
 \mathcal L_k(D',D;B,Y)\le\mathcal L_k(D',D;B,X)
                           +e(X,Y)(m_D-m_{D'}).
\end{equation}
Indeed within $K_k(D')^L$ the last condition from $X$ is
$K_k(D)^L+(K_k(D')\boxtimes X)$ by modularity, and its excess over
the corresponding condition from $Y$ is
\[
       (rK_k(D')-rK_k(D))\,e(X,Y)
\]
by independent products: adding the two conditions replaces
$X,Y$ by $X+Y$ (tensoring on independent sites preserves sums),
and each rank is computed by subtracting the intersection
$K_k(D)\boxtimes X$ or its counterpart. Apply the triangle
inequality for excess.

\proofstep{Restriction to padded columns}
In an array with $b$ columns let $P,V$ be conditions on one
column and $N$ a row condition supported off their combined
sites. In the original lattice (rank strictly increasing on
proper inclusions),
\begin{equation}\label{paddedcolumns}
 P^L\cap(V^L+N^R)=(P\cap V)^L+(P\boxtimes N).
\end{equation}
\begin{proof}
The right side is included. Modularity and independence give
$r(V^L+N^R)=b\,rV+rN^R-rV\,rN$, and likewise with $P+V$ in place
of $V$, so the left side has rank
\[
 b\,rP+b\,rV-b\,r(P+V)+(r(P+V)-rV)rN
 = b\,r(P\cap V)+(rP-r(P\cap V))rN .
\]
On the right the intersection in the sum is
$(P\cap V)\boxtimes N$ by the independent row and column
description, giving the same rank; hence equality.
\end{proof}

\begin{lemma}\label{layerbound}
Fix $D'\le D$ and $B$ as above. Generically, simultaneously
for every $s\in Z$ and every $k$, with $C=yT_sB$ and $J=D_y-D'_y$,
\begin{equation}\label{layerint}
 \mathcal L_k(D',D;B,T_sB)\le
 L_J([B]+[C])-rB\int J\dd\mu
 =\int\int_0^{J(v)}\big(A_{[B]+[C]}(v,a)-rB\big)\dd a\dd\mu(v).
\end{equation}
\end{lemma}
\begin{proof}
Impose \eqref{movingidentity} for both divisors, isometry on
the kernels and strict section spaces for all widths, and on
$B$ with all translates and all relevant operations. Applying
$y$ in the defining excess replaces the two kernels by
$N_k(D'_y),N_k(D_y)$, fixes $\Gamma_k(B)$ and puts the strict
constant $C$ in the last slot; this uses the isometry only on the
indicated generated system. Let $U=D'_y$, $V=D_y$,
$d=\int V\dd\mu$. It suffices to take $k\ge d$: for a larger width
$k'\ge d$, pad the columns by zeros; widening pulls the section and
kernel conditions back exactly, and the sum with $C^R$ pulls back
by \eqref{paddedcolumns} with $P$ the padded column space, $V$
there equal to $N_{k'}(V)$ and $N=C$ (the column sites are
disjoint from those of $C$; the intersection of the two column
conditions is the padded $N_k(V)$, and $P\boxtimes C$ is the padded
row condition). The pullback contracts excess.

Put $G=[B]+[C]$. Take any regular scalar approximants $I$
for $U$ off all the preceding supports, including the section
direction. The spaces $\Gamma_k(B)\cap\mathcal G_k(I)^L$ tend to
the first argument of the evaluated excess; by
Lemma~\ref{sfsaturated} and \eqref{sfgammafibre} they are the
sections of $I\boxtimes[B]$, contained in the sections of
$P=I\boxtimes G+[C]$, which also contain $C^R$.

By independence $e(C^R,N_k(V)^L)=rC\,d$, so by
\eqref{vanboth}, submodularity of lengths and $I\boxtimes[C]\le
(I\boxtimes G)\cap[C]$, the excess before the limit is at most
\[
     L_V(P)-rC\,d
       \le L_V(I\boxtimes G)-L_V(I\boxtimes[C]),
\]
using $L_V([C])=rC\,d$ (saturation). The convolution law gives
\[
   L_V(I\boxtimes G)\le p_I L_J(G)+p_G L_U(I),\qquad
   L_V(I\boxtimes[C])=rC\,L_V(I),
\]
the first by $(V-e-f)_+\le(U-e)_++(J-f)_+$ on the two local
orders. Finally $L_V(I)\to\int J\dd\mu$, since
$L_V(I)\ge p_I d-\mathsf h(I)$ by \eqref{lengthfi} and
$L_V(I)\le L_U(I)+p_I\int J\dd\mu$. Take the limit and use $rC=rB$.
\end{proof}

\begin{theorem}\label{thinchain}
Let $D'\le D$ agree generically almost everywhere off $P_y(S)$
for a nonempty compact set $S\subset Z$. There is a countable
collection $\mathcal D$ of moving divisors, chosen before
$B$ and $\epsilon$, such that for every exterior $B\in\mathcal A$
of finite height and every $\epsilon>0$ there is a finite chain
\[
 D'=D_0\le D_1\le\cdots\le D_m=D,\qquad
 D_j\in\mathcal D,\qquad s_j\in S\quad(1\le j\le m)
\]
with
\begin{equation}\label{chaincost}
          \sum_{j=1}^m\sup_k
            \mathcal L_k(D_{j-1},D_j;B,T_{s_j}B)<\epsilon .
\end{equation}
\end{theorem}

\begin{proof}
Fix a sequence of finite Borel partitions of $S$ into nonempty
pieces of mesh tending to zero, with a designated point $s_i$ in
each piece $S_i$, so fine that $d_A(s,s_i)<\gamma/2$ for
$s\in S_i$. For each partition, $n\ge1$ and $i$ form
\[
       M_{ni}=M(\gamma/2,z_{-n},z_{-n}s_i)|_{S_i}.
\]
By \eqref{puretranslation} and \eqref{meetingcost}, generically
$\{(M_{ni})_y>0\}=P_y(S_i)$ mod null sets, and
$m_{M_{ni}}\ll e^{-n}$ by \eqref{actualheight}. Let $\mathcal D$
consist of $D',D$ and all
\[
           D\wedge\Big(D'+\sum_i l_i M_{ni}\Big),
             \qquad l_i\in\mathbb Z_{\ge0},
\]
over the indicated choices.

Choose $\eta>0$ with $\eta m_D<\epsilon/3$. For the given $B$
take a partition so fine that
$\operatorname{dist}(T_sB,T_{s_i}B)<\eta$ for $s\in S_i$.
Impose at a single parameter $y$ the countable list of support
and mass assertions above, \eqref{pureexpressions} for $B$,
\eqref{layerint} for every successive pair obtained by increasing
one $l_i$ at a time, and the lattice and sum formulas defining
$\mathcal D$. Put $G_i=[B]+[yT_{s_i}B]$. On $P_y(S_i)$,
\[
  d_v(B,yT_{s_i}B)=\operatorname{dist}(T_{o_y(v)}B,T_{s_i}B)<\eta
\]
by \eqref{pureexpressions} and isometry on the translates and
on strict constants; hence $A_{G_i}(v,0)-rB\le\eta/2$ a.e.\ there,
by \eqref{valuedist}.

For fixed $n$, start at $D'$ and cycle repeatedly through all
$i$, adding $M_{ni}$ and taking the minimum with $D$ at each step.
A step with label $s_i$ increases the profile by some
$0\le J\le(M_{ni})_y$ supported on $P_y(S_i)$ mod null sets, so its
cost, uniformly in $k$, is at most
\[
 \int J(v)\left(\eta/2+
       A_{G_i}(v,(M_{ni})_y(v))-A_{G_i}(v,0)\right)\dd\mu(v)
\]
by \eqref{layerint} and monotonicity. The sum over any number of
cycles is bounded by
\[
 \frac\eta2 m_D+
  \sum_i\int D_y(v)
    \left(A_{G_i}(v,(M_{ni})_y(v))-A_{G_i}(v,0)\right)\dd\mu(v).
\]
For each $i$, $(M_{ni})_y\to0$ a.e.\ by summability
of the masses, so the sum of integrals tends to zero by right
continuity and domination by $bD_y$. Fix $n$ with this bound
$<\epsilon/2$. For this $n$ the profiles after complete cycles
increase to $D_y$ a.e.\ (positive support property on the
partition and the hypothesis off $P_y(S)$), hence in $L^1$. After
sufficiently many cycles add $D$ as final endpoint with any label
in $S$; the remaining error is at most $b$ times the remaining
mass difference, which can be made $<\epsilon/2$.
\end{proof}

\begin{corollary}\label{universallayer}
There is a countable set of moving divisors such that for every
test $B$ as in Theorem~\ref{thinchain} and $\epsilon>0$, two
members $D'\le D$ have $m_D>m_{D'}$ and
\[
        \sup_k\mathcal L_k(D',D;B,B)
                        \le\epsilon(m_D-m_{D'}).
\]
\end{corollary}
\begin{proof}
Take compact sets shrinking to $1$ with positive-mass divisors
supported over them (Proposition~\ref{purecuts}), and unite the
collections of Theorem~\ref{thinchain} for the intervals from zero
to these divisors. Choose a member of the sequence with
$\operatorname{dist}(T_sB,B)<\epsilon/2$ on the compact set; if the
terminal mass is $m$, take a chain of total error $<\epsilon m/2$. By
\eqref{layerchange}, replacing every label by $B$ costs
$\le\epsilon m/2$ in total, so some positive-mass increment gives
the assertion.
\end{proof}

\section{Separating two systems of local conditions}\label{beforeperiod}
\sectionopening{In this section, we compare two evaluation maps at a place $v$ on moving kernels, and prove in Theorem~\ref{separatedlimits} that separated translates of kernels have additive codimensions in the limit, still under \eqref{twopublic}.}
Fix a place $v$. For a subspace $N$ of width $k$ supported on
the section sites write $cN=k-rN$. We compare the maps, with
values in the same fibre,
\[
       xB=v(T_z B),\qquad x'B=v(T_{z'}B)
                \quad\text{or}\quad x'B=v(yT_{z'}B),
\]
in the second case only on data where the generic substitution
is isometric. The maps preserve ranks and order, contract
directed excess, and agree on the strict constants in their
domains; by the inclusions and the product rank law of
Theorem~\ref{valuereal} they preserve independent products and
sums of independent conditions (e.g.\
$x(U\boxtimes V)\subset xU\boxtimes xV$, both of rank $rU\,rV$).
Let $\varphi$ be the common map on strict constants; thus
$r\varphi\Gamma_k(B)=r\Gamma_k(B)$. Tests $B$ are always chosen
off the section sites.

\subsection{A lower bound independent of the vanishing condition}
\sectionopening{In this subsection, we prove in Lemma~\ref{filling} and Corollary~\ref{filllarge} a lower bound for the excess of evaluated section spaces over any section-site condition, uniform in that condition.}
The next scalar calculation is also used for other maps
$\varphi$ preserving ranks, sums and intersections of strict
section spaces and commuting with the independent copy
permutations fixing the section sites. The only height recursion
it needs is for replacing a subquotient by its product with an
independent scalar factor, which follows from \eqref{cornerexact}
with weights zero.

\begin{lemma}[Filling by scalar sections]\label{filling}
For each fixed exterior regular scalar test $B$ of finite height of rank $p$ and every $\eta>0$,
for all sufficiently large $n$ and all section-site $N$ of width $n$,
\[
        e(\varphi\Gamma_n(B),N)\ge(p-\eta)c(N)-\eta .
\]
\end{lemma}
\begin{proof}
Take $m$ independent copies $B_i$ by moving the exterior sites. Sort them in decreasing order
by the recursion
\[
 S_{m+1,j}=S_{m,j}+(S_{m,j-1}\cap B_{m+1}),\qquad
 S_{m,0}=\top,\quad S_{m,j}=0\quad(j>m).
\]
The output is nested by induction, and on any list the procedure
preserves the sum of ranks: at an insertion the new $j$th rank is
the old one plus the difference of the ranks of the intersections
with the inserted object at $j-1,j$, and these telescope. For the
copies, independence gives
\begin{align*}
 rS_{m,j}&=\beta_{m,j}(p)=\Pr\{\operatorname{Bin}(m,p)\ge j\},\\
 H(S_{m,j})&=m H(B)\Pr\{\operatorname{Bin}(m-1,p)=j-1\},
                                      \quad 1\le j\le m .
\end{align*}
For the second, the height at the next stage is
$(1-p)H(S_{m,j})+pH(S_{m,j-1})+
 H(B)(\beta_{m,j-1}(p)-\beta_{m,j}(p))$, and the binomial
recurrence gives the formula, including endpoints.

For any fixed regular exterior scalar $A$ of finite height,
\eqref{sectionformula} gives
$r\Gamma_n(A)=n rA-H(A)+o(1)$ as $n\to\infty$, bounded above
by $n rA$ and below by $n rA-H(A)$ by \eqref{variational}.
Put $G_i=\varphi\Gamma_n(B_i)$ and sort $G_i\cap N$. The outputs
lie in $N$ and in the sorted $G_i$, which lie in the evaluated
sections of $S_{m,j}$ by the compatibility assumptions. Hence
\[
 m\,r(G_1\cap N)\le\sum_{j=1}^m \min(rN,n\beta_{m,j}(p)).
\]
At fixed $n,N$ divide by $m$ and split at $j=(p+\xi)m$: the upper
tail is $O(n/(m\xi^2))$ by Chebyshev, the rest is $\le(p+\xi)rN$.
Letting $m\to\infty$, then $\xi\downarrow0$, gives
$e(G_1,N)\ge p c(N)-H(B)$.

To remove the constant, take $0<\lambda<p$ and
$j=\lceil(p-\lambda)m\rceil$. Fix $m$ so large that
$\beta_{m,j}(p)\ge1-\lambda$ and $H(S_{m,j})\le\lambda$: by Markov
applied to the negative exponential,
\[
 \Pr\{\operatorname{Bin}(M,p)<(p-\lambda/2)M\}\le
 \big(e^{t(p-\lambda/2)}(1-p+pe^{-t})\big)^M,
\]
whose base has derivative $-\lambda/2$ at $t=0$, hence is $<1$ for
small $t>0$; apply this with $M=m-1$. For this $m$ the sum of the
(nonnegative) rank gaps between the sorted $G_i$ and the evaluated
sections of $S_{m,j}$ tends to zero as $n\to\infty$, since
$\sum_j\beta_{m,j}(p)=mp$ and $\sum_jH(S_{m,j})=mH(B)$. So for
large $n$ the preceding bound applied to $S_{m,j}$ shows that the
$j$th sorted space has excess over $N$ at least
$(1-\lambda)c(N)-2\lambda$.

Replacing a pair by its sum and intersection does not increase
the sum of excesses over $N$ (rank modularity on the intersections
with $N$), and each insertion is a sequence of such replacements,
passing the intersection down the nested list. Hence
\[
 m e(G_1,N)\ge j\big((1-\lambda)c(N)-2\lambda\big).
\]
As $j/m\in[p-\lambda,1]$, taking $\lambda=\eta/2$ gives the
bound if $p>\eta/2$; otherwise nonnegativity suffices. The choice
of $n$ is independent of $N$.
\end{proof}

\begin{corollary}\label{filllarge}
For any fixed exterior regular $B$ of finite height in $a$
coordinates, of rank $b$, given $\eta>0$, eventually in $k$
simultaneously for all places and all section-site $N$,
\begin{equation}\label{filln}
       e(\varphi\Gamma_k(B),N^L)\ge (b-\eta)cN-\eta .
\end{equation}
\end{corollary}
\begin{proof}
The case $a=0$ is immediate. Take the strict graph
$\Phi:Q^a\to W$ of \eqref{newpack} on a fresh site, $rQ=1/a$, and
let $B_*=\Phi(B\cap Q^a)$, regular of finite height and rank $b/a$.
Then
\[
       \Gamma_k(B_*)\subset
       \Phi^k\big(\Gamma_k(B)\cap Q^{ka}\big).
\]
Indeed on the graph, output in $B_*$ forces input in $B$; apply
order preservation of sections, \eqref{secpreimage} to both
projections, and compatibility with intersection by the strict
graph, whose sections are the full repeated graph, projecting
onto every output. This proves the inclusion.

All objects in this inclusion are strict, so evaluation preserves
it, and the evaluated graph is again an isomorphism of the
indicated spaces. It maps $N^L\cap(\varphi Q)^{ka}$ onto $N$, even
for $N$ given only in the fibre: the independent product of $N$
with the evaluated graph projects injectively into the input and
output spaces, all three of rank $rN$. By independence of the
fresh site, intersecting $\varphi\Gamma_k(B)$ and $N^L$ with
$(\varphi Q)^{ka}$ divides their ranks and the rank of their
intersection by $a$. The scalar bound for $B_*$ with tolerance
$\eta/a$ gives \eqref{filln}.
\end{proof}

\subsection{Rank losses in two filtrations}\label{twofiltrations}
\sectionopening{In this subsection, we control the rank defect $\Delta(N)$ along evaluated kernels, and prove in Proposition~\ref{seploss} that two changes of conditions separated by a test lose rank additively.}
Fix an exterior finite-height test $B\in\mathcal A$ and write
$G=\varphi\Gamma_k(B)$, $b=rB$. Put
\[
              \Delta(N)=e(G,N^L)-b cN .
\]
For any sequence with bounded $cN$, \eqref{filln} gives
$\liminf\Delta(N)\ge0$. For each fixed moving divisor $D$,
\begin{equation}\label{flatlimits}
 \Delta(xK_k(D))\longrightarrow0,\qquad
 e(\Gamma_k(B),K_k(D)^L)-e(G,(xK_k(D))^L)\longrightarrow0 ,
\end{equation}
and likewise with $x'$ in place of $x$. Indeed by contraction the
second excess is bounded by the first, which at a fresh generic
substitution equals $e(\Gamma_k(B),N_k(D_y)^L)$ by
\eqref{movingidentity} and isometry, and this is
$\le L_{D_y}([B])=b m_D$ by \eqref{vanboth} and saturation; now use
$c(xK_k(D))=\min(k,m_D)$. The first limit in \eqref{flatlimits}
persists for fixed finite sums and intersections of such
sequences: each codimension remains bounded and
\[
 \Delta(U+V)+\Delta(U\cap V)\le\Delta(U)+\Delta(V)
\]
by rank modularity on the intersections with $G$; both lower
limits are nonnegative, so both new limits are zero.

Two consequences of independence are used below. For
$W_0\subset W$ on the section sites, a condition $X^R$ off those
sites has rank $(rW-rW_0)rX$ in $W^L/W_0^L$, and sums and
intersections of conditions there are the conditions of the sums
and intersections: restrict to $W\boxtimes X$ and subtract
$W_0\boxtimes X$; for sums use the product law and modularity
before the quotient, for intersections the same two ranks and the
sum in the quotient. Also
\begin{equation}\label{rectw}
 (U^L+X^R)\cap(V^L+X^R)=(U\cap V)^L+X^R ,
\end{equation}
since the inclusion $\supset$ has equal ranks by the preceding
rank law and modularity for $U,V,U+V$.

\begin{proposition}\label{seploss}
Suppose $D'\le D$, $E'\le E$ change only over the respective
compact sets $S,S'\subset Z$ as in Theorem~\ref{thinchain}.
Suppose some exterior test $B\in\mathcal A$ of finite height
satisfies
\[
                  e(xT_s B,x'T_t B)\ge d>0
                      \qquad(s\in S,\ t\in S').
\]
Let $R$ be any fixed finite (possibly empty) intersection of
evaluated moving kernels in the same section direction, the
evaluations being in the common fibre at $v$, of the specified
kinds on their simultaneous domains.
Set $U_0=R\cap xK_k(D')$, $U_*=R\cap xK_k(D)$,
$V_0=x'K_k(E')$, $V_*=x'K_k(E)$. Then
\begin{equation}\label{overlaploss}
       r(U_0\cap V_0)-r\big((U_*\cap V_0)+(U_0\cap V_*)\big)
                    \longrightarrow0 .
\end{equation}
For the mixed pair the assertion uses genericity for the
specified data and the countable collections in
Theorem~\ref{thinchain}, uniformly in the choice of $z,z',v$.
The threshold in $k$ may depend on these choices.
\end{proposition}

\begin{proof}
If one compact set is empty, the corresponding divisors
coincide; otherwise take chains for the two intervals with costs
$<\epsilon$ for $B$, and set
\[
 U_i=R\cap xK_k(D_i),\quad V_j=x'K_k(E_j),\quad
 X_i=xT_{s_i}B,\quad Y_j=x'T_{t_j}B ,
\]
the last terms being $U_*,V_*$. For these fixed chains
\begin{align}
 \sum_i e(G\cap U_{i-1}^L,U_i^L+X_i^R)&\le\epsilon+o(1),
                                      \label{transchain}\\
 \sum_j e(G\cap V_{j-1}^L,V_j^L+Y_j^R)&\le\epsilon+o(1).
                                      \notag
\end{align}
For $R=\top$ apply the relevant evaluation to the unevaluated
layer: the target sum is preserved by independence, and the
source may increase when intersecting after evaluation, by
exactly the second difference in \eqref{flatlimits} for the lower
divisor; sum over the finitely many layers. Intersecting the first
chain with $R$ preserves its bound by \eqref{rectw}, the new
source lying in $R^L$.

For a pair of steps put
\[
 W=U_{i-1}\cap V_{j-1},\quad
 W_0=(U_i\cap V_{j-1})+(U_{i-1}\cap V_j),\quad
 d_{ij}=rW-rW_0 .
\]
In $W^L/W_0^L$ the image of $G\cap W^L$ has rank
$b d_{ij}+\Delta(W_0)-\Delta(W)$ (by subtraction), the intersection
of the two label conditions has rank $d_{ij}r(X_i\cap Y_j)$, and the
excess over that intersection is at most the sum of the two
excesses, so
\begin{align*}
 d_{ij}e(X_i,Y_j)\le{}&
 e(G\cap W^L,W_0^L+X_i^R)+e(G\cap W^L,W_0^L+Y_j^R)\\
 &+\Delta(W)-\Delta(W_0).
\end{align*}
For fixed $i$ the first errors telescope in $j$: with
$P=U_i^L+X_i^R$ and $W'=U_{i-1}\cap V_j$,
$(P+{W'}^L)\cap V_{j-1}^L=W_0^L+(X_i^R\cap V_{j-1}^L)$
by \eqref{rectw} and modularity, so the first error equals
$e(G\cap W^L,P+{W'}^L)$, which is at most
\[
                 e(G\cap W^L,P)-e(G\cap{W'}^L,P),
\]
since $G\cap{W'}^L$ lies in both $G\cap W^L$ and $ {W'}^L$.
The other errors telescope in $i$, and all defects tend to zero
by \eqref{flatlimits} and its stability. Summing and using
\eqref{transchain} gives $d\limsup_k\sum_{ij}d_{ij}\le 2\epsilon$.
By modularity $d_{ij}$ is the mixed difference of
$r(U_i\cap V_j)$, so $\sum_{ij}d_{ij}$ is the left side of
\eqref{overlaploss}, independently of the chains. Let
$\epsilon\downarrow0$ through a sequence.
\end{proof}

\subsection{Stabilizers and separated conditions}
\sectionopening{In this subsection, we define the stabilizer $H_v$ at a place and prove Theorem~\ref{separatedlimits}, the additivity of codimensions for kernels translated by elements separated modulo $H_v$ or pure offsets.}
Define the stabilizer at a place by
\begin{equation}\label{actualstab}
 H_v=\{u\in Z:v(T_uB)=vB\text{ for every }B\in\mathcal A\}.
\end{equation}
It is a closed subgroup, since $T$ acts continuously on the
invariant class $\mathcal A$ and evaluation is a contraction. For
the two ordinary evaluations, $xT_s=x'T_t$ on $\mathcal A$ iff
$(zs)^{-1}z't\in H_v$. We do not assume that equality on the
individual letters characterizes $H_v$.

\begin{theorem}\label{separatedlimits}
Let $D_i=D_i|_{S_i}$ for a fixed finite list of compact sets
$S_i$. At a place $v$ fix $z_i\in Z$ such that
\[
       (z_i s)^{-1}z_j t\notin H_v
        \quad(s\in S_i,\ t\in S_j,\ i\ne j).
\]
Then
\begin{equation}\label{sepcor}
        c\left(\bigcap_i v(T_{z_i} K_k(D_i))\right)
                         \longrightarrow\sum_i m_{D_i}.
\end{equation}
For two conditions $D=D|_S$, $E=E|_{S'}$ use the mixed pair
of evaluations. Generically for all $v,z,z'$ for which no
$(zs)^{-1}z't$ with $s\in S,t\in S'$ is a pure offset at $v$
for $y$, one has
\begin{equation}\label{mixcor}
        c\big(xK_k(D)\cap x'K_k(E)\big)\longrightarrow m_D+m_E .
\end{equation}
\end{theorem}
\begin{proof}
For each ordinary pair and each $s,t$ as in the hypothesis, rank
density and contraction give a separating finite expression,
placed off the section sites by a simultaneous permutation; its
excess is $>0$ (the two ranks being equal) and continuous in
$s,t$. A finite subcover and the direct sum of the corresponding
tests give one finite-height $B$ with a uniform positive lower
bound on the compact product. In the mixed case the same holds
with a direct sum of letters $A(w)$, $w$ in a fixed countable
dense set, since equality for all such letters would give
\eqref{purecriterion} at the indicated offset. Impose isometry of
the substitution on all such finite sums, their translates,
sections and the chains in Proposition~\ref{seploss} for a
sequence of tolerances: a countable prescription before choosing
$v,z,z'$.

With zero lower divisors in Proposition~\ref{seploss}, the
resulting difference is
\[
 e(R,x'K_k(E))-e(R\cap xK_k(D),x'K_k(E)).
\]
Thus intersecting $R$ with an additional separated kernel changes
the excess over the specified last one by $o(1)$. Starting from
$R=\top$ and inserting the kernels one at a time, each new kernel
costs its full corank up to $o(1)$, proving both limits.
\end{proof}

\section{Uniform width and a criterion for return}\label{widthproof}
\sectionopening{In this section, we make the separation limits of Theorem~\ref{separatedlimits} uniform in the place and translations, and deduce a single criterion for returns and the exact prime periods of Theorem~\ref{primeperiods}, still under \eqref{twopublic}.}
The limits of Theorem~\ref{separatedlimits} may depend on the
place and the two translations. We bound the loss above a fixed
width uniformly in these parameters, to pass from asymptotic
separation to a single test. In this section a \emph{regular
profile} is a nonnegative integrable function admitting the
approximants \eqref{vanapprox}.

\subsection{Testing a rank inequality by lengths}
\sectionopening{In this subsection, we prove in Lemma~\ref{lengthtesting} that a lower bound for the lengths $L_J(F)$ over all regular profiles $J$ gives the same lower bound for $a_v(F)$ at every place.}
\begin{lemma}\label{lengthtesting}
Let $F$ be a regular sheaf in $a>0$ coordinates. If
\[
           L_J(F)\ge c\int J\dd\mu
                    \qquad\text{for every regular profile }J ,
\]
then $a_v(F)\ge c$ at every place $v$.
\end{lemma}
\begin{proof}
We may suppose $c>0$. By Proposition~\ref{purecuts} and the
definition of moving divisors some regular $J$ has positive mass;
since $A_F\le p_F$, $c\le p_F$.

Take a fresh strict graph $\Phi:Q^a\to W$ as in the proof of
Corollary~\ref{filllarge}, and let $G$ be $[\Phi]$ with input
restricted to $F$ (in a presentation of $F$, adjoin the graph
variable with input equated to the presented output). By
Lemma~\ref{sfsaturated} its first projection is
$F\cap[Q]^a=[Q]\boxtimes F$: the graph projects onto $[Q]^a$, since
the two maps in \eqref{newpack} have neutral graph and the integer
projections are exact on neutral subspaces (equivalently, each
projection image of the full graph has height zero and the rank of
its saturation, hence is saturated). The second projection of $G$
is a regular scalar sheaf $F_*$.

For either projection $f$, Proposition~\ref{submodlaw}(2)
applied to $0\le G\le[\Phi]$ first on the lower and then on
the upper interval gives
\[
 \Theta_{fG}\le\Theta_G,\qquad
 \Theta_{f[\Phi]}-\Theta_{fG}\le\Theta_{[\Phi]}-\Theta_G .
\]
The full graph and its two projections are saturated of rank
one, so $\Theta_{f[\Phi]}=\Theta_{[\Phi]}$ and equality holds
throughout. Right differentiation and the independent product law
give
\[
            A_{F_*}=A_F/a,\qquad p_{F_*}=p_F/a ,
\]
the rank identity also following from injectivity of both
projections on the graph and the product rank law.

If $a_v(F)<t<c$ somewhere, this strict inequality holds on a
nonempty open set by continuity, of positive measure by full
support, and a.e.\ there $A_F(v,0)<t$. By right continuity $J=Q^-_{t/a}(F_*)$ is positive on
a set of positive measure, and it is regular by
Theorem~\ref{quantapprox}. But $A_F(v,e)<t$ for $0\le e<J(v)$ a.e.,
so $L_J(F)\le t\int J\dd\mu$, a contradiction.
\end{proof}

A further consequence of the section formulas: if
$F=\sum_{\lambda}[Y_\lambda]$ is a finite sum of regular
saturated sheaves on exterior sites, then for fixed regular
$J$, as $l\to\infty$,
\begin{equation}\label{generationlength}
 e\left(\sum_\lambda \Gamma_l(Y_\lambda),N_l(J)^a\right)
                    \ge L_J(F)-o(1).
\end{equation}
Indeed, for the direct sum $P$ of these sheaves and the addition
map $f$, the image of the sections lies in $\mathcal G_l(F)$ by the
lift definition, and has rank
\[
 r\mathcal G_l(P)-r\mathcal G_l(P\cap[\ker f])
 =l p_F-\mathsf h(F)+o(1)=r\mathcal G_l(F)+o(1)
\]
by \eqref{sfgammafibre}, \eqref{sfsec}, \eqref{sheaffibre} and
$h^1\to0$. Conclude by \eqref{vanboth}.

\subsection{Two arrays of sections}
\sectionopening{In this subsection, we define the section arrays $U_k(K)$ and $V_l(K)$ built from blocks of independent letters, bound the excess of $V_l(K)$ from below in Lemma~\ref{reversewords}, and deduce a corank bound in Proposition~\ref{firstarray}.}
Put $A=A(1)$. Use $m$ disjoint blocks of $j$ sites, each site
standing for a disjoint copy of the countable support of the
entire family, made by fixed permutations $g_i$ fixing the
section sites. At the $i$th site put
\[
       A_i=g_i A,\qquad X_i=g_i X(i),\qquad
       X(i)=A(z_i)\quad\text{or}\quad C_y(z_i),
\]
in the latter case assuming the strict letter has rank $p$.
Indices in $R$ select the first letter, those in $T$ the second;
$A_R=\bigcap_{i\in R}A_i$, $X_T=\bigcap_{i\in T}X_i$ (empty
intersection full). Let
\[
 \mathcal W(K)=\{(R,T):R\cap T=\varnothing,\
 |(R\cup T)\cap\text{block}|\ge K\text{ for each block}\}.
\]
With a second section direction $\tau$ off all indicated supports
and independent of the first, define
\begin{align*}
 U_k(K)&=\sum_{\mathcal W(K)}\big(\Gamma_k(A_R)\cap X_T^k\big),\\
 V_l(K)&=\sum_{\mathcal W(K)}\big(A_R^l\cap\Gamma_l^\tau(X_T)\big),
\end{align*}
as sums of subspaces (for the height or length formulas the sheaf
sums are specified separately). Put
$\theta(K)=m\Pr\{\operatorname{Bin}(j,p+\gamma/4)<K\}$.

\begin{lemma}\label{reversewords}
For any fixed regular profile $J$ of mass $b$ and
$N=N_l^\tau(J)$,
\[
                 e(V_l(K),N)\ge (1-\theta(K))b-o(1)
                        \qquad(l\to\infty).
\]
\end{lemma}

\begin{proof}
Choose a fresh generic point $x$ such that the substitution is
isometric on the data defining these excesses for all $l$
(fixing the strict constants $\Gamma_l^\tau(X_T)$ and $N$), $J=0$
a.e.\ near $x$ (Proposition~\ref{nearregular}), and $x$ fixes each
strict $X(i)$ and preserves its distance from $A$. Set
$B_i=g_i C_x(1)$. For a.e.\ $v$ with $J(v)>0$,
\[
      r(vB_i+vX_i)=p+\tfrac12d_v(B_i,X_i)\ge p+\gamma/4
\]
(for a translated letter: the definition of being outside the near
set and permutation invariance; for a strict letter:
\eqref{puregap} and preservation of strict distances).

Since the $B_i$ are strict, under $x$ the first argument becomes
the sum of the sections of $Y_{RT}=B_R\cap X_T$. Put
$P=\sum_{\mathcal W(K)}[Y_{RT}]$. Claim: $a_v(P)\ge1-\theta(K)$ at the
preceding places. By \eqref{alphalaws}, the selections being on
disjoint sites, the image is the sum of the intersections of the
selected fibre letters; on each chosen set of sites, summing over
the two choices gives the intersection of the $vB_i+vX_i$ there,
by distributivity on independent sites. In a single block the
sum over sets of size $\ge K$ has rank
$\Pr\{\ge K\text{ successes}\}$ in independent trials with
probabilities $r(vB_i+vX_i)$: inserting the last site replaces the
old $K$th space by its sum with the intersection of the old
$(K-1)$st space with the new factor, and modularity, nesting and
independence give the probability recursion. Between blocks take
independent products. The resulting rank increases with each
success probability, and its defect is bounded by the sum of the
failure probabilities, proving the claim.

Since $A_P(v,a)\ge a_v(P)$, $L_J(P)\ge(1-\theta(K))b$. Apply
\eqref{generationlength} to the substituted sum and use the
original excess equality.
\end{proof}

\proofstep{The rank cost of removing scalar conditions}
For $h\ge0$ write $P_h(A)$ for the largest maximizer
of $h\,rU-H(U)$ on $[0,A]$, given by Lemma~\ref{hn}.
It has slopes $\ge-h$ (compare with every $U\le P_h(A)$), and by
uniqueness it is invariant under permutations fixing the sites of
$A$, so uses no new sites. To bound the rank cost of replacing the
factors by these steps we use an elementary fact in the original
lattice. Let $B_i^-\le B_i$ be scalar pairs on mutually
independent sites $i\in I$, $\delta_i=rB_i-rB_i^-$, with $I$ and
the index set of $j$ finite; write $B_S=\bigcap_{i\in S}B_i$ and
$BX=B^k\cap X$ in arity $k$. Take $G_j\le N$ off the sites of
$S_j\subset I$, and $H_*$ off all of $I$. Assume $Y\supset H_*$
contains
$B_T B^-_{S_j\setminus T}G_j$ for every $T\subset S_j$
of size at most $b$. Then for $X=\sum_j B_{S_j}G_j$,
\begin{equation}\label{earlydeletion}
 e(X,Y)\le\exp\!\left(3\sum_i\delta_i-b\right)e(N,H_*).
\end{equation}
\begin{proof}
Use $e(U,V)=r(U+V)-rV$. For $P,Q$ independent of a
scalar pair $B^-\le B$, independence gives
\[
 e(BP,B^-P+BQ)=(rB-rB^-)\,e(P,Q).
\]
Indeed subtract $e(B^-P,BQ)=e(B^-P,B^-Q)=rB^-e(P,Q)$ (by
intersection) from $e(BP,BQ)=rB\,e(P,Q)$; here a disjoint scalar
factor distributes over sums of objects away from its sites, as
$BP+BQ\subset B(P+Q)$ has rank
$rB(rP+rQ-r(P\cap Q))=rB\,r(P+Q)$ by the intersection identity,
modularity and independence.

We prove the sharper factor $e^{-b}\prod_i(1+\exp(1)\delta_i)$ by
induction. For $b<0$ the trivial bound suffices; with no sites and
$b\ge0$ all terms lie in $Y$. Remove $i$: let $X_1$ be the sum of
the terms using $i$ with its factor omitted, $X_2$ the result of
replacing that factor by $B_i^-$ wherever present in $X$, and $Y_1$
the sum of $H_*$ and the allowed replacements in $X_1$ with bound
$b-1$. Then $B_iY_1\le Y$, $B_i^-X_1\le X_2$, and
\[
 e(X,Y)=e(X_2,Y)+e(B_iX_1,Y+X_2)
       \le e(X_2,Y)+\delta_i e(X_1,Y_1).
\]
In $X_2$ absorb the fixed factors into their $G_j$; the bounds
$b$ and $b-1$ give the product. Finally
$1+\exp(1)\delta_i\le\exp(3\delta_i)$.
\end{proof}

\begin{proposition}\label{firstarray}
Let $P_i=P_h(A_i)$ for $h\ge0$, and let $\delta=p-rP_i$.
If $mjh\le w\le k$ and $n\ge0$ is integral then at every place
\begin{equation}\label{leadbound}
 c\big(vT_k(w)+vU_k(K)\big)
   \le(k-w)\big(\theta(K+n)+\exp(3mj\delta-n)\big).
\end{equation}
\end{proposition}
\begin{proof}
Set $T_0=T_k(w)$ and form the regular sheaf
\[
 F=[T_0]+\sum_{\mathcal W(K)}[\Gamma_k(A_R)\cap X_T^k].
\]
By monotonicity and \eqref{alphalaws}, $\alpha_v(F)$ lies in the
sum on the left of \eqref{leadbound}; we apply
Lemma~\ref{lengthtesting} to $F$. Fix a regular profile $J$ of mass
$b$, let $l\ge b$ increase, and put $N=N_l^\tau(J)$, supported on
the $\tau$-direction alone: as $L_J$ is invariant under site
permutations, the approximants of $J$ may be moved off the given
countable set of sites, and the uniqueness argument following
\eqref{finitevancost} applies. Put
\[
      V^-=\sum_{\mathcal W(K)}
            Y_{RT},\qquad Y_{RT}=P_R^l\cap\Gamma_l^\tau(X_T).
\]
The rank estimate \eqref{earlydeletion}, with bound $n$, gives
\[
       e(V_l(K+n),V^-+N)\le b\exp(3mj\delta-n).
\]
Here the input pairs are $P_i\subset A_i$, the upper ambient object
is full, the fixed subspace is $N$ of corank $b$, and the factors
$G_{RT}=\Gamma_l^\tau(X_T)$ are independent of the sites of $R$;
deleting up to $n$ first letters leaves $\ge K$ selected indices in
every block, so all required replacements lie in $V^-$. By
Lemma~\ref{reversewords} and subadditivity,
\begin{equation}\label{prunedreverse}
 e(V^-,N)\ge b\big(1-\theta(K+n)-\exp(3mj\delta-n)\big)-o(1).
\end{equation}

The direct sum of the $[Y_{RT}]$ and $[N]$ off the first section
direction has slopes $\ge-w$ by Lemma~\ref{tensorbound} and
\eqref{sfrr} (each of the at most $mj$ factors $P_i$ has slopes
$\ge-h$, and $mjh\le w$; the other factors and $N$ are strict
constants of slope zero), so $h^1=0$ at $w$. Its sections map by
addition onto $M+N^R$ in the $k\times l$ array, where
\[
       M=\sum_{\mathcal W(K)}
             \Gamma_k(P_R)\boxtimes\Gamma_l^\tau(X_T)
\]
by \eqref{sectensor}. Hence by \eqref{sfgenerate}
\[
        e(M+N^R,T_0^L)\ge(k-w)r(V^-+N).
\]
After transposition, $M+T_0^L\subset\mathcal G_l^\tau(F)$, term by
term from \eqref{sectensor} with the directions exchanged and
$\Gamma_k(P_R)\subset\Gamma_k(A_R)$. By \eqref{vanboth},
\begin{align*}
 L_J(F)&\ge e(M+T_0^L,N^R)\\
       &=e(M+N^R,T_0^L)+wl-k\,rN\\
       &\ge wb+(k-w)e(V^-,N).
\end{align*}
Use \eqref{prunedreverse}, let $l\to\infty$ and apply
Lemma~\ref{lengthtesting}; the auxiliary choices depending on $J$
or the letters disappear from the bound.
\end{proof}

\subsection{Vanishing on multiples of a meeting condition}
\sectionopening{In this subsection, we bound in Lemma~\ref{vanishblocks} the excess of $U_k(K)$ over the kernels of multiples of a meeting condition, and deduce the uniform width bound of Theorem~\ref{uniformwidth}.}
Write $M=M(\gamma/8,1,1)$, and put
$\xi(K)=\Pr\{\operatorname{Bin}(j,p+\gamma/16)\ge K\}$.

\begin{lemma}\label{vanishblocks}
Use $n\ge1$ blocks of size $j$, and take all $X_i=A_i$ in
$U_k(K)$. For $1\le K\le j$,
\begin{equation}\label{nblock}
                 e(U_k(K),K_k(nM))\le n m_M\,\xi(K).
\end{equation}
\end{lemma}
\begin{proof}
At one generic $x$ use \eqref{movingidentity}, preservation of
the excess and the definition of $M_x$: the span becomes a sum of
sections of $A_R\cap B_T$ with $B_i=g_i C_x(1)$ strict. Let
$I_i=[A_i]+[B_i]$, let $S_b$ be the $K$th sorted sheaf of the $I_i$
in block $b$, and $P$ the independent product of the $n$ sheaves
$S_b$. Then $[A_R\cap B_T]\le P$ for every selection used: within a
block, $S_b$ contains each intersection of at least $K$ of the
selected saturated letters (insertion recursion, using the first
term if the last index is absent and the second if present);
across blocks, the independent product of the selected saturated
conditions is their intersection by Lemma~\ref{sfsaturated}. Hence
the substituted span lies in $\mathcal G_k(P)$, and the excess is
$\le L_{nM_x}(P)$ by \eqref{vanboth}.

For a.e.\ $v$ and $0\le a<M_x(v)$ the local $A$-value of
$[A]+[C_x(1)]$ is $\le p+\gamma/16$, so $A_{S_b}(v,a)\le\xi(K)$ by
\eqref{sortallranks}. In the independent convolution for $P$ the
order is a sum of $n$ orders $e_b$; use
\[
            (nM_x(v)-\textstyle\sum_b e_b)_+
                       \le\sum_b(M_x(v)-e_b)_+ ,
\]
and that all scalar ranks are $\le1$. Integrating,
$L_{nM_x}(P)\le\sum_b L_{M_x}(S_b)\le n m_M\xi(K)$. (A separate block
is used for each copy of the condition; no formula for a sum of
the least local orders is needed.)
\end{proof}

\begin{theorem}\label{uniformwidth}
Fix finitely many $D_a=D_a|_{S_a}$ for compact $S_a$. For any
$\epsilon>0$ there is an integer $w_0>0$ such that, generically
in $y$, for all $k\ge w_0$, all $v$ and all choices
$\psi_a=T_{z_a}$ or $\psi_a=yT_{z_a}$, one has
\begin{equation}\label{widthuniform}
 c\left(vT_k(w_0)+v\left(\bigcap_a\psi_a K_k(D_a)\right)\right)
                                  \le\epsilon .
\end{equation}
If only ordinary translations are used the conclusion is
independent of $y$.
\end{theorem}

\begin{proof}
Start with $b\ge1$ copies of $nM$, $n\ge1$ fixed, each with $n$
blocks, so $m=bn$. Let $W_k=\bigcap_a\psi_a K_k(nM)$, and in $U_k(K)$
take the second letter $\psi_a A$ on all blocks of the $a$th copy,
before the site permutations. Then
\begin{equation}\label{spaninc}
             e(U_k(K),W_k)\le bn m_M\,\xi(K).
\end{equation}
Indeed for each $a$ drop the other blocks, which enlarges each
summand by order preservation of sections; the resulting span
lies in the $\psi_a$-image of the span of
Lemma~\ref{vanishblocks}, since sections are strict and the
permutations commute with these substitutions. Apply
\eqref{nblock} and sum. For the generic maps it suffices to impose
the isometry assertions simultaneously for the original letters,
the countably many copies, their sections and the kernels at all
integer widths, with all translates; no isometry is required for
the intersection of the different images.

Choose an integer $q$ with $q\gamma\ge32$ and put
$a_0=\lceil q(p+\gamma/8)\rceil$. Then $a_0+1\le q$ and
\[
 p+\gamma/16<a_0/q\le(a_0+1)/q
                \le p+3\gamma/16<p+\gamma/4 .
\]
Choose an integer $h>0$ with $3mq\delta<1$ (possible since
$P_h(A)\to A$ as $h\to\infty$, by $h^1\to0$ in Lemma~\ref{hn} and nonnegativity of heights), and put $H=mqh+1$. For $i\ge1$
take $j=qi$, $K=a_0i$, $Hi\le k\le H(i+1)$. Then \eqref{leadbound}
with $w=Hi$ and loss allowance $i$, \eqref{spaninc} and contraction give
\[
 c(vT_k(Hi)+vW_k)\le
 f_i:=H\big(\theta(K+i)+\exp((3mq\delta-1)i)\big)
                              +bn m_M\xi(K).
\]
The $f_i$ are summable: the binomial errors are exponentially
small by the exponential Markov argument in the proof of
Lemma~\ref{filling}, with a positive exponential for the upper
tail (for success probability $p_0$ and threshold proportion
$a>p_0$, the base $e^{-ta}(1-p_0+p_0e^t)$ has negative derivative
at $t=0$).

If $j'\le k$ and subspaces $L_{j'},L_k$ in the fibre satisfy
$i_{j',k} L_{j'}\subset L_k$ under padding by zeros, then
\begin{equation}\label{telescopingwidth}
        cL_k\le c(vT_k(j')+L_k)+cL_{j'} .
\end{equation}
Indeed $vT_k(j')$ is the full padded space, with excess over $L_k$
at most $cL_{j'}$. Padding carries $vW_{j'}$ into $vW_k$
(compatibility before evaluation and the image inclusion under
evaluation) and each earlier strict flag to the corresponding
flag. Applying \eqref{telescopingwidth} to $L_k=vT_k(Hi_0)+vW_k$ on
successive intervals from $i_0$, where the corank is zero at width
$Hi_0$, the corank at any later width is $\le\sum_{i\ge i_0} f_i$.
Taking $i_0$ large proves the result for multiples.

For arbitrary $D_a$, cover $S_a$ by finitely many sets
$\{s:d_A(s,u)<\gamma/8\}$ with centres $u\in U_a$, discarding empty
supports, and put $E_{a,n}=\bigvee_{u\in U_a} nM^u$. By
\eqref{puretranslation} and \eqref{meetingcost}, generically
$\bigvee_{u\in U_a}M^u_y>0$ a.e.\ on $P_y(S_a)$. Hence
\[
          m_{D_a}-m_{D_a\wedge E_{a,n}}\longrightarrow0
\]
by dominated convergence at one parameter satisfying all
countably many identities. Choose a common $n$ with
$\sum_a(m_{D_a}-m_{D_a\wedge E_{a,n}})\le\epsilon/2$. By
\eqref{movingmeet} each difference bounds
$e(K_k(E_{a,n}),K_k(D_a))$ at every width, and by
\eqref{movingtranslate} $K_k(E_{a,n})=\bigcap_{u\in U_a}T_uK_k(nM)$.
The substitutions preserve these specified identities and
excesses, and the excess between intersections is at most the sum
over the separate pairs. Apply the result for multiples with all
these translations and tolerance $\epsilon/2$, then contraction by
evaluation, to get \eqref{widthuniform}.
\end{proof}

\begin{corollary}\label{uniformcor}
The convergence in \eqref{sepcor} is uniform over all places
and translations satisfying the separation hypothesis for
the fixed list. The same holds for \eqref{mixcor} on one
generic set of parameters.
\end{corollary}
\begin{proof}
The space $L_k=\bigcap_a v(\psi_a K_k(D_a))$ contains the evaluated
intersection in \eqref{widthuniform} and is compatible with the
padding inclusion, so by \eqref{telescopingwidth}
$cL_k\le cL_{j'}+\epsilon$ for $k\ge j'\ge w_0$. The pointwise limit
in $k$ of Theorem~\ref{separatedlimits} gives
$cL_{j'}\ge\sum_a m_{D_a}-\epsilon$, and $cL_{j'}\le\sum_a m_{D_a}$
by subadditivity. For the mixed case intersect the generic sets
for $\epsilon=1/n$.
\end{proof}

\subsection{One criterion for a whole orbit}
\sectionopening{In this subsection, we construct in Theorem~\ref{detector} one scalar test whose closeness at a place locates translations modulo $H_v$ and pure offsets, and deduce Theorem~\ref{primeperiods}.}
\begin{theorem}\label{detector}
For each $\rho>0$ there is a scalar finite expression $B$
off the section sites and $\delta>0$ such that
\begin{align}
 d_v(T_zB,T_{z'}B)\le\delta
 &\ \Longrightarrow\ \operatorname{dist}(z^{-1}z',H_v)<\rho,
                                                   \label{actualdet}\\
 d_v(T_zB,yT_{z'}B)\le\delta
 &\ \Longrightarrow\ v\in P_y,\quad
      \operatorname{dist}(o_y(v),z^{-1}z')<\rho .  \label{mixdet}
\end{align}
The first implication holds for all $v,z,z'$, and the second
generically for all $v,z,z'$. In particular there is a finite
$L\subset Z$, $1\in L$, and $\delta_0>0$ such that generically
for all $v,z,z'$,
\begin{equation}\label{isocode}
 \max_{w\in L}d_v(A(wz),C_y(wz'))\le\delta_0
 \ \Longrightarrow\ v\in P_y,\quad
                \operatorname{dist}(o_y(v),z^{-1}z')<\rho .
\end{equation}
\end{theorem}
\begin{proof}
Choose a compact neighborhood $S$ of $1$ in the open ball of
radius $\rho/2$ with $d_A(s,1)<\gamma/8$ for $s\in S$, and put
$D=M|_S$ for $M=M(\gamma/8,1,1)$; by \eqref{puretranslation} and
\eqref{meetingcost}, $d=m_D>0$. Take an integer $k>d$ large enough
for Corollary~\ref{uniformcor} with two copies of $D$ and error
$d/4$ in both comparisons. Here the proof of \eqref{widthuniform}
needs only $b=2,n=1,m=2$: since $K_k(M)\subset K_k(D)$ the bound for
$M$ suffices; the two kernels are compared in the same section
direction, and independence is used for the auxiliary blocks. Let
$U=K_k(D)$. If $\operatorname{dist}(xU,x'U)\le d/2$, then, the ranks
being equal, $c(xU\cap x'U)\le d+d/4=5d/4$. Separation would
give a lower bound $2d-d/4=7d/4$ by the choice of $k$.
Thus separation fails: some $(zs)^{-1}z't$ with $s,t\in S$ lies in $H_v$ (ordinary
case), resp.\ is a pure offset (mixed case), and by translation
invariance its distance to $z^{-1}z'$ is $<\rho$.

Choose a finite expression within $d/8$ of $U$; by the two
contractions, distance $\le d/4$ on it suffices. Permute it off the
section sites and call it $V$; this preserves the comparison, as
the two maps commute with the specified permutation (in the mixed
case, countably many additional generic requirements).

Take the packing graph of \eqref{newpack} for $k$ on a further
fresh site, and put $B=\Phi(V\cap Q^k)$. Both maps take $B$ to the
packing of the corresponding image of $V$ by the same strict graph:
the image of the restricted graph lies in the restriction of the
common graph to the image of $V$, both of rank $rV/k$ by
independence, and its projection to the scalar coordinate lies in
the image of $B$ and already has rank $rB$. Packing divides
$\operatorname{dist}(xV,x'V)$ by $k$, since intersection with the
independent $(\varphi Q)^k$ divides both ranks and the rank of the
intersection by $k$. Thus $\delta=d/(4k)$ works. Lemma~\ref{evalexpressions}
for this $B$ with tolerance $\delta$, adjoining $1$ to the finite
list, gives \eqref{isocode}.
\end{proof}

\begin{theorem}[Exact prime periods]\label{primeperiods}
In the system of Theorem~\ref{coordinateproof} with the
simultaneous data of Proposition~\ref{probeexistence}, for
all but finitely many primes $\pp\in\PP_F$ there are places $v_\pp$ with
\[
       H_{v_\pp}=\langle\pi_\pp\rangle,\qquad
       p^*=\pi_\pp^{m_\pp},\qquad
       m_\pp\in\mathbb Z_{\ge1},\quad
       l_\pp=t(\pi_\pp)>0,\quad l_\pp\longrightarrow\infty .
\]
Distinct selected primes give distinct subgroups, and
$\pi_\pp\notin H_{v_{\mathfrak q}}$ if $\pp\ne\mathfrak q$.
\end{theorem}
\begin{proof}
Take $v$ distributed by $\mathbb P_{D_\pp}$ (Corollary~\ref{fibreprime}).
For each fixed $u$ the nonnegative loss $d_A(1,u)-d_v(A(1),A(u))$
tends to zero in mean by \eqref{actionzero}, hence in
probability, and the finite covering argument following
Lemma~\ref{approxreturn} applies by injectivity, continuity and
the definition of $H_v$. For the other hypothesis, the criterion of Theorem~\ref{detector} for
$\rho$ and \eqref{fibreexpectation} give (with outer probability if
necessary)
\[
 \sup_{j\ge1}\mathbb P_{D_\pp}
      \{\operatorname{dist}((p^*)^j,H_v)\ge\rho\}
 \le \delta^{-1}
         \sup_{j\ge1}d_{\pp,0}(B,T_{(p^*)^j}B)\longrightarrow0
\]
by \eqref{actionzero}. The metric and small subgroup assumptions
were verified in Section~\ref{exactreturn}. This proves
\eqref{return} for every fixed lower bound on the generator
length, eventually in the prime. For each prime admitting such a
cyclic subgroup with positive generator length choose the least
attainable exponent; it maximizes $\ell_\pp/m_\pp$, so the chosen
lengths tend to infinity. A generator lying in another chosen
subgroup would give a common positive power of the two prime
classes, which prime independence excludes.
\end{proof}

\paperpart{Common scale, heights and crossing integrals}\label{part:heights}
\section{A common scale for local orders}\label{orderproof}
\sectionopening{In this section, we compare places with related offsets at one generic parameter, showing that their local ranks agree and that their order laws differ only by a common scale factor.}
 The rank statement is obtained by testing a single change
in a vanishing condition; the scale is then recovered from the
order of two independent scalar conditions. These arguments follow
\emph{constantterm} \cite{CT}.

\subsection{One sheet of ranks}
\sectionopening{In this subsection, we prove in Theorem~\ref{singlesheet} that pure places whose offsets differ by $u$ give equal ranks to all integer images of $vY$ and $v'T_uY$.}
\begin{theorem}\label{singlesheet}
Generically in $y$, if $v,v'\in P_y$ and $o_y(v)=u o_y(v')$,
then simultaneously for all $Y\in\mathcal E$ and all integer
matrices $f$ of appropriate size,
\begin{equation}\label{onesheet}
                        r f(vY)=r f(v'T_uY).
\end{equation}
\end{theorem}
\begin{proof}
Take the countable family of Corollary~\ref{universallayer}.
Impose \eqref{movingidentity} and \eqref{pureexpressions} on
all its kernels, for every width and translate, together with
the generic isometry assertions for these kernels; this fixes
the generic set of $y$ before any choice of $Y$. We may take $Y$
exterior, both ranks being unchanged by a simultaneous site
permutation.

Fix $\eta>0$ and take a pair $D'\le D$ from that family, with
$d=m_D-m_{D'}>0$ and
$\mathcal L_k(D',D;Y,Y)\le\eta d$ at all widths. For any pure
place $w$ and $t\in Z$ write
\[
        s=t o_y(w),\quad V_E=yT_s K_k(E),\quad
        A_E=wV_E=wT_t K_k(E)\qquad(E=D',D).
\]
These are strict constants before evaluation, $A_D\subset A_{D'}$, and
$rA_{D'}-rA_D=d$ for $k\ge m_D$. Set
$N=\Gamma_k(Y)$, $X=wT_tY$ and
\[
       M=w(N\cap V_{D'}^L)=wN\cap A_{D'}^L.
\]
By \eqref{flatlimits} for $x=wT_t$,
\[
 e(M,A_D^L)=e(wN,A_D^L)-e(wN,A_{D'}^L)
                         =d\,rY+o(1).
\]
Since $x$ agrees with $w$ on the strict $N$,
$x(N\cap K_k(D')^L)\subset M$, and
\[
 \begin{split}
 rM-r x(N\cap K_k(D')^L)
 &= e(N,K_k(D')^L)-e(wN,A_{D'}^L)\\
 &= o(1)
 \end{split}
\]
by rank preservation and the second part of \eqref{flatlimits}.
Also $x(K_k(D)^L+Y^R)=A_D^L+X^R$: the left side contains the right by inclusion,
and the ranks agree, since by disjoint support the intersection of
the two summands has rank $rK_k(D)\,rY$ before and $rA_D\,rX$ after
evaluation. Contraction of directed excess by $x$ in the layer
bound gives
\[
                    e(M,A_D^L+X^R)\le\eta d+o(1),
\]
with no application of $y$ to $Y$.

In the quotient by $A_D^L$, the image of $A_{D'}\boxtimes X$ has
rank $d\,rY$ by independence, and by the two preceding estimates
both directed excesses between it and the image of $M$ are
$\le\eta d+o(1)$: the excess bound against $A_D^L+X^R$ is unchanged
on replacing $X^R$ by $A_{D'}\boxtimes X$ since $M\subset A_{D'}^L$,
and the difference of the two excesses is the rank difference.
Applying $f$ on each row maps the denominator into the
corresponding denominator, so both excesses contract; the image of
the product is the product with $fX$, of rank $d\,r(fX)$ modulo the
new denominator. Since $N,V_{D'},V_D$ are strict,
\[
 \big|d\,r(fX)-e\big(f^R(N\cap V_{D'}^L),V_D^L\big)\big|
                                             \le\eta d+o(1),
\]
where the second term depends on $w$ only through $s$. The choices
$(w,t)=(v,1),(v',u)$ give the same $s$. Let $k\to\infty$ for this
fixed pair of divisors, divide by $d$, and let $\eta\downarrow0$.
\end{proof}

\subsection{Cut comparisons with an integer image}
\sectionopening{In this subsection, we establish the rules of Lemma~\ref{cutrules} for cuts under rank changes, integer images and increments, and the Lipschitz bound of Proposition~\ref{pointlip} for $A_{f[X]}$.}
For a sheaf in $b$ coordinates put
\[
                 T_F(v,a)=b-A_F(v,a),\qquad a\ge0.
\]
For a scalar sheaf this is the upper tail of the probability law
\[
         \mathcal P_F(v)=p_F\rho_F(v)+(1-p_F)\delta_\infty ,
\]
with the strict inequality $e>a$ in the upper tail and the missing
rank at infinity. In several coordinates $T_F$ is not divided by
$b$. Let $c(P,Q)(z)$ be the cut defined before
Proposition~\ref{tailrestrict}. Below, all auxiliary pairs are on
fresh sites.

\begin{lemma}\label{cutrules}
For $P\le Q$ and $R=Q\cap[\bar P]$,
\begin{align}
 c(P,Q)(z)&=(p_Q-p_P)m(z)+c(P,R)(z),\label{cutrank}\\
 c(P,Q')(z)&\le c(P,Q)(z)+c(Q,Q')(z)
                            \qquad(Q\le Q').\label{cuttriangle}
\end{align}
For an integer map $f$ and sheaves $P,J$ on its source and
target respectively,
\begin{equation}\label{cutprojection}
       c(J,fP)(z)=c(P\cap f^{-1}J,P)(z).
\end{equation}
For $z=(B,V)$ of positive upper rank and any pair $w$,
\begin{equation}\label{cutincrement}
 c(P,Q)(z+w)-c(P,Q)(z)
               =\frac{c(P\boxtimes V,Q\boxtimes B)(w)}{rV}.
\end{equation}
\end{lemma}
\begin{proof}
Juxtaposition denotes independent products. The formula in the
proof of monotonicity before Proposition~\ref{tailrestrict} reads
\[
 c(P,Q)(z)=p_Qm(z)
       -\frac{\mathsf h(PV\cap QB)-\mathsf h(PV)}{rV}
                   \qquad(P\le Q).
\]
The intersection is unchanged on replacing $Q$ by $R$, since
$PV\subset[\bar P]V$, $QB\subset QV$ and $PV\cap QB\subset[\bar P]B$
by the saturated-factor identity of Lemma~\ref{sfsaturated}; this
gives \eqref{cutrank}.

For \eqref{cuttriangle}, $rV c(P,Q')(z)-rV c(Q,Q')(z)$ equals
\[
 \mathsf h(PV+Q'B)-\mathsf h(QV+Q'B)
 =\mathsf h\big(QV\cap(PV+Q'B)\big)-\mathsf h(QV),
\]
which is $\le rV c(P,Q)(z)$, as the intersection contains $PV+QB$
with the same saturation.

Put $G=P\cap f^{-1}J$. The repeated $f$ maps $GV+PB$ and $PV$ onto
$(fP\cap J)V+(fP)B$ and $(fP)V$, with equal kernels, since the
kernel on $PV$ is $(P\cap[\ker f])V\subset GV$ (as $PV\subset\top V$,
imposing the column kernel is intersection with $[\ker f]V$ by
Lemma~\ref{sfsaturated}; distribute the product with $V$ over this
intersection). Subtracting the two height identities
\eqref{sheaffibre} gives \eqref{cutprojection}, using
$c(J,fP)=c(J\cap fP,fP)$.
For \eqref{cutincrement} let $w=(B',V')$ and subtract the
definitions with denominator $rV\,rV'$, using \eqref{sfph} to add
the factor $V'$ to the cut at $z$; the terms from $\mathsf h(V')$
cancel since $PV+QB$ and $(P+Q)V$ have equal saturations, leaving
the numerator
\[
           \mathsf h(PVV'+QBB')-\mathsf h((PV+QB)V'),
\]
as claimed.
\end{proof}

\begin{proposition}\label{pointlip}
For finite-height $X,Y$, any integer matrix $f$, every $v$ and
all $a\ge0$,
\[
            A_{f[Y]}(v,a)-A_{f[X]}(v,a)\le e(Y,X).
\]
\end{proposition}
\begin{proof}
First take $X\subset Y$, $F=f[X]$, $G=f[Y]$ and
$d=rY-rX$. For any pair $w$, \eqref{cutprojection} gives
\[
 c(F,G)(w)\le c([X],[Y])(w)=d\,m(w),
\]
since $[X]\subset[Y]\cap f^{-1}F$ and, for fixed second argument,
the cut decreases in the first (height monotonicity at equal
saturation in its definition). For $P\le Q$ and arbitrary $R$,
\[
      c(P,R)\le c(P,Q+R)\le c(P,Q)+c(Q,R)
\]
by monotonicity in the second variable and \eqref{cuttriangle}.
Write $\Delta g=g(z+w)-g(z)$ at $z=(B,V)$. By
\eqref{cutincrement} and the last inequality for
$P=F\boxtimes V$, $Q=G\boxtimes V$ and $R=\top\boxtimes B$,
\[
 \Delta c(F,\top)-\Delta c(G,\top)
       \le c(F\boxtimes V,G\boxtimes V)(w)/rV
       =c(F,G)(w)\le d\,m(w),
\]
the common factor cancelling by \eqref{sfph}. By \eqref{cutrank},
$c(F,\top)=(b-p_F)m+p_F C(x_F,\cdot)$ in output arity $b$, and
likewise for $G$; thus
\[
 p_F\Delta C(x_F,\cdot)-p_G\Delta C(x_G,\cdot)
                       \le(p_F+d-p_G)m(w).
\]
Omit zero-rank terms; this passes to the pair limits by taking
representatives, and $p_G-p_F\le d$ by contraction. The signed
version of Lemma~\ref{incrlaw} just before
Proposition~\ref{tailrestrict}, with coefficients $p_F,d,-p_G$ on
$x_F,x_\top,x_G$ and $x_\top$ of order zero, gives $A_F+d-A_G\ge0$
a.e., hence everywhere by Lemma~\ref{lawcont} (integrate over any
fixed depth interval, then take right derivatives). For general
$X,Y$ replace $Y$ by $X+Y$ and use Proposition~\ref{monoall}.
\end{proof}

For finite-height $X,Y$ put
\[
        D_v(X,Y;a)=A_{[X]+[Y]}(v,a)-rY .
\]
Then $0\le D_v(X,Y;a)\le e(X,Y)$ and
\begin{equation}\label{lipdepth}
 D_v(X,Y;a)\le D_v(X',Y';a)+e(X,X')+e(Y',Y),
\end{equation}
by Proposition~\ref{pointlip} for the addition map on the two
coordinate blocks and $e(Y,Y')-rY+rY'=e(Y',Y)$. These estimates and
the analogous bounds for $A_{f[X]}$ extend both functions uniquely,
by uniform limits in $(v,a)$, to rank limits $X,Y$; they remain
measurable, increasing and right continuous in depth, and by
\eqref{alphalaws} and a countable approximating sequence their
values at $a=0$ agree a.e.\ with $e(vX,vY)$ for $D_v$ and with
$r f(vX)$ for $A_{f[X]}$.

\subsection{Comparing the orders of two scalar conditions}
\sectionopening{In this subsection, we express in Lemma~\ref{strictorder} the rank defect of a fibre $[X]\cap f^{-1}J$ at a place as the probability that one independent order is smaller than another.}
\begin{lemma}\label{strictorder}
Let $X$ have finite height, let $I=f[X]$ be scalar and let
$J$ be a scalar sheaf on sites
disjoint from $X$. Put $G=[X]\cap f^{-1}J$. For independent
orders $s\sim\mathcal P_I(v)$, $t\sim\mathcal P_J(v)$,
\begin{equation}\label{ordercompare}
                 rX-a_v(G)=\Pr(s<t)
                         \qquad\text{for almost every }v.
\end{equation}
For every continuous increasing $g:[0,\infty]\to[0,1]$, at
\emph{every} place,
\begin{equation}\label{rampcompare}
        0\le rX-a_v(G)-\mathbb E\big(g(t)-g(s)\big)\le1 .
\end{equation}
\end{lemma}
\begin{proof}
Let $p=p_I$, $q=p_J$. If $p=0$, then $G=[X]$ and $s=\infty$. If
$q=0$, then $G=[X\cap\ker f]$, $t=\infty$, and $s$ is finite with
probability $p$ a.e., since $m(L_t)<\infty$ for $t>0$ (proof of
Proposition~\ref{hiddenprop}(1)), giving
the assertion. Let $pq>0$. By \eqref{sheaffibre} and independence
$rG=rX-p+pq$, and $d=x_J\ominus x_I$ in the pair calculus is
\[
      d=(J\cap I,[\bar J]\cap I),
\]
as the upper entry is $[\bar J]\boxtimes I$ and the other term
defining the lower entry is $J\boxtimes[\bar I]$: apply
Lemma~\ref{sfsaturated} to both and intersect.

In $c(J,I)=c(G,[X])$ (by \eqref{cutprojection}) replace $J$ by
$J\cap I$ on the left and apply \eqref{cutrank} on both sides.
Since $[\overline{J\cap I}]\cap I=[\bar J]\cap I$, the common term
$p(1-q)m(z)$ cancels, giving
\[
                 rG\,C(x_G,z)=pq\,C(d,z),
\]
for all pair tests and their limits. Lemma~\ref{intlaw} in both
directions, with coefficients $rG,-pq,-(rX-p)$ (sum zero) on
$x_G,d,x_\top$, and right derivatives give, a.e.\ and for all
$a\ge0$,
\[
            A_G(v,a)=rX-p+pq\,\rho_d(v)([0,a]).
\]

We identify $\rho_d$ a.e. For every ideal $Z$, by \eqref{massinc},
\[
 C(d,Z)=C(x_J,x_I+Z)-C(x_J,x_I)
       =\int\mathbb E\min((t_0-s_0)_+,\operatorname{ord}_Z(v))
                                                        \dd\mu(v),
\]
with $s_0\sim\rho_I$, $t_0\sim\rho_J$ independent; the second
equality uses Theorems~\ref{lawproducts} and~\ref{lawpointwise} and
$\min(t_0,s_0+c)-\min(t_0,s_0)=\min((t_0-s_0)_+,c)$ for finite orders,
which are a.s.\ finite at a.e.\ place. Comparing with
Theorem~\ref{lawformula} for $d$, restricting $Z$ to arbitrary
measurable subsets by Theorem~\ref{orderrep}(4), the two local
truncated expectations agree a.e.\ for each $Z$.

Take simultaneously zero, all positive rational levels of
$d,x_I,x_J$ and, for each two levels $L,L'$ of $x_I,x_J$,
the ideal $U$ with $L+U=L\vee L'$: a countable set, all of whose
orders are finite a.e.; $\operatorname{ord}_U$ is the positive part
of the difference in the required direction. By rational limits for
the individual orders, the two laws are supported on the closure of
the resulting orders, and Lemma~\ref{lawunique} identifies $\rho_d$
with the law of $(t_0-s_0)_+$. At $a=0$ the formula for $A_G$ gives
\[
 rX-A_G(v,0)=p(1-q)+pq\,\Pr(s_0<t_0)=\Pr(s<t)
\]
a.e.\ (two infinite orders contribute nothing). Replacing
$A_G(v,0)$ by its continuous representative gives
\eqref{ordercompare}.

Pointwise $0\le\one_{\{s<t\}}-g(t)+g(s)\le1$, also at the endpoints;
integration yields \eqref{rampcompare} a.e. Its middle expression
is continuous by Proposition~\ref{lawevery} and continuity of
$a_v(G)$, so the closed inequalities hold everywhere by full
support.
\end{proof}

\subsection{Determining the ratio}
\sectionopening{In this subsection, we define corresponding sheaves for a translation $u$ and prove in Theorem~\ref{scaleratio} that their upper tails at the two places agree after one depth rescaling.}
For fixed $u$ call $F,F'$ corresponding sheaves if for an
integer map $f$ and $X\in\mathcal E$ they admit the presentations
$F=f[X]$ and $F'=f[T_uX]$ (a relation on presentations; no action
on the whole lattice of sheaves is needed). Correspondence is
preserved by simultaneous site permutations, products of
coordinate blocks, integer images, and fibres $F\cap g^{-1}J$ in
both entries: for $J=h[Y]$, the presentation on
$(X\times Y)\cap\ker(gf\pi_1-h\pi_2)$ with output $f\pi_1$
translates to the required second presentation by the expression
rules. Hence it is preserved by sums, intersections and, by
\eqref{sfproduct}, independent products on simultaneously
disjoint presentations (move the whole second presentation to
fresh sites before multiplying), so the same independent copies
may be used on both sides.

\begin{theorem}\label{scaleratio}
Suppose $y,v,v',u$ satisfy Theorem~\ref{singlesheet}. Suppose
some corresponding scalar pair $J,J'$ crosses a common level
$\ell$ in the sense that
\[
       T_J(v,0)>\ell>T_J(v,a_1),\qquad
       T_{J'}(v',0)>\ell>T_{J'}(v',b_1)
\]
for some finite $a_1,b_1>0$. There is a unique $r>0$ such that
for all corresponding sheaves and all $b\ge0$,
\begin{equation}\label{localscaling}
                     T_F(v,rb)=T_{F'}(v',b).
\end{equation}
The same identity holds with $F=f[X]$, $F'=f[T_uX]$ in the
uniform-limit sense of Proposition~\ref{pointlip} for
$X\in\mathcal A$.
\end{theorem}

\begin{proof}
Take two corresponding scalar pairs $I,I'$ and $J,J'$, the second
moved to fresh sites (which does not change its order laws). For
$I=f[X]$, the sheaf $G$ of Lemma~\ref{strictorder} and its
counterpart $G'$ correspond, and $a_v(G)=a_{v'}(G')$ by
\eqref{onesheet} and \eqref{alphalaws}. In \eqref{rampcompare} take
$g$ continuous, increasing linearly from $0$ at $a$ to $1$ at $a'$
and constant elsewhere, and at the other place the corresponding
function for $b'<b$; their expectations lie between the upper
tails at the two endpoints. Since $rX=rT_uX$, subtracting the
bounds gives
\begin{equation}\label{concord}
 T_J(v,a')-T_I(v,a)+T_{I'}(v',b)-T_{J'}(v',b')\le1
              \qquad(0\le a<a',\ 0\le b'<b).
\end{equation}

For $a,b\ge0$ call $(a,b)$ a \emph{forward gap} if
$T_I(v,a)<T_{I'}(v',b)$ for some corresponding scalar pair, and a
\emph{reverse gap} if $T_I(v,a)>T_{I'}(v',b)$ for some such pair.
For a forward gap, varying the pair makes the two tails
arbitrarily close to $0$ and $1$ respectively at the same depths:
choose a threshold strictly between the two $A$-values and sort
$m$ copies at the ceiling of $m$ times it; by \eqref{sortallranks}
and Chebyshev's inequality the two $A$-values tend to $1$ and $0$.
For fixed $j\in\mathbb Z_{\ge1}$ the same amplification holds at
$(ja,jb)$ by taking $j$ independent products after sorting: the
full scalar laws convolve with infinity absorbing, so the first
tail at $ja$ is at most $j$ times its old value and the second
tail at $jb$ is at least its old value to the $j$th power. Reverse
gaps behave symmetrically.

A forward gap $(a,b)$ and a reverse gap $(a',b')$ must satisfy
\[
                           a'b\le ab' .
\]
Otherwise $a',b>0$, and choosing $k/j$ strictly between $a/a'$ and
$b/b'$ ($=\infty$ if $b'=0$) gives $j,k\in\mathbb Z_{\ge1}$ with
$ja<ka'$ and $kb'<jb$. Amplifying the two gaps at these multiples
makes the left side of \eqref{concord} arbitrarily close to $2$, a
contradiction.

Let $r=\inf\{a/b:(a,b)\text{ a forward gap},\ b>0\}$; the set is
nonempty by the common crossing and right continuity at zero of
the second tail. Likewise a reverse gap with $a',b'>0$ exists, so
$r>0$, and every reverse gap satisfies $a'\le rb'$. A reverse gap
at $(rb,b)$ would persist after a small increase of the first
depth, and a forward gap there after a small increase of the
second; both are impossible, also for $b=0$. This proves
\eqref{localscaling} in the scalar case. Uniqueness: the first
depth at which the crossing tail is $\le\ell$ is positive and
finite at each place, and the ratio of these depths must be $r$.

In $a>0$ output coordinates use, for both members of the pair, the
strict graph from the proof of Lemma~\ref{lengthtesting} on a fresh
site; restricting and projecting preserve correspondence, and the
scalar tails are $1/a$ times the original ones, so
\eqref{localscaling} follows. Zero output size is trivial. For
$X\in\mathcal A$ approximate by finite expressions and use
Proposition~\ref{pointlip} and isometry of $T_u$.
\end{proof}

\section{Normalization and all integrable profiles}\label{normalizedprofiles}
\sectionopening{In this section, we normalize local depth at pure places by weights $\lambda_y$, and use them in Theorem~\ref{allgraphs} to realize every nonnegative integrable profile on $Z$ as a moving divisor.}
We construct the weights from the order comparisons, taking the
quantile defining the scale at the actual offset, after restriction
to bounded sets; there the scale is itself a moving divisor.
Translating these restrictions supplies arbitrary positive factors,
without assuming closure of moving divisors under division.

\subsection{A quantile evaluated at the offset}
\sectionopening{In this subsection, we define the raw scale $\alpha_y$ by a weak quantile evaluated at the offset, and prove in Proposition~\ref{spread} that its pushforward to $Z$ is generically one locally finite measure, with a ball bound.}
Use the original scalar letter $A(z)$, of rank $p$, and write
\[
 I_y(z)=[A(z)]+[C_y(1)],\qquad
          c_1=1-p-\gamma/2,\quad c_0=1-p-\gamma/4 .
\]
We have $1-p_{I_y(z)}\le c_1$ by \eqref{puregap}. For
$c_1<t<1-p$ put
\[
          q_y(z,t;v)=\inf\{a\ge0:T_{I_y(z)}(v,a)\le t\}.
\]
This is the weak quantile at $1-t$, hence a moving divisor for
each fixed $(z,t)$. By Theorem~\ref{quantapprox} and
\eqref{actualheight}, for a fixed $C$,
\begin{equation}\label{scalecost}
        \int q_y(z,t;v)\dd\mu(v)\le\frac{C E(z)}{t-c_1},
\end{equation}
since the height of the sheaf sum is $\le H(A(z))$. These
estimates on individual representatives hold whenever $y$ has the
simultaneous rank and continuity properties on the original letters.

For such $y$ take a conull measurable set of places on which
simultaneously for all $z$,
\begin{equation}\label{goodorder}
 T_{I_y(z)}(v,0)=1-p-\tfrac12d_v(A(z),C_y(1)),
 \qquad \lim_{a\to\infty}T_{I_y(z)}(v,a)\le c_1 .
\end{equation}
This holds for each $z$ by \eqref{valuedist} and a.e.\ finiteness
of the mean order; impose it for a countable dense list of $z$ and
use the estimate \eqref{lipdepth}, uniform in the letter variable at
every depth. On the intersection $P_y^0$ of this set with $P_y$ put
\begin{equation}\label{rawscale}
           \alpha_y(v)=q_y(o_y(v)^{-1},c_0;v),
\end{equation}
and $\alpha_y=0$ elsewhere. On $P_y^0$, at $z=o_y(v)^{-1}$ the
first tail in \eqref{goodorder} is $1-p>c_0$ and the eventual tail
is $<c_0$, so $0<\alpha_y(v)<\infty$ by right continuity. For
$a\ge0$,
\[
 \{\alpha_y>a\}\cap P_y^0=\{v\in P_y^0:T_{I_y(o_y(v)^{-1})}(v,a)>c_0\},
\]
which is measurable by approximating the offset by simple functions,
Proposition~\ref{purecuts} and continuity in $z$.

At a generic $y$, for $v,w\in P_y^0$ put $u=o_y(v)o_y(w)^{-1}$.
The two sheaves in \eqref{rawscale} correspond under $u$, since
$C_y(1)$ is strict and fixed by $T_u$, and they cross $c_0$ at the
two places, so Theorem~\ref{scaleratio} gives, for all $b\ge0$,
\begin{equation}\label{rawcompare}
 A_{f[X]}(v,\alpha_y(v)b)
               =A_{f[T_u X]}(w,\alpha_y(w)b)
             \qquad(X\in\mathcal A).
\end{equation}
The ratio is exactly $\alpha_y(v)/\alpha_y(w)$ by definition of the
first crossing, hence, by uniqueness in that theorem, intrinsic to
the two places and $u$.

\begin{proposition}\label{spread}
For every relatively compact Borel $B\subset Z$,
$\one_{P_y(B)}\alpha_y$ is a moving divisor. The measures
$m_y=(o_y)_*(\alpha_y\dd\mu)$, using the offset on $P_y$,
are generically equal to one nonzero locally finite Borel
measure $m$. There are $\delta,C_1>0$ with
\[
                 m(B(z,\delta))\le C_1/E(z)
                         \qquad(z\in Z).
\]
\end{proposition}

\begin{proof}
Fix $c_1<t<c_0$. For a sufficiently small fixed $\delta>0$ and
$\operatorname{dist}(s,z)<\delta$,
\[
 |T_{I_y(s^{-1})}(v,a)-T_{I_y(z^{-1})}(v,a)|<c_0-t
\]
at every depth by \eqref{lipdepth} and uniform continuity of the
letter. Hence $\alpha_y(v)\le q_y(z^{-1},t;v)$ on $P_y^0$ with offset
$s$, and \eqref{scalecost} gives the ball bound (and local
finiteness) for each $m_y$. Nonvanishing follows from the positive
pure sets in Proposition~\ref{purecuts}.

Choose $\eta_n\downarrow0$ with $0<\eta_n<1-p-c_0$. Partition
$B=\bigsqcup_iB_i$ into finitely many Borel sets so small that the
same tail difference is $<\eta_n$ for any two points of one part,
and choose centres $s_i\in B_i$. Use the moving divisor
\[
              \sum_i\one_{P_y(B_i)}
                           q_y(s_i^{-1},c_0+\eta_n;v)
\]
(Proposition~\ref{purecuts}). On $P_y^0$ in the indicated part the
selected quantile is $\le\alpha_y$; for $0\le a<\alpha_y(v)$ the tail
at the actual inverse offset is $>c_0$, so for large $n$ the tail at
the centre is $>c_0+\eta_n$. Hence the selected quantiles converge
pointwise to $\one_{P_y(B)}\alpha_y$ there; outside $P_y$ they vanish;
by local integrability they converge in $L^1$. All substitutions can
be imposed at once for this countable sequence, whose metric
distances are the $L^1$ distances at any such parameter, so
Theorem~\ref{movingkernels} gives the claimed moving limit.

The masses of these divisors give $m_y(B)$ generically for each
fixed $B$. Impose this for a countable ring generating the Borel sets
and containing a bounded exhaustion; the finite-measure uniqueness
argument of Proposition~\ref{purecuts} on each member of the
exhaustion gives common equality on all Borel sets.
\end{proof}

\subsection{Choosing the unit of depth}
\sectionopening{In this subsection, we show in Lemma~\ref{weightlemma} that the pushforward measure is a multiple of $E^{-1}\,dz$, and obtain in Theorem~\ref{actualnormal} the normalized weights $\lambda_y$.}
\begin{lemma}\label{weightlemma}
Let $\alpha\ge0$ be a measurable function and $o$ a measurable map from the
places to $Z$, such that $m=o_*(\alpha\,dv)$ is a nonzero locally finite
measure with
\[
 m(B(z,\delta))\le C_1/E(z)\quad(z\in Z),\qquad
 m(B)=g(u)\,m(Bu)\quad(B\text{ Borel},\ u\in Z)
\]
for some $C_1,\delta>0$ and a positive function $g$. Then $g=E$, and
$E\,m=\kappa\,dz$ for some $0<\kappa<\infty$. The weight
$\lambda=\kappa^{-1}E(o)\,\alpha$ satisfies $o_*(\lambda\,dv)=dz$. If
$o'=o\,r^{-1}$ and $\alpha'=\alpha$ for some $r\in Z$, then $o',\alpha'$ satisfy the
same hypotheses, and the resulting weight is $\lambda'=\lambda$.
\end{lemma}
\begin{proof}
Some $B$ has $0<m(B)<\infty$, since $m\ne0$ is locally finite and
$Z$ is covered by countably many $\delta$-balls; applying the law
twice gives $g(uu')=g(u)g(u')$. For $z$ with $m(B(z,\delta))>0$, the
law with $u^{-j}$, invariance of the metric and the ball bound give
\[
 m(B(z,\delta))=g(u)^{-j}m(B(zu^{-j},\delta))
 \le g(u)^{-j}C_1E(u)^j/E(z).
\]
Hence $g(u)\le E(u)$ ($j$th roots, $j\to\infty$); $u^{-1}$ gives
the reverse. For Borel $B$,
\[
 \int_{Bu}E\,\mathrm dm=\int_BE(zu)\,\mathrm dm(\cdot\,u)(z)
 =E(u)\,g(u)^{-1}\int_BE\,\mathrm dm=\int_BE\,\mathrm dm,
\]
where $m(\cdot\,u)$ is $B\mapsto m(Bu)=m(B)/E(u)$. So $\nu=E\,m$ is
invariant, nonzero, and locally finite since $E$ is continuous. Take a
bounded Borel $D$ with $0<|D|<\infty$. For bounded Borel $B$,
integrate $\one_B(x)\one_D(xz)$ against $\dd\nu(x)\dd z$: integrating
in $z$ first gives $\nu(B)|D|$; replacing $x$ by $xz^{-1}$ at fixed $z$
and then integrating in $z$ gives $\nu(D)|B|$, since Haar measure on
the abelian group is inversion invariant. (This invariance also
follows directly for the product of Lebesgue measure and normalized
compact Haar measure, the latter by the same double integral with
both measures equal to the probability measure and $D$ the whole
compact group.) By bounded exhaustion $\nu=\kappa\,dz$ with
$0<\kappa<\infty$, so $o_*(E(o)\alpha\,dv)=E\,m=\kappa\,dz$.

For $o'=o\,r^{-1}$, $m'(B)=m(Br)$ satisfies the same translation law
and $m'(B(z,\delta))=m(B(zr,\delta))\le(C_1/E(r))/E(z)$. Also
\[
 \int_BE\,\mathrm dm'=\int_{Br}E(zr^{-1})\,\mathrm dm(z)
 =E(r)^{-1}\kappa|Br|=E(r)^{-1}\kappa|B| ,
\]
so $\kappa'=\kappa/E(r)$ and $\lambda'=\kappa'^{-1}E(o\,r^{-1})\alpha=
\kappa^{-1}E(o)\alpha=\lambda$.
\end{proof}

\begin{theorem}\label{actualnormal}
There is a constant $\kappa>0$ such that, generically,
\begin{equation}\label{unitdefinition}
      \lambda_y(v)=\kappa^{-1} E(o_y(v))\alpha_y(v)
                 \quad(v\in P_y),\qquad
      \lambda_y(v)=0\quad(v\notin P_y)
\end{equation}
satisfies
\begin{equation}\label{normalshift}
    (o_y)_*(\lambda_y\dd\mu)=dz,\qquad
    \lambda_{\tau y}=\lambda_y\quad\text{a.e., for each }\tau\in Z.
\end{equation}
For any $v,w\in P_y^0$ and $z,z'\in Z$ with
$z o_y(v)=z'o_y(w)$, every $X\in\mathcal A$, integer map $f$
and $b\ge0$ satisfy
\begin{equation}\label{normaldepth}
 A_{f[T_z X]}(v,\lambda_y(v)E(z)b)
    =A_{f[T_{z'}X]}(w,\lambda_y(w)E(z')b).
\end{equation}
\end{theorem}

\begin{proof}
Choose $y$ so that the preceding assertions hold for all $\tau y$,
and fix $\tau$. By \eqref{puretranslation} the pure loci agree and
the offsets are divided by $\tau$, so the offset ratio $u$ of any
two places in $P_y^0\cap P_{\tau y}^0$ is unchanged. By uniqueness of
the ratio in \eqref{rawcompare}, $\alpha_{\tau y}/\alpha_y$ is constant
there; this set is conull in the positive-measure pure locus, so for
some $g(\tau)>0$,
\[
        \alpha_{\tau y}=g(\tau)\alpha_y\quad\text{a.e.},
        \qquad m(B)=g(\tau)m(B\tau),
\]
the second by the common measure of Proposition~\ref{spread}, so
$g(\tau)$ is independent of $y$. Lemma~\ref{weightlemma} gives $g=E$
and $E\,m=\kappa\,dz$; this proves \eqref{normalshift}, since the
weight factor at the new offset is divided by $E(\tau)$. Finally
apply \eqref{rawcompare} to $T_zX$ with $u=z'/z$ and depth parameter
$\kappa^{-1} E(zo_y(v))b$.
\end{proof}

\subsection{Realizing all profiles}
\sectionopening{In this subsection, we define $J_y(\phi)$ for nonnegative integrable $\phi$ on $Z$ and prove in Theorem~\ref{allgraphs} that it is a moving divisor of mass $\int_Z\phi$ whose kernels satisfy \eqref{graphkernel}.}
For a nonnegative integrable Borel function $\phi$ on $Z$ put
\[
     J_y(\phi)(v)=\lambda_y(v)\phi(o_y(v))
                 \quad\text{on }P_y,\qquad
     J_y(\phi)=0\quad\text{elsewhere}.
\]
We take finite representatives and identify functions equal a.e.,
as justified by \eqref{normalshift}.

\begin{theorem}\label{allgraphs}
Every $J(\phi)$ is a moving divisor. Write
$K_k(\phi)=K_k(J(\phi))$. Its mass is $\int_Z\phi$, and
\begin{align}
 yK_k(\phi)&=N_k(J_y(\phi))\qquad\text{generically},\notag\\
 T_\tau K_k(\phi)&=K_k(\phi(\cdot\,\tau^{-1})),\qquad
 K_k(\phi)\cap K_k(\psi)=K_k(\max(\phi,\psi)),\label{graphkernel}\\
 e(K_k(\phi),K_k(\psi))&\le\int_Z(\psi-\phi)_+\dd z .\notag
\end{align}
\end{theorem}
\begin{proof}
By \eqref{normalshift}, $J$ preserves sums, minima, maxima
and $L^1$ distances, and
\[
        J_y(\phi(\cdot\,\tau^{-1}))=J_{\tau y}(\phi)
                                    \quad\text{a.e.}
\]
For relatively compact Borel $B$ the profile $\kappa\one_B/E$ is
realized by Proposition~\ref{spread}, and translating it realizes
$\kappa E(\tau)\one_{B\tau}/E$ by the preceding identity. Since
$E(Z)=(0,\infty)$ and $B$ is arbitrary, every $a\one_B/E$, $a>0$, is
realized (here the normalization of the quantile at the inverse
offset is used). Take simple nonnegative functions of bounded support
increasing to $E\phi$ by dyadic truncation on a bounded exhaustion;
divided by $E$ they are finite sums of realized profiles and converge
to $\phi$ in $L^1$ by domination. Completeness of the moving divisors
and the distance identity give the result, and \eqref{graphkernel}
follows from Theorem~\ref{movingkernels}.
\end{proof}

Thus the kernels lie in the class on which the translations and the
return theorem hold. In particular, for a profile with compact support
$S$ the associated divisor is pure over $S$, and the separated-kernel
theorem applies before and after any fixed list of translations.

\section{Local excess and a family of shrinking tests}\label{commondrift}
\sectionopening{In this section, we show that local excess at pure places depends only on the relative offset, bound it linearly at small depth, and build from one scalar letter the shrinking profiles $q_t$ and $\psi_t$.}

\subsection{A function independent of the place}
\sectionopening{In this subsection, we construct in Theorem~\ref{actualdrift} a function $d(X,Y;b)$ that gives the local excess at every pure place after normalization of depth by $\lambda_y$.}
\begin{theorem}\label{actualdrift}
For $X,Y\in\mathcal A$ of the same arity there is a function
$d(X,Y;b)$ for $b\ge0$ such that generically in $y$ for every
$v\in P_y^0$, $z,z'\in Z$, and $b\ge0$,
\begin{equation}\label{driftactual}
 D_v(T_zX,yT_{z'}Y;\lambda_y(v)E(z)b)
        =d(X,T_{\sigma^{-1}}Y;b),\qquad
                 \sigma=z o_y(v)/z' .
\end{equation}
It is nonnegative, increasing and right continuous in $b$, and
\begin{align}
 d(X,Y;0)&=e(X,Y),\label{driftinitial}\\
 d(X,Y;b)&\le d(X',Y';b)+e(X,X')+e(Y',Y),\label{driftcomparison}\\
 d(T_zX,T_zY;E(z)b)&=d(X,Y;b).\label{driftshifting}
\end{align}
\end{theorem}

\begin{proof}
Fix a generic $y$ and define for $\sigma\in Z$,
\[
 H_y(\sigma,b)=D_v(T_zX,yY;\lambda_y(v)E(z)b),
                     \qquad z=\sigma/o_y(v)
\]
at any $v\in P_y^0$; this is independent of $v$ by
\eqref{normaldepth} with the addition map and the pair $(X,yY)$, the
second entry being strict. The primitive
$G_y(\sigma,b)=\int_0^b H_y(\sigma,t)\dd t$ is jointly continuous:
at a fixed $v$ it is the primitive of $D_v$ at $\lambda_y(v)E(z)b$
divided by $\lambda_y(v)E(z)$, whose integrand is bounded by the
ambient rank and varies uniformly in depth with $T_zX$ by
\eqref{lipdepth}.

For every relatively compact open ball $U$ and $b>0$, the integral
\begin{equation}\label{meanprimitive}
 \int_U G_y(\sigma,b)\dd\sigma
        =\int_\Omega\int_0^{J_y(b\one_U)(v)} D_v(X,yY;a)
                                                \dd a\dd\mu(v)
\end{equation}
is generically constant; the equality uses \eqref{normalshift} and
$z=1$ at offset $\sigma$. For finite expressions $X$ the right side is
$L_{J_y(b\one_U)}([X]+[yY])-b|U|rY$, so the claim follows from
Theorems~\ref{movingkernels} and~\ref{allgraphs}; for general $X$ use
a countable approximating sequence and \eqref{lipdepth}. Impose this
for a countable base of such balls and all rational depths $b>0$.
Then the remaining $G_y$ coincide: otherwise, by continuity, two of
them would differ with a fixed sign on a base ball at a rational
depth, contradicting \eqref{meanprimitive}. By right differentiation
the $H_y$ coincide too; call the common function $H_{X,Y}$ and put
$d(X,Y;b)=H_{X,Y}(1,b)$.

The left side of \eqref{driftactual} equals $H_{X,Y}(\sigma,b)$
simultaneously in the variables shown. Indeed, for fixed $y,z'$ choose
$w\in P_y^0\cap P_{z'y}^0$ with $\lambda_y(w)=\lambda_{z'y}(w)$
(possible by \eqref{normalshift} and the positive pure sets). Apply
\eqref{normaldepth} with the strict second argument $yT_{z'}Y$ to
replace $(v,z)$ by $(w,z o_y(v)/o_y(w))$; since
$o_{z'y}(w)=o_y(w)/z'$, the result is $H_{z'y}(\sigma,b)$, and all the
$z'y$ have the same primitive by genericity. Thus no common
exceptional set of places for uncountably many shifts is required.
For fixed $\sigma$ impose the conclusion for $(X,Y)$ and
$(X,T_{\sigma^{-1}}Y)$, and at $z=1$ take $z'=o_y(v)/\sigma$ and
$z'=o_y(v)$ respectively. This gives
$H_{X,Y}(\sigma,b)=d(X,T_{\sigma^{-1}}Y;b)$ for all $\sigma,b$.

The assertions in depth and \eqref{driftcomparison} follow from
\eqref{driftactual} with common parameters. For \eqref{driftshifting}
apply the same identity with translations $z,z o_y(v)$ and compare
with the translated pair. For \eqref{driftinitial}, impose on $y$ also
\eqref{pureexpressions} for $X$ and isometry on the translates of
$X,Y$. For a.e.\ $v$, $D_v(X,yT_tY;0)$ is the evaluated excess
simultaneously for all $t$, by a dense sequence and \eqref{lipdepth}.
At such $v\in P_y^0$ set $t=o_y(v)$: the evaluated arguments are
$v(yT_tX),v(yT_tY)$, whose excess is $e(X,Y)$ by strictness and
isometry.
\end{proof}

\subsection{Linear control at small depths}
\sectionopening{In this subsection, we prove in Proposition~\ref{originaldrift} that $d(A,A;b)\le L_0b$, using the window densities of Proposition~\ref{windowoffsets} and the inequality \eqref{probeineq}.}
\begin{proposition}\label{originaldrift}
For $A=A(1)$ there is $L_0<\infty$ such that
$d(A,A;b)\le L_0 b$ for every $b\ge0$.
\end{proposition}
\begin{proof}
Choose $y=(i,1)$ satisfying Theorem~\ref{actualdrift} and the
previous normalization assertions for $A$, and let $f=f_i$, $o=o_i$
be the window density and offset of Proposition~\ref{windowoffsets}.
On $\{f>0\}$, $o_y=o$ a.e.\ by the proof of
Proposition~\ref{purecuts}, which gives purity there. Restrict
$\{f>0\}$ to $P_y^0$ (a null loss); there $\alpha_y>0$ in
\eqref{rawscale}, so $\lambda_y>0$ by \eqref{unitdefinition}. No
positivity of $f$ on the rest of $P_y$ is required. By construction
$C_y(t)=Y_i(t)$. Fix a bounded cell $Q$ with $|Q|>0$. For a subcell
$U$ with $|U|>0$ and $t\in U$, apply \eqref{probeineq} with $z=1$ to
$aJ_i(U)$, $a>0$. By
\eqref{depthformula}, Proposition~\ref{lengthagree} and
$\operatorname{ord}_{aJ_i(U)}=af\one_U(o)$ a.e.,
\begin{align*}
 \int_{o\in U}\int_0^{af(v)}
      D_v(A,C_y(t);e)\dd e\dd\mu(v)
   &=\tfrac12 a|U|\,d_{aJ_i(U)}(A,C_y(t))\\
   &\le\tfrac12 a|U|\left(C_2a+\sup_{s\in U}d_A(s,t)\right).
\end{align*}
Use arbitrarily fine finite partitions of $Q$ into cells; on each
cell, replacing $t$ by $o(v)$ costs at most
$a|U|\sup_{s\in U}d_A(s,t)$ by \eqref{lipdepth}, and null cells carry
zero window weight. Thus
\begin{equation}\label{windowmodulus}
 \int_{o\in Q}\int_0^{af(v)} D_v(A,C_y(o(v));e)\dd e\dd\mu(v)
                                \le C_2a^2|Q|/2
\end{equation}
(measurable as before by simple approximation of $o$).

Put $S=\{f>0,\ o\in Q\}\cap P_y^0$. Then $\int_S f\dd\mu=|Q|$ by
Proposition~\ref{windowoffsets} and purity, $\int_S\lambda_y\dd\mu\le
|Q|$ by \eqref{normalshift}, and on $S$ the integrand is
$\ge d(A,A;b)$ for $e\ge b\lambda_y(v)$ by \eqref{driftactual} and
monotonicity. With $a=2b$ in \eqref{windowmodulus},
\[
 b|Q|\,d(A,A;b)\le
 d(A,A;b)\int_S(2bf-b\lambda_y)_+\dd\mu
       \le 2C_2 b^2|Q| .
\]
So $L_0=2C_2$ works for $b>0$; $b=0$ follows from \eqref{driftinitial}.
\end{proof}

\subsection{A single scalar letter for localization}
\sectionopening{In this subsection, we build a scalar letter $B$ from the finite set in \eqref{isocode} and prove in Proposition~\ref{agreement} that its agreement function $s$ has a strict maximum at $\sigma=1$ and finite area above $t_1$.}
Take the finite set $\mathcal U$ and $\delta_0$ in \eqref{isocode}
for $\rho=1$. Let $m=|\mathcal U|$, take disjoint copies by
permutations $g_u$ off the section sites and put
\[
 B=\bigcap_{u\in \mathcal U} g_u A(u),\qquad
       rB=p^m,\quad \gamma_B=1-p^m,\quad k_0=p^{m-1}.
\]
Here $0<p<1$ by \eqref{puregap}. Define the meeting sheaf and the
agreement function
\[
 F_y(z,z')=[T_zB]+[yT_{z'}B],\qquad
 s(\sigma,b)=\gamma_B-d(B,T_{\sigma^{-1}}B;b).
\]

\begin{proposition}\label{agreement}
There are constants $C_0,L>0$ and $0<t_1<\gamma_B$ such that
\begin{align}
 H(T_zB)&\le C_0 E(z),\qquad d(B,B;b)\le Lb,\label{codebounds}\\
 T_{F_y(z,z')}(v,\lambda_y(v)E(z)b)
       &=s(z o_y(v)/z',b)\qquad(v\in P_y^0),\label{agreementmeet}\\
 1-p_{F_y(z,z')}&\le t_1,\qquad
 T_{F_y(z,z')}(v,b)\le t_1\qquad(v\notin P_y).\label{agreementout}
\end{align}
The last two lines hold generically for all $z,z'\in Z$, $b\ge0$.
Moreover $0\le s\le\gamma_B$, $s$ is decreasing and right continuous
in depth and uniformly continuous in $\sigma$ uniformly over depths,
and
\begin{align}
 s(\sigma,0)=\gamma_B&\ \Longleftrightarrow\ \sigma=1,\qquad
 s(\sigma,0)>t_1\ \Longrightarrow\
                   \operatorname{dist}(\sigma,1)<1,\label{agtight}\\
 \int_Z\int_0^\infty(s(\sigma,b)-t_1)_+\dd b\dd\sigma
                      &\le C_0 .\label{agmass}
\end{align}
\end{proposition}

\begin{proof}
The height bound follows by submodularity from \eqref{actualheight},
with $C_0$ the constant there times $\sum_{u\in \mathcal U}E(u)$, and
\eqref{agreementmeet} follows from \eqref{driftactual}. For the drift:
$[B]+[yT_zB]$ lies in the intersection of the $m$ independent sums
$[g_u A(u)]+[g_u C_y(uz)]$; by Proposition~\ref{monoall} and
Lemma~\ref{lawcont} the inclusion gives an inequality of $A$-values at
each place, and the value on the intersection is the product of the
values on the individual sums by Theorem~\ref{sheaflength}(4) and
Proposition~\ref{lawevery}. Subtracting $p^m$ and telescoping the
product of numbers in $[p,1]$ gives
\[
     D_v(B,yT_zB;a)\le\sum_{u\in \mathcal U}D_v(A(u),C_y(uz);a).
\]
With $v\in P_y^0$, $z=o_y(v)$, $a=\lambda_y(v)b$ and the simultaneous
drift identity for $B$ and $A$,
$d(B,B;b)\le\sum_{u\in \mathcal U}d(A,A;b/E(u))$, which proves
\eqref{codebounds} by Proposition~\ref{originaldrift}; with
$L_A=2C_2$ the coefficient obtained there, one can take
$L=1+L_A\sum_{u\in\mathcal U}E(u)^{-1}$.

For each $u\in \mathcal U$, independence gives
\[
     k_0 d_v(A(uz),C_y(uz'))\le d_v(T_zB,yT_{z'}B).
\]
Indeed both intersections have rank $p^m$, and dropping the second
letters at all other sites shows that their intersection has rank
$\le p^{m-1}$ times the intersection rank of the $u$th pair. The same
comparison before evaluation on two ordinary translates, with
$1\in \mathcal U$, shows $T_zB=B$ only for $z=1$. Choose $z_0\ne1$ and $t_1$
with
\[
 0<\gamma_B-t_1<
        \min\big(\gamma_B,k_0\delta_0/2,
                           \operatorname{dist}(B,T_{z_0}B)/4\big).
\]
For every strict $C$ of rank $rB$, $\operatorname{dist}(T_zB,C)$ is
independent of $z$, hence $\ge\frac12\operatorname{dist}(B,T_{z_0}B)$;
this proves the corank bound. By \eqref{evalupper} and
\eqref{valuedist},
\[
 T_{F_y(z,z')}(v,a)\le1-a_v(F_y(z,z'))
                  =\gamma_B-\tfrac12d_v(T_zB,yT_{z'}B).
\]
If the left side is $>t_1$, all letter tests in \eqref{isocode} hold,
giving purity and $\operatorname{dist}(z o_y(v)/z',1)<1$. This proves
\eqref{agreementout} and the implication in \eqref{agtight}, since
for any $v\in P_y^0$ one can arrange $z o_y(v)/z'=\sigma$. The
equivalence follows from \eqref{driftinitial} and
faithfulness of $B$.

The range follows from \eqref{agreementmeet} and the presence of a
rank $rB$ saturated summand; continuity and monotonicity follow from
Theorem~\ref{actualdrift} and uniform continuity of the orbit of $B$,
and joint measurability of $s$ by approximating the group argument by
simple maps. Finally let $z=z'=1$ and $F=F_y(1,1)$. On $P_y^0$ the
normalized excess of the tail above $t_1$ is bounded by the tail
above the corank, i.e.\ by $R_F$ at depth $\lambda_y(v)b$. Changing
depth, \eqref{normalshift} and Theorem~\ref{sheaflength}(1) bound the
integral by $\mathsf h(F)\le H(B)\le C_0$.
\end{proof}

\subsection{Level profiles and their areas}
\sectionopening{In this subsection, we define the level profiles $q_t$ and areas $\psi_t$ of the agreement function, prove their boundedness and continuity properties, and identify them with quantiles of the meeting sheaves.}
For $t_1<t<\gamma_B$ put
\begin{equation}\label{levelprofiles}
 q_t(\sigma)=\inf\{b\ge0:s(\sigma,b)\le t\},\qquad
 \psi_t(\sigma)=\int_0^\infty(s(\sigma,b)-t)_+\dd b
               =\int_t^{\gamma_B} q_r(\sigma)\dd r
\end{equation}
(the last equality: integrate an indicator in two orders). The $q_t$
are bounded uniformly in $\sigma$ for $t$ bounded away from $t_1$:
choose $\eta>0$ with $t_1+2\eta\le t$; if $s(\sigma,b)>t$, then
$s>t_1+\eta$ on $U\times[0,b]$, $U$ a ball of fixed positive radius
about $\sigma$, by uniform continuity and monotonicity, so
\eqref{agmass} gives $b\le C_0/(\eta |U|)$. The same argument bounds
the depth support of the integrand of $\psi_t$. Both functions vanish
off the compact closed unit ball by \eqref{agtight}. Each $q_t$ is
lower semicontinuous, since $q_t(\sigma)>b\iff s(\sigma,b)>t$ for
$b\ge0$. For fixed $\sigma$, $q_t$ is continuous at $\sigma$ for all
but countably many $t$: for $\sigma'$ sufficiently near $\sigma$,
$q_{t+\eta}(\sigma)\le q_t(\sigma')\le q_{t-\eta}(\sigma)$ by uniform
continuity of $s$ in $\sigma$; use continuity of the monotone function
$t\mapsto q_t(\sigma)$, which has countably many jumps.

For every $t_1<t<\gamma_B$, $\psi_t$ is continuous by the finite depth bound
and uniform continuity, $\psi_t(1)>0$ by right continuity at zero,
and
\[
   \supp\psi_t\subset\{\sigma:s(\sigma,0)\ge t\}.
\]
These compact sets shrink into every neighborhood of $1$ as
$t\uparrow\gamma_B$, by the strict maximum at $1$. In particular
$0<\mu_t=\int\psi_t\le C_0$. Balance of the two masses $\int\psi_t$
and $\int E\psi_t$ is a separate assertion.

For each generic $y$, a.e.\ the scalar sheaf $F_y(z,z')$ has weak
quantile at $1-t$ equal to $J_y(E(z)q_t(z\cdot/{z'}))$ and
\[
 \int_0^\infty(T_{F_y(z,z')}(v,a)-t)_+\dd a=J_y(E(z)\psi_t(z\cdot/{z'})),
\]
by \eqref{agreementmeet}--\eqref{agreementout}, including the zero
values off the pure locus.

\section{Sums of products on independent sites}\label{wordlaw}
\sectionopening{In this section, we compute in Theorem~\ref{sumleast} the local law and the hidden height of the sum $W_{m,j}$ of all products of $j$ among $m$ independent scalar sheaves, as needed for the graph height argument.}
 Juxtaposition of sheaves denotes
independent product. For scalar sheaves $I_i$ on disjoint sites let
\[
       W_{m,j}=\sum_{\substack{S\subset\{1,\ldots,m\}\\|S|=j}}
                         \prod_{i\in S}I_i ,
\]
with $W_{m,0}=\top$ and $W_{m,j}=0$ for $j>m$, a sheaf sum. Including
higher-degree terms does not change it, since each further scalar
factor only decreases a product.

\begin{theorem}\label{sumleast}
At each place the full scalar law $\mathcal P_{W_{m,j}}$ is
the law of the sum of the $j$ smallest of $m$ independent
orders with laws $\mathcal P_{I_i}$, a missing order having value
$\infty$. The saturation and hidden height of $W_{m,j}$
coincide with those of the sorted sheaf $S_{m,j}$ from the
same list. In particular for copies of a single $I$,
\begin{equation}\label{wordhidden}
       p_{W_{m,j}}=\beta_{m,j}(p_I),\qquad
       h_{W_{m,j}}=\beta'_{m,j}(p_I) h_I .
\end{equation}
\end{theorem}

\subsection{Coefficients with a common upper sheaf}
\sectionopening{In this subsection, we show that sums of pairs with a common upper sheaf represent minima of ideal classes, and compute in \eqref{wordcoefficient} the limiting mass of sums of products with such coefficients.}
In this subsection $[A:O]$ denotes a pair of sheaves with $A\le O$
and equal saturations of positive rank. A sequence of pairs
represents $J$ if it has bounded mass and is ideal of class $J$ in
$\Lambda^*$.

If $[A_n:O_n]$, $[B_n:O_n]$ represent $J,K$, then $[A_n+B_n:O_n]$
represents $J\wedge K$. Indeed, let $x,y,d$ be the three sequences;
for every test $z$,
\[
 e_*(d,z)\le\min(e_*(x,z),e_*(y,z)),\qquad
 e_*(z,d)\le e_*(z,x)+e_*(z,y).
\]
The first follows from the intersection expression for excess as in
Proposition~\ref{hiddenmono}. For the second, at a single index and
$z=[B:V]$, the numerator of the left side is
\[
       \mathsf h(O_n B)-\mathsf h(O_n B+(A_n+B_n)V);
\]
adding $A_n V$ and then $B_n V$ gives the inequality by modularity
and decrease of height under inclusion at equal rank. The masses are
bounded by that of $x$, so the limits are defined. The first
inequality with $z=x,y$ and the second with $z=x\wedge y$ give mutual
comparison of $d$ and $x\wedge y$ by Lemma~\ref{belowlaws}.
Independent products of pairs representing ideals represent their
sum by definition.

Let $[A_{n,k}:O_n]$ represent $J_k$, $0\le k\le m$, with coefficients
supported off all the letters (no independence between coefficients
required). Set
\[
    P_n=\sum_{S\subset\{1,\ldots,m\}}
              A_{n,|S|}\prod_{i\in S} I_i .
\]
The empty term gives $A_{n,0}\le P_n\le O_n$, so $[P_n:O_n]$ has
bounded mass. For independent $e_i$ with laws $\mathcal P_{I_i}(v)$
we claim
\begin{equation}\label{wordcoefficient}
 \lim_{\mathcal U}m([P_n:O_n])=
 \int_\Omega\mathbb E\min_{S\subset\{1,\ldots,m\}}
 \left(\operatorname{ord}_{J_{|S|}}(v)
                         +\sum_{i\in S} e_i\right)\dd\mu(v).
\end{equation}
The integrand is measurable (e.g.\ realize each order on a separate
unit interval by the measurable level construction with the extra
atom at infinity) and bounded by $\operatorname{ord}_{J_0}$.

For $m=0$ the claim is the order integral formula. Suppose it holds
for $m$ and append $X=I_{m+1}$. At index $n$, suppressing subscripts,
let $P,R$ be the sums for the first $m$ letters with coefficients
$A_k,A_{k+1}$ respectively; the new sum is $P+RX$. Put $N=[P+R:O]$,
$M=[P:P+R]$; both have bounded mass since $m(N)+m(M)=m([P:O])$. At
every index,
\begin{align}
 m([P+RX:O])
 &=m(N)+(1-p_X)m(M)+p_X C(M,x_X),\label{wordind1}\\
 m([PV+RB:OV])&=m(N)+C(M,[B:V]) \label{wordind2}
\end{align}
for a fresh pair $[B:V]$. In \eqref{wordind1} the excess above $m(N)$
is $c(X,\top)(M)$ since $P+RX=P+(P+R)X$; apply \eqref{cutrank} (if
$p_X=0$ omit the final term). For the second equality use the intermediate
upper sheaf $(P+R)V$ and $PV+RB=PV+(P+R)B$, then \eqref{sfph}.

Let $g(v,b)$ be the expectation in \eqref{wordcoefficient}
for the first $m$ letters with coefficients
\[
      \min(\operatorname{ord}_{J_k}(v),
                        \operatorname{ord}_{J_{k+1}}(v)+b).
\]
For a.e.\ $v$ it is increasing and continuous in $b\in[0,\infty]$,
since the empty choice bounds the minimum by $\operatorname{ord}_{J_0}
<\infty$ a.e. For an ideal class $K$ choose fresh representatives
$[B_n:V_n]$. The coefficients $A_{n,k}V_n+A_{n,k+1}B_n$ have common
upper sheaf $O_n V_n$ and represent $J_k\wedge(J_{k+1}+K)$ by the
preceding comparison of pairs, and their sum over selections is
$PV+RB$ by exact distribution on independent sites. Induction and
\eqref{wordind2}, with $N,M$ now the limiting pairs, give
\[
       m(N)+C(M,K)=\int g(v,\operatorname{ord}_K(v))\dd\mu(v).
\]
Also $m(N)+m(M)=\int g(v,\infty)\dd\mu(v)$ by induction on $P$. For
$p_X>0$ take $K=L_t(x_X)$ and integrate over $0<t<1$; by
Proposition~\ref{levelsexist}(3),
\[
        m(N)+C(M,x_X)
           =\int_\Omega\int g(v,b)\rho_X(v)(\mathrm db)\dd\mu(v).
\]
Indeed $t\mapsto\int g(v,\operatorname{ord}_{L_t}(v))\dd\mu$ decreases;
its right limit along rationals agrees with it for all but countably
many $t$ and equals $\int g(v,\lambda_{x_X}(v,t))\dd\mu$ by
domination by $\operatorname{ord}_{J_0}$ (integrate on the
$\sigma$-finite support of this bound). Weighting the last equality
by $p_X$ and the equality at infinity by $1-p_X$ gives, by
\eqref{wordind1}, the required limiting mass on the left and the
average of $g$ over $\mathcal P_X$ on the right. Choosing whether to
use the last letter in each subset gives exactly the minimum for
$m+1$ letters, proving \eqref{wordcoefficient}.

\subsection{Law and hidden part}
\sectionopening{In this subsection, we prove Theorem~\ref{sumleast} by comparing $W_{m,j}$ with the sorted sheaves and applying \eqref{wordcoefficient} with test pairs on fresh sites.}
\begin{proof}[Proof of Theorem~\ref{sumleast}]
The saturation of a product of independent scalars is the
intersection of their saturations. Thus
\[
 W_{m+1,j}=W_{m,j}+W_{m,j-1}I_{m+1}\qquad(j\ge1)
\]
has the same saturation as $S_{m+1,j}$ by induction, and
$W_{m+1,j}\le S_{m+1,j}$. Modularity on the nested saturated chain and
independence give rank $\Pr\{\sum_i B_i\ge j\}$, with $B_i$
independent Bernoulli of parameters $p_{I_i}$; this is the
probability that the sum of the $j$ least orders is finite at a.e.\
place, since each $\rho_{I_i}$ is concentrated on finite orders a.e.
The cases $j=0$, $j>m$ are immediate.

Fix an ideal class $Z$ with representatives $[B_n:V_n]$ on fresh
sites. In \eqref{wordcoefficient} take $O_n=V_n$, $A_{n,j}=V_n$ and all
other coefficients $B_n$; the resulting sheaf is $V_n W_{m,j}+B_n$.
With $W=W_{m,j}$ and $S$ the sum of the $j$ least sampled orders,
\eqref{wordcoefficient} and \eqref{cutrank} give
\[
  (1-p_W)m(Z)+p_W C(x_W,Z)
                 =\int_\Omega\mathbb E\min(S,\operatorname{ord}_Z(v))
                                                    \dd\mu(v).
\]
If $p_W=0$ the term with $x_W$ is omitted and the law assertion
follows from the rank calculation a.e. Otherwise cancel the
contribution at infinity on both sides. By Theorem~\ref{lawformula},
testing also on restrictions of $Z$ to measurable sets gives a.e.\
equality of the local truncated expectations for $\rho_W$ and for the
conditional law given $S<\infty$. Use simultaneously $0$, the
rational levels of $x_W$ and all finite sums of rational levels of
$x_{I_i}$ for the nonzero $I_i$. Both finite laws are supported on the
closure of their orders, as in the proof of
Theorem~\ref{lawpointwise}, so Lemma~\ref{lawunique} gives a.e.\
equality of the full laws. It holds at every place by
Proposition~\ref{lawevery}, since the sum of the $j$ least orders is a
finite minimum of sums, hence continuous on the product of the
compactified half-lines.

It remains to control hidden height. For $P\le Q$ of equal rank
let
\[
                 l(P,Q)=\sup_Z c(P,Q)(Z)
\]
over ideal classes in the limit system, with $l=0$ for the zero
interval; the cuts are well defined since $c(P,Q)=p_Q C([P:Q],\cdot)$
in positive rank. We claim $l$ is additive on successive intervals of
the same saturation. One inequality follows from \eqref{cuttriangle}. For the
other, let $P\le Q\le R$ have rank $p$ and let $z=[B:V]$, $w=[B':V']$
be independent test pairs. Then
\begin{equation}\label{successivecut}
           c(P,Q)(z)+c(Q,R)(w)\le c(P,R)(z+w).
\end{equation}
Indeed, with the directed length $\ell(U,U')=\mathsf h(U')-\mathsf
h(U+U')$ on the common saturation and $A=PVV'$, $D=QBV'$, $E=RBB'$,
modularity gives $\ell(A,E)\le\ell(A,D)+\ell(D,E)$, and after division
by $rV\,rV'$ these three lengths are
\[
 p(m(z)+m(w))-c(P,R)(z+w),\quad
 p m(z)-c(P,Q)(z),\quad p m(w)-c(Q,R)(w)
\]
by \eqref{sfph}. Passing to limits in \eqref{successivecut} and
taking separate suprema, using closure of the ideal cone under
addition, proves additivity.

For $M=[\bar Q]$, Proposition~\ref{hiddenprop}(4) gives
$l(Q,M)=\mathsf h(Q)-h_Q$. Thus for $P\le Q$ as above
\[
        h_P-h_Q=\mathsf h(P)-\mathsf h(Q)-l(P,Q).
\]
Hence $h_P=h_Q$ implies $h_{P+H}=h_{Q+H}$ for all $H$: for
$U=(P+H)\cap Q$, $h_U=h_Q$ by Proposition~\ref{hiddenmono},
$c(U,Q)=c(P+H,Q+H)$ by the two cut identities before
Proposition~\ref{tailrestrict}, and $\mathsf h(U)-\mathsf h(Q)=\mathsf
h(P+H)-\mathsf h(Q+H)$ by modularity; apply the displayed formula.

Now induct on $m$ in the recursion for $W_{m,j}$. By induction and
the preceding assertion, the first summand can be enlarged to
$S_{m,j}$ without changing hidden height, and the second to
$S_{m,j-1}\cap I_{m+1}$, since the two have the same saturation and
their hidden heights agree by induction and the two independent laws
of Theorem~\ref{sheaflength}(3),(4). This is the sorted recursion; the
initial and empty cases are immediate, so \eqref{wordhidden} follows
from Proposition~\ref{sortedlaw}.
\end{proof}

\section{Paired heights and their finite approximations}\label{pairproof}
\sectionopening{In this section, we prove the height bound \eqref{graphheight} for the kernels of the paired profiles, first from finite approximation hypotheses and then by verifying them in Theorem~\ref{provedheight}.}

\subsection{The uniform height constant}\label{pairedheight}
\sectionopening{In this subsection, we show in Proposition~\ref{heightproof} that finite approximations of paired kernels by section sums give the bound \eqref{uniformheight}, deferring the verification of these hypotheses to Theorem~\ref{provedheight}.}
 Suppose each
ambient rank $k$ has an increasing flag $(T_k(v))_{0\le v\le k}$,
$rT_k(v)=v$, $T_k(k)=\top$. Intersecting with this flag and
restricting from a larger ambient space do not increase height.
Assume the flags and kernels are compatible under these
restrictions: for $v\le V$, $k\le N$, the restriction of
$K_N(\phi)\cap T_N(V)$ intersected with $T_k(v)$ is
$K_k(\phi)\cap T_k(v)$. Height on ordinary subspaces is lower
semicontinuous for rank distance. In the sheaf construction below the
finite sums carry height $\mathsf h$ with $H(\bar U)\le\mathsf h(U)$,
and rank convergence refers to their saturations.

For $x,x'\in Z$ the paired profiles are
\[
 \phi(\sigma)=E(x)\psi(x\sigma{x'}^{-1}),\qquad
 \phi'(\sigma)=E(x')\psi(x'\sigma x^{-1}).
\]
Set $a=C_0E(x)$, $a'=C_0E(x')$ with $C_0>0$, and
$m_0=E(x)\mu$, $m'_0=E(x')\mu$ with $0\le\mu\le C_0$.
Fix a positive integer $L$ and a number $\beta=1+\xi>1$.
Set
\[
 u=\beta a,\qquad u'=\beta a',\qquad \gamma=1+1/L.
\]
The following hypotheses, on both orders of the pair, are required
for every such choice, with no uniformity in $L,\xi$ in the
approximation. Besides the section properties below assume
$r(K_k(\phi)\cap T_k(v))=(v-m_0)_+$ for all $0\le v\le k$, and the
transposed formula at every width.

\begin{enumerate}
\item There are finite families of pairs $P_i,P'_i$ with section
spaces $\Gamma_v(P_i)$ and $\Gamma_{v'}(P'_i)$ at widths
$u\le v\le k$ and $u'\le v'\le k'$. Use independent copies
of the two section directions and set
\[
 U=\sum_i\big(\Gamma_v(P_i)\cap(P'_i)^k\big),\quad
 U'=\sum_i\big(\Gamma_{v'}(P'_i)\cap P_i^{k'}\big).
\]
Powers denote coordinate copies. Require the sections of each summand
of $U'$ at width $v$ to be $\Gamma_v(P_i)\otimes\Gamma_{v'}(P'_i)$, and
similarly for $U$ with factors exchanged; the identifications are
simultaneous in $i$ and respect ranks of sums.
\item For these summands $Y_i$ of $U'$, with $Y=\sum_iY_i$,
assume generation and vanishing in the form
\[
 (v-u)rY\le r\left(\sum_i\Gamma_v(Y_i)\right),
 \quad
 r\Gamma_v(Y)=v\,rY-\mathsf h(Y),
 \quad \Gamma_v(Y_i)\subset\Gamma_v(Y),
\]
and the transposed formulas for the summands of $U$.
\item As the approximation improves at fixed $k,v$, for $v\ge\gamma u$
the spaces $\bar U$ converge to $K_k(\phi)\cap T_k(v)$ of rank
$(v-m_0)_+$. For $v'\ge\gamma u'$ the analogous assertion holds
for $U'$ with $m'_0$.
\end{enumerate}

We form two independent lists of $L$ blocks of $m$ sites each; in
each block the letter heights sum to $\le a/L$ on the first side and
$\le a'/L$ on the second, and slopes within a block are truncated at
$-u/L,-u'/L$. Besides the two original lists, we use the lists
switching from one to the other at a boundary between blocks. A
relation comparing adjacent lists uses just $L+1$ blocks, giving the
threshold $\gamma u$ instead of the threshold $2u$ that would result from
using only the two endpoints.

For fixed $0<t_*<1$ put
\[
 m=n^4,\quad d=\lceil\beta n^2\rceil,\quad
 \rho=\exp(-\xi n/2),\qquad j=\lceil(1-t_*)m\rceil .
\]
As $n\to\infty$, eventually $j+2d\le m$, and $j/m,(j+2d)/m\to1-t_*$.
With $V=K_k(\phi)\cap T_k(v)$, the rank limit for $\bar U$ follows
from
\[
 e(\bar U,V)\to0,\qquad \liminf rU\ge v-m_0,
\]
since $v\ge\gamma u\ge m_0$ and the distance is $2e(\bar U,V)+rV-rU$.
The excess bound uses uncut letters; the rank bound needs length
estimates and the ranks of intersections with low-slope terms
removed. Both are proved below.

\proofstep{The order-statistic calculation at the two thresholds}
The height convergence needed in the criterion is proved at the
level of local distributions. The following estimate is uniform even
when the finite part of a distribution has arbitrarily long tails.

\begin{lemma}\label{orderstat}
Fix $0<\alpha<1$ and $g>0$, and let $j/m\to\alpha$ with
$1\le j\le m$. Let $Y$ have any law on $[0,\infty]$ with
$p_*=\Pr(Y<\infty)\ge\alpha+g$ and finite
$M_Y=\mathbb E[Y\one_{Y<\infty}]$, where infinite values
contribute zero. Take $m$ independent copies and let $S_j$ be
the sum of the $j$ smallest. Write $p(u)=\Pr(Y\le u)$ and put
\[
 J_m=m\int_0^\infty(\alpha-p(u))_+\dd u .
\]
Then $\Pr(S_j=\infty)=O_g(m^{-1})$ and there is a sequence
$\epsilon_m\to0$, independent of the law, such that
\[
 \mathbb E\big[|S_j-J_m|\one_{S_j<\infty}\big]
       \le\epsilon_m m M_Y .
\]
\end{lemma}
\begin{proof}
Let $N(u)$ and $N_*$ count the samples $\le u$ and $<\infty$; their
means are $mp(u)$, $mp_*$ and their variances $\le m/4$. For large $m$,
$mp_*-j\ge mg/2$, so Chebyshev's inequality gives the first bound. Put
$R(u)=(j-N(u))_+-(j-N_*)_+\ge0$. On $\{S_j<\infty\}$,
$\int_0^\infty R(u)\dd u=S_j$, by integrating the number of the $j$
smallest observations above each threshold.

If $p=p(u)\le\alpha+g/2$, the Lipschitz property of $x_+$, Cauchy--Schwarz
and $(\alpha-p_*)_+=0$ give
\[
 \mathbb E|R(u)-m(\alpha-p)_+|
 \le 2|j-m\alpha|+\sqrt m,
\]
which is $\le o(m)(p_*-p)$ uniformly since $p_*-p\ge g/2$. For
$p>\alpha+g/2$ the target is zero. With $N_q\sim\operatorname{Bin}(m,q)$,
$D(q)=\mathbb E(j-N_q)_+$ has
\[
 D'(q)=-m\Pr\{\operatorname{Bin}(m-1,q)<j\}
\]
(differentiate the product probabilities one factor at a time:
changing that trial from failure to success decreases the positive
part by one iff the other $m-1$ trials have $<j$ successes). For
$p\le q\le p_*$ this probability is $O_g(1/m)$ by the same variance
estimate, since $(m-1)q-j\ge mg/4$ eventually. Thus
$\mathbb E R(u)=D(p)-D(p_*)\ll_g p_*-p$, and integration gives the
result since $\int_0^\infty(p_*-p(u))\dd u=M_Y$.
\end{proof}

For the application take $\alpha=1-t_*$ (the limiting ratio of both
thresholds $j$ and $j+2d$), and suppose the local length at $v$ is
distributed as $S_j$ for a local law $Y_{m,v}$ with
$\Pr(Y_{m,v}=\infty)\le t_1<t_*$. Assume measurability and
$m\int M_{Y_{m,v}}\dd v\le A$ uniformly. Then the integrated mean
absolute error on the finite part tends to zero, and the infinite part
costs at most $O_{t_*-t_1}(m^{-1})\int J_m(v)\dd v=O(A/m)$ in the
comparison with $J_m$, since $J_m(v)\le m M_{Y_{m,v}}$. So the
integrated finite lengths converge to the desired mass if
$\int J_m(v)\dd v$ does. In the agreement representation
$J_m(v)=m\int_0^\infty(\Pr(Y_{m,v}>u)-t_*)_+\dd u$. Precisely, suppose
$\sigma_*(c(v)\dd v)$ is Haar measure on $Z$ for a density $c\ge0$,
and where $c(v)>0$ assume
\[
 \Pr\{Y_{m,v}>c(v)E(x)h/m\}
      =s(x\sigma(v){x'}^{-1},h)\qquad(h>0),
\]
and assume tails at positive depths are $\le t_1$ elsewhere.
Substitution gives $J_m(v)=c(v)\phi(\sigma(v))$ and
$\int J_m(v)\dd v=m_0$ exactly. In particular
$\int\mathbb E(J_m(v)-S_j)_+\dd v=o(1)$, counting zero shortfall for
$S_j=\infty$; this is the separate lower approximation needed when
recovering sections. A further nonnegative height contribution
bounded by $m H_{\rm rem}\Pr\{\operatorname{Bin}(m-1,p_*)<j\}$ with
$mH_{\rm rem}$ bounded also tends to zero. Realizing these laws for
independent copies, identifying the height contribution, and
controlling the effect of removing slopes are separate geometric
requirements.

\begin{proposition}\label{heightproof}
Under the paired hypotheses for every fixed $L,\xi$ described
above, put $D_0=(C_0^2-C_0\mu-\mu^2)_+$. For $0\le v\le k$,
\begin{align}
 H(K_k(\phi)\cap T_k(v))
 &\le a'(a-m_0)+(v-a)_+m'_0 ,\label{sharpwidth}\\
 H(K_k(\phi)\cap T_k(v))
 &\le v m'_0+D_0 E(x)E(x').\label{sharpquadratic}
\end{align}
In particular \eqref{uniformheight} holds.
\end{proposition}
\begin{proof}
Fix $L,\xi$, put $V=\max(v,\gamma u)$, $V'=\gamma u'$, and enlarge the
ambient ranks to integers $\ge\max(k,V)$ and $\ge V'$ on the two
sides. Counting the same sum by the two section directions gives
\[
 (V-u)rU'\le
 r\left(\sum_i\Gamma_V(P_i)\otimes\Gamma_{V'}(P'_i)\right)
 \le V'rU-\mathsf h(U)
\]
(the lower bound by generation for the summands of $U'$, the upper by
inclusion in the sections of $U$ and vanishing at $V'$). With $K$ the
target at width $V$, rank convergence, monotonicity under saturation
and lower semicontinuity on the ordinary objects give
\[
 H(K)\le\liminf H(\bar U)\le\liminf\mathsf h(U)
 \le V'(V-m_0)-(V-u)(V'-m'_0)
\]
(both ranks are exact since $V\ge m_0$, $V'\ge m'_0$), and the right
side is $\gamma u'(u-m_0)+(V-u)m'_0$. Restrict to the original ambient
rank, intersect with $T_k(v)$, and let $\xi\downarrow0$, then
$L\to\infty$ (both limits of real upper bounds for one fixed
quantity) to get \eqref{sharpwidth}.

If $v\le m_0$ the kernel in the flag has rank and height zero. For
$v>m_0$, subtracting $v m'_0$ from \eqref{sharpwidth} and using
$\min(v,a)\ge m_0$ gives the bound $a'(a-m_0)-m_0m'_0$, hence
\eqref{sharpquadratic}.

Finally choose $x$ in the real factor with $E(x)=\lambda$, and $x'=zx$.
Then $\phi=\lambda\psi(\cdot\,z^{-1})$,
$\phi'=\lambda E(z)\psi(z\,\cdot)$, and by translation invariance
$m'_0=\lambda E(z)\mu$, $aa'=C_0^2\lambda^2 E(z)$. Since $D_0\le C_0^2$,
$v=k$ gives \eqref{uniformheight}. In particular the
\emph{transpose} mass enters the linear term.
\end{proof}

\subsection{Controlling the loss from removing low slopes}\label{pruning}
\sectionopening{In this subsection, we bound the loss from truncating low slopes in Lemma~\ref{flag} and Proposition~\ref{dyadic}, and apply these bounds simultaneously on blocks of independent copies, as needed in Section~\ref{pairedheight}.}
 For a scalar
object $B$ of ambient rank one set $P_u(B)=S_u$ on the interval
$[0,B]$ of Lemma~\ref{hn}. Thus $P_u(B)$ maximizes $u\,rA-H(A)$, has
slopes $\ge-u$, and contains every $A\subset B$ with slopes $\ge-u$,
since $F_u(A)\ge F_u(A\cap S_u)$ and supermodularity give
$F_u(A+S_u)\ge F_u(S_u)$. Lower slope bounds add under intersection
of independent scalar objects (Lemma~\ref{tensorbound}, when the
intersection realizes the independent product), so
\[
 \bigcap_i P_{u_i}(B_i)
        \subset P_{\sum_i u_i}\left(\bigcap_i B_i\right).
\]

\proofstep{Two defects}
We use the lattice of Section~\ref{presentations}, with saturation
$F\mapsto\bar F$ valued in the original objects and preserving finite
sums and intersections; an original object is identified with its
saturated sheaf, and $rF=r\bar F$. By \eqref{sheaffibre}, rank and
sheaf height $\mathsf h$ are modular, $\mathsf h\ge0$ decreases on
inclusions of equal rank, and $\mathsf h(\bar F)=H(\bar F)$. (The sum
of two saturated sheaves can have larger height than its saturation.)
The two defects are
\[
 D_r(X,Y)=r(X+Y)-rY,\qquad
 D_\ell(X,Y)=\mathsf h(Y)-\mathsf h(X+Y)
                         \quad(\bar X\subset\bar Y).
\]
Either defect $D$ is, on its domain, nonnegative and increasing in
$X$, and modularity gives
\[
 D(X+X',Y)=D(X,X'+Y)+D(X',Y),\qquad
 D(X,X\cap Y)=D(X,Y).
\]
Hence $D$ decreases in $Y$ (in the length case
$\overline{X\cap Y}=\bar X$, and enlarging $Y$ increases $X\cap Y$
without changing its rank). The triangle inequality follows by
inserting a sum, as for excess.

A saturated scalar factor $B$ acts by $BX=B^k\cap X$ in ambient rank
$k$. A site is an index for a set of coordinates on which an object
depends. For objects on disjoint sites this operation distributes
over sums in the other coordinates by Lemma~\ref{sfsaturated}, and by
\eqref{sfph}
\[
 r(BX)=rB\,rX,\qquad
 \mathsf h(BX)=H(B)rX+rB\,\mathsf h(X).
\]
Operations within specified sites keep this support (for $P_u$ by
uniqueness). For $B^-\subset B$ independent of $X,Y$ these laws give
\begin{equation}\label{thinlayer}
 D(BX,B^-X+BY)=(rB-rB^-)D(X,Y).
\end{equation}
Indeed $D(BX,BY)=rB\,D(X,Y)$, the term with $H(B)$ cancelling in the
length case; subtract $D(B^-X,BY)=D(B^-X,B^-Y)$ (intersect with
$B^-X$).

\begin{lemma}[Weighted removal of slope layers]\label{flag}
For finite $I$ and a positive integer $h$, at disjoint sites $i\in I$ take flags of saturated scalar objects
\[
 0=B_i^0\subseteq B_i^1\subseteq\cdots\subseteq B_i^h=B_i,
 \qquad \delta_{ir}=r(B_i^r)-r(B_i^{r-1})
\]
(superscripts index the flag). Let $S_j\subseteq I$ be finitely many
sets, $G_j\subseteq N$ sheaves off the sites of $S_j$, and $H_*$ off
$I$, with $\bar N\subset\bar H_*$ in the length case. Set
$B_S=\bigcap_{i\in S}B_i$ ($B_\varnothing=\top$) and
$X=\sum_j B_{S_j}G_j$. For $q\in\mathbb Z$ let
\[
 Y_q=H_*+\sum_j\ 
  \sum_{\substack{1\le r_i\le h\ (i\in S_j)\\
                           \sum_{i\in S_j}r_i\le q}}
   \left(\bigcap_{i\in S_j} B_i^{r_i}\right)G_j .
\]
Thus $Y_q=H_*$ at $q<0$. For $q\ge0$, $z>1$ and either defect,
\[
 D(X,Y_q)\le z^{-q-1} D(N,H_*)
                 \prod_{i\in I}\left(1+\sum_{r=1}^h
                                   \delta_{ir}(z^r-1)\right).
\]
\end{lemma}
\begin{proof}
Let $f(q)=D(X,Y_q)$; it decreases and is eventually zero. Form the
finite sum
\[
 R(f)=f(-1)+(z-1)\sum_{q\ge0}z^q f(q)\ge z^{q+1}f(q)\quad(q\ge0).
\]
We show $R(f)\le D(N,H_*)\prod_{i\in I}(1+\sum_{r=1}^h\delta_{ir}(z^r-1))$
by induction on $|I|$. If $I=\varnothing$ this follows from $X\subset N$.

Remove a site $i$. In a first problem absorb the full factor $B_i$
into the coefficient of every term using it, keeping the other terms;
the total is still $X$, with approximants $Y'_q$ and defect $f'(q)$.
In a second problem retain only the terms using $i$ and omit the
factor $B_i$ (also from the coefficients); write $X_1,Y^1_q,f_1(q)$.
Use the same $H_*,N$ throughout; the approximants of the second
problem are off $i$ (no such assertion is needed for the first).
Distributivity gives
\[
 Y'_q=Y_q+B_iY^1_q,\qquad X+Y_q=X+Y'_q=X+H_*.
\]
In the length case all approximants have saturation $\bar H_*$. For
$q\ge0$ put $A_r=Y_q+B_i^rY^1_q$; by the bound on $\sum_i r_i$ in $Y_q$,
$A_{r-1}\supset B_i^{r-1}Y^1_q+B_i^rY^1_{q-r}$, so by \eqref{thinlayer}
\[
 D(A_r,A_{r-1})\le\delta_{ir}D(Y^1_q,Y^1_{q-r})
 =\delta_{ir}\big(f_1(q-r)-f_1(q)\big),
\]
using $X_1+Y^1_s=X_1+H_*$ for all $s$. Summing over $r$ bounds
$f(q)-f'(q)$; also $f(-1)=f'(-1)$. Since $f_1$ is constant on negative
indices,
\[
 (z-1)\sum_{q\ge0}z^q(f_1(q-r)-f_1(q))=(z^r-1)R(f_1).
\]
Thus $R(f)\le R(f')+\sum_r\delta_{ir}(z^r-1)R(f_1)$, and both smaller
problems satisfy the same assumptions, so induction concludes.
\end{proof}

\begin{proposition}[A block with prescribed total height]\label{dyadic}
In the setting of Lemma~\ref{flag} suppose $|I|=m=n^4$ and
$\sum_i H(B_i)\le A$, with $A>0$. Suppose $Y\supset H_*$
contains $P_{\beta A}(B_T)G_j$ whenever $T\subseteq S_j$
and $|S_j\setminus T|\le d$. For fixed $\xi>0$ and all sufficiently
large $n$,
\[
 D(X,Y)\le \rho D(N,H_*).
\]
\end{proposition}
\begin{proof}
Take $h=m$, $\Delta=A/n^6$, $B_i^\ell=P_{\ell\Delta}(B_i)$ for
$1\le\ell<h$, $B_i^0=0$, $B_i^h=B_i$. The mean cost satisfies
\[
 \Delta\sum_{\ell=1}^h\ell\delta_{i\ell}
 =\Delta rB_i+\Delta\sum_{\ell=1}^{h-1}(rB_i-rB_i^\ell)
 \le\Delta+H(B_i),
\]
since testing the supremum defining $h^1(0,B_i;(\ell-1)\Delta)$ at
$B_i^\ell$ bounds the $\ell$th summand by the drop from price
$(\ell-1)\Delta$ to $\ell\Delta$, and the drops telescope from
$h^1(0,B_i;0)=H(B_i)$. Take $z=\exp(n^{-5})$, $q=\lfloor\beta n^6\rfloor$.
The logarithm of the product in Lemma~\ref{flag} is
\[
 \le e^{1/n}n^{-5}\sum_{i,\ell}\ell\delta_{i\ell}
 \le n e^{1/n}(1+n^{-2})
\]
since $\ell\le n^4$; multiplying by $z^{-q-1}$ gives
$\exp(-\xi n+O(1))\le\rho$.

In an allowed product, omitting the terminal factors with $\ell=h$
(at most $q/h\le d$ of them) enlarges the term; the remaining factors
have total lower slope $\ge-q\Delta\ge-\beta A$, so their product lies
in $P_{\beta A}(B_T)$ for the remaining set $T$. Thus $Y_q\subset Y$.
\end{proof}

\proofstep{Simultaneous application}
In each of $L$ blocks choose disjoint subsets $S,T$ of its sites with
$|S|+|T|\ge s$; let $B_S$ be the first-letter intersection and $Y_T$
the intersection of the strict second letters after substitution.
Let $I_s$ be the independent product over the blocks of the sheaf
sums of $B_S Y_T$, and $F_s$ the same with $B_S$ replaced in each
block by $P_{u/L}(B_S)$. For a saturated scalar $M$ and a sheaf $H_*$,
both supported off the whole list, the proposition with $A=a/L$ gives
\begin{equation}\label{prunegap}
 D(I_{s+d}\cap M,F_s+H_*)\le L\rho D(M,H_*),
\end{equation}
with $\bar M\subset\bar H_*$ in the length case.
Indeed, let $X_i$ be the intersection with $M$ of the product
using the first $i$ pruned block sums at threshold $s$ and the
remaining original block sums at threshold $s+d$. Then
$X_0=M\cap I_{s+d}$ and $X_L\subseteq F_s$.
To bound $D(X_{i-1},X_i+H_*)$ in block $i$ take
$N=M$ and coefficients $Y_T\cap M$ multiplied by the factors from all
other blocks, which are independent of this block; the coefficient may
use the $T$ sites of the current block, disjoint from $S$. Losing
$\le d$ sites leaves $\ge s$. For either defect,
\[
 D(X_{i-1}+H_*,X_i+H_*)=D(X_{i-1},X_i+H_*)\le\rho D(M,H_*).
\]
Sum by the directed triangle inequality. The intermediate sums
need not be nested.
With $M=\top$, $H_*=0$ and $c(A)=1-rA$ this gives
$c(F_s)\le c(I_{s+d})+L\rho$.

In the second direction, before substitution, take as coefficient
the first section space on the whole list multiplied by the other
blocks' second factors, with the choices of first subsets in this
term fixed. Its first section space $\Gamma_v(P_i)$ is supported on
the first section sites and these chosen first supports: a
permutation fixing them fixes the input list, and equivariance of the
construction preceding \eqref{sfsaturation} fixes its section space.
So the second sites to be deleted from this block do not enter that
space, and the other second factors in this coefficient use only the
remaining blocks. With $N=\top_k$, $H_*=0$, replacing the second
intersections by their steps $P_{u'/L}$ as the threshold falls from
$j+d$ to $j$ has rank defect $\le L\rho k$ for each list. This
comparison substitutes into no slope operation.

For the height comparison let $F=F_{j+d}$, $G$ the corresponding
object in the second copy, $I=I_{j+2d}$ in the first, $M=\bar G$,
$N=\bar I$, $L_*=F+G$, and use \eqref{prunegap} with $H_*=G$. The
length triangle inequality gives
\begin{align*}
 \mathsf h(L_*)&=\mathsf h(F+M)+D_\ell(M,L_*),\\
 D_\ell(M,L_*)&\le D_\ell(M,(M\cap N)+G)
           +D_\ell(M\cap N,M\cap I)+D_\ell(M\cap I,L_*),
\end{align*}
using $G\subset M$ in the first line and
$D_\ell((M\cap N)+G,L_*)=D_\ell(M\cap N,L_*)$ ($G\le L_*$) in the
second. By modularity and independence
$\mathsf h(F+M)=c(G)\mathsf h(F)+c(F)\mathsf h(M)$, and the three terms
in the second line are
\[
 c(I)(\mathsf h(G)-\mathsf h(M)),\quad
 rG(\mathsf h(I)-\mathsf h(N)),\quad
 \text{at most }L\rho(\mathsf h(G)-\mathsf h(M))
\]
(the first by $(M\cap N)\cap G=N\cap G$ and multiplying by the
independent $N$, the second by multiplying by $M$, the third by
\eqref{prunegap}). Consequently
\[
 \mathsf h(L_*)\le\mathsf h(I)+c(G)\mathsf h(F)
       +\max(c(F),c(I)+L\rho)\mathsf h(G).
\]
In particular, if $c(I),c(F),c(G)\to0$ and $\mathsf h(F),\mathsf h(G)$
are bounded, then $\mathsf h(F+G)\le\mathsf h(I)+o(1)$.

\subsection{The relations between the two images}\label{relations}
\sectionopening{In this subsection, we bound the correction term $h^1(0,K;v)$ for the kernel of the sum of two scalar maps, using the independent tensor and sheaf laws and changing one block at a time.}
 Let $f:P\to\top$, $g:P'\to\top$ be the two scalar maps (integer
matrices), with saturated sources of finite height on independent
sites and slopes $\ge-v_0$ relative to zero; let $R,R'$ be their
kernels and $F,G$ their sheaf images. By \eqref{sheaffibre} and
\eqref{sfrestrict}: the height of an image is the source height minus
the kernel height, and on the preimage of a saturated target $D$ the
image is the sheaf image intersected with $D$. These laws apply also
to vector targets and to the maps between tensor products below.

In particular $h^1$ does not increase under taking a saturated image:
if $B$ is the source, $L$ the sheaf image, $D\subset\bar L$ saturated
and $A\subset B$ its preimage, then
\[
 rB-rA=r\bar L-rD,\qquad
 H(B)-H(A)=\mathsf h(L)-\mathsf h(L\cap D)
           =\mathsf h(L+D)-H(D)\ge H(\bar L)-H(D),
\]
and compare the two suprema for $h^1$ in \eqref{variational}. For a
kernel, $h^0(0,R;v_0)\le h^0(0,P;v_0)=v_0 rP-H(P)$ by the lower slope
bound; since $h^1$ decreases in the parameter, for $v\ge v_0$
\[
 \mathsf h(F)+h^1(0,R;v)\le v_0 rF\le v_0 .
\]
The same holds for $G,R'$.

Let $B$ be the kernel of $(x,y)\mapsto f(x)+g(y)$ on $P\oplus P'$ and
$N$ the saturated image of
\[
 P\otimes P'\longrightarrow P\oplus P',\qquad
 u\longmapsto ((1\otimes g)u,-(f\otimes1)u).
\]
The two contractions commute, so $N\subset B$, and $h^1(0,N;v)=0$ for
$v\ge2v_0$ by Lemma~\ref{tensorbound} and the image comparison. By
exactness of tensoring the independent maps on the underlying
objects, images of the contractions are tensor products of the
corresponding images, also for restrictions to $R$ or $R'$. Hence,
for $M=R\oplus R'$,
\[
 B=M+N,\qquad
 M\cap N\supset (R\otimes\bar G)\oplus(\bar F\otimes R').
\]
For the equality: the common-value map on $B$ ($f$ on the first
coordinate, equivalently $-g$ on the second) has kernel $M$ and image
in $\bar F\cap\bar G=\bar F\otimes\bar G$ by independence, and on $N$
its image is already this product by the image formula for
$f\otimes g$. Since $M\le M+N\le B$, it has the same kernel and image
on $M+N$ and on $B$, so $B=M+N$ by rank-nullity and strict increase of
rank on proper inclusions. The inclusion follows by restricting the
contractions to $R\otimes P'$ and $P\otimes R'$.

\proofstep{Changing just one block in a relation}
Set $v_0=u$. Suppose the two maps are products of block maps
$f_i^b:P_i^b\to\top$, $1\le i\le L$, $b=0,1$, on $2L$ disjoint
supports, with regular sources $P_i^b$ of slopes $\ge-u/L$. Define
\[
 D_t=\bigotimes_{i\le t}P_i^1\otimes\bigotimes_{i>t}P_i^0
 \quad(0\le t\le L),\qquad D=\bigoplus_{t=0}^L D_t,
\]
so $P=D_0$, $P'=D_L$. Let $\pi:D\to\top$ be the sum of the product
maps, and regard $B,M,N$ as subobjects of the endpoint summands
$P_*=P\oplus P'$. For $1\le t\le L$ take the map
\[
 \bigotimes_{i<t}P_i^1\otimes P_t^0\otimes P_t^1\otimes
     \bigotimes_{i>t}P_i^0\ \longrightarrow\ D_{t-1}\oplus D_t
\]
contracting $f_t^1$ in the first component and $-f_t^0$ in the second.
Let $N_*$ be the sum of their ordinary images, equivalently the
saturated image of the direct sum of the maps. These are relations
for $\pi$ with source slopes $\ge-\gamma u$ by the independent product
bound and direct sums, so $h^1(0,N_*;v)=0$ for $v\ge\gamma u$.

Moreover $N\subset N_*$: on $P\otimes P'$ apply the $t$th map after
contracting $f_i^0$ for $i<t$ and $f_i^1$ for $i>t$; in $D_t$ the
negative contribution and the next positive contribution contract
identical indices and cancel, and the endpoint components give
exactly the map defining $N$. This is an identity of integer matrices
on the tensor arrays, requiring no surjectivity of the preliminary
contractions.

Take ordinary sums $Q=P_*+N_*$, $K=M+N_*$. The kernel on $Q$ is $K$,
since its intersection with $P_*$ is $B=M+N$. Hence $Q=P_*+K$,
$P_*\cap K=B$, and submodularity gives
\[
 rQ-rK=r(F+G),\qquad
 H(Q)-H(K)\le H(P_*)-H(B)=\mathsf h(F+G).
\]
No equality of the two sheaf images is needed. For $v\ge\gamma u$,
\begin{align*}
 h^1(0,K;v)&\le h^1(N_*,K;v)
 \le h^1(M\cap N_*,M;v)\\
 &\le h^1(M\cap N,M;v)\\
 &\le c(G)h^1(0,R;v)+c(F)h^1(0,R';v).
\end{align*}
The first inequality is \eqref{subaddrr}; the second is
supermodularity of $F_v$ applied to $M$ and any competitor between
$N_*$ and $K$ (whose sum with $M$ is $K$); the third uses
$N\subset N_*$; for the last, decrease the lower endpoint to the
displayed direct sum in $M\cap N$ and use \eqref{tensorcost} at
$(v,0)$ or $(0,v)$, since $h^1(\bar F,\top;0)=h^1(\bar G,\top;0)=0$.

The source and kernel are regular by the integer map and lattice
closure laws. Sections of $Q$ lie in the direct sum of the sections of
the $D_t$, and integer preimages commute with taking the kernel on
sections by \eqref{sfgammafibre} and the use of the same flag in
every coordinate. Thus, by \eqref{sfsec},
\begin{equation}\label{switchsections}
 r\big(\pi\,\mathcal G_v(D)\big)
 \ge v r(F+G)-\mathsf h(F+G)-h^1(0,K;v),
\end{equation}
where $\pi$ acts on section coordinates by the same integer matrix;
only the image on sections of $Q$ was used, dropping its nonnegative
source correction.

\subsection{Verification of the finite approximation}\label{heightactual}
\sectionopening{In this subsection, we verify in Theorem~\ref{provedheight} the paired hypotheses of Section~\ref{pairedheight} for the kernels of Theorem~\ref{allgraphs}, which gives the height bound \eqref{graphheight}.}
\begin{theorem}\label{provedheight}
Let $\psi=\psi_{t_*}$ be the area in \eqref{levelprofiles}
for $t_1<t_*<\gamma_B$, and let $\mu=\int\psi$. The kernels
of Theorem~\ref{allgraphs} satisfy the paired hypotheses of
Section~\ref{pairedheight}. In particular for every integer
$k\ge1$, $\lambda>0$ and $z\in Z$,
\begin{equation}\label{graphheight}
 H(K_k(\lambda\psi(\cdot\,z^{-1})))
       \le\lambda E(z)(k\mu+C_0^2\lambda).
\end{equation}
Here $C_0$ is the fixed constant of \eqref{codebounds}.
\end{theorem}

\begin{proof}
The flag and widening assertions hold by Theorems
\ref{coordinateproof}, \ref{movingkernels} and \ref{allgraphs}, and
the ranks at all widths by \eqref{movingrank}. Height decreases under
restriction along padding by the integer preimage inequality, and
under intersection with the strict flag by submodularity. It remains
to verify the finite approximation. Use the parameters $m,d,j,\rho$ of
Section~\ref{pairedheight} at $t_*$, put $b=Lm$, and take $r_b$ in the
real factor with $E(r_b)=1/b$. The letters
\[
 B_b=T_{x r_b}B,\qquad B'_b=T_{x'r_b}B
\]
have heights $\le a/b,a'/b$ by \eqref{codebounds}. Choose $2L$
disjoint blocks of $m$ distinct sites off both section directions,
two copies for each block index; a site is a disjoint copy of the
entire countable support of $B$, with the same permutation for both
alternatives on it. For $0\le t\le L$ use the list taking copy one
for the first $t$ blocks and copy zero for the rest. In each chosen
block select disjoint $S_\ell,T_\ell$ with $|S_\ell|+|T_\ell|\ge j$, and
include the pair
\[
 P_i=\bigcap_{\ell=1}^L P_{u/L}(B_{S_\ell}),\qquad
 P'_i=\bigcap_{\ell=1}^L P_{u'/L}(B'_{T_\ell}),
\]
where $i$ runs through all lists and choices. All objects are regular
by finite expressions and regularity of the slope steps, supports
within each pair are disjoint, and the product slope bounds are
$-u,-u'$. Corollary~\ref{sfpaired} gives the first two hypotheses,
including the simultaneous identifications of sums. We verify
convergence for $v\ge\gamma u$; the same proof, with the two letters
and the section directions interchanged, gives the transposed case.

Choose one generic substitution $y$ preserving the expressions in the
raw second letters and the strict sections of the first factors, for
all indicated indices and the sequence of approximations at this
fixed width, and also the kernel $K_k(\phi)$ and flag; require
\eqref{agreementmeet}--\eqref{agreementout} and \eqref{graphkernel} for
these data. Let $Y_i$ be the strict image of the second letter at site
$i$, $J=J_y(\phi)$ (of mass $m_0$), and
\[
 I=[B_b]+[yB'_b]=F_y(xr_b,x'r_b).
\]
On a single block the untruncated sum with threshold $s$ is $W_{m,s}$
for $m$ independent copies of $I$: expand the products of sheaf sums
using disjoint sites; the terms with exactly $s$ chosen sites contain
all terms with more sites, and each product of selected saturated
letters is a saturated intersection. The same applies to a whole list
of $b$ sites with one global threshold, without subdivision
constraint.

For $(M,s)\in\{(m,j+2d),(b,Lj)\}$ and $W=W_{M,s}$,
\begin{equation}\label{wordlimit}
 p_W\to1,\qquad \mathsf h(W)=(M/b)m_0+o(1),\qquad
 L_{(M/b)J}(W)\to0.
\end{equation}
For the full local law of $I$, the probability of a finite order is
$p_I\ge1-t_1$ a.e.\ by \eqref{agreementout} and
Theorem~\ref{sheaflength}(1). For the fixed profiles and approximation
sequence take a common conull set for the countably many laws in this
calculation; this removes only null sets, including
$P_y\setminus P_y^0$. The integrated finite mean of $I$ is
$\mathsf h(I)-h_I\le a/b$. By Theorem~\ref{sumleast} the law of $W$ is
that of the sum of the $s$ least orders among $M$ samples. Apply
Lemma~\ref{orderstat} with $\alpha=1-t_*$, $g=t_*-t_1>0$; at
$v_1\in P_y^0$ its target is
\[
 M\int_0^\infty(T_I(v_1,e)-t_*)_+\dd e
       =(M/b)\lambda_y(v_1) E(x)\psi(x o_y(v_1)/x')
\]
by \eqref{agreementmeet}, and it vanishes a.e.\ elsewhere by
\eqref{agreementout}; thus it equals $(M/b)J$. The lemma gives the
rank convergence, convergence of the integrated finite mean to
$(M/b)m_0$, and vanishing integrated shortfall $L_{(M/b)J}(W)$. By
\eqref{wordhidden} the remaining height
\[
 h_W=M h_I\Pr\{\operatorname{Bin}(M-1,p_I)=s-1\}
\]
tends to zero since $Mh_I\le a$ and the threshold stays a fixed
proportion below the mean. This proves \eqref{wordlimit}.

For the upper excess enlarge each second factor at level $j$ to the
full intersection on the selected $T$ sites; these terms and their
sums are preserved by $y$, and each becomes
\[
 \Gamma_v(P_i)\cap Y_T^k=\Gamma_v(P_i\cap Y_T)
                \subset\mathcal G_v(W_{b,Lj})
\]
for the corresponding list, $T=\bigcup_\ell T_\ell$; the containment holds already for sheaves. Indeed, putting
$S=\bigcup_\ell S_\ell$, we have
\[
 [P_i\cap Y_T]\le [B_S\cap Y_T]\le W_{b,Lj}.
\]
The first inclusion uses $P_{u/L}(B_{S_\ell})\subseteq B_{S_\ell}$.
For the second, retain any $Lj$ of the $|S|+|T|\ge Lj$ selected
letters. Their product is a summand of $W_{b,Lj}$ containing
$[B_S\cap Y_T]$ by independence. This uses no substitution into a
slope step. The target becomes $N_k(J)\cap T_k(v)$, so
\eqref{wordlimit} and Proposition~\ref{vancriterion} give vanishing
excess, also for the sum over the fixed $L+1$ lists.

For the rank bound let $U_1$ be the enlarged sum before substitution
with threshold $j+d$ in each block. Its excess over $\bar U$ is
$\le L(L+1)\rho k$ by the second-direction argument after
\eqref{prunegap}, and its rank is preserved by $y$. At each block of
each copy let $P_\ell^b$ (notation of Section~\ref{relations}, $b$ the
copy) be the ordinary direct sum over
\[
 P_{u/L}(B_S)\cap Y_T,\qquad S\cap T=\varnothing,\quad
                                    |S|+|T|\ge j+d,
\]
with integer addition maps. The source slopes are $\ge-u/L$ by
independence and strictness of $Y_T$. Rearranging coordinates, every
$D_t$ is the direct sum of all corresponding whole-list
intersections, so taking their sections and applying $\pi$ gives
exactly the substituted enlarged sum; no tensor formula for the
sections of several blocks in the same direction is needed.

By \eqref{sfph} the sheaf images on the two endpoint lists are the
independent products $F,G$ of their block images. In either endpoint
list the untruncated product $I_{j+2d}$ of Section~\ref{pruning} has
corank $o(1)$ and height $m_0+o(1)$, since its factors satisfy
\eqref{wordlimit} with $M=m$, ranks multiply, and its height is the
sum of each factor height times the product of the other ranks. By
\eqref{prunegap}, $c(F),c(G)=o(1)$. The individual heights and kernel
corrections are $\le u$ by Section~\ref{relations}, so the height
computation following \eqref{prunegap} gives
$\mathsf h(F+G)\le m_0+o(1)$, and the kernel correction for $K$ in
\eqref{switchsections} is $o(1)$. Hence
\[
 rU_1\ge v-m_0-o(1),\qquad
 rU\ge v-m_0-o(1)-L(L+1)\rho k .
\]
Since $L,\xi,k,v$ were fixed, this proves the rank limit. The paired
hypotheses hold for every $L,\xi$, so Proposition~\ref{heightproof}
gives \eqref{graphheight}.
\end{proof}
Here $x,x'$ were arbitrary fixed translations and all limits were
taken at them, so the constant $C_0^2$ is common to every pair,
admissible level and width; in particular it is available before any
scale is chosen as a function of the prime range.

\section{From excess to an integral on rectangles}\label{boxesactual}
\sectionopening{In this section, we define the rectangle functional $\Lambda(\psi;\alpha,\beta)$ through local excess, prove in Theorem~\ref{boxdensity} that it is the integral of a density $\mathcal L$, and show via Theorem~\ref{transposeactual} that $\mathcal L$ is symmetric.}
In this section profiles on $Z$ are nonnegative integrable Borel
functions modulo Haar null sets, with the kernels of
Theorem~\ref{allgraphs}. Section directions, when there is a choice,
are indicated by superscripts; all copies of a direction use the same
coordinates transported by site permutations. Define
\[
 S_u f(x)=f(x/u),\qquad P_u f(x)=E(u)f(ux).
\]

\proofstep{Simultaneous profiles}
In any fixed countable list of directions, \eqref{graphkernel} and the
realization by $N$ hold simultaneously for all profiles at a generic
$y$. Indeed, choose a countable dense subset of $L^1_+(Z)$ (by
regularity of Haar measure and a countable base). For every dense
profile and $j\ge1$ fix one moving scalar approximant off the section
sites with the sum of the three errors of \eqref{vanapprox} $<1/j$
generically, as in the completeness argument of
Section~\ref{movingcone}. Impose these countably many bounds, the
dense kernel identities and the simultaneous isometry on the
generated separable closed system. At a surviving $y$, $J_y$ is an
$L^1$ isometry by \eqref{normalshift}. Given $\phi$, take dense
$\psi_j$ with $\|\psi_j-\phi\|_1<1/j$; for the selected approximant to
$J_y(\psi_j)$ the total error for $J=J_y(\phi)$ is $<3/j$ by the
scalar length bound and the integral triangle inequality.

For a regular scalar approximant $I$ put $d=\int J$ and
$\epsilon_I=\mathsf h(I)-d\,rI+L_J(I)$. Taking limits in
\eqref{finitevancost} in the two orders gives
\[
 \begin{split}
 e(\mathcal G_k(I),N_k(J))&\le L_J(I),\\
 e(N_k(J),\mathcal G_k(I))&\le \epsilon_I+k(1-rI),
 \end{split}
\]
so the rank distance is $\le|\mathsf h(I)-d|+2L_J(I)+(k+d)(1-rI)$,
and the same approximants converge at every fixed width. On the
source side take the same limits by \eqref{graphkernel} and the
simultaneous isometry of Section~\ref{movingpoints}. This includes all
translates and does not require a single set of places on which
representatives of every profile satisfy a pointwise identity.

\subsection{An auxiliary direction}
\sectionopening{In this subsection, we introduce the auxiliary excess $M_J(X,N)$, show in \eqref{auxbound} and \eqref{auxlimit} that it bounds the excesses of section images in a second direction and is their limit, and derive \eqref{auxspan}.}
For a nonnegative integrable function $J$ on places admitting
regular approximants, put $m_J=\int J\dd\mu$. Define
\begin{equation}\label{auxexcess}
 M_J(X,N)=\int_\Omega\int_0^{J(v)}D_v(X,N;a)\dd a\dd\mu(v)
       =L_J([X]+[N])-rN\,m_J ,
\end{equation}
the last expression being used only for inputs of finite height. The first
is defined on the rank closure by \eqref{lipdepth}, is
$\le m_J e(X,N)$, and satisfies
\[
 M_J(X,N)-M_J(X',N')\le m_J(e(X,X')+e(N',N)).
\]

Take a regular sheaf $F$, an integer map $f$ of output arity $b$, a
strict constant $N$ of arity $b$, and an auxiliary direction off all
these supports, with $V_l=N_l(J)$ in it. In an $l\times b$ array let
$V_l^L$ be the condition on every column and $N^R$ that on every row.
Then
\begin{align}
 e(f_l\mathcal G_l(F),V_l^L+N^R)
      &\le L_J(fF+[N])-rN\,m_J,\label{auxbound}\\
 \lim_{l\to\infty} e(f_l\mathcal G_l(F),V_l^L+N^R)
      &=L_J(fF+[N])-rN\,m_J.\label{auxlimit}
\end{align}
Indeed $f_l\mathcal G_l(F)+N^R\subset\mathcal G_l(fF+[N])$ by
composition and addition of lifts, with rank deficit tending to zero:
apply \eqref{sfsec} to $F\times[N]$, its intersection with the kernel
of $(f,1)$, and its image; by \eqref{sfgammafibre} the first two
section ranks subtract to the rank on the left of the inclusion, the
linear and constant terms agree with those of the image by
\eqref{sheaffibre}, and all three corrections tend to zero. Apply
\eqref{vanboth} to the image. For $l\ge m_J$ subtract
$e(N^R,V_l^L)=rN\,m_J$ (independence), using
$e(U+W,V)=e(U,V+W)+e(W,V)$ (modularity). For smaller $l$ pad to width
$l'\ge m_J$: section images widen, and \eqref{paddedcolumns} with $P$
the padded column space and $V=V_{l'}$ shows that the target sum pulls
back to the corresponding sum at width $l$, since $P\cap V$ is the
padded $V_l$ and the row condition $N$ is independent of the column
sites. This proves \eqref{auxbound} at every width.

For $X\in\mathcal E$, $F=[X]$, $f=1$, the right side of
\eqref{auxlimit} is $M_J(X,N)$. In particular, for a padding map $i$
in the output coordinates and strict $N,N'$,
\begin{align}
 M_J(X,i^{-1}N)&\le M_J(iX,N),\label{auxpad}\\
 M_J(X,N)+M_J(X\cap N,N')&\le M_J(X,N\cap N')\notag\\
 &\le M_J(X,N)+M_J(X,N').\label{auxinter}
\end{align}
For \eqref{auxpad}: sections commute with padding, and the preimage of
the sum is $V_l^L+(i^{-1}N)^R$ by the same independent rank
calculation with columns and rows exchanged. For \eqref{auxinter}:
$(V_l^L+N^R)\cap(V_l^L+(N')^R)=V_l^L+(N\cap N')^R$, by computing the
ranks of their sum and of each term by independence; and for
subspaces $U,P,Q$,
\[
 e(U,P\cap Q)=e(U,P)+e(U\cap P,Q)
                    \le e(U,P)+e(U,Q),
\]
with $\Gamma_l(X\cap N)=\Gamma_l(X)\cap N^R$. By rank continuity these
hold on all of $\mathcal A$.

Local spanning principle: if $X_1,X_2\subset X$ in $\mathcal A$,
$X_1\subset N$ for strict $N$, and $e(vX,vX_1+vX_2)\le\epsilon$ a.e.\
on $\{J>0\}$, then
\begin{equation}\label{auxspan}
        M_J(X,N)\le M_J(X_2,N)+\epsilon m_J.
\end{equation}
First, for arbitrary $X,X_1,X_2\in\mathcal E$ (no inclusions) and
$U=X+X_1+X_2$,
\begin{align*}
 M_J(U,N)&\le M_J(X_1,N)+M_J(X_2,N)\\
 &\qquad+\int J(v)\big(rU-r(vX_1+vX_2)\big)\dd\mu(v).
\end{align*}
Indeed, for $G=[X_1]+[X_2]\le[U]$, Proposition~\ref{submodlaw} bounds
the cost of replacing $G$ by $[U]$ after adding $[N]$ by
$rU\,m_J-L_J(G)$; by \eqref{evalupper} and the image law
$L_J(G)\ge\int J(v) r(vX_1+vX_2)\dd\mu(v)$; and adding $[X_1],[X_2]$
successively to $[N]$ costs at most the sum of their separate
increments by the same proposition. The inequality passes to rank
limits since evaluation contracts excess. Under the stated inclusions
$U=X$ and $M_J(X_1,N)=0$, proving \eqref{auxspan}.

\subsection{The functional and its elementary rules}
\sectionopening{In this subsection, we define the functional $\Lambda(\psi;\alpha,\beta)$ by \eqref{boxdrift}, identify it with $M_{J'}$ at generic $y$, and prove its bounds, monotonicity and scaling rules.}
In a fixed direction define
\begin{align}
 \Lambda_k(\psi;\alpha,\beta)
  &=\int_Z\int_0^{\alpha(\theta)}
  d(K_k(\psi),T_{\theta^{-1}}K_k(\beta);a)\dd a\dd\theta,
                                                   \label{boxdrift}\\
 \Lambda(\psi;\alpha,\beta)&=\sup_k\Lambda_k(\psi;\alpha,\beta).
                                                       \notag
\end{align}
The integrand is measurable by \eqref{driftcomparison}, continuity of
translation and right continuity in depth. For generic $y$, with
$J'=J_y(\alpha)$, $J=J_y(\beta)$,
\begin{equation}\label{boxgeneric}
 \Lambda_k(\psi;\alpha,\beta)
            = M_{J'}(K_k(\psi),N_k(J)),
\end{equation}
by \eqref{driftactual} with $z=z'=1$, \eqref{graphkernel} and the
substitution of \eqref{normalshift}; a common generic set for all
profiles exists by countable density, \eqref{lipdepth},
\eqref{driftcomparison} and the simultaneous realization above. All
values are unchanged on transport to another direction, since lengths
and strict kernels transform by the same permutation (invariance of
the local laws and transport of the approximants). The supremum is a
limit by widening, \eqref{auxpad} and monotonicity in the subspace.

In particular for $K_k(\psi)$ of finite height, with another
direction $\tau$ on disjoint sites,
\begin{equation}\label{actualrectangle}
 e\big(\Gamma_l^\tau(K_k(\psi)),
           (K_l^\tau(\alpha))^L+(K_k(\beta))^R\big)
                       \le\Lambda_k(\psi;\alpha,\beta).
\end{equation}
After fixing $\psi$, choose $y$ also fixing the countable list of
strict section spaces in this display and apply $y$ to the excess;
the two targets become the corresponding strict kernels, and
\eqref{auxbound} with $F=[K_k(\psi)]$, $f=1$ and cutoff $J'$ applies.
Thus \eqref{actualrectangle} uses no uniformity in the height.

Write $\|\alpha\|=\int\alpha$ for nonnegative profiles. Then
\begin{align}
 0\le\Lambda(\psi;\alpha,\beta)&\le
 \Lambda(0;\alpha,\beta)=\|\alpha\|\,\|\beta\|,\label{boxmax}\\
 \Lambda(\psi;\alpha,\beta)-\Lambda(\psi';\alpha,\beta)
      &\le\|\alpha\|\,\|(\psi'-\psi)_+\|.\label{boxlip}
\end{align}
Both $\Lambda$ and $\|\alpha\|\,\|\beta\|-\Lambda$ increase in $\alpha$
and in $\beta$. Indeed in \eqref{boxgeneric} the integrand is
$\le cN_k(J)\le\|\beta\|$, with equality for $\psi=0$,
$k\ge\|\beta\|$, and replacing $\beta$ by $\beta'\ge\beta$ increases
it by $\le\|\beta'-\beta\|$ by \eqref{lipdepth} and \eqref{graphkernel};
the same two estimates on the first input give \eqref{boxlip}. The
first side is additive on disjoint supports by \eqref{boxdrift}. Also
\begin{align}
 \Lambda(\psi;S_u\alpha,S_u\beta)&=\Lambda(\psi;\alpha,\beta),
                                                   \label{boxshift}\\
 \Lambda(S_u\psi;P_u\alpha,\beta)&=E(u)\Lambda(\psi;\alpha,\beta).
                                                   \label{boxscale}
\end{align}
For the first equality substitute $\theta=u\theta'$; for the second
put $\theta'=u\theta$, $a=E(u)a'$ and use \eqref{driftshifting} and
\eqref{graphkernel}.

\subsection{Two orders of approximation}\label{approachbox}
\sectionopening{In this subsection, we approximate the kernels $K_k(\psi)$ by strict images $X_{m,k}$ of moving approximants, and show that $\Lambda$ is recovered from these approximations in both orders of limits.}
Take $F_{m,y}=f_m[Y_m\cap yB_m]$ satisfying \eqref{vanapprox} for
$J_y(\psi)$, with both inputs off the fixed direction as in
Section~\ref{movinglift}; thus $Y_m$ is regular of finite height and
$B_m\in\mathcal A$. With $f_{m,k}$ the repeated output on $k$ rows put
\[
   U_{m,k}=\Gamma_k(Y_m)\cap B_m^R,\qquad
   X_{m,k}=f_{m,k}U_{m,k}.
\]
These lie in $\mathcal A$ since the sections are strict. For every
fixed $j$,
\begin{align}
 \lim_{m\to\infty}\sup_k e(X_{m,k},K_k(\psi))&=0,
                                                \label{boxupper}\\
 \lim_{m\to\infty}\limsup_{k\to\infty}
        e(i_{j,k}K_j(\psi),X_{m,k})&=0,\label{boxlower}
\end{align}
where $i_{j,k}$ is padding, $k\ge j$. Indeed, for a generic
substitution $x$,
\[
   xX_{m,k}=f_{m,k}\Gamma_k(Y_m\cap xB_m)
                     \subset\mathcal G_k(F_{m,x}),
\]
so the first assertion follows from \eqref{vanboth}, with upper bound
$L_{J_x(\psi)}(F_{m,x})$ for every $k$. For fixed $m,j$ the preimage
under $i_{j,k}$ converges to $\mathcal G_j(F_{m,x})$ as $k\to\infty$ by
\eqref{movingliftformula}, and $\mathcal G_j(F_{m,x})\to N_j(J_x(\psi))$
as $m\to\infty$ by Proposition~\ref{vancriterion}. Preservation of
ranks by $x$ and $e(i_{j,k}P,Q)=e(P,i_{j,k}^{-1}Q)$ give
\eqref{boxlower}.

For the fixed $J',J$ in \eqref{boxgeneric} these comparisons give
\begin{align}
 M_{J'}(X_{m,k},N_k(J))&\le\Lambda(\psi;\alpha,\beta)+o_m(1)
                                     \quad\text{uniformly in }k,
                                                      \label{approachup}\\
 \lim_{m\to\infty}\liminf_{k\to\infty}
 M_{J'}(X_{m,k},N_k(J))&=\Lambda(\psi;\alpha,\beta).
                                                      \label{approachdown}
\end{align}
The upper bound follows from \eqref{auxexcess} and \eqref{boxupper}.
For the lower bound choose $j$ attaining the supremum up to an
arbitrary $\epsilon>0$, apply \eqref{auxpad} to $K_j(\psi)$, and use
\eqref{boxlower} and \eqref{auxexcess}; only \eqref{boxlower} is
needed for the corresponding lower limit inequality.

\subsection{Disjoint conditions}
\sectionopening{In this subsection, we prove in Theorem~\ref{boxsplit} that $\Lambda(\psi;\alpha,\beta)$ is additive in $\beta$ on disjoint supports and nonincreasing in $\psi$, whose values matter only at the ratios $\rho/\theta$ with $\alpha(\theta)\beta(\rho)>0$.}
\begin{theorem}\label{boxsplit}
The functional is additive in its second side $\beta$ on
disjoint supports. Moreover
\[
 \psi\ge\chi\ \text{at }\rho/\theta
 \text{ for a.e. }(\theta,\rho)\text{ with }\alpha(\theta)\beta(\rho)>0
 \quad\Longrightarrow\quad
 \Lambda(\psi;\alpha,\beta)\le\Lambda(\chi;\alpha,\beta).
\]
\end{theorem}
\begin{proof}
Fix $\psi,\alpha,\beta$, a fourth profile $\delta$, and the preceding
approximants. Choose $y$ generic as above, imposing also
\eqref{pureexpressions} for the countable data
$U_{m,k},X_{m,k},K_k(\delta)$ and Proposition~\ref{liftsections} on
$[Y_m\cap yB_m]$. With $J',J$ of \eqref{boxgeneric} and $N=N_k(J)$,
take one of the following additional conditions $G$ in width $k$.
\begin{enumerate}
\item $G=N_k(J_y(\delta))$, where $\beta\delta=0$ a.e.
\item $G=K_k(\delta)$, where $\delta(\rho/\theta)=0$ for a.e.\
$(\theta,\rho)$ with $\alpha(\theta)\beta(\rho)>0$.
\end{enumerate}
In both cases, for a.e.\ $v$ with $J'(v)>0$ there is a regular cutoff
$J_2$ of mass $\|\delta\|$, disjoint from $J$, with $vG=vN_k(J_2)$ for
all $k$: in case 1 take $J_2=J_y(\delta)$, in case 2
$J_2=J_y(S_\theta\delta)$ with $\theta=o_y(v)$, by
\eqref{pureexpressions} and simultaneous realization. Disjointness is
an a.e.\ statement on the place space for this fixed $\theta$, which
holds for a.e.\ required $\theta$ by Fubini and \eqref{normalshift}.

Fix $m$ and suppress it. Set $W_x=Y\cap xB$. For generic $x$,
$rW_x=r_0$ and the sequence $(h^1(0,[W_x];j))_{j\ge1}$ are constant,
since the height and the section ranks are generically constant by
Proposition~\ref{liftsections}; use \eqref{sfsec}. This common sequence
tends to zero. Put $U=U_{m,k}$, $U_1=U\cap N^L$, $U_2=U\cap G^L$. Then
\[
    rU-rU_1\le r_0\|\beta\|,\qquad
    rU-rU_2\le r_0\|\delta\|.
\]
Indeed, choose a fresh generic $x$ preserving these ranks, sending $U$
to $\Gamma_k(W_x)$ and fixing the specified strict kernels (in case 2
it sends $G$ to $N_k(J_x(\delta))$), and apply \eqref{vanboth} for the
respective cutoff, using $L_D([W_x])=r_0 m_D$.

At the places considered, $vU=v\Gamma_k(W_{\theta y})$ by
\eqref{pureexpressions}, hence
\[
 vU_1\cap vU_2\subset v\big(\Gamma_k(W_{\theta y})\cap N_k(J\vee J_2)^L\big),
\]
since evaluation of an intersection lies in the intersection of
evaluations, using for the joint target exactness on strict constants
and the identity for maxima of cutoffs. By \eqref{vanboth} the
codimension in $vU$ of the right side is at least
\[
 r_0(\|\beta\|+\|\delta\|)
      -h^1(0,[W_{\theta y}];k-\|\beta\|-\|\delta\|).
\]
The correction tends to zero uniformly in $\theta$, by monotonicity in
the width and the common integer sequence (all translates of $y$ were
included in the generic assertion). Modularity and rank preservation
give $e(vU,vU_1+vU_2)=o_k(1)$ uniformly at these places.

Let $X=X_{m,k}$. Then $vX=f_{m,k}(vU)$ by \eqref{pureexpressions} for
$X,U$ and exactness on the strict objects after substitution by
$\theta y$; also $f_{m,k}U_1\subset X\cap N$,
$f_{m,k}U_2\subset X\cap G$, and evaluation of an image contains the
image of the evaluation. Taking images in the spanning estimate and
applying \eqref{auxspan} gives
\[
 M_{J'}(X,N)\le M_{J'}(X\cap G,N)+o_k(1)
\]
for each fixed $m$. The right side is
$\le M_{J'}(K_k(\psi)\cap G,N)+o_k(1)+o_m(1)$ by \eqref{boxupper} and
contraction of excess under intersection with $G$, so by
\eqref{approachdown}
\[
 \Lambda(\psi;\alpha,\beta)\le
       \liminf_{k\to\infty}M_{J'}(K_k(\psi)\cap G,N).
\]

In case 1 add $\Lambda(\psi;\alpha,\delta)$ and use the lower bound in
\eqref{auxinter} with $G$ first and $N$ second; since
$G\cap N=N_k(J_y(\beta+\delta))$ the sum is
$\le\Lambda(\psi;\alpha,\beta+\delta)$, and the upper bound in
\eqref{auxinter} gives the reverse inequality. In case 2 we get
$\Lambda(\psi;\alpha,\beta)\le\Lambda(\psi\vee\delta;\alpha,\beta)$;
apply this with $\delta=\chi\one_{\{\chi>\psi\}}$ and use
\eqref{boxlip}, since $\psi\vee\delta\ge\chi$. This proves the theorem.
\end{proof}

\subsection{Averaging rectangles}
\sectionopening{In this subsection, we prove in Theorem~\ref{boxdensity} that $\Lambda(\psi;\alpha,\beta)$ is an integral over $Z^2$ of a continuous density $\mathcal L(c,a,b)$, monotone in each variable and Lipschitz in $c$.}
\begin{theorem}\label{boxdensity}
There is a continuous function $\mathcal L(c,a,b)$ on the
nonnegative octant with
\[
   0\le\mathcal L(c,a,b)\le\mathcal L(0,a,b)=ab
\]
such that
\begin{equation}\label{actualdensity}
 \Lambda(\psi;\alpha,\beta)=
 \iint_{Z^2} E(\sigma)\mathcal L\big(\psi(\sigma),
             \alpha(\theta)/E(\sigma),\beta(\sigma\theta)\big)
                        \dd\sigma\dd\theta .
\end{equation}
Both $\mathcal L$ and $ab-\mathcal L$ increase in $a$ and in $b$, and
$\mathcal L$ decreases in $c$ and is $a$-Lipschitz in $c$.
\end{theorem}
\begin{proof}
For bounded measurable $R=A\times B\subset Z^2$ and fixed
$c,a,b\ge0$, set
\[
 M_{c,a,b}(R)=
  \Lambda(c\one_K;a\one_A,b\one_B)
       \qquad(K\text{ compact containing }\overline B\,\overline A^{-1}).
\]
By Theorem~\ref{boxsplit} the value is independent of $K$; keeping a
common $K$ on subdividing either side, $M$ is additive on rectangular
grids, and $0\le M\le ab|R|$. The monotonicities in the two
amplitudes apply to $M$ and to $ab|R|-M$. Extending by linearity to
rectangular step functions (refining to one grid) gives a
well-defined functional of $L^1$-norm $\le ab$.

Consider the maps
\[
  T=T_{u,v}:(\theta,\rho)\longmapsto(\theta v/u,\rho v).
\]
By \eqref{boxshift} and \eqref{boxscale},
\[
 M_{c,a,b}(TR)=q M_{c,a/q,b}(R),\qquad q=E(u).
\]
Consequently
\[
 |M_{c,a,b}(TR)-M_{c,a,b}(R)|\le |q-1|ab|R|.
\]
Indeed, for $q\ge1$ both $(q-1)M_{c,a,b}(R)$ and
$q(M_{c,a,b}(R)-M_{c,a/q,b}(R))$ lie in $[0,(q-1)ab|R|]$; subtract
them. For $q<1$ use their negatives.

Put $I_\eta=\{z:|t(z)|\le\eta\}$. For rectangles $R,R'\subset I_\eta^2$
of positive measure put $C_T=R\cap T^{-1}R'$; if $C_T\ne\varnothing$
then $|t(u)|\le4\eta$. We have
\[
 \int M(C_T)\dd u\dd v=M(R)|R'|,\qquad
 \int M(TC_T)\dd u\dd v=M(R')|R|.
\]
Indeed, for fixed $x\in Z^2$ the map $(u,v)\mapsto Tx$ preserves
product Haar measure by invariance under translation and inversion,
so $\int\one_{C_T}\dd u\dd v=|R'|\one_R$ by Fubini. This identity can
be used inside $M$: the indicators depend continuously on $(u,v)$ in
$L^1$ (approximate the side indicators by continuous compactly
supported functions) and vanish outside a compact parameter set; on
it approximate the integral by weighted sums over finite measurable
partitions of small diameter, with $L^1$ error at most the measure of
the set times the uniform $L^1$ oscillation on the cells; apply the
norm bound on rectangular step functions and let the mesh tend to
zero. The second identity follows by inverting the parameters and
interchanging $R,R'$. Integrating the comparison on $C_T$ yields
\[
   \left|\frac{M(R)}{|R|}-\frac{M(R')}{|R'|}\right|
                         \le ab(e^{4\eta}-1).
\]
Hence there is a common limit $\mathcal L(c,a,b)$ as $\eta\downarrow0$,
with the same error bound on $I_\eta^2$, and the bounds and
monotonicities pass to the limit. For the first variable take
$R=I_{\eta^2}\times I_\eta$, $K=I_{\eta+\eta^2}$: by \eqref{boxlip} and
$|I_s|=2s$, changing $c$ by $\Delta c$ changes the quotient by
$\le a(1+\eta)|\Delta c|$, which gives the Lipschitz bound. By
monotonicity of the complement, a change in either side changes
$\mathcal L$ by at most the other side times the change. Joint
continuity follows.

Now let $A,B$ lie in $\eta$-balls about $\theta_0,\rho_0$, and
$\sigma_0=\rho_0/\theta_0$. Applying the scaling identity with
$T_{\sigma_0,\rho_0}$ to the inverse image of $A\times B$, which lies
in $I_\eta^2$ since $t$ is $1$-Lipschitz, gives
\[
 \left|\frac{M_{c,a,b}(A\times B)}{|A||B|}
       -E(\sigma_0)\mathcal L(c,a/E(\sigma_0),b)\right|
 \le ab(e^{4\eta}-1)
\]
for $|A|,|B|>0$. For continuous compactly supported $\psi$, sandwich
its values on $\overline B\,\overline A^{-1}$ by their extrema and use
Theorem~\ref{boxsplit}; this gives the same limit at any point
$\sigma_0$ of continuity of a bounded $\psi$, with infimum and supremum
in place of extrema.

For simple sides of bounded support and continuous compactly
supported $\psi$, subdivide each constant part into measurable cells
of diameter $\le\eta$; on the compact range of ratios the preceding
errors tend to zero uniformly by the Lipschitz bound and uniform
continuity. Summing over the grid and using $\rho=\sigma\theta$ proves
\eqref{actualdensity} in this case. In both expressions a change in
either side costs at most its $L^1$ distance times the norm of the
other side, and a change in $\psi$ costs at most $\|\alpha\|$ times
its $L^1$ distance, since $E(\sigma)$ cancels in the Lipschitz bound.
Approximating all three profiles in $L^1$ finishes the proof.
\end{proof}

\subsection{Exchanging the two directions}
\sectionopening{In this subsection, we prove the transposition identity of Theorem~\ref{transposeactual} by sorting copies, and deduce in Corollary~\ref{actualhomogeneity} that $\mathcal L$ is symmetric in its last two variables, homogeneous of degree two, and satisfies \eqref{densityreflection}.}

For a fixed expression in sums and intersections of regular sheaves
off a section direction, the same expression applied to their section
spaces is contained in the sections of the resulting sheaf, with rank
deficit $\to0$ as the width $\to\infty$. This follows by induction:
intersections are exact by \eqref{sfgammafibre}; for a sum of $P,Q$,
the sum of the section ranks minus that of $P\cap Q$ differs from the
section rank of $P+Q$ by $o(1)$ by \eqref{sfsec} and modularity of
rank and height; and input errors propagate by at most their sum at
each operation.

Fix $t_1<t<\gamma_B$ and $z,z'\in Z$. Put
\[
 B_0=T_zB,\qquad B_1=T_{z'}B,\qquad
 p_{z,z'}(\sigma)=E(z)q_t(z\sigma/z').
\]
Choose two independent directions $S,\tau$ disjoint from a common
countable support of $B_0,B_1$, and permutations fixing both
directions and moving the common support to pairwise disjoint copies
off them. For a sheaf or subspace $D$ let $s_{m,i}(D)$, $1\le i\le m$,
be the expression sorting $m$ such copies by the recursion of
Section~\ref{sortedcopies}; the copies need not be independent on the
common section sites. With $X_k^0=\Gamma_k^S(B_0)$ set
\begin{equation}\label{exchangewords}
 G_{m,i,k}=s_{m,i}([X_k^0]+[B_1]^k),\qquad
 P_{m,i,k}=\overline{G_{m,i,k}}=s_{m,i}(X_k^0+B_1^k).
\end{equation}
A star denotes the analogous expressions with $B_1,B_0$ in the
opposite order and $\tau$ in place of $S$. The sheaves are regular and
the subspaces have finite height.

Let $i=i_m=\lceil(1-t)m-m^{2/3}\rceil$, omitting finitely many terms.
Then \eqref{boxupper}--\eqref{approachdown} hold for
$X_{m,k}=P_{m,i_m,k}$ and $\psi=p_{z,z'}$. Indeed, at a generic $x$,
$rI_x>1-t$ for $I_x=[B_0]+[xB_1]$ by \eqref{agreementout}, and its weak
quantile at $1-t$ is $J_x(p_{z,z'})$, so $s_{m,i_m}(I_x)$ are
approximants by Theorem~\ref{quantapprox}. Since $x$ is required to
commute with the specified permutations and fix both countable lists
of strict sections, and $xB_1$ is strict, $xP_{m,i_m,k}$ is exactly the
sum and intersection expression on the sections of the individual
inputs; so it lies in $\mathcal G_k^S(s_{m,i_m}(I_x))$ with rank
deficit $o_k(1)$ for fixed $m$, by the preceding observation. This
proves \eqref{boxupper} by \eqref{vanboth}. Pulling back to width $j$
does not increase that deficit and the sections of the sheaf restrict
exactly, so \eqref{boxlower} follows by Proposition~\ref{vancriterion}.
The other two comparisons follow as before. The starred assertions
hold with $p_{z',z}$.

For a generic $y$ chosen after fixing $z,z'$ and including both
lists, at every place near $y$, $a_v(G_{m,i,k})=rP_{m,i,k}$
simultaneously for the countably many indicated sheaves by
Proposition~\ref{nearregular}. Hence for all $J'=J_y(\alpha)$ and
finite-height $N$,
\begin{equation}\label{fullatpure}
    M_{J'}(P_{m,i,k},N)=L_{J'}(G_{m,i,k}+[N])-rN\,m_{J'}.
\end{equation}
Indeed $G_{m,i,k}\le[P_{m,i,k}]$, and the two have the same integrated length at
this cutoff by \eqref{evalupper}, since the cutoff vanishes off the
pure locus; use Proposition~\ref{submodlaw} after adding $[N]$. This
requires no regularity of the sum after its last term is added.

\begin{theorem}\label{transposeactual}
For all sides $\alpha,\beta$ and $z,z'\in Z$,
\begin{equation}\label{transposeidentity}
 \Lambda(p_{z,z'};\alpha,\beta)
              =\Lambda(p_{z',z};\beta,\alpha).
\end{equation}
In particular $\Lambda(S_zq_t;\alpha,\beta)=
\Lambda(P_zq_t;\beta,\alpha)$.
\end{theorem}
\begin{proof}
Put $J'=J_y(\alpha)$, $J=J_y(\beta)$, $N=N_k^S(J)$,
$V_l=N_l^\tau(J')$. For fixed $m,i,k$, \eqref{fullatpure} and
\eqref{auxlimit} in direction $\tau$, with the identity map and
$F=G_{m,i,k}$, give
\[
 M_{J'}(P_{m,i,k},N)=
 \lim_{l\to\infty} e(W_{k,l},V_l^L+N^R),
\]
where $W_{k,l}$ sorts the same $m$ sums of the two conditions $X_k^0$
on each row and $\Gamma_l^\tau(B_1)$ on each column in an $l\times k$
array; indeed the section expression differs in rank by $o_l(1)$ as
proved above, $X_k^0$ is strict off $\tau$, and the copy permutations
fix both directions. Transposition sends $W_{k,l}$ to the
corresponding array with the two inputs exchanged, so the transpose
lies in $\Gamma_k^S(P^*_{m,i,l})$ by monotonicity (or by the same
section expression inclusion and \eqref{sfsaturation}). By
\eqref{auxbound} on this side,
\[
 M_{J'}(P_{m,i,k},N_k^S(J))
       \le\liminf_{l\to\infty} M_J(P^*_{m,i,l},N_l^\tau(J')) .
\]
Take $i=i_m$, apply \eqref{approachup} on the right and
\eqref{approachdown} on the left, letting first $k\to\infty$, then
$m\to\infty$. Interchanging the inputs gives equality. For the last
assertion take the original pair to be $(1,z)$.
\end{proof}

\begin{corollary}\label{actualhomogeneity}
The density $\mathcal L$ is symmetric in its last two
variables and jointly homogeneous of degree two.
For each $\sigma\in Z$ and almost every $t\in(t_1,\gamma_B)$,
\begin{equation}\label{densityreflection}
 \mathcal L(q_t(\sigma),a,b)
     =\mathcal L(E(\sigma)^{-1}q_t(\sigma^{-1}),a,b)
                  \qquad(a,b\ge0).
\end{equation}
\end{corollary}
\begin{proof}
Fix $\sigma$ and a level $t$ with $q_t$ continuous at $\sigma$ and
$\sigma^{-1}$ (this omits at most countably many $t$, by
Section~\ref{commondrift}). For $h>0$ choose $z$ with $E(\sigma z)=h$.
Apply the last assertion of Theorem~\ref{transposeactual} on balls
shrinking to $1,\sigma z$ with amplitudes $ha,b$, divide by the product
of their measures in \eqref{actualdensity}, and pass to the limit by
continuity; the ratios tend to $\sigma z$ on the left and to its
inverse on the right. Thus
\[
 \mathcal L(h E(\sigma)^{-1}q_t(\sigma^{-1}),hb,ha)
                  =h^2\mathcal L(q_t(\sigma),a,b).
\]
At $\sigma=1$ take one such level and $d_*=q_t(1)>0$ (by
$s(1,0)=\gamma_B$ and right continuity in depth). $h=1$ gives symmetry
at $d_*$, hence $\mathcal L(hd_*,ha,hb)=h^2\mathcal L(d_*,a,b)$ for all
$h>0$; varying $h$ gives symmetry and homogeneity at every positive
first argument, and $\mathcal L(0,a,b)=ab$ covers the boundary. For
arbitrary $\sigma$, $h=1$ gives \eqref{densityreflection}.
\end{proof}

\section{Local conditions and the crossing integral}\label{localproof}
\sectionopening{In this section, we bound the density $\mathcal L$ at thin rectangles, prove the crossing inequality \eqref{bez} for the selected periods, and assemble the proof of Theorem~\ref{targetactual}, which remains conditional on \eqref{twopublic}.}

\subsection{The loss at thin rectangles}\label{boxest}
\sectionopening{In this subsection, we prove in Lemma~\ref{boxconstant} that $\mathcal L(c,a,b)$ differs from $b(a-c)_+$ by at most $Cb^2$, and deduce in Corollary~\ref{balanceproved} the balance of $q_t$ and $\psi_t$.}
Use the two independent directions of \eqref{actualrectangle}, of
widths $n$ and $k$. For a profile $\phi$ with $H(K_k(\phi))<\infty$
put $D_n(\phi)=\Gamma_n(K_k(\phi))$ (sections in the first direction).
For bounded measurable $\Theta,S$ and $a,b\ge0$ let
$A=K_n(a\one_\Theta)$, $B'=K_k(b\one_S)$. By \eqref{actualrectangle}
and Theorem~\ref{boxdensity},
\begin{align}
 e(D_n(\phi),A^L+(B')^R)
 &\le\mathcal B(\phi;\Theta,S;a,b)
       :=\Lambda(\phi;a\one_\Theta,b\one_S)\notag\\
 &=\int_{\theta\in\Theta,\ \sigma\theta\in S}
 E(\sigma)\mathcal L\big(\phi(\sigma),a/E(\sigma),b\big)
                                      \dd\sigma\dd\theta .
                                                   \label{localdim}
\end{align}
We bound this integral uniformly in the profile, sides and widths.
Fix $t_1<t_2<t_3<\gamma_B$ and put
\[
   d=q_{t_3}(1)>0,\qquad H=q_{t_2}(1)<\infty,\qquad
   \omega(b)=b^{-1}\int_0^b d(B,B;s)\dd s\le Lb/2
                       \qquad (b>0).
\]
Here $B$ is the letter of Proposition~\ref{agreement}, $d(B,B;s)$ the
drift, and $d$ without arguments a number, positive by right
continuity in depth; $H<\infty$ by the uniform bound in
Section~\ref{commondrift}. Thus $d\le q_t(1)\le H$ for
$t\in(t_2,t_3)$, and for a.e.\ such $t$, $q_t$ is continuous at $1$.

\begin{lemma}\label{boxconstant}
For every $c,a,b\ge0$,
\begin{equation}\label{thinprice}
 0\le \mathcal L(c,a,b)-b(a-c)_+\le C b^2,\qquad
 C=\frac{L H^3}{2\int_{t_2}^{t_3}q_t(1)^2\dd t}
    \le \frac{L H^3}{2d^2(t_3-t_2)} .
\end{equation}
The same result holds with the two sides exchanged.
\end{lemma}
\begin{proof}
Take a ball $U=B_r$ about $1$, $M=|U|$, and first fix $b>0$. Choose a
generic $y$ as in \eqref{fullatpure} and \eqref{boxgeneric}, with
$z=z'=1$ and the copies of \eqref{exchangewords}, imposing also
\eqref{agreementmeet}--\eqref{agreementout} and \eqref{driftactual} for
$B,B$. Write
\[
 I=[B]+[yB],\quad J_c=J_y(c\one_U),\quad
 V_n=N_n(J_b),\quad X_n=\Gamma_n(B).
\]
Here $V_n,X_n$ use the same direction, and the letter is supported off
it. For $1\le i\le m$ form
\[
 S_i=s_{m,i}(I),\quad R_i=[V_n]+S_i^n,\qquad
 D_i=s_{m,i}([V_n]+I^n+[X_n]).
\]
The copy permutations fix $V_n$, which is supported on the section
sites; the sort is monotone, and by induction a common subsheaf of all
inputs lies in every sorted term of index $\le m$. Thus $R_i\le D_i$.
Define
\[
        e_{n,m}(i)=L_{J_H}(D_i)-L_{J_H}(R_i)\ge0 .
\]

\emph{Sum over all indices.}
By $\sum_{i=1}^m\beta_{m,i}(u)=mu$ and \eqref{sortallranks},
$\sum_i L_J(S_i)=m L_J(I)$ for any cutoff $J$, and
Lemma~\ref{sumscalar} (independence of $V_n$ and the scalar copies)
gives
\[
       L_J(R_i)=rV_n\,m_J+cV_n\,L_J(S_i).
\]
Hence $\sum_i L_J(R_i)=m L_J([V_n]+I^n)$. Sorting any list of sheaves
does not increase the sum of lengths: inserting $P$ into ordered terms
$Q_1\ge\cdots\ge Q_l$, with $Q_0=\top$, $Q_{l+1}=0$, gives new terms
$Q_i+(Q_{i-1}\cap P)$, each costing by Proposition~\ref{submodlaw} at
most
\[
      L_J(Q_i)+L_J(Q_{i-1}\cap P)-L_J(Q_i\cap P).
\]
Sum over $1\le i\le l+1$ and telescope. Apply this to the list
defining $D_i$, using permutation invariance of lengths. Put
$N=V_n+(yB)^n$. The strict constants $V_n,(yB)^n$ are neutral, and on
their direct sum the integer addition map has saturated image, since
its domain and kernel there have height zero; so
$[N]=[V_n]+[yB]^n\le[V_n]+I^n$. Diminishing increments under addition
give
\begin{align*}
 \sum_i e_{n,m}(i)
 &\le m\big(L_{J_H}([V_n]+I^n+[X_n])
                  -L_{J_H}([V_n]+I^n)\big)\\
 &\le m M_{J_H}(X_n,N)\le mHM\,e(X_n,N).
\end{align*}
By \eqref{auxbound} with $F=[B]$, strict target $yB$ and
cutoff $J_b$,
\begin{align*}
 e(X_n,N)&\le M_{J_b}(B,yB)
    =\int_U\int_0^b d(B,T_{\sigma^{-1}}B;s)\dd s\dd\sigma\\
 &\le b\int_U\left(\omega(b)
          +\tfrac12\operatorname{dist}(B,T_\sigma B)\right)\dd\sigma,
\end{align*}
using \eqref{driftactual} and \eqref{normalshift} for the first equality,
\eqref{driftcomparison} and equal ranks for the last inequality. Thus,
with
$\omega_r(b)=\omega(b)+\tfrac12\sup_{\sigma\in U}
\operatorname{dist}(B,T_\sigma B)$,
\begin{equation}\label{totalloss}
              \sum_i e_{n,m}(i)\le m H b\,\omega_r(b)M^2
                  \qquad\text{for all }m,n.
\end{equation}
For fixed $b$, $\omega_r(b)\to\omega(b)$ by continuity.

\emph{Cost of a single level.}
Take $G_{m,i,n},P_{m,i,n}$ from \eqref{exchangewords} with $B_0=B_1=B$.
Since $G_{m,i,n}+[V_n]\le D_i$, \eqref{fullatpure} gives, for
$0\le a\le H$ with $a\one_U\le q_t$,
\begin{align*}
 M_{J_a}(P_{m,i,n},V_n)
 &\le L_{J_a}(D_i)-rV_n\,m_{J_a}\\
 &= L_{J_a}(D_i)-L_{J_a}(R_i)+cV_n\,L_{J_a}(S_i)\\
 &\le e_{n,m}(i)+ b M L_{J_y(q_t)}(S_i),
\end{align*}
since the integral of the nonnegative difference of the two
$A$-functions increases with the cutoff, and $cV_n\le bM$. For
$i_m=\lceil(1-t-m^{-1/3})m\rceil$ the last length tends to zero by
Theorem~\ref{quantapprox}, so \eqref{exchangewords} and
\eqref{approachdown} imply
\[
 \liminf_{m\to\infty}\liminf_{n\to\infty} e_{n,m}(i_m)
                  \ge\Lambda(q_t;a\one_U,b\one_U).
\]
The choice of $y$ above serves all levels: the sheaves tested for full
local rank form a countable list, the weak quantiles of $I$ are given
by one agreement identity at all depths on a conull set, and
\eqref{boxgeneric} holds simultaneously. The auxiliary $x$ establishing
\eqref{boxlower} may be chosen afresh for each $t$.

\emph{Integrating the level cost.}
Apply the calculation with $Hb$ in place of $b$. For each $r,m,n$ let
$g_{r,m,n}(t)=M^{-2}e_{n,m}(i_m(t))$ if $1\le i_m(t)\le m$ and $0$
otherwise, a nonnegative step function on $(t_2,t_3)$. Each valid
index occupies an interval of length $\le1/m$, so by \eqref{totalloss}
$\int_{t_2}^{t_3}g_{r,m,n}\le H^2 b\,\omega_r(Hb)$; the indices are
eventually valid at every level in this interval.

Take lower limits in $n$, then $m$, then along a sequence
$r\downarrow0$. For a continuity level $t$ and fixed
$0<a<q=q_t(1)$, eventually $a\one_U\le q_t$, so the lower limit is
$\ge\mathcal L(q,a,Hb)$: in \eqref{actualdensity} change variables to
$(\sigma\theta,\theta)\in U^2$ (Jacobian one for Haar measure); then
$\sigma\to1$ uniformly and the integrand converges uniformly to this
value. Thus the iterated lower limit is at least
\[
 \sup_{0<a<q}\mathcal L(q,a,Hb)=\mathcal L(q,q,Hb)
 \ge\mathcal L(q,q,qb)=q^2\mathcal L(1,1,b).
\]
Here $H\ge q$, and the supremum is pointwise in $t$ after
the three lower limits. Fatou's lemma at each step gives
\[
 \mathcal L(1,1,b)\int_{t_2}^{t_3}q_t(1)^2\dd t
         \le H^2 b\,\omega(Hb)\le LH^3 b^2/2 .
\]

For $0<a\le c$ use $\mathcal L(c,a,b)\le a^2\mathcal L(1,1,b/a)$. For
$a\ge c$, symmetry and Theorem~\ref{boxdensity} give $b$-Lipschitz
dependence on $c$, hence $\mathcal L(c,a,b)\ge ab-bc$, and monotonicity
of $ab-\mathcal L(c,a,b)$ in $a$ gives
\[
 \mathcal L(c,a,b)\le b(a-c)+\mathcal L(c,c,b).
\]
This proves \eqref{thinprice}, with zero arguments by continuity;
symmetry gives the exchanged version.
\end{proof}

In particular, in \eqref{localdim}, if $a\le E(\sigma)\phi(\sigma)$ and
$E(\sigma)\le\nu$ throughout the indicated region, the defect is
$\le C\nu b^2|\Theta||S|$; if instead $b\le\phi(\sigma)$ and
$E(\sigma)^{-1}\le\nu'$, it is $\le C\nu' a^2|\Theta||S|$ (same change of
variables as in the proof). The radius in the level argument may
depend on the side and the level; the resulting constant does not.

\begin{corollary}\label{balanceproved}
For $t_1<t<\gamma_B$ we have
\[
  q_t(\sigma)=E(\sigma)^{-1}q_t(\sigma^{-1}),\qquad
  \psi_t(\sigma)=E(\sigma)^{-1}\psi_t(\sigma^{-1}),\qquad
  \int_Z E\psi_t=\int_Z\psi_t .
\]
\end{corollary}
\begin{proof}
By Corollary~\ref{actualhomogeneity} it suffices that
\eqref{densityreflection} determines the first argument. Indeed, \eqref{thinprice} gives
\[
 \lim_{b\downarrow0}\mathcal L(c,a,b)/b=(a-c)_+
 \qquad(a\ge0),
\]
which determines $c$. At each fixed
$\sigma$ the equality extends from a.e.\ level to every interior level
by right continuity of $q_t$ (strict superlevel definition and
continuity from below of measure). Integrating from $t$ to $\gamma_B$
gives the identity for $\psi_t$; integrate in $\sigma$ and use
inversion invariance for the last one.
\end{proof}

\subsection{Adding local conditions without exact independence}\label{localadd}
\sectionopening{In this subsection, we describe how evaluation at the selected places interacts with sums and intersections of conditions on two independent directions, and reduce in Lemma~\ref{filtrproof} the required estimate to \eqref{filtration}.}
Use only the periods selected in Theorem~\ref{primeperiods}. Index a
finite subfamily by $1,\dots,m$; let $\varphi_i X=v_i X$ be evaluation
at the corresponding place, $\pi_i$ its positive generator,
$l_i=t(\pi_i)$, and call $Z/\langle\pi_i\rangle$ orbit $i$. By
definition of $H_{v_i}$, the maps $z\mapsto\varphi_i T_z X$ on
$\mathcal A$ factor through this quotient. The joint map into the
product of the rank metric spaces, indexed by $X\in\mathcal A$, is
continuous and injective on the quotient. The compact set
$\{z:0\le t(z)\le l_i\}$ maps onto that quotient, since $\ker t$ is
compact. Thus the joint image is a closed orbit. Discarding finitely
many primes we may take $l_i>1$ by Theorem~\ref{primeperiods}.

Take $u,w$ as in Section~\ref{crossing} with $H(K_k(u)),H(K_k(w))<\infty$,
and sections in a direction disjoint from the sites of these kernels,
as in \eqref{localdim}. They satisfy \eqref{globaldim} by
Theorems~\ref{coordinateproof} and~\ref{sfsection}, the correction
being nonnegative, and \eqref{globalcap} since sections preserve
intersections. $D_n(u)$ and $D_n(w)$ are strict constants, so
$\varphi_iD_*=\varphi_iD_n(u)+\varphi_iD_n(w)$ by
Theorem~\ref{valuereal}, and likewise after adding further strict
spaces.

On all inputs evaluation preserves ranks and inclusions, contracts
excess and commutes with coordinate copies. For conditions on the two
independent directions
\[
 \bigcap_j(A^L+B_j^R)=A^L+\left(\bigcap_j B_j\right)^R,\qquad
 c(A^L+B^R)=c(A)c(B)
\]
by \eqref{rectw} and independence. The evaluation of a rectangle
$A^L+B^R$ is the sum of the two evaluated conditions: this sum lies in
it, and the ranks agree by the product law in the fibre. This applies
also when $B$ is an intersection taken \emph{before} evaluation. For
second-coordinate kernels $B_j=K_k(f_j)$, $B'_j=K_k(S_p f_j)$ with
$p\in\langle\pi_i\rangle$,
\[
       \bigcap_j B'_j=T_p\left(\bigcap_j B_j\right)
\]
by \eqref{graphkernel}, so the two intersections have the same
evaluation. No commutation of evaluation with arbitrary intersections
is used.

\begin{lemma}[Nested first-coordinate kernels]\label{stairs}
Let $N,A_j$ be on the first direction, $N\subset A_j$, the $A_j$
totally ordered by inclusion, and $B_j,B'_j$ second-coordinate kernels
such that for every subset $J'$ of the finite index set
\[
 c\left(\bigcap_{j\in J'} B_j\right)=\sum_{j\in J'}b_j^*,
 \qquad
 \varphi\left(\bigcap_{j\in J'} B_j\right)
       =\varphi\left(\bigcap_{j\in J'} B'_j\right).
\]
For $D=D_n(u),D'=D_n(w)$, one has
\begin{align*}
 &\sum_j\left(c(A_j)b_j^*-
  e(D,A_j^L+B_j^R)-e(D',A_j^L+{B'_j}^R)\right)\\
 &\hspace{28mm}\le c\big(\varphi D_*+(\varphi N)^L\big).
\end{align*}
\end{lemma}
\begin{proof}
For $J'$ put $F_{J'}=\varphi(\bigcap_{i\in J'}(A_i^L+B_i^R))$, $F'_{J'}$
likewise with $B'_i$, and $M_{J'}=F_{J'}+F'_{J'}+(\varphi N)^L$. We claim
that if $X$ is on the first direction and $X\supset A_i$ for
$i\in J'$, then
\[
 e((\varphi X)^L,M_{J'})\ge
       \sum_{i\in J'} (rX-rA_i)b_i^* .
\]
Induct on $|J'|$. Take a largest $A_j$, $j\in J'$, and
$J''=J'\setminus\{j\}$. The rectangle identities and the equality of
specialized intersections give
\[
 M_{J'}\subset Q=(\varphi A_j)^L+
      \left(\varphi(\bigcap_{i\in J'} B_i)\right)^R,\qquad
 M_{J'}\subset M_{J''}.
\]
Intersecting $(\varphi X)^L$ with $Q$ loses rank
$(rX-rA_j)\sum_{i\in J'} b_i^*$ (subtract product codimensions for $A_j$
and $X$), and the intersection still contains $(\varphi A_j)^L$;
intersecting further with $M_{J'}$ loses at least
$e((\varphi A_j)^L,M_{J''})$. Adding and applying induction gives the
claim. Take $X=\top$ and the full index set. Replacing $F,F'$ in $M$ by
$\varphi D,\varphi D'$ costs at most $e(\varphi D,F)+e(\varphi D',F')$ by
the triangle and sum inequalities, and each term is bounded by the
appropriate sum of defects by contraction and the intersection
inequality.
\end{proof}

\proofstep{Separation of distinct orbits}
Let $\Omega_i=\{\theta:0\le t(\theta)<l_i\}$ (so $|\Omega_i|=l_i$) and
$\tau>0$. For fixed pairwise disjoint compact cells
$\Theta_{ij}\subset\Omega_i$ in each orbit let
\[
 N_i=\varphi_i K_n(\tau\one_{\Omega_i}),\qquad
 N_{ij}=\varphi_i K_n(\tau\one_{\Theta_{ij}}).
\]
Proposition~\ref{actualfiltration} shows that for every $\delta>0$ and
all sufficiently large $n$ there are nested section spaces
$L_1\supset\cdots\supset L_{m+1}$ in the first coordinate with
\begin{align}
 e(\varphi_iL_i,N_i)&\ge (1-(i-1)\delta)\tau l_i-\delta,\notag\\
 e(\varphi_iL_{i+1},N_i)&\le\delta\tau l_i+\delta,\qquad
 \sum_j c(N_{ij})-c(\bigcap_j N_{ij})=o(1).\label{filtration}
\end{align}
The last assertion concerns each fixed packing as $n\to\infty$. The sums of
$D_*$ with $L_i^L$ are preserved by strictness.

\begin{lemma}\label{filtrproof}
Under \eqref{filtration}, for each $\epsilon>0$ and all sufficiently
large $n$,
\[
 \sum_{i,j}c(\varphi_iD_*+N_{ij}^L)\le c(D_*)+k\epsilon.
\]
\end{lemma}
\begin{proof}
For $P,N,L,L'$ in a common ambient space,
\[
 c(P+N)\le c(N)-e(L,N)+e(L,P+L')+e(L',N)
\]
(start from $c(L+N)$ and use the triangle inequality through $P+L'$).
Take $P=\varphi_iD_*$, $N=N_i^L$, $L=(\varphi_iL_i)^L$,
$L'=(\varphi_i L_{i+1})^L$. Contraction bounds the third term by
\[
 e(L_i^L,D_*+L_{i+1}^L)
   =e(L_i^L,D_*)-e(L_{i+1}^L,D_*)
\]
(nesting). Since $c(N_i)\le\tau l_i$ by \eqref{kernelrank}, the other
three terms sum to $\le k\delta(i\tau l_i+2)$. Telescope over $i$ and
choose $\delta$ with error $<k\epsilon/2$.

Finally $N_i\subset\bigcap_j N_{ij}$; subtracting $e(P,N_{ij}^L)$ from
$c(N_{ij}^L)$, summing and using the intersection inequality gives
\[
 \sum_j c(P+N_{ij}^L)\le c(P+N_i^L)+
 k\left(\sum_j c(N_{ij})-c(\bigcap_j N_{ij})\right).
\]
Take $n$ large enough to absorb all these deficits.
\end{proof}

\subsection{Separating the selected periods}\label{fill}
\sectionopening{In this subsection, we prove \eqref{filtration} for any finite list of the selected periods (Proposition~\ref{actualfiltration}), approximating the orbit integrals by packings of a fundamental domain (Proposition~\ref{share}).}
 Fix one
orbit, with evaluation $\varphi$, period $\pi$, length $l=t(\pi)$, and
$\Omega=\{s:0\le t(s)<l\}$. In this subsection $u$ denotes a group
element. For fixed $\tau>0$ set
\[
 \widehat K_P=K_n(\tau\one_P),\qquad K_P=\varphi\widehat K_P
                          \quad(P\subset\Omega\text{ measurable})
\]
(first direction only). For pairwise disjoint compact cells
$P_i\subset\Omega$,
\begin{equation}\label{actualpack}
       c\left(\bigcap_i K_{P_i}\right)\longrightarrow
                          \tau\sum_i |P_i|,
\end{equation}
since $J(\tau\one_{P_i})$ is pure over $P_i$ and $\Omega$ contains
exactly one representative of each coset of $\langle\pi\rangle$; apply
\eqref{sepcor} with all $z_i=1$. This proves the last assertion of
\eqref{filtration}.

For an exterior scalar expression $Y\in\mathcal E$ of rank $p$ put
$Q(s)=\varphi T_sY$, $\widehat G=\Gamma_n(T_uY)$, $G=\varphi\widehat G$;
the map $Q$ is periodic and continuous in rank distance. For every
$\eta>0$, all sufficiently high $t(u)$ and some $\delta>0$, for all $n$
\begin{align}
 e(\widehat G,\widehat K_P)&\le p\tau|P|,\notag\\
 e(\widehat G,\widehat K_P+(T_{us}Y)^n)&\le\eta |P|
                  \qquad(P\subset B(s,\delta)).\label{landing}
\end{align}
To prove this apply a generic $y$ after fixing the data; it fixes
$\widehat G$, sends $\widehat K_P$ to $N_n(J)$ with $J=J_y(\tau\one_P)$,
and sends $T_{us}Y$ to a strict constant. The first bound follows from
\eqref{vanboth} and saturation. For the second, by \eqref{auxbound},
\eqref{driftactual} and \eqref{normalshift} the excess is at most
\begin{align*}
 M_J(T_uY,yT_{us}Y)
 &=\int_P\int_0^\tau d(Y,T_{s/\theta}Y;a/E(u))\dd a\dd\theta\\
 &\le \tau|P|\left(d(Y,Y;\tau/E(u))+
         \sup_{\theta\in P} e(Y,T_{s/\theta}Y)\right)
\end{align*}
for $P\ne\varnothing$. The first term $\to0$ as $t(u)\to\infty$ by right
continuity and \eqref{driftinitial}; the second is uniformly small for
small $\delta$ by invariance of the metric and continuity of
translation. This proves \eqref{landing}. By independence the sum in
the second line evaluates to $K_P+Q(us)^n$, so both bounds hold also
after evaluation.

\begin{proposition}[Approximation of the orbit integral]\label{share}
For a fixed finite list of exterior scalar expressions
$Y_j\in\mathcal E$ let $p_j=rY_j$, $G_j=\varphi\Gamma_n(T_uY_j)$,
$q(s)=r(\sum_j Q_j(s))$. Given $\epsilon>0$, for all sufficiently high
$t(u)$ and then all $n\ge n_0(u)$,
\[
 \left|e\left(\sum_j G_j,K_\Omega\right)
             -\tau\int_\Omega q(us)\dd s\right|\le\epsilon .
\]
\end{proposition}
\begin{proof}
Let $V=|\Omega|$ and $\eta>0$. Choose $t(u)$ so high that
\eqref{landing} holds for each test. Pack $\Omega$ with disjoint
compact cells $P_i\ni s_i$ of small diameter, losing volume $<\eta$,
with error $<\eta$ in the Riemann sum for $q(us)$. (Here and below
compact cells in a packing are merely compact measurable pieces:
partition using a finite cover of the closure by small balls,
intersect with the domain and take compact subsets by inner
regularity; use continuity of $q$ on the translated compact closure.)
Put $M=\bigcap_i K_{P_i}$. Then $K_\Omega\subset M$ and by
\eqref{actualpack}
\[
     cM=\tau\sum_i|P_i|+o(1),\qquad
     c(K_\Omega)-cM\le\tau\eta+o(1).
\]
Let $R=\bigoplus_i K_{P_i}$, $\Delta$ the diagonal map into the direct
sum, and
\[
       I_j=R+\Delta G_j,\qquad
       P_j^*=R+\bigoplus_i Q_j(us_i)^n .
\]
With $r_R D=rD-rR$, by rank-nullity, independence and \eqref{landing},
\begin{align*}
   r_R I_j&=e(G_j,M),\qquad
     r_R P_j^*=p_j\tau\sum_i|P_i|,\\
   r_R\left(\sum_j P_j^*\right)&=\tau\sum_i|P_i|q(us_i),
             \qquad e(I_j,P_j^*)\le\eta V
\end{align*}
for large $n$: the diagonal pulls $R$ back to $M$, the $i$th
independent condition has relative rank $c(K_{P_i})rQ_j(us_i)$ by the
product law, and an excess over a product is at most the sum for its
projections. By \eqref{flatlimits} for finite intersections with fixed
test $T_uY_j$, $e(G_j,M)=p_j cM+o(1)$, so $e(P_j^*,I_j)\le\eta V+o(1)$
by rank subtraction. Summing both directional bounds gives
\[
 \left|e\left(\sum_jG_j,M\right)-
          \tau\sum_i|P_i|q(us_i)\right|\le m'\eta V+o(1)
\]
for $m'$ tests, since $\sum I_j=R+\Delta(\sum G_j)$. Replacing $M$ by
$K_\Omega$ and the Riemann sum by the integral costs
$\le3\tau\eta+o(1)$. Choose $\eta$ small, then $n$ large.
\end{proof}

\begin{proposition}\label{actualfiltration}
For any fixed finite list of the selected periods,
\eqref{filtration} holds in any order.
\end{proposition}
\begin{proof}
Finite lists $\mathcal Y$ of scalar expressions off the section sites
give functions and strict spaces
\[
 q_{\mathcal Y,i}(s)=r\left(\sum_{Y\in\mathcal Y}\varphi_iT_sY\right),
 \qquad
 L_{\mathcal Y}=\sum_{Y\in\mathcal Y}\Gamma_n(T_uY).
\]
For disjoint copies of lists with functions $a,b$, concatenation
gives $1-(1-a)(1-b)$ by independence, and the list of all
intersections of a member of the first with a member of the second
gives $ab$, since these intersections are independent products,
preserved by evaluation and distributing over sums on disjoint sites.
Moving a list by a permutation fixing the section sites preserves its
function values. In a product keep the first list in place and move
only the second to fresh sites; then every new section lies in an old
section, so the new space lies in the old one. The constants $1,0$
are realized by the full and zero tests.

For $m>1$ choose
\[
    0<\rho<\min_{i\ne j}\operatorname{dist}(\pi_i,H_{v_j}),
\]
possible by Theorem~\ref{primeperiods} and closedness. Take the scalar
expression $B$ of Theorem~\ref{detector} for this $\rho$, with threshold
$\delta_0>0$ in \eqref{actualdet}. For each $i$ the list
$(B,T_{\pi_i}B)$ has function $rB$ on orbit $i$ and $>rB+\delta_0/2$
everywhere on every other orbit, since there the two summands have
equal rank and distance $>\delta_0$. Choose $rB<t<rB+\delta_0/2<1$,
decreasing the threshold if necessary. From this function $q$ form
\[
          1-(1-q^a)^{\lceil t^{-a}\rceil}
\]
by the listed operations. On orbit $i$ it is
$\le(rB/t)^a+(rB)^a$, and on the other orbits its distance to $1$ is
$\le\exp(-((rB+\delta_0/2)/t)^a)$. Choose $a$ so large that both errors
are $\le\delta$. If $m=1$ use zero for the single factor.

Starting at the full test, multiply successively by the factors for
$i=1,\dots,m$, giving nested spaces $L_i$ before the $i$th step and
$L_{m+1}$ after the last. On orbit $i$ the function is
$\ge1-(i-1)\delta$ before this step and $\le\delta$ after it, at every
translate. Apply Proposition~\ref{share} with error $\delta$, choosing
first one common $u$ and then all sufficiently large widths; by
strictness the evaluated sum of sections is the sum of their
evaluations. This proves the first two estimates in
\eqref{filtration}; the last is \eqref{actualpack}.
\end{proof}

\subsection{From rectangles to the crossing integral}\label{areaproof}
\sectionopening{In this subsection, we approximate the integral \eqref{cost} by sums over thin rectangles and prove \eqref{bez} for the selected periods with the constant of Lemma~\ref{boxconstant} (Proposition~\ref{bezproof}).}
\begin{proposition}\label{bezproof}
For the periods of Theorem~\ref{primeperiods} and $u,w$
as in Section~\ref{crossing} with $K_k(u),K_k(w)$ of finite
height, \eqref{bez} holds with the constant of
Lemma~\ref{boxconstant}. More precisely, for fixed finite $J$,
powers and bounded measurable sets as in \eqref{bez},
\begin{equation}\label{codimlimit}
 \sum_{i\in J} l_i I(u,w;p_i,B_i)
 \le \liminf_{n\to\infty} c\big(D_n(u)+D_n(w)\big)
 \le H_k(u)+H_k(w).
\end{equation}
\end{proposition}

\begin{proof}
Fix $\tau>\max(0,\sup E(v)u(v))$. First fix one orbit, a power $\pi$ of
its generator, and a bounded measurable $B$. To approximate
$I=I(u,w;\pi,B)$ take disjoint compact pieces $S_j\subset B$, points
$s_j\in S_j$ and
\[
 a_j=(E(s_j)u(s_j)-\xi)_+,\quad b_j=(w(s_j\pi)-\xi)_+,\quad
 \nu_j=E(s_j)+\xi,\quad \nu'_j=1/E(s_j\pi)+\xi .
\]
For sufficiently fine pieces there is a common $\delta>0$ such that,
for $\operatorname{dist}(v,S_j)<\delta$,
\[
 a_j\le E(v)u(v),\quad b_j\le w(v\pi),\quad
 E(v)\le\nu_j,\quad 1/E(v\pi)\le\nu'_j.
\]
Given $\eta>0$, the choices can be made with
\[
 A=\sum_j |S_j|\left(a_j b_j-C\nu_j b_j^2-C\nu'_j a_j^2\right)
       \ge I-\eta .
\]
Indeed the expression in parentheses, evaluated at a variable point,
tends uniformly on $\bar B$ to the integrand of \eqref{cost} as
$\xi\downarrow0$, the last term becoming $-CE(v)u(v)^2/E(\pi)$; for
fixed small $\xi$, uniform continuity on a compact neighborhood gives
both the required margin and a uniformly accurate sum. For the pieces,
partition $B$ using a finite cover by small balls and successive
differences, then take compact subsets by inner regularity, losing
arbitrarily little measure; the integrands are bounded. This works
for signed integrals.

Now let $\Theta\subset\Omega_i$ be compact with
$\operatorname{dist}(\theta,\theta_0)<\delta$ on $\Theta$, and
$n\ge\tau|\Theta|$. Put
\[
 N=K_n(\tau\one_\Theta),\quad A_j=K_n(a_j\one_\Theta),\quad
 B_j=K_k(b_j\one_{S_j\theta_0}),\quad
 B'_j=K_k(b_j\one_{S_j\theta_0\pi}).
\]
The $A_j$ form a chain above $N$ with codimensions $a_j|\Theta|$. The
codimensions of intersections of the $B_j$ add, since the cells are
disjoint and $\sum_j b_j |S_j|\le\int w(v\pi)\dd v\le k$; periodicity
identifies the specialized intersections. For $\theta\in\Theta$ and
$\sigma\theta\in S_j\theta_0$, $\operatorname{dist}(\sigma,S_j)<\delta$ by
invariance of the metric, so the first rectangle defect in
Lemma~\ref{stairs} is $\le C\nu_j b_j^2|\Theta||S_j|$. For the second,
$\sigma\pi^{-1}$ in the neighborhood condition gives $b_j\le w(\sigma)$
and $1/E(\sigma)\le\nu'_j$, hence the bound
$C\nu'_j a_j^2|\Theta||S_j|$. Lemma~\ref{stairs} gives
\[
   |\Theta|A\le c\big(\varphi_i D_*+(\varphi_i N)^L\big).
\]

Make these choices for every orbit in the finite set, obtaining
$A_i,\delta_i$, and pack each $\Omega_i$ by disjoint compact cells in
balls of the indicated radii with
$|l_i-\sum_j|\Theta_{ij}||\,|A_i|<\eta$ (possible by the preceding
compact approximation, as $|\Omega_i|=l_i$). Only now take $n$ large
enough for all widths and for Lemma~\ref{filtrproof} with error
$k\eta$. For this fixed packing, Lemma~\ref{filtrproof} and
Proposition~\ref{actualfiltration} give, for every sufficiently large
$n$ and $D_*=D_n(u)+D_n(w)$,
\begin{align*}
 \sum_i l_i I(u,w;p_i,B_i)
 &\le \sum_{i,j}|\Theta_{ij}| A_i+\eta\sum_i(l_i+1)\\
 &\le c(D_*)+\eta\left(k+\sum_i(l_i+1)\right).
\end{align*}
Take the lower limit in $n$ before letting $\eta\downarrow0$.
This proves the first inequality of \eqref{codimlimit}.
The second follows from \eqref{globalcap} at each width.
Only the threshold for $n$ depends on the packing. In particular the
constant in the local integral is independent of the two functions,
the selected periods and the approximation.
\end{proof}

\subsection{Optimization and proper powers}
\sectionopening{In this subsection, we show that \eqref{return}, \eqref{bez} and \eqref{uniformheight} imply $\Wt_F(1/2)$ after optimizing an auxiliary parameter (Proposition~\ref{geo}), and record the constants for the profiles of Theorem~\ref{provedheight}.}
\begin{lemma}\label{jx:cross}
Let $\psi\in C_c(Z)$, $\psi\ge0$, $\int\psi=\int E\psi=\mu>0$,
$S=\supp\psi$, and $f$ as in \eqref{mass}. Let $C,D\ge0$ be such that
\eqref{bez} holds for $k=1$, every finite set $J$ of orbits, all powers
$p_\gamma=\pi_\gamma^{j_\gamma}$, all bounded measurable $B_\gamma$ and
the pairs $u,w$ below, and \eqref{uniformheight} holds for $k=1$. Let
$t(z)>2\max_S|t|$, $X=E(z)$, $h>0$,
\[
 \alpha=\frac{1}{(1+h)\mu},\quad
 u(v)=\alpha\psi(v),\quad w(v)=\alpha h\psi(vz^{-1}),\quad
 v_\gamma=p_\gamma z^{-1}.
\]
Then for every finite $J$ and all powers $p_\gamma$,
\begin{align}
 \sum_{\gamma\in J}l_\gamma
 \left(f(v_\gamma)-\frac{C f(1)}{E(v_\gamma)}
                    \left(h+\frac{1}{hX}\right)\right)
 &\le \mu^2(X+1)+(\mu^2+D)(h^{-1}+hX).
 \label{unoptimized}
\end{align}
If $h=X^{-1/2}$ and $p_\gamma=\pi_\gamma$, then for every finite $J$,
with
\[
 C_1=2C f(1)\max_{v\in\supp f} E(v)^{-1},\qquad C_2=3\mu^2+2D ,
\]
\begin{equation}\label{cross}
 \sum_{\gamma\in J}l_\gamma
       \bigl(f(\pi_\gamma z^{-1})-C_1 X^{-1/2}\bigr)
     \le \mu^2 X+C_2\sqrt X .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Admissibility} $u,w\ge0$ are continuous with supports $S$,
$Sz$. If $v=sz\in S$ with $s\in S$, then
$t(v)=t(s)+t(z)>\max_S|t|$, impossible; so $uw=0$. By invariance of
Haar measure $\int u+\int w=\alpha\mu(1+h)=1=k$. Take $B_\gamma=S$.

\proofstep{Heights} By \eqref{uniformheight} with $(\lambda,z)=(\alpha,1)$
and $(\alpha h,z)$, and $\alpha^{-1}=(1+h)\mu$,
\[
 \frac{H_1(u)+H_1(w)}{\alpha^2}
 \le\frac{\alpha(\mu+D\alpha)+\alpha hX(\mu+D\alpha h)}{\alpha^2}
 =(1+h)\mu^2+D+hX\big((1+h)\mu^2+Dh\big).
\]

\proofstep{Integrals} As $\psi=0$ off $S$, $E$ is a character and
$\int E\psi^2=f(1)$, the substitution $v\mapsto vv_\gamma^{-1}$ gives
\begin{align*}
 \int_S E(v)u(v)w(vp_\gamma)\dd v&=\alpha^2h\int_Z E(v)\psi(v)\psi(vv_\gamma)\dd v
   =\alpha^2h f(v_\gamma),\\
 \int_S E(v)w(vp_\gamma)^2\dd v&\le\alpha^2h^2\int_Z E(v)\psi(vv_\gamma)^2\dd v
   =\frac{\alpha^2h^2f(1)}{E(v_\gamma)},\\
 \frac{1}{E(p_\gamma)}\int_S E u^2&\le\frac{\alpha^2f(1)}{E(p_\gamma)}
   =\frac{\alpha^2f(1)}{E(v_\gamma)X}.
\end{align*}
As $C\ge0$, \eqref{cost} gives
$I(u,w;p_\gamma,S)\ge\alpha^2\big(hf(v_\gamma)-Cf(1)E(v_\gamma)^{-1}(h^2+X^{-1})\big)$.

\proofstep{Combination} Insert both bounds into \eqref{bez} ($l_\gamma>0$)
and divide by $\alpha^2h$:
\[
 \sum_{\gamma\in J}l_\gamma\Big(f(v_\gamma)-\frac{Cf(1)}{E(v_\gamma)}\Big(h+\frac1{hX}\Big)\Big)
 \le\frac{(1+h)\mu^2+D}{h}+X\big((1+h)\mu^2+Dh\big),
\]
and the right side equals that of \eqref{unoptimized}.

\proofstep{Optimization} Let $h=X^{-1/2}$, $p_\gamma=\pi_\gamma$; $X>1$
as $t(z)>0$. Put $J'=\{\gamma\in J:v_\gamma\in\supp f\}$. For
$\gamma\in J'$, $Cf(1)E(v_\gamma)^{-1}(h+(hX)^{-1})
=2Cf(1)E(v_\gamma)^{-1}X^{-1/2}\le C_1X^{-1/2}$, so \eqref{unoptimized}
for $J'$ gives
\[
 \sum_{\gamma\in J'}l_\gamma\bigl(f(\pi_\gamma z^{-1})-C_1X^{-1/2}\bigr)
 \le\mu^2(X+1)+2(\mu^2+D)\sqrt X\le\mu^2X+C_2\sqrt X .
\]
For $\gamma\in J\setminus J'$ the summand in \eqref{cross} is
$-l_\gamma C_1X^{-1/2}\le0$. This gives \eqref{cross}.
\end{proof}

\begin{lemma}\label{jx:shell}
Let $\pi_\gamma\in Z$ $(\gamma\in\mathcal G)$ with
$l_\gamma=t(\pi_\gamma)>0$, $f\in C_c(Z)$, $f\ge0$, $f(1)>0$, and
$\mu>0$, $C_1>0$, $C_2\ge0$, $T_0\in\R$ such that
\begin{equation}\label{jx:crosshyp}
 \sum_{\gamma\in J}l_\gamma\bigl(f(\pi_\gamma z^{-1})-C_1E(z)^{-1/2}\bigr)
 \le\mu^2E(z)+C_2E(z)^{1/2}
\end{equation}
for every finite $J\subset\mathcal G$ and every $z$ with $t(z)\ge T_0$.
Then there are $A>0$, $L_1\ge1$ with:
\begin{enumerate}
\item for real $L\ge L_1$, $\{\gamma:L\le l_\gamma\le L+1\}$ is finite and
$\sum_{L\le l_\gamma\le L+1}l_\gamma\le Ae^L$;
\item for $L_0\ge L_1$ and $Y\ge2$,
$\#\{\gamma:L_0<l_\gamma\le Y\}\le 4Ae^Y/Y$;
\item if \eqref{return} holds for these periods, $L_0\ge L_1$, $P_0$ is
the finite set of primes excluded in \eqref{return} for $L_0$,
$s_f=\max_{\supp f}|t|$, and $t(z)\ge\max(4,L_1+s_f)$, $X=E(z)$, then
\[
 \sum_{\substack{\pp\notin P_0\\ m_\pp\ge2}}\ell_\pp f(p^*z^{-1})
   \le 8A\|f\|_\infty e^{s_f/2}\sqrt X,\qquad
 \sum_{\substack{\pp\notin P_0,\ m_\pp=1\\ f(p^*z^{-1})\ne0}}\ell_\pp
   \le\frac{Ae^{s_f+2}}{e-1}X .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{(1)} Let $c=f(1)/2$ and $V=\{f>c\}\ni1$, open. The set
$K=[0,1]\times H$ is compact, so $K\subset\bigcup_{i\le N}y_iV$ with
$y_i\in K$. Put
\[
 L_1=\max\big(1,T_0,2\log(2C_1/c)\big),\qquad
 A=\frac{2eN(\mu^2+C_2)}{c}.
\]
Let $L\ge L_1$, $z_L=(L,1)\in\R\times H$. For
$L\le l_\gamma\le L+1$, $k_\gamma=\pi_\gamma z_L^{-1}\in K$; let $i(\gamma)$
be the least $i$ with $k_\gamma\in y_iV$. Put $z_{L,i}=z_Ly_i$. Then
$t(z_{L,i})\in[L,L+1]$, so $t(z_{L,i})\ge T_0$,
$X_i=E(z_{L,i})\in[e^L,e^{L+1}]$, $C_1X_i^{-1/2}\le c/2$, and
$f(\pi_\gamma z_{L,i(\gamma)}^{-1})=f(k_\gamma y_{i(\gamma)}^{-1})>c$. For
finite $J$ in the shell and $J_i=\{\gamma\in J:i(\gamma)=i\}$,
\eqref{jx:crosshyp} at $z_{L,i}$ gives
\[
 \frac c2\sum_{\gamma\in J_i}l_\gamma\le\mu^2X_i+C_2X_i^{1/2}
 \le(\mu^2+C_2)e^{L+1}.
\]
Summing over $i\le N$, $\sum_{\gamma\in J}l_\gamma\le Ae^L$. As
$l_\gamma\ge1$, $\#J\le Ae^L$ for every finite $J$; so the shell is
finite and (1) holds.

\proofstep{(2)} By (1), a shell $[L,L+1]$ with $L\ge L_1$ contains at
most $Ae^L/L$ indices. If $L_0<Y/2$, let $m\ge0$ be least with
$L_0+m+1\ge Y/2$; then $L_0+m<Y/2$ and
\[
 \#\{L_0<l_\gamma\le Y/2\}\le\sum_{j=0}^{m}Ae^{L_0+j}
 \le\frac{e}{e-1}Ae^{Y/2}\le\frac{2}{e-1}\,\frac{Ae^Y}{Y},
\]
using $Ye^{-Y/2}\le2/e$. Let $M=\max(L_0,Y/2)<Y$ (otherwise there is
nothing more to count). If $M\le Y-1$, cover $(M,Y]$ by $[M,M+1]$ and
the $[Y-1-i,Y-i]$, $i\ge0$, with $Y-1-i\ge M$; all starts are
$\ge M\ge\max(L_1,Y/2)$, so
\[
 \#\{M<l_\gamma\le Y\}\le\frac{2A}{Y}\Big(e^{Y-1}+\sum_{i\ge0}e^{Y-1-i}\Big)
 =\frac{2A}{Y}e^Y\Big(\frac1e+\frac1{e-1}\Big)\le\frac{2Ae^Y}{Y}.
\]
If $M>Y-1$, the single shell $[M,M+1]$ gives $\le 2Ae^M/Y\le2Ae^Y/Y$.
As $2/(e-1)+2\le4$, (2) follows.

\proofstep{(3)} Put $T=t(z)$. As $t$ factors through $q$,
$t(p^*)=\ell_\pp$; if $f(p^*z^{-1})\ne0$ then $|\ell_\pp-T|\le s_f$.
By \eqref{return}, $\ell_\pp=m_\pp l_{\gamma(\pp)}$, and
$\pp\mapsto\gamma(\pp)$ is injective (the remark after \eqref{return}).
If $m_\pp\ge2$ and $f(p^*z^{-1})\ne0$, then
$L_0<l_{\gamma(\pp)}\le\ell_\pp/2\le Y:=(T+s_f)/2$, $Y\ge2$; by (2) there
are at most $4Ae^Y/Y$ such $\pp$, each with
$\ell_\pp f(p^*z^{-1})\le2Y\|f\|_\infty$. The total is
$\le8A\|f\|_\infty e^Y=8A\|f\|_\infty e^{s_f/2}\sqrt X$. If $m_\pp=1$,
then $\ell_\pp=l_{\gamma(\pp)}\in[T-s_f,T+s_f]$, $T-s_f\ge L_1$; covering by
the shells $[T-s_f+j,T-s_f+j+1]$, $0\le j\le\lceil2s_f\rceil$, (1) gives
\[
 \sum\ell_\pp\le\sum_{j=0}^{\lceil 2s_f\rceil}Ae^{T-s_f+j}
 \le\frac{Ae^{T-s_f+\lceil2s_f\rceil+1}}{e-1}\le\frac{Ae^{s_f+2}}{e-1}X.
\qedhere
\]
\end{proof}

\begin{proposition}[From the dimension estimate to the prime count]\label{geo}
If \eqref{return}, \eqref{bez} and \eqref{uniformheight} hold
for balanced profiles in arbitrarily small neighborhoods for
each $\chi$, then $\Wt_F(1/2)$ holds.
\end{proposition}
\begin{proof}
Let $\psi$ be a balanced profile as in the hypothesis, with support
small enough for the localization conditions of \eqref{W},
$\mu=\int\psi$, $f$ as in \eqref{mass}, $S=\supp\psi$, and $C,D$ the
constants of \eqref{bez} and \eqref{uniformheight}, with $C>0$ (enlarging
$C$ preserves \eqref{bez} by \eqref{cost}), so that $C_1>0$ in
Lemma~\ref{jx:cross}. By
Lemma~\ref{jx:cross}, \eqref{cross} holds for every finite $J$ and every
$z$ with $t(z)>2\max_S|t|$. Thus Lemma~\ref{jx:shell} applies with
$T_0=2\max_S|t|+1$; let $A,L_1$ be as there and $s_f=\max_{\supp f}|t|$.

Fix $L_0\ge L_1$, apply \eqref{return} with this $L_0$, and let $P_0$ be
the finite exceptional set. As $|t(p^*z^{-1})|=|\ell_\pp-t(z)|$, no
$\pp\in P_0$ contributes for large $t(z)$. Let $t(z)$ also exceed
$\max(4,L_1+s_f,T_0)$, $X=E(z)$. By Lemma~\ref{jx:shell}(3) the primes
with $m_\pp\ge2$ contribute $\le8A\|f\|_\infty e^{s_f/2}\sqrt X$. The
primes with $m_\pp=1$ and $f(p^*z^{-1})\ne0$ are finitely many, with
$p^*=\pi_{\gamma(\pp)}$, $\ell_\pp=l_{\gamma(\pp)}$ and distinct orbits;
\eqref{cross} for these orbits and Lemma~\ref{jx:shell}(3) give
\[
 \sum_{m_\pp=1}\ell_\pp f(p^*z^{-1})
 \le\mu^2X+\Big(C_2+\frac{C_1Ae^{s_f+2}}{e-1}\Big)\sqrt X .
\]
Hence $P_f(z)\le\mu^2X+O(\sqrt X)$ uniformly in $z$, and
$\mu^2=\int Ef$ by \eqref{mass}. Pulling back to $C_F$ completes the
proof.
\end{proof}

\begin{corollary}\label{bettercross}
For the profiles of Theorem~\ref{provedheight}, \eqref{cross}
holds for all sufficiently large $X$ with the same $C_1$
and $C_2=(C_0-\mu)(2C_0-\mu)$.
\end{corollary}
\begin{proof}
We have $0<\mu<C_0$, since on the set $\{s(\sigma,b)>t_*\}$, of
positive measure, the integrand defining $\mu$ is strictly smaller
than the integrand at $t_1$ in \eqref{agmass}. Hence $\alpha C_0>1$
and $\alpha h C_0<1$ for all sufficiently small $h>0$. By
\eqref{sharpwidth} the two heights divided by $\alpha^2h$ sum to at
most
\begin{align*}
 &\frac{C_0(C_0-\mu)}{h}
 +X\big(hC_0(C_0-\mu)+(\alpha^{-1}-hC_0)\mu\big)\\
 &=\mu^2 X+\frac{C_0(C_0-\mu)}{h}+hX(C_0-\mu)^2 .
\end{align*}
The local errors are unchanged; set $h=X^{-1/2}$ and restrict to the
support as before.
\end{proof}
Only first returns are needed in \eqref{bez} for this count; the shell
estimate handles the loss from proper powers. The single-rectangle
estimate \eqref{localdim} alone would not justify the sum over
distinct orbits in \eqref{bez}; the joint inequality is applied only
to finite subfamilies of the periods selected in
Theorem~\ref{primeperiods}.

\proofstep{The geometric assertions together}
We record how the preceding results give the assertions
of \cite[Input~3.2]{Shunia} under \eqref{twopublic}.
For fixed $\chi$, Theorem~\ref{faithfulfamily} gives $Z=C_F/S$.
This is an abelian Lie group. In the construction of that theorem
replace the congruence subgroup by $U(\mathfrak n')$. The same
archimedean chart gives a Lie quotient, and $S/U(\mathfrak n')$
is finite, being contained in $U(\mathfrak n)/U(\mathfrak n')$.
The pushforward of Haar probability on $H_F$ is Haar
probability on $H_F/S$ and $S\subseteq\ker\chi$.
Theorem~\ref{primeperiods} and Section~\ref{localadd} give the
required closed orbits, with distinct orbits for distinct
selected primes.

For every $k\ge1$, Theorems~\ref{movingkernels} and~\ref{allgraphs}
give both identities in \eqref{kernelrank}. By
Section~\ref{commondrift} and Corollary~\ref{balanceproved}
we may take a balanced $\psi_t$ supported in any prescribed
neighborhood of the identity. Theorem~\ref{provedheight} applies
to every positive multiple of every translate with the same $C_0$.
Finally, \eqref{globaldim} and \eqref{codimlimit} concern the same
sections $\Gamma_n(K_k(\cdot))$ in an independent direction.
Their intersection is zero when the two supports are disjoint
and the masses sum to $k$. For each fixed finite collection in
\eqref{codimlimit}, take successively $\eta=1/j$ in its proof and
choose increasing widths beyond the respective thresholds.
This gives \cite[(3.6)]{Shunia} with the actual codimension at
each such width and an error tending to zero.

\subsection{Assembly of the zero statements}
\sectionopening{In this subsection, we combine the preceding results to prove Theorem~\ref{targetactual}, conditionally on \eqref{twopublic}, which is the only tensor inequality used.}
\begin{proof}[Proof of Theorem~\ref{targetactual}]
Fix $F,\chi$ and a tolerance in \eqref{W}. Use the quotient
$Z=C_F/S$ and family of Theorem~\ref{faithfulfamily} in the
system of Theorem~\ref{coordinateproof}, retaining the data of
Proposition~\ref{probeexistence} throughout the selection of
this system. In particular $\chi$ descends to $Z$ and the prime classes are
independent there. The prime distribution needed to construct this
system is proved in Section~\ref{qualitative} from nonvanishing on
$\RR s=1$, independently of \eqref{W}. The only tensor inequality
required for the system is exactly \eqref{twopublic}: its exact case
gives the swap estimate of Section~\ref{exactlower}, and its two-error
case gives Proposition~\ref{testlower}. The cost of the auxiliary
vertical identities cancels in both applications, and the second
application also controls their contribution to the number of entries
by its growth condition. The finite inequality used at each
individual format is Theorem~\ref{wr:target}; no limiting exponent or
auxiliary threshold from its proof is carried over to the choice of
the prime tests. Thus reading that theorem first supplies the full finite hypothesis
here, without assuming any statement on zeros.

Use Theorem~\ref{primeperiods} once to select the periods and places.
Choose a neighborhood $U$ of $1$ such that both strict inequalities
of the support requirement in \eqref{W} hold on $U^{-1}U$. By
Section~\ref{commondrift} and Corollary~\ref{balanceproved}, some
$\psi=\psi_t$ has $\supp\psi\subset U$, $\int\psi>0$ and the required
balance. Theorem~\ref{provedheight} gives \eqref{uniformheight} for
every positive multiple of every translate of $\psi$; in particular
both kernels in the proof of Proposition~\ref{geo} have finite
height. Apply Proposition~\ref{bezproof} to these kernels and the
selected places. The constants $C,D$ depend only on the constructed
family and the fixed auxiliary levels, not on $X,h$ or the finite set
of primes. Thus Proposition~\ref{geo} gives \eqref{W} at exponent
$1/2$ with the pullback of the single autocorrelation in
\eqref{mass}.

Since $F$ was arbitrary, the same bound holds over the cyclic fixed
fields of a normal closure of $F$. Apply Propositions~\ref{real}
and~\ref{transfer}, in this order. Nonvanishing on the boundary and
reflection as in Section~\ref{landau} give the claims for $E$ and
$\Xi$. Unramified factors are independent of the choice of local
uniformizers. For the ideal formulation use
Proposition~\ref{dictionary}. In $\RR s>1$ the expansion of the Euler
product by unique factorization converges absolutely, each factor
being bounded in absolute sum by the corresponding factor of
$\zeta_F(\RR s)$. The additional factors \eqref{omitted} do not vanish
in $\RR s>0$, and the prime sum differs from that for the primitive
character by a bounded amount. Apply Theorem~\ref{sharp}. Finally the
rational trivial character gives \eqref{classical} already from the
rational localized bound, as shown in Section~\ref{landau}.
\end{proof}

The unitary class permits arbitrary archimedean parameters
satisfying the character condition. A continuous homomorphism
$\xi:C_F\to\C^\times$ has $|\xi|=e^{a t}$ for some $a\in\R$, since its
positive modulus is trivial on the compact $H_F$ and its logarithm is
additive and continuous on $\R$. Thus $\chi=e^{-a t}\xi$ is unitary,
$L(s,\xi)=L(s-a,\chi)$ by the Euler factors, and the line for its
shifted completion is $\RR s=1/2+a$.

\appendix
\paperpart{The finite rational comparison}\label{part:appendix}
\newcommand{\eps}{\varepsilon}

\section{The finite rational estimate}\label{wr:wirestart}
\sectionopening{In this section, we state the finite rational estimate as Theorem~\ref{wr:target}, which is the input \eqref{twopublic}, and describe the plan and sources of its proposed derivation in these appendices.}

Throughout these appendices $\log$ is binary and $\ln$
is natural. Give the
vertices of a rectangle of sides $1,r$, $r>0$, their Euclidean
distances. Put $\Delta=1+r$ and $D=(1+r^2)^{1/2}$. An equality tensor
$I^{xy}_d$ of size $d\ge1$ between two different vertices has
entries $\ind_{i=j}$ at its ends and trivial factors elsewhere.
In a product of equality tensors group the indices at each vertex. The
weight is $w=\sum|x-y|\log d$ over the equality tensors. A
restriction applies one rational linear map at each vertex.

\begin{theorem}\label{wr:target}
Let $Y$ be such a product of weight $w$, with $d_Y$ entries,
including zeros. Write $Y=Z+G+L$, where $Z$ is a sum of $M\ge1$
restrictions of products of weight at most $W$. Suppose $2^b Z$
and $2^{-q}G$ have integer entries for integers $b\ge0$, $q\ge1$.
Set
\[
  \alpha=\log(1+3\|L\|_{\F}/\|Y\|_{\F}),\qquad
  \beta=b/(b+q).
\]
If $\alpha+\beta<1$, then
\begin{equation}\label{wr:mainestimate}
 (1-\alpha-\beta)(w-W-\Delta\log M)
       \le(\alpha+\beta)D\log d_Y+\Delta\log 3 .
\end{equation}
\end{theorem}

The denominator condition is on $Z$ as a whole; the size of
$G$ is unrestricted. The finite index sets and maps are fixed only
within the individual inequality, with no uniformity requirement
on the heights of the supplied maps.

\proofstep{Plan and attribution}
The construction is a specialization of the method of
OpenAI \cite[\S\S5, 8--15]{ATG}, with the spectral geometry
of OpenAI and community contributors \cite[\S\S2--4]{Euclidean}.
The arguments used from those sources, in particular
the four-terminal comparison and the extension of finite
metrics, are proved here. There is no hypothesis about prime
numbers or zeros. The proof has three steps.

\begin{enumerate}
\item Set up the comparison of rational tensors at
arbitrarily high fixed precision. If no rational modular
spectral point satisfies \eqref{wr:strict4}, all relevant
finite metrics are trees.
\item Under this tree assumption represent a finite computation
twice. A permutation of words can be replaced by shorter calls
(occurrences of permutation tensors on shorter lists),
up to a low rank term and two errors. A selected position in a
row suffices for the rank estimate. The remaining calls fit in
a smaller computation. A deterministic controller (a fixed deterministic computation,
itself represented by a contraction) describes the
verification of its own input. This turns the two representations
into an approximation of an identity matrix, contradicting a
determinant bound. All choices of precision precede the large
size limit. This proves the existence of a strict quartet.
\item Prove the ordinary geometric estimates over $\Q$,
using a single energy shell for the crossing identity.
A strict quartet then gives all finite planar placements.
Pass to \eqref{wr:mainestimate} by fixing the terminal tests
first and using a finite list of rational restrictions at each
accuracy.
\end{enumerate}
The last step is independent of the implementation of the
second: to study the transfer alone, assume
\eqref{wr:strict4} and read Appendix~\ref{wr:realgeometry}
immediately after Appendix~\ref{wr:ap:tree}. The dependence
in the other direction stops at finite trees. The
four-point inequality itself is proved before the planar
extension or the transfer is used.

\section{Spectral separation}\label{wr:ap:ordering}
\sectionopening{In this section, we define the dyadic comparison $\ord$ with two errors and its modular spectral points, and show that strict inequality at all spectral points yields a comparison of powers (Lemma~\ref{wr:ap:lem:strict}).}
We work on mutual restriction classes of tensors on $s\ge2$ sites
with grouped indices. A restriction applies one linear map per site.
The semiring operations are tensor product and direct sum with
disjoint blocks at every site. A sum in a fixed format is a
restriction of a direct sum. A spectral point is a monotone unital
semiring homomorphism to $\R_{\ge0}$ preserving zero.

On any finite set of at least two terminals work first over $\Q$.
For dyadic tensors $U,V$ write $U\ord V$ if for every $\eta>0$ and
positive integer $c$, at every sufficiently large $n$, one can
restrict at most $2^{\eta n}$ direct copies of $V^{\otimes n}$ to a
tensor $A_n$ such that
\[
 U^{\otimes n}=A_n+G_n+L_n,\qquad
 G_n\in 2^{cn}\Z^{d_{U}^n},\qquad \|L_n\|_\infty\le2^{-cn}.
\]
All local maps must have dyadic entries with magnitudes and
denominators at most $2^{O(n)}$; the constants may depend on
$U,V,\eta,c$. A modular spectral point is an ordinary rational spectral
point $f$ also monotone for this comparison, as in
\cite[Definition 5.1, pp.~12--13]{ATG}.
The strict assertion below adapts \cite[Lemma 2.2, pp.~11--12]{Euclidean} (see also \cite{Strassen}).
Cancellation is included since a preorder need not have it.
Use $\succeq$ for the direction from supply to demand.

\begin{lemma}\label{wr:ap:lem:strict}
Suppose a countable commutative semiring $S$ has a preorder compatible with
sums and products, with $0\preceq x$ and $1\preceq x\preceq N_x$
for some positive integer $N_x$ whenever $x\ne0$. Suppose some
spectral point is positive on nonzero elements,
every spectral point being required to be monotone for the
given preorder.
If $f(Y)>f(X)$ for all spectral points $f$, then there is $K\in\Z_{\ge1}$
with $KY^m\succeq X^m$ for all $m\ge1$.
\end{lemma}
\begin{proof}
In the ring completion of $S$ invert every image of a nonzero
element. They form a multiplicative set by the assumed point,
which also extends to the localization. The resulting ring
$R$ contains $\Q$ and has the cone
\[
 P=\{(a-b)/s:a\succeq b,\ s\ne0\}.
\]
Clearing denominators gives $P+P\subseteq P$ and $\Q_{\ge0}P\subseteq P$;
also $(t/u)P\subseteq P$ for $t,u\in S$, $u\ne0$, the only
multiplicative stability needed. Also $-1\notin P$ by the assumed
point, and every element
of $R$ is bounded above and below by integers in the cone order,
using $s\succeq1$.

Let $z\notin P$. Then $P'=P-\Q_{\ge0}z$ also excludes $-1$.
There is a unital $\Q$-linear functional into $\R$ nonnegative
on $P'$. Start on $\Q$. At an extension by a new vector $v$,
its lower bounds are the values at the old $u$ with $v-u\in P'$
and its upper bounds are those at the old $w$ with $w-v\in P'$.
Both sets are nonempty by the integer bounds, and every lower
bound is at most every upper bound by positivity. A choice in
this closed interval extends positivity, by dividing a coefficient
of $v$ out of each new test. Enumerate $R$ and take this step
whenever a vector lies outside the current span. The resulting
functional is $\le0$ at $z$.

The unital $\Q$-linear functionals nonnegative on $P$ form a
compact convex set. Indeed, along a sequence extract
successively in the closed bounded coordinate intervals, then
take the diagonal subsequence. The defining equalities and
inequalities persist in the limit. Minimize first on $z$ and
then on each successive vector of the enumeration, keeping
the earlier minima. Each step gives a closed nonempty face.
A convergent subsequence of points in these nested
faces gives a point in their intersection, a singleton
$\{\lambda\}$; thus $\lambda$ is extreme with $\lambda(z)\le0$. For $s\ne0$ in $S$, its splitting
by the multipliers $1/(1+s)$ and $s/(1+s)$ is into positive
functionals, each of mass at least $1/(1+N_s)$ on the unit.
Normalizing and using extremality shows both are proportional to
$\lambda$. Applying the two proportionalities to $(1+s)x$
and taking their ratio of constants gives
$\lambda(sx)=\lambda(s)\lambda(x)$, the constant being determined
at $x=1$. Thus $\lambda$ restricts to a spectral point and acts
on fractions by division by positive values.

The spectral points form a compact set by the bounds
$[0,N_s]$ and the closed defining conditions. Hence for some
integer $b\ge1$ every point is strictly positive on
$z=bY-(b+1)X$ in the localization. What precedes implies $z\in P$.
Clear its denominator, multiply by a further nonzero factor
if needed for equality in the localization, and add a common
summand for equality in the group completion. This gives
\[
 cbY+w\succeq c(b+1)X+w
\]
with $0\ne c\in S$, $w\in S$. Indeed, for $z=(a-d)/s$ with
$a\succeq d$ the equality has the form
$tsbY+td+u=ts(b+1)X+ta+u$. Take $c=ts$ and $w=td+u$.
Since $Y\ne0$ choose $q\ge1$ with $qcY\succeq w$. Using the
displayed comparison $q$ times, reusing its common $w$, gives
\[
 q(b+1)cY\succeq qbcY+w\succeq q(b+1)cX+w\succeq q(b+1)cX .
\]
Write $C=q(b+1)c$. By commutativity $C$ passes through
all $m$ factors, so $N_CY^m\succeq CY^m\succeq CX^m\succeq X^m$.
\end{proof}

\subsection{Verification of the preorder}
\sectionopening{In this subsection, we check that $\ord$ is a well-defined preorder compatible with sums and products, with monotone flattening ranks, and deduce from Lemma~\ref{wr:ap:lem:strict} that $U\ord V$ whenever $f(U)\le f(V)$ at all modular points.}
Here and below we distinguish ordinary restriction, rational
modular comparison and extension of scalars, using only
Lemma~\ref{wr:ap:lem:strict}. Let $d_T$ be the number of entries
of an array $T$. What follows gives the details of
\cite[Lemmas 5.2--5.3, pp.~12--14]{ATG}.
\proofstep{Representatives and composition}
Use the zero array for zero. Every nonzero class has a primitive integral representative, by clearing
denominators and scaling at one site. Exact restriction between
dyadic representatives by rational maps implies $\ord$. At power
$n$ take the tensor powers of the maps and round each entry to
a multiple of $2^{-Cn}$. All dimensions, magnitudes and term
counts per output coordinate are $2^{O(n)}$.
There are a fixed number of local maps in each product. Telescoping
with one rounded difference at a time makes the entry error at
most $2^{-Cn+O(n)}$ with an implied exponent independent of $C$.
This gives any required low accuracy and zero high error.
For composition, first choose the outer comparison with copy
exponent $\eta/2$ and accuracy $c+1$. Its maps have an exponential
bound on absolute amplification, including the sum over copies.
Products have a common power of two denominator of at most
$2^{C'n}$ for a fixed $C'$. Increase $C'$ if needed to cover
amplification. An inner comparison with exponent $\eta/2$ and
accuracy larger than $c+1+C'$ survives substitution, since the
outer maps act linearly on the whole tensor. Blockwise substitution
multiplies the copy counts and the composed map heights are still
$O(n)$. Thus the comparison is transitive and independent of the
chosen dyadic representatives.

\proofstep{Flattening rank}
Let $U\ord V$ on primitive representatives and fix a nontrivial bipartition.
Suppose the ranks are $r>s$ respectively. Choose an invertible
$r$-rowed square minor $A$ for $U$ and $\eta>0$ with $2^\eta s<r$.
In the corresponding power minor the comparison gives
$M=A^{\otimes n}-2^{cn}N$, $N$ integral, within entrywise
$2^{-cn}$ of a matrix of rank at most $(2^\eta s)^n$. Local
restrictions cannot increase matrix rank. If $c>v_2(\det A)$,
$(A^{-1})^{\otimes n}M$ reduces to the identity modulo two in
the rationals with odd denominator. Indeed the denominators from
the inverse divide $|\det A|^n$. Hence the integer $\det M$ is
nonzero. Write $M=R+L$ where $\rank R\le k=(2^\eta s)^n$
and $\|L\|_\infty\le2^{-cn}$. Also $\|R\|_\infty\le2^{O(n)}$ by the map heights at this fixed
accuracy. In the column expansion of the determinant every term using
more than $k$ columns of $R$ vanishes. With $D=r^n$ there are
at most $2^D D!$ signed products in the surviving determinants.
For $c>1+\log r$ this gives
\[
 \log|\det M|\le D+D n\log r+O(n)k-cn(D-k)
       \longrightarrow-\infty,
\]
a contradiction. This proves the flattening test and covers a
zero supply for a nonzero demand.

\proofstep{Product and sum}
Tensoring with a fixed dyadic tensor costs $O(n)$ binary digits at power
$n$ in both precisions. Increase the
input rate accordingly. For addition, let $U\ord V$ and append
$W$ by direct sum, working with integral representatives and
primitive $V$. If $V=0$, flattening forces $U=0$ and the claim is trivial.
Otherwise a fixed finite number of copies of $V$ yields a
unit by integral maps, by a B\'ezout combination of the entries
selected by coordinate covectors. Expanding $U$ in coordinates
gives an integral restriction $U\le bV$ for some fixed integer $b$,
where $bV$ denotes $b$ direct copies. Every block word in
$(V\oplus W)^{\otimes n}$ has $j$ copies of $V$. If $j\ge \tau n$,
use the comparison at power $j$ with a sufficiently increased
rate depending on $\tau$ and $W$. Otherwise use the exact
restriction with $b^j$ copies. Choose $\tau>0$ with
$\tau\log b<\eta$. All words can use the same copies by block
diagonal maps because every site reads the word. Thus one takes
the maximum copy count across words, and every entry has errors
from at most one word. This proves compatibility with addition.
Likewise one may group sites by tensoring their maps and retaining
only matching copy labels, or insert a trivial site by summing
its copy labels. For a single remaining site the comparison follows
from the zero test and ordinary restriction. Indeed for a
nonzero target coordinate $v$ choose a positive integer
$c>|\log|v||+1$. With zero supply the identity
$v^n=2^{cn}N+L$, $N\in\Z$, $|L|\le 2^{-cn}$, forces
$N=0$ for large $n$, then $|v|^n\le2^{-cn}$, a contradiction.

\proofstep{Duality and powers}
Ordinary restriction gives $U\ord U\oplus V$ by projection.
For nonzero $U$, selecting an entry and expanding coordinates give
$1\ord U\ord d_U$. The order on the positive integers, represented
by full diagonals, is precisely their usual order by flattening.
A fixed nontrivial flattening supplies the positive spectral point because
flattening ranks add on direct sums and multiply on products.
Assume $f(U)\le f(V)$ at every modular point. If $U=0$ the
comparison is immediate, and if $V=0$ flattening forces $U=0$.
We may therefore take $U,V\ne0$.
Choose primitive integral representatives. Scaling back will use
the comparison under
ordinary restriction proved above. For fixed $\eta$ choose
$l>6/\eta$. Apply Lemma~\ref{wr:ap:lem:strict}
to $U^{\otimes l}$ and $2V^{\otimes l}$. For each $m$ this gives
$U^{\otimes lm}\ord K 2^m V^{\otimes lm}$ with $K$ fixed. Fix $m$
so large that for $j=lm$, $K_j=K2^m$ we have $\log K_j<\eta j/3$.
Thus $U^{\otimes j}\ord K_jV^{\otimes j}$, one modular comparison at the selected block size $j$.
Write $n=jt+a$, $0\le a<j$. Use the block comparison at
power $t$ with copy exponent $\eta j/3$ and rate greater than
$cj+1$. Including $K_j^t$ leaves exponentially many spare copies
to cover a bounded exact expansion of $U^{\otimes a}$ from
$V^{\otimes a}$. To obtain a unit from $V$, express one
as an integral combination of its entries by primitivity,
and use a separate direct copy for each coordinate evaluation.
Expanding $U$ in integral coordinates then gives the required
map. For $a<j$ this uses a bounded list of integral maps.
The extra $t$ binary digits of accuracy eventually absorb
both $ca$ and the bounded amplification. Heights are $O(n)$ at
this fixed $j$. This proves $U\ord V$ with the original quantifiers.

\subsection{From a spectral point to distances}
\sectionopening{In this subsection, we pass from a spectral point to a price $H$ and a distance $d$ on sites, prove the sum bound \eqref{wr:ap:eq:sum}, and show that restriction to a subset gives a compatible system.}
An equality tensor $D_{xy}(q)$ is the identity matrix of size $q$ between
sites $x,y$, with trivial legs elsewhere. A common index $D_I(q)$
is the diagonal with the same letter at all sites of $I$. Write
$H$ for a positive multiple of $\log f$, with $H(0)=-\infty$, and
$d(x,y)=H(D_{xy}(2))$, setting $d(x,x)=0$. A system consists of
compatible such prices on all finite sets, unchanged by inserting
trivial legs. We allow price zero on all nonzero tensors on a
set of diameter zero, in particular on a singleton.
In any such system, $H(D_I(d))=\delta(I)\log d$ with
$\delta(I)=H(D_I(2))$. For this compare $d^n$ with the two
adjacent powers of $2$ and use restriction and multiplication.
A diagonal provides each two-index equality tensor by summing the other legs.
Conversely the equality tensors in a spanning tree produce the diagonal by
requiring all labels at each site to match. Thus
$\diam(I)\le\delta(I)\le{}$ the length of any spanning tree. Joining
two equality tensors at a common end gives the triangle inequality. The bound
\begin{equation}\label{wr:ap:eq:sum}
 H\left(\sum_{j=1}^m B_j\right)\le\max_j H(B_j)+\delta(I)\log m
\end{equation}
holds for tensors on $I$ even when they have been constructed using
additional sites. Remove the common unit factors outside
$I$ from all summands at once. Use the
normalization proved next to apply the block sum argument on
$I$ as in \cite[(3.2), p.~9]{ATG}. If several sites have
coalesced, the unused mixed blocks can be discarded. On a
set of diameter zero the bound is immediate.

For compatibility, let $f$ be a point on a
finite set $U$ with scale one. On $S\subseteq U$ put
$F(B)=f(B\otimes1_{U\setminus S})$ and
$a=\log F(D_S(2))\ge0$. If $a>0$, then $F^{1/a}$ is a spectral point.
Only additivity needs argument. Decompose $(X\oplus Y)^n$ on $S$
into blocks grouped by multiplicity $j$ of $X$, inserting trivial
factors outside $S$. The value $F((X\oplus Y)^n)$ is between
\[
 b_n=\max_j\binom nj^a F(X)^jF(Y)^{n-j}
 \quad\text{and}\quad(n+1)b_n .
\]
The lower bound projects to one group. The upper uses that a
direct sum on $S$ restricts from one on $U$, by erasing
the extra copy labels. Each group uses the known diagonal value
on $S$. Taking $1/(na)$ powers and comparing the maximum with
the binomial sum proves additivity. If $f$ is modular,
the normalized point is modular too, since a comparison
on $S$ remains valid after adjoining trivial sites as
proved above. If $a=0$, every nonzero tensor on $S$ has
price zero by comparison with the unit and a large diagonal.

\section{The four-site criterion}\label{wr:ap:tree}
\sectionopening{In this section, we define a strict quartet by \eqref{wr:strict4} and show that if none exists, every finite modular distance list is realized in a finite metric tree, where squared distances satisfy a convexity inequality.}
Label four sites cyclically by $0,1,2,3$ and put
\[
 U=I_2^{01} I_2^{23},\quad V=I_2^{03}I_2^{12},\quad
 W_\times=I_2^{02}I_2^{13}.
\]
Juxtaposition denotes tensor product. A strict quartet means a
modular spectral point with
\begin{equation}\label{wr:strict4}
 H(W_\times)>\max\{H(U),H(V)\}.
\end{equation}
By the triangle inequality a strict quartet has no repeated
points. On its set $S$ one has
$\delta(S)\ge\diam(S)>0$, so restricting to these sites and
dividing by this positive scale preserves strictness. Thus
failure of \eqref{wr:strict4} implies the four-point tree condition on
every finite modular metric, since the labels may be permuted.
This already gives a finite tree realization \cite{Buneman}.
Identify points at zero distance and fix a root $o$. Put
\[
 s(x,y)=\tfrac12(d(o,x)+d(o,y)-d(x,y)).
\]
The four-point inequality gives $s(x,y)\ge\min(s(x,z),s(z,y))$.
In the segments $[0,d(o,x)]$ identify points of the same height
$t$ precisely when $t\le s(x,y)$. This is an equivalence relation
at every height. Each additional segment is attached along one
initial interval, the longest common interval with any previous
segment, since all shorter identifications agree there.
The quotient is therefore a finite tree, in which the path
between the endpoints labelled $x,y$ has length $d(x,y)$.
On a segment parametrized by arc length $t$, projecting a
fixed $z$ gives $d(z,\cdot)=a+|t-b|$, and $(a+|t-b|)^2-t^2$
is convex. This gives the squared-distance convexity inequality used below.

\section{Contradiction from the tree condition}\label{wr:ap:plan}
\sectionopening{In this section, we begin the proposed proof that a strict quartet exists: from the tree condition we derive \eqref{wr:treecat} and \eqref{wr:ap:eq:quad}, and we prove the determinant bound that the construction will contradict.}
We now examine the existence step of the proof, giving a
one-dimensional version of the contraction argument of OpenAI
\cite[\S\S9--15, pp.~34--74]{ATG}. The finite geometric test
in Section~\ref{wr:ap:sec:routing} below uses a direct telescoping
inequality on a chain of tiles. The discrete implementation is
detailed because the available comparisons have no uniform
height as precision varies.

Assume throughout Sections~\ref{wr:ap:plan}--\ref{wr:ap:sec:end}
that a strict quartet does not exist. The initial-segment
construction following \eqref{wr:strict4} then realizes each
finite modular distance list in a tree. On $AB$ write $[A,B]_t$
for the point a fraction $t$ of the way from $A$ to $B$. By the
last convexity calculation in Section~\ref{wr:ap:tree},
\begin{equation}\label{wr:treecat}
 d(X,[A,B]_t)^2\le (1-t)d(X,A)^2+td(X,B)^2-t(1-t)d(A,B)^2.
\end{equation}
For segments $XA,XB$ one has $d([X,A]_t,[X,B]_t)\le t\,AB$: if
$XA=a$, $XB=b$ and their common initial segment has
length $c$, the left side is $t(a+b)-2\min(ta,tb,c)$.
In particular
\begin{equation}\label{wr:ap:eq:quad}
 AC^2+BD^2\le AB^2+BC^2+CD^2+DA^2
\end{equation}
by applying \eqref{wr:treecat} on $AC$ with $X=B,D$ and bounding
$BD^2$ through their distances to the midpoint.

The contradiction takes place at two sites.
For integers $E,B\ge0$ put $s=2^E$. If $I_s=C+G+L$ with $G$
integral divisible by
$2^{20E}$, $\|L\|_\infty\le2^{-18E}$ and $2^BC$ integral, then
$0<|\det(I_s-L)|<2$ for large $E$, since for $u=2^{-18E}$
expansion in principal minors gives
\[
 |\det(I_s-L)-1|\le\sum_{j=1}^s\binom sj j!u^j
       \le su/(1-su)<1 .
\]
If $r=\rank C$, column expansion gives
$\det(C+G)\in2^{20E(s-r)-Br}\Z$.
Thus $r\ge(20Es-1)/(20E+B)$. A fixed exponential saving in
$r$ on the scale $E$ is impossible when $B/E$ grows at most
polynomially in $\log E$.

\proofstep{Outline of the construction}
A contraction is a finite sum over the labels of connected
indices of a product of local entries. It can represent a computation
checking guessed binary coordinates, with each legal path counted once and
an optional sign. First reduce the number of binary coordinates that have
to be shared between small computations. A separate argument
implements their checks using calls (occurrences of permutation tensors) to permutations with explicit
address lists. These are reduced to shorter calls with two
possible outcomes. In one case there is a saving in cut rank,
recorded for the final two-site calculation. In the other case
the new calls have smaller address length with controlled total
volume. Repetition gives a smaller contraction up to a matrix of
low rank and the two numerical errors. A final computation
reproduces a second compression (Proposition~\ref{wr:compress}: rewriting a contraction, up to the two errors, as a scaled sum of contractions whose internal equality tensors have smaller total width) of this smaller contraction
plus an identity. Subtraction leaves the forbidden identity
approximation. All choices of descriptions must preserve the
signed counts before any such subtraction.

\subsection{The graph for degree restoration}
\sectionopening{In this subsection, we construct a multigraph of degree $256$ whose squared tree distances along edges control all squared pairwise distances (Proposition~\ref{wr:ap:prop:port}), for use in restoring degrees.}
This step replaces the use of \cite[Proposition 11.2,
pp.~56--59]{Euclidean} in \cite[pp.~42--43]{ATG} when $k=1$.
\begin{proposition}\label{wr:ap:prop:port}
For every even $n\ge2$ there is a loopless symmetric multigraph
of degree $D=256$ on $n$ points such that for every assignment
$x_i$ to a real tree,
\begin{equation}\label{wr:ap:eq:graph}
 \frac1{n^2}\sum_{i,j} d(x_i,x_j)^2
 \le\frac{16384}{nD}\sum_{i\to j}d(x_i,x_j)^2 .
\end{equation}
Each edge gives one arc in each direction, with repetitions.
\end{proposition}
\begin{proof}
Choose 64 independent uniform permutations of the vertices. Fix
a subset of size $0<a\le n/2$. The probability that fewer
than $4a$ of its $64a$ outgoing arrows leave the subset is at most
\[
 \binom{64a}{4a}(a/n)^{60a}.
\]
Indeed prescribe $60a$ arrows to remain inside. Within each
permutation their images are sampled without replacement, and
different permutations are independent. With $e=\exp(1)$, the
union bound over subsets of this size is at most
\[
 \big[e(16e)^4(a/n)^{59}\big]^a<2^{-30a}.
\]
Here $\binom{v}{u}\le(ev/u)^u$ by the $u$th term
of $(1+u/v)^v$, and $\sum_a2^{-30a}<1$. Fix a successful
list. Ignore the loops and regard the other arrows of a permutation
as undirected edges, retaining parallel edges. Each cycle is a
union of at most three matchings by alternating two colors and
reserving a third for the last edge of an odd cycle. Complete each
of the three matchings to a perfect matching using the even number
of remaining vertices. Add one more perfect matching. Repeating
for every permutation gives the required degree. Every subset as
above has at least $4a=D a/64$ outgoing arcs, so the
graph is connected.

Put $\sigma=1/64$. For any nonnegative $f_i$ supported on at
most $n/2$ vertices, integrate the cut bound on the sets
$\{i:f_i^2>t\}$ over $t\ge0$ to obtain
\[
 2\sigma D\sum_i f_i^2
 \le\sum_{i\to j}|f_i^2-f_j^2|
 \le 2\left(D\sum_i f_i^2\right)^{1/2}
             \left(\sum_{i\to j}(f_i-f_j)^2\right)^{1/2}.
\]
The last step uses Cauchy--Schwarz and $(f_i+f_j)^2\le2f_i^2+2f_j^2$.
Minimize the sum of distances to the $x_i$ on their compact
finite hull. At a minimizer $o$ no branch contains more than
half the points, counted with repetitions. A short motion toward
such a branch would decrease the sum. For each branch take
$f_i=d(o,x_i)$ on that branch and zero elsewhere. The sum over
branches of $(f_i-f_j)^2$ is at most $d(x_i,x_j)^2$, using the
common radial distance bound on one branch and the path via $o$
on distinct branches. Summing the preceding estimate after
squaring and cancelling gives
\[
 \sum_i d(o,x_i)^2\le(\sigma^2D)^{-1}\sum_{i\to j}d(x_i,x_j)^2 .
\]
Since $n^{-2}\sum_{i,j}d(x_i,x_j)^2\le4n^{-1}\sum_id(o,x_i)^2$,
the constant $4/\sigma^2=16384$ suffices.
\end{proof}

\section{The finite construction}\label{wr:ap:sec:dimension}
\sectionopening{In this section, we fix the parameters and the tensor network model of the proposed construction under the standing tree assumption, aiming at a decomposition of the identity that the determinant bound forbids.}
The rest of the argument specializes the constructions of OpenAI
\cite[Sections 9--15]{ATG} to one axis and gives implementations
of the required operations. The relevant calculations are repeated
so that this verification can be read independently. We use
the tree realization following \eqref{wr:strict4} and
Proposition~\ref{wr:ap:prop:port} under the standing tree assumption.
Let $h$ tend to infinity through powers of two. For fixed
positive integers $K,A$ the parameters are
\[
 V=2^h,\quad T=2^{(\log h)^4},\quad H=h^K,\quad P=V/h^A,
 \quad e=TP,\quad E=pT,\quad 1/128\le p/P\le1/64,
\]
with $p/P$ a fixed power of two. Each of $T$ identical
tensor networks has $P$ binary external legs, called pins. A rail consists
of one pin at $-1$ and one at $1$. There are $p$ such pairs per
tensor network. The two binary coordinates on a rail are independent indices until one
imposes equality. Requiring all rail equalities therefore gives
the identity matrix on $n=2^E$ words.

We count equality tensors of dimension $2$ and constant-fan-in gates
(Boolean functions of boundedly many binary coordinates), with every
copy charged. A fixed circuit (a Boolean circuit: a directed acyclic arrangement of such gates) may depend on the size and on
the earlier accuracy choices. Its settings and auxiliary data must fit
the capacities that will be proved. Arbitrarily long computations
to find those fixed finite constants are irrelevant. Whenever
a description must be made by the controller itself we give
a bound for generating it. A factor is one copy of a fixed
interpreter (a fixed circuit executing a supplied list of instructions). Its code, auxiliary coordinates and other external binary coordinates
are pins. Except for the rails they can be fixed to any specified
values when comparing the resulting matrices.

\subsection{A two-site price}
\sectionopening{In this subsection, we take $2\log\rank$ as the price on two exterior sites, explain why three sites need care, and state the decomposition \eqref{wr:ap:eq:forbidden} ruled out in Section~\ref{wr:ap:plan}.}
For a rational matrix take the price $2\log\rank$, with price
$-\infty$ at zero. By rank subadditivity a sum of $N$ terms has price at most
their maximum price plus $2\log N$. Caution
is needed on three sites at $-1,0,1$; for example, on separate
local blocks take one equality tensor of size $d$ from $-1$ to $0$ and
one of size $d$ from $0$ to $1$, padding by trivial factors.
The sum of the logarithms of the two cut ranks is $\log d$
on each term and $2\log(d+1)$ on their sum. For $d>1$ this
exceeds $\log d+2$. We will select one position of a row,
expand only the paths there and apply the rank estimate
to the two exterior sites.

The goal is
\begin{equation}\label{wr:ap:eq:forbidden}
 \begin{gathered}
 I_n=C+G+L,\quad 2^B C\text{ integral},\quad B\in\Z_{\ge0},\quad B\le Eh^{O(1)},\\
 G\in2^{20E}\Z^{n\times n},\qquad \|L\|_\infty\le2^{-18E},\qquad
 2\log\operatorname{rank} C\le2E-d_*E/2
 \end{gathered}
\end{equation}
for a constant $d_*>0$ independent of $h$, with value $-\infty$ at zero. The determinant calculation
in Section~\ref{wr:ap:plan} rules out \eqref{wr:ap:eq:forbidden} because
$\log E\sim h$.

\subsection{How the two errors are carried through a substitution}
\sectionopening{In this subsection, we apply a modular comparison of a product of equality tensors with a finite list of alternatives at large powers, separating high-error and low-error terms, and show that both errors survive substitution into a contraction.}
All sizes of tensor networks below count elementary vertices
and incidences. A trivalent tensor network is a tensor contraction on
binary indices with local valence at most three and entries
$0,1,-1$. A free binary coordinate is summed over both values.

Let $X$ be a fixed product of equality tensors of dimension $2$ and let
$Y_1,\dots,Y_t$ be a nonempty finite list of such products.
Assume
$f(X)\le\max_j f(Y_j)$ at every modular point. The first part of
\cite[Lemma 5.10, p.~17]{ATG} is obtained by applying comparison to
$X^a$ and $\bigoplus_{j=1}^tY_j^a$ for a fixed large block $a$.
For ordinary multiplicity allowance $2^{\delta m}$ take
$a>(1+\log t)/\delta$, $m=au+r$, and copy exponent one at
power $u$. Expanding the direct sum and the bounded remainder
gives at most $2^u t^u O_a(1)$ choices, leaving exponential slack
for polynomial factors. Take the comparison rate larger than
$a(\max(c_L,c_H)+1)$ for requested positive integer accuracies
$c_L,c_H$. Each local dyadic restriction splits by binary places
into signed digit matrices and powers of two. The number of maps
is fixed and each has $O(m)$ possible places, hence the polynomial
factor. Each ordinary term uses $au\le m$ alternatives,
counted with repetition, since each of the $u$ blocks
selects one tensor $Y_j^{\otimes a}$. The bounded remainder
can be expanded in coordinates using only the unit, supplied
by pinning unused labels. Thus the integral part of each
entry is bounded by $2^{M_0m}$ by counting internal equality tensor
assignments, where $M_0$ depends only on the finite list
of supplies.

Write the result as $X^m=Z+G+L$. Send terms with scalar $2^j$
for $j\ge c_Hm$ to $G$ and those with $j<-(c_L+M)m$ to $L$,
where $M>\max(M_0+3,\log d_X+2)$ is integral, $0<\delta\le1$.
Then
\[
 \|L\|_\infty\le 2^{-(c_L+1)m}
          +2^{(\delta+M_0-c_L-M)m}\le 2^{-c_Lm}.
\]
The high error is integral and divisible by $2^{c_Hm}$.
The denominator of $L=X^m-Z-G$ divides $2^{(c_L+M)m}$
and $|G_i|\le 2^{(c_H+M)m}$ for large $m$ by the count on $Z$.
Factor $2^{c_Hm}$ from $G$ and $2^{-(c_L+M)m}$ from $L$.
The remaining integers have absolute value at most $2^{Mm}$,
so each uses at most $Mm+1$ binary digits. Each error needs
at most $d_X^m(Mm+1)\le2^{Mm}$ signed basis terms multiplied by
powers of two. In particular the binary coordinates for \emph{choosing} a
correction are bounded independently of both accuracies.
Retaining the original digit lists for the errors would not
justify this independence.

\proofstep{A finite choice of tables}
Take $M_0$ equal to the largest number of equality tensors of dimension $2$ in
one supply, counting a trivial product as zero. Each signed
map has entries in $\{0,1,-1\}$. For a given output binary vector
the only summation is over the labels of the original equality tensors, which
proves the entry bound above. A correction term is a signed
coordinate product with no active supply equality tensors. Put the sign
of its scalar on just one vertex. The list can be found without
computing real spectral evaluations. For rational rates, enumerate
increasing common allowed multiples $m$ and at each size the
finite lists of up to $\lfloor2^{\delta m}\rfloor$ ordinary
terms in the clipped range. At each coordinate of $X^m-Z$ there
is at most one multiple of $2^{c_Hm}$ within $2^{-c_Lm}$ for
large $m$. Check its existence, its size and both signed digit
bounds by integer arithmetic. The preceding proof gives eventual
success simultaneously for any fixed finite family. No bound on
the first successful multiple is used. The chosen tables are fixed
before the size parameter $h$ tends to infinity.

This is the calculation of \cite[Lemma 9.2, p.~37]{ATG}.
Assume selected multiplicities $m_i$ sum to at most $bU$,
$U\ge1$, and the sum of absolute integer path weights per output
after freeing both ends of the selected equality tensors, over all settings,
is at most $2^{bU}$. Do not include the scalar $2^j$ in this count.
For a fixed output the entry before substitution is
\[
 \sum_s 2^{j_s}\sum_\pi e_{s,\pi}
    \prod_i (X_i^{\otimes m_i})_{a_i(s,\pi)},\qquad
 \sum_{s,\pi}|e_{s,\pi}|\le2^{bU}.
\]
Here $s$ includes each occurrence in the row separately, and
$\pi$ ranges over assignments with the selected ends free.
The integers $e_{s,\pi}$ contain all the other factors. The
tuples $a_i$ specify the exposed ends. The displayed product
imposes the original equalities on them. The list of active
substitutions may depend on $s$. Omit zero demands and take
positive integer multiplicities on this list.
Take $j_s\in\Z$ and require $\sum_{i\in I_s}m_i\le bU$ for
each active list $I_s$, with $M,q_*$ uniform over the finite
family. The absolute sum is over all $s$ together. In
particular it includes unequal exposed indices even when
the original equality would annihilate the summand.
For integral $1\le z\le bU$ keep the window
\[
 -z-(b+2)U\le j<z .
\]
Above it one loses only multiples of $2^z$. Below it the error
per entry is at most $2^{-z-2U}$. In the window cut off total
weighted multiplicity at $\delta U$ separately for each correction
type, using fixed weights $q_i>0$ and $q_*=\max q_i$.
In the low-error expansion keep $Z_i+G_i=X_i^{m_i}-L_i$
together, bounded entrywise by two. Each path has at most
$bU$ active substitutions. The subsets chosen for $L_i$,
the remaining $Z_i+G_i$ factors and the freed path weights
cost at most $bU$ binary coordinates each. After restoring the scalar,
the low contribution is
at most $2^{3bU+z-c_L\delta U/q_*}$, hence at most $2^{-z-1}$
for $c_L\delta/q_*\ge5b+1$. Now separate the high contributions.
They retain divisibility by $2^z$ if
\[
 c_H\delta/q_*\ge(c_L+M)b+3b+2 ,
\]
since at the bottom of the window the exponent after denominators
is at least $2bU-z\ge z$. The retained exponents are $O(U)$.
These estimates apply to the complete contraction at the current
stage. Hold earlier settings fixed and sum over the new words
without first refining by their histograms. In particular the
factor $Z_i+G_i$ has to be left intact for the low estimate.
Only after discarding the low tail and removing the high terms
do we refine surviving terms by the new histograms and layouts.
The bound on paths already sums over earlier settings. There
is no new factor for the number of those settings or for the
number of later histograms. Subsequent changes telescope
entrywise, so a previous error need never be substituted into
a later family of maps.

\section{Uniform compression of the internal equality tensors}\label{wr:ap:sec:compression}
\sectionopening{In this section, we set up replicated base graphs and prove, under the tree assumption, the proposed compression of internal equality tensors with specified pins (Proposition~\ref{wr:compress}).}
The construction here and the verification by tagged permutations
below follow \cite[Lemmas 10.1 and 11.1, pp.~38--53]{ATG}.
A constant is called structural when it can be chosen before
the fixed numerical precision and the resulting substitution
scales. Polynomial overheads for entries describing replicas
will have exponents independent of $K,A$ and the precisions.
The thresholds on $h$ can depend on all these choices.

We use a base graph with ordered incoming and outgoing slots.
A vertex has a power-of-two number of replicas indexed by a
binary vector. Each arc joins corresponding replicas up to a
fixed binary translation. A position is a
replica at a base vertex. The width of an arc at a position is
its number ($\ge0$) of labels of equality tensors of dimension $2$; it may vary across
positions. A table at the vertex sees all
the incident labels and the external pins assigned there.
Replacing a local configuration uses the previous comparison
on \emph{relative} edge masses, before unit normalization over
all positions. We keep the external pins as arguments throughout.
At any fixed prefix the resulting unscaled tables have
integer entries. Count positions over the disjoint union of all
blocks, and choose the common layouts before inspecting the fields.
In the squared load $nd\sum b^2$ for $n$ positions of degree $d$
count each directed arc once. Open indices and previously cut
fields are outside this sum.

\subsection{Widths and energy}
\sectionopening{In this subsection, we convert a squared-distance inequality between a demand graph and a supply graph into finite lists of comparisons of equality tensors controlling the energy of widths, and use a six-point configuration to shrink the base graph.}
If a demand graph has edge masses $p_i>0$ and a connected supply
graph has masses $q_j>0$, write
$\|b\|_p^2=\sum_i b_i^2/p_i$ for the energy of widths $b$.
Suppose for every modular point the corresponding distances obey
$\sum p_i d_i^2\le J\sum q_j d_j^2$.
For rational $J'>J$ choose
$\sqrt J<\lambda<\lambda'<\sqrt{J'}$. Round nonnegative $p$-unit
vectors up on a rational grid so fine that
$\sqrt J\|v\|_p\le\lambda-2\varepsilon$. If
$t^2=\sum q_jd_j^2$, the demand price is at most
$(\lambda-2\varepsilon)t$ by Cauchy--Schwarz. The maximum supply
price on the nonnegative $q$-ball of radius $\lambda$ is
$\lambda t$, attained for $t>0$ at $u_j=\lambda q_jd_j/t$.
A finite rational $\varepsilon$-net in that ball thus gives a
single list with maximum price at least $(\lambda-\varepsilon)t$,
also when $t=0$. Clear all denominators by $d$ and take a fixed
large multiple $m$ of $d$. The comparison of equality tensors of the preceding
section applies at power $m/d$ with integer demands $dv$ and
alternatives $du$. Here all masses and $J$ in the applications
are positive rationals. Choose $\lambda,\lambda',\varepsilon$
rational with $\sqrt J<\lambda-2\varepsilon$ and use a grid
of mesh $1/d$ with
\[
 \sqrt J\left(1+d^{-1}\sqrt{\sum_i1/p_i}\right)
            \le\lambda-2\varepsilon,\qquad
 d^{-1}\sqrt{\sum_j1/q_j}\le\varepsilon.
\]
Rounding down in each coordinate of a nonnegative supply
vector keeps it in the ball and loses at most $\varepsilon$
in norm. Enumerating all the grid points passing the squared
bounds gives both finite lists before the precision is fixed.

Keep all incidence slots of each pattern, including those of
width zero. For zero demand take one empty prefix, with exponent
zero. Give repeated signed summands distinct indices.
For actual nonzero width vectors $b$ concatenate
$\lceil\|b\|_p/m\rceil$ copies of this construction with $v$
rounded from $b/\|b\|_p$. Pin surplus demand binary coordinates to zero at both
ends. A selector identifies each ordinary term or signals a
correction. Its rate in binary coordinates can be made small enough to fit the
margin $\lambda'-\lambda$. Corrections cost $O(m)$ additional
binary coordinates each, uniformly in the precisions. Send the full ordered
selector sequence on every supply edge and check its agreement
at each vertex. Connectedness forces a common sequence. A fixed
histogram specifies the scalar exponent, all field lengths and
both correction counts. Checking the histogram at every vertex
counts each ordered choice exactly once. Use the prescribed
order to parse the supply words, multiply the ternary maps
in that order, and reject all unused codes and all nonzero
padding. Thus if $f$ is the total
number of corrected blocks times $m$, the supply widths $b'$ obey
\begin{equation}\label{wr:ap:eq:energy}
 f\le m+\|b\|_p,\qquad
 \|b'\|_q^2\le J'\|b\|_p^2+C(m^2+f^2)
\end{equation}
by squaring $\|b'\|_q\le\lambda'(\|b\|_p+m)+O(f)$ with slack.
The constant is independent of the precision and block scale.
This is \cite[(10.1)--(10.2), pp.~40--41]{ATG}, including the
weight $d$ for a correction of multiplicity $m/d$.

Explicit constants for \eqref{wr:ap:eq:energy}: with $\mathbf1$
the all-one vector on supply edges take
$\rho=(\lambda'-\lambda)/(2\|\mathbf1\|_q)$. Take rational
$\lambda,\lambda'$, a rational mesh, and a positive rational
ordinary rate at most $\min(1,d\rho)$ at power $m/d$. Use two binary class
coordinates and an index within the class. For ordinary blocks
$\rho m+3\le2\rho m$ binary coordinates suffice for sufficiently large $m$.
For each corrected block allow $\lceil M/d\rceil m$
additional binary coordinates. For the three classes the right index lengths
are known after the class coordinates. Thus, with
$C_c=\lceil M/d\rceil\|\mathbf1\|_q$,
\[
 \|b'\|_q\le\lambda'(\|b\|_p+m)+C_cf,\qquad
 C=\frac{J'((\lambda')^2+C_c^2)}{J'-(\lambda')^2}
\]
suffices by Cauchy--Schwarz. The constants depend on the
finite rational meshes, independently of all later accuracies.

\proofstep{Six points}
The following choice gives extra slack in the contraction
of \cite[Lemma~12.2, pp.~62--63]{Euclidean}. The demand has masses
$1/3,1$ on $AB,CD$. The supply has the list
$(30,20,59,71)/135$ on each of $(AC,AM,CM,DN)$ and
$(BC,BN,CN,DM)$. Use $U=[C,M]_{2/5}$ and $V=[C,N]_{2/5}$.
Put $a=50/71$. As $UV\le(2/5)MN$ and $2/a+(2/5)^2=3$,
\[
 \tfrac13 AB^2\le a(AU^2+BV^2)+MN^2,\qquad
 a AU^2\le(30 AC^2+20 AM^2-12 CM^2)/71 .
\]
The first follows from the path through $U,V$
and weighted Cauchy--Schwarz, the second from
\eqref{wr:treecat}. Add its version at $B$ and use
$CD^2+MN^2\le CM^2+CN^2+DM^2+DN^2$ from \eqref{wr:ap:eq:quad}.
The resulting coefficient is $J=135/71<61/32$.

\proofstep{The two placements}
The assignment in \cite[Lemma 13.2 and Section 13.3,
pp.~64--67]{Euclidean} depends only on translations of replica addresses,
the degrees and an ordering of the positions. For a loopless
base graph with incoming and outgoing degree $d$ a power of two,
color greedily with $2d+1$
colors and expose one replica binary coordinate per color and an outgoing slot
label. These give $K_d=2^{2d+1}d$ choices. At each end of an arc
the binary coordinate for the endpoint color decides thick or thin. The colors
are distinct and each arc is a translation of addresses. Thus
each endpoint pattern occurs $K_d/4$ times. Concatenate the
thick--thick fields to form the $AB$ bundle. A thin endpoint
supplies $C$, with the old source preferred in case of a tie.
For a fixed assigned outgoing slot, the outgoing incidences and
the incoming ones from thick positions number $K_d/2$ and $K_d/4$,
respectively. Thus the assigned $CD$ fields per bundle number
$3K_d/4$. Indeed the two endpoint binary color coordinates are independent
of the slot label. Each of the $d$ incident outgoing arcs has
$K_d/(2d)$ thin copies for that slot, and each incoming arc
has $K_d/(4d)$ such copies with a thick opposite end. The
incoming calculation uses inverse translation, which is again
a translation. The extra tag of \cite[p.~65]{Euclidean} can always be chosen
in a set of binary vectors of size greater than
$2d((d+1)+(d+1)^2)$, since at each of at most $2d$ incidences
(counting parallel arcs separately for their displacements)
the possible collisions with the two endpoint tags forbid at most
$(d+1)+(d+1)^2$ values. Concretely, apart from the binary color coordinates, slot
$h_1$ and tag $j$, leave a vector $g$ of unused coordinates.
Merge thick copies with the same old base $x$, tag $j$ and $g$
into a position at $(x,j,g)$. Put each thin copy at the source
or target of the bundle with source $(x,j+\phi_x,g)$ on the
outgoing arc of slot $h_1$. The tag shift $\phi_x$ is fixed
at its old base. All shifts, sums of tags and changes of binary address here
are in vector spaces over $\mathbb F_2$. Let $L_x$ comprise zero and the tag shifts of
arcs leaving $x$. For an incident arc $e$ between $x$ and $y$
with tag shift $a_e$, exclude $a_e+L_x$ for $\phi_x$ and
$a_e+L_x+L_y$ for $\phi_x+\phi_y$. The count above permits this
greedily, testing the second condition as soon as both bases have
been reached. The possible tags of $A,B$ belong to $j+\phi_x+L_x$.
The tag of $D$ if thick is $j+a_e$, and if thin after placement
belongs to $j+a_e+\phi_y+L_y$. Thus its image $D^*$ has a base
different from both, and $A,B$ already differ in their old bases.

Place $C,M$ at $A$ and $N$ at $D^*$, or place $C,N$ at $B$
and $M$ at $D^*$. In the first choice $AC,AM,CM,DN$ are local,
and in the second $BC,BN,CN,DM$ are local. All widths and
exponents are known before this decision.
The rule moves all occurrences of a
single thin position to the same endpoint of its assigned bundle.
For the image of $D$ this may be an endpoint of another bundle.

Each old arc has mass $p=1/(nd)$ at $n$ positions. The $3K_d/4$
portions of $AB$, each of mass $p/3$, preserve total mass.
An even integral subdivision into $l$ widths has squared sum at
most $b^2/l+l/4$, by writing $b=al+r$ and using
$r(1-r/l)\le l/4$. After the histograms are fixed, one placement
contracts the first group of supply edges locally and the other
contracts the second. Choose one common placement of smaller
remaining energy. The surviving energies add to the full supply
energy, so at most half remains. There are $n'=n/K_d$ positions,
each occurring $3dK_d/4$ times in each of the three remaining
roles. For the $D$ role the mixed edges account for $dK_d/2$
and the thin--thin destinations for $dK_d/4$, preserved by
the tag translation or the incident slot bijections. At mass
$p'=1/(n'd')$ the number of slots in either direction is at
most $(3dK_d/4)(4/3)p/p'=d'$. Rounding the slot counts down
at sufficiently large fixed power-of-two degree $d'$ retains
at least a $1-\delta_0$ fraction of each mass. For example
choose $d'=1024dK_d$. The least relative mass is $4/27$,
giving at least $4096/27>128$ slots before rounding.
With $J'=61/32$ and $\delta_0=1/128$ this gives
$J'/(2(1-\delta_0))=122/127<1$. With $Y$ the square root of
the total energy, \eqref{wr:ap:eq:energy} therefore gives
\[
 (Y')^2\le (122/127)Y^2+O(n^2m^2+n\textstyle\sum f^2).
\]
For a surviving type of mass $pq_e$ use
$m_e=\lfloor pq_e/p'\rfloor\ge(1-\delta_0)pq_e/p'$
slots. Split its width $b$ as evenly as possible among them.
The mean square deviation from the mean of these integer widths
is at most $1/4$ since they are two consecutive integers.
Thus the energy is at most
$b^2/(m_ep')+m_e/(4p')$. Use the same ordered pieces at both
ends, in source order. The rounding errors use fixed degrees
and $O(n)$ occurrences.
Orient each surviving type by its two roles. Each vertex
occurs $3dK_d/4$ times in each role, independently of its base
and tag. Since $p/p'=1024$, the deficit in each direction is
\[
 d'-\frac{3dK_d}{4}\sum_{e}\lfloor1024q_e\rfloor\ge0 ,
\]
where the sum is over the surviving types, with multiplicity.
The exposed tag is now a base coordinate. Add this common
number of zero arcs to the next tag cyclically with zero
displacement on $g$. Each vertex then receives as many as it sends.
Subdivide by the ordered list of the old arc, role, and slot
number. Express the coordinates $g$ at the far end by their
displacement from the near end. All identifiers, numbers of
slots, and the ordering relative to $g$ are then unchanged by
translating the unconsumed binary coordinates. An old position occurs as a
whole in exactly one new table. The other objects at that
table are the local maps of incident roles and the local
equalities or contractions. The construction partitions old
vertex factors, even if uncontracted indices are still arguments
at them. It does not duplicate an open leg.

Each of the $K_d/4$ thick--thick
segments of a given bundle contributes to the concatenated
width. Divide this width as evenly as possible among the
$3K_d/4$ occurrences, with a prescribed order on both sides.
There are $N_*=3nd/4$ six-point occurrences. Cauchy--Schwarz
on the concatenation and the variance bound for the division
give
\[
  \sum_{\rm occ}\|b_{\rm occ}\|_p^2
       \le Y^2/(nd)+3N_*/4 .
\]
Here the norm on the left uses $p=(1/3,1)$, the relative masses.
The loss for rounding the output widths is at most
$(n'd')^2/4$ in all. Consequently
\begin{equation}\label{wr:explicitshrink}
 (Y')^2\le
 \frac{J'Y^2+ndN_*(3J'/4+C m^2)+Cnd\sum f^2}{2(1-\delta_0)}
       +\frac{(n'd')^2}4 .
\end{equation}
For the role $D$ the mixed incidences go to thick images.
Fix the destination base, tag, unused binary coordinates and assigned
outgoing slot. Varying the binary color coordinates, each incoming incidence
contributes $K_d/(4d)$
thin--thin destinations. Thus the $d$ incidences give $K_d/4$
per slot. Sending these to first endpoints or to second
endpoints leaves $d$ slots per image, since edge translation
is bijective. This verifies the role count for both placements.

\subsection{Restoration and the load estimates}
\sectionopening{In this subsection, we restore the degree with the port graph of Proposition~\ref{wr:ap:prop:port}, so that one compression block has leading energy coefficient below $1/4$, and show that $r$ blocks after grouping halve the total load.}
Let $d_H,\gamma_H$ be the common degree and bound just obtained,
$d_0\ge\max(4,d_H+1)$ a power of two. Restore from degree $D_0$
equal to an available graph order. Splitting off $\log D_0$
replica binary coordinates as ports, one concatenates the $D_0$ fields of an
old base arc between the corresponding slot numbers. Changing
from mass $p$ to $D_0p/d_0$ costs a factor at most $d_0$ in
energy by Cauchy--Schwarz. To restore the two ends there are
two copies of the ordered pairs of ports, of mass $p$ each.
Tie equal ports locally and enter only distinct ordered pairs in
the restoration demand. Their demand energy is at most $2Y^2$
in all. The graph
inequality gives $J=2\gamma_H d_0/d_H$ in the comparison with
the directed supply arcs of mass $D_0p/d_0$. Thus the total
leading coefficient is at most $d_0+2J'_f$ for any fixed
rational $J'_f>J$. Explicitly, let $D_0$ be the old degree and designate those
$\log D_0$ binary coordinates as a new part of the base name. Each old arc
of outgoing slot $v$ and incoming slot $v'$ uses a new arc
between port $v$ and port $v'$ for the concatenation. For port
displacement $c$ concatenate in source-port order $u$. Tie
segment $u$ to the old half-fields at source port $u$ and
target port $u\oplus c$, restoring each translated equality.
Every
new position uses one outgoing and one incoming slot this way.
Use the port graph from Proposition~\ref{wr:ap:prop:port}, with
$d_H=256,\gamma_H=16384$, between the ports of each old base.
Use cyclic zero arcs for any remaining slots.
The coefficient is independent of $D_0$. Choose a fixed
number of six-point shrinks so that this coefficient times
the product of their factors is at most $1/4$, then choose the
degrees successively large, ending at an available order.
Together these form one compression block. For instance
take $d_0=512$, $J_f'=65537$, and $384$ shrinks. The final
degree is even and the port construction applies. The coefficient
is bounded by
\[
 (512+2\cdot65537)(122/127)^{384}
 \le131586\exp(-1920/127)<1/4
\]
since $\exp(1)>5/2$ and $(5/2)^{15}>4\cdot131586$.
The large constants in these finite graphs affect the eventual
thresholds and do not depend on a demanded accuracy.

At restoration there are $n/D_0$ occurrences for $n$ current
positions. Use demand masses one on each of the two sets
of distinct ordered pairs and supply masses $D_0/d_0$ on
each directed port edge. Multiplying by $nD_0$ after
\eqref{wr:ap:eq:energy} gives the explicit estimate
\begin{equation}\label{wr:explicitrestore}
   (Y')^2\le(d_0+2J_f')Y^2+C n^2m^2+C nD_0\sum f^2 .
\end{equation}
A zero field has one value. Every concatenation uses exactly
one prescribed order and its inverse when the old conditions
are read. These conventions leave no additional choices.

We check the estimate preventing concentration
of corrections, \cite[(10.4)--(10.8), pp.~43--47]{ATG}.
Let $\ell(x)$ be $m$ plus incident active widths at a position,
$M_1$ the maximum mean over the replicas of any base and $M_2$
the root mean square over all $n$ positions. Suppose, for a load constant $D\ge1$,
\[
 \sum_x\ell(x)\le X,\qquad M_1,M_2\le D X/n,\qquad x_0=X/n.
\]
The high address size
$H_{\rm hi}$ and the grouping parameter $R$ are powers of two
with $H_{\rm hi}\ge R\ge\max(2,D^2)$.
Measure distance in the undirected base graph and use infinity
between components. For base mean $\mu_v$ use
\[
 \nu_v=\max(x_0,\max_u(4d_0)^{-\operatorname{dist}(v,u)}\mu_u),
 \qquad t_v=2^{\lfloor\log(Rx_0/\nu_v)\rfloor}.
\]
The ball count $(2d_0)^j$ at distance $j$ implies
$\sum_v\nu_v\le3x_0\#\{v\}$. A group varies the first
$\log t_v$ new high binary coordinates, holding all other binary coordinates fixed. Use
the rest of the first $\log R$ high binary coordinates as new base coordinates.
Thus $1\le t_v\le R$ and $1/t_v\le2\nu_v/(Rx_0)$ give between
$n/R$ and $6n/R$ groups. Neighboring $t_v$ differ by at most a
factor $8d_0$. The subspaces spanned by these initial segments
are nested. Each translated group thus meets at most $8d_0$
opposite groups per incident arc. Split by those intersections
and concatenate in translated source order. The number of
auxiliary groups needed is bounded solely in terms of $d_0$.
Restore degree $d_0$ before the next substitution. Give each
new group one incoming and one outgoing trunk in source
intersection order. Use binary trees to concatenate inputs and
split outputs. Each intergroup edge carries its prescribed
translation of the remaining high and low addresses. Indeed the displacement
$(c_g,c_l)$ changes to $(A^{-1}c_g,c_l+MA^{-1}c_g)$ before
the first $\log R$ high binary coordinates are removed, for the change of
variables below. Within-group edges have
zero shift. An auxiliary vertex handles one list and its
partition, of total incident width at most
$2\sum_{x\in G}(\ell(x)-m)$. Reverse zero arcs equalize degrees,
and directed triangles with scalar fillers below reach $d_0$.
This explains both the bounded number of new bases per group
and the bound $2S_G$ on their individual loads.

The simultaneous coordinate change in \cite[pp.~44--45]{ATG}
uses high addresses $g$ from a binary field of order $H_{\rm hi}$
and low binary addresses $l$. The map from the new address
$(g,l)$ to its old address is $(Ag+B,l+Mg)$ for a uniform
affine permutation and an independent
binary linear map from a short fixed list. For every nontrivial
low character $\chi$ and $g'\ne0$ the list has
$|\operatorname{avg}_M\chi(Mg')|\le1/R$, since the signs are
unbiased on independent random maps. The bound
$\cosh t\le e^{t^2/2}$ applied to the signed sum and its negative
bounds failure for $L$ samples by $2e^{-L/(2R^2)}$ per test.
A union bound over at most $H$ tests allows $L=O_R(\log H)$.
The change maps each low coset by one translation. It preserves
the interval convention needed at the final rail pins.
Explicitly, a fixed old displacement $(c,d)$ becomes
$(A^{-1}c,d+MA^{-1}c)$. Splitting off the first $\log R$
binary coordinates to form groups tests only the prefixes and this
displacement. In each intersection of two groups the
remaining coordinates still differ by a translation.
The shrink uses only the exposed color, slot and tag coordinates.
Restoration puts port coordinates into the base and retains the
projected displacement. Thus for each prefix, role and high
coset a low coordinate $l$ passes to $l+a$, where the new
base, the high address and $a$ are independent of $l$.

Write $a_v$ for the mean square at base $v$. A slice fixing
the first $\log R$ new high binary coordinates samples $H_{\rm hi}/R$
rows with the first two marginals of sampling without
replacement, by the affine permutation. Its mean has variance
at most $a_vR/H_{\rm hi}$. Thus the expected proportion of
bases having some slice mean above $\mu_v+x_0$ is at most
$D^2R^2/H_{\rm hi}$. For a group $G$ at that base with sum
$S_G$, center the rows by $\mu_v$. Distinct new high indices
give distinct uniform old rows. The expected product of their
row means is nonpositive since those means sum to zero.
Average over \emph{all} low addresses $l$ as well as the
shear list. This is legitimate since the sought bound is on
the sum over groups, one for each setting of $l$. Conditional
on two centered old rows $F_1,F_2$, orthogonality gives
\[
 \operatorname{avg}_{l,M} F_1(l+Mg_1)F_2(l+Mg_2)=
 \sum_\chi\widehat F_1(\chi)\widehat F_2(\chi)
          \operatorname{avg}_M\chi(M(g_1+g_2)).
\]
Here the characters are the signs $(-1)^{b\cdot l}$ on the
low binary coordinates. They are orthonormal (sum a product of distinct
signs over a differing binary coordinate first) and form a basis by counting. Expanding
in this basis and applying Cauchy--Schwarz bounds the nonconstant
part by the product of the two row root mean squares divided by
$R$, hence by $a_v/R$ in expected absolute value. The diagonal
terms cost $a_v-\mu_v^2$ each on average. This calculation need
not hold for a fixed low address. Summing, using $t_v\le R$, gives
$\EE\sum_G(S_G-t_v\mu_v)^2\le2nM_2^2$. There is a common
choice with both statistics at most four times their bounds,
by Markov's inequality. Choose the first one, so it is forced
by the reports. This single choice covers all graph blocks
for the current incoming prefix. The list of candidate
transforms is independent of the prefix.

Cut incident active fields at exceptional bases, keeping the
two ends as shared arguments. This is an identity after summing
the fields. On a nonexceptional base a group has mean load
at most $t_v(\mu_v+x_0)\le2Rx_0$ on each remaining slice,
averaging over the high suffix and low coordinates at a
fixed exposed prefix.
The resulting positions including the bounded auxiliary lists
have load at most $2S_G$ per position. Since $t_v\mu_v\le Rx_0$
the previous second moment estimate yields constants $C_0$
depending only on $d_0$ with
\begin{align*}
 n/R\le\bar n\le C_0n/R,\quad
 \bar M_1,\bar M_2\le C_0 X/\bar n,\quad
 \bar Y\le C_0 X,\qquad
 \sum(\bar\ell-C_0 R x_0)_+^2\le C_0 nD^2x_0^2 .
\end{align*}
For the root mean square use $R\ge D^2$, and for the energy
use $\bar Y\le\sqrt{d_0}\bar n\bar M_2$.

Explicitly, let
$L_0=(1+16d_0^2)(1+2d_0)$. At most $8d_0^2$ pieces in
each direction require fewer than $16d_0^2$ binary joining or
splitting vertices. Reversed zero arcs and at most two new
vertices per missing slot give the factor $1+2d_0$. In particular
$\bar n\le 6L_0 n/R$. At an exceptional base all active
incidences have been removed, so its resulting loads are just
$m\le x_0$. At the other bases we have
\[
 \bar M_1\le4Rx_0,\qquad
 \sum(\bar\ell-2Rx_0)_+^2\le32 L_0 nD^2 x_0^2 .
\]
The second statement follows by assigning every auxiliary
position to its group, applying $\bar\ell\le2S_G$ and using
the chosen centered sum bound. Therefore
$\bar M_2^2\le(8+64L_0)R^2x_0^2$ since $\bar n\ge n/R$
and $D^2\le R$. Take
\[
 C_0=\big\lceil\max\{32L_0,6L_0\sqrt{d_0(8+64L_0)}\}\big\rceil.
\]
In particular $C_0$ can be fixed before $r,D,R$.

For fixed $r$ compression blocks after this grouping, every
new load and every correction weight $f$ uses a bounded list
of old loads plus $O_r(m)$, with bounded multiplicity of each
old position in those lists. This follows from the slot assignments
and \eqref{wr:ap:eq:energy}, with all degrees fixed. The maps on the
unconsumed addresses are translations, so a contributor to a
new mean ranges over a slice of fixed positive relative size.
This bounds mean inflation by a constant $A_r$. Also
$\sum(\ell')^2\le C_r\sum\bar\ell^2$ by Cauchy--Schwarz,
bounded overlap and $\bar\ell\ge m$ to absorb the additive
terms. Since $\bar n/n'$ is fixed, enlarge $A_r$ to cover
the root mean square as well. Subtract
the threshold $C_0Rx_0$ from each contributing load, taking
positive parts and applying Cauchy--Schwarz to each list.
More precisely, with a constant $A_r$ also large enough to absorb
the fixed coefficients and the additive term, for $U\ge m$ this
gives
\[
 \sum(f-A_r U)_+^2\le A_r\sum_x(\bar\ell(x)-U)_+^2.
\]
The bound uses only the fixed templates and $r$ after grouping,
so $A_r$ is independent of $R,D,\delta,m$. Substituting
$U=C_0 R x_0$, with $u=A_rC_0Rx_0$ and $F=\sum f$,
$f^2\le2uf+(f-u)_+^2$ now gives
\[
 \bar n\sum f^2\ll_r XF+D^2X^2/R.
\]
The estimate is stronger than a bound on $F$ alone. The
energy recurrence and $\sum\ell'\le mn'+2Y'$ give
\[
 \sum\ell'\le2^{1-r}C_0X+
 O_r\big(X/R+\sqrt{XF}+DX/\sqrt R\big).
\]

\proofstep{Order of the constants}
Choose $r\ge\lceil 3+\log C_0\rceil$. One way to evaluate all constants hidden in this last
estimate is as follows. At each
of the $J_r=385r$ steps, let $a_j$ be the square root of the
leading coefficient in \eqref{wr:explicitshrink} or
\eqref{wr:explicitrestore}. Bound the other terms by
$B_j^2(n^2m^2+n\sum f^2)$ using $m\ge1$ and $n'd'=1024nd$
at a shrink. These choices depend only on the finite templates.
Iteration, using $n\le\bar n$ during these steps, gives
\[
 Y'\le2^{-r}\bar Y+B(\bar n m+\sqrt{\bar n\textstyle\sum f^2}),
 \qquad B=\sum_{j=1}^{J_r}B_j\prod_{k>j}a_k .
\]
Enlarge $B$ so that $B\ge1$. To bound $A_r$, take a common
integer $\Lambda\ge1$ bounding the list lengths, multiplicities
in the reverse direction, $\bar n/n'$ and the reciprocals of
all the relative slice sizes. The $J_r$ templates are of fixed
degree and each uses a fixed number of replica binary coordinates. At one
step the maximal number of input occurrences in any output
list and the maximal number of appearances of each input in
all lists are bounded by the corresponding numbers in the finite
slot diagrams. Products of these maxima, summed over steps to
include intermediate corrections, bound the composite counts.
The inverse slice fractions are bounded by two to the number
of binary coordinates used in these steps. This uses no grouping parameter.

For each intermediate or final output $z$ (load or correction)
the finite comparisons
give $z\le a_*(m+\sum_{i\in I_z}\bar\ell_i)$ with $a_*\ge1$,
by the same iteration of the norm bounds and elementwise
rounding. Thus $A_r$ can be enlarged to dominate
\[
 a_*(1+\Lambda^2),\qquad
 a_*(1+\Lambda)\sqrt\Lambda,\qquad a_*^2\Lambda^2 .
\]
The first bound handles slices. For the second, sum the squared
list bounds using Cauchy--Schwarz with at most $1+\Lambda$
terms, and use $\bar n/n'\le\Lambda$. For the third use
$(f-A_r U)_+\le a_*\sum_{i\in I_f}(\bar\ell_i-U)_+$.
Consequently
\[
 \bar n\sum f^2\le A_r C_0^2(2XF+D^2X^2/R).
\]
Take $D\ge2A_rC_0$ and a power of two
\[
 R\ge\max\{2,D^2,2C_0,12(1+2B)C_0,
                 (24BC_0\sqrt{A_r}D)^2\}.
\]
Use a cutoff $\delta X$ per correction class per step with
$0<\delta\le(48BC_0\sqrt{A_r J_r})^{-2}$. Then
$F\le2J_r\delta X$. The three error terms in the load bound
are bounded respectively by
\[
 \frac{(1+2B)C_0X}{R},\qquad
 2BC_0\sqrt{2A_rXF},\qquad
 \frac{2BC_0\sqrt{A_r}DX}{\sqrt R},
\]
each at most $X/12$, so $\sum\ell'\le X/2$. The
moment bounds follow from $D\ge 2A_r C_0$ and $n'\le\bar n$.
In deriving the cutoff from the two-error rule use the current
$X$ as its $U$, with a fixed sufficiently large bound on the
sum of the multiplicities. No accuracy has yet been chosen.

\subsection{Fixed precision versus growing tensor networks}
\sectionopening{In this subsection, we initialize the replicated graphs and check that, at fixed numerical precision, the structural factors stay below small powers of $h$ through at most $a\log h$ rounds.}
For the estimates just obtained let $S_i=Hs_i$ with $s_i$ an
upper bound for base vertices in graph block $i$, $S=\sum S_i$,
$s_i\ge V^{0.9}$, $S\le V^{1.2}$ and $V^{o(1)}$ blocks.
A replica is indexed by a binary vector of length $\log H$,
and an arc carries a fixed translation of this vector.
These are the replication hypotheses of
\cite[Lemma 10.1, pp.~38--39]{ATG}: at most four legs per base
vertex, entries in $\{0,1,-1\}$, a base description of $O(h)$
binary coordinates, and a polynomial bound, with exponent independent of $K,A$
and the fixed precision rates, for determining a table from the
description and the replica index. Give an empty block a scalar
vertex of value one.

At initialization subdivide any base loops by identity
tables, with the original displacement on one half and zero
on the other. Reverse each arc by an extra zero-width arc
to equalize incoming and outgoing degrees. The resulting
degree in each direction is at most four. To fill each
remaining pair of slots up to $d_0$, add a directed
zero-width triangle through two new vertices. Complete
those two vertices with opposite zero-width arcs between
them. This increases the size by a bounded factor.
Take $w_0=2^{\lfloor.25\log h\rfloor}$ replicas per initial
position, $U_0=2^{\lfloor.05\log h\rfloor}$ high lanes and
$H/U_0$ binary coordinates per open interval. Take the bottom $\log w_0$
binary coordinates together at each position, so the within-group shifts
are permutations. Let $C_b$ bound the number of new base
vertices per original one, including the original and all
subdivisions and fillers. The initial number of positions is at
most $C_b S/w_0$. Each has initial load at most $m+4w_0\le5w_0$
eventually, since each nonempty equality tensor has size two per replica.
Taking $C_S\ge5C_b$ justifies both initial moment bounds,
even when some of the supplied size bounds are loose.
The changes of coordinates and the assignments consume a bounded number of high binary coordinates
per round. By taking $a\in(0,.001)$ sufficiently small, through
any integer number $1\le N\le a\log h$ of rounds the
structural factors bounded by $B_*$ below, each raised to
the power $N$, are less than $h^{.002}$ with slack. Hence
$H_{\rm hi}\ge h^{.05-.002}$, maximum load at most $h^{.25+.002}$,
and at most $h^{.002}$ ancestors per position, for sufficiently
large $h$ after fixing $m$. The initial reference load is
$X_0=C_S S$ for sufficiently large fixed $C_S$ and the final
one is $X_*=2^{-N}X_0$. The exceptional fraction $O(1/H_{\rm hi})$
times $O(S/w_0)$ positions times the padded width
$O(h^{.25+.002})$ gives at most
$O(S h^{-.046}\log h)$ cut binary coordinates through all rounds. The leading
exponent is $-.05+2(.002)$, so this is $o(X_*)$.

An explicit uniform choice of $a$: if $J_d$ is
the size of the tag set of the degree-$d$ shrink, at most
\[
 c_*= \log R+r\left(\log D_0+\sum_{\text{shrinks}}\log(J_d K_d)\right)
\]
high binary coordinates are consumed in one round. Count binary coordinates transferred
to the base as consumed. Choose $B_*\ge2$ bounding the
per-round increases in number of bases, maximal load and
number of predecessors, and at least $2^{c_*}$. One may
use the maximum of $2^{c_*}L_0$, $2RA_r$, and a fixed
multiple of $R\Lambda$ large enough to count the internal
nodes of the operation lists. For the base count use
$\bar n\le6L_0 n/R$, increasing $B_*$ by a factor six if needed.
Take $0<a<\min(.001,.001/\log B_*)$ rational. Fixed factors
and floor losses fit the difference between $.001$ and $.002$.
The high binary coordinates are always consumed in the same numbers across
the graph blocks. In particular the grouping reserves all
$\log R$ binary coordinates even at bases with smaller actual groups.
The predecessors counted in $B_*$ are the geometric
occurrences, with one report field each.
The fixed dictionary for each occurrence and its histogram size can
depend on the precision. We never branch the description
into one node per possible histogram, digit or ordered word.

Rounding each contracted integral table to signed binary
\emph{digits} here means an exact expansion by levels. One level
is chosen for the whole table, with its scalar power of two
outside. Bounded local incidence and the maximum load give
$O(h^{.25+.002})$ binary digits of magnitude, so $\lceil h^{.3}\rceil$
levels suffice for large $h$. There are $O(S/w_0)$ histograms
or levels per phase with $O(\log h)$ binary coordinates each at fixed template
size. The total prefix data therefore cost $o(X_*)$ binary coordinates. Restore the
ternary tables by this expansion after every substitution,
including the last one. An unsigned count at a subsequent
step charges the exposed fields and prefixes. Precisely,
let $I_v$ index the binary labels made internal
at position $v$ in this step. For its exposed arguments
$x$ form the integer table
\[
 T_v(x)=\sum_{y\in\{0,1\}^{I_v}}
          \prod_u D^{\rm old}_u(x,y)\prod_j M_j(x,y).
\]
Here $u$ runs over the incoming tables assigned to this
position and each factor reads its own arguments. The $M_j$
include the new signed maps and local equality tests.
The incoming digit tables are used as they stand. With
$D_{v,l}(x)=\operatorname{sgn}(T_v(x))\operatorname{bit}_l|T_v(x)|$
we have
\[
     \prod_v T_v=\sum_{(l_v)}2^{\sum_v l_v}\prod_v D_{v,l_v}.
\]
Each incoming table is assigned once. Earlier scalar
multipliers and earlier choices of levels stay outside.
For example two internal choices of sign $+1$ give one
term of weight two, while two opposite signs give none.
An equality replaced in an earlier substitution is never
imposed again. A binary coordinate already summed over inside a table
is never guessed at the next step.
At current load $X$, freeing the selected equality tensors, both ends
included, leaves $O(X)$ binary coordinates of choices in the integral contraction.
This uses the bounded lists of contributors and the preceding
estimates. The exterior maps are allowed $2^{o(X_*)}$ signed
terms per output. The exterior selector has $V^{o(1)}$ binary coordinates and
its exponent has absolute value at most $V^4$. The total
multiplicity in one substep is bounded by the sum of
$m+\|b_{\rm occ}\|_p$ over occurrences, with the fixed
relative masses of the patterns. This is $O(X)$ by the
bounded incidence and the list bounds. At the start $mn\le X$.
At an intermediate step the number $n'$ of positions satisfies
$n'\le\bar n\le C_0n/R$, so $mn'\le C_0 X/R\le X$. For
$h\le z\le c_z X_*$ fix the path exponent
constant $b\ge2c_z$ in \cite[Lemma~9.2, p.~37]{ATG} large
enough for both this bound and the freed path count.

Explicitly, take $a_*,\Lambda$ covering
all intermediate lists as above. The grouped loads sum to
at most $2L_0 X$ since each group supplies at most $L_0$
positions of load at most $2S_G$. At an intermediate
step the number of positions is at most $\bar n$ and
$m\bar n\le\sum\bar\ell$. The lists therefore give a total
load at most $P_* X$, $P_*=2L_0a_*(1+\Lambda)$. At a shrink
there are $3nd/4$ occurrences, and each old binary coordinate belongs
to one demand. At restoration there are $n/D_0$ occurrences,
and each old binary coordinate belongs to at most two demands in addition
to the concatenated field. The relative demand masses are
at least $1/3$, so $\|b_{\rm occ}\|_p\le2\|b_{\rm occ}\|_1$.
The sum of $m+\|b_{\rm occ}\|_p$ is at most
$(D_0+4)P_* X$, using $d\le D_0$. Freeing labels uses
at most three binary coordinates per original binary coordinate at restoration
(the two old half-fields and the common concatenated binary coordinate)
and two at a shrink. Including the earlier settings and cuts,
the logarithm of the path count is at most $4P_* X+o(X_*)$.
Indeed, if $W$ is the sum of the current arc widths, the
two tests on a restored bit have the form $a=c$ and $c=b'$.
Removing both leaves three bits, since the equality along the
intermediate field carrying $c$ remains. Ordered subdivision
at a shrink leaves only the two ends. Surplus bits remain
pinned. Thus $3W$ bits suffice in either case, with
$W\le P_*X$. The current digit entries have modulus at most
one, and their internal summation indices are no longer free.
We may take $b\ge\max(2c_z,(D_0+5)P_*+2)$ after fixing
$c_z$. Then take the template rates $c_L,c_H$ in that order
and finally their
common scale. Only the eventual threshold on $h$ is allowed
to increase.
The rate $2z$ in each substitution gives total absolute error
$O(\log h)2^{-2z}\le2^{-z}$ and divisibility at least $2^z$.
The count on the retained signed summands is at most $2^{X_*+o(X_*)}$,
and the absolute scalar exponent at most $Sh$, including
$O((S/w_0)h^{.3})$ binary digits from digit levels. Here we may take
$R\ge2C_0$ so the position counts sum geometrically, and the
old scalar at each substitution is truncated in the window
of \cite[Lemma~9.2, p.~37]{ATG} before adding any new increments.
This truncation applies even with no active demand, since an
incoming exterior scalar may be outside the window.
Use weight $q_i=d_i$ for a template of denominator $d_i$.
A correction of multiplicity $m/d_i$ thus contributes $m$ to
$F$. Only the accuracy estimates use the common upper bound
$q_*=\max_i d_i$ over the fixed phases.

\subsection{Issuing the tasks before reading their data}\label{wr:ap:issue}
\sectionopening{In this subsection, we describe how the tasks of a compression round are issued from aggregate descriptions before their data are read, and bound the size of the resulting circuits.}
This implements \cite[Section 10.6, pp.~47--50]{ATG}.
A task is a bounded random-access computation (a finite sequence of
instructions from a fixed instruction set acting on boundedly many
registers and on an array of words, its memory, at computed
addresses) on $O(\log h)$-digit binary
words. It may guess fresh binary coordinates, reject and contribute a sign.
Its inputs are a prescribed header, open pins and ends of shared blocks.
Each shared block is one binary vector stored as an array, guessed once, including
when both ends go to the same task. Time includes the actual
input binary coordinates; each accepted path has weight $\pm1$. A
common table of size $V^{o(1)}$ supplies the value at an argument of
at most $h^{.8}$ binary coordinates, with the argument written out one binary coordinate per
step. We implement this last operation in the trace check below.

\proofstep{Descriptions}
Use three levels of information.
\begin{enumerate}
\item A common report gives the totals and extrema for each graph
block and each phase, with the incoming scalar exponent recorded once globally. Add
only the increments over graph blocks. The reports include
the two correction counts separately, both possible placement
energies, the mixing tests for each candidate transform, populations,
digit and histogram increments, and total internal communication
$W_i$ of each block. Summing over blocks or taking extrema decides
the scalar windows and new exponent, the first admissible change
of coordinates and the lower-energy placement, with fixed
tie breaking. All comparisons can use integers by clearing the
fixed rational denominators and the population factors. Only
$O(h)$ binary digits per aggregate are needed. In fact the lane counts
are powers of two of size at most $H$, the other populations and
sums are polynomial in $V$, the number of phases is $O(\log h)$,
and a squared norm of integer widths can be compared to a
rational square before taking a square root. Round structural
thresholds with strict slack, choosing rational bounds.
There are at most $O(h^{.1}\log H)$ transform candidates per
round. Thus the report, its validity and settings circuits have
size $V^{o(1)}$. To pass from a bounded deterministic word
procedure to such a circuit, replace each memory access
by a scan and each finite word instruction by its Boolean
circuit. Polynomial losses on this scale are harmless.
\item Each block reports the corresponding statistics for each
base, including the initial moments, the individual slice sums
and just one sum of squares $\sum_G S_G^2$ per base and candidate
transform. Only the local task computes the individual group
sums. For each final arc $e$ record the width
$w_{e,g}=\sum_l b_e(g,l)$ in each high coset $g$, in
source order. The owner checks these sums against the
actual lane widths. The destination coset is specified by the
translation, so these numbers determine the lengths of the shared blocks
even if different cosets on the same arc have different
total widths. There are boundedly many arcs per base and at
most $U_0$ cosets. This costs $O(h^{.05}\log h)$ additional
binary coordinates per base, since the sum is polynomial in $h$. In each
phase first check aggregation
against the common report, then issue a task plan using the
specified choices. When computing $t_v$ only bounded-radius
neighborhoods matter. First check $n>0$ and
$\mu_v\le D x_0$ by cross multiplication. Radius
$\lceil\log_{4d_0}D\rceil$ then suffices. The ordered
incidence lists give direct neighbor pointers. Scan them
in order using the first available color and tag at each
step. Reject every earlier or later range violation.
Label a transfer by phase, old and new base, high coset, slot
and role. Its header contains the global identifiers of $O(h)$
binary digits, the list of local references, and the translation on the
remaining binary coordinates. Address lists and their joins can be obtained
by the sorting procedure below or by fixed-length binary radix
passes. The latter use $O(h)$ passes through the identifiers
of $O(h)$ binary digits. A block has at most $s_i h^{.002}$ bases up to
a constant, and each list per base has polynomial size with
uniform exponent. Relation to the initial vertex table, even
after the regroupings, is retained by the lists of ancestors.
Thus block reports, verification and issuance of plans use
$s_i h^{O(1)}$ binary coordinates and work, with uniform exponent.
\item The tasks themselves check the announced statistics. Give
each produced entry one owner. Fix a phase order from old fields
to moments, grouping, transform tests, chosen intersections,
demands, histogram guesses, placement energies, selected layout,
digit guesses and updated fields. Check agreement of each sent
entry with the owner's value. For example at a base with $L$
lanes the identity
\[
 L\sum_G(S_G-t_v\mu_v)^2=L\sum_G S_G^2-t_v(\sum_x\ell(x))^2
\]
uses $L/t_v$ groups. It verifies the centered sum by integers.
These calculations use $O(\log h)$ binary digits because $L\le h^K$
and individual widths are polynomial in $h$. The longer global
comparisons were already assigned to the first two procedures.
\end{enumerate}

This order is a check on guessed data, with no requirement that
a task change its ports in response to values read from another.
Use a task per base per phase, gathering its cosets for the
mixing calculation. Assign the six-role histogram to the
bundle source, the port restoration histogram to port zero,
and each new digit to its new position. Send one array per
ordered high-coset transfer. Bounded immediate role counts and
the $O(h^{.002})$ ancestors allow $O(h^{.05+.002}\log h)$
ports per task, without one control port per low lane.
Each coset goes to a single coset by translation, so arrays for
control data have fixed lengths after padding each lane to its
allowed entry size. Store the entire tree of local field
operations, using local references of $O(\log h)$ binary digits per
node. Summed variables are not expanded at this stage. With at most $O(h^{.002})$ nodes,
$O(h^{.004}\PL h)$ binary coordinates per position suffice including cross
references. Pairwise scans and comparisons use
$O(h^{.008}\PL h)$ work. An extra scan of the width array per
transform uses $O(h^{.1}\PL h)$ work per position, using binary
field arithmetic on $O(\log H)$ binary digits. The affine
permutations require only a degree $\log H_{\rm hi}$ field
basis in the auxiliary data. Such a field exists as the roots of
$X^{H_{\rm hi}}-X$ in a splitting field over $\mathbb F_2$.
One obtains a splitting field by successively adjoining roots
using the quotient by an irreducible factor. The derivative
is $-1$, and the roots form a field by the
Frobenius identity. Field products are given by a table of
basis products. Every table used here has polynomial size in
$h$ with uniform exponent.

\proofstep{Evaluation}
At a final base receive active words in source lane order.
For a fixed high coset store the running offsets
$P(l)=\sum_{u<l}b_e(g,u)$ in source order. At the other end
insert each width at its inverse-translated index before the
same scan. Reject before writing a word beyond the declared
capacity, and check the last offset against $w_{e,g}$.
A cut arc is carried by one padded shared block per
old high coset, destined for the two final base tasks that
receive its two arguments. Index it by the original directed
arc and the source coset, once even when both ends are
exceptional. Assign distinct ports also at a common task and
check zero padding at both ends. An open interval comprises $Q=H/U_0$
replicas, arranged as $Q/w_0$ groups of $w_0$ replicas in an initial
low coset. The resulting assignment to a task depends only
on the plan. Each port scan takes linear work in the number
of low positions. There are $O(h^{.052}\log h)$ ports and
at least $h^{.048}$ high indices, so these scans take
$O(L_t h^{.004}\log h)$ operations for $L_t$ positions.
At each final position generate the dictionary key from the
operation tree, original leaf tables, ordered argument types
and actual binary coordinates. For constant replica tables use one table
per leaf with the instruction to repeat it $w_0$ times. For
varying tables use the description of each leaf and the inverse
coordinate changes to produce the individual tables. For
the latter it suffices to spend a uniform polynomial per
replica. Use variable key lengths, delimiting the fields.
A constant table is never expanded in the argument. Evaluate
the tree with given arguments by exact finite sums and signed
binary digit extractions, putting zero on malformed keys.
This defines the dictionary as auxiliary data independent of the
particular tensor network. Global identifiers remain in the headers.
Within the key refer to nodes by local indices and specify
inherited permutations by binary displacements, with local
inverse coordinate instructions when needed. For a varying
table insert the actual local entries after generating them.
Thus the assertion about key length below counts the entries,
not a global name for each leaf. Evaluation rejects zero and otherwise
takes the prescribed sign.

For each occurrence of an exterior summand, an accepting
assignment has a unique extension given its prefix and
shared blocks. Check every copy and every unused report
field, including the fixed zeros. The initial entries force the first
report, and the deterministic choices in each phase force the
later reports once the actual histogram and digit indices are
fixed. The two ends of every shared block agree by using the same
variable. Every spare binary coordinate is zero. A sum over internal indices hidden
in a digit was evaluated exactly for the entry of its table
and supplies no extra guesses.
At most
$O(h^{.002})$ nodes reading $O(h^{.25+.002})$ binary coordinates each plus
delimiters fit a key of length $h^{.8}$, and the complete table of
answers has $2^{O(h^{.8})}=V^{o(1)}$ binary coordinates. The fixed coordinate
transforms on a low coset explain why all open intervals of the
same number at one base stay in a single task. The overhead
exponent per block apart from the basic work per base is
\[
 .002-.25+\max(2(.05),4(.002))=-.148
\]
before logarithmic factors. There are at most $s_i=S_i/h^K$
initial bases. Allowing $O(s_i h^{.002})$ bases in each of
$O(\log h)$ phases, the work at $O(h^C)$ per base is
\[
 O(s_i h^{C+.002}\log h)=O(S_i h^{C+.002-K}\log h).
\]
The exponent $C$ is uniform, so $K>C+1$ suffices for this term.
The resulting bound on total length of the shared blocks is
$X_*+Sh^{-.01}$ and the uniform-table work in block $i$ is
$(F_i+W_i+S_i h^{-.04})\operatorname{polylog}h$ for $F_i$ open
binary coordinates and $W_i$ binary coordinates in shared blocks. For varying tables the weaker
$S_i h^{O(1)}$ work bound is used. Distinguishing the two
bounds matters in the controller below.

For communication, multiply each per-position bound by
$O(s_i h^{.002}(H/w_0)\log h)$ and add $s_i h^{O(1)}$.
This gives the exponent above, hence at most $S_i h^{-.07}$
for sufficiently large $K,h$, apart from the binary coordinates of the actual fields
and production of varying tables. The latter production is
absent in the uniform case. The variable part of an argument takes
time proportional to its actual binary coordinates up to powers of $\log h$,
by streaming the ordered input fields, with one visit to each
open binary coordinate and two to each shared binary coordinate. More precisely, for a
uniform-table task $t$ with $L_t$ processed positions, $F_t$
open binary coordinates and $W_t$ incident binary coordinates of shared blocks, allocate
\[
 h^{C}+O\big((L_t h^{.1}+F_t+W_t)\PL h\big)
\]
operations. Count both ends of every shared block in the sum over
tasks. The position term covers the transform scans and the
fixed-size descriptions. The next two terms cover the actual
input fields in the arguments. The header and control lengths are
fixed by the structural parameters, independently of a reported
$W_i$. There are $O(s_i h^{.002}\log h)$ tasks and
$O(s_i h^{.002}(H/w_0)\log h)$ positions in total. Thus the
fixed costs are absorbed by $S_i h^{-.04}$ for $K$ sufficiently
large, and the sum of the position terms before logarithms is
$O(S_i h^{-.148}\log h)$, as required. For varying tables
use a cap $Hh^{O(1)}$ per task. In either case check the
total caps and the claimed lengths before issuing the plan.
Reject overlong lists before reserving space. Thus even plans
whose later checks fail obey the bounds, which matters when
the verifier (the deterministic computation checking the
reports, plans and tasks) itself is represented by a fixed contraction. The
bound global over all graph blocks follows from the final
active width $X_*$ and the estimates on cuts and control data.
For a single graph block, even if every base were exceptional,
\begin{equation}\label{wr:ap:eq:wi}
 W_i\ll s_i h^{.002}(H/w_0) h^{.252}\log h+S_i h^{-.07}
       \le S_i h^{.006}
\end{equation}
eventually, with the fixed implied constant absorbed in the
last power. This explicit cap will permit one choice of the
number of blocks that are handled together.

\subsection{Boundary checks for task issuance}\label{wr:issued}
\sectionopening{In this subsection, we verify the addresses, exact arithmetic and caps used in task issuance, and complete the proof of Proposition~\ref{wr:compress}.}
These details are needed because a bound only on the successful
paths would not control the circuit used after later
substitutions.

\proofstep{Addresses}
Separate the addresses of bases, of $O(h)$ binary digits, from the indices
used in a lane. Radix-sort the former by phase, base, high
index, role and slot and do a merge for each declared transfer.
Require exactly one sending and one receiving port, consistent
translations and matching lengths. Remap the global indices to
a task-local list before the lane loops. The number of header
binary coordinates read once per task is $h^{C}$ for a fixed $C$, since
the lists have $O(h^{.052}\log h)$ entries. The per-lane
indices have $O(\log h)$ binary digits. With $q_0\le h^{.002}$
predecessors the key including links between the nodes uses
\[
 O\big((q_0^2+q_0 h^{.252})\PL h\big)=o(h^{.8})
\]
binary coordinates, even if the individual leaf tables of each group
of $w_0$ lanes are given. Uniform tables use a repeat
instruction, so no scan of such a group is charged to the
common work allowance. Include the fixed comparison templates
by number. When ordered symbols have already been summed in
the local contraction, the key contains their histogram and
the exposed arguments only.

\proofstep{Exact arithmetic}
For $L\le h^K$ lanes of loads at most $h^{.252}$,
the two terms of the centered sum identity above are bounded
by $R L^2 h^{.504}$. The widths in an occurrence are rounded
by comparing $b_i^2$ with $v_i^2\sum b_j^2/p_j$ after clearing
fixed denominators, since all entries being compared are
nonnegative. Compute the ceiling of the block count by
binary search using the corresponding squared inequality.
Each local statistic fits $(2K+O(1))\log h$ binary digits. For
global tests the denominators of the lane means divide a
common power of two at most $H$. The graph sizes occur as
common normalizations within one phase. Clearing them and
the fixed constants gives integers of $O(h)$ binary digits. Rational
bounds with strict slack suffice for each structural threshold.
A rational power used in a size bound is rounded by comparing
integer powers. The exponent in polynomial work per global
entry is independent of $K,A$ and of the required accuracy.
For example a fixed number of multiplications of
integers of $O(h)$ binary digits uses $O(h^2)$ Boolean operations per multiplication.
Constants and the number of fixed templates may enter the
implied factor.

\proofstep{Caps and uniqueness}
Fix every header length and the padded control length per lane
from the preceding bounds. The reported $w_{e,g}$ determine
the active lengths. Add the predetermined capacities on cut
arcs and control ports and check the reported $W_i$ against
the sum by equality. An arbitrary larger number below the
cap would also obey the time bound, but could duplicate a
summand. The output task list depends only on the checked
report. The incident binary coordinates of any genuine task, pins included,
are at most $Hh^{.06}$ eventually. Indeed each port carries
at most $(H/w_0)O(h^{.252})$ such binary coordinates, or one open
interval of at most $H$ binary coordinates, and there are
$O(h^{.052}\log h)$ ports. A task with an excessive declared
length is rejected. For uniform tables assign the more precise
cap above using the declared lengths. A clock, addresses and
lane indices all fit words of $(2K+C+O(1))\log h$ binary digits by
enforcing also $Hh^{C+2}$ as an absolute limit. A computation
exceeding a cap rejects. An invalid block report may
be checked within fixed-size entries, even if its contents
would describe a larger computation.

Every entry that supplies data for a later phase has a unique
owner. At each phase the statistical tests follow the incoming
widths, before the next histograms are used. A check on all
receiving copies equates them with the owned value. Thus an
induction on that order forces the reports from the initial
data and the actual histogram and digit choices, including on
self-connections. In detail, from the preceding fields
the ordered widths fix the candidate statistics, the first
admissible transform, the exceptional positions and the
next demands. Current histograms then fix both energies,
correction totals, exponent increments and the chosen
placement. Current levels fix the new digit instructions
and the remaining exponent increments. At the last step
the coset totals force every $W_i$. Thus each surviving
path has one possible completed report, despite using
that report to issue tasks before their arguments are
read. A formatted report with no realizing path gives
a zero contraction.

\begin{proposition}[Compression with specified pins]\label{wr:compress}
Assume the tree condition and fix a uniform polynomial bound
for computing the local tables from a base description and
a lane. Take $a,C_S$ as above and $K$ sufficiently large
for these structural bounds. Impose the size, degree and
replica conditions of this section. Fix the positive precision
constant $c_z$ and then the finite comparison tables.
Let $m_{\rm tpl}$ be their common fixed multiple, the $m$
in the initial load and local rounding estimates of this
appendix; it stays fixed as $h$ grows.
Fix also subpolynomial envelopes for the number of blocks
and selector length and a sequence $\xi_h\downarrow0$ with
row multiplicities at most $2^{\xi_h X_*}$, counting all
settings. The threshold below may depend on these envelopes.
For all sufficiently large $h$ and integers $N,z$ with
$1\le N\le a\log h$ and $h\le z\le c_z X_*$, the sum of
the resulting task networks with their indicated scalar powers
agrees with the input up to $2^z\Z+[-2^{-z},2^{-z}]$ entrywise.
For each exterior setting $s$, each output coordinate is a
signed sum of evaluations at the prescribed pins, multiplied by
$2^{j_s}$ with $j_s\in\Z$ and $|j_s|\le V^4$. The fixed multiplicity
bound counts the summands before this multiplication. These are
the permitted exterior maps.
The exponent of each surviving scalar is at most $Sh$ in
absolute value. The number of accepting paths per output, counted without scalar weights,
is at most $2^{X_*+o(X_*)}$. The common report has
$V^{o(1)}$ binary coordinates and the other reports in block $i$ have
$s_i h^{O(1)}$ binary coordinates. The lengths of the shared blocks sum to at most
$X_*+Sh^{-.01}$. For identical tables on replicas the work in
block $i$ is at most
$(F_i+W_i+S_i h^{-.04})\PL h$ up to a constant, and for
varying tables $S_i h^{O(1)}$ suffices. In both cases
given the common and block reports, issuing the task plan
of block $i$ and checking the format, declared lengths,
incidences, caps and aggregates uses $s_i h^{O(1)}$ binary coordinates
and operations, with uniform exponent. For the common
report alone the corresponding global bounds are $V^{o(1)}$.
These checks leave the tests of actual lane contents to the
tasks. They require no decision that the issued contraction
has a nonzero value.
\end{proposition}
\begin{proof}
The estimates above give all size bounds. For the numerical
identity, fix one output of the exterior map. Sum over its
row, including its signs, and use the two-error calculation
at each substitution with the earlier paths left as an
unsigned count. An earlier report here means only the
prefix preceding this substitution in the expansion.
We have not conditioned on a new histogram, a winning
placement, a final width or any other later report field.
Only after clipping and removing both correction tails
are the terms regrouped by those data. For each prefix
both ends of a chosen field have been freed. Their local
factors therefore multiply the entrywise error of the substituted tensor.
They have absolute value at most one after digit extraction.
This is precisely the bound needed for the low tail. The
corresponding integer statement gives the high divisibility.
There are $O(\log h)$ substitutions at precision $2z$, as
already accounted for. The placement, cuts, gathering and
digit instructions preserve the remaining contraction by
finite distributivity. Every internal binary coordinate of an active or
cut arc is summed once. The only additional choices are the
bounded reports, histograms over fixed finite sets and choices among $\lceil h^{.3}\rceil$ digit levels.
Record the exterior summand by its occurrence, the successive
histograms and digit levels in chronological order and the
word on each final active or previously cut arc in source order.
Pad unused fields by zeros. These data force the placements,
offsets, copies and remaining reports, or give rejection.
This encodes accepting paths injectively, giving the logarithmic bound
\[
 \xi_h X_*+O_{m_{\rm tpl}}((S/w_0)\log^2 h)
 +X_*+O(Sh^{-.046}\log h)=X_*+o(X_*).
\]
At an earlier substitution only the preceding part of the record
and the exposed ends are counted, without imposing eventual acceptance.
\end{proof}

\section{From task entries to permutation calls}\label{wr:ap:tag}
\sectionopening{In this section, we represent the task entries as trivalent contractions and reduce their verification to tagged permutation calls on shorter lists.}
A Boolean gate of fan-in two is the ternary array that is one
when the third binary coordinate equals its Boolean output. A copy has the
ternary equality array, and tests and sign contributions use
unary arrays. An arbitrary deterministic circuit can thus
be represented by a trivalent contraction of size linear in
gates and incidences by binary copy trees. A circuit is directed
acyclic at this step. When the surrounding contraction has
cycles, one first fixes the boundary binary coordinates on which the circuit
operates. A valid input has one internal extension and rejection
gives none. This distinction will also bound paths after removing
some of the permutation calls.

\subsection{The reduction to shorter permutations}
\sectionopening{In this subsection, we define tagged permutations and give the finite combinatorial constructions that reduce a tagged permutation to calls on shorter ones.}
A tagged permutation of $2^g$ words of width $w$ tests that
each output carries the word at its given source address and
all source addresses occur once. For a disabled call every
payload word is zero and the addresses are the identity.
In symbols, for output-to-input addresses $a$, source words
$x$ and destination words $y$, the tensor is
\[
 \operatorname{Tag}(a,x,y)=
   \sum_{\pi\in\mathfrak S_{2^g}}\ind_{a=\pi}
      \prod_j\ind_{y_j=x_{\pi(j)}} .
\]
Thus tags must agree even across all-zero payloads. In every
entry force unused fields to zero, including guess fields
on deterministic steps. The finite combinatorial ingredients behind
\cite[Lemmas 10.2--10.3 and 11.1, pp.~50--53]{ATG} are as follows.

\begin{enumerate}
\item With $m$ targets and $n\le Cm$ slots at most $m/2$
active, reserve $\lfloor m/4\rfloor$ targets. Boundedly many
choices on the other targets suffice so that any
$\lceil\Delta m\rceil$ slots meet every set of at least $m/5$
main targets. For this choose sufficiently many independent
uniform permutations of the main targets for each of boundedly
many successive blocks of slots of length at most the target
list. For fixed subsets the probability of avoidance decreases
at least as fast as $(1-c)^{L\lceil\Delta m\rceil}$ for $L$
permutations and $c=1/5$. A union bound over at most
$2^{(C+1)m}$ pairs works. The construction also bounds the degrees.
Visit the active slots in increasing order and assign the first
available main target in the fixed adjacency order whenever possible.
After this pass at least $m/4$ main
targets are free. All unassigned active slots avoided that
same set, so there are fewer than $\lceil\Delta m\rceil$
of them. Give each slot eight additional choices in the
reserve by the same block-permutation device. The probability
of some $1\le j\le\Delta m$ slots meeting at most $4j$ reserve
targets is bounded by the sum of
$\binom nj\binom{\lfloor m/4\rfloor}{4j}
 (4j/\lfloor m/4\rfloor)^{8j}\le (C_1(j/m)^3)^j$.
Choose $0<\Delta<1/16$ with $C_1\Delta^3<1/2$. The sum tends to zero by splitting
at $\sqrt m$. A target of degree one then exists on every
nonempty remaining subset since it has more than $4j$ neighbors
and at most $8j$ incidences. Match a target of degree one
to its sole active slot, delete all eight incidences of that
slot and enqueue the newly singleton targets in adjacency
order. Initialize the queue in increasing order of target index.
A first-in first-out queue skipping stale entries takes linear
time, and every choice is forced by the active set.
For example at large $m$ one may take $C_1=e^5 C\,20^4$,
where $e=\exp(1)$ here, since $\lfloor m/4\rfloor\ge m/5$.
Then take $L>5((C+1)\ln2+1)/\Delta$. This fixes all degrees
as functions of $C$. Finitely many small
sizes use complete lists, assigning the active slots in order
to the first available targets. This is the compaction of
\cite[Lemma 10.2, pp.~48--49]{Euclidean}.
\item The column sort of Leighton \cite{Leighton}, in the form of
\cite[Lemma 14.2, p.~72]{Euclidean}, lifts
from $N=2^u$ with integral $u\ge4$ to length $L\ge N$ at
total bottom slot count $O(L(1+\log L/\log N)^{C_0})$.
For $L<N$ pad to one call of length $N$. Otherwise pad to
a power of two and
first use $k$ columns of size $b$ with $k^2\le b/2$, both
powers of two. Sort columns, deal each cyclically into the
$k$ new columns, and sort again. Below any threshold the new
column counts differ by at most $k$ since each old column
contributes counts differing by at most one. In row order
the disorder is confined to $k^2$ slots. Aligned sorts of
length $b$, then sorts shifted by half a block, resolve
this window for every threshold. Starting at $b=N\ge16$
the recursion advances to $2^{\lfloor(5/4)\log b\rfloor}$
with a factor at most eight in volume per level and
$O(\log(1+\log L/\log N))$ levels. At the last level truncate
$k$ to the padded length divided by $b$ if smaller. This is
still a power of two and retains $k^2\le b/2$. Include the original
position as the final key to make every permutation unique.
The aligned sorts leave the threshold disorder within
the same window. If it crosses a block boundary this whole
window lies inside the two half-blocks meeting there. Leave
the outside half-blocks alone in the shifted pass. This proves
correctness on all binary thresholds, hence on any ordered
keys. For $u=\log b\ge4$ we have $u+\lfloor u/4\rfloor\ge9u/8$.
Thus at most $1+\log_{9/8}(\log L/\log N)$ levels are
needed, up to an additive constant for padding. Since
$\log_{9/8}8<18$, one may take $C_0=18$ in this sorting
bound. This use of $C_0$ is local to sorting.
\item The execution check of \cite[pp.~36, 51--52]{ATG} uses
chronological entries, with instruction fetch, time and access
order. Sort by address and time. The value before an access
must equal the preceding one after a write or read, with prescribed
initial memory. Every transition, guess, sign and padding slot
is checked. Thus a fixed computation path has one accepting
trace. For sorting a power of two use Batcher's bitonic
merge \cite{Batcher} as in \cite[p.~52]{ATG}. For a list that first
increases and then decreases cyclically, compare opposite
positions and recurse on the lower and upper halves.
For each threshold the positions at or below it form a cyclic interval.
The lower half takes their union under the half-turn, the upper
half their intersection. One half is then constant, the other
again a cyclic interval. Induction on binary threshold lists proves the merge, hence
it holds for arbitrary totally ordered keys. Recursively sorting the halves oppositely gives
$O(\log^2 L)$ layers and every partner differs in one address
binary digit. For a task with cap $L'\le Hh^{C+2}$ we have
$\log(2+L')=O_K(\log h)$. Pack $t=\Theta_K(h/\log h)$
entries in at most $h/100$ binary coordinates with
$t$ a power of two. Each merge layer acts on at most two
packets at once. A dictionary argument beginning in the
first packet uses $O_K(h^{.8}+1)<t$ one-access entries
eventually and so fits into these two. Include the layer,
position, mode, packet counters and lengths in
$O_K(\log h)$ binary coordinates of metadata. Tables with keys of
fewer than $h/4$ binary coordinates and $O(h)$ output binary coordinates use at most
$V^{1/2}$ binary coordinates in all for large $h$. Thus the check costs
$O((1+L'/h)\operatorname{polylog}h)$ large-word steps.
\end{enumerate}

\proofstep{Conventions for entries}
Use a fixed instruction set with comparisons, jumps, bitwise
operations, shifts and addition or subtraction, on words long
enough to include the clock. Memory starts at zero. Initialize
input, auxiliary data and code by a deterministic sequence of consecutive
writes, so that the initializing part of each packet needs only a
contiguous slice with end masks.
Record instruction fetches and split each step into a fixed
ordered list of one-access entries. Idle accesses are reads of a reserved zero
cell. Number the accesses in that order. Check program counter,
operands and register changes in chronological order, and
require an access designated as a read to leave its word
unchanged. In address order check zero before the first access
at each address and the two consecutive values thereafter.
Require a deterministic idle suffix on termination. A guess
of fewer than a full word must have zero unused high binary digits.
Accumulate the sign in chronological order only.

\proofstep{Inputs and outputs of a verified calculation}
The following convention applies whenever a memory trace
controls other gates. Use disjoint address ranges for
immutable data, work space and a prescribed output array.
Initialize supplied fields by writes with binary coordinates copied from
the actual input equality tensors. The program cannot overwrite these
fields. Reserve fixed zero cells for padding. Reject a bad
instruction, an out-of-range access, an attempted write
outside the writable ranges and an overrun of the clock.
After padding the simulation to its cap append, in prescribed
order, one read for each word of the output array. Check
each of these reads in the same address and time order as
the other accesses. Addresses, times, dummy identifiers and
prescribed inactive defaults are used fields even on idle
rows. Check each against its specification, set all spare binary coordinates
to zero and require the final binary acceptance coordinate. Connect every consumed output to
its read by equality tensors, branching by copy trees when
there is more than one consumer. On failure use the same
number of reserved reads and force rejection.

For uniqueness, fix the input and the permitted guessed binary
coordinates. The first access at each address starts with the
prescribed value. In chronological order every read is
forced by the most recent write, since the sorted accesses
form a permutation of all entries and equality is checked
on each adjacent pair at that address. Every write, register
transition and address is then forced by the instruction.
This also forces the final output words. Conversely the
honest trace with its unique sort addresses passes when
the computation accepts. No independent choice of a
consumer's control coordinate remains. A circuit verifying a
computation on $I$ input and $J$ output words thus adds
$O(I+J)$ entries to the simulation, with equality tensors for their
binary coordinates and their charged copies. When sorting calls are later
removed, uniqueness is used only after fixing the newly
exposed values or restoring the exact calls. We count even
false traces in the estimates with severed calls.

For the small-word tasks include a marker and countdown for
each dictionary argument, then one read of each specified binary coordinate of
the key and the answer. Check the reads of binary coordinates also in the ordinary
memory verification. Two adjacent packets and the relevant
initialization binary coordinates with $O(\log h)$ extra binary coordinates suffice to
check the transitions starting in the first packet. The packet
size constant can be decreased to keep the lookup input below
$h/4$. Sorting layers use one or two packets according to the
binary digit flipped. Tables are initialized once per block. There are
$O((1+L'/t)\log^2(2L'+2t))$ operations, justifying the preceding
large-word bound even with padding. Concretely, bound a
one-access entry by $C\log h$ binary coordinates and take the largest power of two
$t\le h/(200C\log h)$. Use a power of two number of entries between
$\max(t,C L')$ and twice this value, padding with distinct
deterministic sentinels. Require terminal countdown zero and
reject unmarked argument continuations. For large $h$ two packets,
the initialization slice and the metadata fit below $h/4$.
Thus the full packet lookup table occupies $2^{h/4}h^{O(1)}$
binary coordinates. This table is fixed hardware for the large verifier,
outside the $V^{o(1)}$ descriptions. The later variable-table
compression only requires the original $2^{O(h^{.8})}$-coordinate
dictionary for its tasks.

For the large verifier take $g_0=h-(A+10)\log h$ and
$n_0=2^{g_0}$. Each entry of $O(h)$ binary coordinates splits into a bounded
number of fields of $g_0$ binary coordinates. To sort $n_0$ entries guess output
entries and source addresses, sharing one address across all
fields. Apply exact tagged calls on the fields and check total
order by key and source position, giving distinct labels to
sentinels. In a lifted sort retain each absolute input position
through every level, using a local source position only to
break remaining ties. The order and all addresses are forced. A verifier
running at most $L\le V^3$ steps, including inputs and auxiliary data,
therefore has a trivalent implementation with tags of size
\[
 O((L+n_0)h\PL h).
\]
Indeed the ratio $\log(2+L)/g_0$ is bounded in the lifting
argument. Addition and comparison are linear in word size by
carry propagation, and a variable shift uses $O(\log h)$ stages
of controlled fixed shifts. Fan-out is included in the size.
These arguments use no depth bound.

The full size calculation for the two word lengths is as follows.
A task cap $L'$ uses $M$ one-access entries for $M$ the least
power of two above $\max(t,C(K)L')$, where $C(K)\log h$
bounds a one-access entry. The small-word dictionary is a table
lookup. Its potentially long address is read as an
ordered list of binary coordinates. The large-word checker can read the
two adjacent packets as one table address and verify every
argument beginning in the first packet. At the last packet
supply a fixed sentinel and reject an argument extending past
termination. Prescribe a single order of initialization slices,
argument coordinates, sign fields and sorting sentinels. The reads are
also checked by address and time. Even with coincident data,
the position carried through every sorting step is unique.
A fixed trace determines all the checked copied words.
The number of large operations is at most
\[
 O((1+L'/h)\log^3 h).
\]
Moving a consecutive input block costs its length divided by
$h$, up to a constant and one partial word at each end, using
two reads, shifts and masks for a destination word. A shared block
is guessed once and sent to two intervals in this way. Combining
all checks, including initialization of the fixed large
tables once per block, gives
\[
 O\big(V^{.6}+s_i h^{B'}+
       (F_i+2W_i+S_i h^{-.04})h^{-1}\log^{B''}h\big)
\]
large operations, where $B',B''$ are independent of $K,A$ and
the accuracies. The constants may depend on them. The tables
of size $2^{h/4}h^{O(1)}$ are fixed gates or fixed initialization
binary coordinates of this verifier. They are never sent in the short global
description. For $S_i\ge V^{.9}$ and $K>B'+2$ the first
two terms are absorbed by $S_i h^{-1-.04}$.

\proofstep{Stage invariant}
Represent the current answer as a sum over descriptions of
length $V^{o(1)}$, with a scalar $2^j$, $|j|\le V^3$, times
a product of disjoint copies of common configurable hardware.
Each block carries $b$ elementary factors and their open pins.
A description supplies a permutation of the $T$ factor labels
and settings of total length $V^{o(1)}$. Its validity, scalar
exponent and configuration have Boolean circuits of size
$V^{o(1)}$. The old tensor network with one term and $b=1$ initializes
the invariant. Ordinary stages have only trivalent tables.
Intermediate stages allow the tagged calls. The number of
blocks and $b$ are powers of two.
For the first use of Proposition~\ref{wr:compress}, corresponding to \cite[pp.~52--53]{ATG},
let a stage of size $e\le Y\le V^{1.1}$ have $b$ elementary
factors per block, $\log b=O((\log h)^2)$. The powers $H,b$
divide $T$ jointly for large $h$. Combining $H$ equal blocks
uses zero lane displacements, $I_s=T/(bH)$ graph blocks,
$s_i=\lceil Y/(I_s H)\rceil\ge bP\ge V^{.9}$, and
$S=Y+O(T)\le V^{1.2}$. The old descriptor just fixes settings
and permutes factors, selecting one entry. With
$D_Y=Yh^{-a}+e$, take
\[
 N=\max(1,\min(\lfloor a\log h\rfloor,\lfloor\log(X_0/e)\rfloor)),
 \qquad z=2048E.
\]
Then $X_*=\Theta(D_Y)$ and $X_*\ge e/2$ while $16e\le z\le32e$,
so $c_z=64$ is sufficient. Here the tables are uniform over
replicas. All configurable settings remain pins of the same
hardware in every lane. Changing a lane's table to hardwire
a setting would remove the uniformity just used.
The work estimate and packet check give the cap
of \cite[(11.3), p.~53]{ATG} in operations on large words,
\[
 L_i\ll (F_i+W_i+S_i h^{-.04})\operatorname{polylog}(h)/h.
\]
Using $\sum_iF_i\le e+V^{o(1)}$ and $\sum_i W_i=O(D_Y)$, we
can choose $L_{\rm tot}=(D_Y/h)\operatorname{polylog}(h)$
bounding their sum. Furthermore $F_i\le4S_i$,
$S_i=S/I_s$, $D_Y\ge Yh^{-a}$ and \eqref{wr:ap:eq:wi} give
$\max L_i/(L_{\rm tot}/I_s)\ll h^{.007}\PL h$. Here we guess
the block reports locally, check their aggregation, guess
and copy the shared blocks and verify the tasks in packed form.
Store the $H$ binary coordinates of each base leg in lane order. Rearrange
only whole $Q$-intervals for the input, leaving any required
low translation to the small task. Shifts and masks cost
$O((F_i+2W_i)/h)$ operations plus bounded work per endpoint.
Use a fixed header layout and pad each input interval to
whole machine words with checked zeros. This adds at most
one word per interval.
The additional $s_i h^{O(1)}$ work and $O(V^{.6})$ initialization
cost are absorbed by $S_i h^{-1-.04}$ since $s_i=S_i/h^K$,
$S_i\ge V^{.9}$ and $K$ is sufficiently large. The large
verifiers share a common program because the base description
is identical and the header changes are computed from local
reports. The global description alone fixes their caps.
Before forming the permutation of the caps check the individual
bounds \eqref{wr:ap:eq:wi}, the total communication bound on
$\sum_i W_i$ and the total cap bound. For any violation set
the configuration to a fixed rejecting one, so the size
estimates hold for every proposed global description.

Here is the factorization governing the descriptor length.
For an old descriptor $\theta$ and common report $\xi$, let
$\mathcal A_i(\theta,\xi)$ consist of the local reports
$\tau_i$ passing block $i$'s checks against $\xi$. The
contribution has the form
\[
 2^{j'(\theta,\xi)}
 \prod_i\left(\sum_{\tau_i\in\mathcal A_i(\theta,\xi)}
      N'_{i,\xi,\tau_i}(\mathrm{pins}_i(\theta))\right).
\]
Indeed every aggregate shared between blocks is tested
against $\xi$, while no equality tensor connects different graph blocks.
The common report costs $O_K(h^{1.1}\log^2 h)$ binary coordinates per
block from the candidates above. Even copying the entire
report to every block uses at most $T^2h^{O(1)}=V^{o(1)}$
binary coordinates. Local reports of length $s_i h^{O(1)}$ stay inside
the verifier. The global description tests only the indicated
format and bounds. It never decides whether the sets of
local reports are nonempty. An empty sum gives zero.

Combining blocks cyclically in decreasing cap order, with
ties broken by index, gives a
common cap. Take $d_b=h$. This divides $I_s$ for large $h$
and dominates the displayed ratio. Then
each new group of $d_b$ blocks uses at most
$\max L_i+d_bL_{\rm tot}/I_s\le2d_bL_{\rm tot}/I_s$.
This follows by bounding all but the first term of its cyclic
list by averages of the preceding rows. Run the $h$ verifiers
of a group in sequence under one combined cap. Reserve an
initial prefix in fixed slot order before the first simulation.
Write all inputs, auxiliary data and fixed tables there, tagging
addresses by the slot. Each slot's input length is fixed by
its base graph, including the prescribed padding. Variable
settings are data at fixed pins. The prefix costs at most
\[
 O\left(\sum_{i\text{ in group}}
       (F_i/h+s_i h^{B'}+V^{.6})\right)
\]
word operations, included in the cap bounds. Append the
simulations in slot order, using the declared caps and a
running counter to check each segment. Prefix each simulated
address by the checked slot counter, outside the control
of the instruction. Reset registers, local clock and program
counter between slots. Require every slot to accept and add
the binary sign coordinates modulo two. Idle rows for terminated slots
and final slack fill the allotted cap. The resets add $O(h)$
transitions per group. A single chronological
trace and the sort on tagged addresses check this entire
list. A fixed order of input equality tensors thus works even if the
segment boundaries vary. Padding each simulation to the
largest separate cap could lose a factor $h$. Round each
nonempty long list to a power of two at a factor less than two.
For $g_0=h-(A+10)\log h$, padding the short lists to the minimum
call length adds at most $T2^{g_0}=e/h^{10}$ word slots.
Enlarging word widths to $\lceil g_0^{1+\kappa}\rceil$
by forced zeros costs a factor $O(h^\kappa)$, giving total
size $D_Yh^\kappa(\log h)^{O(1)}$. No new arithmetic
approximation is made during verification.
For the absolute count record every Boolean incidence and
trace bit, including both words and the address at each
severed call slot. The same size estimate applies since each
slot takes $O(h^{1+\kappa})$ bits and the elementary gates
have bounded incidence. This counts even false traces without
assuming that a severed call has a unique extension.
The common report is appended to the old descriptor, with new
exponent bounded in absolute value by $Sh\le V^3$. Ordering
$I_s\le T$ cap estimates, assembling the settings and permuting
the labels cost $V^{o(1)}$. The block size in elementary factors
increases by $Hh$. The only errors are the two from compression
at exponent $2048E$.
The precise exponent $.006$ in \eqref{wr:ap:eq:wi} is
dispensable. If only $W_i\le S_i h^B$ with fixed $B\ge0$
were available, the same allocation with
$d_b=h^{\lceil B\rceil+2}$ would work because
$\max L_i/(L_{\rm tot}/I_s)\ll h^{B+a}\PL h$.
The number of groups is proportional to $1/d_b$. We use $d_b=h$ for the stated bounds.

\section{Routing on three levels by two comparisons}\label{wr:ap:sec:routing}
\sectionopening{In this section, we route a tagged permutation (that is, realize it by equality tensors along prescribed paths of a layered graph) through three levels using two comparisons supplied by the tree condition.}
The general argument in \cite[Theorem~12.1 and Lemma~13.1,
pp.~54--65]{ATG} uses a test for approximate metric embeddings.
In the one-dimensional step a tree inequality first exchanges
two pairs, then pays for a whole chain by its two ends; we prove
the needed uniform bounds directly.

\subsection{The finite layout and the tree test}
\sectionopening{In this subsection, we fix the staged layout of matched pairs for a parent permutation, together with its slot, size and planning-time bounds.}
A parent has $n=2^g$ words of width $w=\lceil g^{1+\kappa}\rceil$
and volume $R=nw$. Take rational $1<p_0<1+\kappa/2$ and
$t=2^{-W}$ with $W$ large and $Wp_0$ integral.
The fixed layout of \cite[Lemma 9.4, pp.~40--42]{Euclidean} at
subdivision factor $1/t$ gives $N=18(t^{-1}-1)+1$ stages.
Every word follows one matched pair (tile) per stage in a
group with $2^{tg+O_W(1)}$ slots per side; inputs and outputs
within a stage are distinct, and a stage has $\le C_W n$
slots per side. Size and time check: with $d=1/t$,
$D=2^{\lfloor g/(9d)\rfloor}$, block the
lists in lengths $D^9$ and color pairs greedily in $D$ colors,
allowing $4D^8$ uses of one color per endpoint block; at most
$D/4$ colors are forbidden at either end. One entering and one
exiting permutation turn a list of length $m$ into two lists of length
$4D^8\lceil m/D^9\rceil$ for each color. There are $9(d-1)$
splittings, after which the length is $\Theta(D^9)$, with one
central stage; the total slots increase by at most a constant
per split. Explicitly, with $s=9(t^{-1}-1)$
splittings, the successive lengths in a color satisfy
\[
 4m/D\le m'=4D^8\lceil m/D^9\rceil\le8m/D
\]
since $m\ge D^9$ by the iterated lower bound. Thus
$2^{tg}\le m_s\le 16^s2^{tg}$, and $C_W=8^{s+1}$ bounds
the total slots per stage on either side. A splitting
has entering and exiting groups of $\le 4D^9$ slots per
side, completed by empty slots; the central groups have
sizes $m_s$. Equality tensors between consecutive stages use only
the fixed block, color and allocated position within the color;
partial matchings carry no data at unused slots, and each
stage has exactly $n$ occupied matched pairs. Interleaving
the outgoing parts in reverse order realizes the original
permutation between the two exterior lists.

Linear planning time: choose $D^4$ sequences of $Cg$ colors
each such that, for every set of $\le D/4$ colors, fewer than
$D$ sequences meet it in at least half their positions. Independent
choices work, since a binomial tail is $e^{-\Omega(Cg)}$ \cite{Hoeffding} and
$2^D\binom{D^4}{D}e^{-\Omega(CgD)}<1$ for large $C$.
Index a sequence by the two within-block positions modulo $D^2$.
Keep the masks of forbidden colors, updated only on a new
prohibition via occurrence lists by color, in $O(D^4 g)$ work
per block. A free position in a
mask is found by $O(1)$ lookups on chunks of $\le g/2$ binary coordinates.
Charge a scan of all colors, if needed,
to the endpoint whose mask covers at least half the sequence.
Since forbidden masks only grow, every sequence charged at a
block meets the final forbidden mask there in at least half
its positions; there are fewer than $D$ such sequences. Each
index pair occurs at that end $\le D^7$ times, since it
fixes the residue of a position modulo $D^2$ in a block of
$D^9$ positions and the old list is a partial matching.
A full scan costs $O(D)$, so the total work is $O(D^9)$
per block. All choices are made from fixed auxiliary data in a fixed order.
This verifies the part used from the
layout, independently of its application over a finite field.

Probability bound: take $C=64$. A sequence of
length $64g$ has expected number of hits $\le 16g$, and
the exponential moment at $\ln3$ gives
$\Pr[\ge 32g\text{ hits}]\le(\sqrt3/2)^{64g}$,
using $1+(3-1)/4=3/2$. Since $4\ln D\le(4/9)g\ln2$, the
union bound above tends to zero. The lookup tables on chunks
of $\le g/2$ binary coordinates are fixed auxiliary data of size $O(2^{g/2}g)$,
and the occurrence lists have $O(D^4g)$ entries.

\subsection{The two comparisons}
\sectionopening{In this subsection, we build the three-level columns, fixed links and catalyst equality tensors, and introduce the two tree comparisons, starting with \eqref{wr:firsttree} at each occupied tile.}
Use a separate column at every slot on each side of every
stage, with vertices $b$ (center), $b^+,b^-$ and two vertical
edges of length $M$. A matched pair $b\to c$ (a tile)
has one edge of length one between corresponding vertices at
each of the three levels. Different stages are joined at the
center by the fixed relabelings of the layout, which are
local identifications. A slot has a specified address regardless
of occupancy.

Choose structural integers and a density by
\[
  H_1=B_1=64N,\quad M=4(H_1+1),\quad
  \varepsilon_1=1/H_1,\quad 0<\delta<1/(256H_1NC_W).
\]
In each group of $l$ slots on either side install fixed links
of length $\varepsilon_1$ from the output list back to the input
list at each of the three levels, using at all levels the same
bounded union of perfect matchings that meets every pair of
opposite subsets of size $\lceil\delta l\rceil$. A random matching
misses a given pair with probability $\le(1-\delta)^{\delta l}$,
and there are $\le 4^l$ pairs, so
$\lceil(1+\ln4)/\delta^2\rceil$ independent matchings suffice
by a union bound. These fixed links will join the tiles in chains.

Reserve $w$ catalyst equality tensors from $c^+$ to $c^-$ at \emph{every}
output slot, before any tags are specified; their number per
parent is $N_c\le C_W N R$. At an unused slot route
them through the center at cost $2M$ per binary coordinate. At each occupied
tile use
\begin{equation}\label{wr:firsttree}
 d(b,c)+d(c^+,c^-)\le
 \max_{\alpha\in\{+,-\}}
 \{d(b,c^\alpha)+d(c,c^{-\alpha})\}
\end{equation}
for the distances at every modular point, by the
standing tree hypothesis (four-point condition proved
in Section~\ref{wr:ap:tree}). Pair each binary coordinate of data with one catalyst.
An ordinary alternative leaves a signed pair $(b,c^\alpha)$
pending together with one vertical equality tensor of cost $M$; a correction
expanded in coordinates leaves no pending pair, but its selector
still has to travel.

Consider a chain of $H_1$ distinct tiles $b_i\to c_i$
of the same sign $\alpha$, with a fixed link at each level
between $c_i$ and $b_{i+1}$, and a test edge of length one
between the centers $b_1,c_{H_1}$. Allow all vertical and
corresponding tile edges, the fixed joins and the test edge, with
costs $\ell_e\in\{M,1,\varepsilon_1\}$.
For every modular point
\begin{equation}\label{wr:chain}
 \sum_{i=1}^{H_1} d(b_i,c_i^\alpha)
     \le (H_1M+2)\max_e d(e)/\ell_e .
\end{equation}
If the maximum is zero, use connectedness; otherwise normalize
it to $1$. With $p_*=c_1^\alpha$,
$d(c_i^\alpha,p_*)\le(H_1-1)(1+\varepsilon_1)$, and the tree
condition gives
\begin{align*}
 d(b_i,c_i^\alpha)+d(c_i,p_*)
 &\le\max\{d(b_i,p_*)+d(c_i,c_i^\alpha),
             d(b_i,c_i)+d(c_i^\alpha,p_*)\}\\
 &\le d(b_i,p_*)+M ,
\end{align*}
since the second alternative is
$\le1+(H_1-1)(1+1/H_1)=H_1+1-1/H_1<M$.
Summing over $i$, the intermediate differences cost
$\le(H_1-1)\varepsilon_1$ and the remaining difference is
$\le1$ by the test edge. This gives $H_1M+2-1/H_1$, relaxed
to $H_1M+2$ in \eqref{wr:chain} for integrality. With $q=M$,
$q$ times the right side is the maximum over allowed edges $e$
of the cost of $q(H_1M+2)/\ell_e\in\Z$ equality tensors on $e$.
Both comparisons thus have exactly
the finite form required in Section~\ref{wr:ap:sec:dimension},
with vertex sets and lists depending only on the structural
parameters.

\subsection{Forming chains and paying for all equality tensors}
\sectionopening{In this subsection, we group pending pairs into chains of tiles, apply the second comparison along each chain, and bound the total weighted cost of all equality tensors.}
Fix a common large block width $b$ with $q\mid b$ (its order of
choice relative to numerical accuracy is specified below).
Use the first comparison in blocks of $b$ binary coordinates per
tile; route the $<b$ remaining binary coordinates of data per tile directly
and pass the corresponding catalyst coordinates through the center.
This adds $o(R)$ to the cost beyond the full catalyst bound
$2MN_c$, since $nNb/R=Nb/w\to0$ at fixed $b$. The two pending
widths $y_i^\pm$ at a tile are determined by the
histogram of its choices, and $y_i^++y_i^-\le w$.
With $S_1$ the total pending width, the cost so far,
excluding selector codes, is at most
\[
             2MN_c-MS_1+o(R).
\]
In a corrected block the unused vertical binary coordinates only reduce the cost.

Set $d_1=b\lfloor w/(B_1 b)\rfloor\in[w/(2B_1),w/B_1]$ for large
$g$. Split each signed list into consecutive pieces of $d_1$ binary coordinates
and one shorter remainder, giving $\le 2B_1$ layers per sign.
For a given sign and layer in one group greedily choose disjoint
chains of $H_1$ tiles with full pieces. If $2H_1\lceil\delta l\rceil$
such tiles remained at the end, split $2H_1\lceil\delta l\rceil$ of them into $H_1$
sets of $2\lceil\delta l\rceil$ each. Starting with the first
set, by construction of the fixed links $\ge\lceil\delta l\rceil$
reachable outputs give edges to all but $<\lceil\delta l\rceil$
inputs of the next set; this gives a further chain, a
contradiction. Greedy selection is deterministic in
a fixed order, scanning all possible paths once; since lengths
and degrees are fixed, the work is linear in the number
of slots. Distinct chains in a sign and layer have distinct
test-edge endpoints on each side.

Use the second comparison in $b/q$ copies at a time per chain
for $b$ binary coordinates on each of its $H_1$ pairs, and route every leftover
signed binary coordinate at cost $M+1$. Remainders total
$\le2nNd_1\le R/32$, and unchained full pieces total at most
\[
  4B_1\cdot 2H_1 d_1\sum_{\rm groups}\lceil\delta l\rceil
      \le 8H_1NC_W\delta R+o(R)\le R/32+o(R),
\]
since group lengths tend to infinity uniformly and
sum to $\le C_W nN$. The chain comparisons
cost $\le M$ per pending binary coordinate plus $2d_1$ per chain, an
extra $\le2NR/H_1=R/32$; the $MS_1$ terms cancel.
There are $\le nNw/(H_1d_1)\le2nN$ test edges. Among the
moving links only these test edges and the three corresponding
links at each occupied tile can carry a positive width. On each
of those three physical links concatenate the payload and selector
intervals of all occurrences in the same fixed order at both ends
(histogram lengths suffice for the offsets), padding only once
after concatenation; keep test edges separate by sign and layer.
A final partial child word for each such link costs in all
$\le5N t^{p_0}R\le R$ for large $W$, since $p_0>1$ and $N=O(1/t)$.
The fixed links are already paid at their positive distance and
require no recursive call; when fixed in the construction, their two
positions are known in advance.

Transmit the ordered symbols of each comparison over a fixed
spanning tree in its allowed links: for \eqref{wr:firsttree}
the center link and the two vertical legs, for \eqref{wr:chain}
the connected graph specified there. Include an escape symbol
for each correction kind and the index in its signed expansion:
a fixed distinguishable prefix for each of the three classes,
then the fixed-length index in that class, distinguishing
repeated occurrences. Check the histogram at every participating
vertex and force every unused binary coordinate to zero. Then the histogram
determines the total code length, and agreement on all edges
of the tree fixes the same ordered sequence at every site.
One may use two trees of lengths
\[
 L_1=2M+1,\qquad L_2=H_1(4M+1)+(H_1-1)/H_1 ,
\]
the second using all vertical edges, the center links
within tiles and the intervening center joins; in the
ordered lists for parallel fixed joins choose the first
available copy. Pay $\le\gamma b$ binary coordinates per ordinary
block, $\gamma=1/(4N(L_1+L_2))$, using copy rates
$\le\gamma/2$ and $b\ge 6/\gamma$ with $q\mid b$;
this covers prefix and rounding. Over $\le NR/b$ blocks
per step the total is $\le R/4$.
For each of the two templates the coordinate expansion
bound of Section~\ref{wr:ap:sec:dimension} allows
$A_*=J+7$ binary coordinates per corrected binary coordinate, where
$J=H_1(H_1M+2)$: in the first template the demand entry
count has logarithm $4$ and there are $2$ supply equality tensors; in
the second these bounds are $2H_1q$ and $qJ$, and $b$ input
binary coordinates on each pending pair use $b/q$ copies. Thus $7$ and
$qJ+4$ work as the respective coordinate constants, and the
prefix fits $A_* b$.
For $m$ parents in each of $r$ cells put $U=rmR$.
At each step and for each of the two correction classes
limit corrected width to $\eta U$,
$\eta=1/(4 A_*(L_1+L_2))$; the total code cost for
corrections is then $\le U/2$.

The ceiling error in the unchained pieces is
$\le4096 H_1 N C_W 2^{-tg}R$ per parent, since group sizes
are $\ge D^9>2^{tg-9}$. The other errors per unit of
parent volume are $Nb/w$, three contributions of $1/32$
and $\le1$ for padding. With the two code costs the
total weighted length is at most
\begin{equation}\label{wr:wireallow}
  2Mrm N_c+(59/32+o(1))U .
\end{equation}
This allows all pending pieces to have the
same sign. The cost of a code and the number of paths
are used separately.

All widths in this proof have a structural
bound, even when an isolated tile is corrected at every block.
By \eqref{wr:chain}, in the second comparison each binary coordinate in a
chain requires $\le J=H_1(H_1M+2)$ equality tensors of a given type.
Let $A_*\ge1$ bound the code coordinates per binary coordinate of a block for either
comparison, including corrections; by the bound on coordinate
expansions in Section~\ref{wr:ap:sec:dimension}, $A_*$ can be
chosen before precision. (The coordinate bound called $M$ there
is chosen separately for each template, larger than its output
dimension logarithm plus two, and is unrelated to the
vertical length $M$.) A safe width per moving link is $Lw$ with
\[
      L=(10+4B_1)(J+A_*+10),
\]
since $\le4B_1$ chain occurrences touch a tile, the
first comparison and direct routes use bounded widths,
and a test edge is attached to its own sign and layer.
Coincident logical intervals have separate slots in the
concatenated physical buffer. This gives bounded
incidence and $O(w)$ binary coordinates of buffers per site, uniformly in
precision. There are $D_0=2$ rounds of comparison.

\subsection{Precision and the two classes of terms}
\sectionopening{In this subsection, we fix the order of the accuracy parameters and the block width, and split the routed contraction into high-error, low-error and retained terms indexed by cell summaries.}
There are $r\le T$ cells with $m\ge1$ parent calls in each,
$U=rmR$ between $V^{.9}$ and $V^2$,
$(\log h)^2\le g\le h$. Address and histogram entries cost
$O_c(rmn(g+\log g))=o(U)$ binary coordinates at each fixed accuracy
parameter $c$. Fix the addresses and the exterior data and
catalyst ends of the entry being estimated. There are at most
$NU$ occupied data coordinates over all stages. Record four
end bits per coordinate, two for the data and two for its
catalyst, allowing independent values at each removed equality.
Fixed relabelings and direct routes of unused catalysts have
at most one completion.

Before the second comparison record also the ordered indices
of the first comparison, including repeated occurrences.
This takes at most $A_*NU$ bits, using $A_*b$ bits per block
with zero padding. The histograms, signed lists and greedy
chains are now determined. Record both ends of the two possible
supply equalities per data coordinate, at most $4NU$ more bits,
without identifying the ends of a pending pair. All remaining
entries are fixed and have modulus at most one after removal
of the scalar. Thus before either comparison the absolute
sum of integer weights is at most $2^{(8+A_*)NU}$.
The selected multiplicities sum to at most $NU$ in each
comparison since a pending coordinate occurs in at most one
chain in its layer. These estimates precede any restriction
to the new histograms.
Set the correction weight $q_i\in\{1,q\}$ to the number of
binary coordinates on each pending pair in one copy of the substitution
pattern, so one corrected block has
weight $b$ at either stage; each of its two possible correction
types costs $\le A_*b$ binary coordinates per edge of its tree, and
each binary coordinate costs bounded weighted length. Use the cutoff $\eta U$.
In the calculation of \cite[Lemma~9.2, p.~37]{ATG}
take $c$ integral and use the level $z=(c+1)U$. First fix a constant $B\ge c+1$
such that $BU$ bounds both the sum of the selected
multiplicities and the binary logarithm of the freed path
count (the parameter $b$ of that calculation,
distinct from the substitution width); then
choose the low and high accuracy rates, in this order, and then the
common block width. Errors sum to
a high multiple of $2^{cU}$ and a low contribution
$\le D_0 2^{-(c+1)U}\le2^{-cU}$; the retained exponents are
$O_c(U)$. Fix by cell the exponent changes, both correction
counts by step, all needed weighted length totals and the
enabled counts: finitely many quantities of $O(h)$ binary coordinates,
since $U\le V^2$. All later global tests use only these totals,
and the still free address and histogram choices
separate as a product over cells. This accounts for the
descriptor $\zeta$ in \cite[(13.1), pp.~57--58, 62]{ATG}.

\subsection{Cut accounting before summing paths}
\sectionopening{In this subsection, we write the routed contraction as \eqref{wr:ap:eq:cell} and separate the terms of small weighted length, whose cut ranks are bounded, from the remaining terms.}
Contraction of the parent and catalyst identities
has the form
\begin{equation}\label{wr:ap:eq:cell}
 (\operatorname{Tag}(g,w)\otimes I_c)^{\otimes rm}
 =G+L+\sum_\zeta 2^{a(\zeta)}\bigotimes_{i=1}^r D_i(\zeta).
\end{equation}
Here the tag address assignment is fixed inside each path, with
its external binary coordinates fixed to those values, and invalid permutations
are excluded; $D_i$ sums the integral contractions at cell $i$,
$I_c$ is the product of $N_c$ two-index equality tensors per
parent, $\zeta$ runs over simultaneous summaries, and
$G,L$ are the errors just obtained. Inside
each cell include the indicator that the local path has
exactly the proposed summary; for each retained path
one tuple of summaries survives. A tuple can pass the
aggregate format checks even if no local path realizes it;
use zero values on its unused fields. No validity circuit
tests existence of a realizing path.

Put $K_0=2MrmN_c$. By \eqref{wr:wireallow} the total weighted
length is $<K_0+2U$ eventually. Include in the summary
of each cell $v$ its weighted length $B(v)$ between different
levels. There are two cases.

If $\sum_v B(v)<K_0-U$, keep that
term apart for the rank argument in
Section~\ref{wr:ap:sec:end}. Here we use the tensor before
replacing moving links by compacted calls. For fixed addresses
and histograms the layout and its control settings are determined
without specifying any payload bits. At any one of its cells we can
expand just the parent addresses and the histograms, at cost
$O_c(mn(g+\log g))=o(mR)$ binary coordinates, the subscript allowing
a constant depending on the fixed template sizes at the
chosen accuracy. For a fixed such path let $a_-,a_+$
count the binary coordinates on the two cuts between successive levels;
then $a_-+a_+\le B(v)/M$, and expanding the crossing binary coordinates gives
ranks $\le2^{a_-},2^{a_+}$ on the respective cuts.
The address indicators are at the center, and the ordered
symbols within the histograms travel on the charged code
equality tensors, so there is no common uncharged choice
of symbols. Only the cells at a selected
position are expanded before bounding the exterior rank.

Otherwise the total length remaining for the moving
links on the same level is $\le3U$, all these links (including
test edges) having length one. Set
$g'=\lfloor tg\rfloor-b_0$, $w'=w(g')$. At fixed $b_0$,
$w'/w\to t^{1+\kappa}$, so
$t^{1+\kappa}/2\le w'/w\le t^{p_0}$ eventually
(note the factor $1/2$ outside the power in the lower bound).
Hence the last partly filled word per link is covered by the
padding in \eqref{wr:wireallow}, and the number of slots per
original word is bounded. Batch $\le2^{g'-1}$ transports into
each child of $2^{g'}$ words: if a combined list has $s_0$ candidate
slots and $a_0$ active words, install exactly
$\lceil s_0/2^{g'-1}\rceil$ children and enable
$\lceil a_0/2^{g'-1}\rceil$. The complete batches cost
$\le6U$ enabled capacity; all rounded
remainders are bounded by $U/2$ below, and we use the looser cap $9U$.
The sparse matching check from Section~\ref{wr:ap:tag}
applies separately on the source and destination lists, with
unique deterministic choices, fixed unused slots and disabled
flags; count checks remain part of the trivalent
contraction even after the calls are cut out. Before compaction
reject a shared description outside any numerical window or
with retained enabled volume $>9U$, and check its counts
against the actual flags as a separate condition; every
rejected description has no compatible retained exact path.
Keep the tests for identity addresses and zero payloads of
disabled calls outside the replaced tensors. Each padded parent
uses a full charged construction even on the canonical zero
payload, and $rmR$ counts all those slots. Thus even when
cutting the calls one never needs capacity to route an inadmissible
report.

For the additional control operations, the crucial size
bound from \cite[pp.~61--64]{ATG} is
$O_c(n\operatorname{polylog}g)$ entries of $O(g)$ binary coordinates per
parent. Each substitution releases a bundle whose length
is known from its histogram, irrespective of the order of
choices; maintain its start and end offsets on both sides
of a demand. Since steps and incidence are bounded, only
bounded lists of offsets, lengths and new addresses are
needed per point. The local data circuits act on individual
binary coordinates in the resulting blocks; the control calculation,
including planning the linear size compactions, need not
enumerate those binary coordinates. A trace of the auxiliary coordinates with ordered timestamps
and fixed initialization gives the stated number of entries.

Implementation of those operations, including the case in which the subsequent
calls are cut out of the network: give every occurrence of a
pair its own pending list, even when its endpoints coincide
with another pair's; the two ends have the same order of
lengths. Withdraw an initial interval
at a substitution. For a supply role $e$ let $r_{ae}$ be
the number of binary coordinates of role $e$ in term $a$ and $h_a$
the number of occurrences of $a$; append a single interval of length
$\sum_a h_a r_{ae}$, in which the block for the $j$th symbol of
an ordered choice $(a_i)_i$ starts at
$\sum_{i<j}r_{a_i e}$. Both ends read the same ordered choices,
hence use the same offsets. The planner (the control calculation above) requires only one interval
per local role per step. The complete physical
layout has bounded lists of role buffers of $O(w)$ binary coordinates per
site, independent of precision since
$\le\lfloor w/b\rfloor$ blocks of structural width $O(b)$
are used at one occurrence.

The planner handles only counts, lengths and descriptors and
never scans the ordered comparison symbols. At a site,
guess the raw buffers and the incident words, with zero checks
on spare positions. Recover the symbols of each ordered stream by reading the
two binary class coordinates and then the prescribed number of binary index coordinates;
reject invalid codes, count each symbol, enforce the histogram
and final boundary, and compute offsets by running sums.
Unroll this recovery one raw binary coordinate at a time: at fixed accuracy
the set of symbols and the length of an individual code are bounded,
so a finite state for the current code and $O_c(1)$ counters
of $O(\log g)$ binary coordinates suffice, using $O_c(w\log g)$ local gates
before sorting (arranging entries in increasing order of a key). The resulting states, symbol entries and offsets
are forced by the raw binary coordinates even when child calls are cut; only
the raw buffers are charged as free choices. Place a scalar sign
at one specified participating vertex only. Use prefix sums and entries
tagged by role and local offset to concatenate, permute and
split fields. For example, to test an equality after a variable
reordering, sort the two lists at that same vertex together,
check the
two entries of each used offset and their values, and
require the inactive binary coordinates to be zero. Each local entry has
$O_c(\log g)$ binary coordinates; the binary sorting circuit and scans use
$O_c(w\log^3 g)$ gates per site. A local table of fixed size
(possibly depending on the accuracy) can be evaluated by testing
every allowed entry separately, then checking acceptance and
outputting a sign. All binary coordinates at its gates are determined by
the buffer and control coordinates, so they require no additional
path count. Fix the topology by allocating the maximum number
of endpoint slots at a list position for each stage, group,
sign and piece layer; this costs $O(2^{tg})$ slots
per group, since the links of one type form a matching.
The moving partner is specified by a tag (reserving a slot
for every potential pair would exceed the bound), and
$w'/w$ bounds the slots per endpoint by a structural constant.
Combine the groups greedily to capacity $C2^{tg}$, with $C$
chosen before $b_0$ so that every individual group fits in half.
Allocate a physical child for every possible batch in the
combined list; the ratio between the candidate slots of a
batch and the child length is bounded in terms of $C,b_0$.
Give both ends of each active transport the same identifier,
and choose its batch as $\lfloor\mathrm{rank}/2^{g'-1}\rfloor$, with
the rank in the ordered active identifiers starting at $0$; this
common choice must precede independent
compaction. Within a combined list, compact the two sides of
that batch separately, assign the tags by the original
identifiers and complete the remaining tags increasingly on
zero words. A scan of possible source slots provides the
ordered ranks in linear time. Send each batch number to the
fixed entry for its partner by the matching already computed.

In detail, for source and destination positions $s_j,t_j$ of
a transport put $a_{t_j}=s_j$, and assign the complementary
addresses increasingly. Set every unused source and destination
word to zero, and require zero padding also in a partial word.
Substitution into $\operatorname{Tag}$ leaves exactly
$\prod_j\ind_{y_{t_j}=x_{s_j}}$, including for an empty batch.
Mask all nonselected outputs and both ends of unused joins
to zero; an unused slot's catalyst retains its isolated
equality path. Give absent substitutions fixed zero histogram
fields. Occupancy flags come from the ordered assignment,
independently of the payload values. Hence none of these
extensions gives an extra count. The linear-size switches
can duplicate a binary coordinate along the bounded list of candidate
edges, mask each copy, and take the Boolean OR at the
destination; the reverse uses the same selected edges.

Explicit constants: $A_1=\lceil2Lt^{-1-\kappa}\rceil+1$,
$P_1=3+4B_1$, $F_1=A_1P_1NC_W$. Then $\le F_1 n$ candidate
word slots per parent on each side suffice, since the three
tile links and $4B_1$ test-edge types are matchings, and each group
has length $\le16^{s+1}2^{tg}$. Keep a single type per
initial list, and use $C=2A_1 16^{s+1}$ before merging the
lists, admitting different types in a combined list; mixing
different levels here is allowed only in the retained case,
after the rank decision. By greedy filling past half capacity
(except for a final list), $<(2F_1+1)n/2^{tg}$ combined lists
suffice. Take $b_0=\lceil\log(2F_1+1)\rceil+1$. Then last batches
cost $\le U/2$ extra, since each nonempty combined list loses
$<2^{g'}w'\le 2^{tg-b_0}w$ to the ceiling and
$(2F_1+1)2^{-b_0}\le1/2$. Thus the enabled capacity is
$\le(13/2)U$ and the installed child volume is
$\le(2F_1+1/2)mR$ per cell. The deterministic network may
use the larger bound on the number of candidates for
routing into a child. A combined list has
$\le2^{b_0+2}C+1$ candidate batches,
so replicating the bounded-degree compaction switches for the
batches has structural linear cost; this installation is fixed
before knowing the active slots. A disabled child has identity
tags and zero payload. The prescribed number of enabled calls is
compared with the sum of flags by a circuit outside all child calls.

For control, initialize an addressed marker array checking
that the parent tags are a permutation, using the fixed incidence
lists and scans of the bounded chains; since the
bounds on degree and radius are independent of $g$, $O(1)$
visits per point suffice for each step. Each
address takes $O(g)$ binary coordinates, histogram and offset fields
$O_c(\log g)$ binary coordinates each, and all local thresholds are tested
with fixed integers. The fixed-denominator lengths
and the sum of $O(n)$ contributions of polynomial size in $g$
fit $O(g)$ binary coordinates per parent. Table lookup for fixed-size
arithmetic on $O(\log g)$ binary coordinates uses polynomially many words
of auxiliary data; operations such as multiplication on the longer
words, if needed, reduce to $O(1)$ table reads
on pairs of $\le g/3$ binary coordinates, shifts and additions.
The cell counts of $O(h)$ binary coordinates are added separately; the extra
$O(h)$ gates per parent and per child are negligible, since
$h2^{-tg}\to0$ for $g\ge(\log h)^2$ for first children, and
for delayed calls below $h2^{-l}\PL g=o(1)$ uniformly since
$l\gg g^{1-d}$ with $d<1/10$. This gives
$O_c(n\PL g)$ control entries per parent, auxiliary data included.
For the planning calculation include the fixed input
writes and ordered trailing reads of Appendix~\ref{wr:ap:tag}.
Index the output array by the possible occurrences and slots,
with fields for offsets and lengths on both sides, selected
switches, tags, occupancy flags, batch identifiers and counts.
Rows for unused data are canonical, including the identity
addresses for disabled calls, and all fields supplied to physical
gates are checked read values. Since the incidence lists have
bounded length per point and each slot has $O(1)$ potential
batch numbers, even reserving every entry in advance
adds $\le O_c(n\PL g)$ entries of $O(g)$ binary coordinates per parent.
The cell totals are formed by adding the checked counts
separately on the longer words. The trace is checked as in
Appendix~\ref{wr:ap:tag}, delaying only the calls used for its
sorting; the word switches that use its outputs are already
counted by their installed capacities.

Take a later address
length $l\asymp g^{1-d}$ with
$0<d<\min(1/10,\kappa/(21+\kappa))$ rational, using $C_0=18$
for sorting, and $b'=2^{\lfloor d(C_0+2)\log g\rfloor}$. A pack
of $b'$ entries of $O(g)$ binary coordinates fits into $w(l)$ since
$1+d(C_0+2)<(1+\kappa)(1-d)$. As in
\cite[pp.~63--65]{ATG}, use stable passes from
the least significant digit, in groups of $\lfloor l/3\rfloor$
binary coordinates, breaking ties by the input position for the current pass.
Use one joint trace per parent, padded to $\ge2^g$
entries and to a multiple of $2^{l-1}$ before each
pass. Sort blocks of $2^{l-1}$ slots with dummies last, round each
equal-digit run to whole packs by inserting dummies, and
use the same enlarged length
\[
 2^{l-1}+b'(2^{\lfloor l/3\rfloor}+1)<2^l
\]
for every block, filling surplus slots with dummies. This
bounds all rounding losses, including a possible last dummy
run, and is a multiple of $b'$ for large $l$. Gap and padding
conventions: with $B=2^{l-1}$, sort $B$
slots in a call of size $2^l$, appending $B$ additional
placeholders distinguished by a last-place flag, then discard the
placeholders. In the reverse call assign slot $0$ address $0$
and each subsequent slot the previous address plus one,
rounded up to a multiple of $b'$ exactly at a change of run
(including the change to the dummy run); these increasing
addresses are below the displayed length. Set the remaining
$2^l-B$ slots on this side of the reverse call to fixed
dummy words with strictly increasing addresses; bijectivity
forces these addresses to be the complement, fixing all gaps
and the unused tail. Keep only the displayed length.

Each nonempty pack contains real entries of just one digit,
followed by its dummy suffix. A lifted permutation moves whole
packs, preserving this property. Sort packs by the empty flag,
the digit of the first real
entry ($0$ for an empty pack), and the current input pack
position; outer placeholders have a separate last-place flag.
These extra $O(g)$ binary coordinates fit since $b'g+g=o(w(l))$. Remove
additional sorting placeholders after each lifted sort. For the
next pass compute stable indices afresh from the current order,
and within the lift for one pass retain these indices at
every level. Ignoring dummy entries, this preserves
the order within each digit, so by induction the order on all
processed digits is lexicographic. A final scan
keeps the last real entry across any dummies for the test
of the auxiliary coordinates. The address and boundary scans cost $O_c(g)$ gates per
slot per pass by addition and masking. Padding multiplies length per pass by
$1+O(b'2^{-2l/3})$ plus $O(2^l)$ slots, negligible over
$O(g/l)$ passes from an initial list padded to $\ge2^g$.
For $L=O_c(n\operatorname{polylog}g)$ entries the lifted sort
on packs uses $O((L/b')(1+\log L/l)^{C_0})=O(Lg^{-2d})$
bottom slots. Including block operations, all delayed calls
per parent have volume
\[
 O_c(n\operatorname{polylog}g\,(g/l)l^{1+\kappa})
   =O_c(Rg^{-d\kappa}\operatorname{polylog}g)=o(R).
\]
With exact calls, the access check on the auxiliary coordinates and the order
conditions make every auxiliary choice unique; with the calls
cut, a spurious trace may pass. Charge every binary coordinate of those
traces and of the control and delayed sorting circuits to
$o(mR)$ per cell. The wider deterministic circuits are fixed
by the structural buffers and control coordinates, rejecting out of
range addresses: the freely chosen wide binary coordinates are
only these buffers, the bounded selector fields and the word
boundaries, including the severed ends, and all remaining choices
are in the small control traces. For fixed choices every gate of
the wide check has $\le1$ extension, by evaluation in
circuit order. Thus $\le2^{B_0mR}$ paths remain, with
$B_0$ independent of $c$, for all $h\ge h_0(c)$; this
independence is essential in the next step.

\proofstep{Uniform accounting of severed ends}
With $d$ fixed as above, the total volume of the delayed
calls per parent and the cost of all control traces
are $\le\eta_h(c)R$ with $\eta_h(c)\to0$ at
each fixed $c$. Indeed $O(g/l)$ digit passes multiply
the rounding and padding errors by at most that factor,
and
\[
 (g/l)b'2^{-2l/3}+(g/l)2^{l-g}=o(1).
\]
The length of an entry of the trace is $O_c(g)$, including a position
field for stable ties in all passes. The bounds on packs and
on the lifted sorter apply also to the masks and address
tests, which are linear in the word length up to powers
of $\log g$. The ordinary scans over all passes use
$O_c(ng^{1+d}\PL g)$ operations. After division by $R$ the power
of $g$ is at most $d-\kappa\le-d\kappa$.
Hence the ratios to $R$ are
$\le C_c(\log g)^{A_0}$, with $A_0$ fixed and $C_c$ depending on $c$, times
\[
  g^{-\kappa}+g^{-d\kappa}
       +h\big(2^{-tg}+2^{-\Omega(g^{1-d})}\big),
\]
which tend uniformly to zero for $(\log h)^2\le g\le h$
since $2(1-d)>1$. Include every binary coordinate of these traces,
even those of a false accepting trace after cutting calls.
For a numerical bound choose a structural integer $k_0$
allowing $k_0$ raw buffers of $Lw$ binary coordinates per
column, covering the two ends of the substitution fields,
the selector fields, exterior and catalyst ends, and each
separate role, sign and slot layer; $k_0$ is fixed
by the finite incidence lists and the structural width bound,
before choosing an accuracy. With $\le2NC_W n$
columns per parent, the buffers cost
$\le2NC_W k_0 L R$ freely assigned binary coordinates. A first child of height
$g'$ has two payloads and tags costing $\le3\cdot 2^{g'}w'$
since $g'\le w'$, so the installed first children in a cell
cost $\le3B_{\rm first}mR$, with
$B_{\rm first}=2F_1+1$ by the installed bound above.
Parent addresses cost $ng$ binary coordinates per parent and histograms
$O_c(n\log g)$ binary coordinates; together with the remaining controls
and all delayed traces this is $o_c(R)$. Once these arrays
are fixed every wide check has $\le1$ extension, even
if the proposed trace is false. Indeed, record both ends of
each raw field, including selectors before decoding, both
payloads and the tag of each severed call, and every control
and delayed trace. Unused positions are zero. With these bits
prescribed the directed checks force all other values or reject.
Distinct occurrences have distinct indices and the sign enters
once. This encodes nonzero paths before scalar multiplication.
Hence any fixed integer
\[
 B_0>2NC_W k_0 L+3B_{\rm first}+2
\]
works for all sufficiently large $h$ at the chosen accuracy;
in particular the accuracy can be chosen after $B_0$.

\section{From the contraction bounds to the matrix contradiction}\label{wr:ap:sec:end}
\sectionopening{In this section, we combine the compression and routing bounds to obtain acceleration and complete the proposed proof that a strict quartet exists (Theorem~\ref{wr:quartetexists}).}

\subsection{Descent and the uniform saving}
\sectionopening{In this subsection, we iterate the routing bounds over descending heights to obtain a uniform saving, proving the acceleration statement of Proposition~\ref{wr:accelerate} under the tree assumption.}
To the preceding checks apply the dimensions and estimates
of \cite[Lemma 14.1, pp.~65--68 and proof of Theorem 9.1,
pp.~68--69]{ATG}. For a desired size
exponent $\varepsilon>0$ take rational
$0<\kappa<\min(a/10,\varepsilon/8)$, $K$ sufficiently large and $A$ fixed.
At a stage of size $e\le Y\le TV$ set $D_Y=Yh^{-a}+e$.
Since $t$ in the preceding section can be arbitrarily small,
impose $13/\log(1/t)<\kappa$. Define
\[
 g_{i+1}=\lfloor tg_i\rfloor-b_0,\qquad
 R_i=2^{g_i}w(g_i),\qquad W_i=2^{13i}\lceil D_Yh^{2\kappa}\rceil .
\]
Stop when $g_J<(\log h)^2$. Then $J\le1+\log h/\log(1/t)$,
$e\le W_i=O(D_Yh^{3\kappa})$ and
$TR_i\le TR_0=o(e)$. Delayed calls can go to the first height
$\le g_i^{1-d}$, or to $\lfloor g_i^{1-d}\rfloor$ if
this is already below the last height. In the latter case
evaluate the call by the exact terminal sort, outside the active
lists. Include its volume in the delayed volume of the issuing
layer. Its height is below $(\log h)^2$, so the extra factor is
polylogarithmic in $h$. Since $g_{i+1}/g_i\to t$
uniformly on the active layers, this choice meets
the range $[tg_i^{1-d}/2,2g_i^{1-d}/t]$ of \cite[Lemma~13.1, p.~57]{ATG}.

Write $B_{\rm first}=2F_1+1$ and
$C_{\rm phys}=2B_{\rm first}+4$, both structural. In the
following induction $C=C_{\rm phys}$, independently
of the constant in the capacity of a combined list.
The inductive hypothesis is: enabled volume $\le W_i/16$,
and total installed capacity $\le CW_i$ evenly distributed
over blocks. Initially the stage bound of Section~\ref{wr:ap:tag}
is $o(W_0)$. Prescribe the enabled counts for each due height
in each block. Merge a fixed power of two $d_b\ge16C$ blocks
per cell, assigning the old blocks cyclically in decreasing
order of currently due volume, ties broken by index;
future calls stay in their original blocks until due. For $r$
cells the volume due in a cell is
$\le W_i/(16r)+CW_i/(rd_b)\le W_i/(8r)$. With
$m=\lceil W_i/(rR_i)\rceil$ parents per cell,
\[
 W_i\le U_i=rmR_i\le2W_i,\qquad V^{.9}\le U_i\le V^2
\]
eventually, and $\le m/8$ parents are needed in a cell.
Compaction with canonical inactive slots, identity tags and
zero unused words meets the hypotheses just checked. Move
both lists of payloads and all tags by the same matching,
and test the disabled candidate pins outside the calls. Each
cell has $\le Cm$ candidate slots due at this height;
the deterministic matching takes $O_C(m)$ word operations,
and its input flags have fixed writes. Include $O_C(m)$ ordered
trailing reads binding the matching to the compaction
switches, and test acceptance outside the calls. Ordinary
reordering of the trace costs $m h^{O(1)}=o(mR_i)$ gates uniformly since
$g_i\ge(\log h)^2$; switches routing tags and payloads
use $O(W_i)$ gates. New first children have installed
volume $\le2B_{\rm first} W_i$, and all delayed calls,
including every previous layer, have volume at most
\[
 2\sum_{j\le i}W_j\le(16384/8191)W_i<3W_i,
\]
even if every delayed call is taken as
active and pending. First children contribute
$\le9U_i\le18 W_i$ to enabled volume, so the new
total is $\le21W_i<512W_i=W_{i+1}/16$.
For the physical bound, delayed calls are installed at
equal capacity per parent and previous equal-capacity
blocks are merged in equal numbers, so each resulting block
has the same list of installed counts for each due date.
Before routing check the shared counts against the sums
of the local flags, keeping these tests outside
the calls even when all call legs are free; the descriptor
has no separate flag for each installed slot.
This proves the induction without
allowing $C$ to depend on itself.

Each cell has $E/r$ original rails on the line. Arrange cells
in rows of power-of-two length $q\asymp W_i/E$ with
$(q-1)E/r\ge mN_c$: take $C_N=NC_W$ and
$q=2^{\lceil\log(1+2C_N W_i/E)\rceil}$; this works since
$N_c\le C_NR_i$, $rmR_i\le2W_i$ and $W_i\ge E$, and
$q\le(2+4C_N)W_i/E$. Orders divide exactly since the cumulative
number of factors per block is $\le2^{O((\log h)^2)}$
after $O(\log h)$ mergers by polynomial factors, and
$T=2^{(\log h)^4}$. Each auxiliary pair in a cell is inserted
in series on a distinct rail of another cell in its row
(different cells may use the same rail); order its events by
position, keeping the two pins of its original cell independent.
Before substitution the identity pairs pass along the
two exterior indices, separately up to the old cell.

For every retained substitution merge the $q$ cells of one
row into a single block before proceeding. All splices are
internal to this block, with no connections between
rows once the common descriptor is fixed; thus the
product over blocks is preserved, the number of old
blocks in each new one being multiplied by $d_b q$. Add the enabled
counts within each row, including the previously delayed
calls. Physical capacities agree for all rows, since
the number of cells and the installed capacity per cell are
fixed; disabled slots have the prescribed inactive values.
Choose the first $mN_c$ eligible rails by local cell and
pin order. When whole blocks are relabelled, compose the
old label permutation and reorder its setting vectors
accordingly. Each block always has $b$ full $P$-pin ports and
a prescribed list of other configuration pins; all slots and
attachments use local indices. Only the shared counts affect
the rearrangement; local activation flags enter the old
hardware, its count tests and the compaction circuits.

\proofstep{One selected position}
Fix a descriptor $\zeta$ in the low rank case, so the
interlevel total of each cell is specified. Arrange every
row with its $q$ centers in the same order, spaced three
units apart, with the auxiliary endpoints one unit either
side; all other operations on a cell, including the old
connections internal to its block, are at its center (this
placement serves only to compute a matrix rank).
Number the cells by row and position $k$. Some $k$ satisfies
\[
 \sum_{v\text{ at position }k} B(v)\le
          2M(r/q)mN_c-U_i/q ,
\]
where $U_i$ is the entire layer volume and the sum
uses the cell totals for that layer. At this position in each
row expand only the parent addresses and histograms. The
ordered symbols remain on the code edges and are summed
inside the contraction. All other cells lie
wholly on one side of either nearby cut and remain summed
as single local tensors, since \eqref{wr:ap:eq:cell} factors
over cells. There are at most
\[
 2^{O_c((r/q)mn(g_i+\log g_i))}=2^{o(U_i/q)}
\]
address and histogram tuples. For each tuple choose
the cheaper of the two cuts, immediately to the left or to
the right of the selected centers, inside the interval of
auxiliary endpoints. By the sum of the two counts,
$\le(r/q)mN_c-U_i/(2Mq)$ binary coordinates of the cell tensors cross it,
and exactly $E-(r/q)mN_c$ other rail connections cross the
cut: on each rail the inserted pairs form disjoint
ordered gaps, the original factor lying at one point with
separate pins; at this position there are $mN_c$ such gaps
on distinct rails per row; all other rails have a single
connecting segment through the cut; and a gap crosses both
candidate cuts and costs no separate rail equality tensor there.

Expanding crossing binary coordinates bounds the exterior matrix
rank by $2^{E-U_i/(2Mq)}$ for this tuple; different tuples
may use different cuts, since the two exterior index sets
are fixed. Summing the ranks gives, eventually,
\begin{equation}\label{wr:ap:eq:cellgain}
 2\log\rank\le 2E-U_i/(2Mq)\le 2E-\delta_{\rm rank} E,\qquad
 \delta_{\rm rank}=\frac1{2M(2+4C_N)} .
\end{equation}
The second inequality uses $U_i\ge W_i$ and the upper
bound on $q$. Expanding all cells at once would cost
$o(U_i)$, which need not be $o(E)$; here we spend only $o(U_i/q)$
before using the saving. This proves a one-dimensional
version of the estimate in \cite[pp.~66--67, Fig.~3]{ATG}
with ordinary matrix ranks.

Numerical errors: before replacing the parents, the
number of assignments after cutting pending calls and catalyst
identities is $\le2^{C_1W_i}$ uniformly in precision.
Initially there are $o(W_0)$ binary coordinates of incidences; compaction,
splicing and the preceding bound with $B_0$ add $O(W_j)$
binary coordinates at each earlier layer $j$, and the current
compaction and catalyst splicing cost $O(W_i)$. Their
geometric sum plus $V^{o(1)}$ descriptor binary coordinates is
$\le C_1W_i$, since each layer has $\le T$ cell entries of
$O(h)$ extra binary coordinates apiece, together with the permutations,
mergers, settings and exponent increments of
\cite[pp.~67--69]{ATG}; individual enable flags and rail binary coordinates
stay in the circuit. Thus descriptor length, settings and
validity circuits have size $V^{o(1)}$. In composing these
circuits retain the old setting equality tensors and append the checks
of the new summaries and the permutation of the $T$ labels.
Even a factor $T^{O(1)}$ per layer over $O(\log h)$ layers
is $V^{o(1)}$, since $\log T=(\log h)^4$.
To obtain $C_1$ independently of the accuracy, let $A_1'$
be a structural bound (it exists by the installed
bounds) on the log count per unit $W_i$ for compaction and
splicing. Cut all current and delayed calls and all catalyst
identities first; rejoining endpoints only imposes equations
on those settings. Include also the two ends of each of the
$E$ rails if exposed, at most $2E\le2W_i$ bits, enlarging
$A_1'$ accordingly. Include all old scalar choices once, through
their descriptions. The log count at height $i$ before
substitution is at most
\[
 o(W_0)+V^{o(1)}+
      A_1'\sum_{j\le i}W_j+2B_0\sum_{j<i}W_j .
\]
In particular the second step costs $\le A_1'W_1+
(A_1'+2B_0)W_0+o(W_1)$. Any integer
$C_1>2+(8192A_1'+2B_0)/8191$ is admissible; here $B_0$ was
chosen before the error precision, the threshold on
$h$ being allowed to depend on that precision.
Take the integer $c=C_{\rm route}>C_1+5000$. Keep old scalar
exponents in
\[
 -2048E-(C_1+2)W_i\le j<2048E
\]
over the old global weights $j$. Clip before
substitution, use \eqref{wr:ap:eq:cell} at fresh exponent zero
and assign $j+a(\zeta)$ to a surviving term.
For a fixed output let $A_i(\theta,x)$ be the integral
coefficient of the exposed entry $x$ for old description
$\theta$, before scalar multiplication. The preceding encoding,
with initial incidence count $O(D_Y h^\kappa\PL h)=o(W_0)$,
gives
\[
 \sum_{\theta,x}|A_i(\theta,x)|\le 2^{C_1W_i}.
\]
Indeed the triangle inequality bounds this sum by the number
of records of nonzero signed assignments, irrespective of
coincidences among exposed entries.
The lower tail costs $\le2^{-2048E-2W_i}$ and the upper
tail contributes multiples of $2^{2048E}$. In the window,
$cU_i+j\ge2048E$ and $C_1W_i+2048E-cU_i\le-2048E$
since $U_i\ge W_i\ge e\ge E$, which controls both errors
after summation. New exponents are $O_c(W_i)$, hence
$\le V^3$ in absolute value as $W_i\le e h^{O(1)}$.
All denominators of the low-rank terms divide $2^{eh^{O(1)}}$,
rounding the exponent
up to an integer. Over the $O(\log h)$ layers, including
the earlier error at $2048E$, sum the two contributions
separately. The divisible terms remain in $2^{2048E}\Z$ and the
absolute values of the small terms sum to at most
$O(\log h)2^{-2048E}$. Thus eventually the total error belongs to
\[
 2^{1800E}\Z+[-2^{-1800E},2^{-1800E}]
\]
entrywise. Reordering by fixed comparisons evaluates the exact calls
remaining below $(\log h)^2$ at a polylogarithmic overhead:
the accumulated size is
$O_c(W_{J-1}\PL h)$ by the geometric growth, as is the
size of the remaining calls; reorder $(a_j,y_j)$
by increasing address and check the pair at each slot $i$ against
$(i,x_i)$, enforcing each address once, at cost
polynomial in the height, hence polylogarithmic in $h$.
Each iteration to height zero therefore fits the cap
$(Y h^{-a}+e)h^{4\kappa}$, and the stages with varying
descriptions use the same fixed hardware. Their variable
groupings are assigned to slots by the cap permutation. The
order of positions inside a cell, its catalyst assignments and
its compaction circuit use the predetermined capacities, with
a setting for the required enabled count.
Use a common size cap $Y$ for every descriptor, replacing
it by the displayed cap at each descent. From $Y_0\le eh^A$
after any fixed $j>A/(a-4\kappa)$ descents the ratio to $e$ is at most
\[
 h^{A-j(a-4\kappa)}+
 \frac{h^{4\kappa}}{1-h^{-(a-4\kappa)}}
       =o(h^{\varepsilon/2}).
\]
Stop earlier if the cap is already met. By the sum
inequality on the same two sites, summing
the low-price parts loses $O(\log j+V^{o(1)})=o(E)$. The absolute errors are
$\le j2^{-1800E}\le2^{-1000E}$ eventually, and the divisible
errors retain $2$-adic valuation $\ge1000E$. To realize variations of the external
permutation by one fixed network, pair addresses differing in
one binary digit at its first and last layers. Matching pairs according
to the permutation gives a bipartite multigraph of degree two,
so alternating colors along the cycles route one edge at every
pair to each of two half-size networks; recursion gives
$O(\log T)$ layers, with the cycle starts fixed by order.
A copy tree broadcasts a switch control to all $P$ pin equality tensors,
so $O(T\log T)$ control binary coordinates suffice, and the settings take
$T^{O(1)}=V^{o(1)}$ work. Index the elementary positions in
order of block group, slot within the group, then replica
lane, so that the last $\log H$ binary digits describe the replica and
switches use translations or pairs of different bases.
The gate cost $O(e\log T)$ fits the final size $eh^\varepsilon$.

\proofstep{Replica form of the smaller contraction}
With a fixed number of descents the number of factors in a block stays
$\le2^{O((\log h)^2)}$. At
termination the number of equal blocks is a multiple of
$H$; allocate $H$ equal blocks to the $H$ replicas of each
base, so every internal arc has displacement zero.
The remaining permutation of the elementary factors can be
made before these blocks by the binary switching network
just described, its output numbered by destination block
group, factor position and then replica. A switch
between addresses differing in a low replica binary digit gives a
translation of the replica vector; a change in a higher
binary digit connects two bases with displacement zero. At each lane
a selector chooses the unchanged or the translated
input, and copy trees give the selected control to
all $P$ input positions there. The settings are forced by
the descriptor and may be entered at designated pins.
Thus, including the permutation, there is a single
replicated graph with prescribed translations and a setting
procedure of size $V^{o(1)}$; missing gates and
inputs are padded by fixed constants. For the final compression
a table may depend on the lane, with the dependence recorded
by a test of its binary address. No worker path determines
the layout.

\begin{proposition}[Acceleration]\label{wr:accelerate}
Under the tree assumption, fix sufficiently small rational
$\varepsilon>0$ and take $K$ sufficiently large, with $A$
fixed. For the product of $T$ equal trivalent tensor networks of size
$\le V$ and the indicated pins, there is a graph of size
$\le e h^\varepsilon$ as above, with a descriptor of
$V^{o(1)}$ binary coordinates and scalar exponents of absolute
value $\le V^3$. One graph works simultaneously for all values of the
original pins. The settings, including the prescribed padding,
have total length $V^{o(1)}$. Descriptor validity, exponent
and settings are computed by Boolean circuits of size
$V^{o(1)}$ from the descriptor and fixed data alone.
Subtract its weighted sum from the original contraction.
For each fixing of the nonrail pins this difference is a matrix
$C+G+L$ on the exterior words of length $E$, where
\begin{align*}
 2\log\rank C&\le(2-d_*)E,\qquad 2^{B}C\ \text{integral},
       \qquad B\le e h^{O(1)},\\
 G&\in2^{1000E}\Z,\qquad \|L\|_\infty\le 2^{-1000E}.
\end{align*}
One may take $d_*=\delta_{\rm rank}/2$ for \eqref{wr:ap:eq:cellgain}.
\end{proposition}
\begin{proof}
Begin with the one-term descriptor and no free settings.
At the initial compression of a descent append the common
report, test its format, scalar and aggregate cap conditions,
and permute the earlier setting words by the computed order;
the long block reports stay inside the block verifiers (the fixed subcontractions that test the block reports).
Each routing layer appends only $O(Th^{O(1)})$ binary coordinates of counts,
total costs, scalar increments and permutations; individual
flags and their consistency tests stay in the physical
network. Reordering $\le T$ entries of polynomial length
by fixed comparisons, adding the totals, checking exponent
windows, composing permutations and moving old setting
words multiplies the previous circuit bound plus one
by $\le(Th)^{O(1)}$ per layer. With a fixed number of descents
there are $O(\log h)$ layers, so the added logarithmic size is
$O((\log h)^5)=o(h)$.
The initial common reports and their circuits are also $V^{o(1)}$,
and even $H$ copies for lane padding and the final
$O(T\log T)$ switches satisfy these bounds. This induction
uses no enumeration of the possible descriptors and no
search for accepting block assignments.

Apply the preceding descents, each starting with
Proposition~\ref{wr:compress}. At each height the difference
of the entire preceding sum and the retained sum consists
of the terms put apart and the two
errors just bounded; these differences telescope. Each term
put apart has the rank bound \eqref{wr:ap:eq:cellgain}
independently of the other descents, and there are
$2^{V^{o(1)}}$ possibilities, including the choice of height
and the prior descriptions, so subadditivity loses $o(E)$
in the price. All denominators are powers of two, and
the maximum denominator exponent handles the sum. Neither a
low rank error nor a small error is run through a later
computation. The accumulated error and size bounds above
give the assertion, proving the case of
\cite[Theorem~9.1, pp.~35--36]{ATG} needed here.
\end{proof}

\subsection{The order of choices for the controller}
\sectionopening{In this subsection, we fix the controller's parameters, interpreter and program data in an order that lets the saving $d_*$ apply before the program is chosen, and prove the low-rank decomposition \eqref{wr:ap:eq:ctrl}.}
For \cite[Section 15, pp.~69--74]{ATG}, take
$0<\varepsilon<a/10$ and $b_{\rm tr}=1$ for the trace below. Use a new work exponent $b>12$,
independent of the path constant in Section~\ref{wr:ap:sec:compression}, exceeding every uniform overhead exponent,
including those of products of the described procedures. Take an integer
$c>b+2\varepsilon+1$ (a size parameter, independent
of the accuracy $C_{\rm route}$ of the routing argument).
Choose $A>10c$, then $K>100c$ sufficiently large for
compression and acceleration. The elementary
factor is a fixed interpreter with words of $128h$ binary digits and
cap $\lfloor V/h^{c_0}\rfloor$, $c_0=8$; the verified trace with ordered
checks of the auxiliary coordinates and zero padding has trivalent size $\le V$, and
its program field (the list of instructions read by the interpreter) consists of $h^2$ binary pin coordinates. The relevant
sizes of the ranges of auxiliary coordinates are $<V^4$, so all timestamps, program
offsets and addresses fit the word size. Program
and auxiliary data are inputs of the checks. The gap $d_*$ applies
uniformly before selecting the particular controller program.

\proofstep{Fixing the interpreter before its data}
Reserve the first $h^2$ pins for program binary coordinates and the last $2p$
for rails. The remaining layout of the auxiliary coordinates can be supplied as data,
so the sizes of its useful auxiliary and shared-block segments can
be chosen after obtaining the saving. A concrete verifier has
$O(P+\lfloor V/h^{c_0}\rfloor)$ entries of $O(1)$
words of $128h$ binary digits, initialized and reordered as in Section~\ref{wr:ap:tag},
and a fixed finite instruction set. Interpret the program
by ordinary reads of the auxiliary coordinates, including bounds checks. By the
bitonic implementation \cite{Batcher}, checking
state transitions, recording idle accesses and reordering by
address and time uses
$O((P+\lfloor V/h^{c_0}\rfloor)h^4)$ elementary gates,
which fits $V$ for fixed $c_0>4$ and
$A>c_0$ at large $h$. All auxiliary coordinates except the supplied inputs
start at zero; tag addresses by task to get fresh auxiliary coordinates for
a new task without a long initialization. Terminate the
checked parity by the unary sign table $(1,-1)$.

A fixed finite algorithm for the plan and verification
suffices. Constants specifying the structural loops and
the rational thresholds can be put in the auxiliary data; the loops
over the templates, finite lists and fixed radii add constants
to the overhead estimates, and their counters need
$O(\log h)$ binary digits beyond fixed constants. Choose
$\kappa,\varepsilon$ rational. Sizes such as ceilings of
rational powers of integer heights are precomputed when making
the descriptions; a worker needs only fixed integer operations and access to
this data. A fixed program, with $O(1)$
word constants for the boundaries of the auxiliary coordinates,
fits $h^2$ binary coordinates for large $h$; it represents no table of all
the gates of the shorter contraction. The controller and
the individual factors process integers such as $j$ via
their binary representations and never form $2^j$; store an
integer of $O(h)$ binary digits in a bounded list of words if the constant
exceeds $128$. Testing a fixed rational power by clearing the
exponent needs only fixed powers of integers and comparisons,
and ordinary digit multiplication takes $O(h^2)$ elementary operations
for these tests, with constants allowed to depend on the fixed
powers.

Choose a fixed dyadic power $\sigma>0$ so small that
\[
 \lambda=\sigma e<E/100,\qquad
 2\lambda<d_*E/4,\qquad p_w=16\lambda/T,\qquad
 2p+p_w<P .
\]
The factor $2$ is the binary diagonal value on $\{-1,1\}$.
The auxiliary data, auxiliary output and time bounds are
\[
 D=e h^{-K+c},\qquad B_{\rm aux}=e h^{-K+10c},\qquad
 m=e h^{-K+20c}.
\]
Thus $(2p+p_w+B_{\rm aux}/T)/P=2p/P+16\sigma+h^{-K+10c}<1$ eventually and $m=o(E)$.
The required divisions by the replica size are exact since the lengths have sufficient powers
of two for large $h$. Keep $B_{\rm aux}$ distinct from the
denominator exponent $B$ in \eqref{wr:ap:eq:forbidden}.

Put $Q=H/U_0$. In controller mode execute the program $u$
with its own $h^2$ binary coordinates as read-only input, fixed auxiliary data and a
binary selector $d$ of length $\le m$ (a
growing time and selector limit, distinct from both the fixed
$m_{\rm tpl}$ of compression and the number of parent calls
per cell in the routing argument). Use separate ranges of auxiliary coordinates
for the simulator, the simulated program and the checking
procedure, and give each simulated access a mode tag. The code,
selector, auxiliary data and validating data are read-only; writes
are permitted only to the simulated work and candidate-output areas.
After the time and instruction checks, verify the candidate
output with the original bounds and the fixed router; each
access requires $O(1)$ additional comparisons
on the same words. Reject signs and guesses in controller
mode; the successfully simulated control contributes positive
sign. A worker separately
executes the code in its auxiliary field, which need not
equal $u$. Supply the selector length and exactly
that many binary coordinates, the suffix being implicit zeros.
Reject a guess instruction in controller mode. Guess instructions
are permitted only on worker paths or as specified external
selectors.
The side verifier forces padding on its guessed fixed-size
representation to zero; the controller itself can reject
an inadmissible length without scanning a padded field.
Here and in the accelerated sum, a selector or report is valid
if it passes the deterministic checks on time, format, plan
and capacities; these checks never ask whether there is an
accepting worker path. A report with zero original contraction
must still be included when accelerating it.
A legal output includes $|j_d|\le100E$ and exactly
$B_{\rm aux}/T$ auxiliary binary coordinates per factor including code;
it assigns to each factor exactly $p/Q$ intervals of $Q$ rails,
with both ends together and orientation preserved, and
exactly $p_w/Q$ intervals of $Q$ single pins, and
specifies the destination factor of every interval.
The fixed router determines the order at the destination.
Record the inverse locations of the two copies of each shared
interval separately in the worker headers, including when
both copies have the same destination. Both contractions use
these locations.

For a fixed input $u$ and valid selector $d$, the controller
also returns a unique length $\ell=\ell(u,d)$ with
$0\le\ell\le\lambda$ and $Q\mid\ell$. Check this integer in the
trace along with the other outputs. It takes $O(h)$ bits.
Sum over exactly $w\in\{0,1\}^{\ell}$, including just the empty
word when $\ell=0$. Summing over lengths as well would count the
same padded inputs more than once. The single pins carry two
copies of $w$, each zero-padded to $\lambda$, followed by
zeros, in disjoint fields. First apply Proposition~\ref{wr:accelerate}
to the full $P$-pin factors. On both sides fix the $P-2p-p_w-B_{\rm aux}/T$
unused pins per factor externally to zero; they need
no final reads by the side computation.
Let $Z(u)$ be the resulting sum
of contractions with weights $2^{j_d}$ and $\widehat Z(u)$
the sum using acceleration with the same assigned pins.
At fixed $d,w$ the rail assignment only permutes indices
within each site, and there are $<2^{m+1+\lambda}$
terms. Thus in
\begin{equation}\label{wr:ap:eq:ctrl}
 Z(u)-\widehat Z(u)=C+G_1+L_1
\end{equation}
the low-price component has value
\[
 \le(2-d_*)E+2(m+1+\lambda)\le2E-d_*E/2 .
\]
The denominator exponent of $C$ increases by $\le100E$,
and taking their maximum suffices. The high error retains
$2$-adic valuation $\ge900E$ and the low error is
$\le2^{-900E+m+1+\lambda}$, so both meet $100E$.
This proves the estimate in \cite[(15.1), p.~70]{ATG} with its stated margins.

\subsection{The last compression and its exterior map}
\sectionopening{In this subsection, we check the routing constraints for the final compression at interval size $Q$, construct its exterior map on the rails with all rows chosen at once, and prove the approximation \eqref{wr:ap:eq:F}.}
The two copies of $w$ are essential in \cite[pp.~70--72]{ATG}.
First we check the routing constraints at this interval size $Q$.
For two equally large selected subsets of lists of the same
power-of-two length $n$, a fixed
linear size switch layout may choose the matching: since
$4^n(7/8)^{d_0n/8}<1$, a union
of a fixed large number $d_0$ of perfect matchings hits every
pair of opposite subsets of size $\lceil n/8\rceil$, so greedy matching leaves
$<\lceil n/8\rceil$ selected slots per side. Compact both into
$n/2$ slots by the preceding sparse matching rule, recurse
and reverse the second compaction. Size and planning time
sum geometrically, the one-slot case being immediate.
Scan edges in fixed adjacency order, set unused inputs to zero
and use fixed default switch settings wherever the choice is
immaterial.

For this last router, fix the matching and compaction lists
before forming the simultaneous exterior map. At each
destination digit there are $O(e/Q)$ interval ends over all
prefixes and slots, since the successive list lengths within
each matching sum geometrically. The bounded number of
neighbors per end requires $O(h)$ bits. Thus the lists occupy
$O((e/Q)h\log T)$ bits, and
\[
 \frac{(e/Q)h\log T}{D}
 =O\big(h^{1+.05-c}(\log h)^4\big)=o(1).
\]
Include these lists in the actual auxiliary data. The planner
reads them without searching for matchings. The fixed network
uses the same prescribed edges for every value of $Y_{\rm adv}$,
including data that fail the checks.

On the $pT$ pairs and $p_wT$ single binary coordinates route entire
$Q$-intervals. For each next binary digit of the destination make a separate
copy for each half, assigning the selected intervals consecutive
ranks in bundle order. Within a bundle these ranks are
$\le U_0$ consecutive integers, so their residues modulo
$U_0$ give distinct slots; fill the rest
deterministically. Realize this within-bundle permutation
by the preceding binary permutation construction on the
$U_0$ interval numbers; its switches change one binary digit of the address
by binary translation, and both ends of a rail share each
setting. Each half receives an integral number of
whole bundles, exactly half the total, so at each slot
exactly half the bundles are selected and the preceding switch
layout across bundles applies. Repeat for the $\log T$
binary digits of the destination. A control binary coordinate per interval is propagated
within that interval by successive doublings with binary
translations, identical switches serving both rail ends. Finally
transpose the $H$ rows of $H$ binary coordinates in each group by exchanging
binary digits of the row and column addresses one at a time, using only
binary translations and local selection. This costs a
polylogarithmic factor on the data, and descriptions and planning
need $(n/H)h^{O(1)}$ work, with uniform powers, for $n$ routed
binary coordinates. Explicitly, the $O(\log U_0)$ switching layers
per binary digit of the destination and the fixed-size operations per bundle
slot act on $O(e/Q)$ intervals; there are $\log T=(\log h)^4$
binary digits of the destination; broadcast within an interval adds $O(\log Q)$
layers on all binary coordinates. With the final transposition this gives
$O(e(\log h)^6)$ gates and $O((e/Q)(\log h)^5)$ designated
controls, so the bundle order is known without reading
the payload binary coordinates.

Binary translations in detail: within intervals
use a single designated control and zeros in all other lanes.
At stage $i<\log Q$ replace the binary coordinate in lane $r$ by its logical
OR with the binary coordinate in lane $r\oplus2^i$, retaining both inputs by
copies; after $\log Q$ steps the control is broadcast
over its interval. To transpose the $H$ rows exchange one
binary digit of the address at a time: at index $(r,c)$ keep the old occupant
if the indicated binary digits agree, and otherwise take the occupant
of $(r\oplus2^i,c\oplus2^i)$. Each step is an involution with
the specified displacement and a table determined by the
index. Enable the two copies of a binary coordinate of $w$ by the ternary
array
\[
 M(a,x,y)=\mathbf1_{x=y}\mathbf1_{\{a=1\ {\rm or}\ x=0\}} .
\]
Broadcast the activity binary coordinate $a$ of each $Q$-interval by
the same successive doublings, with $O(e/Q)$ designated
activity binary coordinates and $O(e\log Q)$ gates. For $a=1$ the
table has exactly the two desired choices, for $a=0$
exactly one zero choice. These tables may depend
on the replica address in the final compression; the preceding
reduction to tagged permutations used constant replica tables,
so its stronger work estimate applied there.

Fixed switches across bundles: use
one $H$-lane bundle for each base address and one set of
switches on these bases for each value of a destination
prefix. At a step the graph on the bases is the same at
every slot, so each of its edges has zero displacement in
the lane coordinate; only the switch controls vary by slot.
Make the two half copies by deterministic duplication and
mask the unwanted copy of each incoming interval to zero;
all compactions across bundles then act on a fixed edge
list, allowing distinct selections in different slots.
The within-bundle permutation acts on the high $\log U_0$
binary digits of the lane, and the selected order for the two ends of a rail is
identical throughout. Once the destination is fixed,
the transpose changes from $H$ consecutive positions of
one factor to the same position in $H$ factors, using
one base change and one replica translation per exchanged
binary digit of the address; at a given digit these are the same
two allowed inputs in every lane, a deterministic
address mask selecting one. This verifies precisely the
translation hypothesis of Proposition~\ref{wr:compress}.

In the accelerated contraction form one graph with both rail
ends at the same base by the four-leg table
$\mathbf1_{a=x}\mathbf1_{b=y}$, imposing no equality on $a,b$.
Generate $w$ \emph{inside} the graph by one sum per active binary coordinate
and copy it, fixing the remaining padding to zero; the activity
is prescribed by intervals. (Leaving this sum outside would
charge up to $\lambda$ freely chosen binary coordinates against the smaller
bound $X_*$ below.) Place all other settings and control
assignments on pins, and let $A_0$ be the resulting graph
tensor. Its sole exterior selector is $|j_0|\le V^4$, written
with $O(h)$ binary digits, and its exterior map on rail binary coordinates $r$ is
\[
 (L_{u,j_0} A_0)(r)=
 \sum_{\substack{d,\vartheta\ {\rm valid}\\
                  j_d+j(\vartheta)=j_0}}
          A_0(r,b_{u,d,\vartheta}),
\]
where $\vartheta$ is the accelerator descriptor and
$b_{u,d,\vartheta}$ the nonrail pins; the exterior range
is justified by $|j_d+j(\vartheta)|\le100E+V^3\le V^4$. Different valid pairs
are counted separately even when the pins agree, and the sum
with weights $2^{j_0}$ is $\widehat Z(u)$.

\proofstep{Choosing all rows at once}
Allow a padded binary vector $Y_{\rm adv}$ of $D$
binary coordinates of auxiliary data as an additional argument of the controller,
and use a single exterior map for each $j_0$, with output rows
$(Y_{\rm adv},u,r)$ for \emph{all} such vectors of auxiliary data, codes
and rail settings. Interpret these vectors as data with bounds
checks and a timeout, using the actual frozen router and
checking rules in every row; only the input of the simulated
controller changes with $Y_{\rm adv}$. The graph $A_0$
contains the gates and the setting pins before the choice of
these vectors. The
row multiplicity is at most
\[
 (2^{m+1}-1)2^{B_\vartheta},\qquad B_\vartheta=V^{o(1)}
\]
where $B_\vartheta$ bounds a fixed padded accelerator
description. The exterior settings run only over $j_0$,
represented by $j_0+V^4$ with $\lceil\log(2V^4+1)\rceil$ binary digits,
and all unused codes are rejected. The contraction calculation is
entrywise, and neither the template choices nor the task plans
inspect a row label, so the output dimension of the exterior map
adds no internal binary coordinates. Take the
actual auxiliary data of the compressor from this construction, after all
these rows have been treated, and then the controller code;
restricting to their rows changes none of the estimates.
This order also covers reports that will eventually have
an empty set of valid old descriptors. In particular the
input of the next compression is the single sum
$\sum_{|j_0|\le V^4}2^{j_0}L_{j_0}(A_0)$ with the rows just
specified, and all occurrences in one row over all settings
have log count
$\le\lceil\log(2V^4+1)\rceil+m+1+B_\vartheta=o(X_*)$;
the potentially long old selector is internal to the row.
For fixed $(Y_{\rm adv},u,r)$ an occurrence is determined
by the length of $d$, its bits and the padded $\vartheta$,
since these force $j_0$ and every routing choice. There is
no further factor $2^\ell$ in this exterior count. The shared
words belong to the internal contraction, whose exposed ends
are counted independently during compression.

For the second use of Proposition~\ref{wr:compress} take
one block, varying replica tables allowed,
\[
 S=H\lceil eh^{2\varepsilon}/H\rceil,\quad
 s=S/H\ge V^{.9},\quad S\le V^{1.2},\quad
 N=\left\lceil\log(256 C_S S/\lambda)\right\rceil,\quad z=20E .
\]
The graph fits, since its original accelerated size is
$eh^\varepsilon$ and the router adds $e\,\operatorname{polylog}h$.
Now $N=2\varepsilon\log h+O_\sigma(1)$, so $1\le N\le a\log h$
eventually, and
$\lambda/512<X_*=C_S S/2^N\le\lambda/256$, so any fixed
$c_z\ge10240 E/\lambda$ suffices ($E/\lambda$
is fixed in $h$, and the structural exponent $a$ was obtained
before this choice). The exterior multiplicities have logarithm
$\le m+1+V^{o(1)}=o(X_*)$. Thus the hypotheses on
precision, replica count, size and exterior summation all
hold. The description of the graph, switch settings procedure,
checking circuits and dictionary, padded with zeros, uses
$\le s h^{O(1)}+V^{o(1)}\le D$ binary coordinates of auxiliary data independent of $u$,
since $sh^{O(1)}/D=O(h^{b+2\varepsilon-c})=o(1)$ with $b,c$ as chosen above.
For each $j_0$ the same compressed settings,
exponents, validity checks and task plans serve every program;
the exterior map enters this compression only through the bound
on multiplicity and the final test of its pins.

In more detail, specify the topology by one entry of
$O(h)$ binary coordinates for each replicated base with a fixed rule
for its lane tables. A control port entry may also specify
a single designated binary coordinate of a $Q$-interval, all other coordinates
there being zero; there are $\le4S/Q$ such intervals.
The rules for switches use only address tests and binary
translations. A dense auxiliary block is identified by its
initial address, length and the prescribed transposition;
its $O(B_{\rm aux}/Q)$ pieces, with the two end pieces per
block if needed, fit the same bound. Neither the auxiliary data nor
the issue of the task plan contains an address entry per
binary coordinate of $B_{\rm aux}$, and all accelerator settings together
have $V^{o(1)}$ binary coordinates. Explicitly, write a factor
number as $f=aH+qQ+l$, $0\le q<U_0$, $0\le l<Q$, and
read the auxiliary array at $f(B_{\rm aux}/T)+j$, $0\le j<B_{\rm aux}/T$, in the
lexicographic order of $(a,j,q,l)$; this costs $O(B_{\rm aux})$ reads,
every fixed $(a,j,q)$ gives one consecutive $Q$-interval of lanes,
and the addresses use shifts and additions. This implements
the auxiliary transposition by the order of reading; only
the rails and single pins require the routing network.

Retain exponents $-30E\le j'<20E$. The upper discarded part
lies in $2^{20E}\Z$, and by the unsigned count
the lower tail is $\le2^{-30E+X_*+o(X_*)}\le2^{-21E}$.
With the error of this compression this gives a sum
$F(u)$ satisfying
\begin{equation}\label{wr:ap:eq:F}
 F(u)-\widehat Z(u)\in2^{20E}\Z+
                [-2^{-19E},2^{-19E}]
                 \quad\text{entrywise}.
\end{equation}
This is \cite[(15.2), p.~72]{ATG}; it applies to each program before
any self-application.

\subsection{Side computation, balancing and self-application}
\sectionopening{In this subsection, we treat the side computation that fixes the exact multiplicity, balance its trace across tasks, and apply the construction to itself, completing the proposed proof of Theorem~\ref{wr:quartetexists}.}
The remaining issue is the exact multiplicity in the identity
$Z(u)=I_n+F(u)$ for a particular program. The side computation
tests the old pair $(d,\vartheta)$, the pins and the equation
$j_d+j(\vartheta)=j_0$. Its $mh^{O(1)}$ rows of $O(h)$ binary coordinates
can exceed a single factor's bound. The construction of
\cite[pp.~72--74]{ATG} divides its chronological trace into
aligned tiles of $t=2^{\lfloor.4h\rfloor}$ rows. In the layers of the
reordering network a binary digit of the address either acts within a tile or
pairs whole tiles by a binary translation. The sender checks
its outgoing shared blocks, each receiver checks the forced
updates, and consecutive tiles check the adjoining transitions
and reordered entries. Order simultaneous accesses by their
instruction substep, require zero in every inactive guess
field, and test the old selector length and its padding as above.
Initialization, acceptance, positive sign on the side check
and zero padding are enforced, so the trace is unique given
a valid old pair. Send every
required final pin binary coordinate once to its prescribed main task.
Splitting a list both by tile and by interval
boundaries gives at most the sum of the two original piece
counts. The two rail ends of a common interval remain at one
main task: the four-leg rail table places both ends
at one base, the $Q/w_0$ groups of an interval start in a
single low coset, the coordinate changes in
Section~\ref{wr:ap:sec:compression} translate that coset as a
whole, and by the evaluation
rule there its destination is a single task. Compare \cite[Lemma~10.1, p.~39]{ATG}.

\proofstep{Trace sizes}
Use exactly $mh$ rows, a power of two.
The side computation guesses a length on
$\lceil\log(m+1)\rceil$ binary digits, $m$ binary coordinates of selector with
checked zero suffix and $B_\vartheta$ descriptor binary coordinates.
Initialize the simulated auxiliary data and a separate read-only copy of the fixed checking and routing data,
the latter of size $O(sh^b+V^{o(1)})=o(D)$. Verify the old selector
in $\le m$ instructions, check the descriptor and intervals,
then read each required pin once. Split each simulated instruction into $O(1)$
rows with $\le1$ access to the auxiliary coordinates per row, in chronological
order. Everything outside the simulation and the
$O(m)$ guess rows needs
\[
 \le O(D+B_{\rm aux} h^b+(e/Q)h^b+V^{o(1)})=o(m)
\]
rows, where $b$ also bounds the work per interval for the
prescribed routing procedure. Reserve fixed disjoint intervals
of rows for initialization, guesses, simulation, checking
and the ordered final reads, and give the simulation a fixed
multiple of $m$ rows. Pad each interval by deterministic
idle accesses on early termination, with a persistent failure
indicator on rejection; on failure fill even the final reads
with reserved zero reads. Pad the trace to $mh$ rows; the
final read intervals are independent of the running time.
Use distinct deterministic sentinels for the reordering and a reserved
address for dummy reads, and for every word representation impose
the declared range, with a unique representation of zero. The
side computation itself has only positive sign.

For the size of the plan it is essential to describe a tile
by its starting index, common loop lengths and partners differing
in one binary digit, with the ordered initialization and trailing reads,
without listing all its trace rows. With the power-of-two row count above there are $V^{.6+o(1)}$ tiles. A
tile runs the same loops on local offsets at the $O(h^2)$
layers, with a separate trace entry for each access to the auxiliary
coordinates. These entries are generated by the loops and do not
occur individually in the plan. The
intertile exchanges on a layer of the reordering network are between aligned
whole tiles or absent. Send the initial auxiliary data, program
binary coordinates and scalar index only to tiles covering their respective
initialization intervals, each slice of the auxiliary data once.
Charge $O(h)$ binary coordinates for each port header in the descriptions
before balancing. With $mh$ rows, the $O(h^2)$ layers
exchange $O(mh^4)=o(\lambda)$ binary coordinates, since
$m/\lambda=\sigma^{-1}h^{-K+20c}$ and $K>100c$.
The trailing reads have a fixed
destination order; the dense ones carry $B_{\rm aux}$ auxiliary
binary coordinates and $V^{o(1)}$ settings. On control bundles send
$\le(e/Q)\PL h$ designated binary coordinates and force all other positions
locally to zero (sending every lane there or copying the entire
auxiliary data to every factor could violate the required bounds).
The common dictionary of size $V^{o(1)}$ can be supplied
once per factor within the total bound below.

There are $\le V^{.7}$ tiles since $m=V^{1+o(1)}$,
each costing $th^{O(1)}\le V^{.5}$ work, as does a main task
with its bound $Hh^{O(1)}$. The descriptions, $O(S/Q)$ dense
intervals and $(e/Q)\operatorname{polylog}h$ controls fit
$Dh^{O(1)}$ work and binary coordinates with uniform powers. Main shared blocks
have total length
$X_*+Sh^{-.01}<\lambda/128$, since
$S/\lambda=O_\sigma(h^{2\varepsilon})$ and
$2\varepsilon<.01$. Side shared blocks and final connections cost
\[
 O\big(mh^4+B_{\rm aux}+V^{o(1)}+(e/Q)\PL h\big)=o(\lambda)
\]
by the count below, for a combined total
$\le\lambda/64$. Total work is $\le Sh^{O(1)}$.

One can bound the number of internal binary coordinates of the side computation by
\[
 C h(mh)\big(r_0(r_0+1)/2+2\big),\qquad r_0=\log(mh),
\]
using one entry of $\le Ch$ binary coordinates per row per
layer of the reordering network, plus the two boundary checks; this includes
directed transfers in both directions of a paired exchange.
The final reads add $\le B_{\rm aux}+V^{o(1)}+
O((e/Q)\PL h)$ binary coordinates, and there are $O((mh/t) h^2)$ tile
partners to describe before these reads, $t$ being the
tile size. Allowing $O(h)$ work per exchanged binary coordinate, the entire trace costs $O(mh^5)$
word operations,
including the comparisons of integers with $O(h)$ binary digits and checks on the
$O(h^2)$ layers. A tile has $O(th^3)$ incident binary coordinates before
final reads, $O(th^4)$ work and an initialization slice of
$O(th)$ binary coordinates, all $<V^{.5}$
for large $h$. Each main task has work polynomial in
$h$ and can address the dictionary on the larger words,
since $h^{.8}<128h$ and a key can be loaded by reads of single binary digits;
its dictionary occupies $2^{O(h^{.8})}$ binary coordinates, and replicating
it at the $T$ factors costs $V^{o(1)}$ in total.

Balance task work, numbers of rails, numbers of incident
binary coordinates of shared blocks and description lengths among the $T$ factors.
Before balancing, charge $\ge1$ entry for each task, even an empty one,
and an address header of $O(h)$ binary coordinates per incident shared-block
interval and per rail interval, these
intervals being counted after the ordered splits above; this
adds $O(h)$ binary coordinates per entry to the preceding plan
bound. In particular the description coordinate also controls
the number of entries assigned to each factor.
Fix a power of two $R_0$ with
$\rho=1/R_0\le\min(1/4,\lambda/(128pT))$. Classify each
coordinate $z$ by a zero class or, for $z>0$, the pair
\[
  k=\lfloor\log z\rfloor,\qquad
  \left\lfloor R_0(z-2^k)/2^k\right\rfloor .
\]
Every bin has ratio $\le1+\rho$, there are $O_{R_0}(h)$
bins per coordinate, and shifts determine them.
Allocate each joint group cyclically in fixed order.
Paired tasks in two factors differ by $\le\rho$ times
the smaller coordinate, and one unmatched task per group contributes
$O(V^{.6})$, so after averaging over comparison
factors the discrepancy from each average $\bar z$
is $\le\rho\bar z+V^{.7}$. Move whole rail intervals from factors with a surplus
directly to those with a deficit (no intermediate forwarding), keeping the tasks in place and sending
both binary coordinates of each reassigned rail to be checked; all rail counts
are multiples of $Q$. For all large $h$,
$\rho p+V^{.7}\le\lambda/(64T)$, so the transferred
ends add $\le\lambda/(32T)$ incident binary coordinates per factor.
The original mean incident length
was $\le\lambda/(32T)$, so the maximum new incident
length is $\le\lambda/T$. Summing the incident lengths counts
each block twice, including loops, so the total length before
padding is $\le\lambda/2$. Concatenate shared blocks for each
ordered pair, including a pair with itself, with prescribed
zero padding to multiples of $Q$. The controller computes
$\ell$ as the sum of these padded lengths, counting each
ordered pair once. This total is
$\le\lambda/2+T^2Q\le\lambda$ and incident lengths are
$\le\lambda/T+2TQ\le2\lambda/T<p_w$. Assign the two copies of
each shared block to its sender and recipient in this order, and
fill the remaining destinations from the exactly $(16\lambda-2\ell)/Q$ unused zero
intervals in increasing factor and interval order. This
costs $O(e/Q)$ entries and allows every collection of
consistent shared blocks exactly one assignment of $w$.

The individual size margins follow from the estimates
\begin{align*}
 (D/T)h^{O(1)}+V^{.8}+(P/Q)h^{O(1)}&=o(B_{\rm aux}/T),\\
 (S/T)h^{O(1)}+V^{.8}+Ph^{O(1)}&=o(V/h^{c_0}),\\
 Dh^{O(1)}+B_{\rm aux}h^{O(1)}&=o(m).
\end{align*}
For the first and third use the margins $h^{9c},h^{10c}$
between the capacities, $P/Q=P U_0/H$, and the initial
choice of $c$ covering the uniform overheads; for the second
use $S/T=O(Ph^{2\varepsilon})$ and $P=V/h^A$ with $A>10c$
as fixed above. These inequalities concern generating the plans
and running each assigned task; no single factor is required
to execute the entire distributed trace.

With the common upper bound $b<c$ on the products of
the uniform overheads, the two nonnegligible ratios in the
first estimate are $O(h^{b-9c})$ and $O(h^{b+.05-10c})$.
The ratios in the second and third are bounded up to $o(1)$ by
$O(h^{b+2\varepsilon+c_0-A})$ and $O(h^{b-10c})$ respectively.
Reorder the prescription of the tasks and the rail and interval
labels by binary passes. The instructions for moving rails
need $O(P/Q)$ port addresses per factor beyond
the balanced descriptions, and the endpoints of the packed pieces
can be computed by merging the two increasing lists of boundaries;
no operation in making the plan traverses all the payload binary coordinates.
Each worker, in contrast, reads its own actual data, rejects
an inconsistent transfer, checks unused zeros, and contributes
the product of the signs of its assigned tasks.

The controller program has a separate read-only input of
$h^2$ binary coordinates for its own code. Its fixed instructions copy
these binary coordinates into the initialization tests for the side trace
in $O(h^2)$ steps, without executing the trace whose initialization is being
tested. The program can be
chosen first and its data set to those same binary coordinates afterwards,
since neither the auxiliary data nor the preceding bounds depend
on their values. This is the self-application of
\cite[p.~73]{ATG}. The first selector branch accepts exactly
one setting of exponent zero testing all rail equalities
with no shared blocks and $\ell=0$. In the other branch use
the computed padded length and accept exactly one
canonical selector per valid compressed setting
$v=(j_0,\xi,\tau_1)$, where $\xi$ is the common report of
Section~\ref{wr:ap:issue} and $\tau_1$ consists of the single block's base
reports; only the branch and this triple occur in the new
selector. Inside the chronological side trace guess the old
pair $(d,\vartheta)$ exactly once. The main tasks guess the
surviving choices, histograms and digit indices only insofar
as they are not already fixed, and check these guesses. The old $w$
is never guessed here: its sum was put inside $A_0$ and may
already be absorbed into digit entries. An ordered selector
already summed out inside a digit extraction is evaluated in
the dictionary and never guessed a second time. The reports
require $V^{o(1)}+sh^{O(1)}$ binary coordinates with a uniform exponent as
above; reject any other representations, including
alternative padding. The selector length is $\le D+O(1)<m$
eventually, and $-30E\le j'_v<20E$ fits the controller's range.
Test the selector length first, so that an overlong selector cannot
force a scan of $m$ binary coordinates by the controller.
The old pair $(d,\vartheta)$ varies inside the side trace,
and $d$ need not equal the new selector.
For the corresponding unweighted network $N'_v$, this
selector contributes exactly
\[
 2^{j'_v}\sum_{\substack{d,\vartheta\ {\rm valid}\\
                     j_d+j(\vartheta)=j_0}}
 N'_v(r,b_{u,d,\vartheta})
      =2^{j'_v}(L_{u,j_0}N'_v)(r).
\]
Direct count: fix the new selector and the rail binary coordinates, and
choose an old pair from the disjoint list in the
display and an accepting assignment of that summand's
unweighted main contraction. Then the old selector's canonical
padding, the entire verified trace and the prescribed
router order are forced; every internal shared block, including
one shared by a factor with itself, has two prescribed copies of the same binary coordinates;
the reassigned rail ends are tested against their prescribed
external bits, and the padding on every ordered pair, including
a loop, is tested to be zero. This gives exactly one
representation in the new $w$,
and the main sign is unchanged. Conversely, any accepting
assignment recovers this old pair by the guess fields of
the side trace, chronological transitions and reordered accesses
force the unique trace on these guesses, and the transfers and
tasks recover a path of the indicated main summand.
Different pairs need not give different
pin settings. This is a sign-preserving bijection with a
disjoint union; in particular an old internal binary coordinate
summed out before taking a digit cannot be guessed again.
The shared selector can use a branch binary coordinate and a fixed field of $D$
binary coordinates with deterministic padding, the claimed size following
from $s h^b/D=O(h^{b+2\varepsilon-c})$.
The deterministic checks preserve the sign and count one
extension for each valid old pair and each surviving main
path. Summing these terms gives $F(u)$, and adding the first
branch gives $Z(u)=I_n+F(u)$. Now
\[
 I_n=(Z(u)-\widehat Z(u))+(\widehat Z(u)-F(u)).
\]
Equations \eqref{wr:ap:eq:ctrl} and \eqref{wr:ap:eq:F} yield precisely
\eqref{wr:ap:eq:forbidden}, since $2^{-100E}+2^{-19E}\le2^{-18E}$,
contradicting the determinant calculation in Section~\ref{wr:ap:plan}.

\begin{theorem}\label{wr:quartetexists}
There is a rational modular spectral point satisfying
\eqref{wr:strict4}.
\end{theorem}
\begin{proof}
Otherwise the preceding construction
works at all sufficiently large powers of two $h$.
The order of quantifiers for this last use of both
compressions is as follows.
\begin{enumerate}
\item First take the finite meshes, structural digit bounds
and the degrees of the slot graphs. Fix $r,D,R$ and the
correction cutoff in Section~\ref{wr:ap:sec:compression}, then
$a,C_S$; the rates of the two errors are still free.
\item Fix $\varepsilon<a/10$, then $\kappa$, the layout
parameter $t$, the buffers, the delayed height exponent
and all constants governing severed ends; this determines
$C_1,\delta_{\rm rank},d_*$. The number of layers depends
only on the ratio of successive heights and the prescribed
stopping rule.
\item Fix the uniform work exponents, then the size parameter
$c$, $A,K$ and the fixed positive ratio $p/P$.
Choose $\sigma$ from the saving $d_*$. The two compression
precision constants can now be taken as $64$ and
$\lceil10240 E/\lambda\rceil$ (independent of $h$),
respectively. For routing take $C_{\rm route}>C_1+5000$.
\item For each family choose the bound on paths and
multiplicities, then the low precision, the high precision
and the common block multiple, in that order. All comparison
tables are now fixed, and the final threshold on $h$ may depend
on them. At each sufficiently large size, choose
the bounded layouts and tables of auxiliary coordinates before selecting the
actual auxiliary data and program as in the simultaneous row
construction.
\end{enumerate}

Explicit common bounds for the two uses of
Proposition~\ref{wr:compress}: with $h=2^\ell$ and
$\theta=p/P$,
\[
 \log T=\ell^4,\quad \log e=2^\ell+\ell^4-A\ell,\quad
 E=\theta e,\quad \lambda=\sigma e ,
\]
so every required fixed dyadic division, including division
of the controller lengths by $T$ and by $Q$, is
exact eventually. Moreover $T^2 Q/\lambda\to0$ and
$h^{O(1)}T^{O(\log h)}=V^{o(1)}$. Throughout the first use,
$X_*\ge e/2$ and $2048E/X_*\le64$; a fixed output has
$\le1$ exterior entry for each ordered descriptor of
length $V^{o(1)}$, and by the induction in Proposition~\ref{wr:accelerate} the permutations of earlier settings
add $O(\ell^5)$ to their logarithmic circuit sizes. In the
last use, $X_*>\lambda/512$,
$20E/X_*<10240\theta/\sigma$, and the logarithm of the number
of exterior occurrences per output, divided by $X_*$, is
at most
\[
     512\sigma^{-1}
     \left(h^{-K+20c}+\frac{1+B_\vartheta}{e}\right).
\]
The output row already specifies the auxiliary data and program,
and $j_0$ is determined by the old pair. In particular
$\xi_h=1/\log h$ works eventually in both applications.
The size envelopes are for the fixed hardware before
choosing accepting data, with constants possibly depending on the
fixed tables; no bound on the number of
different output rows is needed.
Thus the controller does not require a uniform upper bound
on the first successful block multiple as precision varies.
In \eqref{wr:ap:eq:forbidden} the rank fraction is
$\le2^{-d_*E/4}$, while the determinant gives a fraction
$\ge(20E-2^{-E})/(20E+B)$ with $B/E\le h^{O(1)}$;
these conflict since $\log E\sim h$. This conclusion
uses no extension of a spectral metric beyond a finite tree.
\end{proof}

\section{Realizing finite planar configurations}\label{wr:realgeometry}
\sectionopening{In this section, we show that a strict quartet lets scaled modular points realize every finite planar placement, using insertion of interval points, a rational crossing and the midpoint inequality \eqref{wr:cat}.}

We prove the ordinary geometric ingredients of
\cite[Theorem~3.1, Corollary~3.4, Theorem~4.3 and Lemma~4.4,
pp.~12--17, 22--23]{Euclidean} in the case needed here. The
insertion proof must work with the dyadic comparison, although
all the curvature estimates are ordinary; we keep
the two uses separate.

\subsection{Insertion of an interval point}
\sectionopening{In this subsection, we show that a point at a prescribed fraction of the way between two sites can be inserted into a finite modular point, using compactness of the modular spectrum.}
Let a finite modular point $f$ be normalized to scale one.
Given $a,b$ at distance $d>0$ and $0\le t\le1$, ask to keep all old evaluations
with a new trivial leg at $p$, with values $2^{td}$,
$2^{(1-t)d}$ on the two-index equality tensors $ap,bp$ of dimension $2$.
The modular spectrum is compact, since every modular inequality
is closed in the compact ordinary spectrum. If no point realizes
these prescriptions, then finitely many nonzero tests $T_i$ suffice
and there is a uniform factor $1+\varepsilon>1$ such that at any candidate point some
evaluation differs from its prescription by this factor
in one direction or the other. Include the two new equality tensors once
each and otherwise only old tests, with integral representatives.
Let $v$ be the product of the prescribed values, with powers
as in the product at hand.

For $m$ tests take $e$ with $(1+\varepsilon)^e>8m$ and
$T=\bigotimes_i T_i^{\otimes e}$. Let $T_j'$ range over its $2m$
variants with a single exponent replaced by $0$ or $2e$.
For large integer $L$ there are positive integers $L_j$ with
\[
 \frac1{8m}<\frac{L_j v(T_j')}{L v(T)}<\frac1{4m}.
\]
At any candidate point some variant improves the ratio to its
prescribed value by a factor $>8m$ relative to $T$,
so comparison gives $LT\ord\bigoplus_j L_jT_j'$.

Remove $p$ by replacing $u$ equality tensors $ap$ and $v'$ equality tensors $bp$ by
$\lceil tu+(1-t)v'\rceil$ equality tensors $ab$ in each block. On the target
$u=v'=e$, so equality pairing at $p$ gives exactly this replacement.
At each power retain the target copy indices at every old
site, so distinct target blocks cannot mix. Sum at $p$ over
the corresponding target copy labels with
that pairing; it has entries in $\{0,\pm1\}$,
and its exponential number of terms costs only a linear increase
in the requested accuracy. On the supply side pull the pairing
back through the local restriction at $p$: on each direct sum
word this is a matrix between the two original bundles at $a,b$,
of sizes $2^{u_*},2^{v_*}$, where $u_*,v_*$ are
the word totals. Summing the separate ceilings gives
$\ge tu_*+(1-t)v_*\ge\min(u_*,v_*)$ replacement
equality tensors, enough to transmit the smaller index to the opposite end
and evaluate this matrix locally; e.g.\ if
$u_*\le v_*$, transmit $i$ from $a$ to $b$ and, with paired
matrix $P(i,j)$, use $\sum_j P(i,j)B(x,j)$ in the local
$b$-map, suppressing the unaffected labels. This uses only
dyadic operations; unused equality tensors are pinned.
The target pairing has $(L\,2^e)^n$ nonzero entries at power
$n$, so the input exponent $c+e+\lceil\log L\rceil+1$ suffices
and the integral pairing preserves high divisibility.
By the common
dyadic denominator and exponentially many summands, all new maps have heights $O(n)$ at power $n$, so the
comparison persists on the original sites. Its target has value
$L v(T)$ at $f$, while the supply has value
$\le\sum_j2L_jv(T_j')<Lv(T)$, since the ceiling costs
$\le d\le1$ binary coordinate per variant. This contradiction proves insertion.

For ordinary points run the same compactness test up to the
strict comparison of $LT$ with the sum of the variants;
Lemma~\ref{wr:ap:lem:strict} gives an ordinary restriction of
$K$ copies of the $n$th power of the latter to $(LT)^n$.
Eliminating $p$ as above and evaluating on the original
ordinary point gives
\[
 (Lv(T))^n\le K\left(\sum_j2L_jv(T'_j)\right)^n .
\]
Since the ratio of the sum to $L v(T)$ is $<1$,
this fails for large $n$. There is no height issue in this
ordinary comparison.

\subsection{Simultaneous interpolation of the two endpoints of an equality tensor}
\sectionopening{In this subsection, we use exterior algebra operators to prove the interpolation inequalities \eqref{wr:singleinterpolation} and \eqref{wr:conv}, and deduce unique midpoints and a complete geodesic extension with compatible prices.}

On a fixed finite set take an ordinary point $f$ at scale
one, so that $H=\log f$. If $T_A,T_B$ are the same tensor with one index
of dimension $q$ placed at $A$, resp.\ $B$, then, when nonzero,
\[
 |H(T_A)-H(T_B)|\le d(A,B)\log q
\]
by supplying a single equality tensor to move the index.
In particular one can group coincident labels without
changing prices. At an old site the grouping convention
combines local indices, and an equality tensor with both ends at one site
is a nonzero local vector.

We give the two interpolation arguments of
\cite[Lemma~3.2 and Proposition~3.3, pp.~15--17]{Euclidean}
in the form needed for the distance function.
On the ordered exterior basis of $\bigwedge(\Q^Q)$ let $L_i$
be left multiplication by the $i$th basis vector, and $D_j$
deletion of the $j$th basis vector, with sign $(-1)^{a-1}$
in position $a$, and zero if absent. Direct application gives
\begin{equation}\label{wr:exterior}
 D_jL_i+L_iD_j=\ind_{i=j} I .
\end{equation}
On degree $l$ let $R=\binom Ql$ and $R_\pm=\binom Q{l\pm1}$.
For any integer $Q\ge2$ and $s\in[-1,1]$ there is $1\le l<Q$ with
\[
  \tfrac14 Q^{\pm s}\le R_\pm/R\le4 Q^{\pm s}.
\]
Indeed, for $s\ge0$ put $r=Q/(1+Q^s)$ and
$l=\max(1,\lfloor r\rfloor)$. If $r\ge1$, then
$r/2\le l\le r$ and $Q/2\le Q-r\le Q-l$;
use $R_+/R=(Q-l)/(l+1)$, $R_-/R=l/(Q-l+1)$
and $(Q-r)/r=Q^s$. If $r<1$, the ratios are $(Q-1)/2$
and $1/Q$, and $Q-1<Q^s\le Q$. For $s<0$ take the
complementary degree for $-s$, exchanging the two ratios.

Take $d=d(A,B)>0$ and $C$ with distances $td,(1-t)d$ to
$A,B$ respectively. For nonzero tensors we claim
\begin{equation}\label{wr:singleinterpolation}
 H(T_C)\le(1-t)H(T_A)+tH(T_B).
\end{equation}
The case $q=1$ is immediate.
(If $d=0$, all three placements have the same price by transport.)
Take the $n$th tensor power, so $Q=q^n$. Contract the old
index $j$ against \eqref{wr:exterior} and put the new index $i$
at $C$; besides the desired tensor, the identity contributes the equality tensor of dimension
$R$ between $A,B$. In the first
summand carry an input of size $R$ from $A$ to $C$, apply
$L_i$ there, and carry $R_+$ to $B$ to apply $D_j$ with the
old index at $B$. In the second summand start with $D_j$ at
$A$ and the old index there, carry $R_-$ to $C$, apply
$L_i$ and send $R$ to $B$. These are local restrictions, and
adding and cancelling the equality tensor gives
\[
 f(T_C)^n\le f(T_B)^n(R_+/R)^{(1-t)d}
                  +f(T_A)^n(R_-/R)^{td}.
\]
Set $s=(H(T_A)-H(T_B))/(d\log q)\in[-1,1]$. The two terms have equal limiting $n$th
roots, proving \eqref{wr:singleinterpolation}. Degree dimensions
can grow very fast, but they cancel before taking logarithmic
rates, and these operations impose no implementation costs on
the previous sections.

Consider an equality tensor of dimension $2$ with the first end to be placed
between $a_0,a_1$ and its second between $b_0,b_1$, at the
same fraction $t$, and assume both proposed intermediate
locations already exist. We show
\begin{equation}\label{wr:conv}
 d([a_0,a_1]_t,[b_0,b_1]_t)
           \le(1-t)d(a_0,b_0)+td(a_1,b_1).
\end{equation}
Here $[x,y]_t$ for now means any location at distances
$t d(x,y),(1-t)d(x,y)$ from $x,y$. If $d(a_0,a_1)=0$
use \eqref{wr:singleinterpolation} directly. Otherwise start
with $N_{ij}=d(a_i,b_j)$, the endpoint prices of
the $n$th power divided by $n$. In a descendant keep
endpoint upper bounds $N_{ij}+o(1)$ for these normalized
prices after subtracting the normalized costs of all added
auxiliary equality tensors. Split only the first marked index, using
\eqref{wr:exterior} with $Q=2^n$; the new equality tensor has size $R$
on $a_0,a_1$. Let $c$ be the midpoint of the two values of
$N_{0j}-N_{1j}$, and choose $l$ for
$s=c/d(a_0,a_1)$, initially in $[-1,1]$ by the
triangle inequality. In the two summands valid endpoint
bounds, written by rows, are
\[
 \big(\min(N_0,N_1+c),N_1\big),\qquad
 \big(N_0,\min(N_1,N_0-c)\big) .
\]
Indeed, applying both operators at the given endpoint
costs the original equality tensor of size $R$; if the first summand has
the new index at $a_0$, placing its contraction at
$a_1$ instead uses the equality tensor of size $R_+$, and if the second has
the new index at $a_1$ the analogous cost uses $R_-$;
all previous auxiliary legs stay fixed. After subtracting
the $R$ cost these are the two stated alternatives, up to
$o(1)$. Zero children can be omitted. The two new row
differences are obtained by truncating at $c$ from above
and below, so their ranges remain in the initial interval
and their oscillations decrease by a factor $\ge2$.

For each fixed $\eta>0$ use a fixed depth after which every
surviving table has row differences of oscillation
$\le\eta$. By \eqref{wr:singleinterpolation} twice, the
price at the two intermediate sites is bounded by the mean
for independent endpoint choices, which by the alternating sum of the four entries
differs from the
mean for identical choices by $\le t(1-t)\eta$. The identical
choice mean is at most the initial one, since entries only
decreased. Use the same fixed depth for all sufficiently
large $n$. At the actual intermediate placements, the two
children at each split sum by \eqref{wr:exterior} to the parent
tensored with the equality tensor of size $R$; subtract the price of this equality tensor
when bounding the parent by the larger child price plus
$1/n$ in the normalized log. Including the two ratio
bounds, at depth $k$ the accumulated loss is
$\le k(1+2d(a_0,a_1))/n$ besides $t(1-t)\eta$.
Taking $n\to\infty$ and then $\eta\downarrow0$ proves \eqref{wr:conv}.

By \eqref{wr:conv}, two possible locations for the same pair at the same
fraction have distance zero, so midpoints
are unique in the metric quotient. Repeatedly insert
all pairwise midpoints, one finite round at a time, and
take the completion; the midpoint operation extends by
\eqref{wr:conv}. Bisection gives a segment with its prescribed
distances at dyadic times by equality in the triangle
inequality, and continuity gives all other times.
At each insertion keep the old evaluations, using the old
point itself for a pair at distance zero. Thus every finite list
in the union has a common evaluation with the original scale.
For two placements $p,q$ of the same nonzero tensor $T$ with leg
dimensions $d_i$, moving one leg at a time in the joint realization
gives
\[
 |H_p(T)-H_q(T)|\le\sum_i d(p_i,q_i)\log d_i .
\]
Thus the limit is independent of the approximating lists.
On a limiting list of positive diameter the full diagonal
price per binary coordinate lies between the diameter and the length of
a spanning tree. Compare approximants first at the original
scale: by continuity the full diagonal price per binary coordinate converges
to a positive number; divide by this price on each approximating
list as in Section~\ref{wr:ap:ordering}. All spectral identities
and comparisons pass to the limit. At a repeated location,
group the local indices, or move them one by one to a
representative at zero cost; a direct sum then agrees after
discarding unused mixed blocks, and a modular comparison descends
by tensoring the maps and retaining equal copy labels.
This constructs a complete geodesic space with compatible
prices starting from either an ordinary or a modular point.
For a limit of distance lists of fixed length $m$ with bounded
diameters, the full diagonal price per binary coordinate lies in $[\diam,(m-1)\diam]$ at each step,
so for positive limiting diameter we can pass to a subsequence
on which these prices converge to $\delta>0$. Apply spectral
compactness on the same $m$ abstract sites to the normalized
points $2^{H_n/\delta_n}$, where $\delta_n$ is the corresponding
full diagonal price. Multiplying the logarithm of the limit by
$\delta$ realizes the limiting distances. A zero diameter list
uses one site.

\subsection{A crossing over the rationals}\label{wr:crossing}
\sectionopening{In this subsection, we construct over $\Q$ a shifted crossing that splits a product of two equality tensors into two terms of controlled cut ranks (Lemma~\ref{wr:shiftranks}).}

We include the shifted crossing of \cite[Theorem~4.1,
pp.~17--20, (4.1)]{Euclidean}. That account credits the original
construction to Anthropic and the integral argument to
Khoruzhii. Over $\Q$ a single energy level and a
positive definite Gram matrix suffice.

\begin{lemma}\label{wr:shiftranks}
Take $t,u>0$, $S=t^2+u^2$ and $-S<\delta<S$. For arbitrarily
large integers $n$ there are two dimensions $d_X,d_Y$ of equality tensors
with $\log d_X=nt+o(n)$ and $\log d_Y=nu+o(n)$, such that the
product of these two equality tensors on pairs $X^+,X^-$ and $Y^+,Y^-$ is $T_++T_-$ with
rational tensors $T_\pm$ of rank
$\le2^{n\sqrt{S\pm\delta}+o(n)}$ on the cut
$\{X^+,Y^\pm\}\mid\{X^-,Y^\mp\}$.
\end{lemma}
\begin{proof}
Use the exterior basis indexed by finite subsets $I$ of
$\Z_{\ge0}$ in increasing order, of energy
$h(I)=\sum_{i\in I}(i+1/2)$. Let $D(B)=\#\{I:h(I)\le B\}$ ($D(B)=0$ for
$B<0$). First we prove
\begin{equation}\label{wr:statecount}
 \log D(B)\sim c\sqrt B,\qquad
 c=2\sqrt A/\ln2,\qquad
 A=\int_0^\infty\ln(1+e^{-x})\dd x .
\end{equation}
The probability proportional to $\exp(-\lambda h(I))$ has
normalizing factor $Z=\prod_{i\ge0}(1+e^{-\lambda(i+1/2)})$,
finite for $\lambda>0$ by summability of the exponentials
(this identity follows by finite expansion and monotone
convergence). The occupations are independent with
means $1/(1+e^{\lambda(i+1/2)})$, and midpoint Riemann sums
with exponentially decreasing tails give
\[
 \ln Z\sim A/\lambda,\qquad
 \EE h\sim A/\lambda^2,\qquad
 \operatorname{Var}(h)=O(\lambda^{-3})
 \qquad(\lambda\downarrow0).
\]
For the mean integrate $x/(1+e^x)$ by parts; for the
variance use the upper bound $\sum_i(i+1/2)^2 e^{-\lambda(i+1/2)}$.
The estimate $D(B)\le e^{\lambda B}Z$ at
$\lambda=\sqrt{A/B}$ proves the upper bound.
For $0<\eta<1/2$ take $\lambda=\sqrt{A/((1-\eta)B)}$;
by the variance bound, $\Pr[h\in[(1-2\eta)B,B]]\to1$, so the number of such states is
$\ge(1-o(1))Z e^{\lambda(1-2\eta)B}$. Letting $\eta\downarrow0$
proves \eqref{wr:statecount}.

Among all nonempty states with energy $\le H$
choose a largest class $\mathcal I$ with both cardinality
$m$ and energy $h$ fixed. There are $O((1+H)^2)$ classes,
since energies are half-integers and $m\le 2H$, so
$\log|\mathcal I|\sim c\sqrt H$.
On the full exterior space let $c_i$ be creation by
left multiplication and $a_i$ signed deletion, as in
\eqref{wr:exterior}; two creations, or two
deletions, anticommute, as one checks on basis states.
Write
\[
 \psi(z)=\sum_{i\ge0}(c_i z^i+a_i z^{-i-1}),
 \quad \psi_j(z)=\partial_z^{(j)}\psi(z),\qquad
 Y_I(z)=\,:\!\prod_{j\in I}\psi_j(z)\!:\, .
\]
Here $\partial_z^{(j)} z^b=\binom bj z^{b-j}$ for $b\in\Z$, with
$\binom bj=b(b-1)\cdots(b-j+1)/j!$; the colons
move all creations to the left, with the permutation
sign and no scalar terms; and the product is in increasing
order of $I$. A coefficient $[z^b]Y_I$ shifts energy by
$b+h(I)$, since each term of a field of order $j$ shifts
it by the exponent plus $j+1/2$.

For $I,J\in\mathcal I$, put $L=2h-1$. The identity we need is
\begin{equation}\label{wr:fieldidentity}
 \begin{split}
 &(z-w)^L\big(Y_I(z)Y_J(w)-(-1)^{m^2}Y_J(w)Y_I(z)\big)\\
 &\qquad=C_{IJ}\sum_{s\in\Z} z^{-s-1}w^s I_{\rm op},\\
 &C_{IJ}=(-1)^{\binom m2+\sum_{i\in I}i}
           \det\left[\binom{i+j}i\right]_{i\in I,j\in J}.
 \end{split}
\end{equation}
Here $I_{\rm op}$ is the identity on the exterior basis.
To prove the formula, move deletions of the first block past
creations of the second by $a_i c_j=\ind_{i=j}I_{\rm op}-c_j a_i$;
expanding at each move gives a sum over partial matchings
between fields. A matched pair contributes the scalar obtained
from $\sum_{r\ge0}z^{-r-1}w^r$ by the two divided derivatives,
namely the expansion in $w/z$ of
\[
             (-1)^i\binom{i+j}i(z-w)^{-i-j-1}.
\]
The remaining fields occur in normal order. The sign from
the matching is the permutation sign of listing first the matched
pairs, each in first-block, second-block order,
then the unmatched fields in their original order: a contraction moves the selected entries together, after
which a two-element block moves past any entry with positive
sign. Iterating gives exactly one term per
matching.

In the reversed product keep the same final order for
unmatched fields; interchanging the blocks costs $(-1)^{m^2}$, and
reversal of a matched pair changes both its permutation sign
and the sign of the rational scalar, since
$(-1)^j/(w-z)^{i+j+1}=(-1)^{i+1}/(z-w)^{i+j+1}$.
So the rational functions agree after the displayed
block sign, with expansions in opposite orders. An incomplete
matching misses $\ge1$ field in each block, hence
has pole order $\le2h-1$, and multiplication by $(z-w)^L$
makes the two expansions identical. A complete matching has
order $2h$: interleaving costs $(-1)^{\binom m2}$, the choices
of partners supply the determinant and the kernels give the
row signs, and the two expansions of $(z-w)^{-1}$ differ by
$\sum_{s\in\Z}z^{-s-1}w^s$. This proves \eqref{wr:fieldidentity}.

All these calculations are coefficientwise finite; one may
first bound the mode indices. For fixed input and output states
a normal product uses deletions from the input and creations
from the output, so its matrix coefficient is a Laurent
polynomial. Between two normal products a fixed coefficient
determines the intermediate energy, leaving finitely many
intermediate states. In the expanded partial matchings, fix
a monomial of the unmatched normal product; prescribing the
remaining $w$-power bounds all matched creation modes $r$,
since a nonzero term of their $j$th divided derivative has
power $r-j\ge0$ (in the reverse expansion use the $z$-power).
The coefficients stabilize upon removing the bound on the
modes, and multiplication by a polynomial preserves this
property.

The matrix $C$ is invertible over $\Q$. The square
Pascal matrix $P_{i l}=\binom il$, up to the largest index
in the shell, is unit lower triangular, and
$(PP^{\rm t})_{ij}=\binom{i+j}i$ by the binomial identity.
On the $m$th exterior power take all columns and only
the rows of $\mathcal I$; these rows are independent,
since the induced square map on the full exterior power
is invertible. In multiplying minors, multilinearity expands
a determinant into a sum over ordered tuples of intermediate
indices; repetitions vanish, and grouping the permutations of
each increasing tuple gives the product of the two minors.
By this expansion the Gram matrix of the selected rows is $C$ up to row signs,
and it is positive
definite before those signs, as required. This step uses
characteristic zero.

Take the coefficient of $z^{-s-1}w^s$, $s\in\Z$,
with input $\beta$ and output $\alpha$ of energy
$\le E$. For the monomial $z^{L-a}w^a$, $0\le a\le 2h-1$, of the multiplier, the
first intermediate energy is $\le E+h+s-a$ and the second
$\le E-s-h+a$. Factoring through
the pair of $a$ and the intermediate state gives ranks at most
\[
    2h D(E+H+s),\qquad 2h D(E+H-s)
\]
on the cuts $(I,\alpha)\mid(J,\beta)$ and $(I,\beta)\mid(J,\alpha)$.
The target is $C_{IJ}\ind_{\alpha=\beta}$; applying $C^{-1}$
at the first terminal gives two equality tensors of sizes
$|\mathcal I|$ and $D(E)$. Take
$H=(nt/c)^2$, $E=(nu/c)^2$, $s=\lfloor\delta n^2/c^2\rfloor$.
The shifted bounds are positive for large $n$, and
\eqref{wr:statecount} yields all three asserted rates.
\end{proof}

\subsection{From the crossing to the midpoint bound}
\sectionopening{In this subsection, we use the rational crossing to show that realizable normed planes are Euclidean (Lemma~\ref{wr:normrigidity}), and derive the flat sector of Lemma~\ref{wr:flatsector} and the midpoint inequality \eqref{wr:cat}.}

\begin{lemma}\label{wr:normrigidity}
Suppose every finite subset of a nonempty open set of a
real normed plane admits a realization, up to scale, by
the equality-tensor distances of some ordinary rational spectral point.
Then the norm is Euclidean.
\end{lemma}
\begin{proof}
We give the argument from \cite[Lemma~4.2, p.~21]{Euclidean}
using the rational crossing proved above. Any finite
configuration fits the open set after translation
and positive rescaling. Let $N$ be the norm and $N^*$
its dual. For unit vectors $x,y$ at which $N$ is differentiable
let $f,g$ be the derivatives; then $f(x)=g(y)=1$ by
homogeneity and $N^*(f)=N^*(g)=1$ by the triangle inequality.
For $t,u>0$ set $S=t^2+u^2$ and $A_\pm=N^*(tf\pm ug)$.
We claim
\[
             A_+^2+A_-^2\le2S.
\]
Otherwise, since $A_\pm^2\le(t+u)^2\le2S$, there is
$-S<\delta<S$ with
$S-A_-^2<\delta<A_+^2-S$. Choose unit $z_\pm$ with
$(tf\pm ug)(z_\pm)=A_\pm$.
Realize the terminals $x,-x,y,-y$ and both center pairs
$\eps z_\pm,-\eps z_\pm$ simultaneously at one scale
$\sigma>0$, for small fixed $\eps>0$.

Use Lemma~\ref{wr:shiftranks}. For either cut send the index
of each terminal to the center on its side, then use the
rank factorization across the two centers: write the two-cut matrix of the summand as $AB$ with inner
dimension its rank, and at a center evaluate its matrix factor
on the two incoming indices and the common rank index;
with the corresponding equality tensors this is an ordinary restriction.
All prices are taken at the same spectral point, with
coincident locations grouped. Dividing by $2n\sigma$, the
price of the summand on the given cut is at most
\[
  t N(x-\eps z_\pm)+u N(\pm y-\eps z_\pm)
       +\eps\sqrt{S\pm\delta}+o_n(1).
\]
The first three terms equal
$t+u-\eps(A_\pm-\sqrt{S\pm\delta})+o_\eps(\eps)$.
Choose $\eps$ so small that both are $<t+u$,
then keep the realization fixed while $n\to\infty$;
subadditivity \eqref{wr:ap:eq:sum} contradicts the limiting
normalized price $t+u$ of the two equality tensors.

Differentiability directions are dense: in the chart with first coordinate positive,
$N(a,b)=aN(1,b/a)$ by homogeneity, and the convex function
$N(1,s)$ is differentiable off a countable set,
since its left and right derivative intervals have disjoint
interiors at distinct points; other charts are similar. The closed convex hull of the derivatives at
smooth unit vectors is the dual ball: at any unit
vector $v$, smooth $v_j\to v$ with derivatives $f_j$
give $f_j(v)\ge1-N(v-v_j)$, which identifies every support
value of that convex hull; a point of the ball
outside the hull would be strictly separated from it by a
linear functional (project onto the hull for any
auxiliary Euclidean metric), a contradiction.

Convexity in each of $f,g$ extends the proved inequality to
the full dual ball; rescaling by the dual lengths of arbitrary
vectors (including zero, by continuity) gives
\[
   N^*(v+w)^2+N^*(v-w)^2\le 2N^*(v)^2+2N^*(w)^2 .
\]
Substituting $(v+w)/2,(v-w)/2$ gives the reverse inequality.
With $B(v,w)=\frac14\big(N^*(v+w)^2-N^*(v-w)^2\big)$, the equality implies
$B(v+x,w)+B(v-x,w)=2B(v,w)$; $x=v$ gives doubling,
and the identity at $(v+x)/2,(v-x)/2$ gives
additivity. Symmetry and continuity give a real bilinear
form with $B(v,v)=N^*(v)^2$, and by the support value calculation the original norm is its
Euclidean dual.
\end{proof}

\begin{lemma}\label{wr:flatsector}
Suppose $a_0,b_0$ are constant-speed geodesics on $[0,2]$
from $o$ in a geodesic space with compatible prices, with
$d(a_0(r),b_0(r))=cr$ for all $r$. Then they span a possibly
degenerate Euclidean triangle.
\end{lemma}
\begin{proof}
As in \cite[p.~22]{Euclidean} define
\[
 F(u,v)=[a_0(u+v),b_0(u+v)]_{v/(u+v)},\qquad
 u,v\ge0,\quad u+v\le2,\qquad F(0,0)=o .
\]
By \eqref{wr:conv}, an affine interpolation of two parameter points with result
$(u,v)$ gives an interpolation of their images at distances
$\le cv$ and $\le cu$ from the respective boundary points at time
$u+v$, which are $c(u+v)$
apart; equality and uniqueness force the interpolation to be
$F(u,v)$. The speed of $F(p+tw)$ for small $t$ is independent
of the interior point $p$: for any other such point
$q=(1-s)p+sz$, with $0<s<1$ and $z$ interior, compare
$p+tw/(1-s)$ and $p$ toward $z$ at fraction $s$ to bound the
speed at $q$ by that at $p$, and reverse the roles.
This common speed is a seminorm by homogeneity and the triangle
inequality on small segments, and by the affine interpolation
property and continuity it gives all pullback distances.
In rank $\le1$ the seminorm is Euclidean on its
quotient. In rank two the image of the interior gives an
open patch of a normed plane, whose finite lists have
spectral realizations; apply Lemma~\ref{wr:normrigidity}.
\end{proof}

\begin{lemma}\label{wr:sqmid}
In either geodesic extension, if $m=[x,y]_{1/2}$, then
\begin{equation}\label{wr:cat}
 d(z,m)^2\le\frac{d(z,x)^2+d(z,y)^2}{2}-\frac{d(x,y)^2}4.
\end{equation}
\end{lemma}
\begin{proof}
The argument of \cite[Lemma~4.4, pp.~22--23]{Euclidean} needs only a
limit of seven marked points. Let $a,b,c$ be the segments
from $m$ to $x,y,z$ on $[0,1]$, of speeds $A,A,B$
respectively; the case $AB=0$ is immediate. As $s\downarrow0$ mark $m$ and each segment at $s$
and $2s$, rescale by $1/s$ and pass to a converging
subsequence of these distance lists; realize the limit and
extend it as above. By uniqueness the three inner points
are midpoints. For each pair of original segments the
ratio of the distance at common time $s$ to $s$ is
nondecreasing by \eqref{wr:conv}, hence has a finite limit,
so in the limiting space the corresponding separations are
linear at times $0,1,2$; convexity forces
linearity on the whole interval. In particular the first
two segments are opposite. Apply Lemma~\ref{wr:flatsector} to
each of the first two together with the third.

Let $p,q\in[-1,1]$ be the cosines of the resulting two angles
($\pm1$ in degenerate sectors). Joining the first
two points at time one via the third segment at time
$\eps>0$, the triangle inequality gives
\[
 2A\le\sqrt{A^2+\eps^2B^2-2\eps ABp}
       +\sqrt{A^2+\eps^2B^2-2\eps ABq}.
\]
The right derivative at $\eps=0$ gives $p+q\le0$. By the
ratio monotonicity, $d(z,x)^2,d(z,y)^2$ are at least the corresponding limit
values at time one, so
$d(z,x)^2+d(z,y)^2\ge2(A^2+B^2)-2AB(p+q)\ge 2(A^2+B^2)$, proving \eqref{wr:cat}.
\end{proof}

\subsection{The planar conclusion}
\sectionopening{In this subsection, we prove Theorem~\ref{wr:strictplane}: a strict quartet exists exactly when every finite planar placement of positive diameter is realized by a scaled modular point, and otherwise all modular distance lists are tree metrics.}

\begin{theorem}\label{wr:strictplane}
A strict quartet exists if and only if every finite planar
placement of positive diameter has a scaled modular point with
its Euclidean distances. If no strict quartet exists, every
finite modular distance list comes from a finite metric tree.
\end{theorem}
\begin{proof}
The unit square gives the implication from planar points to a strict quartet.
Conversely, suppose some finite planar placement
cannot be realized. Then no modular geodesic space contains
a Euclidean open disk, since a similarity followed by rescaling
would realize the placement. Here and below one may repeat a
label by grouping its copies at the same site before evaluating
a tensor; this respects products, restrictions and modular
comparisons, and in a direct sum one discards the unused mixed
blocks, so repeated labels cause no obstruction.

Let $a,b$ be unit speed segments from $o$. By \eqref{wr:conv},
$d(a(s),b(s))/s$ is nondecreasing, with limit $c\in[0,2]$
at $0$. Dilate by $1/s$ and mark $o$ and the points on both
segments at times $s,2s$; by the preceding compactness pass to a
limiting list and extend it to a modular geodesic space. By uniqueness the
inner marks are the midpoints of the two outer segments from
$o$. The separation along them takes the values
$0,c,2c$ at $0,1,2$, so by convexity it equals
$cr$ on $0\le r\le2$.

Lemma~\ref{wr:flatsector} gives a Euclidean seminorm on the
coordinate triangle, in which the two coordinate vectors have norm $1$ and difference of norm
$c$. If $0<c<2$ the quotient is two-dimensional, giving an
open disk; hence $c\in\{0,2\}$.

Fix $z$ and a unit-speed segment $\gamma$ on $[0,l]$. At $t<l$,
if $p=\gamma(t)\ne z$ use the forward segment from $p$ and
the segment from $p$ to $z$ for $a,b$. Write
$r(t)=d(z,\gamma(t))$. When $c=0$, for small $u>0$,
\[
 r(t)-u\le r(t+u)\le r(t)-u+d(a(u),b(u))=r(t)-u+o(u).
\]
When $c=2$, for every $0<u\le l-t$ interpolate the segments
from $p$ to $\gamma(t+u)$ and to $z$ by the same fraction
$\lambda$. The nondecreasing separation ratio
on the common domain is $\le2$ with limit
$2$ at $0$, hence $\equiv2$. For small
$\lambda>0$ take both points at common radius
$\lambda\max(u,r(t))$ and shorten the one needing the
smaller radius; the triangle inequality bounds the loss by
$\lambda|u-r(t)|$, so the new separation is exactly
$\lambda(u+r(t))$, and joint convexity forces $r(t+u)\ge r(t)+u$.
The reverse inequality always holds, and if $p=z$ equality
is immediate.

Consequently the right derivative of the convex function $r$
lies in $\{-1,1\}$ and, being monotone, changes at most once,
so $r(t)=r(t_0)+|t-t_0|$ for a minimum point $t_0$, including
the endpoint cases (bound each
secant slope between the two one-sided derivatives and use
continuity at the switch). Equality in the triangle inequality
puts $\gamma(t_0)$ on both segments from $z$ to the endpoints,
and by the exact
lengths the three arms are disjoint away from this point. This proves the tripod property. The hull of finitely
many points is obtained by attaching one interval at a time,
since a new segment from a fixed root first overlaps the existing
finite union in an initial closed interval, and the tripod property
makes the new union convex. A tree satisfies the four-point condition: each
edge separates either a singleton, contributing equally to all
three pairing sums, or a pair, contributing equally to two
and zero to the third, and two different pair splits cannot occur
on the same four leaves since edge cuts are nested or disjoint
after rooting. This excludes a strict quartet. The same argument
applies when no strict quartet exists, since the unit square is
then a missing placement.
\end{proof}

\subsection{Adding internal sites for ordinary comparison}
\sectionopening{In this subsection, we add finitely many sites to the geodesic extension of an ordinary spectral point $f$ on a planar set $Q$, keeping the prices on $Q$ and distances at most $t_f$ times the planar ones.}
Let $Q$ be a finite set of distinct planar points, with at least
two points. For an ordinary rational spectral point $f$ on $Q$
put
\[
 t_f=\max_{x\ne y\in Q}\log f(I_2^{xy})/|x-y|.
\]
Then $t_f>0$, since the full diagonal has price one per binary coordinate
and can be supplied from a spanning tree. We can place any
finite number of additional sites in its geodesic extension
with all pair distances $\le t_f$ times the planar
distances, preserving the prices on $Q$. Scale the Euclidean
domain by $t_f$ and add one point $x$ at a time. For the previous
pairs $x_i\mapsto y_i$ put $r_i=|x_i-x|$ and
$F_i(y)=d(y,y_i)^2-r_i^2$. By \eqref{wr:cat},
$F=\max_i F_i$ attains its infimum $A$: considering the
midpoint gives
$d(y,y')^2\le 2(F(y)-A)+2(F(y')-A)$, so every minimizing sequence is Cauchy. The
inequality along a segment with the quadratic correction
$t(1-t)d(y,y')^2$ follows by bisection and
continuity. Thus the closure $K$ of the vectors majorizing
$(F_i(y))_i$ for some $y$ is convex, stable under coordinate
increases, contains $A\ind$ and satisfies $\max_i v_i\ge A$ for $v\in K$,
where $\ind=(1,\dots,1)$.

Project $(A-\eta)\ind$ onto $K$ for $\eta>0$. A nearest point
exists by restricting to a large closed ball. By differentiation
on segments, the vector from
$(A-\eta)\ind$ to the projection has nonnegative scalar product
with each vector from the projection to $K$, so it is nonzero and coordinatewise nonnegative,
and the projection tends to $A\ind$ as $\eta\downarrow0$. Normalizing
the difference vector to have sum one and taking a limit along a
subsequence gives weights $p_i\ge0$ with
$\sum_i p_i F_i(y)\ge A$ for every $y$.
By the same
midpoint argument some $u$ minimizes $B(y)=\sum_i p_i d(y,y_i)^2$; the segment inequality towards $y$, divided
by $t$ as $t\downarrow0$, gives $B(u)+d(u,y)^2\le B(y)$.
Averaging over $y_j$ with weights $p_j$,
\[
 B(u)\le\tfrac12\sum_{i,j}p_i p_j|x_i-x_j|^2
      =\sum_i p_i r_i^2-\left|\sum_i p_i(x_i-x)\right|^2 .
\]
Consequently $A\le0$, and a minimizer of $\max_i F_i$ extends
the map.

Thus in any rational network with free legs only at $Q$,
a product of equality tensors of total planar weight $C$ consumed by
arbitrary local maps gives a tensor with $\log f\le t_f C$.
This applies also when coincident vertices are treated separately,
since we may group their maps; an equality tensor whose two endpoints
coincide can then be supplied by an ordinary local vector.
The placement of the extra sites may depend on $f$, but the
network of rational maps and its output tensor are fixed
first, so the assertion bounds the same tensor for every $f$.

\section{A direct transfer using fixed blocks}\label{wr:transfer}
\sectionopening{In this section, we prove that a strict quartet implies the entropy price bound \eqref{wr:pricebound} for a decomposition $Y=Z+G+L$ of a product of equality tensors on a fixed planar placement (Theorem~\ref{wr:box}), deduce the grid and rectangle estimates, and complete the proposed proof of Theorem~\ref{wr:target}.}
The following argument uses the lattice and sign construction
of OpenAI \cite[\S8, pp.~27--31]{ATG}. We take one direction
in an indexing box per equality tensor and give a separate passage
from grouped choices to the comparison at every
large power, using strict ordinary comparison at a finite
list of rational tensors for each prescribed precision;
in particular, it avoids a growth hypothesis on the height
of maps obtained from comparison at varying tensors.

Take any fixed finite planar placement $S$. Let $Y$ be a
product of $m$ equality tensors there, of arbitrary integer sizes $b_i$
and positive weight $w$; append a trivial equality tensor if necessary so
that $m\ge2$. Let $A=\sum_i\log b_i>0$ and $A_0=\lceil A\rceil$.
Suppose
\begin{equation}\label{wr:data}
 Y=Z+G+L,\quad 2^b Z\ \text{integral},\quad G\in 2^q\Z,\quad
 \epsilon=\|L\|_{\F}/\|Y\|_{\F}.
\end{equation}
Here $b\ge0$, $q\ge1$ are integers and lattice conditions
are entrywise. Allow a resource in a network to be a rational tensor on its
specified sites with a cost bound for its logarithmic price
in \emph{every} ordinary geodesic extension realizing these
sites with distances $\le$ the planar distances times
$t_f$ and the scale of the placement, the price to be
$\le$ the same factor times the stated cost. If
$D_S$ is the length of a fixed spanning tree of $S$, then by the spectral sum bound \eqref{wr:ap:eq:sum} and the spanning
tree a sum
of $M$ restrictions has cost $\le C+D_S\log M$,
with $C$ the maximum
cost of a summand. The same argument works for any
$D_S\ge0$ bounding the logarithmic price per common binary coordinate in every
ordinary extension after division by $t_f$ and the placement scale; we can use that sum itself as a local resource.
This is where the ordinary spectrum is needed even for the
problem for equality tensors. For either error one may send every nontrivial
external leg from a fixed center and apply its arbitrary
coefficient table there. Here $C_V\ge0$, $V\in\{Z,L,G\}$, denotes such an upper bound,
independent of $f$.

Let $\mathcal E(p)=-\sum p_i\log p_i$ be the ternary entropy, with
$0\log0=0$, and set
\[
 \alpha=\log(1+3\epsilon),\qquad \beta=b/(b+q).
\]
\begin{theorem}\label{wr:box}
Assume there exists a strict quartet. If $\alpha+\beta<1$,
then
\begin{equation}\label{wr:pricebound}
 w\le
 \max_{\substack{p_Z+p_L+p_G=1,\ p_i\ge0\\
                 p_L\le\alpha,\ p_G\le\beta}}
 \bigl(p_Z C_Z+p_L C_L+p_G C_G+D_S \mathcal E(p)\bigr).
\end{equation}
\end{theorem}
\begin{proof}
Suppose otherwise. By compactness and continuity we may
increase the two frequency bounds to $\ell>\alpha$ and
$u>\beta$ with $\ell+u<1$, keeping the maximum $B<w$.
Fix $\tau>0$ with $4A_0\tau<w-B$.

\proofstep{First choose the terminal comparisons}
Orient the $m$ equality tensors from $x_i$ to $y_i$. Use the
$R^m$ placements indexed by $j\in\{1,\ldots,R\}^m$ given by
\[
 x\longmapsto \frac{x+\sum_i j_i(y_i-x_i)}R .
\]
The output at $y_i$ on tile $j$ and the input at $x_i$ on
$j+\mathbf e_i$ are at the same point; connect them by the
equality test. This gives $R^{m-1}$ straight boundary paths
for each equality tensor; at coincident points keep all the ports distinct.
The sum of coordinates of $j$ increases along every connection.
All boundary endpoints lie in a fixed compact box independent
of $R$, since each displacement is a sum of $\le m$ bounded
vectors. Choose a finite grid $Q$, $|Q|\ge2$, such that
each endpoint is within $\tau$ of a grid point.
Put $W_Q=\sum_{x<y\in Q}|x-y|$ for an arbitrary ordering,
and let $J_Q$ be the product of one equality tensor of dimension $2$ on every
pair of distinct points of $Q$.
Theorem~\ref{wr:strictplane} gives a modular point $\phi$ with
$H=\sigma\log\phi$ realizing the grid distances, $\sigma>0$.

Fix $\eta>0$ such that
\[
 B+4A_0\tau+5A_0\eta<w,\qquad 4\eta<W_Q,\qquad y=W_Q-2\eta.
\]
Choose $h$ large and define the two fixed rational tensors
\[
  T=J_Q^{\otimes h},\qquad
  X=\bigoplus_{x<z\in Q} I^{xz}_{2^{\lceil hy/|x-z|\rceil}} .
\]
We require $2h\eta>\diam(Q)+\sigma\log(2\binom{|Q|}2)$;
in particular
\begin{equation}\label{wr:conflict}
 H(T)=hW_Q>H(X\oplus X),\qquad
 \log f(X)\ge t_f h y,
\end{equation}
the second inequality for every ordinary rational point $f$.
It suffices to prove $T\ord X\oplus X$. At power $\nu$ we always
allow $2^\nu$ copies of $X^{\otimes\nu}$,
which form one copy of $(X\oplus X)^{\otimes\nu}$.

\proofstep{Accuracy}
Fix an integer $c\ge1$. For each $R$ put
$K=A_0 R^{m-1}$ and take $j$ parallel boxes with $h\mid Kj$.
There are $J'=jR^m$ tiles, and the boundary paths
carry indices of total logarithmic size $A R^{m-1}j\le Kj$. In the ideal contraction attach independent uniform
signed permutations to the input ports, and undo the resulting
signed permutation on each path at its final port; this fixes
the boundary identities exactly. For fixed real arrays $V_s$
in the tiles, the corrected contraction
$\mathcal C((V_s)_s)$ satisfies
\begin{equation}\label{wr:rms}
 \left(\EE\|\mathcal C((V_s)_s)\|_{\F}^{2}\right)^{1/2}
   = 2^{A R^{m-1}j/2}\prod_s\frac{\|V_s\|_{\F}}{\|Y\|_{\F}} .
\end{equation}
Indeed, each $V_s$ is a matrix with $2^A$ input and output
labels, and for the tensor product $P$ of the input permutations,
$\EE P^{\mathrm t}V_s^{\mathrm t} V_s P
=2^{-A}\|V_s\|_{\F}^2 I$: independent signs cancel off-diagonal
entries and permutations average the diagonal.
Start with the identity on all incoming boundary indices,
and apply the matrices in increasing order of the sum of
tile coordinates, with identities on the other open equality tensors;
at each step conditional expectation multiplies the squared
norm by the displayed factor, and final corrections preserve it.

Expand $Y=(Y-L)+L$. By \eqref{wr:rms} and the triangle inequality
in the space of square-integrable arrays, the sum of terms with
$>\ell J'$ low tiles has root mean square norm at most
\[
 2^{Kj/2}\sum_{a>\ell J'}\binom{J'}a(1+\epsilon)^{J'-a}\epsilon^a
 \le 2^{Kj/2-(\ell-\alpha)J'}.
\]
The inequality inserts $2^{a-\ell J'}\ge1$ in the sum. Choose
the permutations so that this bound holds for the actual norm.
In the remaining words expand $Y-L=Z+G$. Since
$2^b L=2^bY-2^bZ-2^bG$ is integral, both $Z$ and $L$ have
denominators dividing $2^b$. Each occurrence of $G$ contributes
a factor $2^q$. The intervening signed permutations and contractions
are integral, so a term with $g>uJ'$ high tiles belongs entrywise to
\[
 2^{qg-b(J'-g)}\Z
 \subseteq 2^{\lceil(uq-(1-u)b)J'\rceil}\Z .
\]
Choose $R$, before $j$, so large
that
\[
 (\ell-\alpha)R/A_0-1/2\ge c+2,\quad
 (uq-(1-u)b)R/A_0\ge c+2,\quad W_Q\le\eta K.
\]
Hence the two errors meet accuracy $(c+2)Kj$ in the respective
units; no numerical bound on $G$ entered this step.

\proofstep{Completing the demand}
Fix the rounding of corresponding endpoints and the order
of the combined label sets for each $R$ independently of $j$.
Make the following restrictions separately in each box.
Move the free ends to the grid by individual equality tensors of cost
$\le\tau$ per binary coordinate per end; if a path now has coincident
ends, fix both labels to their first value. Over each remaining
pair of grid points combine the path labels into a single finite set
of size $D$ and restrict at both ends to its first
$2^{\lfloor\log D\rfloor}$ labels. On the tensor of boundary
entries these operations amount to relabeling and taking a subarray, so they preserve
the two entrywise errors. No free index is summed in moving an end. Since rounding down
loses $<1$ binary coordinate on each nonempty pair, the ideal weight per box after moving is
$W'\ge R^{m-1}(w-2A_0\tau)-W_Q$.
Every pair of grid points carries $\le K$ binary coordinates per box;
append independent identities to make that count exactly $K$
on every pair, at cost $K W_Q-W'$ per box on both sides of
the comparison. Entrywise, tensoring by these identities
copies or zeros entries. The new target is $T^{\otimes\nu}$,
$\nu=Kj/h$.

\proofstep{A fixed finite list}
Take $j_0\mid j$ for a fixed integer $j_0$ with $h\mid j_0$, chosen so large that
\begin{equation}\label{wr:chunk}
   3R^m\log(j_0+1)\le K j_0/(4h),\qquad
   1/j_0 < K\eta/(hy).
\end{equation}
Group boxes into successive blocks of $j_0$. For each block
and each tile position fix the counts of the three letters
$Z,L,G$; these counts determine the two global cutoffs on
the retained words. With the counts fixed at
every position, sum over all orders within each position;
orders are independent between positions, since the only
tests are the two global counts. This step groups the
\emph{sum} of all orders, the chosen signed permutations
being fixed throughout; in particular, no ordering has to agree
with the ordering in the adjoining tile.

Each block thus produces one rational tensor $V$ on $Q$.
Allowing all block counts and all signed permutations,
including the final inverse corrections, gives a finite list
$\mathcal V$ independent of $j$, indexed by all
these data even if two resulting tensors coincide. For
frequencies $p_s$ at a position $s$ in a block,
the number of orders is $\le2^{j_0\mathcal E(p_s)}$ by the
multinomial expansion of $(\sum p_{s,i})^{j_0}$, zero
frequencies omitted. Hence for every $f$ as in \eqref{wr:conflict},
$\log f(V)\le t_f C(V)$ with
\[
 C(V)=j_0(K W_Q-W'+2\tau K)
   +\frac{j_0}R\sum_{s=1}^{R^m}
         \left(\sum_i p_{s,i} C_i+D_S \mathcal E(p_s)\right).
\]
Indeed, for the given $f$ extend successively to the finite
union of all internal sites, including the minimizing centers
of the error terms. Each extension preserves the previous
prices. Apply the spectral sum rule at each position on that
tile's sites, with the bound $t_f D_S/R$ per common binary coordinate;
joining ports and the fixed signed permutations are local
maps, the cost $2\tau K$ covers all boundary moves, and the
additional identities have the stated cost.

For any retained list of blocks $V_1,\ldots,V_{j/j_0}$ the
average of the $p_s$ over all their positions meets the two
frequency bounds, and $-x\log x$ is concave on $[0,1]$ (by its second derivative and continuity), so
\begin{align}
 \sum_i C(V_i)
 &\le j\{K W_Q-W'+2\tau K+R^{m-1} B\}\notag\\
 &\le jK(W_Q-4\eta).\label{wr:costgroup}
\end{align}
Indeed, the first right side divided by $jK$ is
$\le W_Q-(w-B)/A_0+4\tau+W_Q/K<W_Q-4\eta$.
There are $\le(j_0+1)^{3R^m j/j_0}\le2^{\nu/4}$
such lists of counts; the permutations were fixed once for
this $j$, so they do not multiply the number of summands.

\proofstep{Ordinary restrictions and their heights}
For $V\in\mathcal V$ put $b_V=\lfloor C(V)/(hy)\rfloor+1$.
By \eqref{wr:conflict}, $f(V)<f(X)^{b_V}$ at all ordinary rational points $f$:
if $V\ne0$ and $L_Q$ is the length
of a spanning tree on $Q$, then $1\le t_f L_Q$ by the
normalized diagonal, so
\[
  b_V\log f(X)-\log f(V)
  \ge t_f(b_V h y-C(V))
  \ge (b_V h y-C(V))/L_Q>0 .
\]
Lemma~\ref{wr:ap:lem:strict}, applied to the
ordinary restriction preorder over $\Q$, supplies an integer
$K_V$ such that $V^{\otimes r}$ is a rational restriction
of $K_V$ copies of $X^{\otimes rb_V}$ for every $r\ge1$:
any nonzero rational array supplies a unit and is
supplied by a finite diagonal, and one nontrivial cut rank
gives a positive spectral point. This also handles $V=0$.
For the chosen list, \eqref{wr:costgroup} and \eqref{wr:chunk} give
\[
   \sum_i b_{V_i}\le jK(W_Q-4\eta)/(hy)+j/j_0
   \le \nu.
\]
Pin unused copies of $X$ in this product to a fixed entry $1$.

Fix one length $r_0$ such that
$\max_V\log K_V/r_0\le K j_0/(4h)$. For each $V$ use the fixed
maps at length $r_0$ repeatedly and $\le1$ fixed remainder
of shorter length, reordering products by local permutations.
This gives $\le2^{\nu/4}\prod_V K_V$ direct copies for one list,
and $\le2^{\nu/2}\prod_V K_V$ copies for all lists together.
Concatenate the local maps horizontally across direct copies.
The fixed rational maps used in products have finite heights,
since $R,j_0,r_0$ are already fixed, and each entry of a resulting
local map is a product of $O(j)$ such entries, up to permutation
and padding, hence has magnitude $\le2^{O(j)}$.
No small-height maps are needed uniformly
over infinitely many tensor comparisons.

Round the local maps to multiples of $2^{-Fj}$, $F\in\Z_{>0}$. Each entry of
the tensor changes by $\le2^{-Fj+O(j)}$, since there are
$O(1)$ sites and at most exponentially many summands
and input labels: telescope the product of local entries,
the rounded magnitudes being bounded by one plus the old bound,
so the implied constant is independent of $F$. Fix $F$
so large that this error is $\le2^{-(c+2)Kj}$;
all scalar factors are now dyadic of logarithmic height $O(j)$.

The powers reached so far are multiples of the fixed integer
$Kj_0/h$. For a remaining exponent $r<Kj_0/h$, append
$T^{\otimes r}$ by $O(1)$ copies of
$X^{\otimes r}$ with integral maps, pinning an entry $1$ and
expanding the target in coordinates; this multiplies the number
of copies by $O(1)$, and the two errors after
tensoring are copied or zeroed. For all large $\nu$ the
copy count fits $2^{\nu+r}$ and the errors meet rate $c$ at
$\nu+r$; these copies fit into one direct sum
$(X\oplus X)^{\otimes(\nu+r)}$, so every positive copy rate is
allowed. Thus $T\ord X\oplus X$ for arbitrary $c$, contrary
to \eqref{wr:conflict}.
\end{proof}

\subsection{The grid consequence}
\sectionopening{In this subsection, we deduce from Theorem~\ref{wr:box} that a strict quartet implies the weight bound \eqref{wr:weight} on every finite planar placement (Corollary~\ref{wr:fullgrid}).}
Let $S$ have $u\ge2$ distinct points with pairwise
Euclidean distances $d_e$. For the product $J$ of equality tensors of dimension $2$
on $S$, consider the following test of a sequence of
approximations as $a\to\infty$. Put
\[
 J=\bigotimes_{e} I_2^e,\qquad m=\binom u2,\qquad
 W=\sum_e d_e,\qquad Y=J^{\otimes a},
\]
so $\|Y\|_{\F}^2=2^{ma}$. A restriction applies a linear map on
each site's entire space. Let $\mathcal J(S,d)$ be the following implication. Assume
\begin{equation}\label{wr:grid}
 Y=\sum_{i=1}^{M_a}2^{r_i}U_i+G+L,\qquad
 G\in 2^{q_a}\Z^{2^{2ma}},\qquad
 \|L\|_{\F}\le 2^{-a}\|Y\|_{\F}.
\end{equation}
Here $q_a$ is an integer with $q_a/a\to\infty$,
$1\le M_a\le(a+1)^{u^2+1}$, $-Ca\le r_i<q_a$
are integers with $C\ge0$ fixed, and $U_i$ is a restriction of
a product $T_i$ of equality tensors of dimension $2$ by matrices with entries
in $\{0,1,-1\}$. The conclusion to be proved is
\begin{equation}\label{wr:weight}
 \liminf_{a\to\infty} a^{-1}\max_i w(T_i)\ge W.
\end{equation}
For square grids take $S=\{0,\ldots,d\}^2$, $d\in\Z_{>0}$, with the
Euclidean distance; scaling
the distances by a common positive number makes no difference.

\begin{corollary}\label{wr:fullgrid}
A strict quartet implies $\mathcal J(S,d)$ for every finite
Euclidean placement in the plane.
\end{corollary}
\begin{proof}
Group each pair into an equality tensor of size $2^a$ in \eqref{wr:grid}.
Take $b=\lceil Ca\rceil$ and $q=q_a$, so
$\alpha,\beta\to0$. Take $C_Z=\max_i w(T_i)+D_S\log M_a$ and,
transmitting the output indices
from a single site, $C_L=C_G=2ma\diam(S)$. In \eqref{wr:pricebound} the left side is $aW$,
the two errors cost $o(a)$, and the entropy is $\le\log3$;
this gives \eqref{wr:weight}.
\end{proof}

\subsection{The rectangular comparison}
\sectionopening{In this subsection, we prove the cyclic extraction bound on four sites, deduce from a strict quartet the rectangle estimate \eqref{wr:finiteprice} (Corollary~\ref{wr:rect}), and complete the proposed proof of Theorem~\ref{wr:target}.}
For any four locations on a closed path, the diagonal price per
binary coordinate is at most half the sum of their four consecutive distances,
including the last to the first. We prove the cyclic
extraction behind this estimate, extending the three-site argument of
\cite[Lemma~4.3, p.~11]{ATG} to four sites. For integers $h\to\infty$ put $p=2^h$, $m=(4p)^h$.
Among integers with $h$ digits in base $4p$, allowing leading
zeros and with every digit $<p$,
take a most frequent squared Euclidean norm of the digit vector;
the resulting set $B$ has $|B|\ge p^h/(1+hp^2)=m^{1-o(1)}$.
If three elements of $B$ have their average in $B$, all four
are equal, since there are no carries and the squared norm is
strictly convex.

Use equality tensors of size $4m$ around the cycle, with labels $a_1,\ldots,a_4$.
At three vertices require $a_j-a_{j+1}\in B$ for $1\le j\le3$.
At the fourth require $(a_1-a_4)/3\in B$. Then all three differences
equal a common $b\in B$, and each vertex recovers $b$
and $a_4$ from its two labels. Keep $1\le a_4\le m$ and output
$(a_4,b)$ locally; by $a_j=a_4+(4-j)b$ each of the $m|B|$ choices occurs exactly
once. This realizes the common diagonal
by local maps, even when locations coincide (merge repeated
outputs). Comparing prices and dividing by $\log m$ gives the claim.

\begin{corollary}\label{wr:rect}
Assume a strict quartet. Let $S$ be the corners of a rectangle
of sides $1,r$, $r>0$. Let $\Delta=1+r$, $D=\sqrt{1+r^2}$,
and $d_Y$ the number of entries of $Y$. If in \eqref{wr:data}
$Z$ is a sum of $M\ge1$ rational restrictions of products of
equality tensors on $S$, each of weight $\le W$, and $\alpha+\beta<1$,
then
\begin{equation}\label{wr:finiteprice}
 (1-\alpha-\beta)(w-W-\Delta\log M)
     \le(\alpha+\beta)D\log d_Y+\Delta\log3 .
\end{equation}
\end{corollary}
\begin{proof}
The case $w=0$ is immediate. On a tile the cyclic calculation
permits $D_S=\Delta$, since each of the four successive distances
is $\le$ the corresponding side length times the Lipschitz
constant and scale. Take $C_Z=W+\Delta\log M$. With $z=1-\alpha-\beta$ we prove the
stronger bound
\begin{equation}\label{wr:center}
 z(w-W-\Delta\log M)\le
 (1-z)(C_*-w)+\Delta \mathcal E(z,\alpha,\beta),
\end{equation}
where
\[
 C_*=\min_{p\in\R^2}\sum_i
      (|p-x_i|+|p-y_i|)\log b_i .
\]
For $w>0$ the continuous objective tends to $\infty$ at $\infty$,
so a minimum exists; the triangle inequality and the
rectangle's center give $w\le C_*\le\tfrac12 D\log d_Y$.
Take $C_G=C_L=C_*$ by adding this minimizing point as an
ordinary internal site, sending the output indices from it by
equality tensors and applying the coefficient table there; group the
resulting resource on the four corners before taking the
diagonal price.

Apply \eqref{wr:pricebound} at a maximizing vector with
$x=p_L$, $y=p_G$ and $s=1-x-y$. Then
\[
 w-C_Z\le \frac{(x+y)(C_*-w)+\Delta \mathcal E(s,x,y)}s .
\]
The right side is nondecreasing in $x$ and in $y$: for the
entropy term, in the interior,
\[
 \frac{\partial}{\partial x}\frac{\mathcal E(s,x,y)}s
   =\frac{-(1-y)\log x-y\log y}{s^2}\ge0
\]
and similarly for $y$; continuity covers the boundary since
$s\ge z>0$. Taking $x=\alpha,y=\beta$ gives \eqref{wr:center}.
Averaging over coordinate permutations, concavity gives
$\mathcal E(z,\alpha,\beta)\le\log3$, proving \eqref{wr:finiteprice}.
\end{proof}

By the equality
case of each triangle inequality, $C_*=w$ if and only if the segments
$[x_i,y_i]$ with $b_i>1$ have a common point, counting a segment
with coincident endpoints as a singleton. In particular, this includes both diagonals
together, and any star. In these cases only the entropy term remains in
\eqref{wr:center}. With $L=G=0$ we may let
$q\to\infty$ and recover $w\le W+\Delta\log M$.
The denominator hypothesis always concerns the total
tensor $Z$; the auxiliary indices and number of terms
can vary from one application to the next.

\begin{proof}[Proof of Theorem~\ref{wr:target}]
Theorem~\ref{wr:quartetexists} gives the strict quartet over $\Q$.
Theorem~\ref{wr:strictplane} gives all finite planar placements
in the modular comparison, and the ordinary extensions needed
for the fixed finite list follow from \eqref{wr:conv} and
\eqref{wr:cat}. Thus Theorem~\ref{wr:box} and Corollary~\ref{wr:rect}
apply and yield exactly \eqref{wr:mainestimate}.
\end{proof}

The argument gives the rational conclusions for equality tensors and grids;
it makes no assertion about scalar extension of a whole
spectral system to complex tensors, arbitrary shared
indices, or the growth of comparison heights when precision
varies, and none of these stronger conclusions
was used to obtain the quartet.

\phantomsection

\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}